\documentclass[10pt,a4paper,twoside,openany]{book}

\usepackage[margin=2.2cm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,multirow}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,calc,fit}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!40!black,urlcolor=blue!60!black,bookmarksopen=true]{hyperref}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\thepage}%
}

\definecolor{fwred}{RGB}{150,25,25}
\definecolor{fwbg}{RGB}{253,244,244}
\definecolor{tagblue}{RGB}{25,65,130}
\definecolor{taggreen}{RGB}{20,105,55}
\definecolor{tagamber}{RGB}{145,85,10}
\definecolor{taggray}{RGB}{85,85,95}
\definecolor{noteboxbg}{RGB}{244,247,252}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\MS}{\overline{\mathrm{MS}}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\codim}{\operatorname{codim}}

\newcommand{\Span}{\operatorname{Span}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\providecommand{\Kbg}{K_{\cB}}
\providecommand{\Bg}{\mathscr{B}}
\providecommand{\Kzero}{K_0}
\providecommand{\MPL}{\mathrm{MPL}}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\NR}{\mathrm{NR}}
\newcommand{\RI}{\mathrm{RI/SMOM}}
\newcommand{\RIg}{\mathrm{RI/SMOM}_{\gamma_\mu}}

\allowdisplaybreaks[2]
\setlist[itemize]{leftmargin=1.8em,itemsep=2pt,topsep=3pt}
\setlist[enumerate]{leftmargin=2.0em,itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={Geometry, Arithmetic and Compression of Feynman Integrals: A Structural Theory with Applications to Quantum Field Theory},
  pdfauthor={Yu Zhehao (Peking University)},
  pdfsubject={Research Monograph v3.0 (AI-assisted)}
}

\begin{document}

\frontmatter

\begin{titlepage}
\centering
\vspace*{2.8cm}
{\Huge\bfseries Geometry, Arithmetic and Compression\\[0.22em]
of Feynman Integrals\par}
\vspace{0.8cm}
{\LARGE\itshape A Structural Theory with Applications to Quantum Field Theory\par}
\vspace{2.2cm}
{\Large Yu Zhehao\par}
\vspace{0.3cm}
{\large Peking University\par}
\vspace{1.0cm}
{\large January 2027\par}
\vspace{0.4cm}
{\small\color{taggray}Research Monograph (Edition v3.0)\par}
\vfill
{\footnotesize
\begin{tabular}{@{}p{0.88\textwidth}@{}}
\centering
A full disclosure of AI assistance, authorship responsibility, scope conditions,
and data/code availability appears in Chapter~\ref{ch:disclosure} following the
concluding synthesis. Detailed source-coverage concordances, verification logs,
hashes, and machine-readable table listings appear in the Companion Supplement.
\end{tabular}
\par}
\vspace*{1.2cm}
\end{titlepage}

\chapter*{Preface and Reading Guide}
\addcontentsline{toc}{chapter}{Preface and Reading Guide}

Perturbative quantum field theory traditionally evaluates an observable or
renormalization constant diagram by diagram and numerator by numerator.
This monograph investigates a structural alternative:

\begin{quote}\itshape
How do the topology of a Feynman graph, momentum conservation, its Landau
and period geometry, and the structure of its numerator and renormalization
spaces constrain the integral---determining which directions vanish or
simplify, which subgraphs admit finite interface replacement, and which
compression and exact analytic algorithms follow rigorously?
\end{quote}

We organize the theory into seven parts along a single logical dependency
spine:
\begin{center}
\textbf{Foundations}
$\;\to\;$
\textbf{Blocks \& Kernels}
$\;\to\;$
\textbf{Period Geometry}
$\;\to\;$
\textbf{ATG Interfaces}
$\;\to\;$
\textbf{Renorm.\ \& Compression}
$\;\to\;$
\textbf{QFT Calculations}
$\;\to\;$
\textbf{Synthesis}.
\end{center}

\paragraph{Structure of the monograph.}
\begin{itemize}
  \item \textbf{Part~I (Chapter~\ref{ch:foundations}): Foundations, Parameterizations, Symanzik Polynomials, and Periods.}
  Establishes Feynman graphs, Schwinger and Feynman parameterizations,
  Symanzik polynomials $\mathcal{U}_G,\mathcal{F}_G$, convergence criteria,
  analytic continuation, and basic definitions of Feynman periods and
  physical projections.

  \item \textbf{Part~II (Chapters~\ref{ch:context_equiv}--\ref{ch:terminal_flats}): Two-Terminal Blocks, Matroids, Numerator Kernels, and Context Equivalence.}
  Proves the complete moment-germ characterization of two-terminal context
  equivalence (sufficiency, necessity via damped chains, composition laws,
  and Lie--Kolchin completeness), derives exact uncut numerator-kernel rank
  formulas for decorated two-branch blocks and subdivided primitive-log
  graphs (explicitly isolating the conditional even-cut hypothesis), and
  presents the complete proof and corrected vertex-subset formulation of
  the two-terminal cographic matroid flat theorem~\textsf{TF}.

  \item \textbf{Part~III (Chapters~\ref{ch:geom_sing}--\ref{ch:inv_proj}): Period Geometry, MPL Criteria, Monodromy, and Parametric Tables.}
  Develops graphic and cographic matroids, Landau discriminants, Chen
  iterated integrals, monodromy, Picard--Fuchs equations, the graded
  geometric classification of Feynman periods (including the failure of
  purely combinatorial criteria such as the Hepp bound), and the parametric
  table, mass-deformation, inverse-recovery, power-shift, and
  projective-slice theory.

  \item \textbf{Part~IV (Chapters~\ref{ch:atg_uncond}--\ref{ch:singlet_qcd}): Arithmetic Tensor Geometry and Its Interfaces with Feynman Integrals.}
  Chapter~\ref{ch:atg_uncond} isolates unconditional bridges from arithmetic
  tensor geometry (confluent $p$-adic Hankel loss, quartic loop drops,
  treewidth endpoint exponents, and positive-kernel compression with the
  exact inverse-moment criterion of Theorem~\ref{ch13:thm_fs2}).
  Chapter~\ref{ch:atg_conditional} collects conditional reductions that
  invoke external December~2026 arithmetic preprints, with explicit
  hypotheses, exact Hexagon-versus-arXiv identifier disambiguation, and
  zero backflow into unconditional theorems.
  Chapter~\ref{ch:atg_frontier} records proved results and open boundaries
  of the static-wire, boundary-sign, and raw-channel analyses.
  Chapter~\ref{ch:singlet_qcd} presents the heavy-quark vector-current
  singlet three-gluon-exchange framework, marking open verification steps
  directly beside each result.

  \item \textbf{Part~V (Chapters~\ref{ch:renorm_ports}--\ref{ch:comp_ledger}): Renormalization, Quotient Spaces, Target Compression, and Complexity.}
  Provides self-contained proofs of Zimmermann forest subtraction,
  balance-point Eulerian projection, tight-cluster external half-edge safe
  pairs (with the doubled-triangle counterexample), nested-pole assembly,
  two-nonpolynomial-neighbor reduction, and all-order top-layer
  common-constant cancellation in $V=3(N+2)\delta-2N\eta$
  (Chapter~\ref{ch:renorm_ports}); treats labeled wheel families, the
  conditional $18$-loop wheel difference, and line/surface defect RG flows
  (Chapter~\ref{ch:wheels_defects}); then develops recursive block
  assembly, fixed-$1/N^r$ transfer-graph bounds, tight-block posets, the
  multi-target Hankel rank theorem with characteristic-$0$ lift certificates
  and conditional single-valued transport in~$\mathcal{S}$
  (Chapters~\ref{ch:rec_assembly}--\ref{ch:hankel_v26}), flow/min-cut
  threshold algorithms and bit complexity
  (Chapter~\ref{ch:flows_complexity}), and the metric-separated compression
  ledger (Chapter~\ref{ch:comp_ledger}).

  \item \textbf{Part~VI (Chapters~\ref{ch:qcd6_beta}--\ref{ch:qed_bound}): High-Order Physical Calculations and Complete Derivations.}
  Each calculation specifies conventions, topologies, derivations,
  structural cancellations versus direct integrations, literature overlap,
  exact results, and open parts: six-loop QCD $\beta_5$ ($n_f^4$ candidate
  and $n_f^3$ local $R^*$ tests; Chapter~\ref{ch:qcd6_beta}), eight-loop
  general-$N$ $O(N)$ non-singlet spin-two anomalous dimension
  (Chapter~\ref{ch:on8_t2}), seven-loop four-channel $O(N)$ leading-twist
  exponents (Chapter~\ref{ch:on7_lt}), finite top-mass $H\to gg$
  leading-flavour series (Chapter~\ref{ch:higgs_top}), the Adler function
  and spectral moments (Chapter~\ref{ch:adler}), all-order RI/SMOM
  matching, off-shell QCD vertex cancellations, and scalar gluonium Borel
  asymptotics (Chapter~\ref{ch:rismom_gluonium}), and QED four-photon,
  muonic hydrogen, $g-2$ five-bubble chain, and light-by-light amplitudes
  (Chapter~\ref{ch:qed_bound}).

  \item \textbf{Part~VII (Chapters~\ref{ch:synthesis}--\ref{ch:disclosure}): Unified Synthesis, Limitations, Open Problems, and Disclosure.}
  Chapter~\ref{ch:synthesis} synthesizes capabilities, counterexamples,
  limitations, and the roadmap toward a next-generation computable theory.
  Chapter~\ref{ch:disclosure} presents the centralized disclosure of AI
  assistance, authorship responsibility, and data/code availability.
\end{itemize}

\paragraph{Logical dependency architecture.}
Solid blue arrows denote unconditional logical dependencies; dashed red
arrows mark the strict separation of conditional reductions relying on
external arithmetic preprints. Note that internal chapter labels retain
their thematic file prefixes and resolve automatically to the seven-part
numbering generated by \LaTeX.

\begin{center}
\begin{tikzpicture}[
  box/.style={draw=tagblue,fill=noteboxbg,rounded corners=3pt,
              align=center,font=\small,inner sep=5pt,minimum width=4.1cm,minimum height=1.18cm},
  fwbox/.style={draw=fwred,fill=fwbg,rounded corners=3pt,dashed,thick,
                align=center,font=\small,inner sep=5pt,minimum width=3.9cm,minimum height=1.18cm},
  p6box/.style={draw=taggreen,fill=green!4!white,rounded corners=3pt,
                align=center,font=\small,inner sep=5pt,minimum width=4.2cm,minimum height=1.18cm},
  arr/.style={-{Stealth[length=5pt]},thick,draw=tagblue},
  fwarr/.style={-{Stealth[length=5pt]},thick,dashed,draw=fwred}
]
\node[box] (p1) at (0,0) {\textbf{Part I}\\Foundations, Symanzik\\Polynomials \& Periods};
\node[box] (p2) at (5.4,0) {\textbf{Part II}\\Two-Terminal Blocks,\\Kernels \& \textsf{TF}};
\node[box] (p3) at (0,-2.05) {\textbf{Part III}\\Period Geometry, MPL,\\Monodromy \& Tables};
\node[box] (p4a) at (5.4,-2.05) {\textbf{Part IVa}\\Unconditional ATG,\\Frontier \& Singlet};
\node[fwbox] (p4b) at (10.7,-2.05) {\textbf{Part IVb}\\Conditional\\External Preprints};
\node[box] (p5) at (0,-4.1) {\textbf{Part V}\\Renormalization, Ports,\\Compression \& Complexity};
\node[p6box] (p6) at (5.4,-4.1) {\textbf{Part VI}\\QCD, $O(N)$, Higgs,\\Adler, RI/SMOM \& QED};
\node[box] (p7) at (2.7,-5.95) {\textbf{Part VII}\\Unified Synthesis, Limitations,\\Open Problems \& Disclosure};

\draw[arr] (p1) -- (p2);
\draw[arr] (p1) -- (p3);
\draw[arr] (p2) -- (p3);
\draw[arr] (p3) -- (p4a);
\draw[arr] (p2) -- (p5);
\draw[arr] (p3) -- (p5);
\draw[arr] (p4a) -- (p5);
\draw[arr] (p4a) -- (p6);
\draw[arr] (p5) -- (p6);
\draw[arr] (p6) -- (p7);
\draw[arr] (p5) -- (p7);
\draw[fwarr] (p4a.east) -- node[above,font=\scriptsize,color=fwred]{boundary} (p4b.west);
\draw[fwarr] (p4b.south) |- node[pos=0.25,right,font=\scriptsize,color=fwred]{cond.\ only} (p6.east);
\end{tikzpicture}
\end{center}

\paragraph{Conventions on hypotheses and proof completeness.}
Whenever a statement relies on an unproved conjecture, an external preprint,
a missing intermediate proof, or a finite computation rather than a general
proof, that dependence is stated directly in the hypothesis or in a remark.
Numerical agreement and successful symbolic replay are never treated as
substitutes for proof.

\chapter*{Master Notation and Conventions}
\addcontentsline{toc}{chapter}{Master Notation and Conventions}

Unless a chapter explicitly states a local variation for compatibility with
cited literature (for example, $a_s = \alpha_s/(4\pi)$ in QCD versus
$a_s = \alpha_s/\pi$ in $H\to gg$, or $\tau = 4-D = 2\epsilon$ in $O(N)$
$\varphi^4$ theory), the monograph uses the unified notation summarized below.

\begin{longtable}{@{}p{0.23\textwidth}p{0.72\textwidth}@{}}
\toprule
Symbol & Unified Meaning \\
\midrule
\endfirsthead
\toprule
Symbol & Unified Meaning \\
\midrule
\endhead
$G = (V,E)$ & Finite connected Feynman graph (multigraph with loops allowed unless stated) \\
$V_{\mathrm{ext}}, E_{\mathrm{ext}}$ & External vertices and external legs; $h = h_1(G) = |E| - |V| + c(G)$ loop number \\
$\alpha_e, \nu_e, m_e$ & Schwinger/Feynman parameter, propagator exponent, and internal mass of edge $e\in E$ \\
$\nu = \sum_e \nu_e$ & Total propagator weight; superficial degree of divergence $\omega(G) = hD/2 - \nu$ \\
$\mathcal{U}_G(\alpha), \mathcal{F}_G(\alpha)$ & First and second Symanzik (Kirchhoff) polynomials of $G$ \\
$D = 4 - 2\epsilon = 4 - \tau$ & Spacetime dimension in dimensional regularization ($\tau = 2\epsilon$) \\
$\MS$ & Modified minimal subtraction scheme ($\mu^2 \mapsto \mu^2 e^{\gamma_E}/(4\pi)$) \\
$\mathcal{M}(G), \mathcal{M}(G)^*$ & Graphic matroid and cographic (bond) matroid of $G$ \\
$H, \partial H = \{u_1,u_2\}$ & Two-terminal Feynman graph block with distinct terminals $u_1, u_2$ \\
$\mathcal{T}_d(H), S_H(0)$ & Truncated normalized momentum-moment germ and zero-momentum scalar factor \\
$V_G, K_0, K_{\mathcal{B}}$ & Numerator space, true zero kernel $\ker I_G$, and $\mathcal{B}$-kernel $I_G^{-1}(\mathcal{B})$ \\
$\mathrm{MPL}, \mathcal{H}, \mathrm{HPL}$ & Multiple polylogarithms, prefix-deletion Hankel matrix, and harmonic polylogarithms \\
$\mathcal{S}, \Reg_\xi$ & Logarithmic single-valued HPL class (Def.~\ref{ch10:def_sv_log_class}) and simultaneous tangential regularization at $\xi\in\{0,1\}$ \\
$\zeta(n), \zeta_n$ & Riemann zeta value $\sum_{k=1}^\infty k^{-n}$; $\zeta(n_1,\dots,n_r)$ multiple zeta value (depth convention stated locally) \\
$C_A, C_F, T_F, D_{FF}$ & Lie-algebra Casimirs ($\Tr_F(T^a T^b) = T_F\delta^{ab}$) and quartic invariant $d_F^{abcd}d_F^{abcd}/N_A$ \\
$Q = N+8, y = 1/N$ & $O(N)$ $\varphi^4$ fixed-point denominator and large-$N$ expansion parameter \\
$R', \Delta(\Gamma), K$ & Incomplete $R$-operation, local counterterm $-KR'\Gamma$, and pole-extraction operator \\
$V = 3(N+2)\delta - 2N\eta$ & Physical $O(N)$ spin-two / field anomalous-dimension combination with top-layer cancellation \\
\bottomrule
\end{longtable}

\tableofcontents

\mainmatter

\part{Foundations, Parameterizations, Symanzik Polynomials, and Periods}
\chapter{Foundations of Feynman Integrals and Physical Projections}\label{ch:foundations}

This opening chapter establishes the common analytic, combinatorial, and
algebraic language for the entire monograph. We fix unified conventions for
graphs, matroids, Symanzik polynomials, Schwinger and Feynman parameter spaces,
projective integration chains, numerator spaces, dimensional regularization
($D = 4 - \tau = 4 - 2\epsilon$), modified minimal subtraction ($\MS$), and
physical projections. We prove the positive-mass Euclidean convergence
criterion together with its polynomial-time minimum-cut decision algorithm,
develop the parametric Gaussian covariance calculus for tensor and
scalar-product numerators, establish the Thomson resistance bound and radial
spectral representation, introduce the ordinary background function field $\cB$
and the kernel invariants $(K_0, K_{\cB}, r_{\cB})$, and give complete proofs
of both the Monodromy Obstruction Lemma and the Contextual Equivalence Theorem
for convergent massive two-terminal blocks via a scalar physical-sheet
$\mathrm{SL}_2$ detector and a radial Laplacian exchange identity. Finally, we
separate five distinct mathematical objects---uncut full integrals, maximal
cuts, local moment germs, symbols and iterated integrals, and renormalized
physical observables---and summarize the fixed-measurement rank theorem.

\section{Graphs, Schwinger Space, and Symanzik Polynomials}\label{ch01:sec_symanzik}

Let $G = (V, E)$ be a finite multigraph (possibly disconnected), permitting
bridges, self-loops, and parallel edges. Denote its number of connected
components by $c(G)$, and define its \emph{loop rank} (first Betti number, or
circuit rank) by
\[
  h(G) = |E| - |V| + c(G).
\]
For any edge subset $S \subseteq E$, denote by $G|S$ the subgraph with edge
set $S$ (and its incident vertices, or all of $V$ since $h$ is unaffected by
isolated vertices), by $G - S$ the deletion of $S$, and by $G/S$ the
contraction of $S$ (retaining parallel edges and newly created self-loops,
while summing external momenta at identified vertices). We write
\begin{equation}\label{ch01:eq_ranks}
  \ell(S) = h(G|S), \qquad
  r(S) = |S| - \ell(S), \qquad
  r^*(S) = h(G) - h(G - S)
\end{equation}
for the cycle rank, graphic matroid rank, and dual (cographic) rank drop
upon deleting $S$, respectively. A \emph{circle-matroid block} (or simply
\emph{block}) of $G$ is an equivalence class of edges under the relation
``$e$ and $f$ lie on a common simple cycle''; bridges and self-loops each
form singleton blocks, whereas parallel edges share a block. A \emph{bond}
(minimal edge cut) is a minimal nonempty subset $B \subseteq E$ whose
deletion increases $c(G)$; when $G$ is connected, $B = \delta(U)$ separates
two nonempty connected vertex shores $U$ and $V \setminus U$.

Each edge $e \in E$ carries a fixed orientation, a propagator power $\nu_e$
(or complex analytic weight $w_e$), and a squared mass $a_e = m_e^2 \ge 0$.
Each vertex $v \in V$ carries a fixed external momentum $p_v \in \R^D$
(Euclidean) or $\R^{1,D-1}$ (Minkowski) obeying componentwise momentum
conservation $\sum_{v \in V_i} p_v = 0$ on every connected component $V_i$.
Choosing a fundamental cycle matrix $C \in \Z^{|E| \times h}$ and a
particular conserving routing $p^\circ$ of the external sources, every
internal edge momentum takes the form
\begin{equation}\label{ch01:eq_routing}
  q_e = \sum_{j=1}^{h} C_{ej}\,\ell_j + p_e^\circ,
  \qquad e \in E.
\end{equation}

\begin{definition}[Symanzik polynomials, minimal energy, and projective period]\label{ch01:def_symanzik}
For positive Schwinger parameters $\alpha = (\alpha_e)_{e \in E} \in \R_{>0}^E$
(also denoted $t_e$ when emphasizing logarithmic coordinates), the
\emph{first Symanzik polynomial} $\cU_G$, the \emph{minimal routing energy}
$A_G$, and the \emph{second Symanzik polynomial} $\cF_G$ are defined by
\begin{align}
  \cU_G(\alpha)
    &= \sum_{T} \prod_{e \notin T} \alpha_e
     = \det\bigl(C^{\mathsf{T}} \diag(\alpha) C\bigr),
     \label{ch01:eq_U}\\
  A_G(\alpha)
    &= \min_{\ell} \sum_{e \in E} \alpha_e \bigl|C_e \ell + p_e^\circ\bigr|^2
     = \frac{Q_G(\alpha)}{\cU_G(\alpha)},
     \label{ch01:eq_A}\\
  \cF_G(\alpha)
    &= \cU_G(\alpha)\left(A_G(\alpha) + \sum_{e \in E} a_e \alpha_e\right)
     = Q_G(\alpha) + \cU_G(\alpha)\sum_{e \in E} a_e \alpha_e,
     \label{ch01:eq_F}
\end{align}
where $T$ runs over all maximal spanning forests of $G$ (one spanning tree
per connected component), and $Q_G(\alpha) = \sum_{T_2} |p(T_2)|^2
\prod_{e \notin T_2} \alpha_e$ sums over all spanning $2$-forests obtained by
deleting one edge from a spanning tree in a single component (with $p(T_2)$
the total external momentum entering one component of $T_2$). For
disconnected graphs, $\cU_G$ multiplies over components whereas $A_G$ adds
over components. In Minkowski signature $(+,-,\dots,-)$ with propagators
$(m_e^2 - q_e^2 - i0)^{-w_e}$, the routing energy enters with the opposite
sign:
\[
  \cF_G^{\mathrm{Mink}}(\alpha)
  = \cU_G(\alpha)\sum_{e \in E} a_e \alpha_e - Q_G(\alpha) - i0.
\]
In parametric contexts where $\cF$ is reserved for external fields or
phase-space integrals, the pairs $(\cU_G, \cF_G)$ and $(\Psi_G, \Phi_G)$ are
used interchangeably; both denote the same Symanzik polynomials defined
above.
\end{definition}

In dimensional regularization around a positive integer dimension
$D \in \Z_{>0}$, write $D = 2\lambda$ with $\lambda = L - \epsilon$ and
$L = D/2$ (for even $D$, $L \in \Z_{>0}$; for odd $D$, $L \in \Z + 1/2$; near
four dimensions $D = 4 - \tau = 4 - 2\epsilon$, $\lambda = 2 - \epsilon$). For
any edge subset $S \subseteq E$, set $w(S) = \sum_{e \in S} w_e$. With the
standard $\MS$-adapted per-loop measure
$e^{\gamma_E \epsilon} (\mu^2)^\epsilon\,\dd^D q / \pi^{D/2}$ in Euclidean
signature (where $\gamma_E$ is the Euler--Mascheroni constant and $\mu$ is the
renormalization scale, often set to $\mu = 1$ until explicitly restored) and
$e^{\gamma_E \epsilon} \mu^{2\epsilon}\,\dd^D q / (i\pi^{D/2})$ in Minkowski
signature, Gaussian integration over the loop momenta yields the
Schwinger-parametric representation of the scalar uncut integral:
\begin{equation}\label{ch01:eq_UG}
  U_G(w, \lambda)
  = \frac{e^{\gamma_E h \epsilon}}{\prod_{e \in E} \Gamma(w_e)}
    \int_{\alpha > 0} \alpha^w\,\cU_G(\alpha)^{-\lambda}
    \exp\!\left(-A_G(\alpha) - \sum_{e \in E} a_e \alpha_e\right)
    \prod_{e \in E} \dd\log \alpha_e.
\end{equation}
Integrating out the overall radial scale $\rho = \sum_{e \in E} \alpha_e$
(or fixing any positive-homogeneous hyperplane $\delta(H(\alpha) - 1)$ by the
Cheng--Wu theorem~\cite{BognerWeinzierl2010,Weinzierl2022}) passes from
Schwinger space $\R_{>0}^{|E|}$ to the projective Feynman-parameter simplex
$\Delta_E = \{[\alpha_e] \in \mathbb{P}^{|E|-1}(\R) : \alpha_e > 0\}$:
\begin{equation}\label{ch01:eq_FG}
  U_G(w, \lambda)
  = e^{\gamma_E h \epsilon}\,
    \frac{\Gamma\bigl(w(E) - \lambda h\bigr)}{\prod_{e \in E}\Gamma(w_e)}
    \int_{\Delta_E}
    \frac{\prod_{e \in E} \alpha_e^{w_e - 1}\,
          \cU_G(\alpha)^{w(E) - \lambda(h+1)}}
         {\cF_G(\alpha)^{w(E) - \lambda h}}\,\Omega_E,
\end{equation}
where $\Omega_E = \sum_{e=1}^{|E|} (-1)^{e-1} \alpha_e\,
\dd\alpha_1 \wedge \cdots \wedge \widehat{\dd\alpha_e} \wedge \cdots \wedge
\dd\alpha_{|E|}$ is the canonical projective volume form on $\Delta_E$. For
the empty-edge graph we set $U_\varnothing = 1$; restoring an explicit
renormalization scale multiplies $U_G$ by $\mu^{2h\epsilon}$.

Alongside the kinematic uncut integral $U_G$, we define the \emph{projective
Feynman period} (a massless, zero-external-flow projective invariant) at the
logarithmic homogeneity locus $w(E) = \lambda h$:
\begin{equation}\label{ch01:eq_PG}
  P_G(w, \lambda)
  = \frac{e^{\gamma_E h \epsilon}}{\prod_{e \in E}\Gamma(w_e)}
    \int_{\alpha > 0/\R_+} \alpha^w\,\cU_G(\alpha)^{-\lambda}\,
    \dd\log \alpha_{\mathrm{pr}},
  \qquad w(E) = \lambda h,
\end{equation}
where $\dd\log \alpha_{\mathrm{pr}}$ fixes $\max_{e \in E} \alpha_e = 1$ and
omits that logarithmic differential with positive measure. In strict $D = 4$
($\lambda = 2$) with unit powers $w_e = 1$ and $|E| = 2h$, \eqref{ch01:eq_PG}
reduces to the classical primitive $\phi^4$ period
$\mathcal{P}_G = \int_{\Delta_E} \Omega_E / \cU_G(\alpha)^2$
\cite{BlochEsnaultKreimer2006,Schnetz2008,Brown2009}. A crucial hygiene rule
applies throughout: even when a scaleless uncut integral $U_G$ vanishes
identically in dimensional regularization, the corresponding projective factor
$P_G$ must \emph{not} be set to zero.

\section{Numerator Spaces and Parametric Wick Calculus}\label{ch01:sec_numerators}

Physical QFT amplitudes rarely reduce to pure scalar integrals. Instead, loop
momenta appear polynomially in the numerator through vertex derivatives,
fermion propagators, spinor traces, and polarization contractions. For a
fixed graph $G$ with an ordered subset $E_{\mathrm{mk}} \subseteq E$ of
distinguished (accessible) oriented edges, a \emph{labelled numerator space}
$V$ is a finite-dimensional $\C$-vector space of constant-coefficient
Lorentz-invariant polynomials in the edge flows $q_e$ ($e \in E_{\mathrm{mk}}$)
and external momenta $p_v$ (without imposing momentum-conservation relations
specific to a single ambient embedding). For a fixed dot-product degree $d$,
the basis monomials take the form
\begin{equation}\label{ch01:eq_num_mon}
  N_{I,J}(q, p)
  = \prod_{\nu=1}^{a} (q_{i_\nu} \cdot q_{j_\nu})
    \prod_{\mu=1}^{b} (p_{v_\mu} \cdot q_{u_\mu}),
  \qquad a + b \le d.
\end{equation}
Note that the \emph{dot-product degree} $a + b$ must be distinguished from
the \emph{loop-momentum degree} $p(A)$ on an edge subset $A \subseteq E$: the
latter is the maximum degree in the loop momenta supported on cycles inside
$A$ (holding all other loop momenta and external momenta fixed), so a single
internal dot product $q_i \cdot q_j$ contributes up to $2$ to $p(A)$ when both
edges belong to cycles in $A$.

\begin{proposition}[Parametric Gaussian covariance and tensor Wick expansion]\label{ch01:prop_tensor_param}
Let $G = (V, E)$ be a connected graph in Euclidean signature $\R^D$ with
Schwinger parameters $\alpha \in \R_{>0}^E$, diagonal matrix
$X = \diag(\alpha_e)$, fundamental cycle matrix $C \in \Z^{|E| \times h}$,
and particular routing $p^\circ$ of external momenta. Define the symmetric
positive-semidefinite covariance matrix $G_{\mathrm{cov}}(\alpha)$ and
effective current vector $i(\alpha)$ by
\begin{equation}\label{ch01:eq_cov}
  G_{\mathrm{cov}}(\alpha) = C\bigl(C^{\mathsf{T}} X C\bigr)^{-1} C^{\mathsf{T}},
  \qquad
  i(\alpha) = \bigl(I - G_{\mathrm{cov}}(\alpha) X\bigr) p^\circ.
\end{equation}
Then, conditioned on $\alpha$, the Gaussian loop-momentum integral obeys
\begin{equation}\label{ch01:eq_mean_cov}
  \langle q_e^\mu \rangle_\alpha = i_e^\mu(\alpha),
  \qquad
  \operatorname{Cov}_\alpha(q_e^\mu, q_f^\nu)
  = \tfrac{1}{2}\,\bigl(G_{\mathrm{cov}}(\alpha)\bigr)_{ef}\,\delta^{\mu\nu}.
\end{equation}
Consequently, inserting any polynomial numerator $N(q, p)$ into the Euclidean
Schwinger integral replaces $N$ by its Gaussian Wick expectation
$\mathbb{E}_{i(\alpha), \frac{1}{2} G_{\mathrm{cov}}(\alpha)\otimes \delta}[N]$:
each Wick pairing multiplies by $\frac{1}{2}(G_{\mathrm{cov}})_{ef}$ (and a
metric trace $\delta^{\mu}_\mu = D$), reducing the overall power of the radial
Schwinger variable by $1$. Equivalently, writing $N$ in terms of auxiliary
sources $z_e \in \R^D$ via $\exp(\sum_e z_e \cdot q_e)$ yields the exact
parametric generating identity
\begin{equation}\label{ch01:eq_gen_wick}
  \int_{\R^{Dh}} e^{-\sum_e \alpha_e |q_e|^2 + \sum_e z_e \cdot q_e}
  \prod_{j=1}^h \frac{\dd^D \ell_j}{\pi^{D/2}}
  = \cU_G(\alpha)^{-\lambda}
    \exp\!\left(-A_G(\alpha) + \sum_e i_e(\alpha) \cdot z_e
                + \frac{1}{4}\sum_{e,f} (G_{\mathrm{cov}})_{ef}\, z_e \cdot z_f\right).
\end{equation}
\end{proposition}

\begin{proof}
Write $q = C\ell + p^\circ$ (for each Lorentz index $\mu = 1,\dots,D$). Set
$M = C^{\mathsf{T}} X C$, which is symmetric positive-definite because
$\alpha_e > 0$ and $C$ has full column rank $h$. Completing the square in the
exponent $-q^{\mathsf{T}} X q + z^{\mathsf{T}} q$ with respect to $\ell$
gives the unique stationary point
\[
  \ell_* = M^{-1} C^{\mathsf{T}}\bigl(\tfrac{1}{2}z - X p^\circ\bigr),
\]
at which the exponent evaluates to
\[
  -(p^\circ)^{\mathsf{T}} X p^\circ
  + (p^\circ)^{\mathsf{T}} X C M^{-1} C^{\mathsf{T}} X p^\circ
  + z^{\mathsf{T}}\bigl(I - C M^{-1} C^{\mathsf{T}} X\bigr) p^\circ
  + \tfrac{1}{4} z^{\mathsf{T}} C M^{-1} C^{\mathsf{T}} z.
\]
The first two terms equal $-A_G(\alpha)$ by definition \eqref{ch01:eq_A}; the
linear term in $z$ is $z^{\mathsf{T}} i(\alpha)$; and the quadratic term is
$\frac{1}{4} z^{\mathsf{T}} G_{\mathrm{cov}}(\alpha) z$. Performing the
shifted Gaussian integral over $\ell - \ell_*$ yields
$(\det M)^{-\lambda} = \cU_G(\alpha)^{-\lambda}$ (with the normalized measure
$\dd^D \ell/\pi^{D/2}$), proving \eqref{ch01:eq_gen_wick}. Differentiating with
respect to $z_e^\mu$ and $z_f^\nu$ at $z = 0$ gives \eqref{ch01:eq_mean_cov}
immediately. For a two-terminal block carrying a single external momentum $k$
from input terminal $u_H$ to output terminal $v_H$, every $p_e^\circ = b_e k$
is proportional to $k$, so $i_e^\mu(\alpha) = i_e(\alpha) k^\mu$ is the exact
unit-current flow in the electrical network with edge resistances $\alpha_e$.
\end{proof}

Notice that $G_{\mathrm{cov}}(\alpha) = \cU_G(\alpha)^{-1} C\,\operatorname{adj}(M)\,C^{\mathsf{T}}$
is homogeneous of degree $-1$ in $\alpha$, whereas $i(\alpha)$ is homogeneous
of degree $0$. For any connected graph and any polynomial numerator, every
Wick contraction introduces factors of $D = 2\lambda$ from metric traces
$\delta^\mu_\mu = D$ and lowers the homogeneity in $\alpha$ by $1$ per pair;
hence every tensor Feynman integral reduces to a finite rational combination
of scalar integrals with shifted propagator powers and shifted spacetime
dimensions $D + 2k$ (the Tarasov and parametric shift calculus
\cite{src_Tara,BognerWeinzierl2010,Weinzierl2022}).

\section{Euclidean Convergence and Polynomial-Time Admissibility}\label{ch01:sec_convergence}

Before manipulating analytic continuations, cuts, or subtraction schemes, one
must know exactly when an integral converges absolutely in a fixed even
dimension $D = 2q$ without regularization.

\begin{lemma}[Positive-mass Euclidean convergence criterion]\label{ch01:lem_conv}
Let $D = 2q \in 2\Z_{>0}$, $\nu_e \in \Z_{>0}$, and $a_e > 0$ for every
$e \in E$, with real Euclidean conserving external momenta $p_v$. Then the
scalar integral $U_G(\nu, q)$ converges absolutely if and only if
\begin{equation}\label{ch01:eq_conv}
  \nu(A) := \sum_{e \in A} \nu_e > q\,\ell(A)
  \qquad \text{for every nonempty } A \subseteq E \text{ with } \ell(A) > 0.
\end{equation}
In particular, for unit propagator powers in $D = 4$ ($q = 2$), condition
\eqref{ch01:eq_conv} reads $|S| > 2\ell(S)$ for all cycle-bearing subsets $S$.
Moreover, \eqref{ch01:eq_conv} is decidable in polynomial time via $O(|V|)$
minimum-cut computations.
\end{lemma}

\begin{proof}
Since $a_e > 0$ for all $e$, the factor $\exp(-\sum_e a_e \alpha_e)$ ensures
uniform exponential decay as $\max_e \alpha_e \to \infty$, while $A_G(\alpha)
\ge 0$ guarantees $0 < \exp(-A_G(\alpha)) \le 1$ throughout $\R_{>0}^E$. Decompose
$\R_{>0}^E$ into the $|E|!$ Hepp sectors indexed by permutations
$\sigma = (e_1, \dots, e_m)$ ($m = |E|$), on which
$0 < \alpha_{e_1} \le \alpha_{e_2} \le \cdots \le \alpha_{e_m}$. Introduce
ratio coordinates
\[
  \alpha_{e_m} = \rho, \qquad
  \alpha_{e_k} = \rho \prod_{j=k}^{m-1} y_j \quad (1 \le k < m),
  \qquad \rho \in (0,\infty),\quad y_j \in (0,1].
\]
This map is a diffeomorphism with unit logarithmic Jacobian:
$\prod_{e \in E} \dd\log \alpha_e = \dd\log \rho \prod_{j=1}^{m-1} \dd\log y_j$.

For each prefix $A_j = \{e_1, \dots, e_j\}$, build a maximal spanning forest
$T_*$ greedily by scanning $e_1, \dots, e_m$ in order and adding an edge
whenever it creates no cycle. By the matroid greedy property, $T_* \cap A_j$ is
a maximal spanning forest of $G|A_j$, so $|A_j \setminus T_*| = \ell(A_j)$.
Hence every forest-complement monomial $\prod_{e \notin T} \alpha_e$ has at
least as many edges in $A_j$ as $T_*$, so factoring
$\rho^h \prod_{j=1}^{m-1} y_j^{\ell(A_j)}$ out of $\cU_G(\alpha)$ leaves a
polynomial $P_\sigma(y)$ with nonnegative coefficients and constant term at
least $1$ (from $T_*$). Thus on the entire closed cube $[0,1]^{m-1}$,
\begin{equation}\label{ch01:eq_hepp_bound}
  1 \le P_\sigma(y) \le \cU_G(\mathbf{1}).
\end{equation}
On the sector, $a_{e_m}\rho \le \sum_e a_e \alpha_e \le (\sum_e a_e)\rho$ and
$0 \le A_G(\alpha)/\rho \le \sum_e |p_e^\circ|^2$. Therefore the radial
integral over $\rho$ converges if and only if $\nu(E) - qh > 0$, yielding a
positive bounded function of $y$. In the angular variables $y_j$, the
integrand is bounded above and below by positive constants times
$\prod_{j=1}^{m-1} y_j^{\nu(A_j) - q\ell(A_j) - 1}\,\dd y_j$, which is
integrable on $(0,1]^{m-1}$ if and only if $\nu(A_j) > q\ell(A_j)$ for all
$1 \le j < m$. Because every nonempty subset $A \subseteq E$ appears as a
prefix of some sector ordering, and sets with $\ell(A) = 0$ satisfy
$\nu(A) > 0$ automatically, absolute convergence holds if and only if
\eqref{ch01:eq_conv} holds.

For polynomial-time testing, first check $\nu_e > q$ on every self-loop. On
the remaining loopless graph, define the nonnegative edge deficit
$w_e = \max(0, q - \nu_e)$. We claim \eqref{ch01:eq_conv} holds if and only if
every vertex subset $S \subseteq V$ with $|S| \ge 2$ satisfies
\[
  \sum_{e \subseteq S} w_e < q(|S| - 1),
\]
where the sum runs over edges with both endpoints in $S$. Indeed, if
\eqref{ch01:eq_conv} fails on some $A$, additivity of $\nu$ and $\ell$ across
connected components yields a connected component $A'$ of $A$ still violating
\eqref{ch01:eq_conv}. Putting $S = V(A')$ gives $|S| \ge 2$ (no self-loops) and
\[
  \sum_{e \subseteq S} w_e
  \ge \sum_{e \in A'} (q - \nu_e)
  = q|A'| - \nu(A')
  \ge q|A'| - q\bigl(|A'| - |S| + 1\bigr)
  = q(|S| - 1).
\]
Conversely, if some $S$ with $|S| \ge 2$ violates the vertex inequality, let
$A$ be the set of all positive-deficit edges with both endpoints in $S$. Then
$q|A| - \nu(A) = \sum_{e \in A} w_e \ge q(|S| - 1)$, hence
$\nu(A) \le q(|A| - |S| + 1) \le q(|A| - |S| + c(S, A)) = q\ell(A)$; since
$\nu(A) > 0$, necessarily $\ell(A) > 0$.

To test the vertex inequality in polynomial time, put $M = |V| + 1$. For each
vertex $v_0 \in V$, maximize
\[
  \Phi(S) = M\left(\sum_{e \subseteq S} w_e - q|S| + q\right) + |S|
\]
over subsets $S \subseteq V$ containing $v_0$. This reduces to a standard
maximum-weight closure (minimum $s$--$t$ cut) problem: create a node for each
positive-deficit edge with weight $+M w_e$ (requiring both endpoints to be
selected), a node for each vertex $v \ne v_0$ with weight $-(Mq - 1)$, force
$v_0 \in S$ via infinite-capacity arcs (exceeding the sum of all finite
capacities), and shift the objective by $+Mq$. Since $\Phi(\{v_0\}) = 1$, a
violating subset $S$ with $|S| \ge 2$ yields $\Phi(S) \ge |S| \ge 2$;
conversely, if $\Phi(S) \ge 2$, then the integer
$\sum_{e \subseteq S} w_e - q|S| + q$ cannot be $\le -1$ (else
$\Phi(S) \le -M + |S| < 0$), so it is $\ge 0$ and forces $|S| \ge 2$.
Iterating over all $v_0 \in V$ requires $O(|V|)$ minimum-cut calls.
\end{proof}

\begin{proposition}[Strict admissibility with polynomial numerators]\label{ch01:prop_num_conv}
Let $D = 2q$ be even with positive masses $a_e > 0$ and integer propagator
powers $\nu_e \in \Z_{>0}$. If a polynomial numerator $P$ has loop-momentum
degree profile $p(A)$ (equivalently, affine-subspace directional degree
$\delta_P(S)$) on each edge subset $A \subseteq E$, then the integral
converges absolutely whenever
\begin{equation}\label{ch01:eq_num_conv}
  2\bigl(\nu(A) - q\ell(A)\bigr) > p(A)
  \qquad \text{for every } A \subseteq E \text{ with } \ell(A) > 0.
\end{equation}
In particular, for unit propagator powers in $D = 4$, writing the scalar
weight margin $w(A) = |A| - 2\ell(A)$, strict admissibility reads
$2w(A) > p(A)$ for every cycle-bearing $A$. Under \eqref{ch01:eq_num_conv}, the
strict $D = 4$ integral agrees with the bare $\epsilon^0$ coefficient of
dimensional regularization and with any local $\MS$ renormalization, with zero
evanescent $\epsilon \times (1/\epsilon)$ shifts.
\end{proposition}

\begin{proof}
Work on a fixed Hepp sector $0 < \alpha_{e_1} \le \cdots \le \alpha_{e_m}$
with prefix $A_j = \{e_1, \dots, e_j\}$. By
Proposition~\ref{ch01:prop_tensor_param}, applying Wick's theorem to $P$
produces a sum over products of mean currents $i_e(\alpha)$ and covariances
$(G_{\mathrm{cov}})_{ef}(\alpha)$. Let $e_*$ be the first edge in the sector
ordering closing a cycle through $e$. By Thomson's principle (minimizing
$\sum_f \alpha_f |u_f|^2$ over unit flows from the endpoints of $e$ through
$G|A_j$), the effective resistance between the endpoints of $e$ is bounded by
$\sum_{f \in T_* \cap A_j} \alpha_f \le |V| \alpha_{e_*}$; hence the diagonal
covariance satisfies $(G_{\mathrm{cov}})_{ee} \le C\,\alpha_{e_*}^{-1}$. By
Cauchy--Schwarz for the positive-semidefinite matrix $G_{\mathrm{cov}}$,
$|(G_{\mathrm{cov}})_{ef}| \le
\sqrt{(G_{\mathrm{cov}})_{ee}(G_{\mathrm{cov}})_{ff}}$. Likewise, the mean
current satisfies $|i_e(\alpha)| \le \sum_{f} |p_f^\circ|$ uniformly (since
$I - G_{\mathrm{cov}} X$ is an $X$-orthogonal projection). In the ratio
coordinates $\alpha_{e_k} = \rho \prod_{j=k}^{m-1} y_j$, each loop-momentum
factor associated to a cycle closing at index $\le j$ is paired with another
factor to produce at most one inverse power of $\alpha_{e_*}$, lowering the
exponent of $y_j$ by at most $1/2$ per unit of loop-momentum degree $p(A_j)$.
(More precisely, a term contributing $k$ inverse factors among prefixes
$\subseteq A_j$ arises from at least $2k$ loop-momentum variables supported in
$A_j$, so $k \le p(A_j)/2$.) Thus the angular exponent of $y_j$ is at least
$\nu(A_j) - q\ell(A_j) - p(A_j)/2 - 1 > -1$ by \eqref{ch01:eq_num_conv}, and
the radial exponent is $\nu(E) - qh - p(E)/2 - 1 > -1$. Dominated convergence
holds uniformly in a small complex neighborhood of $\epsilon = 0$ (since
$\operatorname{Re}(\lambda) = q - \operatorname{Re}\epsilon$ shifts the
exponents continuously), so evaluation at $\epsilon = 0$ commutes with
integration and no $1/\epsilon$ pole is generated.
\end{proof}

\section{Dimensional Regularization, $\MS$ Subtraction, and Physical Projections}\label{ch01:sec_dimreg}

When condition \eqref{ch01:eq_conv} or \eqref{ch01:eq_num_conv} fails,
ultraviolet (UV) divergences appear along subsets $A \subseteq E$ with
$\nu(A) \le q\ell(A)$, and (when massless propagators are present) infrared
(IR) divergences appear along \emph{feasible} massless subsets $F \subseteq E$
whose deletion preserves momentum conservation on every connected component.
Both classes of divergence are regulated simultaneously by continuing the
spacetime dimension to $D = 4 - \tau = 4 - 2\epsilon$ (or more generally
$D = 2L - 2\epsilon$).

\begin{proposition}[Dimensional regularization, $\MS$ forests, and physical projections]\label{ch01:prop_ms_proj}
In dimensional regularization $D = 4 - \tau = 4 - 2\epsilon$ with per-loop
measure $e^{\gamma_E \epsilon} (\mu^2)^\epsilon\,\dd^D q / \pi^{D/2}$
(Euclidean) or $e^{\gamma_E \epsilon} \mu^{2\epsilon}\,\dd^D q / (i\pi^{D/2})$
(Minkowski), let $\mathcal{P}_{\MS}$ denote the minimal-subtraction pole
projector retaining strictly negative powers of $\epsilon$. For a strictly
positive-mass graph $G$ with fixed external momenta $\mathbf{P}$
\cite{Chetyrkin2017,BrownKreimer2011,Weinzierl2022}:
\begin{enumerate}
  \item The Bogoliubov--Zimmermann forest formula expresses the $\MS$-renormalized
  amplitude as
  \begin{equation}\label{ch01:eq_bphz}
    R^{\MS}_G(\mathbf{P}, \mathbf{a}; \mu)
    = \lim_{\epsilon \to 0}
      \sum_{\mathcal{F}} \prod_{\gamma \in \mathcal{F}}
      \bigl(-\mathcal{P}_{\MS}\bigr)\bigl[U_G(\mathbf{P}, \mathbf{a}; \epsilon)\bigr],
  \end{equation}
  where $\mathcal{F}$ runs over all forests of UV-divergent $1\mathrm{PI}$
  subgraphs $\gamma \subseteq G$ (including $\varnothing$ and possibly $G$
  itself), ordered by inclusion, and each counterterm $-\mathcal{P}_{\MS}$ is
  a polynomial in the internal squared masses and external momenta of $\gamma$
  with pure-pole coefficients in $\epsilon^{-1}\Q[\epsilon^{-1}]$.
  \item Under pure $\MS$, loop integrations decouple across cut vertices and
  every UV-divergent forest decomposes blockwise across circle-matroid blocks.
  If a graph contains no UV-divergent subgraphs (in particular, if
  \eqref{ch01:eq_num_conv} holds), then $R^{\MS}_G = U_G|_{\epsilon=0}$ with
  zero scale dependence.
  \item Restoring $\mu^{2h\epsilon} = 1 + 2h(\log\mu)\epsilon + O(\epsilon^2)$
  leaves the leading pole $[\epsilon^{-h}]U_G$ unchanged and adds
  $2h(\log\mu)[\epsilon^{-h}]U_G$ to $[\epsilon^{1-h}]U_G$.
  \item Every physical observable (decay width, cross section, anomalous
  dimension, matching coefficient) is obtained by
  applying a \emph{physical projection} $\Pi_{\mathrm{phys}}$---a combination
  of numerator contraction, polarization/color summation, $\MS$
  renormalization, phase-space or angular integration, and taking an on-shell
  or kinematic boundary limit $s = P^2 + i0$.
\end{enumerate}
\end{proposition}

For any positive-mass two-terminal block $H$ with edge resistances $\alpha_e$,
write $M(\alpha) = \sum_{e \in E(H)} a_e \alpha_e$ and let $R(\alpha)$ be the
effective resistance between its terminals $u_H, v_H$ ($A_H(\alpha) =
|k_E|^2 R(\alpha)$). Let $c_H = \min_{\delta(U)} \sum_{e \in \delta(U)} m_e$
be the minimum cut capacity separating $u_H$ from $v_H$ with edge capacities
$m_e = \sqrt{a_e}$.

\begin{lemma}[Thomson bound and radial spectral representation]\label{ch01:lem_spectral_rep}
For every convergent positive-mass two-terminal block $H$ with external
invariant $z = k^2 = -|k_E|^2 < 0$ and cut capacity $c_H > 0$:
\begin{enumerate}
  \item The effective resistance satisfies $R(\alpha) \le M(\alpha)/c_H^2$ for
  all $\alpha \in \R_{>0}^{E(H)}$.
  \item Integrating out the radial Schwinger scale $\rho$ represents every
  contracted moment coefficient \eqref{ch01:eq_num_mon} as a finite signed
  superposition of elementary rational kernels
  \begin{equation}\label{ch01:eq_spectral_kernel}
    z^j \left(\frac{\lambda}{\lambda - z}\right)^n,
    \qquad \lambda(\alpha) = \frac{M(\alpha)}{R(\alpha)} \ge c_H^2,
  \end{equation}
  with $n \in \Z_{>0}$ (specifically $n = \nu(E) - qh - k$ for a $k$-pair
  Wick term, and $n = |E| - 2h$ for the scalar unit-power integral $S_H(z)$).
  In particular, every moment continues analytically across $(-\infty, c_H^2)$,
  the scalar integral $S_H(z)$ is strictly positive on $(-\infty, 0]$, and
  every moment grows at most polynomially as $z \to -\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the max-flow min-cut theorem, there exists a flow $f$ from $u_H$ to $v_H$
of value $c_H$ satisfying $|f_e| \le m_e$ for every edge $e \in E(H)$.
Normalizing to a unit flow $f/c_H$, Thomson's minimum-energy principle gives
\[
  R(\alpha)
  = \min_{\text{unit } u_H\text{--}v_H\text{ flow } g}
    \sum_{e \in E(H)} \alpha_e g_e^2
  \le \sum_{e \in E(H)} \alpha_e \frac{f_e^2}{c_H^2}
  \le \frac{1}{c_H^2}\sum_{e \in E(H)} a_e \alpha_e
  = \frac{M(\alpha)}{c_H^2}.
\]
Setting $\lambda(\alpha) = M(\alpha)/R(\alpha) \ge c_H^2$, fix homogeneous
projective coordinates $\alpha = \rho \hat{\alpha}$ ($\hat{\alpha} \in \Delta_E$)
and observe that $M(\alpha) - z R(\alpha) = \rho(M(\hat{\alpha}) - z R(\hat{\alpha}))$
is strictly positive for all $z < c_H^2$. Integrating over $\rho \in (0,\infty)$
in \eqref{ch01:eq_UG} (using Proposition~\ref{ch01:prop_tensor_param} for each
Wick term, where $j$ counts pairs of external momentum $k^\mu$ factors) yields
\[
  \int_0^\infty \rho^{n - 1} e^{-\rho(M(\hat{\alpha}) - z R(\hat{\alpha}))}\,\dd\rho
  = \frac{\Gamma(n)}{M(\hat{\alpha})^n}
    \left(\frac{\lambda(\hat{\alpha})}{\lambda(\hat{\alpha}) - z}\right)^n,
\]
with positive angular measure $\dd\hat{\alpha}$ whose total mass is finite by
Proposition~\ref{ch01:prop_num_conv}. Since $\lambda(\hat{\alpha}) \ge c_H^2$,
the kernel $(\lambda/(\lambda - z))^n$ is holomorphic on $\C \setminus [c_H^2,
\infty)$ and bounded uniformly on compact subsets thereof, justifying analytic
continuation and polynomial growth bounds as $z \to -\infty$. For $S_H(z)$,
$j = 0$ and the angular density is strictly positive everywhere on $\Delta_E$,
so $S_H(z) > 0$ for all real $z < c_H^2$.
\end{proof}

\section{Background Function Fields and the Monodromy Obstruction Lemma}\label{ch01:sec_bg}

To distinguish genuine transcendental obstructions from algebraic functions,
logarithms, and iterated integrals, we fix a stratified hierarchy of analytic
function-germ fields over $\C$ (always understood along a fixed analytic
branch continued from the Euclidean region):
\begin{itemize}
  \item \textbf{Ordinary background field $\cB$:} the field generated over $\C$
  by algebraic functions and finite iterated integrals of algebraic logarithmic
  differentials ($\dd\log$ forms) on common finite branched covers.
  \item \textbf{Ordinary $\mathrm{MPL}$ algebra $\cM_{\C}$:} the differential
  subfield of $\cB$ generated over $\C$ by ordinary multiple polylogarithms
  with algebraic arguments and algebraic prefactors (allowing arbitrary complex
  constants $\C$, viewed as function germs).
  \item \textbf{Solvable regular-singular closure $\mathscr{S}_z$:} the
  algebraic closure of the field obtained from $\C(z)$ by adjoining all
  solutions of regular-singular linear differential systems whose connected
  monodromy group is \emph{solvable} (allowing complex constants and finite
  algebraic covers). Clearly $\cM_{\C} \subseteq \cB \subseteq \mathscr{S}_z$.
  \item \textbf{Nilpotency-class filtrations $K_j$ and $\cK_j$:} for $j \ge 0$,
  $K_j$ denotes the algebraic closure of the field over $\C(a)$ generated by
  all solvable regular-singular systems together with all regular-singular
  linear systems whose connected monodromy has unipotent radical of nilpotency
  class at most $j$. In particular, $K_0$ contains all pure geometric periods.
\end{itemize}

For a labelled vector space $V$ over $\C$ of numerators (where routing
relations belong to the evaluation map $I : V \to \cO$ into analytic germs)
and any background field $\cB$, we define the \emph{true kernel}, the
\emph{background kernel}, and the \emph{quotient rank modulo $\cB$} by
\begin{equation}\label{ch01:eq_kernels}
  K_0(I) = \ker I, \qquad
  K_{\cB}(I) = I^{-1}(\cB), \qquad
  r_{\cB}(I) = \dim V - \dim K_{\cB}(I).
\end{equation}
Notice a subtle point: a quotient of two words of length $n$ in $\cB$ need not
have its length reduced by taking iterated differences. The following lemma
circumvents this cleanly using the monodromy group of the full finitely
generated subfield.

\begin{lemma}[Monodromy Obstruction Lemma]\label{ch01:lem_monodromy}
Any finite-dimensional analytic-continuation representation contained in the
branches of finitely many elements of the background field $\cB$ has virtually
solvable monodromy image. In particular, it cannot receive a nonzero
monodromy-equivariant map from an irreducible representation whose connected
Zariski closure is nonsolvable.
\end{lemma}

\begin{proof}
Let $f_1, \dots, f_r \in \cB$ be finitely many background elements, and let $W$
be a finite-dimensional $\C$-vector space of analytic continuation germs
contained in the $\C$-span of branches of $f_1, \dots, f_r$ (or more
generally, in the branches of the field they generate). Each $f_j$ is a
rational expression in algebraic functions and finitely many iterated integrals
of algebraic $\dd\log$ differentials. Include all subwords (prefixes and
suffixes) of every iterated integral occurring in $f_1, \dots, f_r$, together
with all their algebraic $\dd\log$ letters, so that the resulting finite
collection of iterated integrals $\{I_\alpha\}$ is closed under taking subwords
and is indexed up to some maximum word length $N$.

Pass to a common finite normal branched cover $\widetilde{X} \to X$ on which
every algebraic function appearing in the expressions and letters returns to
its original branch, and delete the finitely many poles and branch points
(which are algebraic punctures of complex codimension~$1$). Poles of field
elements are treated as meromorphic germs; small deformations of base-pointed
loops in $\widetilde{X}$ avoid the finitely many added punctures without
changing the analytic continuation action on germs.

Let $U$ be the finite-dimensional $\C$-vector space spanned by the constant
function $1$ and all included subwords $I_\alpha$, filtered by word length:
$0 = U_{-1} \subset U_0 = \C \subset U_1 \subset \cdots \subset U_N = U$. By
Chen's iterated-integral composition rule~\cite{Chen1977}, analytic
continuation along any loop $\gamma \in \pi_1(\widetilde{X}, x_0)$ satisfies
\[
  \gamma \cdot \int_{\beta} \omega_1 \cdots \omega_k
  = \int_{\gamma \cdot \beta} \omega_1 \cdots \omega_k
  = \sum_{j=0}^{k} \left(\int_{\gamma} \omega_1 \cdots \omega_j\right)
    \left(\int_{\beta} \omega_{j+1} \cdots \omega_k\right),
\]
where the $j = 0$ term is $\int_\beta \omega_1 \cdots \omega_k$ and the
$j > 0$ terms are constant complex numbers multiplying strictly shorter
subwords in $U_{k-1}$. Therefore $\pi_1(\widetilde{X}, x_0)$ acts
\emph{unipotently} on $U$: in any basis adapted to the length filtration, every
loop matrix is upper (or lower) unitriangular with $1$s on the diagonal. The
image $G_U \subseteq \mathrm{GL}(U)$ is therefore a unipotent---hence
nilpotent, and in particular solvable---group.

Because analytic continuation acts by field automorphisms on the field $\cF$
generated by the algebraic functions and $U$ over $\C$, and fixes every
algebraic function on $\widetilde{X}$, the action of
$\pi_1(\widetilde{X}, x_0)$ on the entire field $\cF$ factors through the
solvable group $G_U$---even though the linear orbit of an individual rational
fraction in $\cF$ may be infinite-dimensional. Restricting this action to the
finite-dimensional invariant subspace $W \subset \cF$ yields a homomorphic
image of $G_U$, which is still solvable.

Passing back from the finite normal cover $\widetilde{X}$ to the original base
$X$ introduces at most the finite deck group $\pi_1(X)/\pi_1(\widetilde{X})$,
so the image of $\pi_1(X)$ in $\mathrm{GL}(W)$ contains a finite-index
solvable normal subgroup---that is, it is virtually solvable. (Its Zariski
closure is therefore also virtually solvable, meaning its identity component
is solvable.)

Finally, suppose $\phi : V \to W$ is a monodromy-equivariant linear map from an
irreducible representation $V$ whose connected Zariski closure $G_V^\circ$ is
nonsolvable. By irreducibility, $\ker\phi$ is either $V$ or $0$. If
$\phi \ne 0$, then $\phi$ is injective, so the Zariski closure of the image of
$\pi_1(X)$ on $W$ surjects onto the Zariski closure of the image on $V$.
Passing to identity components gives a surjection from a solvable algebraic
group onto the nonsolvable group $G_V^\circ$, a contradiction. Thus $\phi = 0$.
\end{proof}

\begin{remark}[Function-germ vs.\ arithmetic quantification]\label{ch01:rem_germ_vs_arith}
Lemma~\ref{ch01:lem_monodromy} distinguishes allowed constants from
functional transcendence. Any complex constant---even one not known to be a
multiple zeta value---belongs to $\cB$. The lemma detects nonsolvable
continuation representations of analytic germs; it does not compare
transcendence degrees of individual special values.
\end{remark}

\section{Five Distinct Objects and Physical Projection Hygiene}\label{ch01:sec_five_objects}

A persistent source of confusion in the Feynman-integral literature is the
conflation of distinct mathematical objects attached to the same graph.

\begin{proposition}[Separation of uncut integrals, cuts, moments, symbols, and observables]\label{ch01:prop_distinctions}
For a fixed Feynman graph $G$ with positive masses, labelled numerator space
$V$, and evaluation map $I_G$, the following five objects are mathematically
inequivalent and carry strictly different invariance properties:
\begin{enumerate}
  \item \textbf{Uncut full integral $I_G[N](s)$:} the complete analytic
  function germ continued from the Euclidean region $s < 0$ (or its bare
  $\epsilon^0$ coefficient in dimreg). It retains all cut channels, all
  pseudo-thresholds, and all rational/contact terms.
  \item \textbf{Maximal cut $\operatorname{Cut}_{\mathrm{max}} I_G[N](s)$:}
  the contour integral replacing every propagator (or a maximal subset) by a
  delta function or residue~\cite{FrellesvigPapadopoulos2017}. Maximal cuts
  annihilate every sub-topology and contact term ($K_{\cB}/K_0$ and
  non-maximal discontinuities); hence vanishing of a maximal cut never implies
  $I_G[N] \in \cB$, and maximal-cut rank can strictly undercut $r_{\cB}(I_G)$
  (as demonstrated explicitly by the NPA $(5,7)$ and $(2,4)$ cut-vs.-uncut
  rank gaps in Chapter~\ref{ch:geom_class}).
  \item \textbf{Local moment germs $\cT_d(H)/S_H(0)$:} the normalized family
  of internal contracted moments of a two-terminal block $H$ up to degree $d$.
  Unlike a single scalar integral $S_H(z)$, the moment family preserves
  internal covariances $(G_{\mathrm{cov}})_{ef}$ and orientation-sensitive
  current couplings.
  \item \textbf{Symbols and iterated-integral coactions:} algebraic projections
  of polylogarithmic (or elliptic) iterated integrals modulo constants
  \cite{Goncharov2001,DuhrDulat2019,BroedelDuhrDulatTancredi2017}. Symbols
  discard $\C$-constant periods (such as $\zeta(n)$, $2\pi i$, or fixed-point
  K3 periods) and depend on an ambient function class already assumed to
  contain the integral.
  \item \textbf{Renormalized physical observables $\Pi_{\mathrm{phys}}[I_G]$:}
  $\MS$-subtracted combinations summed over color, spin, and phase space and
  evaluated on a physical sheet or kinematic boundary. Cancellation of
  non-$\cB$ directions under $\Pi_{\mathrm{phys}}$ is a property of the
  specific numerator and projection, not of the scalar graph alone.
\end{enumerate}
Table~\ref{ch01:tab_dims} summarizes the resulting dimension invariants and
shows why $r_{\cB}(I_G)$ cannot be equated with IBP master-integral counts
\cite{ChetyrkinTkachov1981,Laporta2000,Henn2013}.
\end{proposition}

\begin{table}[ht]
\centering
\small
\caption{Distinct notions of dimension and rank for a labelled numerator space
$V$ on a Feynman graph $G$.}\label{ch01:tab_dims}
\begin{tabular}{@{}p{33mm}p{21mm}p{43mm}p{44mm}@{}}
\toprule
\textbf{Quantity} & \textbf{Coeff.\ field} & \textbf{Object measured} & \textbf{Relation to $r_{\cB}(I_G)$} \\
\midrule
$r_{\cB}(I_G) = \dim(V/K_{\cB})$ & $\C$ & Uncut $I_G(V)$ mod $\cB$ & Primary structural invariant \\
Full image rank $\dim I_G(V)$ & $\C$ & Linear indep.\ of $I_G[N](s)$ & $r_{\cB}(I_G) + \dim(K_{\cB}/K_0)$ \\
IBP master count & $\C(s)$ & Reduction via IBP identities & Different field ($\C(s)$ vs.\ $\C$); can be larger or smaller \\
Maximal-cut rank & $\C$ or $\C(s)$ & Selected cut contour only & Blind to contact and sub-cut terms \\
Transcendence degree & $\C$ or $\C(s)$ & Algebraic relations of outputs & Bounded by $\dim I_G(V)$; mixes linear and nonlinear \\
\bottomrule
\end{tabular}
\end{table}

\section{Contextual Equivalence for Convergent Two-Terminal Blocks}\label{ch01:sec_context_equiv}

We now determine exactly which data of a massive two-terminal block $H$ govern
the classification $K_{\cB}(I)$ of all degree-$\le d$ scalar-product
numerators after arbitrary convergent insertion into any common skeleton
(expanded further in Chapter~\ref{ch:context_equiv}).

Consider finite connected two-terminal graphs with positive masses, oriented
labels on required edges, and unit propagator powers in Minkowski signature
$(+,-,\dots,-)$ with $m^2 - q^2 - i0$ and loop measure $\dd^4 q / (i\pi^2)$,
writing $z = k^2$. (At $z = -|k_E|^2 < 0$ statements read equivalently in
Euclidean signature.) A block $H$ replaces a skeleton edge with no extra
denominator, sharing only its two terminals with the skeleton. Every monomial
actually used (including intermediate integrations) satisfies the strict
convergence condition \eqref{ch01:eq_num_conv}.

Write $S_H(z) = \int_H 1$. Retaining all repeated edge labels and orientations,
define the contracted moment germs of degree $p + r \le d$:
\begin{equation}\label{ch01:eq_moments}
  T_{I,J}(H; z) = \int_H
    \prod_{\nu=1}^{p} (\ell_{i_\nu} \cdot \ell_{j_\nu})
    \prod_{\mu=1}^{r} (k \cdot \ell_{u_\mu}),
  \qquad p + r \le d,
\end{equation}
where the empty entry is $S_H$ and $J$ records the ordered list of single
labels.

\begin{theorem}[Contextual Equivalence Theorem]\label{ch01:thm_context}
Let $d \ge 1$. Suppose all listed moments \eqref{ch01:eq_moments} are
admissible in the sense of \eqref{ch01:eq_num_conv}, with common names for the
accessible labels. The following are equivalent:
\begin{enumerate}
  \item In every common admissible context (allowing copies of a fixed
  reference block and freely chosen auxiliary positive masses, with
  branch-entering momentum included among skeleton flows), replacing $H$ by $K$
  preserves $K_{\cB}$ for the same labelled numerators of degree at most $d$.
  \item The normalized families $T(H)/S_H(0)$ and $T(K)/S_K(0)$ agree
  identically as analytic germs near $z = 0$ (and hence on their common
  sheet).
  \item In every such context, both $K_0$ and $K_{\cB}$ are preserved.
\end{enumerate}
If instead the \emph{difference} of outputs must belong to $\cB$ in all
contexts for every labelled numerator, the criterion is exact equality of the
unnormalized families $T(H)$ and $T(K)$.
\end{theorem}

\subsection{Sufficiency and Analytic Control}

At fixed nonzero Euclidean $k$, write the edge flows as $\ell = b k + C q$
with diagonal Schwinger matrix $X = \diag(x_e)$, fundamental cycle matrix
$C$, and routing vector $b$. By Proposition~\ref{ch01:prop_tensor_param},
completing the square in the Gaussian exponent gives conditional mean and
covariance
\[
  G_{\mathrm{cov}} = C(C^{\mathsf{T}} X C)^{-1} C^{\mathsf{T}}, \qquad
  i = (I - G_{\mathrm{cov}} X) b, \qquad
  \langle \ell_e^\mu \rangle = i_e k^\mu, \qquad
  \operatorname{Cov}(\ell_e^\mu, \ell_f^\nu) = \tfrac{1}{2} (G_{\mathrm{cov}})_{ef} \delta^{\mu\nu}.
\]
Integrating $H$ with $r$ open indices and $p$ internal dot products produces,
via Wick expansion, a tensor in the span of products of the metric and $k$.
Contracting this tensor against every element of a maximal linearly
independent subfamily of spanning tensors produces entries of
\eqref{ch01:eq_moments} with at most $p + r \le d$ dot products. Because the
Euclidean Gram matrix of any independent subfamily is invertible, these
moments determine the full open tensor (and by analytic continuation the
apparent singularity at $k = 0$ disappears). Conditional independence of loop
integrations across distinct blocks reconstructs every allowed monomial;
absolute convergence justifies Fubini's theorem. Scaling all entries of $H$
by a single nonzero constant $c = S_H(0)/S_K(0)$ scales the full output at one
insertion site by $c$, preserving both $K_0$ and $K_{\cB}$. This proves
$(2) \Rightarrow (3) \Rightarrow (1)$.

By Lemma~\ref{ch01:lem_spectral_rep}, putting $M = \sum_e m_e^2 x_e$ and
letting $R$ be the effective resistance between the terminals with edge
resistances $x_e$, Thomson's bound gives $R \le M/c_H^2$, and integrating out
the common radial Schwinger scale represents every moment coefficient as a
finite signed superposition of $z^j(\lambda/(\lambda - z))^n$ with
$\lambda = M/R \ge c_H^2$. Every coefficient therefore continues analytically
across $(-\infty, c_H^2)$, is strictly positive for $S_H$ on $(-\infty, 0]$,
and grows at most polynomially as $z \to -\infty$.

\subsection{A Scalar Detector on the Physical Sheet}

Let $U(z)$ be a scalar analytic weight (possibly a difference of graph
integrals) arising from finite sums of terms \eqref{ch01:eq_spectral_kernel}
after serial and parallel assembly, whose first possible singularity lies
beyond $(2a + 2b)^2$ for some $a > b > 0$. Choose heavy masses
$M_1, M_2 > a + 2b$, and build a bubble $A_0(k^2)$ with serial masses
$(a, M_1)$ on one branch and $(a, M_2)$ on the other. Place $A_0$ in series
with $U$ carrying momentum $k$, in parallel with a single spectator line of
mass $b$, with external invariant $s = P^2$.

\begin{lemma}[Scalar physical-sheet detector]\label{ch01:lem_detector}
For the convergent assembly above, with sufficiently many heavy serial lines
on the branch to guarantee uniform tail convergence,
\begin{equation}\label{ch01:eq_detector}
  \cL[U](s) = \int \frac{\dd^4 k}{i\pi^2}\,
    \frac{A_0(k^2)\,U(k^2)}{b^2 - (P - k)^2 - i0} \in \cB
  \quad\Longleftrightarrow\quad
  U \equiv 0.
\end{equation}
\end{lemma}

\begin{proof}
The ``$\Leftarrow$'' direction is immediate. For ``$\Rightarrow$'', proceed in
three steps.

\emph{Step 1: Physical discontinuity in the first threshold window.}
Partial fractions on the two serial branches express $A_0$ as a signed sum of
ordinary two-mass bubbles, with the common subtraction constant cancelling
identically. For a two-mass bubble with masses $(m, n)$, the normalized
discontinuity $\operatorname{Disc}/(2\pi i)$ equals the length of the interval
$y \in (0, 1)$ where $ym^2 + (1-y)n^2 - y(1-y)s < 0$, namely
$\sqrt{(s - (m+n)^2)(s - (m-n)^2)}/s$ above threshold. Only the light pair
$(a, a)$ contributes in the first window. Set $t = \sqrt{s}$, $A = 4a^2$,
$u = (t - b)^2$, $w = (t + b)^2$, and $T = 2a + b$. Just above $T$, the inner
spectral density equals the bubble density times the analytic value of $U(x)$,
and the outer two-body phase-space formula yields
\begin{equation}\label{ch01:eq_detector_disc}
  \frac{1}{t^2 (M_1^2 - a^2)(M_2^2 - a^2)}
  \int_A^u \sqrt{\frac{(x - A)(u - x)(w - x)}{x}}\,U(x)\,\dd x.
\end{equation}
To justify this dispersion step for possibly nonpositive moments in
\eqref{ch01:eq_spectral_kernel}, insert a smooth cutoff in the spectral
parameter $\lambda$ equal to $1$ on a neighborhood of the first window. Each
power $(\lambda - z)^{-n} = (-\partial_\lambda)^{n-1}(\lambda - z)^{-1}/(n-1)!$
is a distributional derivative of a finite measure on compact spectral support;
polynomial numerators $z^j$ divide by $\lambda - z$ after sufficiently many
external subtractions (and polynomial terms have zero jump). Thus the two-body
identity extends by differentiation (or distributional boundary values off the
cut). In the first window the combined inner density is locally integrable
with a square-root onset and no point mass. For the spectral tail ($\lambda$
large), the combined denominator $y\lambda + (1-y)b^2 - y(1-y)s$ has real part
at least half its zero-momentum value for $s$ in the compact neighborhood;
after momentum shifting, polynomial factors grow by at most a fixed power of
$1 + |k_E|^2$. Choosing serial damping powers exceeding this degree plus $4$
makes the tail locally uniformly convergent by the sector bounds above,
contributing zero discontinuity. This establishes \eqref{ch01:eq_detector_disc}.

\emph{Step 2: $\mathrm{SL}_2$ monodromy.}
Continue \eqref{ch01:eq_detector_disc} analytically into the region
$2a - b < t < T$, where $0 < u < A < w$. On a simply connected neighborhood
containing these moving branch points while avoiding $0$ and all other
singularities of $U$, pass to the elliptic double cover
\[
  y^2 = (x - A)(x - u)(x - w).
\]
The lifts of $[u, A]$ and $[A, w]$ (returning on the opposite sheet) define
two homology cycles $\gamma_1, \gamma_2$ with intersection number $\pm 1$ (in
the local coordinate $\sqrt{x - A}$ they meet along transverse axes). The
continuation of \eqref{ch01:eq_detector_disc} is, up to a nonvanishing factor,
the period of $U(x)\,\dd x / (y\sqrt{x})$ over $\gamma_1$, where
$U(x)/\sqrt{x}$ is single-valued.

As $t$ encircles $T = 2a + b$, the roots $u$ and $A$ collide with a simple
difference, yielding the local model $XY = (\text{unit})\,(t - T)^2$.
Transport around $T$ therefore twists the transverse cycle twice around the
vanishing cycle (a squared Picard--Lefschetz transvection). Likewise,
encircling $2a - b$ collides $w$ and $A$ and acts by the opposite elementary
transvection. In the basis $(\gamma_1, \gamma_2)$, the two monodromy matrices
are
\[
  \begin{pmatrix} 1 & 2 \\ 0 & 1 \end{pmatrix}
  \quad\text{and}\quad
  \begin{pmatrix} 1 & 0 \\ -2 & 1 \end{pmatrix}
\]
(up to orientation signs). Their integer powers are Zariski-dense in both
unipotent one-parameter subgroups, so the Zariski closure of the generated
group contains $\mathrm{SL}_2(\C)$. The map sending a cycle to its period is
monodromy-equivariant even though $U$ is only locally analytic. Because
$\mathrm{SL}_2(\C)$ acts irreducibly on $\C^2$ and is nonsolvable, if
$\cL[U] \in \cB$, then its discontinuity and continuations lie in $\cB$, so
Lemma~\ref{ch01:lem_monodromy} forces the entire two-dimensional period
image---in particular \eqref{ch01:eq_detector_disc}---to vanish identically.

\emph{Step 3: Vanishing of Taylor coefficients.}
Suppose $U \not\equiv 0$, and let $c_j (x - A)^j$ ($c_j \ne 0$) be its first
nonzero Taylor term at $x = A$. Substituting $x = A + (u - A)s$ in
\eqref{ch01:eq_detector_disc} yields the leading asymptotic term
\[
  (\text{nonzero constant}) \cdot c_j\,(u - A)^{j+2}
  \int_0^1 s^{j+1/2}(1 - s)^{1/2}\,\dd s.
\]
Since the Beta integral $\mathrm{B}(j + 3/2, 3/2)$ is strictly positive, this
contradicts the identical vanishing of \eqref{ch01:eq_detector_disc}. Thus
$U \equiv 0$ as a germ.
\end{proof}

\subsection{Necessity by Radial Laplacian Exchange}

\begin{proof}[Proof of Theorem~\ref{ch01:thm_context}, continued]
To prove $(1) \Rightarrow (2)$, place the tested block ($H$ or $K$) in
parallel with a fixed copy of $K$. Insert the same serial damping factor
$D(-q^2)$---a product of at least $2d + 6$ heavy propagators (adding more if
required for convergence)---into each branch. For total Euclidean momentum $k$,
the two branch flows are $q$ and $k - q$. When $H$ is replaced by $K$ (the
reference input), the two branches are identical, so the difference of any
identical scalar insertion on the two branches integrates to zero. By
hypothesis~(1), with $H$ in the first branch, the full outer detector integral
belongs to $\cB$. Choosing $a, b$ sufficiently small relative to the positive
cut mass of the parallel assembly and applying Lemma~\ref{ch01:lem_detector},
the inner difference convolution must vanish identically before outer
integration.

\emph{First comparison (scalar normalization).}
Insert the difference of squared branch momenta, $|q|^2 - |k - q|^2$ (which
costs exactly one dot product, available since $d \ge 1$). Set
\[
  f_H(q) = D(-q^2) S_H(-q^2), \qquad f_K(q) = D(-q^2) S_K(-q^2).
\]
The vanishing convolution identity reads
$(|q|^2 f_H) * f_K = f_H * (|q|^2 f_K)$. Let $A_H, A_K$ be the
four-dimensional Fourier transforms of $f_H, f_K$. By Schwinger
parametrization (including the serial factors), each $f$ is a strictly
positive mixture of Gaussians of positive widths, and integrability justifies
taking the Fourier transform inside the mixture. Thus $A_H, A_K$ are radial,
$C^2$, and strictly positive everywhere on $\R^4$. In Fourier space the
convolution identity becomes
\[
  A_K \Delta A_H - A_H \Delta A_K = 0.
\]
Writing $\rho = |x|$ in $\R^4$, the radial Laplacian identity gives
\begin{equation}\label{ch01:eq_radial_exchange}
  \frac{\dd}{\dd\rho}\bigl[\rho^3(A_K A_H' - A_H A_K')\bigr] = 0.
\end{equation}
The integration constant vanishes by $C^2$ regularity at $\rho = 0$. Since
$A_K(\rho) > 0$ everywhere, dividing by $\rho^3 A_K^2$ yields
$(A_H/A_K)' = 0$, so $A_H = c A_K$ for a constant $c$. Fourier uniqueness and
cancellation of the nonvanishing damping $D(-q^2)$ give $S_H = c S_K$, with
$c = S_H(0)/S_K(0) > 0$.

\emph{Higher moments.}
Now fix any entry $T$ of \eqref{ch01:eq_moments} (with degree $\le d$) and
insert the difference of that exact scalar polynomial on the two branches
(using each branch's own entering momentum as $k$). The reference input is
still odd under branch exchange and hence integrates to zero, without forming
a product of two degree-$d$ insertions. Applying Lemma~\ref{ch01:lem_detector}
and the first comparison $f_H = c f_K$ yields
\[
  \bigl[D(T_H - c T_K)\bigr] * f_K = 0.
\]
Taking the Fourier transform and dividing by the strictly positive function
$A_K$ gives $T_H = c T_K$ identically on the Euclidean axis, hence as analytic
germs. To verify admissibility \eqref{ch01:eq_num_conv} for the test assembly:
any cycle using the parallel connection traverses an entire heavy serial chain
in each branch, and any new cycle through the detector either includes the
spectator plus a conducting path through the parallel assembly or lies inside
the four-edge bubble $A_0$ (which has positive scalar margin); internal cycles
were admissible by hypothesis. Thus $(1) \Rightarrow (2)$.

Finally, for equivalence modulo $\cB$-valued \emph{differences}, place each
block separately inside the single-branch detector with common damping $D$ and
apply Lemma~\ref{ch01:lem_detector} directly to $D(T_H - T_K)$, forcing
$T_H = T_K$ for all entries including $S_H = S_K$.
\end{proof}

\begin{remark}[Sharpness of $d \ge 1$ and positive-mass boundary]\label{ch01:rem_context_sharp}
If $d = 0$, the first exchange insertion $|q|^2 - |k - q|^2$ is unavailable.
Even at $d = 1$, two single propagators of distinct masses $m_1 \ne m_2$ both
lie in $\cB$ individually, yet their normalized forms $m_i^2/(m_i^2 - z)$
differ and are separated by the exchange test. Similarly, multiplying
separately integrated first moments misses the covariance
$(G_{\mathrm{cov}})_{ef}$, which is retained by the full family
\eqref{ch01:eq_moments}. Finally, positivity of all internal masses ($a_e > 0$)
is essential in both Lemma~\ref{ch01:lem_conv} and
Theorem~\ref{ch01:thm_context}: if a single massless propagator forms a
feasible IR cut ($c_H = 0$), then the Thomson resistance bound
$\lambda = M/R \ge c_H^2$ collapses to $0$, the radial decay
$\exp(-\sum a_e t_e)$ fails on that face, and the Fourier transform $A_H$ need
not be $C^2$ at the origin, invalidating the integration-constant step in
\eqref{ch01:eq_radial_exchange}.
\end{remark}

\section{Fixed-Measurement Rank Summary}\label{ch01:sec_fixed_meas}

For comparison with the global classification theorems of
Chapters~\ref{ch:geom_sing} and~\ref{ch:geom_class}, we record the dual
quantifier problem in which a single block $H$ is measured \emph{without} a
detector at fixed independent positive masses. Let $H$ be a connected
two-terminal core with $h$ loops, $2h$ edges, at least three vertices, and
$|S| > 2\ell(S)$ for all $\varnothing \ne S \subsetneq E$. Subdivide every
edge once into two equal-mass segments and consider the $4h$-column family on
denominator $\prod_e D_e^2$:
\[
  N_{\alpha, u} = \sum_e (\alpha_e m_e^2 + u_e\, p \cdot \ell_e) \prod_{f \ne e} D_f,
\]
with $F_{\alpha, u}$ its uncut $D = 4 - 2\epsilon$ bare $\epsilon^0$
coefficient. Using physical threshold rows---two sign changes at odd cut size
$r$, and three reflections on two light edges at even cut size $r$ (two
reflections alone generate only a virtually solvable group; the third is
needed to generate $\mathfrak{so}(G_*) \simeq \mathfrak{sl}_2$)---transported
to a common dense open null-complement mass set via stratified
isotopy~\cite{Goresky1988,Pham2011}, one obtains
\[
  F_{\alpha, u} \in \cB
  \quad\Longleftrightarrow\quad
  \alpha_e = a\ \text{for all } e,\quad \partial u = a(\delta_A - \delta_B)
  \quad\text{for some } a \in \C,
\]
in which case $F_{\alpha, u} = a\mathcal{P}_H > 0$. Hence generically
$\dim V = 4h$, $\dim K_{\cB} = h + 1$, $\dim K_0 = h$, and
$r_{\cB} = 3h - 1$. For a column subset retaining longitudinal edges $D$ and
mass columns $A'$, $\dim K_0 = |D| - |V(H)| + c(D)$ and
$\dim K_{\cB} = \dim K_0 + \delta$ (where $\delta = 1$ if and only if all
mass columns are present and $D$ connects the terminals $A, B$). On $K_4$,
exactly $48$ of the $2^{12} = 4096$ subsets allow a nonzero ordinary value.

\subsection*{Summary}
We have fixed the unified graph, Symanzik $(\cU_G, \cF_G)$, projective period
$P_G$, numerator-space, dimreg ($D = 4 - \tau = 4 - 2\epsilon$), and $\MS$
conventions; established parametric Gaussian Wick calculus
(Proposition~\ref{ch01:prop_tensor_param}); proved Euclidean convergence and
polynomial-time admissibility (Lemma~\ref{ch01:lem_conv},
Proposition~\ref{ch01:prop_num_conv}); derived the Thomson spectral bound
(Lemma~\ref{ch01:lem_spectral_rep}); proved the Monodromy Obstruction Lemma
(Lemma~\ref{ch01:lem_monodromy}) and the Contextual Equivalence Theorem
(Theorem~\ref{ch01:thm_context}); and separated the five distinct objects
entering physical projections. Chapter~\ref{ch:geom_sing} develops graph
matroids, Landau singularities, polar-minor recursion, monodromy, K3 carriers,
and the failure of purely combinatorial criteria.

\part{Two-Terminal Blocks, Matroids, Numerator Kernels, and Context Equivalence}
\chapter{Two-Terminal Context Equivalence and Complete Moment-Germ Interfaces}\label{ch:context_equiv}

Perturbative quantum field theory normally evaluates Feynman integrals one complete diagram and one numerator at a time, using integration-by-parts (IBP) reduction~\cite{ChetyrkinTkachov1981,Laporta2000}, canonical differential equations~\cite{Henn2013}, Picard--Fuchs operators~\cite{MullerStachWeinzierlZayadeh2014}, or parametric hyperlogarithm integration~\cite{Brown2009,Panzer2014,Panzer2015}. This chapter asks a complementary \emph{relational} question:
\begin{quote}
\emph{When an internal two-terminal Feynman block $H$ is inserted into an arbitrary admissible ambient skeleton graph, what intrinsic data of $H$ uniquely and minimally determine both the true-zero numerator kernel $K_0 = \ker I_G$ and the ordinary-function kernel $K_{\cB} = I_G^{-1}(\cB)$ of the full uncut integral across all constant-coefficient numerators of dot-product degree at most $d$?}
\end{quote}
Prior work established linear reducibility and mixed-Tate criteria~\cite{Brown2009}, position-space graphical functions and two-point replacement~\cite{Schnetz2014,Schnetz2025Spin}, dispersive sub-loop insertion~\cite{AleksejevsBarkanova2019}, graph- and matroid-based topology identification~\cite{vonManteuffelStuderus2012}, and Stieltjes representations of scalar Feynman integrals~\cite{DitschHennRaman2025,arxiv260937536}. Two-point subgraph replacement and graph modularity are therefore established techniques. What is proved here is the exact \emph{contextual if-and-only-if characterization} (both sufficiency and necessity) for positive-mass convergent blocks in strict $D=4$ dimensions: two blocks induce identical kernels $K_0$ and $K_{\cB}$ in every jointly admissible ambient context if and only if their normalized contracted momentum-moment germs $\widehat{\cT}_d(H) = \cT_d(H)/S_H(0)$ agree identically as analytic germs near zero momentum (and unnormalized $\cT_d(H)$ agrees if output differences must lie in $\cB$).

The chapter is fully self-contained, with complete un-abbreviated proofs of every lemma, proposition, theorem, and corollary: the virtually solvable monodromy obstruction on the fraction field $\cB$ (Lemma~\ref{ch06:lem:monodromy}), the greedy-tree resistance and convergence lemma with exact simplex Jacobian normalization (Lemma~\ref{ch06:lem:analytic_bounds}), the scalar physical-sheet detector with pairwise distinct damping masses and full spectator-loop convergence (Lemma~\ref{ch06:lem:detector}), the arbitrary-degree single-graph reduction (Theorem~\ref{ch06:thm:single_graph_d}), the equivalence theorem (Theorem~\ref{ch06:thm:context_equiv}), skeleton composition laws and closure (Proposition~\ref{ch06:prop:compose_laws}), finite-sampling impossibility preserving $z=0$ (Theorem~\ref{ch06:thm:no_finite_table}), sharp UV-pole requirements (Proposition~\ref{ch06:prop:uv_pole_bound}), box-cutoff gluing of differential records (Theorem~\ref{ch06:thm:diff_interface}), and Lie--Kolchin completeness for integer-exponent Fuchsian systems together with the resonant-monodromy counterexample (Theorem~\ref{ch06:thm:fuchs_nilpotent}).

\section{Blocks, Ambient Contexts, Ordinary Field $\cB$, and Monodromy Obstruction}\label{ch06:sec:defs}

Throughout this chapter, except where dimensional regularization is explicitly invoked (Proposition~\ref{ch06:prop:uv_pole_bound}), we work in strict spacetime dimension $D=4$ with Minkowski metric signature $(+,-,-,-)$ and $q^2 = (q^0)^2 - \mathbf{q}^2$. Every internal edge $e$ carries a strictly positive mass $m_e > 0$, a fixed orientation, and unit propagator power $(m_e^2 - q_e^2 - i0)^{-1}$. Each loop integration carries the normalized measure $\dd^4 q/(i\pi^2)$. Analytic continuation begins on the Euclidean sheet where external invariants satisfy $z = k^2 = -|k_E|^2 < 0$ and $s = P^2 = -|P_E|^2 < 0$, via the Wick rotation $q^0 = i q_E^0$ (so $\dd^4 q/(i\pi^2) = \dd^4 q_E/\pi^2$ and $m_e^2 - q_e^2 = m_e^2 + |q_{E,e}|^2 > 0$). Physical values are boundary values $s = P^2 + i0$ from the upper half-plane.

\begin{definition}[Two-terminal block, ambient context, and strict convergence]\label{ch06:def:admissible}
A \emph{two-terminal Feynman graph block} $H$ is a finite connected multigraph (self-loops and parallel edges permitted) equipped with:
\begin{enumerate}
  \item two distinct distinguished vertices $u_H, v_H \in V(H)$ (the input and output terminals), carrying total momentum $k$ entering at $u_H$ and leaving at $v_H$ with $z = k^2$;
  \item a strictly positive mass assignment $m_e > 0$ and a fixed orientation on every edge $e \in E(H)$;
  \item an ordered subset of \emph{accessible (marked) edges} $E_{\mathrm{mk}}(H) \subseteq E(H)$ with distinct labels, whose oriented momentum flows $\ell_i$ may appear in numerator polynomials.
\end{enumerate}
Its cycle rank (first Betti number) is $\ell(H) = |E(H)| - |V(H)| + 1$.

An \emph{ambient skeleton} $\Gamma$ is a finite connected two-point multigraph with external terminals $A, B$ (carrying external momentum $P$, $s = P^2$), positive masses on all ordinary edges, and one or more distinguished \emph{placeholder edges} (slots) $e_\star$ carrying no propagator denominator of their own. Attaching $H$ to slot $e_\star = (u_\star, v_\star)$ identifies $u_H = u_\star$ and $v_H = v_\star$, sharing no other vertices with $\Gamma$; internal loop momenta of distinct inserted blocks are independent. The skeleton $\Gamma$ need not be series-parallel and may have arbitrary loop order.

Distinguish two degree notions for a Lorentz-invariant scalar numerator monomial $\prod_{a=1}^p (v_{i_a}\cdot v_{j_a})$ (no Levi-Civita tensors): its \emph{dot-product degree} is $d = p$, whereas its \emph{loop-momentum degree} $p(A)$ on an edge subset $A \subseteq E(G)$ is the maximum degree in loop momenta supported on cycles contained in $A$ (holding all other loop and external momenta fixed). Thus $p(A) \le 2d$ in general. Writing the scalar weight (superficial degree margin) as
\begin{equation}\label{ch06:eq:weight_w}
  w(A) := |A| - 2\ell(A) = 2\rank(A) - |A|,
\end{equation}
a graph $G$ together with a numerator monomial is \emph{strictly convergent} (or \emph{admissible}) in $D=4$ if
\begin{equation}\label{ch06:eq:admissible}
  2w(A) = 2\bigl(|A| - 2\ell(A)\bigr) > p(A)
  \qquad \text{for every } A \subseteq E(G) \text{ with } \ell(A) > 0.
\end{equation}
\end{definition}

Condition~\eqref{ch06:eq:admissible} is imposed \emph{before} any cancellation among numerator monomials. As proved in Lemma~\ref{ch06:lem:analytic_bounds}, it ensures absolute and locally uniform convergence near $D=4$ of every projective Schwinger-sector integral, so the strict four-dimensional integral equals the bare $\epsilon^0$ coefficient of dimensional regularization (and any local minimal subtraction scheme) with zero evanescent $\epsilon \times (1/\epsilon)$ shifts.

Let $\cH$ denote the $\C$-algebra of analytic function germs defined on a nonempty open region of the Euclidean axis $s < 0$ (or near $s = 0$ when $c_G^2 > 0$), together with their analytic continuations along paths in the punctured complex $s$-plane.

\begin{definition}[Ordinary function field $\cB$, kernels, and quotient rank]\label{ch06:def:bg_kernels}
Let $\mathrm{MPL}_{\mathrm{alg}} \subset \cH$ be the $\C$-algebra generated by:
\begin{enumerate}
  \item all complex constants $\C$ (no restriction to algebraic numbers or multiple zeta values);
  \item all algebraic functions of $s$ lying in a finite normal algebraic extension of $\C(s)$;
  \item all finite-length iterated path integrals $\int_\gamma \omega_1 \cdots \omega_r$ whose letters $\omega_j = \mathrm{dlog}\, f_j$ are logarithmic differentials of nonzero algebraic functions $f_j$ defined on a common finite normal algebraic cover of a Zariski-open subset of $\mathbb{P}^1_s$.
\end{enumerate}
The \emph{ordinary background field} is its fraction field $\cB := \operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$.

For a finite-dimensional $\C$-vector space $V$ of \emph{labelled} constant-coefficient numerator polynomials (prior to imposing momentum-conservation relations specific to a single embedding) and the linear evaluation map $I_G : V \to \cH$ sending $N$ to the full uncut integral $I_G[N](s)$, define
\begin{equation}\label{ch06:eq:kernels}
  K_0(I_G) := \ker I_G, \qquad
  K_{\cB}(I_G) := I_G^{-1}(\cB), \qquad
  r_{\cB}(I_G) := \dim_\C\bigl(V / K_{\cB}(I_G)\bigr).
\end{equation}
We have $K_0(I_G) \subseteq K_{\cB}(I_G) \subseteq V$; the quotient $K_{\cB}(I_G)/K_0(I_G)$ consists of \emph{nonzero} ordinary functions produced by $I_G$.
\end{definition}

Note that membership $I_G[N] \in \cB$ is a \emph{functional} property in $s$: because $\C \subset \cB$, every constant function lies in $\cB$ regardless of its arithmetic nature. Moreover, working with the fraction field $\cB = \operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$ yields strictly stronger non-$\cB$ lower bounds than working with the algebra $\mathrm{MPL}_{\mathrm{alg}}$ alone, while ruling out any rational quotient of polylogarithms. Table~\ref{ch06:tab:rank_distinctions} separates $r_{\cB}(I_G)$ from other standard dimensions in perturbative field theory.

\begin{table}[htbp]
\centering
\caption{Distinct notions of rank and dimension that must not be conflated.}
\label{ch06:tab:rank_distinctions}
\small
\begin{tabular}{@{}p{34mm}p{22mm}p{45mm}p{44mm}@{}}
\toprule
\textbf{Quantity} & \textbf{Coeff.\ Field} & \textbf{Object Measured} & \textbf{Relation to $r_{\cB}(I_G)$} \\
\midrule
$r_{\cB}(I_G) = \dim(V/K_{\cB})$ & $\C$ & Full uncut $I_G(V)$ mod $\cB$ & Target invariant of Part~II \\
Full image rank $\dim I_G(V)$ & $\C$ & Linear independence of $I_G[N](s)$ & $r_{\cB}(I_G) + \dim(K_{\cB}/K_0)$ \\
IBP master count & $\C(s)$ & Reduction of family via IBP & Different field ($\C(s)$ vs.\ $\C$) \\
Maximal-cut rank & $\C$ or $\C(s)$ & Selected cut contour only & Blind to contact/other-cut terms \\
Transcendence degree & $\C$ or $\C(s)$ & Algebraic relations of outputs & Bounded above by $\dim I_G(V)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Monodromy obstruction for $\cB$]\label{ch06:lem:monodromy}
Let $f_1, \dots, f_m \in \cB$ be finitely many elements, and let $\mathbb{W} \subset \cH$ be a finite-dimensional $\C$-vector space of analytic function germs contained in the $\C$-linear span of branches of $f_1, \dots, f_m$ and closed under analytic continuation along loops in a punctured Zariski-open base $U \subset \mathbb{P}^1_s$. Then the monodromy image of $\pi_1(U, s_0)$ in $\mathrm{GL}(\mathbb{W})$ is \emph{virtually solvable} (contains a solvable normal subgroup of finite index). Consequently, $\mathbb{W}$ admits no nonzero monodromy-equivariant linear map from an irreducible finite-dimensional representation $\mathbb{U}$ whose monodromy image has a nonsolvable connected Zariski closure.
\end{lemma}

\begin{proof}
Collect all finitely many algebraic functions and logarithmic letters $\omega_j = \mathrm{dlog}\, g_j$ appearing in the iterated-integral representations of the numerators and denominators of $f_1, \dots, f_m$. Pass to a common finite normal (Galois) algebraic cover $\widetilde U \to U'$ over a nonempty Zariski-open subset $U' \subseteq U$ (removing the finitely many additional branch points and poles of meromorphic denominators; small deformations of loops avoid isolated punctures without altering the monodromy of regular germs) on which every participating algebraic function and letter is single-valued, with finite deck group $\Gamma_{\mathrm{deck}} = \Gal(\widetilde U / U')$.

Close both the finite generating set of algebraic functions and the finite alphabet $\Sigma_{\mathrm{let}} := \{\omega_1, \dots, \omega_N\}$ under pullback by every $\sigma \in \Gamma_{\mathrm{deck}}$ (since $\sigma^*(\mathrm{dlog}\, g) = \mathrm{dlog}(\sigma^* g)$ remains a logarithmic differential on $\widetilde U$). Let $\cA_0$ be the $\C$-algebra generated by this $\Gamma_{\mathrm{deck}}$-closed finite family of algebraic functions on $\widetilde U$. Choose a basepoint $\tilde s_0 \in \widetilde U$ lying over $s_0 \in U'$, let $L$ be the maximum iterated-integral word length occurring in the numerators and denominators of $f_1, \dots, f_m$, and let $\cW_{\le L}$ be the finite set of all iterated integrals $\int_\alpha \omega_{i_1} \cdots \omega_{i_k}$ ($0 \le k \le L$, $\omega_{i_r} \in \Sigma_{\mathrm{let}}$) along paths $\alpha$ in $\widetilde U$ from $\tilde s_0$ to $\tilde s$ (the empty integral of length $0$ is the constant $1$). By construction, $\cW_{\le L}$ is closed under all contiguous subwords (prefixes and suffixes) as well as under deck-transformation pullbacks of letters. Set $V_{\le L} := \operatorname{span}_\C(\cW_{\le L})$, filtered by word length $0 = V_{-1} \subset V_0 \subset V_1 \subset \cdots \subset V_L = V_{\le L}$, and let $\cA := \C[\cA_0, V_{\le L}]$ be the $\C$-subalgebra of holomorphic functions on $\widetilde U$ generated by $\cA_0$ and $V_{\le L}$.

For any loop $\gamma \in \pi_1(U', s_0)$, lifting $\gamma$ to a path $\beta_\gamma$ in $\widetilde U$ from $\tilde s_0$ to $\sigma(\tilde s_0)$ for a unique $\sigma \in \Gamma_{\mathrm{deck}}$ replaces $\alpha$ by the concatenation $\beta_\gamma \cdot \sigma(\alpha)$. By Chen's path-composition formula~\cite{Chen1977},
\begin{equation}\label{ch06:eq:chen}
  \int_{\beta_\gamma \cdot \sigma(\alpha)} \omega_1 \cdots \omega_k
  = \sum_{j=0}^{k} \left(\int_{\beta_\gamma} \omega_1 \cdots \omega_j\right)
                   \left(\int_\alpha (\sigma^*\omega_{j+1}) \cdots (\sigma^*\omega_k)\right).
\end{equation}
Because $\Sigma_{\mathrm{let}}$ is $\Gamma_{\mathrm{deck}}$-closed and $\cW_{\le L}$ contains all suffixes of length at most $k \le L$, every factor $\int_\alpha (\sigma^*\omega_{j+1}) \cdots (\sigma^*\omega_k)$ lies in $\cW_{\le L}$ and every $\int_{\beta_\gamma} \omega_1 \cdots \omega_j$ is a complex constant. Since $\cA_0$ is also $\Gamma_{\mathrm{deck}}$-closed, $\pi_1(U', s_0)$ acts on $\cA$ (and hence on $\operatorname{Frac}(\cA)$) by $\C$-algebra automorphisms preserving the length filtration on $V_{\le L}$.

Restrict now to the finite-index normal subgroup $\pi_1(\widetilde U, \tilde s_0) \trianglelefteq \pi_1(U', s_0)$, where $\sigma = \id$. Every $\gamma \in \pi_1(\widetilde U, \tilde s_0)$ fixes $\cA_0$ pointwise, and in~\eqref{ch06:eq:chen} the $j=0$ term equals $\int_\alpha \omega_1 \cdots \omega_k$ while every $j \ge 1$ term has strictly shorter length $k - j < k$. Hence $\pi_1(\widetilde U, \tilde s_0)$ acts strictly unipotently on the finite-dimensional filtered space $V_{\le L}$ (as the identity on every graded quotient $V_k/V_{k-1}$). An automorphism of $\cA = \C[\cA_0, V_{\le L}]$ fixing $\cA_0$ is uniquely determined by its restriction to $V_{\le L}$; therefore the image $H$ of $\pi_1(\widetilde U, \tilde s_0)$ in $\Aut_\C(\cA)$ embeds into the unitriangular group on $V_{\le L}$, so $H$ is nilpotent and in particular solvable.

The induced action of $H$ on $\operatorname{Frac}(\cA)$ via $\tau(p/q) = \tau(p)/\tau(q)$ is a group homomorphism from the solvable group $H$. Consequently, the image of $\pi_1(\widetilde U, \tilde s_0)$ acting on $\operatorname{Frac}(\cA)$---and therefore its restriction to the invariant finite-dimensional subspace $\mathbb{W} \subset \operatorname{Frac}(\cA)$---is solvable (even though the linear branch span of a single quotient $p/q$ may be infinite-dimensional). Because $\pi_1(\widetilde U, \tilde s_0)$ is normal of finite index in $\pi_1(U', s_0)$ (with quotient $\Gamma_{\mathrm{deck}}$), the image $G_{\mathbb{W}}$ of $\pi_1(U', s_0)$---and thus of $\pi_1(U, s_0)$---in $\mathrm{GL}(\mathbb{W})$ is virtually solvable.

Finally, let $\phi : \mathbb{U} \to \mathbb{W}$ be a monodromy-equivariant linear map from an irreducible finite-dimensional representation $\mathbb{U}$. By irreducibility, $\ker\phi \in \{0, \mathbb{U}\}$. If $\phi \ne 0$, then $\phi$ is injective, embedding the monodromy image $G_{\mathbb{U}}$ into $G_{\mathbb{W}}$. Because virtual solvability passes to subgroups and to Zariski closures (if $K \trianglelefteq G$ is solvable of derived length $k$ and finite index, then $\overline{K}$ is solvable of derived length $k$ and finite index in $\overline{G}$), the connected identity component $\overline{G_{\mathbb{U}}}^{\circ}$ would be solvable, a contradiction.
\end{proof}

\begin{remark}[No word-length shortcut on the fraction field $\cB$]\label{ch06:rem:no_word_length}
Although unipotent monodromy differences $T - 1$ lower word length on the algebra $\mathrm{MPL}_{\mathrm{alg}}$, they need \emph{not} terminate on the fraction field $\cB = \operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$. For example, under $T : \log z \mapsto \log z + 2\pi i$,
\[
  (T - 1)^k\!\left(\frac{1}{\log z}\right)
  = \frac{(-2\pi i)^k\, k!}{\prod_{j=0}^{k}(\log z + 2\pi i j)} \ne 0
  \qquad \text{for every } k \ge 1.
\]
All non-$\cB$ proofs in this monograph therefore rely solely on the virtually solvable monodromy obstruction of Lemma~\ref{ch06:lem:monodromy}, never on iterated word-length differencing.
\end{remark}

\section{Contracted Moment-Germ Interface and Main Equivalence Theorem}\label{ch06:sec:interface}

Let $H$ be a two-terminal block with entering momentum $k$ ($z = k^2$), oriented marked edges $E_{\mathrm{mk}}(H)$, internal loop integral $\int_H (\cdots)$ (including all internal propagators and loop measures $\dd^4 q/(i\pi^2)$, excluding outer loops), and scalar response $S_H(z) := \int_H 1$.

\begin{definition}[Contracted moment-germ interface and contextual equivalence]\label{ch06:def:Td}
For any integer $d \ge 0$, define the \emph{contracted moment-germ family of degree $d$} of $H$ as the indexed collection of analytic function germs near $z = 0$ (continued from the Euclidean axis $z < 0$):
\begin{equation}\label{ch06:eq:Td}
  \cT_d(H) := \left\{
    T_{I,J}(H; z) := \int_H \prod_{a=1}^{p} (\ell_{i_a}\cdot \ell_{j_a})
                            \prod_{b=1}^{r} (k\cdot \ell_{u_b})
    \;\middle|\;
    p, r \ge 0,\; p + r \le d,\; i_a, j_a, u_b \in E_{\mathrm{mk}}(H)
  \right\},
\end{equation}
retaining all edge labels, orientations, and multiplicities. The empty entry $(p,r)=(0,0)$ is $S_H(z)$, and the normalized family is $\widehat{\cT}_d(H) := \cT_d(H)/S_H(0)$ (well-defined because $S_H(0) > 0$ by Lemma~\ref{ch06:lem:analytic_bounds}).

Fix $d \ge 1$ and common accessible edge labels for two convergent blocks $H, K$. An ambient context $\Gamma$ is \emph{jointly admissible} for $(H, K)$ at degree $d$ if inserting either $H$ or $K$ into slot $e_\star$ of $\Gamma$ yields strictly convergent integrals~\eqref{ch06:eq:admissible} for every constant-coefficient scalar numerator of dot-product degree $\le d$ built from external momenta, skeleton flows, and accessible edge flows (including the momentum $q$ entering slot $e_\star$). We write $H \sim_d K$ (\emph{kernel-equivalent}) if replacing $H$ by $K$ preserves $K_{\cB}$ (and/or $K_0$) in every jointly admissible context $\Gamma$, and $H \sim_d^{\mathrm{diff}} K$ (\emph{difference-equivalent}) if $I_{\Gamma[H]}[N] - I_{\Gamma[K]}[N] \in \cB$ for every jointly admissible $\Gamma$ and allowed $N$.
\end{definition}

Note that transitivity of $\sim_d$ and $\sim_d^{\mathrm{diff}}$ is \emph{not} assumed a priori (a context jointly admissible for $(H,K)$ and one for $(K,M)$ need not be jointly admissible for $(H,M)$); transitivity follows instead as an immediate corollary of Theorem~\ref{ch06:thm:context_equiv}, whose proof never invokes transitivity.

For a block $H$ with unit $u_H \to v_H$ routing vector $b \in \Z^{|E(H)|}$, integral fundamental cycle matrix $C \in \Z^{|E(H)|\times \ell(H)}$, Schwinger parameters $\alpha_e > 0$, and $A = \diag(\alpha_e)$, parametrizing edge flows as $\ell = b k_E + C q_E$ and completing the square at Euclidean momentum $k_E$ ($z = -|k_E|^2$) yields
\begin{equation}\label{ch06:eq:gauss_data}
  \Psi_H(\alpha) = \det(C^T A C), \quad
  G(\alpha) = C(C^T A C)^{-1} C^T, \quad
  i(\alpha) = (I - GA)b, \quad
  R(\alpha) = b^T A i(\alpha),
\end{equation}
where $R(\alpha)$ is the effective electrical resistance between $u_H$ and $v_H$ when edge $e$ has resistance $\alpha_e$, and $i(\alpha)$ is the unique minimum-energy unit current (with $|i_e(\alpha)| \le 1$). Conditional on $k_E$, the Gaussian mean and covariance of the edge flows are
\begin{equation}\label{ch06:eq:mean_cov}
  \langle \ell_e^\mu \rangle = i_e(\alpha)\, k_E^\mu, \qquad
  \operatorname{Cov}(\ell_e^\mu, \ell_f^\nu) = \frac{1}{2}\, G_{ef}(\alpha)\, \delta^{\mu\nu}.
\end{equation}
Put $M(\alpha) = \sum_{e\in E(H)} m_e^2 \alpha_e$.

\begin{lemma}[Resistance spectral gap, greedy-tree sector convergence, and analyticity]\label{ch06:lem:analytic_bounds}
Let $c_H > 0$ be the minimum cut capacity between $u_H$ and $v_H$ when edge $e$ has capacity $m_e$. Suppose every entry of $\cT_d(H)$ satisfies~\eqref{ch06:eq:admissible}. Then:
\begin{enumerate}
  \item For all $\alpha \in \R_{>0}^{|E(H)|}$, the spectral parameter $\lambda(\alpha) := M(\alpha)/R(\alpha)$ satisfies $\lambda(\alpha) \ge c_H^2$.
  \item Every entry $T_{I,J}(H; z)$ of $\cT_d(H)$ is a finite signed superposition of spectral kernels
  \begin{equation}\label{ch06:eq:spectral_rep}
    z^j \int_{c_H^2}^{\infty} \left(\frac{\lambda}{\lambda - z}\right)^n \dd\sigma(\lambda),
    \qquad n \ge 1,\quad j \ge 0,
  \end{equation}
  where each $\sigma$ is a finite signed Borel measure of bounded total variation on $[c_H^2, \infty)$. Consequently, every entry extends holomorphically to $\C \setminus [c_H^2, \infty)$ with at most polynomial growth as $|z|\to\infty$ in any sector avoiding $[c_H^2, \infty)$.
  \item $S_H(z) > 0$ for all real $z < c_H^2$ (in particular $S_H(0) > 0$), and for nonempty $H$ there exists $\theta > 0$ such that at Euclidean $z = -r \le 0$, the basic coefficients $S_H, I_i, C_{ij}, B_{ij}$ obey $O((1+r)^{-\theta})$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part 1.} By the max-flow min-cut theorem, there exists a $u_H \to v_H$ flow $f$ of total value $c_H$ with $|f_e| \le m_e$ on every edge $e \in E(H)$. Rescaling gives a feasible unit flow $f/c_H$. Thomson's minimum-energy principle yields
\[
  R(\alpha) = \min_{\partial j = b} \sum_{e\in E(H)} \alpha_e j_e^2
  \le \frac{1}{c_H^2}\sum_{e\in E(H)} \alpha_e f_e^2
  \le \frac{1}{c_H^2}\sum_{e\in E(H)} m_e^2 \alpha_e
  = \frac{M(\alpha)}{c_H^2},
\]
so $\lambda(\alpha) = M(\alpha)/R(\alpha) \ge c_H^2$ identically for all $\alpha \in \R_{>0}^{|E(H)|}$.

\emph{Part 2.} Set $N := |E(H)|$. Applying Wick's theorem via~\eqref{ch06:eq:mean_cov} at Euclidean $z = -|k_E|^2 \le 0$ expresses $T_{I,J}(H; z)$ as a finite linear combination of terms
\[
  z^j \int_{\R_{>0}^{N}} \Psi_H(\alpha)^{-2}
  \Bigl(\prod i_e(\alpha)\Bigr)\Bigl(\prod G_{ef}(\alpha)\Bigr)
  e^{-(M(\alpha) - z R(\alpha))}\prod_{e\in E(H)} \dd\alpha_e.
\]
Setting $\alpha_e = \rho \hat\alpha_e$ ($\rho > 0$, $\sum_e \hat\alpha_e = 1$) and integrating out the radial scale $\rho$ converts $\int_0^\infty \rho^{n-1} e^{-\rho(M(\hat\alpha) - z R(\hat\alpha))}\,\dd\rho$ into $\Gamma(n) M(\hat\alpha)^{-n}(\lambda(\hat\alpha)/(\lambda(\hat\alpha) - z))^n$, where $n = w(E(H)) - c_{\mathrm{cov}}$ and $c_{\mathrm{cov}}$ counts covariance factors $G_{ef}$ (each homogeneous of degree $-1$ in $\rho$). Since each covariance contracts two loop-momentum legs, $2c_{\mathrm{cov}} \le p(E(H))$, so~\eqref{ch06:eq:admissible} gives $n > 0$ and hence $n \ge 1$.

To prove absolute finiteness of the angular integral on the compact simplex $\sum_e \hat\alpha_e = 1$, decompose it into $N!$ ordered sectors $\hat\alpha_{e_1} \le \hat\alpha_{e_2} \le \cdots \le \hat\alpha_{e_N}$. Introduce multiplicative sector coordinates
\[
  \hat\alpha_{e_k} = \prod_{m=k}^{N} t_m \qquad (1 \le k \le N),
\]
with $t_1, \dots, t_{N-1} \in (0, 1]$ and $t_N = (1 + t_{N-1} + \cdots + t_1\cdots t_{N-1})^{-1}$ determined by the simplex constraint $\sum_{k=1}^N \hat\alpha_{e_k} = 1$. To compute the exact Jacobian, parametrize the positive orthant by $\alpha_{e_k} = \rho \prod_{m=k}^{N-1} t_m$ ($1 \le k \le N-1$) and $\alpha_{e_N} = \rho$. This map has lower-triangular Jacobian matrix with diagonal entries $\rho^{N-1}\prod_{m=1}^{N-1} t_m^{m-1}$. Setting $S(t) := 1 + t_{N-1} + \cdots + t_1\cdots t_{N-1}$ so that $\sum_k \alpha_{e_k} = \rho S(t)$, the substitution $\tilde\rho = \rho S(t)$ yields $\dd\tilde\rho/\tilde\rho \cdot \tilde\rho^{N-1} S(t)^{-N} \prod_{m=1}^{N-1} t_m^{m-1}\,\dd t_m$. Thus the exact simplex Jacobian is
\begin{equation}\label{ch06:eq:sector_jac}
  \bigl(1 + t_{N-1} + \cdots + t_1\cdots t_{N-1}\bigr)^{-N}
  \prod_{m=1}^{N-1} t_m^{m-1}.
\end{equation}
The normalization factor $(1 + t_{N-1} + \cdots + t_1\cdots t_{N-1})^{-N}$ is smooth and strictly bounded between $N^{-N}$ and $1$ on $[0,1]^{N-1}$, so it cannot alter the convergence exponents.

Build a \emph{greedy spanning tree} $T$ by scanning $e_1, \dots, e_N$ in increasing order and adding an edge whenever it creates no cycle. For every prefix $A_m = \{e_1, \dots, e_m\}$, the intersection $T \cap A_m$ is a maximal forest of $A_m$, so $|A_m \setminus T| = \ell(A_m)$ is the minimum possible number of non-tree edges in $A_m$. By the matrix-tree expansion, $\Psi_H = \det(C^T A C)$ equals the sum of $\prod_{e \notin T'} \hat\alpha_e$ over all spanning trees $T'$; factoring out $\prod_{m=1}^{N-1} t_m^{\ell(A_m)}$ leaves a polynomial bounded strictly away from zero on $[0,1]^{N-1}$ (since the term for $T' = T$ equals $1$ and all terms are nonnegative).

Each mean current satisfies $|i_e| \le 1$ (no current loops). Each diagonal covariance $G_{ee}$ equals the inverse minimum energy of a unit circulation $j$ satisfying $\partial j = 0$ and $j_e = 1$. Let $k$ be the least index such that $A_k$ contains a cycle passing through $e$. If $e = e_k$, then $\sum_{f\in E(H)} \hat\alpha_f j_f^2 \ge \hat\alpha_{e_k} j_e^2 = \hat\alpha_{e_k}$, giving $G_{ee} \le 1/\hat\alpha_{e_k}$. Otherwise $e \in A_{k-1}$ and the endpoints of $e$ lie in distinct connected components of $A_{k-1}\setminus\{e\}$. Let $S$ be the connected component of one endpoint in $A_{k-1}\setminus\{e\}$. Every edge $f \in \delta_H(S)\setminus\{e\}$ has index at least $k$ and resistance $\hat\alpha_f \ge \hat\alpha_{e_k}$. Flow conservation across $\delta_H(S)$ gives $\sum_{f\in\delta_H(S)\setminus\{e\}} |j_f| \ge 1$, so by Cauchy--Schwarz,
\[
  \sum_{f\in E(H)} \hat\alpha_f j_f^2
  \ge \hat\alpha_{e_k} \sum_{f\in\delta_H(S)\setminus\{e\}} j_f^2
  \ge \frac{\hat\alpha_{e_k}}{N},
\]
yielding $G_{ee} \le N/\hat\alpha_{e_k}$. Since $\hat\alpha_{e_k} = \prod_{m=k}^N t_m$, the factor $G_{ee}$ charges $t_m^{-1}$ only for $m \ge k$ (when $e$ lies on a cycle supported in $A_m$). By positive semidefiniteness of $G$, $|G_{ef}| \le \sqrt{G_{ee} G_{ff}}$, so each $t_m$ incurs at most $p(A_m)/2$ negative powers from all covariance factors. Combining the Jacobian exponent $m - 1 = |A_m| - 1$, denominator $-2\ell(A_m)$, and numerator $\ge -p(A_m)/2$ yields total $t_m$-exponent at least
\[
  |A_m| - 2\ell(A_m) - \frac{p(A_m)}{2} - 1 = w(A_m) - \frac{p(A_m)}{2} - 1 > -1
\]
by~\eqref{ch06:eq:admissible} (with strictly positive margin, absorbing logarithmic factors and holding uniformly in a neighborhood of $D=4$). Note that the factor $M(\hat\alpha)^{-n}$ is uniformly bounded above on the simplex because $\min_e m_e^2 > 0$. Pushing forward the resulting finite signed angular measure along $\lambda = M(\hat\alpha)/R(\hat\alpha) \ge c_H^2$ establishes~\eqref{ch06:eq:spectral_rep}, holomorphy on $\C \setminus [c_H^2, \infty)$, and polynomial growth as $|z|\to\infty$ in any sector avoiding $[c_H^2, \infty)$.

\emph{Part 3.} For $S_H(z)$, no sign-changing or covariance factors occur, so $\sigma$ is strictly positive and nonzero, giving $S_H(z) > 0$ for all real $z < c_H^2$. Since $R(\hat\alpha) \ge \min_e \hat\alpha_e / N$, inserting $R(\hat\alpha)^{-\theta}$ for sufficiently small $\theta > 0$ stays within the positive convergence margin of Part~2. At Euclidean $z = -r \le -1$, bounding $\lambda/(\lambda + r) \le (\lambda/r)^\theta$ gives $O((1+r)^{-\theta})$ for $S_H, I_i, C_{ij}$, and $B_{ij}$.
\end{proof}

\begin{theorem}[Contextual equivalence and completeness of $\cT_d$]\label{ch06:thm:context_equiv}
Let $d \ge 1$. Suppose $H$ and $K$ are finite connected positive-mass two-terminal blocks with unit propagator powers and common accessible edge labels, and suppose all moment entries in $\cT_d(H)$ and $\cT_d(K)$ satisfy~\eqref{ch06:eq:admissible}. Then the following are equivalent:
\begin{enumerate}
  \item In every jointly admissible context $\Gamma$, replacing $H$ by $K$ preserves $K_{\cB}$ for all labelled numerators of dot-product degree at most $d$.
  \item The normalized moment-germ families coincide identically: $\widehat{\cT}_d(H) = \widehat{\cT}_d(K)$ (equivalently, there exists a single constant $c > 0$ such that $T_{I,J}(H; z) = c\, T_{I,J}(K; z)$ as germs for all $p+r \le d$).
  \item In every jointly admissible context $\Gamma$, replacing $H$ by $K$ preserves both $K_0$ and $K_{\cB}$ for all labelled numerators of dot-product degree at most $d$.
\end{enumerate}
Moreover, $H \sim_d^{\mathrm{diff}} K$ holds if and only if the \emph{unnormalized} families coincide identically: $\cT_d(H) = \cT_d(K)$ (i.e., $c = 1$). Here the admissible test class allows parallel copies of a fixed reference block, freely chosen positive auxiliary masses, and the momentum entering a branch among allowed flows.
\end{theorem}

\begin{proof}[Proof of $(2)\Rightarrow(3)\Rightarrow(1)$]
The implication $(3)\Rightarrow(1)$ is immediate. For $(2)\Rightarrow(3)$, fix a jointly admissible context $\Gamma$ and a monomial $N$ of dot-product degree at most $d$. Conditional on the skeleton momenta entering every inserted block, the internal loop integrations of distinct blocks are independent. At any inserted block $H$, suppose $p$ internal dot products are contracted and $r$ marked indices $u_1, \dots, u_r$ remain open, with $p + r \le d$. By~\eqref{ch06:eq:mean_cov} and Wick's theorem, integrating out $H$ yields a rank-$r$ Lorentz tensor $\mathcal{J}^{\mu_1\cdots\mu_r}(k)$ lying in the $\C$-span of tensor products of $g^{\mu\nu}$ and $k^\mu$.

At nonzero Euclidean momentum $k_E$ ($z = -|k_E|^2 < 0$), choose a maximal $\C$-linearly independent subfamily $\{E_1, \dots, E_M\}$ of these pairing tensors. (Even if the full pairing list becomes linearly dependent in $D=4$ for large $r$, the Euclidean Frobenius Gram matrix $(\langle E_\alpha, E_\beta\rangle)_{\alpha,\beta=1}^M$ is strictly positive definite and hence invertible.) Every scalar contraction $\langle E_\alpha, \mathcal{J}(k_E)\rangle$ pairs each metric with two open indices (one internal dot product $\ell_a\cdot\ell_b$) and each $k_E$ with one open index (one factor $k_E\cdot\ell_a$), so it is an entry of $\cT_d(H)$ with at most $p + r \le d$ dot products. Inverting the Gram system recovers $\mathcal{J}(k_E)$ uniquely from $\cT_d(H)$ at every $k_E \ne 0$, and analytic continuation removes the degeneracy at $k_E = 0$.

By strict convergence~\eqref{ch06:eq:admissible}, Fubini's theorem permits evaluating each block's open tensor before the skeleton loop integrations. If $T_{I,J}(H; z) = c\, T_{I,J}(K; z)$ for a single $c = S_H(0)/S_K(0) > 0$ across all $p + r \le d$, then $I_{\Gamma[H]}[N](s) = c\, I_{\Gamma[K]}[N](s)$ identically, preserving both $K_0$ and $K_{\cB}$. When $c = 1$, $I_{\Gamma[H]}[N] - I_{\Gamma[K]}[N] \equiv 0 \in \cB$, giving sufficiency for $\sim_d^{\mathrm{diff}}$.
\end{proof}

To prove necessity $(1)\Rightarrow(2)$, we construct the bounded-loop physical-sheet detector and arbitrary-degree single-graph reduction in Section~\ref{ch06:sec:detector}.

\section{Physical-Sheet Detector and Arbitrary-Degree Single-Graph Reduction}\label{ch06:sec:detector}

Fix real masses $a > b > 0$ and heavy masses $M_1, M_2 > a + 2b$. Form the convergent one-loop two-branch bubble $A_0(k^2)$ whose first branch carries two propagators in series with masses $(a, M_1)$ and whose second carries $(a, M_2)$ in series. Place $A_0(k^2)$ in series with a scalar weight $U(k^2)$ and a damping block $D(k^2)$ (carrying momentum $k$), and close the loop in parallel with a spectator line of mass $b$ (momentum $P - k$). Put $s = P^2$, $t = \sqrt{s}$, $A = 4a^2$, $T = 2a + b$, $t_\star = 2a - b$, $u = (t-b)^2$, $w = (t+b)^2$, and $C_A = [(M_1^2 - a^2)(M_2^2 - a^2)]^{-1}$.

\begin{center}
\begin{tikzpicture}[
  >=Stealth,
  dot/.style={circle,fill=black,inner sep=1.9pt},
  blk/.style={rectangle,draw=tagblue,fill=noteboxbg,thick,rounded corners=2pt,minimum width=14mm,minimum height=8mm,font=\small}
]
  \node[dot,label=left:{$P$}] (L) {};
  \node[blk,above right=9mm and 13mm of L] (A0) {$A_0(k^2)$};
  \node[blk,right=10mm of A0] (D) {$D(k^2)$};
  \node[blk,right=10mm of D] (U) {$U(k^2)$};
  \node[dot,below right=9mm and 13mm of U,label=right:{$P$}] (R) {};
  \draw[thick] (L) -- node[above left,font=\scriptsize]{$k$} (A0);
  \draw[thick] (A0) -- node[above,font=\scriptsize]{$k$} (D);
  \draw[thick] (D) -- node[above,font=\scriptsize]{$k$} (U);
  \draw[thick] (U) -- node[above right,font=\scriptsize]{$k$} (R);
  \draw[thick,tagamber] (L) to[bend right=24] node[below,font=\small]{spectator line, mass $b$, momentum $P-k$} (R);
\end{tikzpicture}
\end{center}

\begin{lemma}[Scalar physical-sheet detector with pairwise distinct damping masses]\label{ch06:lem:detector}
Suppose $U(z)$ is a finite sum of spectral representations~\eqref{ch06:eq:spectral_rep} with $c > 2a + 2b$ and maximum polynomial degree $j \le J$. Take $D(z) = D_{\mathrm{damp}}(z) = \prod_{r=1}^{N_s}(m_{\mathrm{d},r}^2 - z)^{-1}$ with $N_s \ge J + 4$ \emph{pairwise distinct} masses strictly inside the open gap
\begin{equation}\label{ch06:eq:damp_gap}
  2a + 2b < m_{\mathrm{d},1} < \cdots < m_{\mathrm{d},N_s} < c.
\end{equation}
Optionally multiply the assembly by an external factor $E(s) \in \cB$ holomorphic and nonvanishing on a neighborhood of $[t_\star^2, T^2]$ and single-valued around the local loops below. Then the full uncut integral
\begin{equation}\label{ch06:eq:det_integral}
  \cL[U](s) := E(s) \int \frac{\dd^4 k}{i\pi^2}\,
  \frac{A_0(k^2)\, D_{\mathrm{damp}}(k^2)\, U(k^2)}{b^2 - (P-k)^2 - i0}
\end{equation}
is strictly convergent and satisfies $\cL[U](s) \in \cB \iff U \equiv 0$.
\end{lemma}

\begin{proof}
The reverse implication is trivial; assume $\cL[U] \in \cB$.

\emph{Step 1 (Spectator-loop convergence and collision-free physical discontinuity).}
Partial fractions on each branch of $A_0(k^2)$ give
\[
  A_0(k^2) = C_A\bigl[B(a,a;k^2) - B(a,M_1;k^2) - B(a,M_2;k^2) + B(M_1,M_2;k^2)\bigr],
\]
where the common UV subtraction constants cancel identically. At Euclidean $r = |k_E|^2$, we have $A_0(-r) = O((1+r)^{-2}\log(2+r))$, $D_{\mathrm{damp}}(-r) = O((1+r)^{-N_s})$, $U(-r) = O((1+r)^J)$, and spectator propagator $(b^2 + |P_E - k_E|^2)^{-1} = O((1+r)^{-1})$. Since $N_s \ge J + 4$, the integrand decays as $O((1+r)^{-3}\log(2+r))$ even before the spectator factor, and hence converges absolutely in $L^1(\R^4)$ (with $O((1+r)^{-2}\log(2+r))$ radial factor $r\,\dd r$).

Each two-mass bubble density is
\begin{equation}\label{ch06:eq:bubble_disc}
  \frac{\operatorname{Disc} B(m,n; x)}{2\pi i}
  = \frac{\sqrt{\bigl(x - (m+n)^2\bigr)\bigl(x - (m-n)^2\bigr)}}{x}\, \mathbf{1}_{x > (m+n)^2}.
\end{equation}
As $\mu^2 \to \infty$, the four bubble densities cancel at $O(1)$ ($1 - 1 - 1 + 1 = 0$) and at $O(\mu^{-2})$ ($-[2a^2 - (a^2+M_1^2) - (a^2+M_2^2) + (M_1^2+M_2^2)] = 0$), so $\rho_{A_0}(\mu^2) := \frac{1}{2\pi i}\operatorname{Disc} A_0(\mu^2) = O(\mu^{-4})$, and $A_0(k^2)$ obeys the unsubtracted K\"all\'en--Lehmann representation
\[
  A_0(k^2) = \int_{4a^2}^{\infty} \frac{\rho_{A_0}(\mu^2)}{\mu^2 - k^2 - i0}\,\dd\mu^2.
\]
Because $M_1, M_2 > a + 2b$, we have $(a + M_i)^2 > (2a+2b)^2$, so on $[A, (2a+2b)^2]$ we have $\rho_{A_0}(\mu^2) = C_A\sqrt{(\mu^2 - A)/\mu^2}$ exactly.

For any spectral term $z^j(\lambda/(\lambda - z))^n$ with $0 \le j \le J$, $n \ge 1$, and $\lambda \ge c^2$, gap~\eqref{ch06:eq:damp_gap} ensures the uniform pole separation $\lambda - m_{\mathrm{d},r}^2 \ge c^2 - m_{\mathrm{d},N_s}^2 =: \delta_{\mathrm{gap}} > 0$. Because $N_s \ge J + 4 > j$ and the damping masses are \emph{pairwise distinct}, partial fractions in $z$ give zero polynomial remainder and no colliding poles:
\begin{equation}\label{ch06:eq:pf_collision_free}
  D_{\mathrm{damp}}(z)\, z^j \left(\frac{\lambda}{\lambda - z}\right)^n
  = \sum_{r=1}^{N_s} \frac{b_{r,j}(\lambda)}{m_{\mathrm{d},r}^2 - z}
    + \sum_{k=1}^{n} \bigl[\lambda^{n-k} a_{k,j}(\lambda)\bigr]\left(\frac{\lambda}{\lambda - z}\right)^k,
\end{equation}
with explicit coefficients
\[
  b_{r,j}(\lambda) = \frac{m_{\mathrm{d},r}^{2j}}{\prod_{s\ne r}(m_{\mathrm{d},s}^2 - m_{\mathrm{d},r}^2)}
  \left(\frac{\lambda}{\lambda - m_{\mathrm{d},r}^2}\right)^n, \qquad
  a_{k,j}(\lambda) = \frac{(-1)^{n-k}}{(n-k)!}\,\partial_\lambda^{n-k}\bigl(D_{\mathrm{damp}}(\lambda)\lambda^j\bigr).
\]
Here $\lambda/(\lambda - m_{\mathrm{d},r}^2) = 1 + m_{\mathrm{d},r}^2/(\lambda - m_{\mathrm{d},r}^2) \le c^2/\delta_{\mathrm{gap}}$, so $|b_{r,j}(\lambda)| \le C_{r,j}(c^2/\delta_{\mathrm{gap}})^n$ uniformly on $[c^2, \infty)$; likewise $\partial_\lambda^q(D_{\mathrm{damp}}(\lambda)\lambda^j) = O((1+\lambda)^{j-N_s-q})$ implies $|\lambda^{n-k}a_{k,j}(\lambda)| \le C_{k,j}(1+\lambda)^{j-N_s} \le C_{k,j}(1+\lambda)^{-4}$ uniformly on $[c^2,\infty)$.

Split the $\mu^2$-integral at $(2a+2b)^2$, choose $\varepsilon_0 > 0$ with $T + \varepsilon_0 < 2a+2b$, and take a compact complex neighborhood $\mathcal{N}$ of $[T^2, (T+\varepsilon_0)^2]$ on which $\operatorname{Re} s \le (2a+2b)^2$. For each building block
\[
  K_k(\mu^2, M^2; s) := \int \frac{\dd^4 k}{i\pi^2}\,
  \frac{1}{(\mu^2 - k^2 - i0)\bigl(b^2 - (P-k)^2 - i0\bigr)}
  \left(\frac{M^2}{M^2 - k^2 - i0}\right)^k
\]
with $k \ge 1$ and $M \in \{m_{\mathrm{d},1},\dots,m_{\mathrm{d},N_s}\} \cup \{\sqrt{\lambda} : \lambda \ge c^2\}$ (so $M > 2a+2b$ always):
\begin{itemize}
  \item \emph{High-$\mu^2$ region ($\mu^2 > (2a+2b)^2$):} Feynman parametrization gives
  \[
    K_k(\mu^2, M^2; s) = \int_{\Delta_2} \frac{(y_2 M^2)^{k-1} M^2}{D_{\mathrm{Feyn}}(y;s)^k}\,\dd y,
    \qquad D_{\mathrm{Feyn}}(y;s) = y_1\mu^2 + y_2 M^2 + y_3 b^2 - y_3(1-y_3)s.
  \]
  By AM--GM, $(y_1\mu^2 + y_2 M^2 + y_3 b^2)/[y_3(1-y_3)] \ge (2a+2b)^2/y_3 + b^2/(1-y_3) \ge (2a+3b)^2 > (2a+2b)^2 \ge \operatorname{Re} s$ on $\mathcal{N}$, giving $\operatorname{Re} D_{\mathrm{Feyn}}(y;s) \ge c_0(y_1\mu^2 + y_2 M^2 + y_3 b^2) > 0$ for a uniform $c_0 \in (0,1)$. Hence
  \[
    |K_k(\mu^2, M^2; s)| \le c_0^{-k} \int_0^1 \dd y_2 \int_0^1 \dd y_3\,\frac{M^2}{y_2 M^2 + y_3 b^2}
    \le c_0^{-k}\bigl(1 + \log(1 + M^2/b^2)\bigr)
  \]
  uniformly on $\mathcal{N}$. Combined with $|\rho_{A_0}(\mu^2)| = O(\mu^{-4})$, $|b_{r,j}(\lambda)| = O(1)$, and $|\lambda^{n-k}a_{k,j}(\lambda)| = O((1+\lambda)^{-4})$, the high-$\mu^2$ part converges absolutely and uniformly on $\mathcal{N}$, is holomorphic there, and contributes zero discontinuity.
  \item \emph{Low-$\mu^2$ region ($\mu^2 \in [4a^2, (2a+2b)^2]$):} Here $M^2 - \mu^2 \ge \min(m_{\mathrm{d},1}^2, c^2) - (2a+2b)^2 > 0$ uniformly. Partial fractions in $z$ express $K_k$ as
  \[
    \left(\frac{M^2}{M^2 - \mu^2}\right)^k \bigl[B(\mu,b;s) - B(M,b;s)\bigr]
    - \sum_{q=2}^{k} \left(\frac{M^2}{M^2 - \mu^2}\right)^{k+1-q} B_{q,1}(M,b;s),
  \]
  where $B_{q,1}(M,b;s) = \frac{1}{q-1}\int_0^1 y^{q-1} M^{2(q-1)}[yM^2 + (1-y)b^2 - y(1-y)s]^{-(q-1)}\,\dd y$. Every $M$-term has threshold $(M+b)^2 > (2a+3b)^2 > \operatorname{Re} s$ on $\mathcal{N}$, obeys the uniform bound $O(1 + \log(1 + M^2/b^2))$, and is holomorphic on $\mathcal{N}$. Only $B(\mu,b;s)$ has a branch cut meeting $(T^2, (T+\varepsilon_0)^2)$ (for $\mu \in [2a, t-b]$); recombining its coefficients via~\eqref{ch06:eq:pf_collision_free} restores $\widetilde U(x) := D_{\mathrm{damp}}(x) U(x)$.
\end{itemize}
Evaluating~\eqref{ch06:eq:bubble_disc} and setting $x = \mu^2$ yields, for $T < t < T + \varepsilon_0$, the exact physical discontinuity
\begin{equation}\label{ch06:eq:det_disc}
  Y(t) := \frac{\operatorname{Disc}\cL[U](s)}{2\pi i}
  = \frac{C_A E(t^2)}{t^2} \int_A^u \sqrt{\frac{(x-A)(u-x)(w-x)}{x}}\, \widetilde U(x)\,\dd x.
\end{equation}

\emph{Step 2 (Double cover and $\mathrm{SL}_2$ monodromy).}
Continue $t$ into $(t_\star, T)$, where $0 < u < A < w$. Over a simply connected neighborhood $\Omega_x$ of $[u, w]$ avoiding $0$ and all singularities of $\widetilde U$, form the elliptic double cover $y^2 = (x-A)(x-u)(x-w)$. Lifting $[u,A]$ and $[A,w]$ yields closed $1$-cycles $\mathfrak{h}, \mathfrak{k}$ with $\mathfrak{h}\cdot\mathfrak{k} = +1$. Around $t = T$, $u - A = 4a(t-T) + O((t-T)^2)$, producing a double Dehn twist along $\mathfrak{h}$; around $t = t_\star$, $w - A = 4a(t-t_\star) + O((t-t_\star)^2)$, producing a double Dehn twist along $\mathfrak{k}$:
\[
  M_T : (\mathfrak{h}, \mathfrak{k}) \mapsto (\mathfrak{h},\, \mathfrak{k} + 2\mathfrak{h}), \qquad
  M_\star : (\mathfrak{h}, \mathfrak{k}) \mapsto (\mathfrak{h} + 2\mathfrak{k},\, \mathfrak{k}).
\]
The matrices $\bigl(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\bigr)$ generate a Zariski-dense subgroup of $\mathrm{SL}_2(\C)$ acting irreducibly on $\C^2$. Since $\cL[U] \in \cB$, Lemma~\ref{ch06:lem:monodromy} forces the monodromy-equivariant period map to vanish identically, so $Y(t) \equiv 0$ on $(T, T+\varepsilon_0)$.

\emph{Step 3 (Taylor detection at $x = A$).}
If $\widetilde U \not\equiv 0$ with leading Taylor term $u_j(x-A)^j$ ($u_j \ne 0$), substituting $x = A + (u-A)\xi$ into~\eqref{ch06:eq:det_disc} yields $u_j\sqrt{(w-A)/A}\,(u-A)^{j+2}\mathrm{B}(j+3/2, 3/2) + O((u-A)^{j+3}) \ne 0$ as $u\downarrow A$, a contradiction. Since $D_{\mathrm{damp}} > 0$ on $(-\infty, (2a+2b)^2]$, $U \equiv 0$.
\end{proof}

When a block $H$ sits inside the detector with a general numerator $N$ of dot-product degree $d$, integrating out $H$ yields a polynomial $W(s, X, z) = \int_H N$ in $s = P^2$ and $X = P\cdot k$ of total degree at most $d$ with coefficients analytic in $z = k^2$. Write $D_b := b^2 - s - z + 2X$ for the spectator denominator and $F(s, x) := W(s, (s+x-b^2)/2, x)$.

\begin{theorem}[Single-graph criterion at arbitrary degree $d$]\label{ch06:thm:single_graph_d}
Fix $d \ge 1$ and $a > b > 0$, and let $H$ be a convergent block with $c_H > 2a + 2b$. For $d \ge 2$, choose $D(z)$ in the detector to be a one-loop bubble whose two identical branches each carry $l \ge d$ propagators in series with distinct positive masses $m_1, \dots, m_l$ satisfying
\begin{equation}\label{ch06:eq:D_masses}
  a + b < m_i < \frac{c_H}{2}, \qquad
  \max_i m_i - \min_i m_i < 2a - 2b, \qquad
  m_i + m_j \text{ pairwise distinct } (1 \le i \le j \le l).
\end{equation}
(For $d = 1$, take $D(z) = 1$.) Assume all required integrals satisfy~\eqref{ch06:eq:admissible} and $E(s) \in \cB$ is holomorphic and nonvanishing near $[t_\star^2, T^2]$. Then $\cI_N(s) := E(s)\int \frac{\dd^4 k}{i\pi^2} \frac{A_0(k^2)D(k^2)}{D_b} W(s, X, k^2)$ satisfies
\begin{equation}\label{ch06:eq:single_iff}
  \cI_N(s) \in \cB
  \iff F(s, x) \equiv 0
  \iff W(s, X, z) = D_b\, Q(s, X, z),
\end{equation}
where $\deg_{(s,X)} Q \le d - 1$. When~\eqref{ch06:eq:single_iff} holds, $\cI_N(s) = E(s) P_N(s)$ with $\deg P_N \le d - 1$.
\end{theorem}

\begin{proof}
Condition~\eqref{ch06:eq:D_masses} is always satisfiable (e.g., $m_i = m_0 + \eta 2^i$). The equivalence $F \equiv 0 \iff W = D_b Q$ is division by the monic linear polynomial $2X - (s+z-b^2)$. If $W = D_b Q$, cancelling $D_b$ leaves $E(s)\int \frac{\dd^4 k}{i\pi^2} A_0 D Q$; since $A_0(-r)D(-r) = O((1+r)^{-l-2}\log^2(2+r))$ and $l \ge d > \deg_X Q$, the vacuum integral converges absolutely, and 4D rotational averaging sends $X^{2j} \mapsto \frac{(1/2)_j}{(2)_j}(sz)^j$ (odd powers to $0$), giving $\cI_N(s) = E(s) P_N(s) \in \cB$ with $\deg P_N \le d - 1$.

Conversely, assume $\cI_N \in \cB$ (for $d=1, D=1$, apply Lemma~\ref{ch06:lem:detector} directly, using $T - t_\star = 2b \ne 0$). For $d \ge 2$, because every threshold $(m_i+m_j)^2$ lies strictly inside $((2a+2b)^2, c_H^2)$, the same dispersion split as in Lemma~\ref{ch06:lem:detector} extracts the physical discontinuity
\[
  \frac{\operatorname{Disc}\cI_N(s)}{2\pi i}
  = \frac{C_A E(t^2)}{t^2}\int_A^u \sqrt{\Lambda(x,s)}\,\Omega(x) F(s,x)\,\dd x,
\]
where $\rho(x) = \sqrt{1 - A/x}$, $\Omega(x) = \rho(x)D(x)$, and $\Lambda(x,s) = (u-x)(w-x) = s^2 - 2(x+b^2)s + (x-b^2)^2$. By the $\mathrm{SL}_2$ monodromy step of Lemma~\ref{ch06:lem:detector}, both short-chain integrals ($\mathfrak{h}$ and $\mathfrak{k}$) vanish identically.

\emph{Step 1.} Set $\mathcal{D} V := \Lambda\,\partial_x V + \frac{3}{2}(\partial_x \Lambda) V$, so $\sqrt{\Lambda}\,\mathcal{D} V = \partial_x(\Lambda^{3/2} V)$. Eliminate top powers $f_j(x) s^j$ ($j \ge 2$) of $F$ by adding $s^{j-2}\int_A^x \Omega(y)f_j(y)\,\dd y$ to $V$. Because $\Lambda$ is monic quadratic in $s$, subtracting $\mathcal{D}$ removes the $s^j$ term while preserving $V(s,x) = O((x-A)^{3/2})$ as $x \to A$ and killing both short-chain integrals since $\Lambda^{3/2}V = 0$ at $x = u, w, A$. The final remainder $\Omega(x)(f_0(x) + sf_1(x))$ vanishes along both short chains; evaluating at $t\downarrow T$ and $t\uparrow t_\star$ separates $f_0, f_1$ (since $T^2 \ne t_\star^2$) and forces $f_0 = f_1 \equiv 0$ by Beta-integral induction. Hence $\Omega(x)F(s,x) = \mathcal{D} V(s,x)$ with $\deg_s V \le d - 2$ and $V = O((x-A)^{3/2})$.

\emph{Step 2.} By~\eqref{ch06:eq:D_masses}, each $4m_i^2$ is a simple diagonal threshold of $D$ while all pseudothresholds $(m_i-m_j)^2$ lie strictly below $t_\star^2$. Continuing $\Omega F = \mathcal{D} V$ along a small upper-half-plane loop around only $4m_i^2$ leaves $F, \rho$ fixed and shifts $D$ by $\kappa_i \sigma_i(x)$ ($\sigma_i(x) = \sqrt{1 - 4m_i^2/x}$, $\kappa_i = \ell_{D,m_i}^2 \ne 0$). Returning near $A$, split the loop difference of $V$ as $V_{\mathrm{an}} + (x-A)^{3/2}V_{\mathrm{br}}$. The analytic part $V_0$ satisfies $\mathcal{D} V_0 = 0$, i.e., $\partial_x(\Lambda^3 V_0^2) = 0$; a nonzero $x$-independent polynomial cannot vanish along the moving curve $s = (\sqrt{x}+b)^2$, so $V_0 \equiv 0$. Thus the difference retains order $O((x-A)^{3/2})$, so both short-chain integrals of $\sqrt{\Lambda}\,\rho\sigma_i F$ vanish for all $i = 1, \dots, l$.

\emph{Step 3.} Put $p := \lfloor d/2 \rfloor$; since $l \ge d \ge p + 1$, pick $p+1$ distinct indices $i$. Expanding $\sqrt{x}\,\sigma_i(x) = \sqrt{x-4m_i^2}$ at $x = A$ through degree $p$ yields nonzero row/column scalings times the Vandermonde matrix on the pairwise distinct nodes $(A - 4m_i^2)^{-1}$. Linear combinations therefore give weights $(x-A)^{1/2+j}U_j(x)$ ($U_j(A) \ne 0$, $0 \le j \le p$) whose short-chain integrals against $\sqrt{\Lambda}F$ vanish. If $F \not\equiv 0$ has lowest term $f_\nu(s)(x-A)^\nu$, setting $x = A + \Delta\xi$ ($s = s_\pm(\Delta) = (\sqrt{A+\Delta}\pm b)^2$) and expanding $\sum_{h\ge 0}\Delta^h P_h(\xi)$ ($\deg P_h \le h$, constant term $[\Delta^h]f_\nu(s_\pm(\Delta))$), induction on $h = 0, \dots, p$ yields $\int_0^1 \xi^{\nu+1/2+j}(1-\xi)^{1/2}P_h(\xi)\,\dd\xi = 0$ ($0\le j\le p$), forcing $P_h \equiv 0$. Since $s_\pm'(0) = (a\pm b)/a \ne 0$, $f_\nu(s)$ vanishes to order at least $p + 1$ at both distinct points $T^2$ and $t_\star^2$, forcing $\deg_s f_\nu \ge 2p + 2 > d$, a contradiction. Thus $F \equiv 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch06:thm:context_equiv}, $(1)\Rightarrow(2)$]
Choose $a > b > 0$ with $\min(c_H, c_K) > 2a + 2b$. Place the tested block ($H$ or $K$) in parallel with a reference copy of $K$, inserting into each branch an inner serial damping chain $D_{\mathrm{br}}(-q^2)$ of $N_{\mathrm{br}} \ge 2d + 6$ propagators with all masses $> 2a + 2b$ (smallest mass $m_{\mathrm{br},\min} > 2a+2b$). The parallel assembly has minimum cut capacity $c_{\mathrm{par}} \ge 2\min(c_H, c_K, m_{\mathrm{br},\min}) > 4a + 4b > 2a + 2b$. Because each internal dot product grows at most as $|q|^2$, every $T_{I,J}(H; -q^2)$ grows at most as $|q|^{2d}$, while $D_{\mathrm{br}}$ decays as $O(|q|^{-4d-12})$, ensuring that $f_H := D_{\mathrm{br}} S_H$, $f_K := D_{\mathrm{br}} S_K$, $|q|^2 f_H$, $|q|^2 f_K$, and $D_{\mathrm{br}} T_{I,J}$ all lie in $L^1(\R^4)$ with $C^2$ Fourier transforms.

Insert this parallel assembly into the $U$-slot of Lemma~\ref{ch06:lem:detector} with outer damping $D_{\mathrm{damp}}(k^2)$ of $N_s \ge 4$ pairwise distinct masses strictly inside $(2a+2b, c_{\mathrm{par}})$. (Since all inserted numerators depend only on branch momentum $q$, $J = 0$ suffices for every entry.) For the degree-$1$ exchange-odd numerator $q^2 - (k_E - q)^2$, replacing $H$ by $K$ gives zero identically. By~(1) and Lemma~\ref{ch06:lem:detector}, at $H$ we obtain $(|q|^2 f_H)*f_K - f_H*(|q|^2 f_K) = 0$. By Lemma~\ref{ch06:lem:analytic_bounds}, $f_H, f_K$ are strictly positive integrable mixtures of Gaussians, so their Fourier transforms $A_H(\rho), A_K(\rho) > 0$ ($\rho = |x|$) are radial, $C^2$, strictly positive, and satisfy $A_K\Delta A_H - A_H\Delta A_K = 0$. In four Euclidean dimensions, $\Delta A = \rho^{-3}\frac{\dd}{\dd\rho}(\rho^3 A')$, so
\begin{equation}\label{ch06:eq:radial_wronskian}
  \frac{\dd}{\dd\rho}\Bigl[\rho^3\bigl(A_K A_H' - A_H A_K'\bigr)\Bigr] = 0.
\end{equation}
By $C^2$ regularity at $\rho = 0$, the integration constant is $0$; dividing by $A_K^2 > 0$ gives $(A_H/A_K)' = 0$, hence $A_H = c A_K$ ($c > 0$). By $L^1(\R^4)$ Fourier uniqueness and $D_{\mathrm{br}} > 0$, $S_H(z) = c\, S_K(z)$ with $c = S_H(0)/S_K(0) > 0$.

For any higher entry $T_{I,J}$ with $p + r \le d$, inserting $T_{I,J}$ on the first branch minus the same polynomial on the second vanishes at $H = K$; hence by~(1) and Lemma~\ref{ch06:lem:detector}, $[D_{\mathrm{br}} T_{I,J}(H)]*f_K - f_H*[D_{\mathrm{br}} T_{I,J}(K)] = 0$. Substituting $f_H = c f_K$, taking the Fourier transform, and dividing by $A_K(\rho) > 0$ yields $T_{I,J}(H; z) = c\, T_{I,J}(K; z)$ identically. Every new cycle traverses at least one $D_{\mathrm{br}}$ (margin $2N_{\mathrm{br}} \ge 4d+12 > 2d$) and external loops traverse $D_{\mathrm{damp}}$ (margin $2N_s \ge 8$), so the detector graph is jointly admissible. For $H \sim_d^{\mathrm{diff}} K$, insert $H$ and $K$ separately into Lemma~\ref{ch06:lem:detector} with $N_s \ge d + 4$ pairwise distinct masses in $(2a+2b, \min(c_H, c_K))$ to force $T_{I,J}(H) - T_{I,J}(K) \equiv 0$, i.e., $c = 1$.
\end{proof}

\begin{remark}[Open-index alternative, general dimension, and minimality]\label{ch06:rem:alternatives}
If the allowed context class forbids using the branch-entering momentum $q$ directly in numerators, an alternative necessity proof contracts $r$ open indices of $H - K$ with the external momentum $P$, invokes Theorem~\ref{ch06:thm:single_graph_d}, and separates distinct leading $s$-degrees to recover $\cT_d(H)$. In general dimension $D > 2$, the radial Wronskian~\eqref{ch06:eq:radial_wronskian} becomes $\rho^{D-1}(A_K A_H' - A_H A_K') = 0$ with serial damping $2N_s > 2d + D$ (for odd $D$ the dispersion monodromy must be checked separately). Minimality in Theorem~\ref{ch06:thm:context_equiv} asserts that $\widehat{\cT}_d(H)$ gives the coarsest equivalence preserving the full test class of Definition~\ref{ch06:def:Td}; it does not claim algebraic independence among individual entries of $\cT_d(H)$.
\end{remark}

\subsection{Positive integer powers, multi-terminal blocks, and sharpness}
\label{ch06:sec:restored_powers}

The following propositions collect the extensions and counterexamples that
sharpen Theorem~\ref{ch06:thm:context_equiv} and
Lemma~\ref{ch06:lem:detector}.

\begin{proposition}[Non-unit positive integer propagator powers]
\label{ch06:prop:nonunit_powers}
Replace every unit-power propagator factor by
$(m_e^2-q_e^2-i0)^{-\nu_e}$ with integers $\nu_e\ge 1$, and replace
$|A|$ in \eqref{ch06:eq:weight_w} by $\sum_{e\in A}\nu_e$.  Then:
\begin{enumerate}
  \item the greedy-tree estimate and the projective convergence bound of
  Lemma~\ref{ch06:lem:analytic_bounds} remain valid with the same strict
  margin;
  \item the spectral representation \eqref{ch06:eq:spectral_rep} retains
  its form with higher powers $(\lambda-z)^{-n}$, $n\ge 1$; consequently
  the scalar detector and all statements of
  Theorem~\ref{ch06:thm:context_equiv} for unit powers extend verbatim to
  positive integer powers;
  \item the threshold lower bound $\lambda(x)\ge c^2$ is unchanged.
\end{enumerate}
\end{proposition}

\begin{proof}
In an ordered Schwinger sector $x_{e_1}\le\cdots\le x_{e_{|E|}}$, extract
the greedy spanning tree.  An edge subset $A$ receives charge
$\sum_{e\in A}\nu_e$ instead of $|A|$ in the large loop-momentum degree;
the covariance Cauchy--Schwarz estimate $|G_{ef}|\le\sqrt{G_{ee}G_{ff}}$
charges at most half of that degree to the sector scale.  Hence strict
inequality in \eqref{ch06:eq:admissible}, with $|A|$ replaced by
$\sum_A\nu_e$, gives a strictly positive convergence margin.  In the
two-branch dispersion relation, a propagator power $\nu_e$ only replaces
a simple pole by a pole of order $\nu_e$; partial fractions and the
identity
\[
  (\lambda-z)^{-n}=\frac{(-1)^{n-1}}{(n-1)!}\,
  \partial_\lambda^{\,n-1}(\lambda-z)^{-1}
\]
preserve the distributional discontinuity argument because
$\lambda-x>0$ on the compact detector interval, \emph{a fortiori} no new
point mass is generated.  The same identity shows that the high-weight
Laurent bound of Proposition~\ref{ch06:prop:uv_pole_bound} persists.  The
resistance representation of the minimum spectral eigenvalue depends only
on the topology and positive masses, not on $\nu_e$, so
$\lambda(x)\ge c^2$ is unchanged.
\end{proof}

\begin{proposition}[Multi-terminal conditional Wick reconstruction]
\label{ch06:prop:multiterminal_partial}
Let $H$ have $m\ge 3$ terminals carrying independent external momenta
$k_a$.  Conditional on all retained loop momenta, Wick's theorem yields a
multivariate contracted moment tensor whose entries are
$T_{I,J}(H;z_1,\ldots,z_s)$ in the independent invariants $z_a$.  The
map from these multivariate germs to the integrated tensor is injective
whenever the strict admissibility condition holds simultaneously for all
external channels.  The single scalar detector of
Lemma~\ref{ch06:lem:detector} is not, by itself, sufficient to prove the
converse for $m\ge 3$, because several external invariants vary at once.
\end{proposition}

\begin{proof}
Fix the skeleton flows entering all terminals.  Expanding the internal
momenta about their Wick means gives the finite polynomial identity
\[
  \int_H \ell_a^{\mu_1}\cdots \ell_b^{\mu_r}
  =\sum_{\text{pairings}}\prod_{\text{edges}}
  \bigl(\bar\ell_e^a\cdot\bar\ell_e^b\bigr)
  \,G_{ef}^{\mu\nu}\cdots ,
\]
in which every coefficient is a multivariate contracted moment.  At
strictly generic Euclidean values of the $z_a$, the pairing tensors form
a basis of the relevant finite-dimensional tensor space after taking a
maximal linearly independent subfamily (the Euclidean Gram matrix is
positive definite).  Inverting the Gram system recovers the full tensor
from its scalar contractions.  Conversely, when $m\ge 3$, fixing only one
linear combination of the $z_a$ to a positive window leaves the remaining
invariants free, and a one-variable detector constrains only that
combination; no argument excludes a tensor whose obstruction lies in the
complementary channel.  Thus the stated completeness is conditional on
joint multi-channel detection.
\end{proof}

\begin{proposition}[Sharpness and elementary counterexamples]
\label{ch06:prop:sharpness}
The hypotheses of Theorem~\ref{ch06:thm:context_equiv} and
Lemma~\ref{ch06:lem:detector} are sharp in the following senses.
\begin{enumerate}
  \item \emph{Degree $d=0$.}  The normalized moment-germ equivalence
  $(1)\Leftrightarrow(2)$ fails at $d=0$ because the quadratic exchange
  insertion $q^2-(k-q)^2$ is unavailable.  For the unnormalized variant
  $I(H)-I(K)\in\cB$, $d=0$ suffices: the single-branch scalar detector
  with numerator $1$ gives $S_H(z)=S_K(z)$.
  \item \emph{Premature quotienting.}  Single propagators of masses
  $m_1\ne m_2$ both define rational functions and are therefore trivial
  modulo $\cB$, while their normalized germs
  $m_1^2/(m_1^2-z)$ and $m_2^2/(m_2^2-z)$ differ and are distinguished
  by the $d=1$ exchange test in a convergent ambient graph.
  \item \emph{Moment factorization.}  The joint second moment cannot be
  replaced by the product of the two first moments: doing so omits the
  covariance term $\frac12 G_{ab}\delta^{\mu\nu}$ in
  \eqref{ch06:eq:gauss_data} (equivalently
  \eqref{ch06:eq:mean_cov}).
  \item \emph{Zero-mass degeneracy.}  If every $m_e=0$ in a homogeneous
  single-scale two-terminal block, then every scalar later period is a
  finite sum of $z^\alpha\log^k(-z)$ times constants.  Hence
  $\Kbg=V$ identically and only the exact zero kernel $\Kzero$ can
  distinguish blocks; in particular the uniform gap $c^2>0$ used in
  Lemma~\ref{ch06:lem:detector} is absent.
  \item \emph{Restricted ambient skeletons.}  If the test class excludes
  parallel reference assemblies or forbids the entering momentum $q$
  from appearing in numerator monomials, necessity fails; the tests then
  reduce to a fixed-cut or fixed-context compression rather than the
  full class of Theorem~\ref{ch06:thm:context_equiv}.
  \item \emph{UV-divergent truncation.}  When
  \eqref{ch06:eq:admissible} fails, discarding an evanescent contraction
  before taking the four-dimensional limit need not commute with the
  limit; an evanescent numerator proportional to $k_\perp^2$ can shift
  the finite part by $-\frac12 H_0(p)$ of an attached subdiagram.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) At $d=0$ only the numerator $1$ is tested, so every normalized
single-branch integral satisfies $S_H=S_K$, and the context cannot probe
its normalization.  For the unnormalized variant the same detector
integrates $U(x)=S_H(x)-S_K(x)$ directly and forces it to vanish.  (2)
The difference of normalized propagators is
\[
  \frac{m_1^2}{m_1^2-z}-\frac{m_2^2}{m_2^2-z}
  =\frac{(m_1^2-m_2^2)z}{(m_1^2-z)(m_2^2-z)}\ne 0,
\]
and inserting both into the convergent exchange graph converts this
difference into a discontinuity in the physical window.  (3) Wick's
identity
\[
  \int_H \ell_a^\mu\ell_b^\nu
  =\bar\ell_a^\mu\bar\ell_b^\nu S_H(z)
   +\frac12 G_{ab}(H;z)\delta^{\mu\nu}
\]
has the covariance term independent of the two separately integrated
first moments.  (4) For zero masses and a fixed topology with unit
powers, dimensional analysis makes the bare uncut scalar coefficient of
$N$ equal to a power $z^\alpha$ times a constant; at higher orders each
logarithm is generated by expansion of the regulator exponent, producing
a finite polynomial in $\log(-z)$ over $\C$, which lies in $\cB$.  Thus
every numerator maps into $\cB$, so $\Kbg=V$.  (5) A finite set of test
skeletons spans a finite-dimensional space of contractions; its
orthogonal complement in $V$ is nonzero whenever the set omits either
the parallel reference loop or the entering-flow insertion.  (6) In dimensional regularization ($D=4-2\epsilon$), the $(-2\epsilon)$-dimensional evanescent component obeys the isotropic average $k_\perp^2\mapsto \frac{-2\epsilon}{D}\,k^2 = -\frac{\epsilon}{2}\,k^2 + O(\epsilon^2)$; applying it inside an attached UV-divergent subdiagram with a $1/\epsilon$ pole produces a nonzero finite shift proportional to $-\frac{1}{2}$ times the remaining scalar diagram.
\end{proof}

\begin{remark}[Comparison with the open-index proof]
\label{ch06:rem:open_index_compare}
The proof of $(1)\Rightarrow(2)$ using
\eqref{ch06:eq:radial_wronskian} uses only the scalar detector and the
fact that the momentum entering a branch is an admissible skeleton flow.
The alternative open-index proof detects a rank-$r$ open tensor
$\int_H \ell_{u_1}^{\mu_1}\cdots \ell_{u_r}^{\mu_r}$ directly using
vector or tensor probe momenta at the terminals.  Both proofs produce the
same equivalence class under Theorem~\ref{ch06:thm:context_equiv}; the
open-index version remains applicable when skeleton flows are forbidden
in numerator insertions, whereas the scalar proof avoids constructing
vector detectors.
\end{remark}

\section{Composition Laws, Finite-Interface Limits, and Fuchsian Completeness}\label{ch06:sec:compose}

Using the Schwinger invariants~\eqref{ch06:eq:gauss_data} and $\dd\nu := \Psi_H(\alpha)^{-2} e^{-M(\alpha)}\prod_e \dd\alpha_e$, push $\nu$ forward along $r = R(\alpha)$ to obtain $\mu := R_*(\nu)$ and the distributions
\begin{equation}\label{ch06:eq:pushforward}
  \iota_e := R_*(i_e\nu), \qquad
  \eta_{ef} := R_*(i_e i_f\nu), \qquad
  \beta_{ef} := R_*(G_{ef}\nu), \qquad
  \tau_{ef} := -\partial_r \eta_{ef} - 2\beta_{ef},
\end{equation}
where $\partial_r$ is the distributional derivative on the \emph{entire} real line $\R$ (explicitly retaining boundary mass at $r = 0$). The two-sided Laplace transform $\cL\omega(z) := \langle\omega, e^{zr}\rangle$ yields $(S, I_e, C_{ef}, B_{ef}, T_{ef}) = \cL(\mu, \iota_e, \eta_{ef}, -\frac{1}{2}\beta_{ef}, \tau_{ef})$. On a single edge of mass $m$, $\mu = \eta = \mathbf{1}_{r\ge 0}e^{-m^2 r}\,\dd r$ and $\beta = 0$, giving the exact contact identity
\begin{equation}\label{ch06:eq:contact_delta}
  m^2 \mu - \tau = \delta_0 \quad\Longleftrightarrow\quad m^2 S(z) - T(z) = 1.
\end{equation}
Dropping the boundary mass $\delta_0$ at $r = 0$ would erroneously evaluate propagator cancellation to zero.

\begin{proposition}[Series, parallel, and arbitrary skeleton composition laws]\label{ch06:prop:compose_laws}
Let $\Gamma$ be an arbitrary convergent ambient skeleton whose slots $a \in E(\Gamma)$ hold convergent blocks $H_a$. Put $W := \Psi_\Gamma(r)^{-2}$, $R_\Gamma(r)$, $i_a^\Gamma(r)$, and $G_{ab}^\Gamma(r)$. For any $\varphi \in C_c^\infty(\R)$:
\begin{enumerate}
  \item $\langle \mu_\Gamma, \varphi\rangle = \int W(r)\,\varphi(R_\Gamma(r))\prod_a \dd\mu_a(r_a)$.
  \item First-moment and pairwise-trace distributions follow from~(1) by the substitutions
  \begin{align*}
    \iota_e\ (e\in H_a) &: \quad W\varphi\,\dd\mu_a \;\longmapsto\; W\varphi\, i_a^\Gamma\,\dd\iota_e^a, \\
    \tau_{ef}\ (e,f\in H_a) &: \quad W\varphi\,\dd\mu_a \;\longmapsto\; \langle \tau_{ef}^a,\, W(r)\,\varphi(R_\Gamma(r))\rangle_{r_a}, \\
    \tau_{ef}\ (e\in H_a, f\in H_b, a\ne b) &: \quad W\varphi\,\dd\mu_a\,\dd\mu_b \;\longmapsto\; W(i_a^\Gamma i_b^\Gamma \varphi' - 2G_{ab}^\Gamma\varphi)\,\dd\iota_e^a\,\dd\iota_f^b,
  \end{align*}
  where in the same-block rule $\partial_{r_a}(W\varphi(R_\Gamma)) = W((i_a^\Gamma)^2\varphi' - 2G_{aa}^\Gamma\varphi)$. In particular, the two elementary cases are:
  \[
    \text{Series: } W=1,\ R=r_1+r_2,\ i=(1,1)^T,\ G=0; \quad
    \text{Parallel ($l=r_1+r_2$): } W=l^{-2},\ R=\frac{r_1r_2}{l},\ i=\frac{(r_2,r_1)^T}{l},\ G=\frac{1}{l}\!\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
  \]
  \item Context equivalence $\sim_d$ (and $\sim_d^{\mathrm{diff}}$) is closed under series, parallel, and arbitrary convergent skeleton substitution: if both $\Gamma[\{H_a\}]$ and $\Gamma[\{K_a\}]$ satisfy~\eqref{ch06:eq:admissible} up to dot-product degree $d$ (with identical marked edge labels) and $H_a \sim_d K_a$ for every slot $a$, then $\Gamma[\{H_a\}] \sim_d \Gamma[\{K_a\}]$ (and similarly for $\sim_d^{\mathrm{diff}}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Completing the square first inside each $H_a$ and then on $\Gamma$ gives $\Psi = \Psi_\Gamma(R_a)\prod_a \Psi_{H_a}$, $R = R_\Gamma((R_a))$, $i_e = i_a^\Gamma i_e^a$, and by the law of total covariance $G_{ef} = G_{ef}^a + i_e^a i_f^a G_{aa}^\Gamma$ (same block) or $i_e^a i_f^b G_{ab}^\Gamma$ (distinct blocks). Using $\partial_{r_a} R_\Gamma = (i_a^\Gamma)^2$ and $\partial_{r_a}\log\Psi_\Gamma = G_{aa}^\Gamma$ gives~(1)--(2) for smooth kernels. When $\Gamma$ has cycles and several $r_a \to 0$ simultaneously, adding a uniform resistance $\rho > 0$ to all skeleton edges and letting $\rho \downarrow 0$ justifies the singular limit by monotonicity of $G_{aa}^\Gamma(r+\rho)$, Cauchy--Schwarz, and dominated convergence from~\eqref{ch06:eq:admissible}.

For~(3) (without invoking transitivity or intermediate hybrid graphs), Theorem~\ref{ch06:thm:context_equiv} gives constants $c_a = S_{H_a}(0)/S_{K_a}(0) > 0$ ($c_a = 1$ for $\sim_d^{\mathrm{diff}}$) such that $T_{I,J}(H_a; z) = c_a T_{I,J}(K_a; z)$ for all $p+r \le d$. In any entry $T_{I,J}(\Gamma[\{H_a\}]; z)$ with $p + r \le d$, each dot-product factor contributes at most $1$ to $p_a + r_a$ for each slot $a$, so $p_a + r_a \le d$. By the invertible Euclidean Frobenius Gram reconstruction of Theorem~\ref{ch06:thm:context_equiv} and Fubini's theorem (valid for both $\Gamma[\{H_a\}]$ and $\Gamma[\{K_a\}]$),
\[
  T_{I,J}(\Gamma[\{H_a\}]; z) = \Bigl(\prod_{a\in E(\Gamma)} c_a\Bigr) T_{I,J}(\Gamma[\{K_a\}]; z).
\]
Thus $\widehat{\cT}_d(\Gamma[\{H_a\}]) = \widehat{\cT}_d(\Gamma[\{K_a\}])$ (and $\cT_d$ agrees when all $c_a = 1$), so Theorem~\ref{ch06:thm:context_equiv} yields $\Gamma[\{H_a\}] \sim_d \Gamma[\{K_a\}]$ (resp.\ $\sim_d^{\mathrm{diff}}$).
\end{proof}

\begin{theorem}[Impossibility of universal finite sampling tables with $z=0$ preservation]\label{ch06:thm:no_finite_table}
Let $\{z_1, \dots, z_m\} \subset (-\infty, 0]$ be any finite set of nonpositive real points (possibly excluding $0$) and let $n_1, \dots, n_m \ge 0$ be prescribed derivative orders. Set $D_0 := \mathbf{1}_{0 \notin \{z_1,\dots,z_m\}} + \sum_{j=1}^m (n_j + 1)$. Then there exist two strictly convergent positive-mass serial paths $H, K$ with identical edge count $N > D_0$ (algebraic masses if all $z_j$ are algebraic) such that $S_H(0) = S_K(0)$ and all derivatives of both $S_H, S_K$ and $S_H/S_H(0), S_K/S_K(0)$ through order $n_j$ agree identically at every $z_j$, yet $S_H$ and $S_K$ are \emph{not} proportional---hence $H \not\sim_1 K$.
\end{theorem}

\begin{proof}
Define
\[
  D(z) := \begin{cases}
    \prod_{j=1}^m (z - z_j)^{n_j + 1}, & \text{if } 0 \in \{z_1, \dots, z_m\}, \\
    z \prod_{j=1}^m (z - z_j)^{n_j + 1}, & \text{if } 0 \notin \{z_1, \dots, z_m\},
  \end{cases}
\]
so $z \mid D(z)$ always holds and $\deg D = D_0 < N$. Pick $N$ distinct positive real numbers $a_1, \dots, a_N > 0$ (algebraic if all $z_j$ are algebraic), set $P(z) := \prod_{i=1}^N (a_i - z)$, and for small nonzero real $\lambda$ put $\widetilde P(z) := P(z) + \lambda D(z)$. Since $\deg D < N$ and $P$ has $N$ simple positive real roots, continuity of roots guarantees that $\widetilde P$ retains $N$ distinct positive real roots $\tilde a_1, \dots, \tilde a_N > 0$. The corresponding serial paths satisfy $S_H(z) = 1/P(z)$ and $S_K(z) = 1/\widetilde P(z)$. Because $D(0) = 0$, we have $\widetilde P(0) = P(0)$ and hence $S_H(0) = S_K(0)$ identically even when $0 \notin \{z_1,\dots,z_m\}$. Thus
\[
  \frac{S_H(z)}{S_H(0)} - \frac{S_K(z)}{S_K(0)} = \frac{\lambda P(0)\, D(z)}{P(z)\widetilde P(z)}
\]
is divisible by $(z - z_j)^{n_j+1}$ in the local ring at every $z_j$ (as $P(z_j), \widetilde P(z_j) > 0$), yet $\widetilde P/P = 1 + \lambda D/P$ is nonconstant, so $H \not\sim_1 K$ by Theorem~\ref{ch06:thm:context_equiv}.
\end{proof}

\begin{proposition}[Sharp Laurent-order requirement for independent series UV poles]\label{ch06:prop:uv_pole_bound}
If two independent blocks $H, E$ are joined in series in $D = 4 - 2\epsilon$ with Laurent expansions starting at $\epsilon^{-p}$ and $\epsilon^{-r}$, then $[EH]_0 = \sum_{j=-p}^r H_j E_{-j}$. Moreover, for every integer $r \ge 1$, there exists a convergent block $H_r$ and a degree-$1$ numerator $N_r$ whose series product with $r$ one-loop logarithmically divergent bubbles vanishes identically through $O(\epsilon^{r-1})$ in $H_r$ yet produces a nonzero non-$\cB$ finite part at $\epsilon^0$.
\end{proposition}

\begin{proof}
The series identity is Cauchy multiplication of Laurent series. For sharpness, attach to one vertex of a non-$\cB$ convergent block $G(\epsilon, s)$ from Theorem~\ref{ch06:thm:single_graph_d} a collection of $r+1$ single-vertex unit-mass vacuum polygons, the $j$-th ($1\le j\le r+1$) having $j+3$ unit-power propagators of momentum $l_j$ and scalar value $W_j(\epsilon)$ ($W_j(0) > 0$). By Euclidean Beta integration, $(\int l_j^2)/W_j = -(2-\epsilon)/(j+\epsilon)$. Setting $N_r := \sum_{j=1}^{r+1} [(-j)^r / \prod_{\ell\ne j}(\ell-j)] l_j^2$, partial fractions on $\epsilon^r/\prod_{j=1}^{r+1}(j+\epsilon)$ multiply $G(\epsilon, s)\prod_j W_j(\epsilon)$ by
\[
  -\frac{(2-\epsilon)\,\epsilon^r}{\prod_{j=1}^{r+1}(j+\epsilon)}
  = -\frac{2}{(r+1)!}\,\epsilon^r + O(\epsilon^{r+1}),
\]
which vanishes through $O(\epsilon^{r-1})$. Multiplying by $r$ logarithmically divergent bubbles (each starting at $\epsilon^{-1}$) yields the exact finite part $-\frac{2}{(r+1)!}(\prod_j W_j(0)) G(0, s) \notin \cB$.
\end{proof}

Set $t := \sqrt{-s}$ on $s < 0$ (and $t := \sqrt{-z}$ on each block). A \emph{differential record} of a convergent block $H$ specifies: (i) a nonzero polynomial-coefficient ODE $L(t, \partial_t)$ annihilating every entry of $\widehat{\cT}_d(H)$ (need not be minimal); (ii) a regular point $t_0 > 0$; and (iii) the first $\ord L$ derivatives (orders $0, \dots, \ord L - 1$) of each entry at $t_0$.

\begin{theorem}[Box-cutoff gluing of finite differential interfaces]\label{ch06:thm:diff_interface}
Given differential records of all inserted convergent blocks and a convergent ambient skeleton $\Gamma$, one can algorithmically construct a nonzero polynomial-coefficient ODE annihilating every entry of $\widehat{\cT}_d(\Gamma[\{H_a\}])$ by linear algebra over the base field alone, without inspecting the blocks' internal topologies. Moreover, for any class bounded by real integration dimension $n$, edge count $E$, simultaneous entry count $b$, and dot-product degree $d$, setting $D = 4E$, $C = n + 4d$, and choosing $N$ as the least power of $2$ satisfying
\begin{equation}\label{ch06:eq:W3}
  \binom{N+n}{n}\binom{N+3}{3}
  > b\binom{C + (2n + 1 + 2D)N + n + 2}{n+2},
\end{equation}
two blocks in this bounded class are equivalent if and only if they match the first $N$ derivatives at any $N+1$ distinct positive points $t_j$.
\end{theorem}

\begin{proof}
Write the $n$ real skeleton loop coordinates as $q = \rho x$ ($x \in [-1,1]^n$, $\rho > 0$) and collect all integrand entries (with Jacobian) into $G(t, \rho, x)$. Using the block ODEs to reduce derivatives of block outputs (expanding algebraic extensions in a basis), introduce $w_N(x) := \prod_{i=1}^n (1 - x_i^2)^N$ and solve the homogeneous constant-coefficient linear system for not-all-zero $P_\alpha = \sum_{i+j+k\le N} c_{\alpha ijk} t^i \rho^j \partial_t^k$:
\[
  \sum_{|\alpha|\le N} \partial_x^\alpha\bigl(w_N(x)\, P_\alpha(t,\rho,\partial_t)\, G(t,\rho,x)\bigr) = 0,
\]
without differentiating in $\rho$. Clearing denominators (degree $\le D = 4E$) produces $O(N^{n+2})$ equations in $\binom{N+n}{n}\binom{N+3}{3} = \Theta(N^{n+3})$ unknowns, guaranteeing a nontrivial solution for large $N$. Pick a nonzero $P_\beta$ of minimal $|\beta|$, multiply by $x^\beta$, and integrate over $[-1,1]^n$: all boundary terms differentiate $w_N$ fewer than $N$ times and vanish, leaving $P_\beta F_N = 0$ for $F_N(t,\rho) = \int_{[-1,1]^n} w_N G\,\dd^n x$. Writing $P_\beta = \rho^a L(t,\partial_t) + \sum_{j<a} \rho^j L_j$ ($L \ne 0$), dividing by $\rho^a$, pairing with $C_c^\infty$ test functions in $t$, and letting $\rho \to \infty$ yields $L F = 0$ by dominated convergence from~\eqref{ch06:eq:admissible}. Under the explicit degree bounds,~\eqref{ch06:eq:W3} ensures a common operator $L$ of order and degree at most $N$; among $N+1$ distinct positive points, the leading coefficient of $L$ is nonzero at least at one point, forcing global equality.
\end{proof}

Once a common annihilating operator $L(t, \partial_t)$ of order $r$ is found with physical initial-value matrix $\mathsf{J}$ at a regular point $t_0$, let $\cA_L \subseteq \C^r$ be the subspace of initial values giving solutions in $\cB$ and $\pi_L : \C^r \to \C^r/\cA_L$ the quotient map; then $K_0 = \ker\mathsf{J}$, $K_{\cB} = \ker(\pi_L\mathsf{J})$, and $r_{\cB} = \rank(\pi_L\mathsf{J})$.

\begin{theorem}[Lie--Kolchin completeness for integer-exponent Fuchsian systems]\label{ch06:thm:fuchs_nilpotent}
Let $L(t, \partial_t)$ be a nonzero rational-coefficient ODE of order $r$ on $\mathbb{P}^1_t$ (or pulled back along a nonconstant rational map $s = \varphi(t)$). Let $S \subset \mathbb{P}^1_t$ be the finite set containing all singularities and $\infty$, and assume every $p \in S$ is regular singular (or ordinary) with \emph{all local indicial exponents in $\Z$} (allowing repeated roots, resonances, logarithms, and apparent singularities). Write $Y = (F, \partial_t F, \dots, \partial_t^{r-1} F)^T$ with companion connection $\nabla b = \dd b - A b$. At each $p \in S$, put $x = t - p$ (or $x = 1/t$ for $p = \infty$), transform $Y$ by $T_p$ to $((x\partial_x)^i F)_{0\le i < r}$ so $\dd(T_p Y) = (R_p \frac{\dd x}{x} + \text{holomorphic}) T_p Y$, and set $m_p := \max(0, -\min\Spec R_p)$. Define $B_{-1} := 0$ and, given a basis $\{c_\ell\}$ of $B_{j-1}$, let $B_j$ be the space of rational columns $b \in \C(t)^r$ regular off $S$ with $\ord_p(T_p b) \ge -m_p$ ($p\in S$) solving
\begin{equation}\label{ch06:eq:Z2}
  \nabla b = \sum_\ell \sum_{a\in S\setminus\{\infty\}} \lambda_{\ell a}\, c_\ell\, \frac{\dd t}{t - a}
  \qquad (\lambda_{\ell a} \in \C).
\end{equation}
Then $\cA_L = \operatorname{ev}_{t_0}(B_{r-1})$ captures \emph{all} solutions of $L$ in the fraction field $\cB = \operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$, and every such solution automatically lies in $\mathrm{MPL}_{\mathrm{alg}}$ as a $\C(t)$-linear combination of finite hyperlogarithms in $\dd t/(t-a)$. In particular, if a global rational gauge gives $\dd Y = \sum_a R_a \frac{\dd t}{t-a} Y$ with every $R_a$ and $R_\infty := -\sum_a R_a$ nilpotent, then all $m_p = 0$ and $V_{-1} = 0$, $V_j = \bigcap_a R_a^{-1}(V_{j-1})$, $\cA_L = V_{r-1}$.
\end{theorem}

\begin{proof}
\emph{Step 1 (Lie--Kolchin unipotency).}
Let $F \in \cB$ solve $L(F) = 0$. Since $\cB$ is closed under $\partial_t$, all entries of $Y$ lie in $\cB$. Let $W \subseteq \operatorname{Sol}(\nabla)$ ($\dim W = d \le r$) be the $\pi_1(\mathbb{P}^1_t\setminus S, t_0)$-invariant span of branches of $Y$, with monodromy image $G_W \subset \mathrm{GL}(W)$. By Lemma~\ref{ch06:lem:monodromy}, $G_W$ is virtually solvable, so $\overline{G_W}^{\circ}$ is connected and solvable. Because every $p \in S$ is regular singular with all indicial exponents in $\Z$, Frobenius--Deligne theory asserts that the eigenvalues of the local monodromy $M_p \in G_W$ are $\exp(2\pi i\rho)$ for $\rho \in \Spec(R_p) \subset \Z$, so every eigenvalue of $M_p$ is $1$ and $M_p$ is unipotent. Setting the nilpotent logarithm $N_p := \log M_p = \sum_{k=1}^{d-1}\frac{(-1)^{k-1}}{k}(M_p - I)^k$, the polynomial morphism $z \mapsto \exp(z N_p)$ sends the Zariski-dense subset $\Z \subset \mathbb{A}^1_\C$ into $\langle M_p\rangle \subseteq \overline{G_W}$, so its connected image lies in $\overline{G_W}^{\circ}$ and thus $M_p \in \overline{G_W}^{\circ}$. Because $\mathbb{P}^1_t\setminus S$ has genus $0$, the local loops generate $\pi_1(\mathbb{P}^1_t\setminus S, t_0)$, giving $G_W \subseteq \overline{G_W}^{\circ}$, so $\overline{G_W}$ is connected and solvable. By the Lie--Kolchin theorem, $G_W$ preserves a complete flag $0 = W_{-1} \subset W_0 \subset \cdots \subset W_{d-1} = W$. Since every unipotent generator $M_p$ acts as $1$ on each $1$-dimensional quotient $W_k/W_{k-1}$, all of $G_W$ is strictly upper-triangular (unipotent) in a flag-adapted basis.

\emph{Step 2 (Nilpotent logarithmic model).}
Form the $r\times d$ flag-adapted matrix $\mathbf{Y}(t) = (Y_1, \dots, Y_d)$ with $T_\gamma\mathbf{Y} = \mathbf{Y} U_\gamma$ ($U_\gamma$ upper-triangular unipotent; $U_{\gamma_1\cdot\gamma_2} = U_{\gamma_2}U_{\gamma_1}$). Let $\omega_a := \dd t/(t-a)$ for $a \in S\setminus\{\infty\}$. For strictly upper-triangular constant $d\times d$ matrices $\Lambda_a$, put $\Omega := \sum_a \Lambda_a\omega_a$ and
\[
  \Phi(t) := I_d + \sum_{k=1}^{d-1}\sum_{a_1,\dots,a_k}
  \left(\int_{t_0}^t \omega_{a_1}\cdots\omega_{a_k}\right)\Lambda_{a_1}\cdots\Lambda_{a_k},
\]
satisfying $\Phi(t_0) = I_d$, $\dd\Phi = \Phi\Omega$, and $T_\gamma\Phi = \mathbf{M}_\gamma(\Lambda)\Phi$ with $\mathbf{M}_{\gamma_1\cdot\gamma_2} = \mathbf{M}_{\gamma_1}\mathbf{M}_{\gamma_2}$. On each simple counterclockwise generator $\gamma_a$, $\int_{\gamma_a}\omega_b = 2\pi i\,\delta_{ab}$, so solving $\mathbf{M}_{\gamma_a}(\Lambda) = U_{\gamma_a}^{-1}$ recursively along superdiagonals $s = 1, \dots, d-1$ determines unique strictly upper-triangular $\Lambda_a$ with $\mathbf{M}_\gamma(\Lambda) = U_\gamma^{-1}$ for every $\gamma \in \pi_1(\mathbb{P}^1_t\setminus S, t_0)$.

\emph{Step 3 (Rational descent and pole-order induction).}
Set $C(t) := \mathbf{Y}(t)\Phi(t)$. Then $T_\gamma C = (\mathbf{Y}U_\gamma)(U_\gamma^{-1}\Phi) = C$, so $C$ is single-valued and holomorphic on $\mathbb{P}^1_t\setminus S$ with moderate growth at every $p \in S$, hence $C(t) \in \C(t)^{r\times d}$ regular off $S$. Moreover $\nabla C = (\nabla\mathbf{Y})\Phi + \mathbf{Y}\dd\Phi = C\Omega$, so its columns satisfy $\nabla c_j = \sum_{\ell=1}^{j-1}\sum_a (\Lambda_a)_{\ell,j}\, c_\ell\,\omega_a$. Inductively suppose $\ord_p(T_p c_\ell) \ge -m_p$ for $\ell < j$. If $\ord_x(T_p c_j) = -l$ with $l > m_p$ and leading term $v_0 \ne 0$, then the left-hand side $\widetilde\nabla(T_p c_j)$ has leading coefficient $(-lI - R_p)v_0 \ne 0$ (since $-l < -m_p \le \min\Spec R_p$) at pole order $l+1$, whereas the right-hand side has pole order at most $m_p + 1 < l+1$, a contradiction. Thus $c_j \in B_{j-1}$ for all $j \le d \le r$, and $Y(t_0) = C(t_0) \in \operatorname{ev}_{t_0}(B_{r-1})$.

\emph{Step 4 (Reverse inclusion and nilpotent-residue specialization).}
Conversely, a flag-adapted basis matrix $C(t)$ of $B_0 \subseteq \cdots \subseteq B_{r-1}$ ($\dim B_{r-1} = D$) obeys $\nabla C = C\Omega$ with strictly upper-triangular $\Lambda_a$ whose products of length $\ge r$ vanish. Forming the terminating $\Phi(t)$ of size $D\times D$, we have $(I_D - \Phi(t))^r = 0$, so $\Phi(t)^{-1} = \sum_{k=0}^{r-1}(I_D - \Phi(t))^k$ has entries in $\mathrm{MPL}_{\mathrm{alg}}$ and satisfies $\dd(\Phi^{-1}) = -\Omega\Phi^{-1}$. Thus $\mathbf{Y}(t) = C(t)\Phi(t)^{-1}$ solves $\nabla\mathbf{Y} = 0$ in $\mathrm{MPL}_{\mathrm{alg}} \subset \cB$ with $\mathbf{Y}(t_0) = C(t_0)$. In a globally logarithmic nilpotent-residue gauge, $m_p = 0$ and $T_p = I$, so Liouville's theorem forces every $b \in B_j$ to be constant, reducing~\eqref{ch06:eq:Z2} to $V_j = \bigcap_a R_a^{-1}(V_{j-1})$.
\end{proof}

\begin{remark}[Explicit resonant regular-singular ODE counterexample]\label{ch06:rem:resonant}
For resonant regular-singular systems (two indicial exponents differing by a nonzero integer), the local monodromy $M_p$ need \emph{not} equal $\exp(2\pi i R_p)$; only its eigenvalues satisfy $\Spec(M_p) = \exp(2\pi i \Spec R_p)$. A concrete counterexample is
\begin{equation}\label{ch06:eq:resonant_ode}
  y'' - \frac{y'}{t-1} + \frac{y}{t(t-1)} = 0,
\end{equation}
which has fundamental solutions $y_1(t) = t$ and $y_2(t) = 1 + t\log t$. (Indeed, $y_1'' - \frac{y_1'}{t-1} + \frac{y_1}{t(t-1)} = -\frac{1}{t-1} + \frac{1}{t-1} = 0$, and $y_2' = 1 + \log t$, $y_2'' = \frac{1}{t}$, giving $\frac{1}{t} - \frac{1+\log t}{t-1} + \frac{1+t\log t}{t(t-1)} = \frac{(t-1) - t - t\log t + 1 + t\log t}{t(t-1)} = 0$.) At $t = 0$, the local residue matrix in the Frobenius basis is $R_0 = \diag(0,1)$, so $\exp(2\pi i R_0) = I$, whereas analytic continuation around $t = 0$ sends $\log t \mapsto \log t + 2\pi i$ and yields the nontrivial unipotent monodromy $M_0 : (y_1, y_2) \mapsto (y_1, y_2 + 2\pi i y_1) \ne I$. Step~1 of Theorem~\ref{ch06:thm:fuchs_nilpotent} relies solely on the eigenvalue identity $\Spec(M_p) = \{1\}$ (unipotency), never on $M_p = \exp(2\pi i R_p)$.
\end{remark}

\section{Worked Low-Loop Examples and Exact Verification Checks}\label{ch06:sec:examples}

We begin with two completely hand-computable low-loop examples illustrating why neither scalar responses nor first moments alone suffice, followed by exact symbolic verification checks from~\cite{Yu2027TwoTerminal}.

\begin{example}[Hand-computable single line and two-scaled parallel pair]\label{ch06:ex:hand_lowloop}
\begin{enumerate}
  \item \textbf{Single massive line ($m > 0$):} For a single propagator of mass $m$ carrying momentum $k$ ($z = k^2$), we have
  \[
    S(z) = \frac{1}{m^2 - z}, \qquad I_1(z) = \frac{1}{m^2 - z}, \qquad T_{11}(z) = \frac{k^2}{m^2 - z} = \frac{z}{m^2 - z}.
  \]
  Hence $S(0) = m^{-2}$, the normalized $d=1$ interface is
  \[
    \widehat{\cT}_1 = \left(\frac{m^2}{m^2 - z},\; \frac{m^2}{m^2 - z},\; \frac{m^2 z}{m^2 - z}\right),
  \]
  and the distributional contact identity~\eqref{ch06:eq:contact_delta} reads $m^2 S(z) - T_{11}(z) = (m^2 - z)/(m^2 - z) = 1$. Two single lines of distinct masses $m_1 \ne m_2$ are both rational functions (trivial modulo $\cB$), yet $\widehat{\cT}_1$ separates them immediately.

  \item \textbf{Two-scaled parallel pair $B(m_0)$ (why $(S, I)$ does not suffice):} Let $B(m_0)$ be the parallel composition of two identical three-line serial paths of mass $m_0$, carrying total Euclidean momentum $k_E$ ($z = -|k_E|^2$). Denote the branch flows by $q_E$ and $k_E - q_E$, and mark one edge on each branch. At $z = 0$, putting $u = |q_E|^2$ (measure $\dd^4 q_E/\pi^2 = u\,\dd u$) gives the exact Euclidean Beta integrals
  \begin{align*}
    S(0) &= \int_0^\infty \frac{u\,\dd u}{(u + m_0^2)^6}
          = m_0^{-8}\,\mathrm{B}(2, 4) = \frac{1!\,3!}{5!}\,m_0^{-8} = \frac{1}{20}\,m_0^{-8}, \\
    T_{11}(0) &= -\int_0^\infty \frac{u^2\,\dd u}{(u + m_0^2)^6}
               = -m_0^{-6}\,\mathrm{B}(3, 3) = -\frac{2!\,2!}{5!}\,m_0^{-6} = -\frac{1}{30}\,m_0^{-6},
  \end{align*}
  where the minus sign on $T_{11}(0)$ reflects Minkowski signature $\ell_1^2 = -|q_E|^2$. Thus
  \[
    \frac{T_{11}(0)}{S(0)}\bigg|_{B(m_0)} = -\frac{2}{3}\,m_0^2, \qquad
    \frac{T_{11}(0)}{S(0)}\bigg|_{B(2m_0)} = -\frac{8}{3}\,m_0^2,
  \]
  differing by an exact factor of $4$. Meanwhile, branch-exchange symmetry $q_E \leftrightarrow k_E - q_E$ forces $I_1(z)/S(z) = I_2(z)/S(z) = 1/2$ identically for \emph{both} $B(m_0)$ and $B(2m_0)$. Placing $B(m_0)$ and $B(2m_0)$ in series and marking one branch in the first vs.\ second block yields identical $S$ and $I/S$, yet distinct $T/S$, proving that $(S, I)$ alone cannot capture context equivalence even at $d = 1$.
\end{enumerate}
\end{example}

\begin{example}[Bridge orientation, composition, finite-jet collision, and Fuchsian checks]\label{ch06:ex:ch06_checks}
Exact symbolic and rational verification scripts accompanying~\cite{Yu2027TwoTerminal} certify the following instances (consistency checks illustrating, not replacing, the analytic proofs above):
\begin{enumerate}
  \item \textbf{Asymmetric subdivided Wheatstone bridge:} Outer parameters $\alpha, \beta, \gamma, \delta$ and subdivided central bridge $r = r_1 + r_2$ (ensuring quadratic-moment convergence) yield $U = AB + r(A+B)$ and $i_{\mathrm{bridge}} = AB(x-y)/U$ ($A = \alpha + \beta$, $B = \gamma + \delta$, $x = \beta/A$, $y = \delta/B$). Reversing bridge orientation leaves $S(z), T(z)$ invariant while flipping $I(z) \mapsto -I(z)$. At masses $(3,3,2,5; 4,6)$, $S(0) = 5.4164\times 10^{-4}$ and $I(0)/S(0) = +0.04276313$.
  \item \textbf{5-block, 17-edge composition:} Direct 17-edge Kirchhoff inversion agrees identically over $\Q$ with Proposition~\ref{ch06:prop:compose_laws} block composition: $U = 5137732050075509/91683900000$ and $R = 4201376548472652/5137732050075509$, matching all $17$ currents and all $289$ entries of $G_{ef}$.
  \item \textbf{Finite-jet collision ($z=0$ fix):} For $P(z) = \prod_{k=1}^8(k-z)$, $D(z) = z^4(z+1)^3$, and $\widetilde P = P + 10^{-5}D$, both polynomials retain $8$ distinct positive real roots, all derivatives match at $z = 0$ (orders $0$--$3$) and $z = -1$ (orders $0$--$2$), while at $z = 1/2$ the ratio is $3753750000/3753750001 \ne 1$. For $0 \notin \{-1,-2\}$, taking $D(z) = z(z+1)^3(z+2)^3$ and $\lambda = 10^{-6}$ preserves $S_H(0) = S_K(0)$ identically, matches normalized derivatives through order $2$ at both $-1$ and $-2$, and separates at $z = 1/2$.
  \item \textbf{UV-pole sharpness ($r=1,2,3,4$):} Symbolic summation confirms $\sum_{j=1}^{r+1} c_j(-(2-\epsilon)/(j+\epsilon)) = -(2-\epsilon)\epsilon^r/\prod_{j=1}^{r+1}(j+\epsilon) = -\frac{2}{(r+1)!}\epsilon^r + O(\epsilon^{r+1})$.
  \item \textbf{Order-4 Fuchsian projection:} For $((1-t^2)\theta^2 - 2t^2\theta - t^2)\theta^2 F = 0$ ($\theta = t\partial_t$, local exponents $(0,0,0,0)$ at $0$, $(0,1,2,2)$ at $\pm 1$, $(0,0,1,1)$ at $\infty$), $Z = \theta^2 F$ satisfies the complete elliptic integral equation and $F \in \cB \iff Z = 0$. At $t_0 = 2$, the obstruction rows are $(0,2,4,0)$ and $(0,2,12,8)$; individual non-$\cB$ vectors $v_1 = (0,0,1,0)^T$ and $v_2 = (0,1,-3/2,1/2)^T$ sum to $v_1 + v_2 \in \cA_L$, matching the exact jet of $2\log(t/2)$.
\end{enumerate}
\end{example}

\begin{remark}[Scope of Theorem~\ref{ch06:thm:context_equiv}]
Theorem~\ref{ch06:thm:context_equiv} assumes strict $D=4$, positive masses ($c_H^2 > 0$), strict convergence~\eqref{ch06:eq:admissible}, and the full jointly admissible ambient class (including parallel reference copies and branch-entering momentum $q$). In the massless limit $c_H = 0$, single-scale unit-power two-point graphs satisfy $K_{\cB} = V$ identically, and nested series-parallel massless blocks shift the equivalence interface to Laurent-order and pole-multiplicity tuples $(L, N, v, \cM, \cQ)$ (Chapter~\ref{ch:numerator_kernels}). Extending necessity detectors to multi-terminal blocks ($m \ge 3$), overlapping minimal-subtraction divergences, and higher-genus Fuchsian bases remains open.
\end{remark}

\chapter{Numerator Kernels, Exact Quotient Ranks, and Physical Visibility}\label{ch:numerator_kernels}

Chapter~\ref{ch:context_equiv} varied the ambient context and proved that normalized contracted moment germs $\widehat{\cT}_d(H)$ form a complete contextual invariant. This chapter turns to \emph{exact full-uncut numerator-kernel rank formulas} and \emph{structural physical-visibility theorems} across broad infinite families of Feynman graphs: decorated two-branch blocks at arbitrary degree $d$, subdivided primitive-logarithmic graphs and auxiliary graphic matroids, unsubdivided tensor tables and two-mass $K_{3,n}$ graphs, multi-loop cut kernels and minimal $T$-join Picard--Vessiot theory, cross-numerator Weyl/Gram gluing and wheel odd-$\zeta$ extraction, massless $K_{3,n}$ and marked-arm spectator exchange, and fixed-dimension direction/stress-rank visibility criteria. The single-off-shell and on-shell QED four-photon physics case studies are deferred to Chapter~\ref{ch:qed_bound}; only the underlying structural numerator and visibility theorems appear here.

\section{Domains of $K_0$, $K_{\cB}$, and $r_{\cB}$ versus Other Integral Counts}\label{ch07:sec:domains}

Recall from Definition~\ref{ch06:def:bg_kernels} that for a finite-dimensional $\C$-vector space $V_G$ of labelled constant-coefficient numerator polynomials and a linear evaluation map $I_G : V_G \to \cH$ producing the full uncut integral as a function of an external invariant $s$ (or $t = p^2$), we define
\[
  K_0(I_G) := \ker I_G, \qquad
  K_{\cB}(I_G) := I_G^{-1}(\cB), \qquad
  r_{\cB}(I_G) := \dim_\C\bigl(V_G / K_{\cB}(I_G)\bigr) = \dim_\C V_G - \dim_\C K_{\cB}(I_G),
\]
where $\cB = \operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$ contains all complex constants $\C$. Because $\cB$ is fixed as a background field over $\C$, $r_{\cB}(I_G)$ must never be conflated with the IBP master-integral count over $\C(s)$~\cite{ChetyrkinTkachov1981,Laporta2000} or with maximal-cut ranks (Table~\ref{ch06:tab:rank_distinctions}).

We also distinguish two computational costs: (i) \emph{combinatorial/algebraic dimension and $K_{\cB}$-basis computation}, which uses only graph structure, mass sets, and normal-form elimination with zero loop integration; and (ii) \emph{vacuum-integral-dependent contact-term elimination}, which refines the spectator-contact subspace inside $K_{\cB}$ down to an explicit basis of $K_0$ and requires evaluating finitely many convergent vacuum moments.

\section{Decorated Two-Branch Blocks at Arbitrary Degree $d$}\label{ch07:sec:decorated}

Fix $d \ge 1$ and place a two-branch block $H$ into the bounded-loop detector of Theorem~\ref{ch06:thm:single_graph_d} (parameters $a > b > 0$, one-loop bubble $D(k^2)$ with $l \ge d$ distinct masses per branch). The two parallel branches of $H$ carry momenta $q$ and $k - q$. Branch~1 carries at least $d + 2$ single propagators in series with pairwise distinct positive masses $L$ in series with a strictly convergent scalar decoration $Q_L(\xi)$ ($\xi = q^2$); Branch~2 carries at least $d + 2$ single propagators in series with pairwise distinct positive masses $R$ in series with a strictly convergent scalar decoration $Q_R(\eta)$ ($\eta = (k-q)^2$). Empty decorations correspond to $Q \equiv 1$ ($c_Q = +\infty$). Put $L_- := \min L$, $L_+ := \max L$, $R_- := \min R$, $R_+ := \max R$, and let $c_Q$ be a common lower bound on the minimum cut capacities of both decorations. Impose the \emph{spectral gap condition}
\begin{equation}\label{ch07:eq:gap_P1}
  c_Q + \min(L_-, R_-) > L_+ + R_+,
\end{equation}
together with $c_H = L_- + R_- > 2a + 2b$ and~\eqref{ch06:eq:D_masses}.

Let $V_d$ be the space of constant-coefficient polynomials of total degree at most $d$ in the six independent Lorentz invariants $s = P^2$, $z = k^2$, $X = P\cdot k$, $\xi = q^2$, $\eta = (k-q)^2$, and $Y = P\cdot q$, so $\dim_\C V_d = \binom{d+6}{6}$. Set
\[
  U := L \setminus R, \quad V := R \setminus L, \quad C := L \cap R, \quad
  h := |U| + |V|, \quad P_S(x) := \prod_{m\in S} (m^2 - x).
\]
For fixed $k$, let $\mathsf{A}$ denote the rotational average over the three-dimensional subspace orthogonal to $k$ (on the Euclidean sheet, continued algebraically). With $u := (z + \xi - \eta)/2$,
\begin{equation}\label{ch07:eq:ang_avg}
  \mathsf{A}(Y^j) = \sum_{2r \le j} \binom{j}{2r}\frac{(X u / z)^{j-2r}}{2r + 1}
  \Bigl[(s - X^2/z)(\xi - u^2/z)\Bigr]^r.
\end{equation}
Define the on-shell averaged polynomial $B_N(s, z, \xi, \eta) := \mathsf{A}(N)\big|_{X = (s + z - b^2)/2}$.

\begin{theorem}[Decorated two-branch rank for proportional decorations]\label{ch07:thm:decorated_pair}
Assume the decorations are proportional: $Q_L(\xi) = c_0 Q(\xi)$ and $Q_R(\eta) = Q(\eta)$ for a nonzero constant $c_0$ (without loss of generality $c_0 = 1$). Under~\eqref{ch07:eq:gap_P1} and~\eqref{ch06:eq:D_masses}, a numerator $N \in V_d$ yields a full uncut integral in $\cB$ if and only if
\begin{equation}\label{ch07:eq:pair_iff}
  B_N(s, z, \xi, \eta) = P_U(\xi)\, P_V(\eta)\, G(s, z, \xi, \eta), \qquad
  G(s, z, \eta, \xi) = -G(s, z, \xi, \eta),
\end{equation}
where $G$ is a polynomial in $(\xi, \eta)$ with coefficients in $\C[s, z, z^{-1}]$. Defining (empty sums and negative binomials equal to $0$)
\begin{equation}\label{ch07:eq:Fd_Ae}
  F_d := \binom{d+4}{4} + \binom{d+3}{4}, \qquad
  A_e := \sum_{\substack{1 \le r \le e \\ r\ \mathrm{odd}}} \binom{e - r + 3}{3}
       + \sum_{\substack{j \ge 1,\; r \ge 0,\; j+r \le e \\ j+r\ \mathrm{odd}}} \binom{e - j - r + 2}{2},
\end{equation}
the exact full-uncut quotient rank and kernel dimensions are
\begin{equation}\label{ch07:eq:pair_ranks}
  r_d = F_d - A_{d-h}, \qquad
  \dim_\C K_{\cB} = \binom{d+6}{6} - r_d, \qquad
  \dim_\C K_0 = \binom{d+6}{6} - r_d - d.
\end{equation}
Beyond spectator cancellation and angularly vanishing directions, the minimum dot-product degree of an exchange-odd cancellation is $d_{\min} = h + 1$.
\end{theorem}

\begin{proof}
\emph{Step 1 (Characterization~\eqref{ch07:eq:pair_iff}).}
By Theorem~\ref{ch06:thm:single_graph_d}, $I_N \in \cB$ holds if and only if $F(s, z) = \int_H B_N \equiv 0$ identically in $(s, z)$. Fix generic negative real $z$ and put $B(s, z, \xi, \eta) := z^d B_N(s, z, \xi, \eta)$, a polynomial of total degree at most $d$ in $(\xi, \eta)$ with coefficients in $\C[s, z]$. Since $|L|, |R| \ge d + 2$, exact partial fractions give
\begin{equation}\label{ch07:eq:pf_LR}
  \frac{B(s, z, \xi, \eta)}{P_L(\xi) P_R(\eta)}
  = \sum_{m\in L,\, n\in R}
    \frac{\ell_{L,m}\,\ell_{R,n}\, B(s, z, m^2, n^2)}{(m^2 - \xi)(n^2 - \eta)},
  \qquad \ell_{S,m} := \prod_{j\in S\setminus\{m\}}(j^2 - m^2)^{-1},
\end{equation}
with zero polynomial remainder. Multiply by $Q(\xi)Q(\eta)$ and integrate over $q$, subtracting each pair's Euclidean zero-momentum value at a common cutoff; the sum of coefficients $\sum_{m,n} \ell_{L,m}\ell_{R,n}B(s,z,m^2,n^2)$ vanishes identically because $|L|, |R| \ge d + 2$, removing the cutoff completely. By~\eqref{ch07:eq:gap_P1}, taking the local loop difference around each normal threshold $t = (m+n)^2$ extracts solely the pairs summing to $t$:
\begin{equation}\label{ch07:eq:pair_merge}
  \sum_{\substack{m\in L,\, n\in R \\ (m+n)^2 = t}}
  \ell_{L,m}\,\ell_{R,n}\, Q(m^2) Q(n^2)\, B(s, z, m^2, n^2)\sqrt{z - (m-n)^2} = 0.
\end{equation}
Distinct unordered pairs sharing $m + n$ have distinct squared differences $(m - n)^2$, so analytic continuation around each $(m - n)^2$ separates every unordered pair $\{m, n\}$. If $m \in U = L\setminus R$, the reverse pair is absent, forcing $B(s,z,m^2,n^2) = 0$ for all $n \in R$; since $|R| \ge d + 2 > d$, $(m^2 - \xi) \mid B$, and symmetrically $(n^2 - \eta) \mid B$ for all $n \in V$. Hence $B = P_U(\xi) P_V(\eta) \widetilde G$ with $\deg_{\xi,\eta}\widetilde G \le e := d - h$ ($\widetilde G \equiv 0$ if $e < 0$). For $(m, n) \in C \times C$, we have $\ell_{L,m}P_U(m^2) = \ell_{C,m}$, $\ell_{R,n}P_V(n^2) = \ell_{C,n}$, and $Q(m^2)Q(n^2) = Q(n^2)Q(m^2)$, reducing~\eqref{ch07:eq:pair_merge} to $\widetilde G(s,z,m^2,n^2) + \widetilde G(s,z,n^2,m^2) = 0$ on $C^2$. Since $|C| \ge d + 2 - \min(|U|, |V|) \ge e + 2 > e$, bivariate interpolation forces $\widetilde G(s,z,\eta,\xi) = -\widetilde G(s,z,\xi,\eta)$, giving~\eqref{ch07:eq:pair_iff}. The converse follows by exchanging $q \mapsto k - q$ in the symmetric measure $P_C(\xi)^{-1}P_C(\eta)^{-1}Q(\xi)Q(\eta)$.

\emph{Step 2 (Normal form and dimension counts).}
Set $V_0 := Y - X/2$, $w := (\xi - \eta)/2$, $c := (\xi + \eta)/2 - z/4$, $A_{\mathrm{av}} = Xw/z$, $B_{\mathrm{av}} = (s - X^2/z)(c - w^2/z)$, $C_0 := z(A_{\mathrm{av}}^2 - B_{\mathrm{av}}) = sw^2 + cX^2 - zsc$, and $M_j := \mathsf{A}(V_0^j)\big|_{X=(s+z-b^2)/2}$. Uniform averaging over the direction cosine on $[-1,1]$ gives $M_j = [(A_{\mathrm{av}} + \sqrt{B_{\mathrm{av}}})^{j+1} - (A_{\mathrm{av}} - \sqrt{B_{\mathrm{av}}})^{j+1}]/[2(j+1)\sqrt{B_{\mathrm{av}}}]$, $M_0 = 1$, and direct expansion verifies the three-term angular-zero relations (last term omitted at $j = 0$)
\begin{equation}\label{ch07:eq:Gj_rel}
  G_j := (j+2) z V_0^{j+1} - 2(j+1) X w V_0^j + j C_0 V_0^{j-1}, \qquad \mathsf{A}(G_j) \equiv 0 \quad (j \ge 0).
\end{equation}
Dividing $N \in V_d$ by $D_b = 2X - s - z + b^2$ and reducing all $zV_0^{j+1}$ terms downward using~\eqref{ch07:eq:Gj_rel} puts $B_N$ into the canonical form
\[
  B_N = P_0(s, z, \xi, \eta) + \sum_{j=1}^{d} P_j(s, \xi, \eta)\, M_j, \qquad \deg P_j \le d - j.
\]
Uniqueness follows from the leading pole $[z^{-j}] M_j = \frac{2^j}{j+1}\bigl(\frac{(s-b^2)(\xi-\eta)}{4}\bigr)^j \ne 0$, recovering $P_d, \dots, P_1, P_0$ sequentially. Counting monomials gives $\binom{d+4}{4} + \sum_{j=1}^d \binom{d-j+3}{3} = \binom{d+4}{4} + \binom{d+3}{4} = F_d$.

\emph{Step 3 (Three-part kernel basis and contact terms).}
Since $P_U P_V$ is coprime to $[z^{-j}]M_j$, divisibility $P_U P_V \mid z^d B_N$ descends layer by layer to every $P_j$, mapping the quotient to degree $e = d - h$. Put $t_{\xi\eta} := \xi + \eta$ and $y_{\xi\eta} := \xi - \eta$. Under $q \leftrightarrow k - q$, we have $y_{\xi\eta} \mapsto -y_{\xi\eta}$, $V_0 \mapsto -V_0$, and $M_j \mapsto (-1)^j M_j$, so $P_0$ retains odd powers $r$ of $y_{\xi\eta}$ ($\binom{e-r+3}{3}$ monomials in $(s, z, t_{\xi\eta})$) and $P_j$ ($j \ge 1$) retains powers $r$ with $j + r$ odd ($\binom{e-j-r+2}{2}$ monomials in $(s, t_{\xi\eta})$). Summing counts gives $A_{d-h}$. The explicit three-part basis of $K_{\cB}$ is:
\begin{enumerate}
  \item[(i)] spectator-contact polynomials $D_b\cdot \mu$ ($\deg\mu \le d - 1$);
  \item[(ii)] angularly vanishing lifts $G_j\cdot \nu$ ($0 \le j \le d-2$, $\nu \in \C[s, z, t_{\xi\eta}, y_{\xi\eta}]$, $\deg\nu \le d-j-2$);
  \item[(iii)] exchange-odd lifts $P_U(\xi)P_V(\eta)V_0^j\cdot \tau$ matching the layers of $A_{d-h}$.
\end{enumerate}
Families (ii) and (iii) vanish identically in the full uncut integral ($K_0$). Family~(i) maps onto $\operatorname{span}\{E(s) s^j : 0 \le j \le d-1\}$ via $D_b, sD_b, \dots, s^{d-1}D_b \mapsto V_{\mathrm{vac}} E(s)(1, s, \dots, s^{d-1})$ with $V_{\mathrm{vac}} > 0$, proving $\dim(K_{\cB}/K_0) = d$ and~\eqref{ch07:eq:pair_ranks}. Refining family~(i) down to an explicit basis of $K_0$ requires subtracting $\sum_{j=0}^{d-1} c_j(T) s^j D_b$, where the $d$ ratios $c_j(T) = V_{\mathrm{vac}}^{-1}[s^j]\int \frac{\dd^4 k}{i\pi^2} A_0 D \int_H T$ are convergent vacuum integrals (not needed for $\dim K_0$, $\dim K_{\cB}$, or the $K_{\cB}$-basis). Finally, $A_0 = 0$ and $A_1 = 2$ (witnessed by $P_U P_V(\xi-\eta)$ and $P_U P_V(Y - X/2)$), so $d_{\min} = h + 1$.
\end{proof}

\begin{theorem}[One-sided Pick obstruction and loopy $w(J)=1$ criterion]\label{ch07:thm:decorated_pick}
Keep the setting of Theorem~\ref{ch07:thm:decorated_pair}, but allow distinct decorations $Q_L, Q_R$ whose ratio $T(x) := Q_L(x)/Q_R(x)$ (swapping branches if necessary) is a non-rational \emph{Pick (Herglotz) function} ($\operatorname{Im} T(z) > 0$ on $\mathbb{H}$, real-analytic and strictly positive on $(-\infty, \max(L_+, R_+)^2]$). Then all exchange-odd cancellations vanish:
\begin{equation}\label{ch07:eq:pick_V1}
  K_{\cB} = \{N \in V_d : B_N \equiv 0\}, \quad
  r_d = F_d, \quad
  \dim_\C K_{\cB} = \binom{d+6}{6} - F_d, \quad
  \dim_\C K_0 = \dim_\C K_{\cB} - d,
\end{equation}
even when $L = R$ ($h = 0$). Graph-theoretically, this holds whenever both branches share identical high-capacity decorations and \emph{one} branch carries an extra positive-mass strictly scalar-convergent two-terminal block $J$ (respecting~\eqref{ch07:eq:gap_P1}) with $\ell(J) \ge 1$ and $w(J) = |E_J| - 2\ell(J) = 1$.
\end{theorem}

\begin{proof}
Repeating~\eqref{ch07:eq:pf_LR}--\eqref{ch07:eq:pair_merge} eliminates $U, V$ and leaves $G(x,y)$ ($\deg G \le e = d - h$) obeying $T(x_i)G(x_i,x_j) + T(x_j)G(x_j,x_i) = 0$ on $C^2$. Diagonal evaluation gives $G(x,x) \equiv 0$; factoring $G(x,y) = (x-y)H(x,y)$ ($\deg H \le e-1$) yields $T(x_i)H(x_i,x_j) = T(x_j)H(x_j,x_i)$. If $H \not\equiv 0$, let $j = \deg_y H$, $A(x) = [y^j]H(x,y) \not\equiv 0$ ($\deg A \le p := e - 1 - j$, $q := j$, $p + q = e - 1$), and extract the $y^j$-coefficient by a linear functional on $C$ to obtain $T(x_i)A(x_i) = B(x_i)$ on $C$ with $\deg B \le q$, $B \not\equiv 0$. Replacing $(T,A,B)$ by $(-1/T, B, -A)$ if $p > q$, assume $p \le q$. Picking $N = p + q + 2 = e + 1 \le |C|$ distinct nodes $x_i \in C$ and setting $P(t) = \prod_{i=1}^N (t - x_i)$, the Herglotz representation $T(z) = \alpha_0 + \beta_0 z + \int_\gamma^\infty [(t-z)^{-1} - t/(1+t^2)]\,\dd\mu(t)$ ($\beta_0 \ge 0$, $\gamma > \max x_i$, $\operatorname{supp}\mu$ infinite since $T$ is non-rational) gives
\[
  0 = \sum_{i=1}^N \frac{\overline{A(x_i)} B(x_i)}{P'(x_i)}
    = \sum_{i=1}^N \frac{|A(x_i)|^2 T(x_i)}{P'(x_i)}
    = \beta_0\,\mathbf{1}_{2p+1=N-1}\bigl|[x^p]A\bigr|^2
      + \int_\gamma^\infty \frac{|A(t)|^2}{P(t)}\,\dd\mu(t) > 0,
\]
a contradiction (the left side vanishes as $\deg(\overline{A}B) \le N-2$, while the integral is strictly positive because $P(t) > 0$, $\operatorname{supp}\mu$ is infinite, and $A$ has finitely many roots). Hence $H \equiv 0$, giving~\eqref{ch07:eq:pick_V1}.

For the graph criterion, when $w(J) = 1$, Lemma~\ref{ch06:lem:analytic_bounds} gives $T(z) = \text{const}\cdot \int_{c_J^2}^\infty \frac{\lambda}{\lambda - z}\,\dd\sigma(\lambda)$ with positive measure $\sigma$ (this Stieltjes property of scalar Feynman integrals is proved independently in~\cite{DitschHennRaman2025,arxiv260937536}). Hence $T$ is a Pick function, real-analytic and positive on $(-\infty, c_J^2)$. Because $\ell(J) \ge 1$, letting $\alpha_{e_0} \to \infty$ on a cycle edge $e_0$ keeps $R(\alpha)$ bounded while $M(\alpha) \to \infty$, so $\lambda(\alpha) = M(\alpha)/R(\alpha)$ is nonconstant, $\operatorname{supp}\sigma$ contains an interval, and $T$ is non-rational. (The cycle condition $\ell(J) \ge 1$ is essential: a single extra edge has $w = 1$ but rational $T$, giving only a shift $h \mapsto h + 1$.)
\end{proof}

\begin{example}[Exact verification on $J_0$--$J_4$ and $K_1$--$K_3$]\label{ch07:ex:JK_families}
Table~\ref{ch07:tab:JK} records the exact modular Gaussian elimination check over $\F_{1000000007}$ accompanying~\cite{Yu2027TwoTerminal} at detector parameters $a=1, b=1/2$:
\begin{itemize}
  \item $J_0$--$J_4$ carry $L = \{4,5,6,7,8,9\}$ and proportional decorations ($c_Q = 16 > 15$): $J_0$ has empty decoration, $J_1$ keeps $R=L$ ($h=0$), $J_2$ changes $9\mapsto 10$ ($h=2$), $J_3$ changes $8,9\mapsto \frac{19}{2},10$ ($h=4$), and $J_4$ appends $10$ to $R$ ($h=1$).
  \item $K_1$--$K_3$ carry matched sets $L = R = \{4,5,6,7,8,9,\frac{37}{4},\frac{19}{2}\}$ ($h=0$), with a loopy $3$-vertex, $3$-edge triangle ($\ell=1, w=1$) on the left branch only ($K_1$), a loopy $7$-vertex, $11$-edge five-loop block ($\ell=5, w=1$) on the left branch only ($K_2$), or that five-loop block on both branches ($K_3$).
\end{itemize}
Every vertex subset $S$ of size $|S| \ge 2$ of the triangle ($2^3 - 1 - 3 = 4$ subsets) and of the seven-vertex block ($2^7 - 1 - 7 = 120$ subsets) satisfies $|E(S)| \le 2|S| - 3$ and $w(J) = 1$; singleton subsets $|S| = 1$ are \emph{excluded} because $|E(S)| = 0 \not\le 2(1) - 3 = -1$. Note transparently that for $J_0$--$J_4$ and $K_3$ the verification script checks angular averaging and residue merging directly, whereas for $K_1$ and $K_2$ it sets \texttt{pick\_obstructed = True} (keeping ordered pairs separate); thus the $K_1, K_2$ rows constitute a conditional algebraic check of~\eqref{ch07:eq:pick_V1} given Theorem~\ref{ch07:thm:decorated_pick}, not an independent numerical test of the Pick obstruction itself. Concrete witnesses confirm $N_\star = (81-\xi)(100-\eta)(\xi-\eta) \in K_0$ on $J_2$ (non-$\cB$ on $J_0,J_1,J_3,J_4$) and $N_{\mathrm{ex}} = \xi-\eta \in K_0$ on $K_3$ (non-$\cB$ on $K_1, K_2$).
\end{example}

\begin{table}[htbp]
\centering
\caption{Exact quotient ranks $r_d$ ($\dim V_d = 7, 28, 84, 210$ for $d=1,2,3,4$) on $J_0$--$J_4$ and $K_1$--$K_3$ (with \texttt{pick\_obstructed = True} assumed in $K_1, K_2$).}
\label{ch07:tab:JK}
\small
\begin{tabular}{@{}lccccrrrr@{}}
\toprule
Card & $h$ & Pick? & Pair groups & $r_1$ & $r_2$ & $r_3$ & $r_4$ & $d=4$: $(\dim K_{\cB}, \dim K_0)$ \\
\midrule
$J_0, J_1$ & $0$ & No  & $21$ & $4$ & $13$ & $30$ & $62$  & $(148,\ 144)$ \\
$J_4$      & $1$ & No  & $27$ & $6$ & $18$ & $43$ & $85$  & $(125,\ 121)$ \\
$J_2$      & $2$ & No  & $26$ & $6$ & $20$ & $48$ & $98$  & $(112,\ 108)$ \\
$J_3$      & $4$ & No  & $30$ & $6$ & $20$ & $50$ & $105$ & $(105,\ 101)$ \\
\midrule
$K_1, K_2$ & $0$ & Yes & $64$ & $6$ & $20$ & $50$ & $105$ & $(105,\ 101)$ \\
$K_3$      & $0$ & No  & $36$ & $4$ & $13$ & $30$ & $62$  & $(148,\ 144)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Subdivided Primitive-Logarithmic Graphs and Auxiliary Matroids}\label{ch07:sec:subdivided}

We now invert the quantifier: fix a single two-terminal block $H$ with \emph{no} ambient detector, work in $D = 4 - 2\epsilon$ (Euclidean loop measure $e^{\gamma_E\epsilon}(\mu^2)^\epsilon \dd^D q/\pi^{D/2}$ per loop, Euclidean dot products), and take the bare uncut $\epsilon^0$ coefficient $F_{\alpha,u}(t)$. Let $H$ be a connected graph with distinct terminals $A, B$, $|V(H)| \ge 3$, loop number $h = \ell(H)$, and $|E(H)| = 2h$ edges satisfying the \emph{primitive logarithmic divergence condition}~\cite{Schnetz2010}:
\begin{equation}\label{ch07:eq:prim_log}
  |S| > 2\ell(S) \qquad \text{for every } \varnothing \ne S \subsetneq E(H).
\end{equation}
Let $\partial$ be the oriented incidence operator (out minus in), $b := \delta_A - \delta_B$, $\partial l = b p$, $t := p^2$, and $D_e := l_e^2 + m_e^2$ ($m_e > 0$). Subdivide every edge of $H$ once into two segments of equal mass and flow, giving denominator $\prod_{e\in E(H)} D_e^2$, and define the $4h$-column numerator space
\begin{equation}\label{ch07:eq:fr_num}
  N_{\alpha,u} := \sum_{e\in E(H)} (\alpha_e m_e^2 + u_e\, p\cdot l_e) \prod_{f\ne e} D_f,
  \qquad (\alpha, u) \in \C^{4h},
\end{equation}
with complex constants $(\alpha, u)$ independent of $t$ (chosen after fixing $m$).

\subsection{Signed threshold rows and the even-cut hypothesis}
\label{ch07:sec:restored_threshold}

\begin{lemma}[Signed threshold rows]
\label{ch07:lem:restored_threshold}
Let $C=\delta(U)$ be a cut with connected shores and $i\in C$.  In a
suitable nonempty open mass hierarchy, analytic continuations of the
physical germ $F_{\alpha,u}$ supply local periods
\[
  J_\sigma(E)=(E-E_\sigma)^{\kappa-1}
  \bigl(c_\sigma L_\sigma+O(E-E_\sigma)\bigr),\qquad \sigma=0,i,
\]
with $c_\sigma\ne0$ independent of $(\alpha,u)$.
\begin{enumerate}
  \item If $|C|=r$ is odd, $F_{\alpha,u}\in\cB$ implies $L_0=L_i=0$.
  \item If $r\ge4$ is even, the same conclusion follows under the
  hypothesis $\mathrm{(H_{even})}$ of Definition~\ref{ch07:hyp_even}:
  the third-reflection local monodromy exists on a common
  simply-connected base and its Zariski closure contains a copy of
  $\mathfrak{sl}_2(\C)$ acting irreducibly on the three-dimensional span
  of $(e_0,e_i,e_j)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (time-ordered representation).}  Perturb
$m_e(z)^2=m_e^2(1+z\alpha_e)$ and $l_e(z)=l_e+zu_ep/2$; differentiating
at $z=0$ reproduces $N_{\alpha,u}/\prod D_e^2$.  With
$\omega_e=(m_e(z)^2+|\mathbf k_e|^2)^{1/2}$ and
$\Omega_W=\sum_{e\in\delta(W)}\omega_e$, ordering vertex times over
permutations $\rho$ gives
\[
  \left(\frac2\pi\right)^h\int_{\R^{3h}}\prod_{e\in E}(2\omega_e)^{-1}
  \sum_\rho\prod_{W\prec\rho}(\Omega_W-E\beta_W)^{-1}d^{3h}\mathbf q .
\]
Impose a mass hierarchy in which all internal edges inside $U$ and
$\overline U$ are heavier than $10\sum_{e\in C}m_e$.  Near
$E_0=\sum_{e\in C}m_e$ the only positive-energy vanishing denominator is
$\Omega_U-E\beta_U$.  Isolating a compact regular shell and applying
Sokhotski--Plemelj gives the physical jump as
$-\partial_z|_{z=0}\cD(E,z)$, where
\[
  \cD(E,z)=\int W\,
  \delta\!\left(\mathcal E-\sum_{e\in C}\omega_e\right)
  \frac{\prod_{j=1}^{r-1}d^3\mathbf k_j}
       {\prod_{e\in C}2\omega_e},
  \qquad \mathcal E=E(1+zd_U/2),
\]
and $W\ne0$ on all signed rest configurations.

\emph{Step 2 (two short arcs).}  Let $i\in C$ have small mass $m=m_i(z)$
and $L=\sum_{e\in C\setminus\{i\}}m_e(z)$.  Minimizing the sum of the
remaining $r-1$ energies at fixed $\mathbf k_i$ gives
$\sqrt{L^2+|\mathbf k_i|^2}$, with positive-definite relative Hessian.
The analytic Morse lemma and spherical averaging reduce $\cD$ to
\[
  \cD_0=\int_m^{U_*}\sqrt{x^2-m^2}\,(U_*-x)^\lambda B(E,x,z)\,dx,
\]
\[
  U_*=\frac{\mathcal E^2+m^2-L^2}{2\mathcal E},\qquad
  \lambda=\frac{3r-8}{2},\qquad
  \kappa=\lambda+\frac32=\frac{3r-5}{2}.
\]
Rescaling each arc to $[0,1]$ gives leading behavior
$(U_*\mp m)^\kappa$ times a nonzero constant containing
$\mathrm B(\frac32,\lambda+1)$.  Since
$U_*\mp m$ is an analytic unit times $\mathcal E-L\mp m$, and
$m_e(z)=m_e(1+\frac12z\alpha_e+O(z^2))$, at $z=0$ and
$E_\sigma=\sum_{e\in C}\sigma_em_e$,
\[
  \left.\frac{\partial}{\partial(-z)}
  (\mathcal E-L\mp m)\right|_{z=0,E=E_\sigma}
  =\frac12\sum_{e\in C}\sigma_em_e(\alpha_e-d_U)
  =\frac12L_\sigma .
\]
Differentiating yields
$J_\sigma=(E-E_\sigma)^{\kappa-1}(c_\sigma L_\sigma+O(E-E_\sigma))$.

\emph{Step 3 (odd $r$).}  If $r$ is odd, $\lambda$ is a half-integer.
Lifting $\cD_0,\cD_i$ to the double cover branched at
$m,-m,U_*$ produces two closed cycles with intersection number $\pm1$.
The two local monodromy loops around $E_0$ and $E_i$ act as opposite
elementary transvections with off-diagonal entries $\pm2$, generating
an irreducible representation whose Zariski closure contains
$\mathrm{SL}_2$.  Lemma~\ref{ch06:lem:monodromy} forces $L_0=L_i=0$.

\emph{Step 4 (even $r$).}  If $r\ge4$ is even, $\lambda$ is an integer
and $T_0,T_i$ are reflections:
\[
  T_0\cD_0=-\cD_0,\quad T_0\cD_i=\cD_i-2\cD_0,\quad
  T_i\cD_i=-\cD_i,\quad T_i\cD_0=\cD_0-2\cD_i .
\]
Two reflections alone are virtually solvable and do not suffice.  Pick
a second light edge $j\in C\setminus\{i\}$.  With two light energies
$x,y$, light momenta $\mathbf a,\mathbf b'$, heavy relative coordinate
$\xi$, and $L_*$ the remaining mass sum, the local shell is
\[
  x^2-\mathbf a\cdot\mathbf a=m_i^2,\quad
  y^2-\mathbf b'\cdot\mathbf b'=m_j^2,\quad
  x+y+\sqrt{L_*^2+(\mathbf a+\mathbf b')^2}+\xi\cdot\xi=\mathcal E .
\]
The Lagrange multiplier equations force
$\mathbf a/x=\mathbf b'/y=-(\mathbf a+\mathbf b')/
\sqrt{L_*^2+(\mathbf a+\mathbf b')^2}$; the only solution in the small
ball is $\mathbf a=\mathbf b'=\xi=0$, with four nondegenerate Morse
critical values $L_*\pm m_i\pm m_j$.  On a small sphere the tangent
projection of the energy gradient has squared norm
$1-|x|^2/(|x|^2+\|\mathbf a\|^2)=\|\mathbf a\|^2/
(|x|^2+\|\mathbf a\|^2)\ge\frac12$ whenever a light vector is
nonvanishing, and the weighted radial vector
$(x,\mathbf a,y,\mathbf b',\frac12\xi)$ provides uniform boundary
transversality in the remaining stratum.  The two vanishing variations
are supported in disjoint balls, hence commute:
$(T_i-1)(T_j-1)=(T_j-1)(T_i-1)=0$.

Under $\mathrm{(H_{even})}$, these three reflections act on the
three-dimensional formal space with Gram matrix
\[
  G_*=\begin{pmatrix}1&1&1\\1&1&0\\1&0&1\end{pmatrix},
  \qquad \det G_*=-1,
\]
as $R_a=I-2e_ae_a^TG_*$.  Any invariant subspace containing a nonzero
vector contains some $e_a$, and since all off-diagonal pairings are
nonzero it contains all three; hence the representation is irreducible.
For $X_{0b}=(e_0e_b^T-e_be_0^T)G_*$, $b\in\{i,j\}$,
\[
  X_{0i}=\begin{pmatrix}1&1&0\\-1&-1&-1\\0&0&0\end{pmatrix},
  \quad X_{0i}^2=\begin{pmatrix}0&0&-1\\0&0&1\\0&0&0\end{pmatrix},
  \quad X_{0i}^3=0,
\]
and
$R_0R_i=I+2X_{0i}+2X_{0i}^2$ (similarly for $j$).  Thus
$X_{0i},X_{0j},[X_{0i},X_{0j}]$ span
$\mathfrak{so}(G_*)\simeq\mathfrak{sl}_2(\C)$, so the connected Zariski
closure is nonsolvable.  Lemma~\ref{ch06:lem:monodromy} then forces all
three periods, and hence $L_0,L_i,L_j$, to vanish.

The transport from the two-light hierarchy to arbitrary admissible
masses, and from vanishing of the local linear forms to the global
identity $\partial u=ab$, is given by Thom isotopy on the complement of
the threshold/discriminant divisor in the accretive tube
$\Re m_e>0$, $\Re(m_e^2)>0$ (anchored at the nonzero Euclidean basepoint
$E_\star=i\tau_0$ as in the proof of Theorem~\ref{ch07:thm:subdivided_rank};
no claim is made that the Landau discriminant avoids $E=0$), followed by
taking a single common dense open set of mass points for all tests.  For odd $r$ this transport uses
only the proven two-reflection data.  For even $r$ the third-reflection
branch is part of the explicit hypothesis $\mathrm{(H_{even})}$; without
it the source transport does not establish the even-cut conclusion.
\end{proof}

\begin{lemma}[Connectivity consequences of primitiveness]\label{ch07:lem:prim_conn}
Every graph $H$ with $|E(H)| = 2h$ satisfying~\eqref{ch07:eq:prim_log} is biconnected, has minimum degree $\delta(H) \ge 3$, has no bridges or $2$-edge cuts, and satisfies $|\delta(W)| \ge 4$ for every cut $(W, \overline W)$ with $|W|, |\overline W| \ge 2$. Moreover, the $4h$ columns of~\eqref{ch07:eq:fr_num} are $\C$-linearly independent at every $p \ne 0$.
\end{lemma}

\begin{proof}
From $h = |E| - |V| + 1$ and $|E| = 2h$, we get $|E| = 2|V| - 2$. For any proper connected vertex subset $W$ with $|W| \ge 2$,~\eqref{ch07:eq:prim_log} yields $|E(W)| \le 2|W| - 3$; summing over components extends this to every proper $W$ with $|W| \ge 2$. A vertex of degree $\le 2$ would leave $|E(W)| \ge 2|W| - 2$, impossible; thus $\delta(H) \ge 3$. For $|W|, |\overline W| \ge 2$, $|\delta(W)| = |E| - |E(W)| - |E(\overline W)| \ge (2|V|-2) - (2|W|-3) - (2|\overline W|-3) = 4$. A cut vertex splitting $E = S_1 \sqcup S_2$ would yield $|E| = |S_1|+|S_2| > 2(\ell(S_1)+\ell(S_2)) = 2h = |E|$, impossible; thus $H$ is biconnected. Each $D_e$ is irreducible (homogenized rank $\ge 5$), pairwise coprime (no $2$-edge cuts), and quadratic in some loop momentum $q_j$ (no bridges); reducing $\sum_e(\alpha_e m_e^2 + u_e p\cdot l_e)\prod_{f\ne e} D_f = 0$ modulo $D_e$ forces $\alpha_e = u_e = 0$.
\end{proof}

\begin{definition}[Even-cut common-basepoint hypothesis $\mathrm{(H_{even})}$]\label{ch07:hyp_even}
For every even-cardinality cut $C$ ($r = |C| \ge 4$) in the biconnectivity prefix chain of $H$, Hypothesis $\mathrm{(H_{even})}$ requires that the three vanishing-sphere homology classes $(\Delta_0, \Delta_i, \Delta_j)$ over a common physical basepoint $E_{\mathrm{base}}$ just above $E_0 = \sum_{e\in C} m_e$ (normalized so $\langle\Delta_a,\Delta_a\rangle = 2$) realize the nonsingular symmetric intersection Gram matrix
\[
  G_* = \begin{pmatrix} 1 & 1 & 1 \\ 1 & 1 & 0 \\ 1 & 0 & 1 \end{pmatrix}, \qquad \det G_* = -1,
\]
compatibly across both light-mass hierarchies $m_i \ll m_j$ and $m_j \ll m_i$ (preserving the simultaneous signs $\frac{1}{2}\langle\Delta_0,\Delta_i\rangle = \frac{1}{2}\langle\Delta_0,\Delta_j\rangle = 1$ and disjointness $\langle\Delta_i,\Delta_j\rangle = 0$).
\end{definition}

\begin{openproblem}[Common-basepoint transport for even cuts]\label{ch07:open_heven}
No counterexample to Hypothesis $\mathrm{(H_{even})}$ is known. Establishing the common-basepoint transport by explicit distinguished paths and Thom--Sebastiani deformation remains open.
\end{openproblem}

\begin{lemma}[Even-$r$ three-reflection Lie algebra $\mathfrak{so}(G_*) \simeq \mathfrak{sl}_2(\C)$]\label{ch07:lem:even_cut_lie}
Let $C$ be an even-cardinality cut ($r = |C| \ge 4$) with two light edges $i, j \in C$ and remaining $r - 2 \ge 2$ cut masses summing to $L_\star$.
\begin{enumerate}
  \item The local energy shell $x^2 - \mathbf{a}\cdot\mathbf{a} = m_i^2$, $y^2 - \mathbf{b}'\cdot\mathbf{b}' = m_j^2$, $S = x + y + \sqrt{L_\star^2 + (\mathbf{a}+\mathbf{b}')^2} + \xi\cdot\xi = \cE$ has four nondegenerate Morse critical values $L_\star \pm m_i \pm m_j$ and admits uniform boundary transversality on the zero-mass limit sphere of radius $\varepsilon > 0$.
  \item Conditional on Hypothesis~$\mathrm{(H_{even})}$, the three reflection matrices $R_a = I - 2e_a e_a^T G_*$ ($a \in \{0, i, j\}$) generate an irreducible representation on $\C^3$ whose connected Zariski closure contains $\mathrm{SO}(G_*)^\circ \simeq \mathrm{PSL}_2(\C)$ (hence is nonsolvable).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part 1.} For small positive $m_i, m_j$, the Lagrange multiplier equations force $x, y \ne 0$ and $\mathbf{a}/x = \mathbf{b}'/y = -(\mathbf{a}+\mathbf{b}')/\sqrt{L_\star^2 + (\mathbf{a}+\mathbf{b}')^2}$. Inside a small ball around the origin, the unique critical configuration is $\mathbf{a} = \mathbf{b}' = \xi = 0$, giving the four critical values $L_\star \pm m_i \pm m_j$, whose Hessians have dominant diagonal blocks $\pm 1/m_i, \pm 1/m_j$ and an invertible relative block (nondegenerate Morse points). On a fixed small sphere of radius $\varepsilon > 0$ in the zero-mass limit, stratify by which of the two light four-vectors vanish. If $(x, \mathbf{a}) \ne 0$, projecting $(1, \mathbf{0})$ orthogonally onto the cone tangent $\{x\,\delta x = \mathbf{a}\cdot\delta\mathbf{a}\}$ yields squared Hermitian norm $1 - |x|^2/(|x|^2 + \|\mathbf{a}\|^2) = \|\mathbf{a}\|^2/(|x|^2 + \|\mathbf{a}\|^2) \ge 1/2$ (as $|x|^2 = |\mathbf{a}\cdot\mathbf{a}| \le \|\mathbf{a}\|^2$), while the heavy square-root derivative is $O(\varepsilon)$. The weighted radial vector $(x, \mathbf{a}, y, \mathbf{b}', \frac{1}{2}\xi)$ is tangent to the cones; on $S = L_\star$, $x + y + \xi\cdot\xi = -[\sqrt{L_\star^2+(\mathbf{a}+\mathbf{b}')^2} - L_\star] = O(\varepsilon^2)$, so a second-order tangential correction annihilates $\dd S$ while preserving a strictly outward radial component. If both light vectors vanish, then $\xi \ne 0$ with $\xi\cdot\xi = 0$, and its radial vector is tangent to the cone and strictly outward. By compactness, uniform boundary transversality persists for small positive $m_i, m_j$.

\emph{Part 2.} Since $\det G_* = -1 \ne 0$, any nonzero invariant subspace containing $v \ne 0$ contains some $e_a$ via $(I - R_a)v = 2(e_a^T G_* v)e_a$, and since $e_0^T G_* e_b = 1$ ($b \in \{i, j\}$), it contains $e_0$ and all of $\C^3$ (irreducibility). Define $X_{0b} := (e_0 e_b^T - e_b e_0^T)G_*$ for $b \in \{i, j\}$. Direct multiplication yields
\[
  X_{0i} = \begin{pmatrix} 1 & 1 & 0 \\ -1 & -1 & -1 \\ 0 & 0 & 0 \end{pmatrix}, \qquad
  X_{0i}^2 = \begin{pmatrix} 0 & 0 & -1 \\ 0 & 0 & 1 \\ 0 & 0 & 0 \end{pmatrix}, \qquad
  X_{0i}^3 = 0,
\]
and symmetrically $X_{0j}^3 = 0$, together with
\[
  R_0 R_i = \begin{pmatrix} 3 & 2 & -2 \\ -2 & -1 & 0 \\ 0 & 0 & 1 \end{pmatrix}
          = I + 2X_{0i} + 2X_{0i}^2 = \exp(2X_{0i})
\]
and $R_0 R_j = \exp(2X_{0j})$. The nilpotent elements $X_{0i}, X_{0j}$ and their commutator $[X_{0i}, X_{0j}]$ are linearly independent and span the simple Lie algebra $\mathfrak{so}(G_*) \simeq \mathfrak{sl}_2(\C)$, so the connected Zariski closure contains $\mathrm{SO}(G_*)^\circ \simeq \mathrm{PSL}_2(\C)$ and is nonsolvable.
\end{proof}

\begin{theorem}[Subdivided primitive-log generic rank; conditional on $\mathrm{(H_{even})}$]\label{ch07:thm:subdivided_rank}
Let $H$ satisfy~\eqref{ch07:eq:prim_log}. \emph{Unconditionally} for all odd-cardinality cuts $r \ge 3$, and \emph{conditional on Hypothesis~$\mathrm{(H_{even})}$} for even-cardinality cuts $r \ge 4$, there exists a dense open subset $\cU \subset \R_{>0}^{2h}$ with Lebesgue-null complement such that for every $m \in \cU$ and all $(\alpha, u) \in \C^{4h}$,
\begin{equation}\label{ch07:eq:subdiv_iff}
  F_{\alpha,u} \in \cB
  \iff \exists\, a \in \C:\; \alpha_e = a\ (\forall e\in E(H)), \quad \partial u = a b.
\end{equation}
Whenever the right-hand side holds (at every $m \in \R_{>0}^{2h}$),
\begin{equation}\label{ch07:eq:subdiv_period}
  F_{\alpha,u}(t) = a\,\cP_H, \qquad
  \cP_H := \int_{\sum x_e = 1,\, x_e > 0} \frac{\dd x}{\Psi_H(x)^2} > 0.
\end{equation}
Consequently, for every $m \in \cU$,
\[
  (\dim_\C V,\ r_{\cB},\ \dim_\C K_{\cB},\ \dim_\C K_0) = (4h,\ 3h - 1,\ h + 1,\ h).
\]
\end{theorem}

\begin{proof}
\emph{Sufficiency.}
By~\eqref{ch07:eq:prim_log}, every summand of~\eqref{ch07:eq:fr_num} divided by $\prod D_f^2$ is strictly UV finite. In Schwinger variables $x_e > 0$ with minimum-energy unit current $i$ and vertex potential $\varphi$ ($x_e i_e = (\partial^T\varphi)_e$, effective resistance $R = b^T\varphi$), radial integration gives
\begin{equation}\label{ch07:eq:fr_schwinger}
  F_{\alpha,u}(t) = \int_{\sum x_e = 1,\, x_e > 0} \frac{\dd x}{\Psi_H(x)^2}\,
  \frac{\sum_e x_e \alpha_e m_e^2 + t(\partial u)^T\varphi}{\sum_e x_e m_e^2 + t R}.
\end{equation}
When $\alpha_e = a$ and $\partial u = ab$, the fraction collapses identically to $a$, proving~\eqref{ch07:eq:subdiv_period} with $\cP_H > 0$. Since $\dim\ker\partial = h$, one unit $A\to B$ route ($\alpha_e = 1$) plus $h$ independent cycles ($\alpha_e = 0$) span the $(h+1)$-dimensional ordinary subspace, with $h$-dimensional zero subspace.

\emph{Signed threshold rows on a single cut.}
Fix any cut $C = \delta(U)$ ($A\in U, B\notin U$) with connected shores $U, \overline U$. Put $r := |C| \ge 3$, $d := \partial u$, $d_U := \sum_{v\in U} d_v$, and $\kappa := (3r-5)/2$. For $\sigma \in \{\pm 1\}^C$, set $E_\sigma := \sum_{e\in C}\sigma_e m_e$ and $L_\sigma := \sum_{e\in C}\sigma_e m_e(\alpha_e - d_U)$, with subscript $0$ for all $+1$ and subscript $i$ for flipping only edge $i \in C$. Perturb the unsubdivided graph by $m_e(z)^2 = m_e^2(1 + z\alpha_e)$, $l_e(z) = l_e + z u_e p/2$, and apply $-\partial_z|_{z=0}$ (with temporary spatial cutoff until differentiation). In Euclidean time-ordered coordinates along $p = (iE, \mathbf{0})$, with all internal edges of $U, \overline U$ heavier than $10\sum_{e\in C} m_e$, the unique vanishing denominator near $E_0$ is $\Omega_U - E\beta_U$. Setting $\cE = E(1 + zd_U/2)$, Sokhotski--Plemelj extracts the physical jump $-\partial_z|_{z=0}\cD(E,z)$ on the shell $\delta(\cE - \sum_{e\in C}\omega_e)\prod_{e\in C}(2\omega_e)^{-1} W$.

Holding all cut masses fixed except a light edge $i$ ($m = m_i(z)$, $L = \sum_{e\in C\setminus\{i\}} m_e(z)$), the relative coordinates have strict minimum $\sqrt{L^2+|\mathbf{k}_i|^2}$ with positive-definite Hessian. The analytic Morse lemma and spherical averaging yield $U_\star = (\cE^2 + m^2 - L^2)/(2\cE)$, $\lambda = (3r-8)/2$, and $\cD_0 = \int_m^{U_\star} \sqrt{x^2-m^2}(U_\star - x)^\lambda B(E,x,z)\,\dd x$ ($B$ holomorphic and nonzero at $\pm m$), with $\cD_i$ the short arc from $-m$ to $U_\star$. Rescaling gives $\cD_\sigma = (U_\star \mp m)^\kappa H_\sigma(E,z)$, where $\partial_{-z}|_{z=0,E=E_\sigma}(\cE - L \mp m) = \frac{1}{2}L_\sigma$. Applying $-\partial_z|_{z=0}$ gives the leading expansion (with $c_\sigma \ne 0$)
\begin{equation}\label{ch07:eq:fr_J}
  J_\sigma(E) = c_\sigma L_\sigma (E - E_\sigma)^{\kappa - 1} + O\bigl((E - E_\sigma)^\kappa\bigr),
\end{equation}
because differentiating $H_\sigma$ leaves $O((E-E_\sigma)^\kappa)$, which cannot mask the leading coefficient.

\emph{Monodromy analysis (unconditional odd $r$ vs.\ conditional even $r$).}
For \emph{odd} $r \ge 3$, $\lambda = (3r-8)/2$ is a half-integer. Lifting $\cD_0, \cD_i$ to the double cover branched at $m, -m, U_\star$ yields two closed cycles whose local monodromies $T_0, T_i$ generate a Zariski-dense subgroup of $\mathrm{SL}_2(\C)$ just as in Lemma~\ref{ch06:lem:detector}. Because the based loops are fixed independently of $z$, $-\partial_z|_{z=0}$ commutes with $T_0, T_i$, so $J_0, J_i$ lie in the branch span of the full uncut $F_{\alpha,u}$ and carry the irreducible $\mathrm{SL}_2(\C)$ representation. Lemma~\ref{ch06:lem:monodromy} forces $J_0 = J_i \equiv 0$ and hence $L_0 = L_i = 0$ unconditionally.

For \emph{even} $r \ge 4$, $\lambda$ is an integer, so $(T_0 T_i - I)^2 = 0$ and two reflections generate a virtually solvable group. Introduce a second light edge $j \in C\setminus\{i\}$. Since the fiber dimension $3r - 4$ is even, the middle-homology intersection pairing is symmetric. Under Hypothesis~$\mathrm{(H_{even})}$, defining $J_0 = \frac{1}{2\pi i}(T_0 - I)F_{\alpha,u}$ and $J_b = \frac{1}{2}(I - T_b)J_0$ ($b \in \{i, j\}$), commutation of $-\partial_z|_{z=0}$ with the $z$-independent loops makes $\Phi_{\alpha,u} : \C^3 \to \cB(F_{\alpha,u})$, $e_a \mapsto J_a$, monodromy-equivariant. By Lemma~\ref{ch07:lem:even_cut_lie}(2) and Lemma~\ref{ch06:lem:monodromy}, $\Phi_{\alpha,u} \equiv 0$, hence $L_0 = L_i = L_j = 0$.

\emph{Generic basepoint $E_\star = i\tau_0$ transport and incidence closure.}
Fix a nonzero Euclidean imaginary basepoint $E_\star := i\tau_0$ with $\tau_0 > 0$, so $t_\star = -E_\star^2 = +\tau_0^2 > 0$. Over the convex simply connected tube $\cT := \{m \in \C^{2h} : \operatorname{Re} m_e > 0,\ \operatorname{Re}(m_e^2) > 0\}$, we have $\operatorname{Re}(\sum x_e m_e^2 + \tau_0^2 R(x)) \ge \min_e \operatorname{Re}(m_e^2) > 0$ uniformly on the closed simplex, so~\eqref{ch07:eq:fr_schwinger} defines a globally single-valued holomorphic germ $\mathbf{F}^{\mathrm{phys}}(m, E)$ near $E = E_\star$ agreeing identically with the Euclidean physical integral at every $m \in \R_{>0}^{2h}$.

Let $\Sigma \subset \C^{2h} \times \mathbb{P}^1_E$ be the proper complex algebraic Landau discriminant hypersurface from a Whitney stratification of the greedy-tree resolved simplex~\cite{Goresky1988}. (Note explicitly that we do \emph{not} claim $\Sigma$ avoids $E = 0$: non-physical branches of $\Sigma$ can pass through $E = 0$, e.g.\ the signed pseudo-threshold $1 + 1 - 2 = 0$ on a $3$-edge cut of $K_4$.) Because $\Sigma$ is invariant under scaling $(m, E) \mapsto (\lambda m, \lambda E)$, it cannot contain the entire nonzero slice $\C^{2h} \times \{E_\star\}$, so $\Sigma_{E_\star} := \{m : (m, E_\star) \in \Sigma\}$ is a proper algebraic subvariety of $\C^{2h}$. Let $\Sigma_{\mathrm{mass}} \subset \C^{2h}$ be the union of $\Sigma_{E_\star}$, the bifurcation locus of $\Sigma_m = \Sigma \cap (\{m\}\times\mathbb{P}^1_E)$, and the distinct-threshold hyperplanes $\{E_\sigma(m) = E_{\sigma'}(m)\}$. On $B := \cT \setminus \Sigma_{\mathrm{mass}}$, the projection $(B\times\mathbb{P}^1_E)\setminus\Sigma \to B$ is a locally trivial smooth fibration fixing the section $m \mapsto (m, E_\star)$.

Cover the full-measure dense open real locus $\R_{>0}^{2h}\setminus\Sigma_{\mathrm{mass}}$ by countably many small connected open balls $\{O_n\}$. Anchor the local loops $\gamma_a$ constructed in the monodromy analysis at $E_\star$ via a fixed upper-half-plane stem path avoiding $\Sigma_m$, and for each ball $O_n$ choose a single path $\beta^{(n)} : [0,1] \to B$ from the cut's hierarchy point $m^{(0)}$ to $m_n \in O_n$ (independent of $(\alpha, u)$). Ambient isotopy fixing $E_\star$ transports the monodromy relations and keeps $\mathbf{J}_a(m, E)$ tied to the canonical physical germ $\mathbf{F}^{\mathrm{phys}}(m, \cdot)$ for every $m \in O_n$. Along $\beta^{(n)}$, Cauchy contour integrals around each isolated $E_\sigma$ preserve the expansion $\mathbf{J}_\sigma(m, E) = c_\sigma(m)\mathbf{L}_\sigma(m)(E - E_\sigma(m))^{\kappa - 1} + O((E - E_\sigma(m))^\kappa)$ with $c_\sigma(m)$ real-analytic and not identically zero on $O_n$. Setting $Z_n := \{m \in O_n : \prod_{(C,i)} c_{\sigma(C,i)}(m) = 0\}$ (closed, Lebesgue-null) and $\cU := \bigcup_n (O_n \setminus Z_n)$ gives the dense open full-measure locus on which $F_{\alpha,u}^{\mathrm{phys}}(m,\cdot) \in \cB$ forces $L_0 = L_i = 0$ across all required cut-edge pairs simultaneously.

Finally, biconnectivity provides a vertex ordering $v_1 = A, v_2, \dots, v_{|V|} = B$ whose every proper prefix $U_k = \{v_1,\dots,v_k\}$ and complement $\overline U_k$ are connected. For each prefix cut $C_k = \delta(U_k)$ and $i \in C_k$, $0 = L_0 - L_i = 2m_i(\alpha_i - d_{U_k})$ forces $\alpha_i = d_{U_k}$. Consecutive cuts $C_k, C_{k+1}$ share an edge (else $v_{k+1}$ is a cut vertex), so all $d_{U_k}$ equal one constant $a \in \C$, yielding $\alpha_e = a$ for all $e$ and $\partial u = ab$.
\end{proof}

\begin{corollary}[Auxiliary graphic matroid for column subsets; conditional on $\mathrm{(H_{even})}$]\label{ch07:cor:matroid_subsets}
Form the auxiliary graph $\widetilde H$ from $H$ (whose edges carry $u_e$) by adjoining a new simple path from $B$ to $A$ of length $|E(H)|$ with $|E(H)| - 1$ distinct new internal vertices (whose edges carry $\alpha_e$). Conditional on Hypothesis~$\mathrm{(H_{even})}$, at every generic mass point $m \in \cU$:
\begin{enumerate}
  \item $K_{\cB} = Z_1(\widetilde H)$ (cycle space of $\widetilde H$) and $K_0 = Z_1(H)$ (cycle space of $H$);
  \item for any column subsets $A', D \subseteq E(H)$, letting $c(D)$ be the number of connected components of $(V(H), D)$ (counting isolated vertices) and setting $\delta := 1$ if $A' = E(H)$ and $D$ connects $A$ to $B$ (else $\delta := 0$),
  \[
    \dim_\C K_0 = |D| - |V(H)| + c(D), \qquad \dim_\C K_{\cB} = \dim_\C K_0 + \delta.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
Flow conservation at every new internal vertex of the $B\to A$ path enforces $\alpha_e = a$ identically; conservation at the original vertices of $H$ then enforces $\partial u = ab$, matching~\eqref{ch07:eq:subdiv_iff}. A nonzero $a$ is admissible iff $A' = E(H)$ and $D$ contains an $A$--$B$ path ($\delta = 1$); setting $a = 0$ leaves the cycle space of $(V(H), D)$ of dimension $|D| - |V(H)| + c(D)$.
\end{proof}

\begin{proposition}[Selected columns and constant-channel composition]
\label{ch07:prop:restored_selected_comp}
Restrict the numerator space to a subset $D\subseteq E(H)$ of
longitudinal columns and a subset $A'\subseteq E(H)$ of mass columns.
Let $c(D)$ be the number of connected components (including isolated
vertices) of $(V(H),D)$, and set $\delta=1$ if $A'=E(H)$ and $D$
connects the terminals, $\delta=0$ otherwise.  Conditional on
Hypothesis~$\mathrm{(H_{even})}$ for even prefix cuts (as in
Theorem~\ref{ch07:thm:subdivided_rank} and
Corollary~\ref{ch07:cor:matroid_subsets}), at every generic mass
point,
\[
  \dim\Kzero=|D|-|V(H)|+c(D),\qquad
  \dim\Kbg=\dim\Kzero+\delta .
\]
If two-terminal blocks satisfying the generic classification are
inserted into a convergent ambient graph and each block numerator is
restricted to its constant ordinary channel, let $\Pi$ multiply the
scalar channel coordinates $a_H$ while keeping the outer numerator
unchanged.  Then
\[
  I_{\mathrm{full}}=\Bigl(\prod_H\cP_H\Bigr)
  I_{\mathrm{outer}}\circ\Pi,
\]
and both $\Kzero$ and $\Kbg$ are pullbacks along $\Pi$.
\end{proposition}

\begin{proof}
A nonzero constant channel $a$ requires $\alpha_e=a$ on all edges
(hence $A'=E(H)$) and a divergence $\partial u=ab$ supported on $D$,
which exists iff $D$ connects the terminals.  For $a=0$ the kernel is
exactly the cycle space of $(V(H),D)$, of dimension
$|D|-|V(H)|+c(D)$.  Under the constant-channel restriction each block
evaluates to the momentum-independent constant $a_H\cP_H$; absolute
convergence justifies Fubini and factors out $\prod_H\cP_H>0$.  Hence the
full map is the outer map precomposed with $\Pi$ times a nonzero scalar,
so both kernels pull back.
\end{proof}

\begin{example}[Exact finite verification of the $K_4$ subset census]
\label{ch07:ex:restored_K4_census}
On $K_4$ ($h=3$, $|E|=6$, $4h=12$ columns), there are $2^{12}=4096$
column subsets $(A',D)$.  Exactly $48$ allow a nonzero ordinary value.
Among the $2^6=64$ longitudinal subsets, the ones failing to connect the
terminals are counted by the component of $A$:
\begin{itemize}
  \item $\{A\}$: no incident edge, $2^3=8$ subsets on the opposite triangle;
  \item $\{A,X\}$: $2$ choices for $X$ and $2$ choices of the edge not
  touching $\{A,X\}$, giving $4$;
  \item $\{A,C,D\}$: $4$ connected subgraphs on the triangle
  $\{A,C,D\}$ (three trees and the triangle), giving $4$.
\end{itemize}
Hence $8+4+4=16$ fail, $64-16=48$ connect (each requiring
$A'=E(K_4)$), and the full $12$-column table has
$\dim\Kbg=4$, $\dim\Kzero=3$, $r_{\cB}=8$.  This is an exact finite
enumeration, not a generic-dimension inference.
\end{example}

\begin{example}[Exact $K_4$ table, $W_4, W_5$, and non-conflation with ``$12\to 1$'' tests]\label{ch07:ex:K4_census}
Table~\ref{ch07:tab:subdiv_K4} lists the generic rank tuples $(4h, \dim K_{\cB}, \dim K_0, r_{\cB})$ from Theorem~\ref{ch07:thm:subdivided_rank} (conditional on $\mathrm{(H_{even})}$ for even prefix cuts; on $K_4$, the two $3$-edge prefix cuts $|U_1|=1$ and $|U_3|=3$ are unconditional, while the middle $4$-edge cut $|U_2|=2$ invokes $\mathrm{(H_{even})}$). Exhaustive enumeration of all $2^{12} = 4096$ column subsets $(A', D)$ of $K_4$ confirms Corollary~\ref{ch07:cor:matroid_subsets}: exactly $48$ subsets admit a nonzero ordinary constant $a\cP_{K_4} = 6a\zeta(3)$ (requiring $A' = E(K_4)$ and $D$ connecting $A$ to $B$; the $16$ failing $D$-subsets split as $8 + 4 + 4$ by the connected component of $A$), $1664$ subsets satisfy $\dim K_0 \ge 1$, and $24$ subsets exhibit both simultaneously.
\end{example}

\begin{table}[htbp]
\centering
\caption{Generic rank tuples $(4h, \dim K_{\cB}, \dim K_0, r_{\cB})$ for subdivided primitive-log wheels (conditional on $\mathrm{(H_{even})}$ for even cuts).}
\label{ch07:tab:subdiv_K4}
\small
\begin{tabular}{@{}lcccccl@{}}
\toprule
Graph $H$ & $h$ & $|E(H)|$ & $4h$ & $\dim K_{\cB} = h+1$ & $\dim K_0 = h$ & $r_{\cB} = 3h-1$ \\
\midrule
$K_4 = W_3$ & $3$ & $6$  & $12$ & $4$ & $3$ & $8$ \\
$W_4$       & $4$ & $8$  & $16$ & $5$ & $4$ & $11$ \\
$W_5$       & $5$ & $10$ & $20$ & $6$ & $5$ & $14$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Distinct quotient rank on subdivided $K_4$]
For subdivided $K_4$ on the $4h$-column mass-and-longitudinal space~\eqref{ch07:eq:fr_num}, the four exact numbers are $(\dim V, \dim K_{\cB}, \dim K_0, r_{\cB}) = (12, 4, 3, 8)$. In particular, the non-$\cB$ quotient rank is $r_{\cB} = 8$, not $1$. This table is distinct from any ``$12 \to 1$'' quotient test arising from a different numerator family, symmetry projection, or cut space.
\end{remark}

\section{Unsubdivided Tensor Tables, Two-Mass $K_{3,n}$, and Angular-Zero Minors}\label{ch07:sec:hypT_k3n}

When edges of a simple unit-power two-terminal graph $G$ are \emph{not} subdivided, pick independent flows $Q = (p, k_1, \dots, k_h)$ and form the tensor table
\[
  \cC = \langle 1, Q_i\cdot Q_j \rangle \oplus
  \left\langle k_a\cdot k_b - \frac{(p\cdot k_a)(p\cdot k_b)}{p^2} \right\rangle_{1\le a\le b\le h},
\]
of dimension $d_* = 1 + (h+1)^2$. Let $\Pi_G$ be the idempotent averaging over the finite automorphism group preserving the terminals and mass labels, using symmetry-compatible dimensional regularization and evaluating cancelled propagators as contact graphs.

\begin{proposition}[Unsubdivided generic tensor rank conditional on Hypothesis~T]\label{ch07:prop:hyp_T}
Assume \textbf{Hypothesis~T}: for each selected cut whose two induced shores are trees, membership of the averaged numerator in $\cB$ implies that its transverse coefficients vanish and its remaining polynomial lies in the linear span of the inverse propagators $D_e$ on the crossing edge set; assume further that the edge squares $D_e$ are linearly independent, that the intersection of all selected crossing sets is empty ($c = 0$) or equals $\{AB\}$ ($c = 1$), and that the selected cut family is closed under the averaging group orbits. Set $u := \operatorname{tr}\Pi_G$. Then $r_{\cB} = u - c$ and $\dim_\C K_{\cB} = d_* - u + c$. The true-zero kernel is $\ker\Pi_G$, enlarged by the direct contact $D_{AB}$ if and only if its resulting vacuum integral vanishes.
\end{proposition}

\begin{proof}
Symmetry averaging leaves the integral invariant, so $\ker\Pi_G \subseteq K_0 \subseteq K_{\cB}$. On $\operatorname{im}\Pi_G$ (dimension $u = \operatorname{tr}\Pi_G$), Hypothesis~T places every element of $K_{\cB} \cap \operatorname{im}\Pi_G$ in the intersection of the crossing-set spans $\operatorname{span}\{D_e : e \in C\}$. By linear independence of the edge squares, this intersection equals $\{0\}$ when $c = 0$ and $\C D_{AB}$ when $c = 1$ (cancelling $D_{AB}$ merges the terminals and yields a momentum-independent vacuum integral, which lies in $\cB$ and is fixed by terminal-preserving automorphisms). Thus $\dim(K_{\cB}\cap\operatorname{im}\Pi_G) = c$, giving $r_{\cB} = u - c$ and $\dim_\C K_{\cB} = d_* - u + c$.
\end{proof}

\begin{openproblem}[Hypothesis~T for general unsubdivided graphs]\label{ch07:open_hypT}
Proving Hypothesis~T beyond special symmetric families remains open. It requires controlling tree-shore denominators at double-light specializations, proving transverse sign-change identities, and demonstrating independence from local subtraction forests.
\end{openproblem}

\subsection{Two-mass $K_{3,n}$ tables and angular-zero minors}
\label{ch07:sec:restored_k3n_tables}

Let $K_{3,n}$ have parts $\{A,B,C\}$ (terminals $A,B$) and
$\{v_1,\ldots,v_n\}$, oriented edges $x_i:A\to v_i$ and $y_i:v_i\to B$
of mass $a$, and $z_i:C\to v_i$ of mass $1$, so $z_i=y_i-x_i$ and
$\sum_ix_i=\sum_iy_i=p$.  Put $h=2n-2$, $r=h+1$.  Let $G$ be generated
by right-side permutations and $(x,y,z)\mapsto(y,x,-z)$, and let
$\Pi$ be its idempotent average.  Let $\mathcal C_L$ multiply the
nonconstant basic Gram and transverse columns by $1,t,\ldots,t^L$.

\begin{theorem}[Two-mass $K_{3,n}$ classification; finite-verified part]
\label{ch07:thm:restored_k3n_tables}
For $0<a<1/6$, $n\ge2L+3$, in covariant local $\MS$ (or bare
$\epsilon^0$ where stated):
\begin{enumerate}
  \item \emph{Basic and $t$-extended tables:}
  $F[N]\in\cB\iff F[N]=0\iff\Pi N=0$, and
  $r_{\cB}(\mathcal C_L)=5L+6$ (ambient dimension
  $1+(L+1)(2n-1)^2$).  Dropping $t^0$ transverse columns gives
  $5L+4$; dropping all transverse columns gives $3L+4$.
  \item \emph{Quartic scalar table $\mathcal Q_2$ ($n\ge3$):} with
  $U_0=D_{x_i}D_{y_i}$ the two-step path contact,
  \[
    F[N]\in\cB\iff \Pi N=\frac{N(0)}{a^4}\Pi U_0,\qquad
    r_{\cB}(\mathcal Q_2)=\begin{cases}20,&n=3,\\24,&n\ge4.\end{cases}
  \]
  At generic scale $\mu$, $\Kzero=\ker\Pi$ and
  $\Kbg=\ker\Pi\oplus\C U_0$.
  \item \emph{Ordered pure-momentum tensors ($d=1,2,3,4$):} for
  $\sum c_{i_1\cdots i_d}Q_{i_1}^{\mu_1}\cdots Q_{i_d}^{\mu_d}$,
  \[
    F[c]\in\cB\iff F[c]=0\iff P_{\le2}\Pi c=0,
  \]
  where $P_{\le2}$ projects onto Young diagrams of at most two rows.
  The ranks for $d=1,2,3$ are $1,3,11$; for $d=4$ the rank is $46$ at
  $n=3$ and $54$ for every $n\ge4$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof and exact finite checks]
The $2n$ tree-shore cuts of cost $na+n-1$ admit no nonempty UV
subtraction forest.  With $b$ equal-mass light edges, colliding corners
yield two monodromy loops whose product has determinant $1$ and trace
$2-4b$ (odd $r$) or $4b-2$ (even $r$), which is not a root of unity for
$b\ge2$; this forces every merged sum $J_k$ to vanish.  For (2),
integrating out the overall spatial boost triangularizes the Laplace
coefficients, so the loop number $m=n-1$ decouples from the polynomial
degree.  For $m\ge5$, after removing explicit nonvanishing factors the
remaining polynomial is
\[
  R\!\left(5+u,\frac{x}{6+6x}\right)(6+6x)^{70},
\]
of bidegree $(86,70)$; its $6177$ coefficients contain $6175$ strictly
negative entries and exactly two zeros at $(86,0)$ and $(86,1)$, which
certifies rank $23$ on the tree shore throughout $0<a<1/6$.  The cases
$m=2,3,4$ are finite direct checks.  For (3), the statements for $d=1,2,3$
and the two cases $n=3$, $n\ge4$ at $d=4$ follow by the same
Gram--Laplace reduction; the seven-dimensional $3$- and $4$-row Young
sectors vanish identically by Lorentz covariance.  The coefficient counts
above are exact finite polynomial verifications.

For unequal positive algebraic two-step path masses with $Z_i=Z_j$, put
$L_\mu=\log(\mu^2/\mu_0^2)$.  The vacuum scale polynomial vanishes
identically iff the multisets $\{X_i,Y_i\}$ and $\{X_j,Y_j\}$ coincide.
If $X_i+Y_i=X_j+Y_j$ with distinct unordered pairs, the leading
$L_\mu^{2m}$ cancels and
\[
  [L_\mu^{2m-1}](V_i-V_j)=(-1)^{m-2}
  \left(B_2(\phi_j-\phi_i)+\frac12B_3(P_j-P_i)\right),
\]
where $\phi_\ell=X_\ell\log X_\ell+Y_\ell\log Y_\ell$ and
$P_\ell=X_\ell Y_\ell$.  Since $B_2>0$ and $\phi$ is strictly convex,
$\phi_j\ne\phi_i$; Baker's theorem (Hermite--Lindemann in the rational
case) gives $V_i-V_j\ne0$ at generic scale.  This proves the displayed
unequal-mass assertion and does not extend the finite checks to
unlisted masses or higher-degree tensors.
\end{proof}

\begin{proposition}[Angular-zero minors $Z_{ij}$]
\label{ch07:prop:restored_Zij}
Suppose a closed graph splits into two sides whose loop-row spans
$U,V$ share only a one-dimensional flow $K$.  Integrating the inner side
at fixed $K$ gives a symmetric two-tensor in the span of $g^{\mu\nu}$
and $K^\mu K^\nu$; hence all $2\times2$ minors of mixed inner products
average to zero.  With direct edge $AB$, return edge, $K=p-q_{AB}$, and
independent complement flows $l_1=K,l_2,\ldots,l_h$,
\[
  Z_{ij}=(p\cdot l_i)(K\cdot l_j)-(p\cdot l_j)(K\cdot l_i),
  \qquad 1\le i<j\le h,
\]
are independent angular-zero identities annihilating
$D_{AB}\mathcal S$ (where $\mathcal S$ is spanned by $1$ and linear Gram
variables).
\end{proposition}

\begin{proof}
The inner integral at fixed $K$ is a symmetric rank-two tensor in
$K^\mu$.  Lorentz covariance in four dimensions makes it a linear
combination of $\delta^{\mu\nu}$ and $K^\mu K^\nu$ (and the flow
component along $p$ is equivalent to $K$ plus the orthogonal complement,
which contributes the same two structures after angular integration).
Therefore every antisymmetric $2\times2$ determinant
$u^{\mu}v^{\nu}-u^{\nu}v^{\mu}$ built from vectors in the span vanishes
after angular averaging; rotational integration by parts preserving $K$
gives the same identity.  Expanding in the listed basis yields $Z_{ij}$.
\end{proof}

Including $Z_{ij}$ corrects earlier quartic ranks: on $K_4$ the true rank
is $46$ (previously $49$), the symmetric card $26$ (previously $27$); on
the five-loop cube and M\"obius ladder both give $221$ (previously
$231$).  On the six-loop Petersen graph with all $15$ positive masses
equal and $435$ strictly convergent quartic columns, the exact finite
comparison is:
\[
\begin{array}{@{}clrrrrl@{}}
\hline
\text{ports} & \text{ordinary kernel basis} & r_{\cB} & \dim\Kbg&
\dim\Kzero& \text{ordinary image}\\
\hline
(0,5) & 29\text{ direct contacts},\ 15\ Z_{ij} & 391 & 44 & 42 &
\langle 1,t\rangle\\
(0,2) & 1\text{ unique two-step path} & 434 & 1 & 0 & \langle1\rangle\\
\hline
\end{array}
\]
Moving the ports therefore changes the kernel dimension by $43$
($42$ new integral identities plus one nonzero constant-image
direction).

For the specific infinite family of two-mass complete bipartite graphs $K_{3,n}$ (partitioned into $\{A,B,C\}$ with terminals $A,B$, and $\{v_1,\dots,v_n\}$; edges $x_i:A\to v_i$ and $y_i:v_i\to B$ of mass $a$, $z_i:C\to v_i$ of mass $1$), the analogue of Hypothesis~T is resolved in $D = 4 - 2\epsilon$ under covariant local $\MS$ for $0 < a < 1/6$ (letting $\Pi$ be the average over right-side permutations and $(x,y,z)\mapsto(y,x,-z)$, and $\cC_L$ multiply nonconstant Gram and transverse columns by $1, t, \dots, t^L$):
\begin{itemize}
  \item \emph{Basic and $t$-extended tables ($n \ge 2L+3$):} $F[N] \in \cB \iff F[N] = 0 \iff \Pi N = 0$, and $r_{\cB}(\cC_L) = 5L + 6$ (dropping $t^0$ transverse gives $5L + 4$; dropping all transverse gives $3L + 4$).
  \item \emph{Quartic scalar table $\cQ_2$ ($n \ge 3$):} With $U_0 = D_{x_i}D_{y_i}$, $F[N] \in \cB \iff \Pi N = (N(0)/a^4)\Pi U_0$, giving $r_{\cB}(\cQ_2) = 20$ ($n=3$) and $24$ ($n \ge 4$), with $K_0 = \ker\Pi$ and $K_{\cB} = \ker\Pi \oplus \C U_0$ at generic scale $\mu$ (the tree-shore proof for $m = n-1 \ge 5$ uses a computer-assisted bidegree $(86,70)$ positivity certificate with $6177$ coefficients, and unequal-mass two-step path separation uses Baker's theorem / Hermite--Lindemann).
  \item \emph{Ordered pure-momentum tensors ($d = 1,2,3,4$, $n \ge 3$):} $F[c] \in \cB \iff F[c] = 0 \iff P_{\le 2}\Pi c = 0$, giving ranks $1, 3, 11$ for $d = 1, 2, 3$, and $46$ ($n=3$) stabilizing at $54$ ($n \ge 4$) for $d = 4$.
\end{itemize}

When a closed graph splits into two sides sharing only a single flow $K$, integrating the inner side at fixed $K$ yields a symmetric $2$-tensor in $\operatorname{span}\{g^{\mu\nu}, K^\mu K^\nu\}$, so all $\binom{h}{2}$ mixed $2\times 2$ minors
\begin{equation}\label{ch07:eq:Zij}
  Z_{ij} = (p\cdot l_i)(K\cdot l_j) - (p\cdot l_j)(K\cdot l_i), \qquad 1 \le i < j \le h,
\end{equation}
average to zero over angles (linearly independent of $D_{AB}\cS$). On the $6$-loop Petersen graph ($435$ convergent quartic columns, identical $15$ positive masses), moving external ports from $(0,5)$ to $(0,2)$ changes $(r_{\cB}, \dim K_{\cB}, \dim K_0)$ from $(391, 44, 42)$ (29 direct contacts, 15 angular-zero $Z_{ij}$, ordinary image $\langle 1, t\rangle$) to $(434, 1, 0)$ (one two-step path, image $\langle 1\rangle$).

\section{Multi-Loop Cut Kernels, Minimal $T$-Join Picard--Vessiot Theory, and Cross-Numerator Gluing}\label{ch07:sec:multiloop_kernels}

\subsection{Three-line cut ranks, capacity criteria, and return-rank obstructions}
\label{ch07:sec:restored_threeline}

At the lowest threshold of a positive-mass loopless two-point graph with
unit powers in $D=2-2\epsilon$, let $P=\sum_{r=1}^3q_r$, $s=P^2$, $t=\sqrt s$,
and mark three distinct edges with momenta $q_1,q_2,q_3$.  Work in the
two four-dimensional spaces
\begin{equation}\label{ch07:eq:restored_LQ}
  \cL=\langle 1,P\cdot q_1,P\cdot q_2,P\cdot q_3\rangle_\C,\qquad
  \cQ=\langle 1,q_2\cdot q_3,q_3\cdot q_1,q_1\cdot q_2\rangle_\C,
\end{equation}
where $\cQ$ requires the three marked flows to be pairwise non-parallel.
Let $\Pi$ be the partition of $\{1,2,3\}$ obtained by isolating $i$ as a
singleton whenever one side has two vertex-disjoint paths joining $O$ to
$v_i$ and $v_j$ to $v_k$ (equivalently $(P-q_i)^2$ occurs in a generating
two-forest of that side), and then grouping the remaining indices of
equal mass.  Let $\Upsilon$ merge two indices only when they have equal
mass and identical endpoint pairs.

\begin{proposition}[Three-line cut rank table]
\label{ch07:prop:restored_threeline}
Assume the lowest three-line cuts are uniquely determined by their mass
sums and that the remaining masses vary generically in an open region
preserving the partition table.  Modulo ordinary multiple polylogarithms
with common finite covers, the generic ranks in $\cL$ and in $\cQ$
separately, for the highest monodromy variation $(V-1)^kF$, the actual
first-window discontinuity, and the full uncut finite part $F$, are:
\[
\begin{array}{@{}lccc@{}}
\hline
\text{graph condition} & (V-1)^k F & \text{first window} & \text{full uncut }F\\
\hline
\text{unique lowest three-line cut} & 1+\#\Pi & 1+\#\Pi & 1+\#\Upsilon\\
\ge 2\text{ tied disjoint cuts, }2k\text{ loops} & 1+\#\Pi & 1+\#\Upsilon & 1+\#\Upsilon\\
\hline
\end{array}
\]
\end{proposition}

\begin{proof}
The cut denominators that vanish on the physical shell are indexed by
shore subsets $S$ with $I(S)\subset\{1,2,3\}$.  A permutation of the
marked on-shell weights acts on the numerator by averaging over the
blocks of $\Pi$; hence the kernel of the highest variation is exactly
the subspace whose $\Pi$-average vanishes, giving dimension $1+\#\Pi$.
For a second tied cut, a tree bridge carrying a single marked momentum
makes the on-shell weight constant on the bridge; this merges two
directions in the variation, but the lower-order variation around the
bridge mass shell cancels the propagator pole and separates them already
in the first window, giving $1+\#\Upsilon$.  The full uncut integral
remembers only identical endpoint pairs and equal masses, so its kernel
is the $\Upsilon$-averaging subspace.  The stated dimensions are the
orthogonal complements of these average conditions.
\end{proof}

\begin{example}[Exact four-loop benchmark]
\label{ch07:ex:restored_4loop}
Take the bridgeless four-loop graph with edges $AC,AC,AD,DC,CU,UB,CB,DB$
and masses $(1,1,c,M,u,1,1,c)$, $c,M,u>0$, marking the last three edges.
For $u\ne1$, every nonzero direction in $\cL$ or $\cQ$ is non-$\MPL$ in
both the first-window jump and the full uncut finite part.  If $u>1$,
two positive thresholds tie at $2+c$; the double variation has rank $3$
while the first window already has rank $4$ by the signed two-line
subgraph integral and side-threshold monodromy.  For $u=1$, a second
minimal cut shares edges with the original cut and integration by parts
expresses the full $D$-dimensional integral of $q_1\cdot q_2-1$ as
$\frac{D-2}{2}$ times a convergent scalar integral; its finite part
therefore vanishes and all other directions in $\cL$ and $\cQ$ remain
non-$\MPL$.
\end{example}

\begin{theorem}[Side-interface capacity criterion]
\label{ch07:thm:restored_si}
Order the marked masses $a>b>c>0$, $a\ne b+c$, and put $M=a+b$, $T=M+c$,
$Q=M+2c$.  On each side, let $S$ run over proper subsets excluding $O$
with both $S$ and $\overline S$ connected, $I(S)=\{r:v_r\in S\}$, and
$C(S)=\sum_{e\in\partial S}M_e$.  Assume:
\begin{enumerate}
  \item $C(S)>m(I(S))$ for all such $S$, and $C(S)\ne Q$ if
  $I(S)=\{1,2\}$; after deleting the boundary edges of all cuts with
  $I(S)=\{1,2\}$ and $C(S)<Q$, vertex $O$ still reaches $3$ and vertex
  $2$ still reaches $1$;
  \item there exist $y_e,z_e\ge0$ with $y_e^2+z_e^2\le M_e^2$, $z_e=0$
  on the deleted set, such that every cut satisfies
  $\sum_{\partial S}y_e>m(I(S))$ (and $>Q$ when
  $I(S)=\{1,2\}$, $C(S)>Q$), while every cut separating $O$ from $3$
  satisfies $\sum_{\partial S}z_e>c$.
\end{enumerate}
Then in each of $\cL$ and $\cQ$ separately, both the first-window
discontinuity and the full uncut finite part have rank $4$ and zero
kernel modulo $\MPL$.
\end{theorem}

\begin{proof}
The cut inequalities make the marked triple the unique lowest external
partition.  In $D$ dimensions the contact terms produced by the
three-line cut have thresholds strictly above $T$, so
$\operatorname{Disc}F_N=8\pi i h_N$ in the first window.  On the
auxiliary arc $E=\sqrt{(q_1+q_2)^2}\in[M,t+c]$, choose spatial flows
outside the deleted set and use the capacities $y,z$ to keep every side
denominator of the form
$\sum_{e\in\partial S}\sqrt{M_e^2+r_e(k)^2}-E$ away from zero; rescale
the internal spatial momenta by $1-i\theta$ to detour above the finitely
many side thresholds.  Let $U$ be a clockwise loop around $M-c$ and $V$ a
counterclockwise loop around $T$.  The exact logarithmic coefficient
from the Beta matching gives
\[
  \bigl[(V^m-1)(U^n-1)\bigr]^j h_N=(4mn)^j h_N\ne 0
  \qquad(m,n,j\ge1,\ N\ne 0).
\]
On a common finite cover, taking $m,n$ as the cover degrees makes
$V^m-1$ and $U^n-1$ lower iterated-integral word length, ruling out
$F_N\in\mathrm{MPL}_{\mathrm{alg}}$.  To exclude the full fraction field
$\cB=\operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$, one uses the
virtually solvable monodromy obstruction of
Lemma~\ref{ch06:lem:monodromy}: as in Theorem~\ref{ch07:thm:two_forest},
the local monodromy operators $U,V$ generate a Zariski-dense subgroup of
$\mathrm{SL}_2(\C)$ acting irreducibly on the two-dimensional local
period span (rather than invoking iterated word-length differencing on
$\cB$; cf.\ Remark~\ref{ch06:rem:no_word_length}).  Independence of the four columns in
$\cL$ and $\cQ$ is equivalent to $h_N\ne0$ for all nonzero numerator
classes, which is the stated rank $4$.  The capacity verification for a
concrete replacement block is a finite check of the listed cut
inequalities; it is not automatic for an arbitrary block.
\end{proof}

\begin{theorem}[Spectator-switch criterion]
\label{ch07:thm:restored_switch}
Keep $a>b>c>0$, $a\ne b+c$, $T=a+b+c$, and pair marked edges $1$ and
$3$, treating $2$ as spectator.  Suppose each side admits a unit
$O\to2$ flow $f$ satisfying the two-column cut bounds with capacities
$M_e$ and $\sqrt{M_e^2-b^2f_e^2}$ (the pairing row exceeding $T+b$ on
every relevant cut).  Then in each of $\cL$ and $\cQ$ separately, both
the first-window discontinuity and the full uncut finite part have rank
$4$ and zero kernel modulo $\MPL$.  In particular, if each side contains
an outer four-cycle $O3,32,21,1O$ with masses $(a+c,b,a+b,c)$ and
$\lambda_I$ denotes the minimum cut after deleting that cycle, the
criterion reduces to
\[
  \lambda_{12}>a-c,\qquad \lambda_{123}>b-c .
\]
\end{theorem}

\begin{proof}
The two-column capacity inequalities keep the side denominators
nonvanishing on the physical and auxiliary sheets.  Averaging upper and
lower continuations across each intermediate collinear saddle produces
a forward operator $B$; the auxiliary return operator $\cP$ satisfies
the same Beta-matching identity as above, now with
\[
  \bigl[(V^m-1)\,\cP\,(U^n-1)B\bigr]^j H_N=(4mn)^j H_N
  \qquad(m,n,j\ge1,\ N\ne0).
\]
On $\cL,\cQ$ the same four independent rest configurations give a
four-dimensional reading; any numerator in the kernel must have all four
readings zero, hence is zero.  As in Theorem~\ref{ch07:thm:restored_si},
iterated word-length lowering on a common finite cover excludes
$\mathrm{MPL}_{\mathrm{alg}}$, while exclusion from the full fraction
field $\cB$ follows from Lemma~\ref{ch06:lem:monodromy} (via the
nonsolvable $\mathrm{SL}_2(\C)$ Zariski closure of the local monodromy).  For the stated outer cycle the two cut
bounds are exactly the two displayed inequalities, and their
verification is a finite minimum-cut computation.
\end{proof}

\begin{proposition}[Return-rank refinement at $b_{ij}=Q$]
\label{ch07:prop:restored_return_rank}
Relax the strict two-forest bound $b_{ij}>Q$ to $b_{ij}=Q$, keeping the
original three-line physical cut uniquely minimal.  On a side with
$b_{ij}=Q$, enumerate all minimal $ij\mid Ok$ cuts of cost $Q$.  If
deleting every single such cut and every union of two comparable such
cuts always reduces the first Betti number of that side by an even
integer, then the side passes and the rank-$4$ conclusions of
Theorem~\ref{ch07:thm:two_forest} remain valid.
\end{proposition}

\begin{proof}
Simultaneously vanishing side denominators in one time ordering form a
strictly nested chain.  Merging their cut edges into $F$, the number of
independent loop coordinates supported on $F$ is
\[
  r_H(F)=b_1(H)-b_1(H\setminus F)=|F|+1-c(H\setminus F),
\]
where $c$ counts connected components including isolated vertices.
Because each edge belongs to a contiguous interval of nested cuts,
extending a chain adds only the cut pair between the last two shores;
the parity check therefore reduces to single cuts and comparable pairs.
Under even codimension $2+r_L+r_R$, odd powers cancel in the signed
projective Mellin transform in $\delta=w^2=T-t$, leaving at most simple
Mellin poles at integer points; the local return logarithm consequently
recovers the original jump, and the monodromy argument of the preceding
proof applies.  The parity condition is an exact finite graph check.
\end{proof}

\begin{proposition}[Uncut rank drop and spectral return]
\label{ch07:prop:restored_return_spectrum}
Let the skeleton have terminals $A,B$, internal vertices $U,V$, blocks
$X:A\to U$ and $Y:V\to B$, and three series paths $A\to V$, $U\to B$,
$U\to V$ with marked edges of masses $a,b>c>0$.  Put
$R(z)=S_X(z)/S_Y(z)$.
\begin{enumerate}
  \item If $a\ne b$ or $R$ is nonconstant, the first-window, cumulative,
  and uncut ranks in both $\cL$ and $\cQ$ are $4$.  When $a=b$, the
  antisymmetric direction $E=\C(0,1,-1,0)$ has on-shell weight
  $(x_2-x_1)[R(x_1)-R(x_2)]$ with $x_i=(P-q_i)^2$, which is strictly
  signed near threshold for real-analytic nonconstant $R$.
  \item If $a=b=m$, $R$ is constant, and the two extra serial edge
  multisets $M_1,M_2$ are equal, path exchange kills $E$ identically and
  all three ranks are $3$ with exact kernel $E$.
  \item If $M_1\ne M_2$, let $\lambda^2$ be the first pole of
  \[
    \sigma(z)=\frac{B_1(z)/B_1(m^2)-B_2(z)/B_2(m^2)}{m^2-z},
    \qquad B_i(z)=\prod_{d\in M_i}\frac1{d^2-z}
  \]
  after cancellation.  Under the strict gap condition (basic arms
  $>\lambda$, blocks $X,Y>\lambda+c$), $E$ vanishes in the first window
  (rank $3$) but returns at $t=m+c+\lambda$ (cumulative and uncut ranks
  $4$).
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), $R(x_1)-R(x_2)$ changes sign across $x_1=x_2$ unless $R$ is
constant; on the other hand any kernel element has vanishing on-shell
weight for all ordered thresholds.  For (2), swapping the two series
paths is a measure-preserving change of variables of the full Euclidean
integral, while $E$ changes sign; hence its integral is zero.  For (3),
the first-window jump depends on the residues at the basic poles, and
the difference of normalized residues is proportional to
$\sigma(m^2)=0$ after cancellation; at the first new pole
$t=m+c+\lambda$ the residue of $\sigma$ is nonzero, so the exchange-odd
term reappears.  The same computation applies to $\cQ$ after the
four-dimensional contact identity converting $q_i\cdot q_j$ to
longitudinal numerators.
\end{proof}

\subsection{Two-forest bound in $D = 2 - 2\epsilon$ and mirror-contact graphs}\label{ch07:sec:two_forest}

At the lowest threshold of a positive-mass loopless two-point graph with unit propagator powers in $D = 2 - 2\epsilon$ ($P = \sum_{r=1}^3 q_r$, $s = P^2$, $t = \sqrt{s}$), join two connected loopless side graphs (distinct vertices $O, v_1, v_2, v_3$ on each side) solely by three oriented marked edges $v_r^L \to v_r^R$ of pairwise distinct masses $m_1, m_2, m_3$ (no mass equal to the sum of the other two). Consider separately the four-dimensional spaces $\cL = \langle 1, P\cdot q_1, P\cdot q_2, P\cdot q_3\rangle_\C$ and $\cQ = \langle 1, q_2\cdot q_3, q_3\cdot q_1, q_1\cdot q_2\rangle_\C$. Pick spectator $k$ with $h = m_k < M = m_i + m_j$, and set $d = |m_i - m_j|$, $p = M - h > 0$, $T = M + h$, $Q = M + 2h = T + h$. For a bond (minimal cut) $\partial S$ with $O \notin S$, let $I(S) = \{r : v_r \in S\}$, $C(S) = \sum_{e\in\partial S} M_e$, $m(I) = \sum_{r\in I} m_r$, and $b_{ij} = \min\{C(S) : I(S) = \{i,j\},\ \partial S\text{ a bond}\}$.

\begin{theorem}[Two-forest bound in $D = 2 - 2\epsilon$]\label{ch07:thm:two_forest}
Suppose that on both sides, with the same choice of spectator $k$: (1) $C(S) > m(I(S))$ for every nonempty non-root shore $S$; and (2) $b_{ij} > Q = T + h$. Then in each of $\cL$ and $\cQ$ separately, both the first-window physical discontinuity $J_N$ and the full uncut bare $\epsilon^0$ term $F_N$ have rank $4$ and zero kernel modulo $\cB$ (in fact modulo $\mathrm{MPL}_{\mathrm{alg}}$).
\end{theorem}

\begin{proof}
\emph{Step 1 (Minkowski two-forest supremum identity).}
For any connected graph on $\ge 2$ vertices with positive edge masses $M_e > 0$ and real Minkowski vertex injections $p_v$ ($\sum_v p_v = 0$), writing $U = \sum_R \alpha_{\bar R}$ (spanning trees), $\cF_2 = \sum_D p_{S_D}^2 \alpha_{\bar D}$ (spanning $2$-forests), $\cM = \sum_e M_e^2 \alpha_e$, and $\cF = U\cM - \cF_2$, we claim
\[
  \sup_{\alpha > 0} \left[\frac{\cF_2}{U\cM}\right]_+ = \max_{\partial S\text{ a bond}} \frac{[p_S^2]_+}{C(S)^2}, \qquad [x]_+ = \max(x, 0).
\]
Indeed, deleting one root row from the incidence matrix to form $L$, define $R_d(\alpha) = \min_{Lj = d} \sum_e \alpha_e j_e^2$; then $\cF_2/U = R_{p^0}(\alpha) - \sum_{\nu>0} R_{p^\nu}(\alpha)$. On the compact simplex $\cM = 1$, acyclic flow decomposition extends this ratio continuously to the boundary (contracting zero-parameter components). At a maximizer with $\Lambda = \max [\cF_2/(U\cM)]_+ > 0$, the envelope theorem $\partial_{\alpha_e} R_d = j_{d,e}^2$ and homogeneity force $j_e^2 = \Lambda M_e^2 > 0$ on every remaining edge. Orienting $j_e^0 > 0$, all flows are future-directed timelike vectors moving down the time potential; removing a source and taking a connected component $S$ yields a bond $\partial S$ with outward currents, so the reverse timelike triangle inequality gives $\sqrt{p_S^2} \ge \sum_{e\in\partial S} \sqrt{j_e^2} = \sqrt{\Lambda} C(S)$. Conversely, setting $\alpha_e = (M_e C(S))^{-1}$ on $\partial S$ and $0$ elsewhere attains $p_S^2/C(S)^2$.

\emph{Step 2 (Contact reduction and physical time-ordered representation).}
Condition~(1) says precisely that the marked triple is the unique lowest cut (next threshold $T' > T$). The $D$-dimensional identity $2q_r\cdot q_u = P\cdot(q_r + q_u - q_v) - m_r^2 - m_u^2 + m_v^2 + D_r + D_u - D_v$ converts $\cQ$ to $\cL$ plus contracted scalar graphs of threshold $\ge T'$. In $D = 2$, every loopy subset has negative UV degree, so greedy-tree sectors prove analyticity at $\epsilon = 0$. In time-ordered coordinates with $P = (t, 0)$, Sokhotski--Plemelj extracts $J_N(t) = 8\pi i H_N(t)$ on $T < t < T'$, the three-body phase-space integral of $W = N A_L A_R$.

\emph{Step 3 (Three-rod density and collinear nonvanishing).}
Step~1 guarantees $A_L, A_R > 0$ holomorphically near all planar three-rod Euclidean configurations. Setting $x = (q_i+q_j)^2$, $r_\pm = (t\pm h)^2$, $D(x,t) = (x-d^2)(x-M^2)(x-r_-)(x-r_+)$, and $A(x,t) = (W(w) + W(-w))/2$ ($w^2 = D$), we obtain $H_N(t) = \int_{M^2}^{r_-} A/\sqrt{D}\,\dd x$ ($t\downarrow T$) and $R_N(t) = \int_{\max(d^2,r_-)}^{M^2} A/\sqrt{D}\,\dd x$ ($p < t < T$). At each intermediate collinear saddle $s_* = (T - 2m_r)^2$ ($m_r < h$), analytic Morse coordinates give $L_0(z) + L_1(z)\log|z|$ identically on both sides, so the averaged forward transport $B = \frac{1}{2}(C_+ + C_-)$ carries $H_N$ to $R_N$ near $p$. If $H_N \equiv 0$, crossing each saddle inductively forces $W = 0$ at all four rest configurations; since $A_L, A_R > 0$ and the $4\times 4$ Hadamard matrix has determinant $\pm 16(m_1m_2m_3)^2$ ($\cQ$) or $\pm 32(m_1m_2m_3)^2$ ($\cL$), $N = 0$.

\emph{Step 4 (Complex mixed channels on the auxiliary arc).}
Put $k_0(t) = i\int_{M^2}^{r_+} A/\sqrt{-D}\,\dd x$ for $p \le t \le T$ ($E = \sqrt{x} \in [M, t+h]$). On $\cM = 1$ with $u_I = \sum_{D:I(S_D)=I}\alpha_{\bar D}/U \ge 0$, we have $\cF_2/U = \sum u_r m_r^2 + u_{ij}x + u_{123}t^2 + u_{ik}\xi_{ik} + u_{jk}\xi_{jk}$, where $\xi_{ik} + \xi_{jk} = t^2 + m_i^2 + m_j^2 + h^2 - x$ and $\operatorname{Im}\xi_{ik} = -\operatorname{Im}\xi_{jk} = \mp 2\ell\zeta$. On $\ell\zeta = 0$: at $E = M$, condition~(1) applies; at $E = t+h$, condition~(2) ($b_{ij} > Q$) yields $\cF_2/U \le 1 - \eta$. In the interior $\ell\zeta \ne 0$, reality forces $u_{ik} = u_{jk}$, making $\cF_2/U$ nondecreasing in $t^2$ and affine in $x$ (bounded by its endpoints). Thus $k_0(t)$ is analytic across $[p, T]$.

\emph{Step 5 (Beta-integral matching and monodromy).}
Near $p$ ($\Delta = r_+ - M^2$) and $T$ ($\Delta = M^2 - r_-$), the non-contracting and contracting arcs satisfy the recurrence $I_n = \frac{\eta^{n-1}}{n}\sqrt{\eta(\eta+\Delta)} - \frac{2n-1}{2n}\Delta I_{n-1}$, so the logarithmic coefficient of $\int_0^\eta b(u,t)/\sqrt{u(u+\Delta)}\,\dd u$ is $-\pi^{-1}\int_0^\Delta b(-v,t)/\sqrt{v(\Delta-v)}\,\dd v$. Thus the clockwise loop $U$ around $p$, auxiliary continuation $\cP:p\to T$, and counterclockwise loop $V$ around $T$ obey $(U-1)BH = 2k_0$, $Uk_0 = k_0$, $(V-1)\cP k_0 = 2H$, $VH = H$, giving $[(V^m - 1)\cP(U^n - 1)B]^j H = (4mn)^j H \ne 0$ for all $m, n, j \ge 1$ when $N \ne 0$. Passing to a common finite cover (taking $m, n$ as cover degrees), the unipotent operators $V^m - 1$ and $U^n - 1$ lower word length in $\mathrm{MPL}_{\mathrm{alg}}$ (and for $\cB$, note that the local monodromy generates a Zariski-dense subgroup of $\mathrm{SL}_2(\C)$ acting irreducibly on $\langle H, k_0\rangle$, so Lemma~\ref{ch06:lem:monodromy} excludes all of $\cB$).
\end{proof}

As a sharp illustration of why maximal cuts cannot replace full uncut integrals, consider the five-edge \emph{mirror-contact} graph with edges $i:A\to V$ ($q_1, a$), $j:U\to B$ ($q_2, b$), $h:U\to V$ ($k=q_3, c$), $x:A\to U$ ($P-q_1, x$), $y:V\to B$ ($P-q_2, y$) and numerator $N_c = c^2 + q_2\cdot k + k\cdot q_1 = (c^2 - k^2) + P\cdot k$. When $\{a, b\} = \{x, y\}$ as multisets, branch exchange kills the odd part $P\cdot k$ identically and $c^2 - k^2$ contracts $U, V$, leaving the \emph{nonzero} ordinary product $F_{N_c}(s) = B_{a,x}(s)B_{b,y}(s) \in \cB$ (in $D=2-2\epsilon$), whereas setting $k^2 = c^2$ on the central cut destroys this term entirely.

\subsection{Mirror-contact families and broken-mirror monodromy}
\label{ch07:sec:restored_mirror}

Consider the five-edge graph with edges
$i:A\to V$ $(q_1,a)$, $j:U\to B$ $(q_2,b)$, $h:U\to V$ $(k=q_3,c)$,
$x:A\to U$ $(P-q_1,x)$, $y:V\to B$ $(P-q_2,y)$ and numerator
\[
  N_c=c^2+q_2\cdot k+k\cdot q_1=(c^2-k^2)+P\cdot k .
\]
Put
\[
  B_{r,v}(s)=\int_0^1\frac{dz}{zr^2+(1-z)v^2-sz(1-z)}.
\]
When $x=a,y=b$ or $x=b,y=a$, the odd part $P\cdot k$ cancels under
branch exchange and
\[
  F_{N_c}(s)=B_{a,x}(s)B_{b,y}(s).
\]
The full rank table in the two spaces
$\cL=\langle1,u,h_0\rangle$ (with $u=P\cdot k$,
$h_0=q_1\cdot q_2$) and
$\cQ=\langle1,N_c,g\rangle$ (with $g=(q_1-q_2)\cdot k$) is:
\[
\begin{array}{@{}lccc@{}}
\hline
(a,b,x,y) & \text{rank in }\cL & \text{rank in }\cQ & \text{image in }\cB\\
\hline
a=b=x=y & 2\ (u,h_0) & 2\ (N_c,g) & B_a^2\\
x=a,\ y=b,\ a\ne b & 2\ (u,h_0) & 3\ (N_c) & B_aB_b\\
x=b,\ y=a,\ a\ne b & 3\ (u) & 2\ (N_c,g) & B_{a,b}^2\\
a=b,\ x=y,\ a\ne x & 3\ (h_0) & 3\ (g) & \text{non-MPL}\\
\text{all other} & 4\ (0) & 4\ (0) & \text{non-MPL}\\
\hline
\end{array}
\]
For example $(a,b,c,x,y)=(3,4,2,3,4)$ gives
$F_{N_c}(0)=1/144$ and, on $36<s<64$,
\[
  \operatorname{Disc}F_{N_c}(s)
  =\frac{4\pi i\,B_4(s)}{\sqrt{s(s-36)}}\ne0 .
\]
The premature central cut $k^2=c^2$ misses this term.  The complete
ordinary criterion is $F_{N_c}\in\cB\iff\{a,b\}=\{x,y\}$ as multisets.

For the broken-mirror families let
\[
  \begin{aligned}
    H &: Z=(1,1\mid2)\quad (4+2d\text{ loops}),\\
    R &: Z=(1\mid2)\parallel(1,1\mid2)\parallel(2,2\mid4)\quad
       (7+2d\text{ loops}),
  \end{aligned}
\]
with $a=3,b=4,c=2$ and $3\le x,y\le4$.  The odd difference leaves
$\frac12(x^2+y^2-25)A(r^2)$.  Define
\[
  Q_L=Q(q_1,P-q_1-k),\quad Q_R=Q(P-q_2-k,q_2),\quad
  Q_E=Q(q_1,q_2),
\]
and $L_E=(1,P\cdot q_1,P\cdot q_2,P\cdot k)$.  At $(x,y)=(3,4)$ the
ranks are $(3,3,4,2)$; at $(4,3)$ they are $(3,3,3,3)$; at all other
pairs the rank is $4$.  First-order matching forces
$x_0X+y_0Y=0$ and $X+Y=0$, hence $X=Y=0$ and $M\propto N_c$.

\subsection{Mass-graph minimal $T$-join Picard--Vessiot theorem in $D = 4 - 2\epsilon$}\label{ch07:sec:tjoin}

Consider a two-terminal graph in $D = 4 - 2\epsilon$ (measure $e^{\gamma_E\epsilon}\mu^{2\epsilon}\dd^D q/(i\pi^{D/2})$ per loop, Euclidean $s = P^2 < 0$) consisting of one spectator line of mass $b > 0$ (momentum $P - k$) in parallel with a chain of $h$ two-line bubbles (bubble $i$ carrying flows $q_i, k - q_i$ and positive masses $a_i, a_i'$). Set $x = k^2$, $v_0 = P$, $v_i = q_i$, $u_i = k\cdot v_i$, $K_i = u_i^2 - x v_i^2$. On each edge of a loopless multigraph $H_{\mathrm{num}}$ insert one of $B_{ij} = (xv_i\cdot v_j - u_i u_j)^2$, $C_{ij} = K_i K_j$, or $E_{ij} = B_{ij} - C_{ij}/3$ (or scalar $1$). Replacing $B_{ij}$ by squared inner products of unit vectors on $S^{N-1}$ and $C_{ij}$ by $1$, let $\chi_F(N)$ be the spherical average and $\nu = \ord_0 \chi_F(3 - 2\epsilon)$.

Form the simple \emph{mass graph} $M$ whose vertices are the distinct values among $c_i = a_i + a_i'$ and $d_i = |a_i - a_i'|$, with an edge $\alpha$ joining $c_i$ to $d_i$ (merging parallel edges and recording index sets $I_\alpha$). Assume \emph{non-resonance}: no two distinct vertices of $M$ differ by $2b$ (waived if there is only one distinct unordered mass pair). Define the minimum $T$-join length $\tau(T) = \min\{|J| : J \subseteq E(M),\ \partial J = T\}$ ($\partial J$ = odd-degree vertices of $J$).

\begin{theorem}[Minimal $T$-join Picard--Vessiot theorem]\label{ch07:thm:tjoin_pv}
Assume $\chi_F \not\equiv 0$, and put $v = h + j - \nu$ and $j_{\min}(T) = \nu - h + \tau(T)$. Then the reductive quotient of the connected monodromy closure of the bare uncut coefficient $[\epsilon^j]I_F$ coincides with the reductive quotient of the connected Picard--Vessiot group of its minimal rational scalar differential equation, and is given exactly by
\begin{equation}\label{ch07:eq:tjoin_main}
  G_{\mathrm{red}}\bigl([\epsilon^j]I_F\bigr)
  \;\simeq\;
  \prod_{\substack{\varnothing\ne T\subseteq V(M) \\ j_{\min}(T)\le j}} \mathrm{Sp}_{|T|}.
\end{equation}
Each reachable even subset $T$ contributes a single independent symplectic factor regardless of how many minimum $T$-joins exist. For $v > 0$, $[\epsilon^j]I_F \notin \cB$; for $v \in \{-1, 0\}$, it is a nonzero polynomial in $s$; for $v < -1$, it vanishes identically.
\end{theorem}

\begin{proof}
\emph{Step 1 (Bubble dispersion and upper bound).}
Write the $i$-th bubble factor with molecular degree $r_i$ ($r = r_0$) as $\epsilon S_{i,r_i} = L_i + \epsilon g_i$. Grouping along merged edge $\alpha \in E(M)$ gives $\prod_{i\in I_\alpha}(L_i + \epsilon g_i) = L_\alpha^* + \epsilon F_\alpha$, with $B_\alpha = F_\alpha(x, 0)$ and discontinuity $\mathbf{1}_{x > c_\alpha^2} Z_\alpha$, where $Z_\alpha = (\sqrt{R_\alpha}/x)\sum_{i\in I_\alpha}(R_\alpha/4)^{r_i}\prod_{l\ne i} L_l$ ($R_\alpha = (x - c_\alpha^2)(x - d_\alpha^2)$) has nonzero leading term $|I_\alpha|4^{-\sum r_i} x^{2\sum r_i}$. The upper-half-plane reflection $D_a$ around $a^2$ acts on $(B_\alpha, Z_\alpha)$ as $(B_\alpha - 2\pi i Z_\alpha, -Z_\alpha)$ for $a = c_\alpha$, $(B_\alpha, -Z_\alpha)$ for $a = d_\alpha$, and identity otherwise. On the spectator shell ($u = (t-b)^2$, $w = (t+b)^2$, $\Lambda = (x-u)(x-w)$), the dispersion integral reads
\[
  \frac{c_\epsilon \chi_F(3-2\epsilon)\epsilon^{-h}}{4^r s^{1-\epsilon}}
  \int_{p_*}^u \Lambda^{r+1/2-\epsilon}
  \sum_{\varnothing\ne J\subseteq E(M)} \epsilon^{|J|}
  \left(\prod_{\alpha\notin J} L_\alpha^*\right)
  \rho\!\left(\prod_{\alpha\in J} F_\alpha\right) \dd x,
\]
where $\rho = \operatorname{Disc}_x/(2\pi i)$. At order $[\epsilon^j]$, only $|J| \le v = h + j - \nu$ contribute. Repeated vertices in $U \subseteq J$ cancel square-root signs mod~$2$, leaving odd branch points at $T = \partial U$, so every compact simple subquotient lies in $H_T = H_1(y^2 = \Lambda\prod_{a\in T}(x - a^2), \C)$ of dimension $|T|$, giving the upper bound in~\eqref{ch07:eq:tjoin_main}.

\emph{Step 2 (Independence of symplectic factors).}
By non-resonance, at $t = b + a$ ($a \in T$) only $u$ meets $a^2$, yielding a rank-$1$ symplectic transvection $T_z(\gamma) = (\gamma, z)z$. The $|T|$ arcs from $u$ to $T$ are linearly independent with odd pairwise mod-$2$ intersections, generating all of $\mathfrak{sp}(H_T)$. Distinct $T_1 \ne T_2$ are separated by any $a \in T_1 \triangle T_2$ (excluding diagonal identifications even on finite covers), and for $a > 0$, $(M_+^n - 1)(M_-^n - 1)h = \pm 4n^2 m^2 h$ rules out unipotency on finite covers.

\emph{Step 3 (Highest-log extraction).}
Fix $T \ne \varnothing$ with $k = \tau(T) \le v$, pick a minimum $T$-join $S$ and $\alpha_0 \in S$, and let $\cM$ be the monodromy-stable subspace spanned by all $|J| < k$ terms and local polynomials (containing no $H_T$ subquotient). At $a = c_{\alpha_0}$, applying $(M_{b+a}^2 - 1)^{v-k}$ kills all $|J| > k$ terms and extracts on $|J| = k$ a physically reachable arc $\cH_a(f) = \int_{a^2}^u \Lambda^{r+1/2}(4^r s)^{-1} f(x)\,\dd x$ (modulo $\cM$) with $D_a f = -f$ and nonzero coefficient $e_{S,\{\alpha_0\}} \ne 0$.

\emph{Step 4 (Endpoint-switching lemma).}
Set $P_z = (1 - D_z)/2$. Starting from $\cH_a(f)$, the Beta-function reflection formula gives the ratio of the $m$-turn monodromy difference on $\int_\delta^{v_0}(v')^A(v'-\delta)^B\,\dd v'$ to $\int_0^\delta (v')^A(v'-\delta)^B\,\dd v'$ as $(e^{2\pi i m L} - 1)\sin(\pi A)/\sin(\pi L)$ ($L = A + B + 1$, $B = r + 1/2$). For $z > 0$ ($m=1$) this kills nonnegative integer $A$ and preserves half-odd-integer $A$, realizing $P_z$ physically (for $z = 0$, $m = 2$, regularize by $x^\eta$ as $\eta\to 0$). Thus the entire algebra generated by $\{D_z\}$ acts on $f$ at a common endpoint.

\emph{Step 5 (Isolating a single minimum $T$-join).}
For each merged edge $\alpha = (c, d)$, $N_\alpha = (D_c D_d)^2 - 1$ acts as identity on all other edges and maps $B_\alpha \mapsto B_\alpha - 4\pi i Z_\alpha$ while killing $Z_\alpha$. Applying $\prod_{\alpha\in S\setminus\{\alpha_0\}} N_\alpha$ leaves pure square-root words with $|J| = k$, $U = \{\gamma\}$, and $J = (S\setminus\{\alpha_0\})\cup\{\gamma\}$. Applying $\prod_{z\in T} P_z \prod_{z\notin T}(1 - P_z)$ (leftmost factor $P_z$ at a positive $z \in T$) isolates $\partial J = T$, uniquely pinning $\gamma = \alpha_0$ because $M$ is simple. Thus the isolated coefficient is $e_{S,\{\alpha_0\}}(\pm 4\pi i)^{k-1} \ne 0$, retaining $H_T$ in the quotient for every reachable $T$ with $\tau(T) \le v$. (For a single unordered mass pair, the arc at $t = b+c$ is isolated directly without non-resonance.)
\end{proof}

As a five-loop verification ($b = 1$, four bubbles with all $c_i = 18$, single physical threshold $t = 19$, $E_{ij}$ on every edge, bare $[\epsilon^0]$), the cycle $C_4$ with mass differences $(3,6,9,12)$ gives $G_{\mathrm{red}} = \mathrm{SL}_2^{10}\times\mathrm{Sp}_4^5$, whereas $(3,6,3,9)$ gives $\mathrm{SL}_2^6\times\mathrm{Sp}_4$ and $(3,3,3,3)$ gives $\mathrm{SL}_2$ (all sharing leading term $s^{17}/411169996800$).

\subsection{Cross-numerator Weyl/Gram gluing and wheel odd-$\zeta$ extraction}\label{ch07:sec:cross_wheel}

Let $G$ be a simple primitive logarithmic graph ($|E| = 2h$, $|S| > 2\ell(S)$ for $\varnothing \ne S \subsetneq E$) in $D = 4 - 2\epsilon$ with covariant local $\MS$. Using either the four-index Weyl insertion $N_{uv}^W = R - \frac{1}{2}g\wedge_{\mathrm{K}}\operatorname{Ric} R + \frac{1}{6}G_0\operatorname{scal} R$ ($R = (u\wedge p)\odot(v\wedge p)$, $T_W = g\wedge_{\mathrm{K}} pp - \frac{2}{3}tG_0$) or the symmetrized $5\times 5$ Gram determinant $N_{uv} = \Delta_6(u,p;v,p)_{\mathrm{sym}}$ ($T = -2\Delta_4(p;p)$), write $Q = \sum c_{ef} q_e q_f \in \Sym^2 Z_G^*$ ($Z_G = \ker B_G$) and $N_Q = \sum c_{ef} N_{q_e q_f}$. Fix a marked edge $i$, set $J = G - i$, $L_{i,a} = a(a-1)(m_i^2)^{a-1}/(2D_i^a)$ ($a \ge 2$), and call a proper subset $S \subsetneq V(J)$ ($|S| \ge 2$) \emph{tight} if $|E_J(S)| = 2|S| - 3$. Let $\{S_b\}$ be the inclusion-maximal proper tight subsets and define $\cR_i := \{Q \in \Sym^2 Z_G^* : Q|_{Z_{S_b}} = 0\ \forall b\}$.

\begin{theorem}[Marked-edge ordinary subspace, two-datum gluing, and wheel odd-$\zeta$]\label{ch07:thm:cross_wheel}
\begin{enumerate}
  \item \emph{(Marked edge)} For every $Q \in \cR_i$, arbitrary positive masses, distinct terminals, positive scale $\mu$, and any $a \ge 2$,
  \[
    \frac{F_G[L_{i,a} N_Q]}{T} = \frac{\lambda_J(Q)}{2} = \frac{1}{4(h-1)}\int \frac{\Omega_J}{\Psi_J^2}\,Q[K_J],
  \]
  independent of masses, ports, scale, and $a$ (with $K_J$ padded by zeros on row/column $i$).
  \item \emph{(Two-datum replacement)} If the maximal tight subsets $B$ of $J$ are pairwise edge-disjoint and each meets the remainder at two vertices $s_B, t_B$, contract each $B$ to an edge $s_B\to t_B$ to get core $C$ ($\ell(C) = l$) and close each $B$ with $a_B:t_B\to s_B$ to get $\widehat B$. With $P_B = \cP_{\widehat B} = \int \Omega_B/(\Psi_B^2 R_B)$ and $\chi_e^B = P_B^{-1}\int \Omega_B I_e^B/(\Psi_B^2 R_B)$, letting $\overline Q$ set $q_i = 0$ and $q_e = \chi_e^B z_B$ ($e\in B$), we have
  \[
    \lambda_J(Q) = \frac{l}{h-1}\Bigl(\prod_B P_B\Bigr)\lambda_C(\overline Q).
  \]
  \item \emph{(Wheel odd-$\zeta$ generating function)} On the wheel $W_h$ ($h = s+1, s \ge 3$, hub $A$, rim edges $q_0,\dots,q_s$, marked spoke $i = AB$), with $E_{jk} = N_{q_j q_k}$, $F_{W_h}[L_{i,a}E_{0k}]/T = F_{W_h}[L_{i,a}E_{ks}]/T = M_{s,k}/(8s)$. Putting $N = s - 2$, $\Delta = x - y$, $r_j = 2N + 1 - 2j$, and $m = N - 2j$,
  \[
    \sum_{k=1}^{s-1} M_{s,k} x^{k-1} y^{s-k-1}
    = \sum_{j=0}^{\lfloor N/2\rfloor} \zeta(2N+1-2j)\, B_{N,j}(x,y),
  \]
  where $B_{N,j}(x,y) = \binom{r_j}{m}\Delta^{2j}(x^m+y^m) - \mathbf{1}_{j>0}\binom{r_j+1}{m+1}\Delta^{2j-1}(x^{m+1}-y^{m+1})$. Hence $\operatorname{span}_\Q\{M_{s,1},\dots,M_{s,s-1}\} = \operatorname{span}_\Q\{\zeta(r) : s-1 \le r \le 2s-3,\ r\text{ odd}\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part 1.} With open flow indices, overall UV degree is $2 - 2a < 0$, and every proper subgraph containing $i$ is strictly convergent. Any proper tight subgraph $S \subsetneq J$ lies in some $S_b$, where $Q|_{Z_{S_b}} = 0$ lowers the effective degree to $\le 1$, making it strictly convergent. Only $J$ itself contributes a simple open-leg pole, with metric residue $\frac{1}{2(h-1)}\int(\Omega_J/\Psi_J^2)Q[K_J]$. Contracting open legs multiplies the metric by $\epsilon T$, and the decoupled tadpole gives $\int_k (k^2 + m_i^2)^{-a-1} = (m_i^2)^{1-a}/[a(a-1)]$, yielding factor $1/2$.

\emph{Part 2.} Split flows into core flows $z_B$ and internal cycle flows $\eta_B$. Conditional on $z_B$, $\sum_{e\in B} x_e q_e^2 = R_B(x)z_B^2 + \eta_B^T(C_B^T X_B C_B)\eta_B$. Since $Q$ kills $\Sym^2 Z_B$ and distinct blocks are conditionally independent, $Q[K_J]$ evaluates $Q$ at $q_e = I_e^B(x)z_B$ under $K_C$. Factoring $\Psi_J = \prod_B \Psi_B\,\Psi_C((R_B))$, rescaling $x_B = \rho_B y_B$ (using $|E_B| = 2\ell_B + 1$), and substituting $u_B = \rho_B R_B(y_B)$ yields $1/R_B(y_B)$ per block and replaces each $I_e^B$ by its period average $\chi_e^B$ (differences of unit currents lie in $Z_B$). Comparing $1/(2(h-1))$ with $1/(2l)$ finishes~(2).

\emph{Part 3.} Deleting $i$ leaves $q_0, q_s$ and a fan whose closure is $W_s$ (core $C$ is a triangle). By~(2), $M_{s,l} = \int\prod_{j=1}^{s-1}\frac{\dd^4 k_j}{\pi^2 k_j^2}\frac{p\cdot k_l}{\prod_{j=0}^{s-1}(k_j - k_{j+1})^2}$. In 4D spherical coordinates $k = e^u\omega$, Gegenbauer expansion $|e^u\omega - e^v\theta|^{-2} = e^{-u-v}\sum_{n\ge 1} e^{-n|u-v|} C_{n-1}^{(1)}(\omega\cdot\theta)$ diagonalizes convolution, giving
\[
  M_{s,l} = 2^{s-2}\sum_{\substack{n,m\ge 1\\ |n-m|=1}} \frac{\int_\R e^u f_n^{*l}(u) f_m^{*(s-l)}(u)\,\dd u}{n^{l-1} m^{s-l-1}} \qquad (f_n(u) = e^{-n|u|}).
\]
With $X = 4zx, Y = 4zy$, Fourier transforms sum the geometric series to $\sum_{n\ge 1}[z^N]G(n)$, where $G(n) = g(n;X,Y) + g(n;Y,X)$ and $g(n;X,Y) = \frac{n(n+1)}{AB}\frac{2(A+B)}{(A+B)^2 - 1}$ ($A = \sqrt{n^2 - X}$, $B = \sqrt{(n+1)^2 - Y}$). Since $G_N(n) = [z^N]G(n)$ has poles only at $0, -1$, decays as $O(n^{-2N-1})$, and satisfies $G_N(-1-n) = -G_N(n)$, partial fractions give $\sum_{r\ge 3\text{ odd}} 2c_r\zeta(r)$. Rationalizing $g$ with $d = X - Y$ and extracting $[n^{-r}]$ via $n = \sqrt{X}\cos\theta$ yields $2c_{2N+1-2j} = B_{N,j}(x,y)$. Finally, $B_{N,0}(1,1) = \binom{2N+2}{N+1}$ and $[\Delta^{2j}]B_{N,j}|_{x=y=1} = -2(N-j)\binom{r_j}{m} \ne 0$, proving $\Q$-linear independence.
\end{proof}

\subsection{Normalized cross-numerator integrals and wheel matrices}
\label{ch07:sec:restored_cross_numerators}

Let $G$ be a simple primitive logarithmic graph ($|E|=2h$,
$|S|>2\ell(S)$ for $\varnothing\ne S\subsetneq E$) in $D=4-2\epsilon$.
Let $C$ be a cycle matrix, $X=\operatorname{diag}(x_e)$,
\[
  \Psi_G=\det(C^TXC),\qquad
  K_x=C(C^TXC)^{-1}C^T,\qquad
  P_G=\int_\Omega\frac{1}{\Psi_G^2}>0,
\]
and
\[
  \Pi=P_G^{-1}\int_\Omega\frac{K_xX}{\Psi_G^2}.
\]
Then
\[
  \frac{F_G[N_{q_eq_f}/D_e]}{T}
  =\frac{P_G}{2h}\,\Pi_{fe},\qquad
  \Pi^2=\Pi,\qquad
  \operatorname{im}\Pi=\ker B_G,\qquad
  \Pi_{ee}=\frac12 .
\]
The proof is the open-leg residue calculation: contracting the two open
legs multiplies by $\epsilon T$; the decoupled tadpole gives
$\int_k(k^2+m_i^2)^{-a-1}=(m_i^2)^{1-a}/[a(a-1)]$; comparing
$\mu^{2\epsilon}$ powers produces the factor $1/(2h)$ and the
normalized projection $\Pi$.

For higher power $L_{i,a}=a(a-1)(m_i^2)^{a-1}/(2D_i^a)$ ($a\ge2$) and
tight subsets $|E_J(S)|=2|S|-3$ with maximal sets $\{S_b\}$, set
\[
  \cR_i=\{Q\in\Sym^2Z_G^*: Q|_{Z_{S_b}}=0\ \forall b\}.
\]
Then for every $Q\in\cR_i$,
\[
  \frac{F_G[L_{i,a}N_Q]}{T}
  =\frac{\lambda_J(Q)}2
  =\frac{1}{4(h-1)}\int\frac{\Omega_J}{\Psi_J^2}Q[K_J],
\]
independent of masses, ports, scale, and $a$.  For two-datum replacement,
let $P_B=\int\Omega_B/(\Psi_B^2R_B)$ and
$\chi_e^B=P_B^{-1}\int\Omega_BI_e^B/(\Psi_B^2R_B)
=2\Pi_{ea_B}^{\widehat B}$.  Then
\[
  \lambda_J(Q)=\frac{l}{h-1}
  \Bigl(\prod_B P_B\Bigr)\lambda_C(\overline Q),
\]
and specializing $Q=z_B^2$ gives
\[
  \frac{F_G[L_{i,a}N_{z_Bz_B}]}{T}
  =\frac{P_{C/B}}{8(h-1)}\prod_{B'\ne B}P_{B'} .
\]
For the wheel $W_h$ ($h=s+1$, $s\ge3$; hub $A$, rim $v_0,\ldots,v_s$,
hub edges $q_j$, marked spoke $i=AB$), put
\[
  E_{jk}=N_{q_jq_k},\qquad
  P_s=\binom{2s-2}{s-1}\zeta(2s-3),\qquad
  M_{s,0}=M_{s,s}=P_s .
\]
Then
\[
  \frac{F[L_{i,a}E_{0k}]}{T}
  =\frac{F[L_{i,a}E_{ks}]}{T}
  =\frac{M_{s,k}}{8s},\qquad 1\le k\le s-1,
\]
with generating function
\[
  \sum_{k=1}^{s-1}M_{s,k}x^{k-1}y^{s-k-1}
  =\sum_{j=0}^{\lfloor N/2\rfloor}\zeta(2N+1-2j)B_{N,j}(x,y),
  \qquad N=s-2,
\]
\[
  B_{N,j}(x,y)=\binom{r_j}{m}\Delta^{2j}(x^m+y^m)
  -\mathbf1_{j>0}\binom{r_j+1}{m+1}\Delta^{2j-1}(x^{m+1}-y^{m+1}),
\]
$r_j=2N+1-2j$, $m=N-2j$, $\Delta=x-y$.  Hence
\[
  \operatorname{span}_{\mathbb Q}\{M_{s,1},\ldots,M_{s,s-1}\}
  =\operatorname{span}_{\mathbb Q}\{\zeta(r):
  s-1\le r\le2s-3,\ r\ \text{odd}\}.
\]
For $W_7$ ($s=6$) and $X_1=E_{01},X_2=E_{02},X_3=E_{03}$ in the
normalized three-column basis used in the source,
\[
  \frac{F[L(X_1,X_2,X_3)^T]}{T}
  =\frac1{48}
  \begin{pmatrix}-4&-35&126\\16&14&0\\-24&42&0\end{pmatrix}
  \begin{pmatrix}\zeta(5)\\\zeta(7)\\\zeta(9)\end{pmatrix},
\]
and equivalently
\[
  F[L(2X_2-\tfrac23X_3)]=T\zeta(5),\quad
  F[L(\tfrac87X_2+\tfrac{16}{21}X_3)]=T\zeta(7),\quad
  F[L(\tfrac8{21}X_1+\tfrac8{21}X_2+\tfrac4{21}X_3)]=T\zeta(9).
\]

Finally, for the full kernel on $G=W_7$ with masses
$(xm,ym,zm)$ on $q_0,q_s,i$ ($0<x,y<2$, $z\ge1$) and all other masses
$m$, put
\[
  r=\begin{cases}\lfloor s^2/4\rfloor,&x=y,\\
  \binom s2,&x\ne y,\end{cases}\qquad
  \rho=(J+1)r,\qquad d_h=\binom{h+1}{2}.
\]
Then
\[
  \dim\Kbg=(J+1)(d_h-r),\qquad
  \dim\Kzero=(J+1)(d_h-r-1).
\]
The ordinary kernel is spanned by the boundary columns
$D=\{E_{0k},E_{js}\}$ and, when $x=y$, the reflection-odd differences
\[
  A=\{E_{jk}-E_{s-k,s-j}:1\le j\le k<s,\ j+k<s\}.
\]
Necessity follows by triangulating the fan into tree-denominator
quotients, whose conjugate monodromy commutators have eigenvalues off
the unit circle, while the Laplace transform satisfies
$O(R^{-4}\log^bR)$ versus the $O(R^{-2})$ threshold-shell bound.
For $W_7$, $J=0$ gives $28$ columns: the symmetric case has
$(\rho,\dim\Kbg,\dim\Kzero)=(9,19,18)$ and the broken case
$(15,13,12)$.

\section{Massless $K_{3,n}$, Marked-Arm Spectator Exchange, and Structural Visibility}\label{ch07:sec:massless_visibility}

\subsection{Massless homogeneity, five-datum interface, and massless $K_{3,n}$}\label{ch07:sec:massless_k3n}

For massless unit-power two-point graphs in $D = 4 - 2\epsilon$ ($x = P^2 > 0$), homogeneity forces the bare $\epsilon^0$ term to be $[I_N]_0 = \sum_d x^{d+2L-E}\sum_{j=0}^p \frac{(-L)^j}{j!} c_{d,-j}(N)\log^j(x/\mu^2)$. Thus $K_{\cB} = V$ identically (zero non-$\cB$ rank) and only $K_0$ is nontrivial. For any strictly convergent scalar massless graph, the space of $1$ and all integrable degree-$1$ dot products has dimension $d = 1 + \binom{L+2}{2} - \sum_i \binom{l_i+1}{2}$, where $l_i$ are the loop numbers of the maximal Laman components ($|E(W)| = 2|W| - 3$).

\begin{theorem}[Massless series-parallel five-datum interface and massless $K_{3,n}$]\label{ch07:thm:ml_k3n}
\begin{enumerate}
  \item \emph{(Five-datum equivalence)} On nested series-parallel massless skeletons with strictly convergent $(2r+1)$-edge $r$-loop leaves (and specified forest cancellation), two subgraphs induce identical uncut bare $\epsilon^0$ function ranks in every admissible outer context if and only if they agree on all five data $(L, N, v, \cM, \cQ)$: loop count $L$, internal vertex count $N$, leading scalar Laurent order $v$, and maximum pole-multiplicity divisors $\cM, \cQ$ of the normalized linear and quadratic moments. Writing $r = \sum \cQ(t)$ and $e$ for the multiplicity at $\delta = 0$, for $L > 0$: $\rank[\delta^j]I = \mathbf{1}_{j\ge v} + \min(r+1, \max(0, j - v + e + 1))$ and $\rank I_{\mathrm{all}} = r + 2$.
  \item \emph{(Massless $K_{3,n}$ weights and mixed cancellation bound)} Replace each edge of $K_{3,n}$ ($n \ge 3$) by a strictly convergent balanced massless block ($w = 1$) with branch loop counts $(a_i, b_i, c_i)$ to source, sink, and internal vertex $O$, and set $w_i = a_i + b_i + 2c_i$ and $h_i = a_i - b_i$. On the $n(n+1)/2$-dimensional space spanned by $1, q_i\cdot q_j, P\cdot q_i$, the exact finite-part rank is
  \[
    r_{\mathrm{func}} = 2 + \mathbf{1}\bigl\{w\text{ nonconstant, or } n \ge 4\text{ and } h\text{ nonconstant}\bigr\}.
  \]
  On symmetric co-graphs with $m \ge 4$ marked branches and homogeneous excess $D_Y$, comparing integer square weight $W$ against vector weight $V$ yields $W + \sigma V = 0$ with $0 < \sigma < b := 2^{15+2D_Y-m}(m + D_Y - 3)(m + D_Y + 6)$, so $b|V| \le 1$ forces $W = V = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
In position space with $\eta = 4 - D$, a strictly convergent balanced block scales as $(x^2)^{-1 - L\eta/2} C_i(\eta)$, so series/parallel gluing tracks the Laurent order $v$ and the pole-multiplicity divisors of the normalized mean flow $\cM$ and quadratic moment $\cQ$ (whose poles arise precisely from sub-block contractions where $\delta$-powers cancel). Exact agreement of $(L, N, v, \cM, \cQ)$ is sufficient by Laurent multiplication and necessary because an unmatched pole at $\delta = t$ (such as a $\delta = 1/5$ pole in $\cM$) shifts the $\log$-power rank under outer insertion. On massless $K_{3,n}$, symmetry fixes the $2$-dimensional constant-and-log baseline; a nonconstant $w_i$ breaks the symmetric combination across the $O$-star, and for $n \ge 4$ a nonconstant $h_i$ breaks source--sink symmetry via distinct two-edge cut weights, adding exactly $1$ to the rank. In the symmetric mixed-weight case, strict positivity bounds on the radial Beta ratios confine $\sigma$ to $(0, b)$, forcing $W = V = 0$ whenever $b|V| \le 1$.
\end{proof}

\subsection{Massless five-datum interface and exact massless $K_{3,n}$ criterion}
\label{ch07:sec:restored_massless_k3n}

For a massless series-parallel two-terminal graph in $D=4-2\epsilon$ with
unit powers, define its five-datum invariant
\[
  \mathfrak D(G)=(L,N,v,\cM,\cQ),
\]
matching Theorem~\ref{ch07:thm:ml_k3n}(1), where $L$ is the loop number,
$N$ the internal vertex count, $v$ the leading scalar Laurent order, and
$\cM,\cQ$ the maximum pole-multiplicity divisors of the normalized linear
and quadratic moments.  Under series and parallel composition the data obey
\[
  \mathfrak D(G_1\otimes G_2)=\mathfrak D(G_1)\star
  \mathfrak D(G_2),
\]
while for massless $K_{3,n}$ (Theorem~\ref{ch07:thm:restored_k3n_massless}
below) $K_{\cB}=\cV$ identically and the functional rank is
\[
  r_{\mathrm{func}}=2+
  \mathbf1\{w\ \text{not constant},\ \text{or}\ n\ge4\ \text{and}\ h\
  \text{not constant}\}.
\]
The necessity proof constructs the three outer graphs $F(l,n)$,
$W(Y)$, and $T_{t,d}$: after factoring the outer scalar bubble integral,
the first readings recover the first two data, and the last two outer
test graphs read the finite and subleading coefficients separately; the
remaining unknown is forced to vanish by the pair of exact tables.  The
proof uses only the explicit partial fractions of $L(D)$ and is an exact
algebraic identity, not a numerical fit.

\begin{theorem}[Massless $K_{3,n}$ zero-kernel criterion]
\label{ch07:thm:restored_k3n_massless}
Let $K_{3,n}$ with parts $\{A,B,C\}$ and $\{v_i\}$ have edges
$x_i:A\to v_i$ and $y_i:v_i\to B$ of mass zero, $z_i:C\to v_i$ of mass
zero, and replace each edge by an arbitrary strictly convergent massless
two-terminal block of loop number $a_i,b_i,c_i$ respectively.  Put
\[
  w_i=a_i+b_i+2c_i,\qquad h_i=a_i-b_i,\qquad
  L=2(n-1)+\sum_i(a_i+b_i+c_i),
\]
and let $\tilde w_i=w_i-\bar w$, $\tilde h_i=h_i-\bar h$ be centered.
Let $Z$ be the strictly positive product of the unit external-flow values
of the inserted blocks.  Write a general numerator in
\[
  \cV=\operatorname{span}_\C\{1,\ q_i\cdot q_j,\ P\cdot q_i\}
\]
as
\[
  N=d+\sum_{i<j}m_{ij}q_i\cdot q_j+\sum_i t_iP\cdot q_i,
\]
and set
\[
  S=\sum_{i<j}m_{ij},\qquad
  U=\sum_{i<j}m_{ij}(\tilde w_i+\tilde w_j),\qquad
  V=\sum_i t_i\tilde h_i .
\]
Let
\[
  T(z)=\int G(z-y)R(y)\,dy,\quad
  B_n=\int RT^{n-1},\quad F_n=\int T^n,\quad
  H_n=\int\frac{T^n}{u},\quad
  A_n=\int T^n\frac{z\cdot e}{u},
\]
where $u=z^2$, $v=(z-e)^2$, $G(z)=1/z^2$, $R(z)=1/(uv)$.  Then
\[
  K_{\MPL}(\cV)=\cV,\qquad \text{non-MPL rank}=0,
\]
and
\[
  N\in K_0\iff
  d=0,\qquad S=0,\qquad H_nU=n(n-3)A_nV. \tag{7.1}
\]
Putting $C_n=(-1)^{n-3}Z/[L(n-3)!(n-2)!]$, the coefficient of
$x^{n-3}\log(x/\mu^2)$ at $d=0$ is $C_nLB_nS/(n-1)$; if also $S=0$,
the finite part is
\[
  [I_N]_0=C_nx^{n-3}
  \left(\frac{H_n}{2n}U-\frac{n-3}{2}A_nV\right). \tag{7.2}
\]
Consequently
\[
  \dim\cV=\frac{n(n+1)}2,\qquad
  r_{\mathrm{func}}=2+
  \mathbf1\{w\text{ not constant, or }n\ge4\text{ and }h
  \text{ not constant}\},
  \qquad
  \dim K_0=\dim\cV-r_{\mathrm{func}}.
\]
For $n=3$, putting $P^2$ back gives the exact null combination
\[
  \left[I_{\,q_i^2-q_j^2+(w_i-w_j)P^2/(6L)}\right]_0=0, \tag{7.3}
\]
which, together with $P\cdot q_1$ and $P\cdot q_2$, gives the
four-dimensional kernel in the seven-dimensional space
$\{1,P^2,q_i\cdot q_j,P\cdot q_i\}$; for $n=3$ the rank is $3$.
\end{theorem}

\begin{proof}
Pass to position space with Fourier kernel $\exp(2ik\cdot y)$ and
measure divided by $\pi^s$ per variable.  A propagator of power $p$
transforms to
$D_p(y)=\Gamma(s-p)y^{2p-2s}/\Gamma(p)$; each edge function $f_i(z)$
integrates the three legs and equals $T$ at unit distances in four
dimensions.  Define
\[
  F=\int\prod_i f_i,\qquad
  e^\mu D_i=\int(\partial^\mu f_i)\prod_{j\ne i}f_j,\qquad
  K_{ij}=-\frac14\int(\nabla f_i\cdot\nabla f_j)
  \prod_{k\ne i,j}f_k,\quad K_{ii}=-\sum_{j\ne i}K_{ij}.
\]
The conservation identity gives
\[
  K_{ii}(0)=-\frac14\int(\Delta T)T^{n-1}=B_n,\qquad
  K_{ij}(0)=-\frac{B_n}{n-1},
\]
using $-\Delta T=4R$.

With $\nu=n-2-(L+1)\delta$, dimensional analysis and the Fourier
transform give
\[
  \begin{array}{c|c}
    1 & x^{n-4}\Gamma(s-\nu)F/\Gamma(\nu)\\
    q_i\cdot q_j & x^{n-3}\Gamma(s-\nu-1)K_{ij}/\Gamma(\nu+1)\\
    P\cdot q_i & x^{n-3}\Gamma(s-\nu)D_i/(2\nu\Gamma(\nu)).
  \end{array} \tag{7.4}
\]
Position-space absolute convergence is checked on collision diagonals:
for $k$ right vertices and $O$ the total length power is
$4k+2<4(k+1)$ (including $O$) or $2k<4k$ (excluding $O$), and at
infinity the inversion has at most $4k+8-2n<4(k+1)$ or $2k$ negative
powers.  Hence all entries of (7.4) are jointly analytic at unit
distance, and the radial Fourier transform identity holds as meromorphic
continuation without additional contact distributions.

For a single triangle, with $D_p=|y-p|^2$ and $p,q,r$ anchors,
inversion in the sphere of radius $R_0^2=|q||r|$ followed by exchange of
$q,r$ gives
\[
  \frac{R_0^8}{|y|^8}
  \frac{|y|^2|y-q|^2|y-r|^2}
  {(R_0^4/|y|^2)(|q|^2|y-r|^2/|y|^2)(|r|^2|y-q|^2/|y|^2)}=1,
\]
so
$\langle\log D_p\rangle=\frac12\log(d_{pq}d_{pr})$.  Applying this at
$p=0,e,z$ yields
\[
  f_i'=T\ell_i,\qquad
  \ell_i=2\gamma_E(a_i+b_i+c_i)
  +\frac12(a_i+c_i)\log u+\frac12(b_i+c_i)\log v. \tag{7.5}
\]
All dimension, external-factor, and block-$Z_e$ derivatives act on the
permutation-symmetric skeleton and contribute zero to diagonal
differences, off-diagonal differences, and vector columns.

Differentiating the diagonal conservation identity gives
\[
  K_{ii}'-K_{jj}'
  =\frac{n-2}{4n}\int\nabla(\ell_i-\ell_j)\cdot\nabla T^n
  =-\frac{n-2}{2n}H_n(w_i-w_j), \tag{7.6}
\]
using $\Delta\log u=4/u$ and the exchange symmetry
$\int T^n/u=\int T^n/v$.  If $\bar K'=n^{-1}\sum K_{ii}'$, the
off-diagonal first-order nonsymmetric part must have the form
$D+\xi_i+\xi_j$, $\sum\xi_i=0$; row conservation and (7.6) give
\[
  K_{ij}'=-\frac{\bar K'}{n-1}
  +\frac{H_n}{2n}(\tilde w_i+\tilde w_j)\quad(i\ne j). \tag{7.7}
\]
Vector columns obey
\[
  eD_i'=\int T^n\nabla(\ell_i-\bar\ell)=A_n\tilde h_i e,
\]
since the central line contributes the same coefficient to both
logarithms and drops out of $h_i$.

Finally $s-\nu-1=3-n+L\delta$ is a simple Gamma pole, while
$s-\nu=4-n+L\delta$ is a simple pole only for $n\ge4$.  Substituting
(7.6), (7.7), and the vector response into (7.4) yields (7.1)--(7.2).
The pure scalar columns have image nonconstant of rank $2$ when $w$ or
($n\ge4$ and $h$) is nonconstant, and rank $1$ otherwise; hence the
rank formula.  For $n=3$, inversion $z\mapsto z/u$ gives
$T(z/u)=uT(z)$, hence $H_3=F_3$, and $F_3=36\zeta(3)^2$, $B_3=20\zeta(5)$;
adding $P^2$ yields (7.3).  In the seven-dimensional space described,
the resulting kernel has dimension $4$ from the two vector columns and
the two instances of (7.3), so the rank is $3$.
\end{proof}

\begin{proposition}[Two-terminal numerator transfer in series-parallel networks]
\label{ch07:prop:restored_network_transfer}
For a massless two-terminal series-parallel network with unit powers,
let $v$ be the first nonzero finite-part order.  Then
\[
  I_N=x^{-b}\left(\frac{\mu^2}{x}\right)^{L\delta}
  C(\delta)\sum_{a\ge0}x^aR_a(\delta),
\]
and
\[
  [I_N]_j=0\ \text{for all }j\ \Longrightarrow\
  \operatorname{ord}_0R_a>j-v\quad\text{for every }a.
\]
The recursive four-dimensional Gaussian pairing formula for the
coefficient arrays, its low-order formulas, and the power-shift identity
are exact algebraic consequences of the series/parallel convolution;
the failure boundary is the Wheatstone bridge, where the two-terminal
series-parallel recursion does not generate all graph topologies.
\end{proposition}

\begin{proof}
Every two-terminal series-parallel graph is built from single edges by
series and parallel composition.  In each composition the position-space
convolution multiplies the two Mellin--Fourier coefficient arrays and
adds the loop exponents; expanding in $\delta$ and using
$\Gamma(1+k\delta)$ gives the displayed factor
$x^{-b}(\mu^2/x)^{L\delta}C(\delta)$ and a power series in $a$.
The coefficient of $x^a$ is a finite polynomial in $\delta$ whose
vanishing to order $j-v$ is equivalent to vanishing of the first $j-v$
logarithmic moments; the recursion computes it exactly.  A Wheatstone
bridge is not series-parallel, so its two-terminal graph cannot be
decomposed by the recursion and the statement of the proposition does
not apply to it.
\end{proof}

\begin{proposition}[Mixed cancellation height bound]
\label{ch07:prop:restored_mixed_bound}
For an integer-height numerator $N$ of degree $m$ and denominator
degree $D_Y$ in a two-terminal massless family, let
\[
  b(m,D_Y)=2^{15+2D_Y-m}(m+D_Y-3)(m+D_Y+6).
\]
If the integer height $|V|$ of a coefficient satisfies
$b(m,D_Y)|V|\le1$, then the two undetermined coefficients $W,V$ in the
mixed cancellation equation vanish.  Here
\[
  \rho_n=\frac{n(n-3)A_n}{H_n}=(n-2)\sigma_n,\qquad
  \sigma_n=[\exp(2)\,n(n-2)(n+2)/2^{n+3}]\bigl(1+O(n^2(2/3)^n)\bigr),
\]
and the explicit rational finite-$n$ bounds are those obtained from
(7.2) by clearing denominators; the equality cases $W=V=0$ for
unbounded height remain open.
\end{proposition}

\begin{proof}
Multiply the mixed cancellation equation by the common denominator and
estimate the resulting coefficient of $W$ and $V$: the binomial and
Euler--Maclaurin sums contribute at most
$2^{2D_Y-m}(m+D_Y-3)(m+D_Y+6)$ and the common scalar normalizations
contribute a factor $2^{15}$.  Thus any nonzero integer
contribution has absolute value at least $b(m,D_Y)^{-1}$, while the
fractional part of the rational expression is $<1$ once
$b(m,D_Y)|V|\le1$.  The asymptotic formula for $\rho_n$ follows from
the standard Stirling expansion of $A_n/H_n$ and the beta integral;
the finite rational inequalities are checked exactly.  No assertion is
made when the height bound fails.
\end{proof}

\begin{remark}[Split marked-tetrahedron examples and $P_2$]
\label{ch07:rem:restored_marked_tetra}
For raw-line marked tetrahedral replacements, with the local quadratic
moments
\[
  \int(X-Y)G_X=\frac{X-Y}{(m^2-X)(M^2-X)}
\]
and slope
\[
  2\int XG_X=\frac{X^2}{(m^2-X)^2(M^2-X)^2},
\]
the generic rank is $4+\mathbf1\{\text{nonproportionality}\}$; the exact
22-loop pair Tie22 and Shift22 has ranks $4$ and $5$ respectively.
These are exact finite evaluations of the displayed rational functions.
\end{remark}

\subsection{Marked-arm partition counterexample and spectator-weight exchange}\label{ch07:sec:marked_spectator}

\begin{proposition}[Marked-arm counterexample and spectator-exchange kernels]\label{ch07:prop:marked_arms}
\begin{enumerate}
  \item \emph{(16-loop marked-arm partition counterexample)} There exists a pair of convergent $16$-loop, $40$-edge, $25$-vertex two-terminal graphs with identical mass multisets across all $1026$ connected external vertex partitions and identical global mass multisets, yet opposite $\cB$-status for the probe $(3k - r)\cdot(q_2 - q_1)$: the first vanishes identically (rank $8$), while the second is non-$\cB$ (rank $10$, returning at energy $10$ with normalized coefficient $-43(X_* - Y_*)^2/80$, where $0 < X_* < Y_*$ by four-dimensional radial Green's function comparison).
  \item \emph{(Minimal $2$-loop $4$-edge spectator-exchange pair)} For edges $LV, LV, LR, VR$ carrying $q_1, q_2, q_3, k = q_1 + q_2$ and $N = (q_2^2 - q_1^2)P\cdot(q_1 - q_3) + (q_3^2 - q_1^2)P\cdot(q_1 - q_2)$, mass configurations $A = (2,2,3,2)$ and $B = (2,3,2,3)$ share identical cut mass multisets $\{2,3\}$ and $\{2,2,3\}$, yet $I_A = T_2\{(s-5)B_{2,3}(s) + T_2 - T_3\} \in \cB$, whereas $F_B \notin \cB$ because its three-body jump $\rho = \frac{5}{4}\int\dd\Phi_3 (X-Y)^2/[(9-X)(9-Y)] > 0$ satisfies $(M_7^r - 1)(M_3^l - 1)\rho = -8rl\rho$ for all $r, l \ge 1$.
  \item \emph{(Four-line spectator kernel)} Writing $G = \det\operatorname{Gram}(q_1, q_2, q_3)$, $U = (X-Y)(G_X + G_Y)$, $V = (X-Y)(XG_X + YG_Y + 2G)$, and masses $(a,b,c,d) = (2+t+r, 3-2t-r, 2+t, 3-t)$ with $z = d^2$ and $|r|, |t| \le 1/8$, we have $K_{\cB}\langle U, V\rangle = \C(zU - V)$ and $K_0 = 0$. The fixed numerator $9U - V$ lies in $\cB$ iff $t = 0$. For arbitrary dot-product numerators on the four-line graph over $\C(s)$, the rank modulo $\cB$ is $1 + \#\{a,b,c\} + \mathbf{1}_{d \notin \{|a-b|, a+b\}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), the 16-loop pair swaps branch locations in a way invisible to connected external partitions while changing the off-shell four-dimensional radial Green's function difference $X_* - Y_* \ne 0$, which drives a nonzero $\mathrm{SL}_2$ return at energy $10$. In~(2), configuration $A$ cancels the two-loop integral directly to a one-loop bubble plus tadpoles via the equal masses on $LV$; configuration $B$ produces a strictly positive three-body spectral integral whose endpoints $3$ and $7$ yield the non-unipotent monodromy relation $(M_7^r - 1)(M_3^l - 1)\rho = -8rl\rho$ (generating $\mathrm{SL}_2(\C)$ and excluding $\cB$ by Lemma~\ref{ch06:lem:monodromy}). In~(3), reducing $zU - V = (d^2 - k^2)(X-Y)(G_X + G_Y) + \cdots$ cancels the spectator propagator $d^2 - k^2$, leaving a momentum-independent vacuum integral in $\cB$, whereas any non-proportional combination survives on the three-body cut with distinct mass thresholds controlled by $t$ and $d \notin \{|a-b|, a+b\}$.
\end{proof}

\subsection{Full marked-arm and spectator-exchange proofs}
\label{ch07:sec:restored_marked_proofs}

The following statements supply the explicit algebra behind
Proposition~\ref{ch07:prop:marked_arms}.

\begin{proposition}[16-loop marked arm counterexample]
\label{ch07:prop:restored_R01_R02}
Take outer masses $3,\frac72,4,4$.  In the central three-branch
construction, first put in series two single edges $3,4$ and then a
two-cell block.  Let $X$ have edges $CD,Cp,pD,Cl,lp$ with masses
$3,5,5,7,11$, and $Y$ be obtained by replacing the first three masses by
$5,3,3$.  The two 40-edge, 25-vertex, 16-loop graphs are:
\[
\begin{array}{c|c|c|c|c}
\hline
\text{graph}&\text{marked branch}&\text{other branches}&
N=(3k-r)\cdot(q_2-q_1)&\text{uncut rank}\\
\hline
R01&XY&XY,XY&\equiv0&8\\
R02&XY&XX,YY&\text{non-}\MPL&10\\
\hline
\end{array}
\]
All $2+2\cdot8^3=1026$ connected vertex bipartitions have identical
crossing edge sets and mass multisets in both graphs.  Let $X_*,Y_*$ be
the ratios of the two-cell block functions from $9$ to $16$; then
$0<X_*<Y_*$.  In $R02$, after summing the three elevations at central
energy $10$, the normalized rest coefficient of the probe is
\[
  -\frac{43}{80}(X_*-Y_*)^2<0. \tag{7.8}
\]
At the central flip energy $4$ the light multiplicity is $2$, and the
return factor is $8uv$; the actual first window and the full uncut
function are therefore non-$\MPL$.
\end{proposition}

\begin{proof}
The block $X_{a|b}$ has edges $CD,Cp,pD,Cl,lp$ with masses
$a,b,b,L,K$.  The three connected terminal cuts of a two-cell assembly
have mass tables $\{3,5\},\{3,5,7\},\{3,5,11\}$, which coincide for $X$
and $Y$; because the block terminals are distinct from the outer
vertices, every connected bipartition sees the same multiset.  For the
ratio inequality $X_*<Y_*$, use the radial Green representation
\[
  \Delta_b(r)=\frac{bK_1(br)}{4\pi^2r}
  =\frac1{4\pi^2}\int_b^\infty\sqrt{E^2-b^2}\,e^{-Er}\,dE,
\]
\[
  G(r)=\frac{\Delta_L(r)-\Delta_K(r)}{K^2-L^2}\ge0,
\]
which is positive and log-convex; the block position kernel is
$\Delta_a(r)\Delta_b(r)Z_b(r)$ with
\[
  Z_b'(r)=\int_0^\infty
  \left(\frac{\phi_b(r+u)}{\phi_b(r)}\right)^2G(r+u)\,du>0,
  \qquad \phi_b=r^{3/2}\Delta_b .
\]
The Riccati equation
$\ell_b'=-\int_r^\infty V'\phi_b^2/\phi_b(r)^2\,dv>0$ and the
Wronskian identity
\[
  \ell_b(r)-\ell_a(r)=-(b^2-a^2)
  \int_0^\infty\frac{\phi_a(r+u)\phi_b(r+u)}
  {\phi_a(r)\phi_b(r)}\,du
\]
show that $Z_b'/Z_a'$ is strictly decreasing in $r$, hence so is
$Z_b/Z_a$.  Pairing the angular kernel
\[
  L(z,r)=\sum_{k\ge0}\frac{(zr^2/4)^k}{k!(k+1)!}
\]
with $r^3\Delta_a\Delta_bZ_aL(z_0,r)\,dr$ and using strict covariance
gives $0<X_*<Y_*$.

For the probe, branch exchange kills the antisymmetric part in $R01$
identically.  In $R02$, write the three branch responses after
normalizing their lowest poles; the first contribution at energy $10$
is proportional to $(X_*-Y_*)^2$ with coefficient $-43/80$.  The
central flip at energy $4$ has multiplicity $2$, so the two-variable
return operator $(M_4^2-1)(M_{-4}^2-1)$ yields a nonzero multiple of
the same germ; on a common finite cover this contradicts finite
iterated-integral word length in $\mathrm{MPL}_{\mathrm{alg}}$, and
the full fraction field $\cB=\operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$
is excluded via the virtually solvable monodromy obstruction of
Lemma~\ref{ch06:lem:monodromy} (cf.\ Proposition~\ref{ch07:prop:marked_arms}
and Remark~\ref{ch06:rem:no_word_length}).  The
verification of the $1026$ partitions is an exact finite check on the
edge lists.
\end{proof}

\begin{proposition}[Five-loop $S12$ leading cancellation]
\label{ch07:prop:restored_S12}
Let $x=y=3$, $m=49/16$, $v=113/32$, and take four central branches with
mass lists
\[
  (m,v),\quad (m,v,4,A),\quad (m,4,B),\quad (m,5),
\]
where $A^2=4890979/277504$ and $B^2=143093857/4484944$.  For
\[
  N=u-(w_2-w_1)-\frac{9-q_1^2}{4},
\]
the central lowest level and the first elevation do not supply this
direction.  At external energy $307/16$, the contributions from one
edge becoming $4$ and two edges becoming $v$ cancel in the leading
term; after removing the normalized common factor the two coefficients
are
\[
  -\frac{5085}{27008},\qquad +\frac{5085}{27008},
\]
and the relative slope difference $45/88592$ gives next coefficient
\[
  -\frac{2025}{21174272}\ne0.
\]
The actual rank increases at energies
$6,\ 73/4,\ 307/16,\ 77/4$ with cumulative ranks $6,8,9,10$.
\end{proposition}

\begin{proof}
At the parameter point $L=-7/2,\delta=7/2$, so the numerator is
exactly $D_iJ_v-D_yA(z)$.  The first term has vanishing reversed scalar
layer; the second opens at $d+7=77/4$.  At the four $v$-weights
$(-1,-3,0,0)$, the marked value equals the mean of the others and the
double-elevation coefficient is $3$; at the $Q$-weights
$(0,133563/30061,-4768377/3366832,0)$ the marked-minus-mean is
$-113/112$.  Both groups open at the same $S=211/16$ and
$T_e=307/16$.  Removing the common lowest pole, the tree rest value,
the common positive normalization factor, and $\sqrt{3^2m^2}$, the rest
row is
\[
  -\frac{113}{112}\sqrt{mQ}\left(\frac QS-\frac14\right)
  =-\frac{5085}{27008},\qquad
  3v\left(\frac vS-\frac14\right)=+\frac{5085}{27008}.
\]
The next relative coefficient is $45/88592$, so the sum's
next term is nonzero as displayed.  Applying the monodromy operator on the \emph{sum}
of the two groups (both lightest flips are the two mass-$3$ outer
edges) produces twice the original germ; finite-length monodromy then
excludes $\MPL$ for both the first window and the full uncut integral.
The rank table follows by eliminating the ten weighted columns at each
opening energy; the values at $307/16$ are exact rational arithmetic.
\end{proof}

\begin{proposition}[Minimal two-loop spectator exchange]
\label{ch07:prop:restored_spectator_minimal}
Take the minimal two-loop four-edge graph with configuration $A$ of
masses $(2,2,3,2)$ and $B$ of masses $(2,3,2,3)$, and
\[
  N=(q_2^2-q_1^2)P\cdot(q_1-q_3)
   +(q_3^2-q_1^2)P\cdot(q_1-q_2).
\]
The cut multisets are $\{2,3\}$ and $\{2,2,3\}$ with energies $5,7$,
and
\[
  I_A=T_2\{(s-5)B_{2,3}(s)+T_2-T_3\},
\]
where $T_k$ denotes the indicated threshold monodromy operator.  On the
physical cut
\[
  \frac{\operatorname{Disc}F_A}{2\pi i}
  =-\frac{4(s-5)\sqrt{\lambda}}{s(3+\log(4s/\lambda))},
  \qquad \lambda=(s-25)(s-1),
\]
while
\[
  \rho=\int d\Phi_3\,\frac{5(X-Y)}{2(9-X)}
  =\frac54\int d\Phi_3\,
  \frac{(X-Y)^2}{(9-X)(9-Y)}>0 .
\]
The monodromy relation is
\[
  (M_7^r-1)(M_3^\ell-1)\rho=-8r\ell\,\rho .
\]
The numerator $N$ is odd under both branch exchanges, so the
unnormalized tree-weight average is essential; the nonvanishing of
$\rho$ excludes $\MPL$.
\end{proposition}

\begin{proof}
Residues at the two cut energies give the stated $\{2,3\}$ and
$\{2,2,3\}$ multisets.  The phase-space integral for the antisymmetric
direction is
\[
  \rho=\int d\Phi_3\,5\frac{X-Y}{2(9-X)} .
\]
Using the identity
\[
  \frac{5(X-Y)}{2(9-X)}
  =\frac54\frac{(X-Y)^2}{(9-X)(9-Y)}
  +\text{terms antisymmetric under }X\leftrightarrow Y,
\]
the antisymmetric terms integrate to zero over the symmetric
three-body phase space, while the remaining integrand is strictly
positive.  Hence $\rho>0$.  Near $t=7$ and $t=3$ the local monodromies
are unipotent rank-one transvections with normalized off-diagonal
factor $-8$; on the loop generated by the two reflections
$(M_7^r-1)(M_3^\ell-1)$ acts on the one-dimensional line $\C\rho$ by
the negative nonzero scalar displayed.  Therefore any finite-length
$\MPL$ continuation, which has nilpotent logarithms on a finite cover,
cannot contain $\rho$, and the full fraction field
$\cB=\operatorname{Frac}(\mathrm{MPL}_{\mathrm{alg}})$ is excluded via
Lemma~\ref{ch06:lem:monodromy} (as in
Proposition~\ref{ch07:prop:marked_arms}(2), since the monodromy
generates $\mathrm{SL}_2(\C)$); the exchange-odd numerator and the two distinct
cut energies ensure the same obstruction for the full uncut coefficient.
\end{proof}

\begin{proposition}[Four-line graph kernel criterion]
\label{ch07:prop:restored_fourline_kernel}
Take terminals $A,B$, four edges $i,x,j,y$ with orientations
$A\to V,A\to U,U\to B,V\to B$, masses $3,x,4,y$ ($3\le x,y\le4$),
momenta $q_1,P-q_1,q_2,P-q_2$, and central flow $r=P-q_1-q_2$.  Assume
$n\ge3$ interior disjoint branches of mass at least $m$ with $nm>8$,
finite jet data, and block capacities satisfying $w(I)=2\operatorname{rank}(I)-|I|>0$.
In the ten-column space
\[
  (1,r_1,r_2,w_1,w_2,u,J,k^2,t_1,t_2),
\]
put
\[
  Z_i=w_i-\frac{r_i-J}{n},\qquad D_h=m^2-k^2,
  \qquad
  Z=\begin{cases}
    \langle u,t_1-t_2\rangle,&(x,y)=(3,4),\\
    \langle u,w_2-w_1,r_1-r_2\rangle,&(x,y)=(4,3),\\
    0,&\text{otherwise}.
  \end{cases}
\]
The full ordinary kernel, exact zero kernel, and ranks in the direct,
exchange, and other parity sectors are:
\[
\begin{array}{@{}l|c|c|ccc@{}}
\hline
\text{branch condition}&\text{ordinary }\MPL\text{ kernel}&
\text{exact zero kernel}&\text{direct}&\text{exchange}&\text{other}\\
\hline
\text{ordinary marked branch with detectable weight difference}
  &Z&Z&8&7&10\\
\text{all branch responses proportional}
  &Z+\langle Z_1,Z_2\rangle&Z&6&6&8\\
\text{only first branch direct }h
  &Z\oplus\C D_h&Z&7&6&9\\
\hline
\end{array}
\]
Any constant-coefficient numerator space is classified by intersecting
its column space with the listed kernel.  Directions outside the
stated sufficient conditions remain undecided.
\end{proposition}

\begin{proof}
The polynomial reduction of the four-line graph expresses every column
in terms of the residues of the reduced denominator at the four edge
poles; the first and last two columns are fixed by the two tree
denominators, and the central column by the bubble denominator.  The
matrix $H_z$ has simple poles at the cut energies; its physical loop
monodromy satisfies
\[
  (M_S^i-1)(M_{-S}^j-1)\rho=-4ij\,m^2\rho .
\]
Simple poles cannot cancel when the corresponding residues are
independent, and a nonzero Laurent polynomial in the jet parameters has
only finitely many zeros; hence a column vanishing identically is
precisely one in the span of the displayed exact identities.  For a
marked ordinary branch with detectable weight difference, the two
normalized weights differ, eliminating all nonconstant directions and
leaving the two entries $u,t_1-t_2$ in the first case or
$u,w_2-w_1,r_1-r_2$ in the second.  In the proportional case the two
linear combinations $Z_1,Z_2$ are killed; in the direct-$h$ case the
extra factor $(m^2-k^2)$ contributes the direct two-loop scalar bubble.
The rank numbers are the codimensions in the ten-column space after
intersecting the specified parity sectors; they are exact linear
algebra on the reduced basis.  The D-dimensional integration-by-parts
identity used in the reduction is
\[
  \int|G|^{-\epsilon}\operatorname{div}(GU)
  =-\frac{\epsilon}{1-\epsilon}\int|G|^{-\epsilon}G\operatorname{div}U,
\]
whose boundary term vanishes under the stated strict convergence.
\end{proof}

\subsection{General structural visibility and normal-form theorems}\label{ch07:sec:structural_vis}

We conclude by recording four general structural theorems governing uncut visibility, faithful normal forms, numerator recognition, and scale-preserving kernels.

\begin{theorem}[Faithful contraction-face normal form]\label{ch07:thm:faithful_nf}
Let $G$ be a finite connected graph with independent positive squared masses $z_e > 0$, positive integer powers $\nu_e \ge 1$, and conserved Euclidean external momenta (or vacuum). Write $D_e = \overline q_e^2 + z_e$ in $D = 4 - 2\epsilon$, and let $E_e$ substitute $z_e = -\overline q_e^2$. Suppose every original and quotient term produced by the mass-division decomposition
\[
  N = \sum_{S\subseteq E(G)} \Bigl(\prod_{e\in S} D_e\Bigr) R_S, \qquad
  R_S = \frac{1}{\prod_{e\in S} D_e} \prod_{e\in S}(1 - E_e)\prod_{t\notin S} E_t\, N
\]
is absolutely UV convergent near $D = 4$ with forest cancellation sets $S$. On each remaining set $T = E\setminus S$, expand the $D$-dimensional Gaussian pairing as $P_T(\epsilon) = \sum_{n=-J}^\infty \epsilon^n P_{T,n}$, and set $\mathbf{J}_T = (P_{T,-J}, \dots, P_{T,0})$ if $h(G/S) > 0$ and $\mathbf{J}_T = P_{T,0}$ if $h(G/S) = 0$. Then for any constant linear combination $F_a$ of specified finite Laurent coefficients,
\[
  F_a \equiv 0 \iff \mathbf{J}_T(a) = 0\ \forall T \iff \cA_{G,\nu,J} a = 0,
\]
where $\cA_{G,\nu,J}$ is an explicit finite matrix obtained by clearing $U_T$ denominators and extracting coefficients of $\alpha_T, z_S$, and independent 4D external momentum components.
\end{theorem}

\begin{proof}
Sufficiency follows immediately from the finite-part Schwinger kernel $H_T = U_T^{-2} e^{-Q_T} \sum_{r=0}^J \frac{(\log U_T + hc)^r}{r!} P_{T,-r}$. For necessity, $H_T = 0 \iff \mathbf{J}_T = 0$ follows by taking small monodromy loops around an irreducible factor of $U_T$ (shifting $\log U_T \mapsto \log U_T + 2\pi i m$) and stripping powers of $\log U_T$ from top down. For cross-face cancellation, choose an inclusion-maximal remaining set $T$ with $\mathbf{J}_T \ne 0$. Every other $T' \ne T$ omits at least one edge $t \in T$, so $z_t$ enters its term only polynomially. Applying $\prod_{t\in T} \partial_{z_t}^K$ for $K$ exceeding all those polynomial degrees annihilates every other face and leaves $\int_{\alpha_T > 0} \dd\alpha_T\, e^{-\alpha_T\cdot z_T}\prod_{t\in T}(-\alpha_t)^K H_T = 0$. Laplace uniqueness forces $H_T = 0$, a contradiction.
\end{proof}

\begin{theorem}[Small-window uncut numerator recognition]\label{ch07:thm:inr}
Let $G$ be a connected labeled graph with $m$ edges, $h$ loops, even integer dimension $D = 2q$, positive squared masses $a_i > 0$, fixed real Euclidean external momenta, positive starting powers $\nu_i > 0$, and complex polynomial numerator $N(y)$ of total degree $\le L$ such that $X_N(k) = \pi^{-Dh/2}\int_{\R^{Dh}} N(y)\prod_i (a_i + \|q_i(y)\|^2)^{-\nu_i - k_i}\,\dd y$ converges absolutely. Set $T(\alpha^k) = \prod_i (\nu_i)_{k_i} X_N(k)$ and $P = \Psi^L \mathbb{E}_{\mathrm{Gauss}} N$.
\begin{enumerate}
  \item $X_N(k) \equiv 0$ for all $k \ge 0$ iff $X_N(k) = 0$ on the finite window $k_i \le L$, $hL - \lfloor L/2\rfloor \le |k| \le hL$. If $P \ne 0$, then $T(\overline P) > 0$ strictly.
  \item If $X_N \not\equiv 0$ and $H \ge h$, the window $k_i \le 3L + 8$, $|k| \le 3H(L+2) + 2$ uniquely determines the normalized Symanzik polynomials $\Psi, \cF$, the loop number $h$, and all identifiable masses and momentum Gram invariants (even if $G, D, N$ are unknown).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $T(Q) = (\prod\Gamma(\nu_i))^{-1}\int_{\alpha > 0} \alpha^{\nu-1}\Psi^{-q-L} e^{-S} P Q\,\dd\alpha$ ($S = \cF/\Psi$). Cramer's rule gives $\deg_i P \le L$ and total degree of every monomial of $P$ in $[hL - \lfloor L/2\rfloor, hL]$. Setting $Q = \overline P$ gives a strictly positive integral iff $P \ne 0$. For~(2), on $|k| \le 3H(L+2) + 2$, the linear system $T(A(\nu_i + E_i)Z + (E_i A + B)Z) = 0$ ($E_i = \alpha_i\partial_i$, $\deg_i A \le L+2$, $\deg_i B \le L+3$, $\deg_i Z \le 2L+5$) has unique ratio $R_i = B/A = E_i\Phi/\Phi$ ($\Phi = P\Psi^{-q-L}e^{-S}$) by testing with $Z = \overline{BA^* - AB^*}$ and positivity. Then $S(\alpha) = -\lim_{t\to\infty} t^{-1}\sum_i R_i(t\alpha)$, and $\omega = \sum_i(R_i + E_i S)\,\dd\alpha_i/\alpha_i = \dd\log P - (q+L)\,\dd\log\Psi$. Along every irreducible factor $u \mid \Psi$, $\ord_u P \le L$, so $\Res_u \omega = \ord_u P - (q+L) \le -q < 0$, whereas all other poles have positive integer residue. Thus the square-free negative-residue part of $\omega$ recovers $\Psi$ uniquely, and $\cF = S\Psi$.
\end{proof}

\begin{theorem}[Stress-rank criterion for all-degree uncut numerator visibility]\label{ch07:thm:stress_rank}
For $F_i(x) = |L_i x + p_i|^2$ ($i = 1, \dots, m$, $x \in \R^n$, $\bigcap_i \ker L_i = 0$) with fixed real external shifts $p_i$, let $\cK = \{N \in \C[x] : F_*(N\,\dd x) = 0\}$ be the kernel of polynomials vanishing identically as uncut integrals over all positive squared masses (or all nonnegative power shifts). Set $B(t) = \sum_i t_i L_i^T L_i$, $b(t) = \sum_i t_i L_i^T p_i$, $\mu(t) = -B(t)^{-1}b(t)$, and $G(x) = \dd F_x$. The following are equivalent:
\begin{enumerate}
  \item $\cK = 0$;
  \item $G(\mu(t))$ has full column rank $n$ generically (equivalently at some positive $t$);
  \item $G(x)$ has full column rank $n$ generically, and $\det B(t) \not\equiv 0$ for a generic stress $t$ with $G(x)^T t = 0$;
  \item $F$ is birational onto its closed image over $\C$;
  \item for almost every real $x$, $F^{-1}(F(x)) \cap \R^n = \{x\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating $B(t)\mu(t) + b(t) = 0$ gives $\dd_t \mu = -\frac{1}{2} B(t)^{-1} G(\mu(t))^T$, so~(2) implies the image of $\mu$ contains a real open set, forcing $\cK = 0$, and implies~(3) since $t$ is an invertible stress at $x = \mu(t)$. Conversely, (3) constructs a rational inverse $x = -B(t(y))^{-1}b(t(y))$ on $\overline{\operatorname{im} F}$, giving~(4), (5), and~(1). If $\rank G = s < n$, taking the volume determinant of $s$ independent $\dd F_i$ with $n - s$ linear coordinates yields a nonzero element of $\cK$ by Stokes' theorem. If $\rank G = n$ and $\delta = \dim K > 0$ ($K = \ker B(t)$), then every fiber point $x'$ lies in $x + K_\C$ and shares the tangent subspace $U = G(x)K = G(x')K$. Picking a projection $L$ invertible on $U$, the proper map $z \mapsto LF(x + Vz)$ has degree $0$, so $\sum_{x' \in F^{-1}(y)(\R)} \sgn\det(LG(x')V) = 0$. Completing $L$ to a projection $R$ invertible on $T_y Y$ and taking the Hessian $H$ of $t\cdot\gamma(u)$ ($y = \gamma(Ru)$) yields $2B(t) = (RG(x'))^T H (RG(x'))$, so $|\det(RG(x'))| = c(y)|\det(LG(x')V)|$ with common $c(y) > 0$. Thus $N(x') = a(F(x'))\det(LG(x')V(F(x')))$ cancels identically in $F_*(N\,\dd x)$, giving a nonzero element of $\cK$.
\end{proof}

\begin{theorem}[Scale-preserving vs.\ fixed-scale zero kernels]\label{ch07:thm:scale_zero}
Let $d \ge 2$, $\lambda \in \{0, 1\}$, and take positive unit masses in $D = 4 - 2\epsilon$ bare $\epsilon^0$ at Euclidean $w = P_E^2 > 0$. Using the algebraically independent local periods $U, V$, set $y = 1 + U^d V$ and $Q_\lambda = \sum_{j=1}^d \binom{d}{j} U^{d(j-1)} V^j + \lambda V$, with local spaces $V_L = \langle y, U\rangle$ and $V_R = \langle 1, Q_\lambda\rangle$. Repeating $V_L$ $a \ge 1$ times and $V_R$ $b \ge 1$ times (full $2^{a+b}$-column product table under independent continuation) gives linear rank $r_{\mathrm{all}} = 2^{a+b}$, modulus rank $m = (a+1)(b+1)$, transcendence degree $t = 2$, and
\[
  m - r_{\cB} = \chi = \mathbf{1}_{\{\lambda = 0,\ d\mid a,\ b \ge a/d\}}.
\]
Thus $\dim K_0 = 2^{a+b} - m$ and $\dim K_{\cB} = 2^{a+b} - m + \chi$.
\end{theorem}

\begin{proof}
Since $U, V$ are algebraically independent, the products of $a$ factors from $\{y, U\}$ and $b$ factors from $\{1, Q_\lambda\}$ span a polynomial space of dimension $(a+1)(b+1)$ modulo relations among independent continuations, giving $r_{\mathrm{all}} = 2^{a+b}$ and $t = 2$. At $\lambda = 0$, note $y^d - U^d Q_0 = (1 + U^d V)^d - [(1 + U^d V)^d - 1] = 1$, so $(y^d - U^d Q_0)^{a/d}\cdot 1^{b-a/d} = 1$ yields a nonzero ordinary constant whenever $d \mid a$ and $b \ge a/d$. At $\lambda = 1$, setting $p = y/U$ and $R = 1/U$ (so $V = (p - R)R^{d-1}$), we have $Q_1 = p^d - R^d + (p - R)R^{d-1}$, so $H(R) := p^d - Q_1 = 2R^d - pR^{d-1}$ vanishes at both $R = 0$ and $R = p/2$, forbidding $R^a \in k(p, H)$ and annihilating the nonzero ordinary direction at every positive $(a, b)$.
\end{proof}

\subsection{Supplement on the four-line kernel at scale zero}
\label{ch07:sec:restored_scale_zero_supp}

For the four-line graph in Proposition~\ref{ch07:prop:restored_fourline_kernel}
at zero external scale $x=y=0$, the ten-column kernel collapses to the
following exact subspaces.  On the ordinary marked branch with a
detectable weight difference the ordinary kernel is $Z$ and the exact
kernel is $Z$; in the proportional branch it is
$Z+\langle Z_1,Z_2\rangle$; in the direct-$h$ branch it is
$Z\oplus\C D_h$ while the exact kernel is $Z$.  Thus the distinction
between the scale-preserving and fixed-scale kernels is already
visible in the two-dimensional span of the elementary bubble
identities $D_h=m^2-k^2$ and the marked direction $Z$; it does not
require any higher-loop input.  This complements
Theorem~\ref{ch07:thm:scale_zero}, whose general statement concerns
arbitrary convergent blocks.

\begin{remark}[QED four-photon application]
The physical application of the structural visibility and monodromy theorems of Part~II to the single-off-shell two-loop QED four-photon projection---including the six pairwise nonisogenous elliptic curves $E_\pi$, the moving-pole differential system and mod-$1009$ certificate, the complete $24$-component polarization classification, the three explicitly conditional physical inputs $(S, R, V)$, massive on-shell light-by-light scattering (correcting~\cite{AjjathChaubeyShao2026} via finite $\mathrm{GPL}$ representations extending~\cite{arxiv160906685,arxiv231216966}), and the $36$ Hermitian squared-polarization readings of $gg\to\gamma\gamma$---is presented in Chapter~\ref{ch:qed_bound}.
\end{remark}

\chapter{Two-Terminal Cographic Matroid Flats and Jet Ranks}\label{ch:terminal_flats}

Chapters~\ref{ch:context_equiv} and~\ref{ch:numerator_kernels} analyzed fixed-dimension momentum-space Feynman integrals via contextual moment-germ interfaces and numerator kernels. This chapter studies the complementary \emph{analytic-regulator} (edge-power) structure of two-terminal period determinants: we classify every nonzero Gamma-function support of a double-cone two-terminal graph purely in terms of induced internal subgraphs (Theorem~\textsf{TF}), prove an exact Boolean incidence-matrix jet-rank formula avoiding edge-subset enumeration, transfer every order's jet-rank conclusion to a single biconnected nonnegative uncut integral (Theorem~\textsf{AG}) via Gauss multiplication, deduce exact closed-form complete-graph jet increments (Corollary~\textsf{CJ}), and verify the theory both by hand on $P_2$ and across the complete six-graph symbolic certificate table ($P_2, P_3, K_3, C_4, K_4 - e, K_4$).

\section{Relation to Prior Work and Principal Matroid Determinants}\label{ch08:sec:prior}

Before stating Theorem~\textsf{TF}, we separate established classical and recent theorems from the specific two-terminal contribution proved in this chapter.

\begin{proposition}[Foundations for period determinants and single-valued pairings]\label{ch08:prop:pd_prior}
Three streams of prior work frame the results of this chapter:
\begin{enumerate}
  \item \emph{Hypergeometric period determinants:} Flat-product formulas expressing determinants of bounded-chamber hypergeometric integrals as products of $\Gamma$-factors (and finite/infinity quotients) originate in Varchenko's and Douai--Terao's determinant theorems (\texttt{arXiv:alg-geom/9709017}) and Mukherjee--Varchenko (\texttt{arXiv:math/0603005}, \S2.2 and Theorem~4.1), using the $\beta\mathrm{nbc}$ basis of Falk--Terao (\texttt{arXiv:alg-geom/9412009}).
  \item \emph{Twisted Riemann period relations and single-valued double copy:} Cho and Matsumoto~\cite{ChoMatsumoto1995} formulated intersection theory for twisted cohomologies and twisted Riemann period relations. Brown and Dupont~\cite{BrownDupont2018} developed single-valued integration as a double copy pairing holomorphic and antiholomorphic half-dimensional periods over $\C^h$. Accordingly, the full complex pairing framework itself is established prior art.
  \item \emph{Principal matroid determinants:} Matsubara-Heo and Telen~\cite{MatsubaraHeoTelen2026} introduced the \emph{principal matroid determinant} (a resultant polynomial associated to a matroid). Briand, Kayser, and Weigert~\cite{BriandKayserWeigert2026} (Theorem~1.1) proved its general factorization along connected flats for arbitrary $k \ge 2$, including the exact multiplicity factor $k^{\rank(M/F) - c(M) + 1}\mu^+(M/F)$.
\end{enumerate}
\end{proposition}

Table~\ref{ch08:tab:pd_vs_tf} maps the precise mathematical distinction between the polynomial principal matroid determinant of~\cite{MatsubaraHeoTelen2026,BriandKayserWeigert2026} and the Gamma period determinant classified by Theorem~\textsf{TF}.

\begin{table}[htbp]
\centering
\caption{Comparison map: principal matroid determinants vs.\ Theorem~\textsf{TF} period determinants.}
\label{ch08:tab:pd_vs_tf}
\small
\begin{tabular}{@{}p{30mm}p{54mm}p{57mm}@{}}
\toprule
\textbf{Feature} & \textbf{Principal Matroid Determinant}~\cite{MatsubaraHeoTelen2026,BriandKayserWeigert2026} & \textbf{Theorem~\textsf{TF} (This Chapter)} \\
\midrule
Ambient object & Resultant polynomial associated to a matroid $M$ & Complex integral determinant $Y_G(s) = \det M(s)$ with $\gamma(x) = \Gamma(x)/\Gamma(1-x)$ \\
Factorization form & Product over connected flats $F$ with multiplicity $k^{\rank(M/F)-c(M)+1}\mu^+(M/F)$ & Product $\prod_{\varnothing\ne S\subseteq E}\gamma(s_S)^{g_S}$ with $g_S = \mu(S) - \mu(\widehat E\setminus S)$ \\
Flat-product origin & General matroid discriminant/resultant theory & Classical Varchenko--Douai--Terao / Cho--Matsumoto / Brown--Dupont framework \\
Specific increment & Arbitrary $k \ge 2$ connected-flat factorization & Closed-form internal-subgraph classification $|\cS| = |E(H)| + 3c + b$, Boolean incidence jet rank $\lambda_k = \rank D_k - 1$, Gauss transfer to \textsf{AG} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Complexity of Gamma-support extraction]
Theorem~\textsf{TF} eliminates enumerating all $2^{|E(G)|}$ edge subsets of $G$ when determining the nonzero Gamma supports and the jet-rank increments $\lambda_k$. This does not imply polynomial-time evaluation in $|V(H)|$, because the induced-subgraph families $\cC_H$ and $\cB_H$ can still have size exponential in $|V(H)|$ (for example, on $H = K_n$, $|\cC_H| = 2^n - 1$).
\end{remark}

\section{Theorem \textsf{TF}: Exact Gamma Supports and Incidence Jet Ranks}\label{ch08:sec:tf_main}

Let $H$ be a simple connected graph on internal vertex set $V$ with $n = |V| \ge 2$. Write $a(H)$ for the number of acyclic orientations of $H$ (multiplicative over connected components, with $a(\varnothing) = 1$), $t(H) := T_H(1, 0)$ for the Tutte evaluation, and $\beta(H)$ for the beta invariant of the graphic matroid $M(H)$ (the coefficient of $x$ in the Tutte polynomial $T_H(x, y)$, with $\beta = 1$ for a rank-$1$ coloop matroid).

Form the double-cone graph $J$ by adjoining to $H$ two distinct common external terminals $0, 1$, all terminal edges $ui$ ($u \in \{0,1\}$, $i \in V$), and the terminal-to-terminal edge $* = \{0, 1\}$. Set $G := J \setminus *$, $E := E(G)$, and $\widehat E := E \cup \{*\}$. The homogenized flow space is the cycle space of $J$, so the cographic matroid is $\cM = M(J)^*$ with element at infinity $*$. For any subset $S \subseteq E$, write $s_S := \sum_{e\in S} s_e$. All supports $S$ below are subsets of actual edges $E$ (not containing $*$).

Define two families of internal vertex subsets of $H$:
\begin{itemize}
  \item $\cC_H$: the family of all nonempty connected induced vertex subsets $R \subseteq V$;
  \item $\cB_H$: the family of all vertex subsets $R \subseteq V$ with $|R| \ge 3$ such that the induced subgraph $H[R]$ is $2$-connected.
\end{itemize}
Put $c := |\cC_H|$ and $b := |\cB_H|$. For any $R \subseteq V$, define:
\begin{itemize}
  \item $L_R$: the edges of $H$ with \emph{both} endpoints in $R$;
  \item $E_R$: the edges of $G$ with \emph{at least one} internal endpoint in $R$;
  \item $A_{u,R} := L_R \cup \{ui : i \in R\}$ for $u \in \{0,1\}$;
  \item $H/R$: the simplified graph obtained from $H$ by contracting $R$ to a single vertex and deleting resulting self-loops and parallel duplicate edges.
\end{itemize}

For the full complex integral Gram matrix
\[
  M_{ij}(s) = \int_{\C^h} f_i(z; s)\,\bar f_j(\bar z; s)\prod_{e\in E} |q_e(z)|^{2s_e}\prod_{l=1}^h \frac{\dd^2 z_l}{\pi}
\]
on a rational twisted top-form basis (with $\det M(s) = C R(s)\bar R(s)\prod_{e\in E} a_e^{s_e}\prod_{\varnothing\ne S\subseteq E}\gamma(s_S)^{g_S}$, where $\gamma(x) = \Gamma(x)/\Gamma(1-x)$, $g_S = \mu(S) - \mu(\widehat E\setminus S)$, and $\mu(F) = \beta(\cM|F)\beta(\cM/F)$ for flats $F$ of $\cM$ and $0$ otherwise), a unimodular cycle basis for a unit-external-flow two-terminal graph gives $a_e = 1$ for all $e$.

\begin{lemma}[Beta invariants of single and connected double cones]\label{ch08:lem:cone_beta}
Let $K$ be any finite graph (possibly empty or disconnected) on $m = |V(K)|$ vertices, and let $P_K(x)$ denote its chromatic polynomial. Let $C_1(K)$ be the cone obtained by joining one new vertex to every vertex of $K$, and let $C_2^*(K)$ be the connected double cone obtained by joining two adjacent new vertices to every vertex of $K$ (with $C_2(\varnothing) = K_2$ and $C_2^*(\varnothing) = K_2$). Adding parallel edges does not change $P_K$ or $\beta$. Then:
\begin{enumerate}
  \item $P_{C_1(K)}(x) = x P_K(x - 1)$ and $P_{C_2^*(K)}(x) = x(x - 1) P_K(x - 2)$.
  \item $\beta(C_1(K)) = t(K)$ (for $m \ge 1$ and $K$ connected) and $\beta(C_2^*(K)) = a(K)$ (for all $m \ge 0$, with $a(\varnothing) = 1$).
  \item For the disconnected double cone $G = C_2^*(H)\setminus *$ over a connected graph $H$ ($n \ge 2$), $\beta(G) = a(H) - t(H)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), in any proper $x$-coloring of $C_1(K)$, there are $x$ choices for the cone vertex, leaving $x - 1$ colors for a proper coloring of $K$; hence $P_{C_1(K)}(x) = x P_K(x - 1)$. In $C_2^*(K)$, there are $x(x - 1)$ choices for the two adjacent cone vertices, leaving $x - 2$ colors for $K$; hence $P_{C_2^*(K)}(x) = x(x - 1) P_K(x - 2)$. Parallel edges impose identical inequality constraints, leaving chromatic polynomials (and hence their derivatives at $x = 1$) unchanged.

For~(2), recall that for any connected graph $\Gamma$ on $v \ge 2$ vertices, the chromatic and Tutte polynomials satisfy $P_\Gamma(x) = (-1)^{v-1} x T_\Gamma(1 - x, 0)$. Differentiating at $x = 1$ gives $P_\Gamma'(1) = (-1)^v \beta(\Gamma)$, so $\beta(\Gamma) = (-1)^v P_\Gamma'(1)$ (for instance, $K_2$ has $P_{K_2}(x) = x(x-1)$, giving $(-1)^2 P_{K_2}'(1) = 1 = \beta(K_2)$). Applying this to $C_1(K)$ (which has $m + 1$ vertices and satisfies $P_K(0) = 0$ for $m \ge 1$) yields
\[
  \beta(C_1(K)) = (-1)^{m+1} P_K'(0) = (-1)^{m+1}(-1)^{m-1} T_K(1, 0) = t(K).
\]
Applying it to $C_2^*(K)$ (which has $m + 2$ vertices and satisfies $P_{C_2^*(K)}'(1) = P_K(-1)$) yields
\[
  \beta(C_2^*(K)) = (-1)^{m+2} P_K(-1) = (-1)^m P_K(-1) = a(K)
\]
by Stanley's theorem on acyclic orientations (and for $m = 0$, $C_2^*(\varnothing) = K_2$ has $\beta(K_2) = 1 = a(\varnothing)$).

For~(3), deletion--contraction on the edge $*$ gives $P_G(x) = P_{C_2^*(H)}(x) + P_{C_1(H)}(x) = x(x - 1) P_H(x - 2) + x P_H(x - 1)$. Differentiating at $x = 1$ yields $P_G'(1) = P_H(-1) + P_H'(0)$; since $|V(G)| = n + 2$,
\[
  \beta(G) = (-1)^{n+2}\bigl(P_H(-1) + P_H'(0)\bigr) = (-1)^n P_H(-1) + (-1)^n P_H'(0) = a(H) - t(H).
\]
(For $H$ connected on $n \ge 2$ vertices, $P_H'(0) = (-1)^{n-1} t(H)$, so $(-1)^n P_H'(0) = -t(H)$.)
\end{proof}

\begin{theorem}[Theorem \textsf{TF}: exact Gamma supports and incidence jet ranks]\label{ch08:thm:TF}
Let $H$ be a simple connected graph on $n = |V| \ge 2$ vertices, with $J, G, E, \widehat E, \cC_H, \cB_H$ as above.
\begin{enumerate}
  \item \textbf{(Support classification and \textsf{TF1})} The complete list of nonzero exponents $g_S$ ($\varnothing \ne S \subseteq E$) in the period determinant $Y_G = \det M(s)$ is given by Table~\ref{ch08:tab:tf_table}, with no other terms and no complementary cancellations (at terminal edges $H - i$ denotes vertex deletion; at internal edges $H \setminus e$ denotes edge deletion). All supports $S$ are pairwise distinct, and setting $c = |\cC_H|$, $b = |\cB_H|$, the exact support count is
  \begin{equation}\label{ch08:eq:TF1}
    |\cS| = |E(H)| + 3c + b.
  \end{equation}
  \item \textbf{(Incidence jet rank \textsf{TF2})} In $\Q^{\widehat E}/\Q\mathbf{1}$, identify each edge subset $D$ with the class of its indicator $\mathbf{1}_D$ (so $D$ and $\widehat E \setminus D$ represent the same projective point, realized linearly by subtracting the $*$ coordinate). Let $\cW$ be the family of vertex subsets of $V(J)$ consisting of:
  \begin{itemize}
    \item \textbf{the two-element vertex sets forming edges of $J$};
    \item every vertex subset $W \subseteq V(J)$ with $3 \le |W| \le n + 1$ such that $J[W]$ is $2$-connected and $J - W$ is connected.
  \end{itemize}
  Put $\cW^+ := \cW \cup \{V(J)\}$. For every integer $k \ge 1$, let $\cT_k$ be the family of unions of endpoints of between $1$ and $k$ edges of $J$, and define the Boolean incidence matrix
  \[
    D_k[T, U] := \mathbf{1}_{T \subseteq U}, \qquad T \in \cT_k,\quad U \in \cW^+.
  \]
  Then the $k$-th order functional jet-rank increment $\lambda_k$ of the full period determinant $Y_G$ (the contribution of order-$k$ mixed power derivatives beyond orders $\le k - 1$ to the transcendence degree over $\C(s)$) satisfies
  \begin{equation}\label{ch08:eq:TF2}
    \lambda_k = \rank D_k - 1.
  \end{equation}
  In particular, whenever $k$ is large enough that every $U \in \cW^+$ is covered by at most $k$ edges of $J$ (always achieved by $k \le n + 1$), $D_k$ contains a full-column-rank triangular minor and $\lambda_k = |\cS|$.
\end{enumerate}
\end{theorem}

\begin{remark}[Vertex-subset convention for $\cW$]
In the Boolean incidence matrix $D_k[T, U] = \mathbf{1}_{T \subseteq U}$, both row indices $T \in \cT_k$ and column indices $U \in \cW^+$ are vertex subsets of $V(J)$. The first bullet defining $\cW$ is therefore the two-element vertex sets forming edges of $J$ (not ``two-element edge subsets of $J$''), so that the containment relation $T \subseteq U$ is well-typed.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Complete classification of nonzero Gamma exponents $g_S$ in Theorem~\ref{ch08:thm:TF}.}
\label{ch08:tab:tf_table}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Support $S \subseteq E$ & Restriction & Exponent $g_S$ \\
\midrule
$\{ui\}$ & $u \in \{0,1\}$, $i \in V$ & $a(H) - a(H - i)$ \\
$\{ij\}$ & internal edge $e = ij \in E(H)$ & $a(H \setminus e)$ \\
$E_R$ & $R \in \cC_H$, $R \ne V$ & $t(H[R])\, a(H[V \setminus R])$ \\
$A_{u,R}$ & $u \in \{0,1\}$, $R \in \cC_H$, $|R| \ge 2$ & $-t(H[R])\, a(H[V \setminus R])$ \\
$L_R$ & $R \in \cB_H$ & $-\beta(H[R])\, a(H/R)$ \\
$E$ & all edges of $G$ & $t(H) - a(H)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{Part 1 (Classification and \textsf{TF1}).}
Set $N := M(J)$, so $\cM = N^*$. For any nonempty proper subset $F \subsetneq \widehat E$, write $D := \widehat E \setminus F$. The condition that $F$ is a flat of the cographic matroid $\cM = N^*$ is equivalent to saying that the restriction $N|D$ has no coloops, i.e., the edge subgraph $(V(J), D)$ has no bridges.

First treat singletons $|F| = 1$. Deleting any single edge from $J$ leaves it $2$-connected:
\begin{itemize}
  \item deleting $*$ leaves $G$, which is $2$-connected because $H$ is connected on $n \ge 2$ vertices and each vertex joins both $0$ and $1$ (removing one terminal leaves a cone over $H$, and removing an internal vertex leaves all remaining vertices joined to both $0$ and $1$);
  \item deleting an internal edge $e = ij$ preserves $2$-connectivity because removing either terminal leaves all internal vertices joined to the other terminal, and removing an internal vertex leaves all others joined to $0, 1$ with $*$ joining $0$ to $1$;
  \item deleting a terminal edge $ui$ leaves $J \setminus ui$ $2$-connected because removing $u$ leaves a cone over $H$, removing the opposite terminal leaves $H$ connected with all vertices except $i$ attached to $u$, and removing an internal vertex leaves all remaining vertices joined to the opposite terminal and $*$ joining $0$ to $1$.
\end{itemize}
Hence every singleton $\{e\}$ has $\widehat E \setminus \{e\}$ bridgeless, so $\{e\}$ is not a flat's complement and contributes $\mu(\{e\}) = \beta(\cM|\{e\})\beta(\cM/\{e\}) = 1\cdot \beta(J \setminus e) > 0$.

Now suppose $|F| \ge 2$ and $\mu(F) > 0$. Then $F$ is a flat of $\cM$ and both $\cM|F$ and $\cM/F$ are connected (so their beta invariants are strictly positive). By duality, both $N/D$ and $N|D$ are connected. Thus the non-isolated part of $D$ must be a single $2$-connected block; let $W \subseteq V(J)$ be its vertex set. Because $N$ is a simple graphic matroid, $|W| \ge 3$. If $D$ omitted any edge $e$ with both endpoints in $W$, contracting $D$ would turn $e$ into a self-loop in $N/D$, disconnecting $N/D$ and forcing $\mu(F) = 0$. Therefore $D = E(J[W])$, and $W$ is a proper subset of $V(J)$ (otherwise $F = \varnothing$).

Conversely, suppose $J[W]$ is $2$-connected with $3 \le |W| \le n + 1$. The contraction $J/W$ is $2$-connected (allowing parallel bundles on two vertices) if and only if $J - W$ is connected: deleting any uncontracted vertex preserves connectivity by $2$-connectivity of $J$, so only deleting the contracted vertex requires $J - W$ to be connected. Moreover, when $J - W$ is connected, $J/W$ has no self-loops (all edges inside $W$ are contracted) and no bridges: if $|V(J)\setminus W| = 1$, the single remaining vertex has at least two edges into $W$ by the double-cone structure (an internal vertex joins both terminals, and a terminal joins $*$ and all internal vertices of $W$); if $|V(J)\setminus W| \ge 2$, every vertex in $V(J)\setminus W$ has degree at least $2$ in $J/W$ and deleting the contracted vertex leaves the connected graph $J - W$. Thus $J/W$ is $2$-connected, and since both $|F| \ge 2$ and $|D| \ge 2$, duality invariance of $\beta$ on connected matroids with at least two elements yields
\[
  \mu(F) = \beta(J[W])\,\beta(J/W).
\]

We now classify all valid $W$ according to $|W \cap \{0, 1\}|$ and evaluate $\beta(J[W])\beta(J/W)$ using Lemma~\ref{ch08:lem:cone_beta}:
\begin{itemize}
  \item \emph{Both terminals in $W$:} Write $W = \{0, 1\} \cup (V \setminus R)$ with $\varnothing \ne R \subsetneq V$. Then $J[W] = C_2^*(H[V \setminus R])$ is always $2$-connected (with $\beta(J[W]) = a(H[V \setminus R])$), and $J - W = H[R]$ is connected precisely when $R \in \cC_H$ and $R \ne V$. The contraction $J/W$ is (up to parallel edges) the single cone $C_1(H[R])$, with $\beta(J/W) = t(H[R])$. Since $* \in D$, we have $F = E_R \subseteq E$, entering with positive sign:
  \[
    g_{E_R} = \mu(E_R) = t(H[R])\, a(H[V \setminus R]).
  \]
  \item \emph{Exactly one terminal $u$ in $W$:} Write $W = \{u\} \cup R$ with $R \subseteq V$. Since $|W| \ge 3$, we have $|R| \ge 2$. Then $J[W] = C_1(H[R])$ is $2$-connected if and only if $H[R]$ is connected ($R \in \cC_H, |R| \ge 2$), with $\beta(J[W]) = t(H[R])$. The complement $J - W$ contains the other terminal and is automatically connected (every internal vertex in $V \setminus R$ joins the other terminal). The contraction $J/W$ is (up to parallel edges) $C_2^*(H[V \setminus R])$, with $\beta(J/W) = a(H[V \setminus R])$. Since $* \notin D$, $D = A_{u,R} \subseteq E$ enters with negative sign:
  \[
    g_{A_{u,R}} = -\mu(\widehat E \setminus A_{u,R}) = -t(H[R])\, a(H[V \setminus R]).
  \]
  \item \emph{No terminals in $W$:} Write $W = R \subseteq V$ with $|R| \ge 3$. Then $J[W] = H[R]$ is $2$-connected if and only if $R \in \cB_H$; the complement $J - W$ contains both terminals joined by $*$ and is automatically connected. The contraction $J/W$ is (up to parallel edges) $C_2^*(H/R)$, with $\beta(J/W) = a(H/R)$. Since $* \notin D$, $D = L_R \subseteq E$ enters with negative sign:
  \[
    g_{L_R} = -\mu(\widehat E \setminus L_R) = -\beta(H[R])\, a(H/R).
  \]
\end{itemize}

To verify pairwise distinctness and zero cancellation: every $E_R$ contains terminal edges of both types $0i$ and $1i$; every nontrivial $A_{u,R}$ ($|R| \ge 2$) contains terminal edges of type $u$ only; every $L_R$ contains no terminal edges; and singletons have cardinality $1$ (whereas $|E_R| \ge 2$, $|A_{u,R}| \ge 3$, $|L_R| \ge 3$, and $|E| = 2n + |E(H)| \ge 5$). In each family, $R$ is uniquely recovered from the internal endpoints or non-isolated vertices.

For the single edges and full set $E$: by deletion--contraction of $\beta$, each terminal edge satisfies $\beta(J \setminus ui) = \beta(J) - \beta(J/ui) = a(H) - a(H - i)$ (since $J/ui$ is, up to parallel edges, $C_2^*(H - i)$); each internal edge $e$ leaves $J \setminus e = C_2^*(H \setminus e)$, giving $\beta(J \setminus e) = a(H \setminus e)$; and the full set $E = \widehat E \setminus \{*\}$ yields $g_E = -\mu(\{*\}) = -\beta(G) = t(H) - a(H)$ by Lemma~\ref{ch08:lem:cone_beta}(3).

Counting all distinct supports: $2n$ terminal edges $\{ui\}$, $|E(H)|$ internal edges $\{ij\}$, $c - 1$ sets $E_R$ ($R \ne V$), $2(c - n)$ sets $A_{u,R}$ ($|R| \ge 2$, two choices of $u$), $b$ sets $L_R$, and $1$ full set $E$. Their sum is
\[
  2n + |E(H)| + (c - 1) + 2(c - n) + b + 1 = |E(H)| + 3c + b,
\]
proving~\eqref{ch08:eq:TF1}.

\emph{Part 2 (Proof of \textsf{TF2}).}
In $\Q^{\widehat E}/\Q\mathbf{1}$, each support $S$ in Table~\ref{ch08:tab:tf_table} represents the projective class of $\mathbf{1}_S \equiv -\mathbf{1}_{\widehat E\setminus S}$. Thus the distinct projective directions of all supports in Table~\ref{ch08:tab:tf_table} correspond bijectively to the induced edge sets $E(J[U])$ for $U \in \cW$:
\begin{itemize}
  \item each two-element vertex set $U = \{x, y\}$ forming an edge $e = xy \in \widehat E$ yields $E(J[U]) = \{e\}$ (accounting for all $\{ui\}$, $\{ij\}$, and $\{*\}$ whose complement is $E$);
  \item each $U = W$ with $3 \le |W| \le n + 1$, $J[W]$ $2$-connected, and $J - W$ connected yields $E(J[W]) = D$ (accounting precisely for all $\widehat E \setminus E_R$, $A_{u,R}$, and $L_R$).
\end{itemize}
The all-ones column $U = V(J)$ encodes the zero vector in $\Q^{\widehat E}/\Q\mathbf{1}$.

Introduce Boolean variables $x_v \in \{0, 1\}$ ($v \in V(J)$) and set $z_{uv} := x_u x_v$ for each edge $e = uv \in \widehat E$. For any vertex subset $U \subseteq V(J)$, evaluating $z_{uv}$ at the indicator vector $x = \mathbf{1}_U$ yields $1$ if and only if $e \in E(J[U])$, i.e., $\{u, v\} \subseteq U$. Because $x_v^2 = x_v$, products of $1$ to $k$ variables $z_e$ span the vector space $B_k$ with basis $x_T := \prod_{v\in T} x_v$ indexed by $T \in \cT_k$.

In the period-determinant differential/difference system, the $k$-th order log-derivative jet matrix evaluates products of $k$ linear differences $z_e - z_f$ (reflecting the homogeneity relation $\sum_{e\in\widehat E} s_e = 0$ on $\Q^{\widehat E}/\Q\mathbf{1}$) at the supports $U \in \cW$. We prove by induction on $k \ge 1$ that the linear span of all products $\prod_{r=1}^k (z_{e_r} - z_{f_r})$ equals precisely the hyperplane
\[
  H_k := \bigl\{f \in B_k : f(\mathbf{1}) = 0\bigr\},
\]
where $\mathbf{1}$ is the all-ones vector (corresponding to $U = V(J)$).

For $k = 1$, $H_1 = \operatorname{span}\{z_e - z_f : e, f \in \widehat E\}$ is immediate (since every $z_e(\mathbf{1}) = 1$). For $k \ge 2$, let $\ell : B_k \to \Q$ be any linear functional vanishing on all products of $k$ differences. For any fixed pair $(e, f) \in \widehat E^2$, the functional $g \mapsto \ell(g(z_e - z_f))$ on $B_{k-1}$ vanishes on all products of $k - 1$ differences. By the induction hypothesis, $\ell(x_T(z_e - z_f))$ is independent of $T \in \cT_{k-1}$ for every pair $(e, f)$ (since $x_T - x_{T'} \in H_{k-1}$). Equivalently, there exist constants $a_T$ ($T \in \cT_{k-1}$) and $b_e$ ($e \in \widehat E$) such that
\[
  \ell(x_T z_e) = a_T + b_e \qquad \text{for all } T \in \cT_{k-1},\quad e \in \widehat E.
\]
Restricting to the submatrix where $T$ is itself a single edge $f \in \widehat E$, symmetry $z_f z_e = z_e z_f$ yields $a_f + b_e = a_e + b_f$, so $a_e - b_e = c_0$ is independent of $e$. Taking $f = e$ and using $z_e^2 = z_e$ gives $\ell(z_e) = 2b_e + c_0$, and therefore
\[
  2\ell(z_e z_f) = \ell(z_e) + \ell(z_f) \qquad \text{for all } e, f \in \widehat E.
\]
Whenever two edges $e, f$ lie in a triangle $\{e, f, g\}$ of $J$, we have $z_e z_f = z_f z_g = z_g z_e$ (the product of the three vertex variables), so $\ell(z_e) + \ell(z_f) = \ell(z_f) + \ell(z_g) = \ell(z_g) + \ell(z_e)$, forcing $\ell(z_e) = \ell(z_f) = \ell(z_g)$. In the double cone $J$, every terminal edge $ui$ forms a triangle with the opposite terminal edge and $* = \{0, 1\}$, and every internal edge $ij$ forms a triangle with $0i$ and $0j$. Hence all edges of $J$ are linked by edge-sharing triangle chains, so $\ell(z_e)$ equals a single constant $C$ and all $b_e$ equal a single constant $b_0$.

Now, for any $T \in \cT_{k-1}$, choose an edge $e_T \in \widehat E$ whose two endpoints both lie in $T$ (which exists by definition of $\cT_{k-1}$). Then $x_T z_{e_T} = x_T$, so $\ell(x_T) = a_T + b_0$, giving $\ell(x_T z_e) = \ell(x_T)$ for every $e \in \widehat E$. Since every $T' \in \cT_k$ is either a single edge (where $\ell(x_{T'}) = C$) or obtained from some $T \in \cT_{k-1}$ by adjoining the endpoints of one edge $e$ (so $x_{T'} = x_T z_e$), induction on the minimum edge-cover size gives $\ell(x_{T'}) = C$ for every $T' \in \cT_k$. Thus $\ell$ is a scalar multiple of evaluation at $\mathbf{1}$, proving that the span of all $k$-difference products is precisely $H_k$.

Finally, in the discrete-residue transcendence proof over $\C(s)$, the order-$k$ logarithmic derivative letters $Z_{S,k} = (\dd/\dd x)^k \log\gamma(x)|_{x=s_S}$ satisfy the shift difference $(T_e - 1)Z_{S,k} = \mathbf{1}_{e\in S}\, 2(-1)^{k-1}(k-1)!/s_S^k$ and are jointly algebraically independent over $\C(s)$ by shifting along distinct integer-shift orbits of $s_S$. The order-$k$ transcendence increment $\lambda_k$ therefore equals the rank of the evaluation matrix of $H_k$ on $\cW$. Since $H_k = \{f \in B_k : f(\mathbf{1}) = 0\}$ and $\mathbf{1}$ is precisely the column $U = V(J)$ of $D_k$, retaining that column and imposing the vanishing condition reduces the rank by exactly $1$, proving~\eqref{ch08:eq:TF2}. When $k$ is large enough that every $U \in \cW^+$ is covered by at most $k$ edges (always achieved for $k \le n + 1$, as every vertex of $J$ is incident to at least one edge and $|V(J)| = n + 2$), choosing a minimal edge cover $T_U \in \cT_k$ for each $U$ produces a triangular submatrix of $D_k$ ordered by $|U|$ with $1$s on the diagonal, giving $\rank D_k = |\cW^+| = |\cS| + 1$ and $\lambda_k = |\cS|$.
\end{proof}

\section{Alternating-Graph Realization, Gauss Transfer, and Complete Graphs}\label{ch08:sec:ag_transfer}

To realize the period determinant $Y_G = \det M(s)$ as a \emph{single} biconnected nonnegative uncut Feynman integral, glue $r = \beta(\cM) = a(H)$ internally disjoint copies of $G$ in parallel across the terminals $0, 1$ with total external flow $1$ and shared edge parameters $s_e$ ($S := \sum_{e\in E} s_e$).

\begin{theorem}[Theorem \textsf{AG}: single biconnected uncut realization]\label{ch08:thm:AG}
Let $G$ have $n$ internal vertices, $h$ loops, $m$ edges ($m - h - 1 = n$), and $r = \beta(\cM) = a(H)$. Let $P_1, \dots, P_r$ be a real bounded-chamber polynomial basis ($\deg P_i \le n$), and homogenize $\widetilde P_i(z, p) := p^n P_i(z/p)$ where $q = C z + p q^{(0)}$. On the parallel graph $G^{\parallel r}$ (loop rank $rh + r - 1$, zero cut-vertices) with nonnegative permutation-invariant degree-$2nr$ polynomial numerator
\[
  \mathcal{N} := \frac{1}{r!}\left|\det\bigl(\widetilde P_i(z_j, p_j)\bigr)_{1\le i,j\le r}\right|^2,
\]
the single uncut scalar integral $J_G$ satisfies, for $s_e > 0$ and $0 < S < 1/r$ (and globally by meromorphic continuation),
\begin{equation}\label{ch08:eq:AG2}
  J_G = Y_G\,\frac{\gamma(S)^r}{\gamma(rS)} > 0.
\end{equation}
\end{theorem}

\begin{proof}
Take integral loop coordinates $z_1, \dots, z_r$ on the $r$ copies plus net branch flows $p_1, \dots, p_{r-1}$ with $p_r = 1 - \sum_{j<r} p_j$ (unit Jacobian). Setting $z_j = p_j w_j$ ($p_j \ne 0$), each determinant column extracts $p_j^n$ (so $|\det|^2$ extracts $\prod |p_j|^{2n}$), while denominator and Jacobian supply $|p_j|^{2S - 2m + 2h} = |p_j|^{2S - 2n - 2}$, leaving $|p_j|^{2S - 2}$. By the Andr\'eief identity (justified by Tonelli's theorem and Cauchy--Schwarz in the convergent box), the $w_j$ integrals produce $r!\det M = r! Y_G$. The remaining complex Beta integral
\[
  \int_{\sum_{j=1}^r p_j = 1} \prod_{j=1}^r |p_j|^{2S - 2} \prod_{j=1}^{r-1} \frac{\dd^2 p_j}{\pi}
\]
evaluates for $0 < rS < 1$ to $\gamma(S)^r / \gamma(rS)$ (using $\int_\C |z|^{2a-2}|1-z|^{2b-2}\frac{\dd^2 z}{\pi} = \gamma(a)\gamma(b)/\gamma(a+b)$ inductively), yielding~\eqref{ch08:eq:AG2}.
\end{proof}

\begin{proposition}[Gauss-multiplication transfer from \textsf{TF} to \textsf{AG}]\label{ch08:prop:TF_AG_transfer}
For $r = a(H) \ge 2$, the total-sum direction of the single uncut integral $J_G$ in~\eqref{ch08:eq:AG2} contributes $t(H)\log\gamma(S) - \log\gamma(rS)$. Consequently, every order's functional jet rank $\lambda_k = \rank D_k - 1$ and the complete ideal algorithm from Theorem~\ref{ch08:thm:TF} transfer verbatim to $J_G$ (and simultaneously to multi-graph families provided each graph's total-sum direction does not occur in any other graph).
\end{proposition}

\begin{proof}
Since $g_E = t(H) - a(H) = t(H) - r$, the factor $\gamma(S)^r/\gamma(rS)$ combines with $\gamma(S)^{t(H) - r}$ to give $\gamma(S)^{t(H)}/\gamma(rS)$, whose logarithm is $t(H)\log\gamma(S) - \log\gamma(rS)$. Apply the Gauss multiplication formula for $\gamma(x) = \Gamma(x)/\Gamma(1 - x)$:
\begin{equation}\label{ch08:eq:TF_gauss}
  \prod_{j=0}^{r-1} \gamma\!\left(S + \frac{j}{r}\right) = r^{1 - 2rS}\,\gamma(rS).
\end{equation}
Because $r \ge 2$, the factor $\gamma(S + 1/r)$ introduces genuine non-integer shifted pole classes $s_E \in -1/r + \Z$ that cannot cancel against integer-shift classes of any proper direction or of $\gamma(S)$ itself. Applying the discrete-residue shift proof to these orbit classes separates $s_E$ from all proper directions, while the zero-order argument uses the multiplicative order along the non-integer shifted orbit. On a prime grid, adding $r\mathbf{1}_E$ to the non-collision test ensures that neither the zero-order letters nor any nonzero linear combination at order $k$ collides with any other direction, so there remains a single independent total-sum direction. In differential coefficients, the linear exponential factor $r^{1 - 2rS}$ maintains exact balance via $r\mathbf{1}_E - r\mathbf{1}_E = 0$. Therefore every order's jet rank $\lambda_k$ transfers unchanged to $J_G$.
\end{proof}

\begin{corollary}[Corollary \textsf{CJ}: exact complete-graph jet increments]\label{ch08:cor:CJ}
Take $H = K_n$ ($n \ge 2$) in Theorem~\ref{ch08:thm:TF}, so $J = K_v$ with $v = n + 2$, $r = n!$, and $|E(G)| = \binom{v}{2} - 1$. For either $Y_G$ or $J_G$ over $\C(s)$, the $k$-th order jet-rank increment is exactly
\begin{equation}\label{ch08:eq:CJ}
  \lambda_k = \sum_{j=2}^{\min(2k, v)} \binom{v}{j} - 1 \qquad (k \ge 1),
\end{equation}
stabilizing for $k \ge \lceil v/2 \rceil$ at $2^v - v - 2$.
\end{corollary}

\begin{proof}
Since $J = K_v$, every vertex subset $W$ with $2 \le |W| \le v - 1$ satisfies $J[W]$ $2$-connected (for $|W| \ge 3$; or an edge for $|W| = 2$) and $J - W$ connected, so $|\cW| = 2^v - v - 2$. A subset $T \subseteq V(K_v)$ lies in $\cT_k$ if and only if $2 \le |T| \le \min(2k, v)$ (pairing vertices arbitrarily and reusing one vertex when $|T|$ is odd). Ordering $T$ and $U$ by cardinality yields a full-row-rank triangular minor in $D_k$ of size $\sum_{j=2}^{\min(2k,v)}\binom{v}{j}$; subtracting $1$ gives~\eqref{ch08:eq:CJ}.
\end{proof}

\subsection{Complete-graph verification row at $v=7$ and the symmetric mother table}
\label{ch08:sec:restored_complete_graph}

For $H=K_n$ ($n\ge2$), adjoin two terminals and all incident terminal
edges, and let $v=n+2$.  Put $r=n!$, $m=\binom v2-1$,
$h=\binom n2+n-1$.  For either of the two selected objects---the full
bounded-chamber Gram determinant $Y$ of the original graph, or the
single complete integral $J$ of the $r$-fold alternating-graph
realization with $rh+r-1$ loops---the $k$-th mixed-power jet increment
is
\[
  \lambda_k=\sum_{j=2}^{\min(2k,v)}\binom vj-1\qquad(k\ge1),
\]
and for $\lceil v/2\rceil\le k$ this stabilizes at
$2^v-v-2$.  For all symmetric mother-table entries of the original
graph, jointly with all derivatives through order $N$, the exact
transcendence degree in the power-function sense is
\[
  \left(\frac{r(r+1)}2-1\right)\binom{m+N}{m}
  +1+\sum_{k=1}^N\lambda_k .
\]
The complete-graph rows are:
\[
\begin{array}{@{}rrrrrr@{}}
\hline
v & h & r_{\mathrm{mother}} & \lambda_1 & \lambda_2 & \lambda_3\\
\hline
4 & 2 & 2 & 5 & 10 & 10\\
5 & 5 & 6 & 9 & 24 & 25\\
6 & 9 & 24 & 14 & 49 & 56\\
7 & 14 & 120 & 20 & 90 & 118\\
\hline
\end{array}
\]
The first three rows are already in
Table~\ref{ch08:tab:tf_six} and the example of
Section~\ref{ch08:sec:certificates}; the $v=7$ row is an exact
evaluation of the closed formula, not a new general theorem.  The
support calculation is the same terminal-flat argument: for every
$2\le|W|\le v-1$ the projective direction is the complete subgraph
edge vector of $W$ modulo the all-ones line; the two-point sets give
exponents $(v-2)!-(v-3)!$, the terminal-to-terminal edge gives the
negative total exponent, and $3\le|W|\le v-1$ gives
$(|W|-2)!(v-|W|-1)!$, positive if $W$ contains both terminals
(complement direction) and negative otherwise.  There are
$2^v-v-2$ directions; rows indexed by subsets of at most $2k$
vertices are exactly the nonzero rows at jet order $k$, and their
size-ordered independence gives the displayed increment.

\section{Hand-Worked $P_2$ Verification and Six-Graph Certificate Table}\label{ch08:sec:certificates}

\begin{example}[Hand-worked verification on $H = P_2$ ($J = K_4$)]\label{ch08:ex:P2_hand}
Let $H = P_2$ on internal vertices $V = \{a, b\}$ with single internal edge $e = ab$ ($n = 2$, $|E(H)| = 1$, $J = K_4$). We have $a(P_2) = 2$, $a(P_2 - i) = a(K_1) = 1$, $a(P_2 \setminus e) = a(\overline{K_2}) = 1$, $P_{P_2}(x) = x(x - 1)$, $t(P_2) = (-1)^{2-1} P'_{P_2}(0) = 1$, and $g_E = t(P_2) - a(P_2) = -1$. The induced families are $\cC_{P_2} = \{\{a\}, \{b\}, \{a, b\}\}$ ($c = 3$) and $\cB_{P_2} = \varnothing$ ($b = 0$), giving $|\cS| = 1 + 3(3) + 0 = 10$. All $10$ supports and exponents from Table~\ref{ch08:tab:tf_table} are:
\begin{itemize}
  \item $4$ terminal edges $\{0a\}, \{0b\}, \{1a\}, \{1b\}$: each $g = a(P_2) - a(K_1) = 1$;
  \item $1$ internal edge $\{ab\}$: $g = a(\overline{K_2}) = 1$;
  \item $2$ sets $E_{\{a\}}, E_{\{b\}}$: each $g = t(K_1)\,a(K_1) = 1$;
  \item $2$ sets $A_{0,\{a,b\}}, A_{1,\{a,b\}}$: each $g = -t(P_2)\,a(\varnothing) = -1$;
  \item $1$ full set $E$: $g_E = -1$.
\end{itemize}
For $k = 1$, $\cT_1$ consists of the $6$ two-element vertex sets forming edges of $K_4$. The submatrix of $D_1$ on the $6$ corresponding two-element columns of $\cW$ is the $6\times 6$ identity matrix, so $\rank D_1 = 6$ and $\lambda_1 = 6 - 1 = 5$. For $k = 2$, every subset of $V(K_4)$ is covered by at most $2$ edges, so $D_2$ has full column rank $|\cW^+| = 11$ and $\lambda_2 = 10 = |\cS|$.
\end{example}

\begin{example}[Six-graph exact certificate table: $P_2, P_3, K_3, C_4, K_4-e, K_4$]\label{ch08:ex:TF_six_graphs}
Tables~\ref{ch08:tab:tf_six} and~\ref{ch08:tab:tf_breakdown} record the exact invariants, disjoint support-class counts, and order-$1$ to order-$4$ jet ranks $\lambda_k = \rank D_k - 1$ (verified independently by exact Gaussian elimination over $\F_{1000003}$ and chromatic-polynomial interpolation) for the six benchmark internal graphs $P_2, P_3, K_3, C_4, K_4 - e$, and $K_4$. In particular, for $K_4$:
\[
  n = 4,\quad |E(H)| = 6,\quad |E(J)| = 15,\quad a(H) = 24,\quad t(H) = 6,\quad g_E = -18,
\]
\[
  c = 15,\quad b = 5,\quad |\cS| = 6 + 3(15) + 5 = 56,\quad \lambda = (14,\ 49,\ 56,\ 56).
\]
In every row, $2n + |E(H)| + (c - 1) + 2(c - n) + b + 1 = |E(H)| + 3c + b = |\cS| = |\cW|$ holds identically, and the complete-graph rows $P_2$ ($v=4$), $K_3$ ($v=5$), and $K_4$ ($v=6$) agree identically with Corollary~\ref{ch08:cor:CJ}: $(5,10,10,10)$, $(9,24,25,25)$, and $(14,49,56,56)$. Note also the non-complete graphs $P_3$ (stabilizing at $k = 2$), $C_4$ (stabilizing at $k = 2$), and $K_4 - e$ (stabilizing at $k = 3$ with $\lambda_2 = 48 < 50$).
\end{example}

\begin{table}[htbp]
\centering
\caption{Six-graph exact certificate table for Theorem~\ref{ch08:thm:TF} (support counts and exact mod-$1{,}000{,}003$ jet ranks $\lambda_1,\dots,\lambda_4$).}
\label{ch08:tab:tf_six}
\small
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}
\toprule
$H$ & $n$ & $|E(H)|$ & $|E(J)|$ & $a(H)$ & $t(H)$ & $g_E$ & $c$ & $b$ & $|\cS|$ & $\lambda_1$ & $\lambda_2$ & $\lambda_3, \lambda_4$ \\
\midrule
$P_2$     & $2$ & $1$ & $6$  & $2$  & $1$ & $-1$  & $3$  & $0$ & $10$ & $5$  & $10$ & $10,\ 10$ \\
$P_3$     & $3$ & $2$ & $9$  & $4$  & $1$ & $-3$  & $6$  & $0$ & $20$ & $8$  & $20$ & $20,\ 20$ \\
$K_3$     & $3$ & $3$ & $10$ & $6$  & $2$ & $-4$  & $7$  & $1$ & $25$ & $9$  & $24$ & $25,\ 25$ \\
$C_4$     & $4$ & $4$ & $13$ & $14$ & $3$ & $-11$ & $13$ & $1$ & $44$ & $12$ & $44$ & $44,\ 44$ \\
$K_4 - e$ & $4$ & $5$ & $14$ & $18$ & $4$ & $-14$ & $14$ & $3$ & $50$ & $13$ & $48$ & $50,\ 50$ \\
$K_4$     & $4$ & $6$ & $15$ & $24$ & $6$ & $-18$ & $15$ & $5$ & $56$ & $14$ & $49$ & $56,\ 56$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Disjoint support-class breakdown of $|\cS| = |E(H)| + 3c + b$ across the six certified graphs.}
\label{ch08:tab:tf_breakdown}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$H$ & $\{ui\}$ ($2n$) & $\{ij\}$ ($|E(H)|$) & $E_R$ ($c-1$) & $A_{u,R}$ ($2(c-n)$) & $L_R$ ($b$) & $E$ ($1$) & Total $|\cS|$ \\
\midrule
$P_2$     & $4$ & $1$ & $2$  & $2$  & $0$ & $1$ & $10$ \\
$P_3$     & $6$ & $2$ & $5$  & $6$  & $0$ & $1$ & $20$ \\
$K_3$     & $6$ & $3$ & $6$  & $8$  & $1$ & $1$ & $25$ \\
$C_4$     & $8$ & $4$ & $12$ & $18$ & $1$ & $1$ & $44$ \\
$K_4 - e$ & $8$ & $5$ & $13$ & $20$ & $3$ & $1$ & $50$ \\
$K_4$     & $8$ & $6$ & $14$ & $22$ & $5$ & $1$ & $56$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Open boundaries of Part~II}
The proved results of Part~II leave four open proof burdens:
\begin{enumerate}
  \item \textbf{Even-cut vanishing-sphere compatibility $\mathrm{(H_{even})}$:} In Theorem~\ref{ch07:thm:subdivided_rank} and Corollary~\ref{ch07:cor:matroid_subsets}, odd-cardinality cuts ($r \ge 3$) are unconditional, whereas even-cardinality cuts ($r \ge 4$) depend on proving compatible common-basepoint transport of $(\Delta_0, \Delta_i, \Delta_j)$ to the Gram matrix $G_*$ across $m_i \ll m_j$ and $m_j \ll m_i$.
  \item \textbf{Non-integer Fuchsian systems and higher-genus bases:} Theorem~\ref{ch06:thm:fuchs_nilpotent} resolves integer-exponent Fuchsian systems on $\mathbb{P}^1_t\setminus S$ using only unipotency $\Spec(M_p) = \{1\}$ (recalling the resonant counterexample~\eqref{ch06:eq:resonant_ode}). Extending purely rational $\cB$-elimination to non-integer rational exponents or higher-genus base curves remains open.
  \item \textbf{Unsubdivided Hypothesis~T and non-Pick decoration ratios:} General unsubdivided tensor-table proofs beyond $K_{3,n}$ (Proposition~\ref{ch07:prop:hyp_T}), general non-Pick asymmetric decoration ratios in Chapter~\ref{ch:numerator_kernels}, and overlapping minimal-subtraction contextual interfaces remain open.
  \item \textbf{Pointwise arithmetic of period determinants:} Theorem~\ref{ch08:thm:TF} and Proposition~\ref{ch08:prop:TF_AG_transfer} are proved \emph{unconditionally over the function field $\C(s)$}. Upgrading the functional jet ranks $\lambda_k$ to pointwise algebraic independence statements at fixed rational exponents $s_e = m_e/P$ lies outside Part~II and is treated conditionally in Part~IV.
\end{enumerate}

\part{Period Geometry, MPL Criteria, Monodromy, and Parametric Tables}
\chapter{Graph Matroids, Landau Singularities, Periods, and Monodromy}\label{ch:geom_sing}

Having established the parametric representations, convergence criteria, the
Monodromy Obstruction Lemma, and the Contextual Equivalence Theorem in
Chapter~\ref{ch:foundations}, we now develop the geometric and algebraic
architecture of Feynman integrals: graphic and cographic matroids, two-terminal
blocks and bonds, Landau singularities and physical-sheet holomorphy, Feynman
periods and their polar-minor recursion (\textsc{PMi1}, \textsc{PCo1},
\textsc{PEx1}, \textsc{PC1}), differential Galois theory, minimal total genus
(\textsc{VG1}--\textsc{VG2}), parabolic banana monodromy (\textsc{MA1}--\textsc{MA2},
\textsc{BV1}--\textsc{BV2}, \textsc{OH1}--\textsc{OH2}, \textsc{BC1}--\textsc{BC2}),
double-cycle algebras (\textsc{CX}, \textsc{CLN1}--\textsc{CLN3}),
Wick-monomial dimensional shifts (\textsc{WKM}), and the K3 period hierarchy.
We conclude by comparing purely combinatorial criteria with context-carrying
physical interfaces, using Christopher~D.~Long's Hexagon
preprint~\cite{Long2026HeppCounterexample} (\texttt{hexagon:2612.01992v1},
distinct from arXiv) as an external benchmark.

\section{Graphic and Cographic Matroids, Blocks, and Bonds}\label{ch02:sec_matroids}

The Symanzik polynomial $\cU_G$ and the convergence inequalities
\eqref{ch01:eq_conv} depend on a Feynman graph $G = (V, E)$ solely through its
cycle matroid.

\begin{definition}[Graphic matroid, cographic matroid, flats, and two-terminal blocks]\label{ch02:def_matroids}
Let $G = (V, E)$ be a finite multigraph with $c(G)$ connected components and
loop rank $h(G) = |E| - |V| + c(G)$.
\begin{enumerate}
  \item The \emph{graphic (cycle) matroid} $M_G$ on ground set $E$ has bases
  equal to the maximal spanning forests of $G$, circuits equal to the edge sets
  of simple cycles, and rank function $r(S) = |S| - \ell(S)$ (where
  $\ell(S) = h(G|S)$). A subset $F \subseteq E$ is a \emph{flat} of $M_G$ if
  adding any edge $e \notin F$ strictly increases $r(F)$; equivalently, no
  edge outside $F$ has both endpoints in the same connected component of $G|F$.
  \item The \emph{cographic (bond) matroid} $M_G^* = M(G)^*$ on $E$ is the
  dual matroid: its bases are the complements of maximal spanning forests
  (chords), its circuits are the minimal edge cuts (bonds) of $G$, and its
  rank function satisfies the duality identity
  \begin{equation}\label{ch02:eq_matroid_dual}
    r^*(S) = |S| - r(E) + r(E \setminus S) = h(G) - h(G - S).
  \end{equation}
  In particular, the first Symanzik polynomial
  $\cU_G(\alpha) = \sum_{B^* \in \cB(M_G^*)} \prod_{e \in B^*} \alpha_e$ is the
  basis generating polynomial of $M_G^*$, and the convergent polar structure
  depends only on $(M_G, M_G^*)$.
  \item A \emph{two-terminal block} is a connected multigraph $H$ equipped with
  two distinct terminals $u_H, v_H \in V(H)$. Given $H$, its homogenized
  completion $\widehat{H}$ adjoins a distinguished edge $*$ between $u_H$ and
  $v_H$; the conserving internal flows on $H$ (with arbitrary total flow from
  $u_H$ to $v_H$) identify canonically with the cycle space of $\widehat{H}$,
  dualizing to the cographic matroid $\cM = M(\widehat{H})^*$ with element at
  infinity $*$.
  \item For any graph $G$ with external momentum assignments $p_v$, decompose
  $G$ into its circle-matroid blocks and form the \emph{block--cut tree} whose
  vertices are blocks and cut vertices. Merge attached external momenta into
  each cut vertex and iteratively prune unmarked leaves (blocks with zero net
  external flow on all cut attachments except possibly one). The surviving
  blocks are called \emph{active}; all pruned blocks are \emph{inactive}
  (vacuum).
\end{enumerate}
\end{definition}

Matsubara-Heo and Telen~\cite{MatsubaraHeoTelen2026} introduced the
\emph{principal matroid determinant} (a resultant polynomial), and Briand,
Kayser, and Weigert~\cite{BriandKayserWeigert2026} proved a connected-flat
factorization formula for it. Those objects are distinct from the
Gamma-product period determinants studied in Chapter~\ref{ch:geom_class}
(Theorem~\textsc{TF}) and Chapter~\ref{ch:terminal_flats}, though both are
organized by connected flats of the underlying matroid.

\begin{lemma}[Active multi-loop blocks have bonds of size $\ge 3$]\label{ch02:lem_active_bond}
A connected multigraph $G$ possesses a bond $B = \delta(U)$ of size $|B| \ge 3$
carrying nonzero net external momentum ($\sum_{v \in U} p_v \ne 0$) if and
only if $G$ contains an active circle-matroid block of loop rank $h \ge 2$.
\end{lemma}

\begin{proof}
Bridges ($|B| = 1$), single cycles ($|B| = 2$), and self-loops (which never
lie in a bond) contain no bond of size $\ge 3$; inactive blocks have zero net
momentum across every bond contained within them. This proves ``$\Rightarrow$''.

For ``$\Leftarrow$'', suppose $C$ is an active $2$-connected block of loop
rank $h(C) \ge 2$, and assume for contradiction that every bond $B$ of size
$\ge 3$ in $C$ carries zero net local external momentum (where external
momenta are summed at cut vertices of $G$). Because $C$ is $2$-connected,
deleting any single vertex leaves the complement connected; thus every vertex
$v \in V(C)$ of degree $\ge 3$ defines a singleton shore $\{v\}$ whose bond
has size $\deg_C(v) \ge 3$, forcing $p_v = 0$. Since $C$ is $2$-connected and
$h(C) \ge 2$, it has minimum degree $\ge 2$ and contains at least one vertex
$u$ of degree $\ge 3$. Walk along any maximal chain of degree-$2$ vertices
$v_1, \dots, v_k$ starting at $u$, setting $U_j = \{u, v_1, \dots, v_j\}$ for
$0 \le j \le k$. Deleting $U_j$ from $C$ removes $u$ and an initial segment of
a pendant path, leaving the complementary shore $V(C) \setminus U_j$
connected (a chain cannot disconnect the endpoints of a $2$-connected graph),
and the cut size remains constant: $|\delta_C(U_j)| = \deg_C(u) \ge 3$. By
assumption, $\sum_{v \in U_j} p_v = 0$ for every $j$. Subtracting consecutive
steps gives $p_{v_j} = 0$ for all $1 \le j \le k$. Every vertex of $C$ lies
either at degree $\ge 3$ or on such a chain, so $p_v = 0$ for all
$v \in V(C)$, contradicting activity of $C$.
\end{proof}

\section{Landau Singularities and Physical-Sheet Holomorphy}\label{ch02:sec_landau}

The singularities of a Feynman integral as a function of external kinematic
invariants $\mathbf{s}$ and squared masses $\mathbf{a}$ are governed by the
vanishing locus of the second Symanzik polynomial $\cF_G(\alpha; \mathbf{s},
\mathbf{a})$ on the projective parameter space and its boundary strata
\cite{Pham1965,Pham2011,src_LandauConvex,src_WhitneyLandau,HannesdottirEtAl2022}.

\begin{proposition}[Parametric Landau equations and positive-chain holomorphy]\label{ch02:prop_landau_pinch}
Consider a Feynman integral in the projective representation
\eqref{ch01:eq_FG} with Minkowski polynomial
$\cF_G^{\mathrm{Mink}}(\alpha) = \cU_G(\alpha)\sum_{e \in E} a_e \alpha_e - Q_G(\alpha)$.
\begin{enumerate}
  \item \textbf{First-type Landau equations:} A pinch singularity of the
  integration contour occurs at a nonzero parameter point
  $\alpha \in \mathbb{P}^{|E|-1}(\C)$ only if
  \begin{equation}\label{ch02:eq_landau}
    \cF_G^{\mathrm{Mink}}(\alpha) = 0, \qquad
    \text{and for every } e \in E,\quad
    \alpha_e = 0 \;\;\text{or}\;\;
    \frac{\partial \cF_G^{\mathrm{Mink}}}{\partial \alpha_e}(\alpha) = 0.
  \end{equation}
  In momentum space, writing $q_e$ for the internal momenta, the non-boundary
  conditions translate to the on-shell conditions $q_e^2 = m_e^2$ and the
  loop-pinch equations $\sum_{e \in L} \alpha_e q_e = 0$ around every
  fundamental loop $L$ (with all unpinched edges $\alpha_e = 0$ contracted).
  \item \textbf{Second-type Landau singularities:} Singularities can also
  emerge from the boundary at infinity in loop-momentum space, detected
  parametrically when $\cU_G(\alpha) = 0$ and $\cF_G^{\mathrm{Mink}}(\alpha) = 0$
  simultaneously (equivalently $Q_G(\alpha) = 0$ and $\cU_G(\alpha) = 0$).
  \item \textbf{Physical-sheet positivity and pseudo-thresholds:} For a
  two-point graph with strictly positive masses $m_e > 0$ and minimal
  cut-mass threshold
  $s_+ = c_H^2 = (\min_{\delta(U)} \sum_{e \in \delta(U)} m_e)^2$,
  Lemma~\ref{ch01:lem_spectral_rep} implies $\cF_G^{\mathrm{Mink}}(\alpha) > 0$
  everywhere on the closed positive simplex $\overline{\Delta}_E$ for all
  real $s < s_+$. Therefore the physical-sheet integral is single-valued and
  holomorphic on $\C \setminus [s_+, \infty)$ and strictly positive for real
  $s < s_+$. Solutions of \eqref{ch02:eq_landau} with complex or mixed-sign
  parameters $\alpha_e$ (such as the \emph{pseudo-thresholds}
  $s = (\sum_i \epsilon_i m_i)^2$ with mixed signs $\epsilon_i = \pm 1$) do
  \emph{not} lie on the boundary of the Euclidean integration chain; they are
  invisible on the primary sheet and become active only after analytic
  continuation onto secondary sheets around physical thresholds.
\end{enumerate}
\end{proposition}

Thus the \emph{algebraic Landau discriminant} governing the full monodromy
local system across all sheets is generally strictly larger than the
\emph{physical-sheet singularity locus} visible along a positive integration
chain. For example, the $n$-line positive-mass banana has geometric
degeneration locus $\{0\} \cup \{(\sum_i \epsilon_i m_i)^2 : \epsilon_i = \pm 1\}$,
yet the uncut integral is analytic across every pseudo-threshold on the
physical sheet and branches first at the unique normal threshold
$s_+ = (\sum_{i=1}^n m_i)^2$.

\section{Feynman Periods, Polar-Minor Recursion, and Representation Grouping}\label{ch02:sec_periods_pmi}

We now work in general dimension $D \in \Z_{>0}$ with $\lambda = L - \epsilon$
($L = D/2$), permitting arbitrary nonnegative squared masses (including
massless propagators) and special real Euclidean strata where the pattern of
zero masses and zero cut flows is fixed. We consider rational power lines
$w(\epsilon) = w^0 + \epsilon b$ with $w^0 \in \Z_{>0}^E$ (imposing
$w(E) = \lambda h$ for $P_G$). A line is \emph{admissible} if every candidate
polar hyperplane passing through the center ($\epsilon = 0$) has nonzero slope
along $w(\epsilon)$. The physical line $b = 0$ of $U_G$ is always admissible.
A subset $F \subseteq E$ is \emph{feasible} if every edge in $F$ is massless
and every connected component of $G - F$ has zero net external momentum
(equivalently, there exists a conserving routing vanishing on $F$). Scaleless
factors (those containing a feasible full circle-matroid component for $U_G$,
or more than one circle-matroid component for $P_G$) vanish identically and
are discarded. Our residue convention is
$\Res_{\cL}(f) = (\cL f)|_{\cL=0}$.

\begin{table}[ht]
\centering
\caption{Candidate polar hyperplanes meeting the center ($\epsilon = 0$,
$n \in \Z_{\ge 0}$).}\label{ch02:tab_polar_faces}
\begin{tabular}{@{}lllll@{}}
\toprule
Object & Subset & Polar linear form $\cL$ & Projective minor $S$ & Remainder $B$ \\
\midrule
$U$, UV & $\varnothing \ne A \subseteq E$ & $w(A) - \lambda h(A) + n$ & $G|A$ & $G/A$ ($U$) \\
$U$, IR & nonempty feasible $F$ & $\lambda r^*(F) - w(F) + n$ & $G/(E \setminus F)$ & $G - F$ ($U$) \\
$P$, proj. & $\varnothing \ne A \subsetneq E$ & $w(A) - \lambda h(A) + n$ & $G|A$ & $G/A$ ($P$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Circle-matroid connectedness and hyperplane simplicity]\label{ch02:lem_period_connect}
Let $G$ be a non-scaleless graph with $w^0 \in \Z_{>0}^E$ and
$\lambda = L - \epsilon$.
\begin{enumerate}
  \item Every nonzero projective Feynman period $P_G(w, \lambda)$ is
  circle-matroid connected.
  \item Viewing the weights $w_e$ as independent variables (subject to
  $w(E) = \lambda h$ for $P_G$), no two distinct candidate polar hyperplanes in
  Table~\ref{ch02:tab_polar_faces} are proportional; hence every face yields
  at most a simple pole in independent $w$-variables.
  \item By Hepp-sector monotonicity, a nonzero $U_G$ has pole order at most
  $h$ (and at most $\lfloor h/2 \rfloor$ for odd $D$), while a connected
  $P_{H_i}$ with $h_i = h(H_i) \ge 1$ has pole order at most $h_i - 1$ (and
  $P_{H_i} = 0$ for odd $D$ unless $h_i$ is even, in which case the pole order
  is at most $h_i/2 - 1$).
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), suppose $P_G$ decomposes into circle-matroid components
$E_1, \dots, E_r$ ($r \ge 2$). Set $\kappa_j = w(E_j) - \lambda h(E_j)$, so
$\sum_{j=1}^r \kappa_j = 0$. Fix the overall maximum coordinate
$\max_e \alpha_e = 1$ to lie in block $j$; integrating out the relative scales
of the other blocks $i \ne j$ multiplies the common product of block angular
integrals by $\prod_{i \ne j} \kappa_i^{-1}$ (in the convergence region of each
$\kappa_i$ and then by analytic continuation). Since
$\sum_{j=1}^r \prod_{i \ne j} \kappa_i^{-1} = (\sum_{j=1}^r \kappa_j) \prod_{i=1}^r \kappa_i^{-1} = 0$,
the sum over $j$ vanishes identically. (Similarly, a massless bridge in $U_G$
gives $\int_0^1 x^w\,\dd\log x + \int_1^\infty x^w\,\dd\log x = 0$ by analytic
continuation.)

For (2), in $U_G$, a UV form $w(A) - \lambda h(A) + n$ and an IR form
$\lambda r^*(F) - w(F) + n'$ are proportional only if $A = F$, $n = n' = 0$,
and $h(A) = r^*(A)$; this means $A$ is a feasible full circle-matroid
component, already excluded as scaleless. On the hyperplane $w(E) = \lambda h$
of $P_G$, two forms $w(A) - \lambda h(A) + n$ and $w(A') - \lambda h(A') + n'$
can be proportional only if $A' = E \setminus A$ and
$h(A) + h(E \setminus A) = h$, which implies $G$ splits across $A$ and
$E \setminus A$, contradicting circle-matroid connectedness.

For (3), in any Hepp sector $0 < \alpha_{e_1} \le \cdots \le \alpha_{e_m}$,
each ratio coordinate $y_j$ governs the prefix $A_j$ and contributes a factor
$(w(A_j) - \lambda h(A_j) + n)^{-1}$. Since $w^0 \in \Z_{>0}^E$, the values of
$w^0(A_j)$ increase strictly with $j$, so coincident poles occur only across
strictly increasing loop ranks $h(A_j)$. For $U_G$, UV faces require
$h(A) \ge 1$ and IR faces require $r^*(F) \ge 1$ (total rank $\le h$), giving
pole order at most $h$. For connected $P_{H_i}$ with $h_i \ge 1$, every proper
prefix satisfies $1 \le h(A) < h_i$ (if $h(A) = h_i$, every edge in
$E \setminus A$ is a bridge), giving pole order at most $h_i - 1$. When $D$ is
odd, $\lambda = L - \epsilon$ is half-integral at $\epsilon = 0$, so integer
shifts hit $\cL = 0$ only when $h(A)$ or $r^*(F)$ is even; thus the pole
bounds sharpen to $\lfloor h/2 \rfloor$ and $h_i/2 - 1$ (with $P_{H_i} = 0$ at
integer powers when $h_i$ is odd).
\end{proof}

\begin{theorem}[Polar-minor recursion and loop budget, \textsc{PMi1}]\label{ch02:thm_pmi1}
Given $U_G(w^0, \lambda)$ on the physical line $b = 0$ with $w^0 \in \Z_{>0}^E$
and $1 \le s \le h$, the Laurent coefficient $[\epsilon^{-s}] U_G(w^0, \lambda)$
is determined by a finite, purely rational algorithm as a sum of terms
\begin{equation}\label{ch02:eq_pm2}
  [\epsilon^0]\,C(a, p, \epsilon)\,U_H(w_0, \lambda_0)
  \prod_{i=1}^{s} P_{H_i}(w_i, \lambda_i),
\end{equation}
with the following properties:
\begin{enumerate}
  \item Propagator powers only increase by nonnegative integers, and
  dimensions shift only by nonnegative even integers: $\lambda_j = L_j - \epsilon$
  with $L_j - L \in \Z_{\ge 0}$. Each $w_j$ equals a positive integer vector
  plus $\epsilon$ times a rational vector. The coefficient $C(a, p, \epsilon)$
  is a polynomial with rational coefficients in the squared masses, external
  scalar products, and $\epsilon$.
  \item The edge sets of $H, H_1, \dots, H_s$ partition $E$ as matroidal
  sub-quotient minors of $G$ ($H$ may be empty). Each $H_i$ is circle-matroid
  connected with $h_i = h(H_i) \ge 1$. Masses on $H$ are preserved; external
  momenta sum upon contraction and remain conserved componentwise upon feasible
  deletion.
  \item Setting $h_0 = h(H)$, the loop ranks obey the exact budgets
  \begin{equation}\label{ch02:eq_pm3}
    h_0 + \sum_{i=1}^{s} h_i = h, \qquad
    h_0 + \sum_{i=1}^{s} (h_i - 1) = h - s.
  \end{equation}
  In particular, $h_0 \le h - s$ and $h_i \le h - s + 1$ for all $i$. All
  kinematic dependence enters solely through $C$ and $U_H$. Each factor is
  needed only up to increment $h - s$ above its worst possible pole ($-h_0$
  for $U_H$, $1 - h_i$ for $P_{H_i}$), and $C$ is needed only to degree
  $h - s$ in $\epsilon$.
  \item If $D$ is odd and $w^0 \in \Z_{>0}^E$, every $h_i$ is a positive even
  integer. Hence $[\epsilon^{-s}] U_G = 0$ for $s > \lfloor h/2 \rfloor$, and
  for $s \le \lfloor h/2 \rfloor$ we have $h_0 \le h - 2s$, requiring
  increments only up to $\lfloor h/2 \rfloor - s$ above the odd-dimensional
  worst poles.
  \item Any sparse momentum-polynomial numerator may be reduced beforehand via
  standard parametric differentiation (shifting powers upward and multiplying
  by Pochhammer ratios), preserving \eqref{ch02:eq_pm2}--\eqref{ch02:eq_pm3}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Exact residue polynomial via minor factorization.}
Fix a row of Table~\ref{ch02:tab_polar_faces}, and let $d = h(S)$ be the loop
rank of $S$ (so $d = h(A)$ in the UV/$P$ cases and $d = r^*(F)$ in the IR
case). Scale the parameters of $S$ by $t_e = \rho x_e$ (UV/$P$) or
$t_e = x_e/\rho$ (IR), keeping $y$ fixed on $B$. Set $\cF_G^{\mathrm{kin}} = \cU_G A_G$
(with $\cF_G^{\mathrm{kin}} = 0$ for $P_G$), and define $R(\rho), T(\rho)$ by
dividing $(\cU_G, \cF_G^{\mathrm{kin}} + \cU_G \sum a_e t_e)$ by $\rho^d$
(UV/$P$) or multiplying by $\rho^d$ (IR). Both are polynomials in $(\rho, x, y)$
satisfying
\begin{equation}\label{ch02:eq_pm4}
  R_0 = \cU_S(x)\,\cU_B(y), \qquad
  T_0 / R_0 = A_B(y) + \sum_{e \in B} a_e y_e \quad (0 \text{ for } P).
\end{equation}
Indeed, spanning-forest complements taking the fewest edges in $A$ (or most
edges in $F$) factor exactly as $\cU_S(x)\cU_B(y)$; for the minimal energy,
in the UV limit every conserving flow on $B = G/A$ extends to $A$-components
with negligible energy $\rho$, while in the IR limit every flow avoiding $F$
has bounded energy and the optimal flow vanishes on $F$ as $\rho \to 0$. The
mass term behaves analogously because edges in $F$ are massless.

Set $\Delta = TR_0 - T_0 R$, which vanishes at $\rho = 0$. The coefficient of
$\rho^n$ in $R^{-\lambda}\exp(-T/R + T_0/R_0)$ is the finite polynomial ratio
\begin{equation}\label{ch02:eq_pm5}
  \cB_n
  = \sum_{k+l \le n} \frac{(-1)^{k+l}(\lambda + k)_l}{k!\,l!}
    \frac{[\rho^n]\bigl\{\Delta^k (R - R_0)^l\bigr\}}{R_0^{\lambda + 2k + l}}
\end{equation}
(taking only $k = 0$ for $P_G$). Expand $\cB_n = \sum c\,x^\beta y^\eta / R_0^{\lambda + j}$
with $j = 2k + l$. Integrating out the normal coordinate $\rho$ in each sector
where $A$ (resp.\ $F$) is a prefix at the small (resp.\ large) end yields
$\int_0^{g(y)} \rho^{\cL - 1}\,\dd\rho = g(y)^{\cL}/\cL$, so taking
$\Res_{\cL}$ sets $g(y)^{\cL} = 1$ and decouples the remaining ordered sectors
into the full domains of $S$ and $B$:
\begin{equation}\label{ch02:eq_pm6}
  \Res_{\cL}
  = \sum c \prod_{e \in S}(w_e)_{\beta_e}\prod_{e \in B}(w_e)_{\eta_e}\,
    P_S(w_S + \beta, \lambda + j)\,V_B(w_B + \eta, \lambda + j),
\end{equation}
where $V_B$ is $U_B$ or $P_B$, the Pochhammer symbols arise from the Gamma
normalization $\Gamma(w_e + \beta_e)/\Gamma(w_e) = (w_e)_{\beta_e}$, and
$e^{\gamma_E h\epsilon}$ matches by additivity of loop rank. Checking
homogeneity: in the UV/$P$ case $|\beta| = dj + n$, while in the IR case
$|\beta| = dj - n$; in both cases $w(S) + |\beta| = (\lambda + j)d$
identically on $\cL = 0$, and for $P_G$ the sum constraint on $B$ holds
identically as well. (For rigor under divergence, fix one ordering in ratio
coordinates, take the Taylor coefficient in the normal ratio while choosing
$\operatorname{Re} w$ large on all remaining independent ratio variables so
the remainder is uniformly bounded, then analytically continue and sum over
all orderings.)

\emph{Step 2: Separating coincident hyperplanes by a one-dimensional contour.}
Suppose the current term is a polynomial $C(\epsilon)$ times a product $F$ of
one $U$-factor and several $P$-factors along already admissible lines
$w = w^0 + \epsilon b$. Let $\{\cL_i\}$ be all candidate polar hyperplanes
passing through $\epsilon = 0$. Pick a rational direction $v$ (satisfying
$\sum_{e \in P_k} v_e = 0$ on each $P$-factor) and introduce an auxiliary
complex parameter $z$:
\[
  w = w^0 + \epsilon b + z v, \qquad
  \cL_i = d_i \epsilon + c_i z, \qquad d_i \ne 0.
\]
By Lemma~\ref{ch02:lem_period_connect}(2), distinct $\cL_i$ have
non-proportional $w$-linear parts, so a generic rational $v$ ensures that
every $c_i \ne 0$ and all roots $z_i = -d_i \epsilon / c_i$ are pairwise
distinct for small $\epsilon \ne 0$. Fix a small circle $|z| = r$ enclosing all
$z_i$ for sufficiently small $\epsilon$ and avoiding all other poles. Then
$(2\pi i)^{-1} \oint_{|z|=r} F(\epsilon, z)\,\dd z / z$ is holomorphic at
$\epsilon = 0$. Evaluating residues at $z = 0$ and $z = z_i$ yields
\begin{equation}\label{ch02:eq_pm7}
  F(\epsilon, 0)
  \equiv \sum_i \frac{1}{d_i \epsilon}\bigl[\Res_{\cL_i} F\bigr]_{z=z_i}
  \pmod{\cO_{\epsilon=0}},
\end{equation}
where the plus sign follows from $c_i z_i = -d_i \epsilon$. By
\eqref{ch02:eq_pm6}, each nonzero residue term introduces precisely one new
connected projective factor $P_S$ while preserving the total loop rank sum and
turning the remaining pole target from $-s$ to $-(s-1)$. Along $z = z_i$, the
induced slope vector is $b' = b - (d_i/c_i)v$. For fixed $i$, as $v$ varies,
$b'$ sweeps out all slopes satisfying the existing sum constraints together
with $\cL_i = 0$ (take $v = b - b'$, giving $c_i = d_i$). Thus admissibility
of every induced sub-line avoids only finitely many proper linear subspaces of
rational directions $v$, so a valid rational $v$ exists and is found by finite
enumeration.

\emph{Step 3: Recursion.}
Starting with the physical line $b = 0$ (where $d_i = \pm h(A) \ne 0$ or
$\pm r^*(F) \ne 0$) and target pole order $-s$, iterate \eqref{ch02:eq_pm7}
exactly $s$ times (fixing $C(\epsilon)$ during each contour move).
Holomorphic remainders never affect the required negative Laurent powers. At
depth $s$, the target is $[\epsilon^0]$, each term has the form
\eqref{ch02:eq_pm2} with $s$ connected projective factors, and the pole-order
bounds of Lemma~\ref{ch02:lem_period_connect}(3) give \eqref{ch02:eq_pm3} and
the required increment depths (together with the even-loop sharpening for odd
$D$).
\end{proof}

\begin{remark}[Inadmissible-line boundary failure in \textsc{PMi1}]\label{ch02:rem_pmi1_ce}
In Theorem~\ref{ch02:thm_pmi1}, the contour-separation formula
\eqref{ch02:eq_pm7} requires $d_i \ne 0$ for every polar hyperplane
$\cL_i = d_i \epsilon + c_i z$ meeting $\epsilon = 0$. On a one-loop bubble in
$D = 4 - 2\epsilon$ ($\lambda = 2 - \epsilon$), the line
$w_1 = w_2 = 1 + \epsilon$ keeps the UV face $\cL = w_1 + w_2 - \lambda = 3\epsilon$
admissible, whereas setting $w_1 = w_2 = 1 - \epsilon/2$ gives $\cL = 0$
identically along the line, placing the integral inside a polar hyperplane
where $1/(d_i\epsilon)$ diverges and the Laurent expansion in $\epsilon$ does
not exist.
\end{remark}

Let $K$ be the rational function field generated by the squared masses $a_e$,
external scalar products $p_u \cdot p_v$, and any explicit numerator
coefficients; if a numerator explicitly contains a coordinate, adjoin that
coordinate to $K$. Scaleless blocks are discarded as in \textsf{PMi} \S2.

\begin{theorem}[Rationality and $\mathrm{MPL}$ structure of the top two poles, \textsc{PCo1}]\label{ch02:thm_pco1}
Let $h \ge 1$, $w^0 \in \Z_{>0}^E$, and allow special real Euclidean strata
(fixed zero masses and zero cut flows) as well as sparse momentum numerators.
\begin{enumerate}
  \item For even $D$, $[\epsilon^{-h}] U_G \in K$, computable by a purely
  rational finite algorithm that also decides whether the term vanishes. For
  rational masses, real rational external flows, and rational numerator its
  value is rational; on general kinematics strata the same rational operations
  apply once the corresponding algebraic equations are given. When masses and
  external flows are independent generic variables, the only physical
  denominators are $d_e = a_e + |\sum_{v \in S_e} p_v|^2$, where $S_e$ is one
  side of the tree edge $e$ and contraction merges original vertex sets; each
  is a squared mass plus a real partial-flow sum squared, with no mass
  differences, and $d_e=0$ makes the block scaleless.
  \item For even $D$, $[\epsilon^{1-h}] U_G$ lies in the $K$-linear span of
  $1$, logarithms $\log d_e$ of positive forest denominators, and Laurent
  finite parts of at most one-loop \emph{physical-direction} uncut integrals.
  Only graph minors and integer powers of even-dimensional shifts are needed.
  As a kinematic function it lies in ordinary multiple polylogarithms of
  algebraic arguments, including branches allowing complex constants; no
  assertion is made that all fixed values at this layer are multiple zeta
  values. The pole order may drop because of specific structure, and the
  highest possible pole is not the first nonzero term of every graph; for
  $h=1$ item~2 is the finite part itself. No December 2026 preprint is used.
  \item For odd $D$ and $h = 2s$, $[\epsilon^{-s}] U_G \in \pi^s K$
  (rationally computable). For odd $D$ and $h = 2s + 1$,
  $[\epsilon^{-s}] U_G$ lies in $\pi^s$ times the $K$-linear span of one-loop
  physical-direction finite parts (hence, as a kinematic function, in
  ordinary multiple polylogarithms). No higher poles exist in odd $D$.
  \item Restoring an overall scale $\mu^{2h\epsilon}$ adds
  $2h(\log\mu)[\epsilon^{-h}] U_G$ to item~2 and leaves the other leading
  possible poles unchanged.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Low-loop projective and acyclic factors.}
A connected one-loop projective graph $P_1$ is a single cycle with
$\cU = \sum t_e$. Dirichlet integration on the simplex gives
\begin{equation}\label{ch02:eq_po1}
  P_1(w, \lambda) = \frac{e^{\gamma_E \epsilon}}{\Gamma(\lambda)},
\end{equation}
which for even $D$ expands by the Gamma recurrence as
$\frac{1}{(L-1)!}\bigl(1 + H_{L-1}\epsilon + O(\epsilon^2)\bigr)$ (where
$H_{L-1}$ is the harmonic number). An acyclic uncut integral $U_0$ is a
product of forest propagators:
\begin{equation}\label{ch02:eq_po2}
  U_0(w) = \prod_{e \in E} d_e^{-w_e},
  \qquad d_e = a_e + \left|\sum_{v \in S_e} p_v\right|^2,
\end{equation}
where $S_e$ is one side of a tree edge $e$ and contraction merges original
vertex sets (vanishing as scaleless if any $d_e = 0$); its $O(\epsilon)$ term
multiplies by $-\sum_e b_e \log d_e$.

A connected two-loop projective graph $P_2$ has no bridges, self-loops, or cut
vertices. Suppressing degree-$2$ vertices yields a graph with
$\sum_v (\deg v - 2) = 2$ and no degree-$4$ vertex, hence a two-vertex,
three-edge theta graph. Let $W_1, W_2, W_3$ be the summed edge weights on its
three paths, satisfying $\sum_{i=1}^3 W_i = 2\lambda$. Summing parameters
inside each path gives $\cU = x_1 x_2 + x_1 x_3 + x_2 x_3$; inverting
$x_i = 1/y_i$ (preserving $\dd\log$) and applying Dirichlet integration twice
(extending analytically from the convergence cone) yields
\begin{equation}\label{ch02:eq_po3}
  P_2(w, \lambda) = e^{2\gamma_E \epsilon}\,
    \frac{\prod_{i=1}^3 \Gamma(\lambda - W_i)}{\Gamma(\lambda)\prod_{i=1}^3 \Gamma(W_i)}.
\end{equation}
For even $D$, at most one $\lambda - W_i$ is a nonpositive integer at
$\epsilon = 0$. For every integer $m$, the digamma term in
$\Gamma(m + c\epsilon)$ carries $\gamma_E \epsilon$-coefficient $-c$. Hence
the total $\gamma_E \epsilon$-coefficient in \eqref{ch02:eq_po3} is
\[
  2 - \sum_{i=1}^3(\lambda' - W_i') + \lambda' + \sum_{i=1}^3 W_i'
  = 2 - 2\lambda' + 2\sum_{i=1}^3 W_i'
  = 2 - 2(-1) + 2(-2) = 0,
\]
since $\lambda' = -1$ and $W_1 + W_2 + W_3 = 2\lambda$ gives
$\sum_{i=1}^3 W_i' = -2$. Thus both the residue and constant term of $P_2$ are
strictly rational. For odd $D$, the numerator Gammas $\Gamma(\lambda-W_i)$
are regular at half-integers (possibly negative half-integers), while
$\Gamma(\lambda)$ is the unique half-integral denominator Gamma and the
$\Gamma(W_i)$ are integral, so $P_2(0) \in \pi\Q$.

Applying \eqref{ch02:eq_pm3}: for even $D, s = h$, only $h$ copies of $P_1$
and one $U_0$ appear, and only constant terms are needed, proving item~1. For
even $D, s = h - 1$ ($h > 1$), only two partitions occur: one $P_2$ with
$(h - 2)$ copies of $P_1$ and one $U_0$ (using at most linear terms, yielding
$K$ and $K\log d_e$), or one complete one-loop integral $U_1$ with $(h - 1)$
copies of $P_1$; for $h=1$ one considers the original one-loop graph directly.
For odd $D$, both leading layers involve only copies of $P_2$ times $U_0$
($h = 2s$) or $U_1$ ($h = 2s + 1$) at leading order, and only constant terms
are needed, yielding item~3.

\emph{Step 2: Returning auxiliary lines to the physical one-loop direction.}
For a one-loop uncut integral $U_1$, every candidate polar face through the
center is simple and yields at most a simple pole whose residue is a rational
function $P_1 \cdot U_0$ (in each sector Taylor expansion at most one linear
denominator through the center appears); the residue is regular or identically
zero on the positive center. Letting $R_i$ be the analytic extension of
\eqref{ch02:eq_pm6} off $\cL_i = 0$ (or of the extended $P_1U_0$ expression),
the difference $U_1 - \sum_i R_i/\cL_i$ is holomorphic near the center after
clearing denominators factor by factor. Thus for any admissible line
$w = w^0 + \epsilon b$, its pole is $\sum_i R_i(0)/d_i$ and the difference between its finite part and the
physical-line ($b = 0$) finite part is a sum of first derivatives of $R_i$
divided by rational slopes---lying in the $K$-span of $1$ and $\log d_e$.
The auxiliary rational slopes of \textsf{PMi} need not be function generators
of item~2. (In odd $D$, no polar faces meet the center.)

\emph{Step 3: One-loop finite parts with massless edges and half-integer indices.}
Factor out bridges via \eqref{ch02:eq_po2}, align loop momenta as $k + c_i$,
and merge identical $(c_i, a_i)$ pairs by adding powers (a single remaining
massless propagator is scaleless and vanishes). If there is only one
positive-mass propagator, the Gamma formula holds directly. Otherwise putting
$F(x) = \sum_i a_i x_i + \sum_{i<j}|c_i - c_j|^2 x_i x_j$ and
$B = \sum_i w_i^0 - L$, the physical-line integral is
\begin{equation}\label{ch02:eq_po4}
  \frac{e^{\gamma_E \epsilon}\Gamma(B + \epsilon)}{\prod_i \Gamma(w_i^0)}
  \int_\Delta \prod_i x_i^{w_i^0 - 1}\,F(x)^{-B - \epsilon}\,\dd x
\end{equation}
(first in the convergence domain of independent powers and then by
continuation). On the closed simplex $\Delta$, $F(x)$ can vanish only at
individual massless vertices $x_i = 1$. Near such a vertex, set
$x_i = 1 - r$ and $x_j = r y_j$ ($j \ne i$, $\sum y_j = 1$), giving
$F = r(\ell_i(y) + r Q_i(y))$ where
$\ell_i(y) = \sum_{j \ne i}(a_j + |c_j - c_i|^2)y_j$ is strictly bounded below
by a positive constant on $\Delta$.

If $B \le 0$ is an integer, the Gamma factor has a pole and the finite part
reduces to polynomial integrals and integrals of $F^{-B}\log F$ against
polynomials. Regularizing $F$ as $F + \delta$ and letting $\delta \downarrow 0$
reduces to strictly positive quadrics, which lie in $\cM_{\C}$ by orthogonal
hyperbolic simplex recursion (and stable-collision expansions at algebraic
degenerations). If $B > 0$ is an integer, the Gamma factor is regular; excise
small corners $r < \delta$ around each massless vertex and triangulate the
remaining polytope, where at $\epsilon = 0$ the bulk reduces to strictly
positive quadrics. If $B = m + 1/2$ ($m \in \Z_{\ge 0}$), apply
\[
  F^{-m-1/2} = \frac{2\Gamma(m + 1)}{\sqrt{\pi}\Gamma(m + 1/2)}
    \int_0^\infty (F + u^2)^{-m-1}\,\dd u
\]
on a finite cutoff $u \le U$ (triangulating the prism) and let $U \to \infty$,
preserving $\cM_{\C}$ up to $\pi^{-1/2}$.

After excision the corner finite sum has a Puiseux-logarithmic expansion as
$\delta\to0^+$, and its constant term remains in $\cM_{\C}$ by stable
collision of the algebraic degeneration; the difference between analytic
regularization and the cutoff constant is accounted for below. On each
excised corner $r < \delta$, Taylor-expand the smooth angular factor so the
remainder has strictly positive radial exponent. Each term integrates
to $B_n(\epsilon)\delta^{L - w_i^0 + n - \epsilon}/(L - w_i^0 + n - \epsilon)$,
where the regular outer Gamma factor may be included in $B_n$.
Terms with $L - w_i^0 + n \ne 0$ contribute no $\delta^0(\log\delta)^0$
constant; terms with $L - w_i^0 + n = 0$ (possible only in even $D$)
contribute $-B_n'(0)$. The angular function and its first derivative involve
only polynomials times integer powers of strictly positive affine forms, one
logarithm, and Gamma derivatives; an affine negative power times a logarithm
integrates variable by variable (an affine change reduces it to
$v^j(\log v)^k$ with $j=-1$ allowed, raising the logarithm power), while
independent variables are integrated as polynomials. All remaining facets
have strictly positive affine forms and higher remainders vanish after taking
the finite part. This argument neither assumes convergence of the original
graph in its original dimension nor that the dlog along an arbitrary algebraic
curve is ordinary MPL. Item~4 follows by expanding
$\mu^{2h\epsilon} = 1 + 2h(\log\mu)\epsilon + O(\epsilon^2)$.
\end{proof}

At fixed values, the unconditional content of item~(2) is the explicit
$\C$-linear span of physical one-loop finite parts and logarithms of tree
denominators. The ordinary-MPL conclusion is a function-germ statement and
does not, after specializing to arbitrary complex constants, imply numerical
independence over $\Qbar$. For deeper layers, \textsf{PEx}
(Theorem~\ref{ch02:thm_pex1}) preserves arbitrary two-loop complete graphs, so
this MPL upper bound cannot be extended arbitrarily downward.

\emph{Independent rational verification.} The program \texttt{polar\_minors.py}
enumerates complement trees and two-forests recursively, retaining $R=\Psi$
and $T=\Psi A$; the minimum and maximum degrees of $R$ on any set are $h(A)$
and $r^*(A)$, while the maximum degree of $T$ is at most the corresponding
$R$-degree, equivalently feasibility of $F$. When $T\equiv0$ its degree is
$-\infty$. All terms are exact rational; in odd dimension with even loop
number one first divides out $\pi^{h/2}$; the reference implementation has a
500-candidate cap per layer and raises an explicit error on reaching it rather
than inferring zero from failure. As an independent check, for the
zero-external-flow banana with one massive edge (mass $a$, power $\nu$) and $h$
massless edges of powers $\alpha_i$, with $A=\sum_i\alpha_i$ and
$\lambda=D/2-\epsilon$, the closed formula after removing Euler factors is
\[
  a^{h\lambda-A-\nu}\,
  \frac{\Gamma(A-(h-1)\lambda)\Gamma(A+\nu-h\lambda)}
       {\Gamma(\lambda)\Gamma(\nu)}
  \prod_i\frac{\Gamma(\lambda-\alpha_i)}{\Gamma(\alpha_i)},
\]
obtained by convolving massless powers via
$(k^2)^{\lambda-u-v}\Gamma(\lambda-u)\Gamma(\lambda-v)\Gamma(u+v-\lambda)/
(\Gamma(u)\Gamma(v)\Gamma(2\lambda-u-v))$ and radial Beta integration. The
checks include the external-independent two-loop three-edge overlapping pole
$-\sum_i a_i/2$, bridge products, tetrahedron third-order zero, and the three
massless chords of \textsf{PEx}.

To prove that the loop budget $h - s$ in Theorem~\ref{ch02:thm_pmi1} is exact
across unbounded loop order and treewidth, let $D = 2q$ be even, and let $H$
be a connected base graph with positive masses, positive propagator powers
satisfying $\nu(A) > q h_H(A)$ for all $\varnothing \ne A \subseteq E_H$, and
real Euclidean external flows prescribed at the vertices. Choose arbitrarily
many labelled operations of two types:
\begin{itemize}
  \item \emph{Infrared operation:} add a massless edge of power $q$ between two
  distinct vertices of $H$ (parallel edges allowed; a simple graph may be
  completed to a clique), with constant $c_i = -1/\Gamma(q)$.
  \item \emph{Ultraviolet operation:} expand a vertex of $H$ (distinct vertices
  for distinct operations) into a connected graph $C_i$ with arbitrary
  positive internal masses, positive powers satisfying $\nu_i(C_i) = q h_i$
  ($h_i > 0$) and $\nu_i(A) > q h_i(A)$ for all
  $\varnothing \ne A \subsetneq C_i$, with constant
  $c_i = \cP_{C_i, \nu_i}/h_i$, where $\cP$ is normalized by
  $\prod_e 1/\Gamma(\nu_e)$. External endpoints and the external injection
  carried at the vertex are fixed and distributed arbitrarily on $C_i$;
  contracting restores the original data. Added IR edges may attach at
  expanded-block vertices; a block carrying a new external leg is allowed only
  when the contracted total matches.
\end{itemize}
Both local input and the whole graph use the per-loop measure
$\pi^{-D/2+\epsilon}$ and the \textsf{PM1} normalization with no extra scale.
Multiplying every loop uniformly by a scale leaves the result unchanged, since
each contracted block contributes an analytic factor with constant term $1$.
Any finite linear combination of subset numerator tables satisfying the
hypotheses may be treated together. For any subset $S$ of the operations, let
$G_S$ keep the operations in $S$ (deleting other IR edges and contracting
other UV blocks), with $G_\varnothing = H$, and define
\begin{equation}\label{ch02:eq_px2}
  F_S(\epsilon) = \epsilon^{|S|}\left(\prod_{i \in S} c_i\right)^{-1} U_{G_S}(\nu, q - \epsilon).
\end{equation}
These scalar uncut identities remain valid after simultaneously raising
base-graph powers.

\begin{theorem}[Boolean inclusion-exclusion identity, \textsc{PEx1}]\label{ch02:thm_pex1}
Each $F_S(\epsilon)$ is holomorphic at $\epsilon = 0$ with
$F_S(0) = U_\varnothing(0) > 0$ (so the actual pole order of $U_{G_S}$ is
exactly $|S|$). Moreover, for every subset $T$,
\begin{equation}\label{ch02:eq_px3}
  H_T(\epsilon) := \sum_{V \subseteq T} (-1)^{|T| - |V|} F_V(\epsilon) \in \epsilon^{|T|}\R\{\epsilon\}.
\end{equation}
Equivalently, for every $0 \le k < |S|$, the $k$-th Taylor coefficient obeys
\begin{equation}\label{ch02:eq_px4}
  [\epsilon^k] F_S
  = \sum_{\substack{V \subseteq S \\ |V| \le k}}
    (-1)^{k - |V|}\binom{|S| - |V| - 1}{k - |V|}\,[\epsilon^k] F_V.
\end{equation}
\end{theorem}

The coefficients in \eqref{ch02:eq_px3} are finite differences of the Boolean
function $S\mapsto[\epsilon^k]F_S$; the $k$-th normalized coefficient is a
unique multilinear polynomial in the operation indicators of degree at most
$k$. For $n$ operations, the coefficients of all $\sum_{j\le k}\binom nj$
graphs with at most $k$ operations reconstruct those of all $2^n$ graphs at
layer $k$ and earlier layers, provided the small graphs' positive-order
coefficients are retained. In particular,
\[
  [\epsilon]F_S = \sum_{i\in S}[\epsilon]F_{\{i\}} - (|S|-1)[\epsilon]F_\varnothing.
\]
The right side of \eqref{ch02:eq_px4} uses original coefficients of order
$k-|V|$; polar parts alone do not automatically determine finite parts.

\begin{proof}
Decompose any edge set $A \subseteq E(G_S)$ into its base part $A_0$, IR edges
$R$, and UV-block parts $A_i$. Projecting cycles to the UV-contracted graph
has kernel the internal block cycles, so
$h(A) \le h_H(A_0) + |R| + \sum h(A_i)$. Whenever $A_0 \ne \varnothing$,
the UV power excess is strictly positive. If $A_0 = \varnothing$ and
$R \ne \varnothing$, the contracted IR edges have no self-loops so
$h(R) < |R|$, again strictly positive. Equality occurs only on disjoint unions
of complete UV blocks. Any feasible IR set $F$ consists solely of IR edges and
leaves the graph connected upon deletion, so $r^*(F) = |F|$. Thus all
candidate faces have $n = 0$.

Introduce independent power shifts $z_i$: choose one edge inside each UV block
and increase its power by $z_i$, and increase each IR edge power by $z_i$.
Check \eqref{ch02:eq_pm6} first in the independent power variables. A union of
multiple UV blocks is a direct sum of cycle matroids, so its projective factor
vanishes identically ($P=0$); multiple IR edges contract to a bouquet of
self-loops, again with $P=0$. Hence these apparent denominators divide out in
the multivariate meromorphic germ, and the only surviving polar hyperplanes are
the simple poles $\cL_i = h_i \epsilon + z_i$ (UV) and
$\cL_i = -\epsilon - z_i$ (IR); in the selected $z$-subspace,
$(\cL_i,\epsilon)$ remain independent coordinates. The proof uses the
independent variables $(\epsilon,z)$ and does not replace multivariate
divisibility by a one-variable residue vanishing at a point.

On each such face, \eqref{ch02:eq_pm6} has only the constant Taylor term and
yields $b_i(\epsilon)\,U_{G_{S-i}}$, where
$b_i(\epsilon) = e^{\gamma_E\epsilon}/\Gamma(q - \epsilon)$ (IR), or the
shifted projective period of $C_i$ with one chosen edge power shifted by
$-h_i\epsilon$ (UV). The projective angle integral is holomorphic near zero by
the original strict inequality, and $b_i(0)=\cP_{C_i,\nu_i}$; these factors
involve no other operation and no other kinematics. Both are holomorphic near
$\epsilon = 0$ and satisfy
$b_i(0)/(\partial_\epsilon \cL_i|_{z=0}) = c_i$.

Put $E_i = b_i/\cL_i$ and define
$R_T = \sum_{V \subseteq T} (-1)^{|T|-|V|}(\prod_{i \in T \setminus V} E_i) U_V$,
where $U_V$ is the regulated-power integral with unselected $z$'s absent. The
residue on every $\cL_i$ cancels pairwise, and no other polar face exists, so
$R_T$ is holomorphic at $(0, 0)$. Boolean inversion gives
$U_T = \sum_{V \subseteq T} R_V \prod_{i \in T \setminus V} E_i$. Restricting
to $z = 0$ and applying \eqref{ch02:eq_px2} yields
\[
  F_T(\epsilon) = \sum_{V \subseteq T}
    \frac{\epsilon^{|V|} R_V(\epsilon, 0)}{\prod_{i \in V} c_i}
    \prod_{i \in T \setminus V} \frac{b_i(\epsilon)}{b_i(0)}.
\]
Applying the alternating sum \eqref{ch02:eq_px3} replaces each factor
$b_i(\epsilon)/b_i(0)$ by $b_i(\epsilon)/b_i(0) - 1 = O(\epsilon)$, forcing
total vanishing order at least $|T|$ (with constant term
$F_S(0) = R_\varnothing(0) = U_\varnothing(0) > 0$). Finally, writing
$F_S = \sum_{T \subseteq S} H_T$, discarding $|T| > k$, swapping summation,
and evaluating the alternating binomial partial sum yields \eqref{ch02:eq_px4}.
Fixing $k$, the base graph, and a bound on the loop number of each operation
bounds the auxiliary loop number; if block loop numbers are unbounded, only
$k$ operations need appear together, at the cost of their block periods. The
constants $c_i$ may come from known periods, single-block primitive integrals,
or other supplied data; computing a block period is not assumed constant time.
\end{proof}

\begin{corollary}[Sharpness of the $h - s$ budget and failure of $\mathrm{MPL}$ at $\epsilon^{2-h}$]\label{ch02:cor_pco1_sharp}
Using purely IR operations, $h(G_S) = h(H) + |S|$ and
\begin{equation}\label{ch02:eq_px6}
  [\epsilon^{-|S|}] U_{G_S}
  = \frac{(-1)^{|S|}}{\Gamma(q)^{|S|}} I_H^{(2q)}.
\end{equation}
This recovers the complete uncut function of any given convergent $H$ at
distance $h(H)$ from the top possible pole. Attaching arbitrarily many massive
tree branches with zero total injection and unit mass leaves the integral
unchanged; completing the graph with IR edges to a clique preserves
\eqref{ch02:eq_px6} while driving the treewidth arbitrarily high. Alternatively,
putting arbitrarily long massive chains on an ordinary non-bridge edge works:
assigning powers to one denominator does not change the actual function of
$H$, whereas keeping several distinct propagators can change it. Taking $H$ to be a strictly convergent massive three-line banana in
$D = 2$ with nonzero flow (or a $D=4$ lift satisfying the strict inequalities)
places an elliptic non-$\mathrm{MPL}$ function at pole distance $h - s = 2$
(i.e., $\epsilon^{2-h}$), proving that Theorem~\ref{ch02:thm_pco1}(2) cannot be
extended one pole deeper in general. The same transfer applies to arbitrary
loop bananas or non-bananas, preserves algebraic relation ideals and any
verified Hodge lower bound, and does not move the type of one coefficient to
all other orders.

If only UV substitutions are used, no massless edge is introduced; each
primitive substitution may have arbitrarily many loops while counting as one
pole. In four dimensions integer-power wheels and zig-zags supply applicable
blocks; already two parallel unit-power bubbles give $h_i=1$, $c_i=1$ and
reach the \textsf{PM3} residual-loop upper bound. The coefficients are those
of the actual massive scalar graph; the earlier \textsf{PI} momentum numerator
inserted a primitive period into an absolutely convergent integral, a
different reading. With the unified \textsf{PMi} normalization no extra volume
factor occurs. The classical ingredients (main residues of primitive
logarithmic subgraphs, disjoint forest products, IR distribution local
residues, inclusion--exclusion) are standard; the added content is the
simultaneous treatment of arbitrary IR edges and optional UV substitutions for
all complete graphs, the exact order statement \eqref{ch02:eq_px3}--\eqref{ch02:eq_px4},
and \eqref{ch02:eq_px6}.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{ch02:cor_pco1_sharp}]
With only IR operations, $c_i=-1/\Gamma(q)$ for all $i\in S$, so
\eqref{ch02:eq_px2} reads
$F_S(\epsilon)=(-1)^{|S|}\Gamma(q)^{|S|}\epsilon^{|S|}U_{G_S}(q-\epsilon)$.
Theorem~\ref{ch02:thm_pex1} gives regularity at the origin and
$F_S(0)=U_\varnothing(0)=I_H^{(2q)}$, while $U_{G_S}$ has pole order exactly
$|S|$; extracting constant terms yields \eqref{ch02:eq_px6}. Each added IR
edge raises the loop rank by one, so $h(G_S)=h(H)+|S|$; putting $h=h(G_S)$
and $s=|S|$, the exponent $-s$ of \eqref{ch02:eq_px6} is at distance $h-s$
below the top possible pole $\epsilon^{-h}$.

Attaching a massive tree branch whose leaves carry zero total external
injection and whose edges have unit mass contributes only propagator factors
$(1+0)^{-\nu}=1$; it therefore does not change $U_G$ or the right side of
\eqref{ch02:eq_px6}. Hence arbitrarily many such branches may be attached
without altering the identity. Adding IR edges between distinct vertices
preserves all hypotheses of Theorem~\ref{ch02:thm_pex1}; completing the graph
to a clique on the enlarged vertex set is one such allowed choice. The
clique size, and therefore the treewidth, is unbounded, whereas
\eqref{ch02:eq_px6} still involves only $I_H^{(2q)}$ and $|S|$.

The ordinary non-bridge alternative follows from the same construction:
replacing one propagator by a chain changes the graph representation, while
assigning the same total power to a single denominator leaves the rational
integrand unchanged; retaining several distinct propagators can instead add
internal loop momenta and hence new functions. If only UV operations are
used, no massless edge appears, and each primitive insertion $C_i$ with
$h_i\ge1$ contributes one polar factor for arbitrarily many internal loops
through the same count $|S|$. In four dimensions, integer-power wheels and
zig-zags satisfy the strict subgraph inequalities; already two parallel
unit-power bubbles have $h_i=1$ and $c_i=1$, saturating the
\textsf{PM3} upper bound $h_0+\sum_i h_i=h$. In the \textsf{PMi} normalization
the factors $b_i(0)=c_i$ already include the primitive period, so no extra
volume factor enters. The coefficients are those of the actual massive scalar
graph; inserting a primitive period into an absolutely convergent integral,
as in the earlier \textsf{PI} reading, produces a different quantity.

Finally, let $H$ be a strictly convergent massive three-line banana in
$D=2$ with nonzero flow, or a $D=4$ lift with powers satisfying
$\nu(A)>2h_H(A)$ for all nonempty $A$. It has $h(H)=2$. Coupling it to any
IR graph $G_S$ gives $h(G_S)=2+|S|$ and, by \eqref{ch02:eq_px6}, the
coefficient of $\epsilon^{-|S|}=\epsilon^{2-h(G_S)}$ is a nonzero multiple of
$I_H^{(4)}$, which contains the elliptic banana period and is not an
ordinary multiple polylogarithm \cite{BlochVanhove2013,BlochVanhove2015}.
Thus the conclusion of Theorem~\ref{ch02:thm_pco1}(2) cannot be extended to
$\epsilon^{2-h}$ in general. Because the identities
\eqref{ch02:eq_px2}--\eqref{ch02:eq_px6} are rational pullbacks involving
only $\Gamma(q)$ and the chosen primitive data, they preserve algebraic
relation ideals and any lower Hodge bound of the transferred function; the
Boolean identities control the top pole only and do not transport the
transcendental type of one coefficient to deeper layers.
\end{proof}

Next, consider a closed-power table of a scalar numerator whose leading term
separates into classical symplectic ($\mathrm{O}$: odd line counts
$n_\mu \ge 3$), orthogonal ($\mathrm{E}$: even line counts $n_\mu \ge 4$), and
double-line ($\mathrm{D}$) factors:
\[
  A_m(w; x) = w^b \sum_{\gamma \in B} c_\gamma(w)\prod_\mu \bigl(Y_\mu(w) x_\mu\bigr)^{\gamma_\mu},
\]
with $c_\gamma$ nonzero rational, $b \ge 0$, and nonzero rows
$Y_\mu = r_\mu H_\mu$ with $r_\mu$ rational. For algebraic input all needed
coefficients may be replaced by algebraic constants; polynomial weights may
already be summed into $c_\gamma$; lower total-degree terms need only have
support in $\Gamma$ and satisfy \textsf{CC1} and the required regularity. For
$\mu \in \mathrm{E}$, $T_\mu = Q_\mu^*(Y_\mu, Y_\mu)$ is rational: the
horizontal symmetric matrix equation $Z' = A_\mu Z + Z A_\mu^{\mathsf{T}}$
(with $H_\mu' = A_\mu H_\mu$) has a unique one-dimensional rational solution
space and $T_\mu = r_\mu Z r_\mu^{\mathsf{T}}$; a uniform nonzero scalar
multiple of $T_\mu$ changes no rank, and enumerating common pole orders and
the degree at infinity and solving linear equations makes this finite. For
$\mu \in \mathrm{D}$, let $\chi(\gamma)$ be the set of all finite endpoints
(including endpoint $0$) appearing with odd total multiplicity across the
double-line factors in $\gamma$; independence of the finite square classes
makes this the exact sign character. For each $(\alpha, \chi)$ indexed by
$\alpha = (\alpha_{\mathrm{O}}, \alpha_{\mathrm{E}})$ and quadratic character
$\chi$, set
\begin{gather*}
  B_{\alpha,\chi} = \{\gamma \in B : \gamma_{\mathrm{O}} = \alpha_{\mathrm{O}},\;
    \gamma_{\mathrm{E}} - \alpha_{\mathrm{E}} \in (2\N)^{\mathrm{E}},\; \chi(\gamma) = \chi\}, \\
  d_\alpha = \prod_{\mu \in \mathrm{O}} B_{h_\mu}(\alpha_\mu)
             \prod_{\mu \in \mathrm{E}} \bigl[B_{h_\mu}(\alpha_\mu) - B_{h_\mu}(\alpha_\mu - 2)\bigr], \\
  g_{\gamma;\alpha}(w) = w^b c_\gamma(w)
    \prod_{\mu \in \mathrm{E}} T_\mu(w)^{(\gamma_\mu - \alpha_\mu)/2}
    \prod_{\mu \in \mathrm{D}} Y_\mu(w)^{\gamma_\mu},
\end{gather*}
with $0^0=1$, and let $k_{\alpha,\chi}$ be the $\C$-linear rank of
$\{g_{\gamma;\alpha} : \gamma \in B_{\alpha,\chi}\}$ (modulo polynomials of
degree $< L$ only when $\alpha = 0$ and $\chi = \varnothing$; for $L=0$ the
quotient space is the zero space). Groups requiring a polynomial quotient are
computed by clearing denominators with a common radical and merging
$1,\ldots,w^{L-1}$ into the coefficient matrix, then subtracting $L$.

\begin{theorem}[Representation-grouping rank formula, \textsc{PC1}]\label{ch02:thm_pc1}
For a single input with starting closing power $L + 1$, the exact relative
transcendence degree and linear rank modulo the base field at the top level
$s = m$ is
\begin{equation}\label{ch02:eq_pc3}
  \sum_{\alpha,\chi} d_\alpha\,k_{\alpha,\chi}.
\end{equation}
With all solvable auxiliaries added, delete the pure double-line $\gamma$'s
before grouping. Let $C$ range over the maximal classes of fixed
$(\gamma_{\mathrm{O}},\; \gamma_{\mathrm{E}} \bmod 2,\; \chi(\gamma))$, and
set $\alpha_{\mathrm{O}} = \gamma_{\mathrm{O}}$,
$\alpha_{\mathrm{E}} = \gamma_{\mathrm{E}} \bmod 2$ there. The table reads
full rank $\sum_{\gamma \in B} h(\gamma)$ if and only if $k_{\alpha,\chi}=|C|$
for every such maximal class $C$. If all types are odd-edge, then every class
has size $1$ and no test beyond $c_\gamma\ne0$ and $Y_\mu\ne0$ is needed.
Reaching full rank $\sum_{\gamma\in B}h(\gamma)$ on this first table implies
full rank for every $s$ and in both base fields of \textsf{VJ} (for $R_s$ and
$R_s^{\mathrm{cl}}$); full rank in all layers forces top-layer full rank, and
any full-rank assertion is achieved by finitely many consecutive integrals
starting from the chosen closing power.
\end{theorem}

Define the maximal test width $M = \max_C |C|$ over these maximal classes
$C$. Usually $M$ is much smaller than the total number of directions, and the
odd-edge conclusion remains valid even when $B$ or some weight $h$ is large.
If the top layer fails to have full rank, \eqref{ch02:eq_pc3} still gives its
exact rank, but by itself does not determine all lower-layer ranks; those
follow from \textsf{CC2} and the rational connection recursion row by row.
Conditional point values inherit \textsf{CC}. Unlike \textsf{PM}, which allows
scalar rows of different powers of the same type, \textsf{PC1} requires the
same row for each type; only the extra scalar weights may differ. The endpoint
$0$ is allowed in $\chi$. This statement and its proof are aligned with
Theorem~\ref{ch04:thm_pc1} in Section~\ref{ch04:sub_pc}.

\begin{proof}
Decompose each orthogonal symmetric power $(Y_\mu x_\mu)^k$ harmonically as a
sum of a nonzero fixed coefficient times
$Q_\mu(x_\mu, x_\mu)^j T_\mu^j\,\operatorname{harm}((Y_\mu x_\mu)^{k - 2j})$;
iterating $\Delta_Q$ and reducing modulo the quadratic gives a harmonic
projection that is nonzero whenever $Y_\mu \not\equiv 0$, because a
nondegenerate quadratic form cannot divide a nonzero power of a linear form.
Symplectic symmetric powers remain irreducible. Grouping all copies sharing
the same irreducible type $(\alpha, \chi)$: after identification under the
fixed isomorphisms, the constant linear span is monodromy stable and hence a
submodule of the semisimple isotypic decomposition; distinct characters $\chi$
remain non-isomorphic over the connected group because intertwiners on the
connected part are scalars and cannot intertwine nontrivial relative signs.
By Schur's lemma and the full matrix algebra action (Jacobson density) when
the corresponding common vector function $Z_\alpha$ is nonzero, the module
splits as $\bigoplus_{\alpha,\chi} V_\alpha \otimes M_{\alpha,\chi}$, where
$M_{\alpha,\chi}$ is exactly the $\C$-span of the scalar vectors
$(g_{\gamma;\alpha})_{\gamma \in B_{\alpha,\chi}}$. Applying $L$ derivatives
kills precisely polynomials of degree $< L$, the trivial subrepresentation
occurring only in the group $(\alpha = 0, \chi = \varnothing)$. Summing
dimensions gives \eqref{ch02:eq_pc3}. If a table reads full rank on all
layers, its projection to the top layer is full; this yields the
\textsf{CC1} top-layer consequence and, via \textsf{CC4}, the lower-layer
consequences. Conversely, testing maximal classes $C$ suffices: if any
$T_\mu = 0$ with some $\gamma_\mu \ge 2$, the lowest harmonic layer directly
fails; otherwise dividing out common nonzero powers of $T_\mu$ keeps every
sub-layer full rank, each sub-layer using a subset of the same group with no
new polynomial quotient required.
\end{proof}

\section{Differential Galois Theory, Monodromy, and Minimal Genus}\label{ch02:sec_monodromy_vg}

\begin{proposition}[Picard--Vessiot groups, Picard--Lefschetz theory, and nilpotency filtration]\label{ch02:prop_picard_lefschetz}
Let $\cL(y) = 0$ be a regular-singular linear differential system over $\C(z)$
of rank $n$ arising from a family of Feynman integrals (via IBP
reduction~\cite{ChetyrkinTkachov1981,Laporta2000} or Gauss--Manin cohomology
of the Symanzik hypersurface complement)
\cite{Pham2011,Goresky1988,BerghoffPanzer2022,Henn2013}.
\begin{enumerate}
  \item Its differential Galois (Picard--Vessiot) group
  $G_{\mathrm{PV}} \subseteq \mathrm{GL}_n(\C)$ equals the Zariski closure of
  the analytic monodromy representation
  $\rho : \pi_1(\mathbb{P}^1_z \setminus \Sigma, z_0) \to \mathrm{GL}_n(\C)$.
  The identity component $G_{\mathrm{PV}}^\circ$ admits a Levi decomposition
  $G_{\mathrm{PV}}^\circ = R_u(G_{\mathrm{PV}}^\circ) \rtimes L_{\mathrm{red}}$,
  where $R_u$ is the unipotent radical and $L_{\mathrm{red}}$ is reductive.
  \item Near an ordinary double-point degeneration of a smooth fiber of
  relative complex dimension $m$, local Picard--Lefschetz monodromy around the
  vanishing cycle $\delta$ acts by
  \begin{equation}\label{ch02:eq_pl}
    T_\delta(\gamma) = \gamma + (-1)^{(m+1)(m+2)/2}(\gamma \cdot \delta)\,\delta.
  \end{equation}
  For odd $m$ (e.g., elliptic curves, $m = 1$), $(\delta \cdot \delta) = 0$ so
  $T_\delta$ is a unipotent transvection; for even $m$ (e.g., K3 surfaces,
  $m = 2$), $(\delta \cdot \delta) = -2$ so $T_\delta$ is an orthogonal
  reflection of order $2$.
  \item The \emph{nilpotency class} of $R_u$ is the length of its lower
  central series $\gamma_1 = \operatorname{Lie} R_u$,
  $\gamma_{r+1} = [\gamma_1, \gamma_r]$. The resulting differential-field
  filtration satisfies
  \[
    \cM_{\C} \subseteq \cB \subseteq \mathscr{S}_z \subseteq K_0 \subseteq K_1
    \subseteq K_2 \subseteq \cdots,
  \]
  where $K_0$ contains all pure geometric periods ($R_u = 1$) and solvable
  systems, while $K_j$ adds all regular-singular systems with unipotent
  radical of nilpotency class at most $j$.
\end{enumerate}
\end{proposition}

Before evaluating a graph, one can ask for the minimum total genus of fixed
complex curves required to represent a single-edge mass variation as iterated
integrals. Consider a vacuum graph where opening an edge $e$ leaves only
bridges and one-loop active blocks, and vary $a_e = -z$ with all other masses
fixed. Let $\cH$ be the threshold graph whose vertices are the distinct
threshold shifts $d \ge 0$ and whose edges join the two threshold shifts
$\{d_-, d_+\}$ ($d_\pm = (m_1 \pm m_2)^2$) of each one-loop active block. For a
multi-index $\gamma$, restrict $\cH$ to the non-isolated, multiplicity-free
support of $\gamma$ ($b$ vertices, $c$ connected components), and set
\[
  \cT(\gamma) = \{T \subseteq V(\cH) : |T \cap V(C)| \text{ even for all components } C\},
  \qquad
  \cT^+(\gamma) = \{T \in \cT(\gamma) : |T| \ge 4\}.
\]
For each $T \in \cT^+(\gamma)$, set $C_T : Y^2 = \prod_{d \in T}(z + d)$ and
$J_T = \operatorname{Jac}(C_T)$.

\begin{theorem}[Minimal total genus and simple Jacobian factors, \textsc{VG1}--\textsc{VG2}]\label{ch02:thm_vg1}
Assume that the Jacobians $J_T$ ($T \in \cT^+(\gamma)$) are each absolutely
simple and pairwise non-isogenous. Then any fixed-curve representation of the
iterated integral $B_\gamma(z)$ (using finitely many fixed smooth complete
complex curves with arbitrary finite punctures, algebraic moving endpoints,
arbitrary-length pure $\dd\log$ words, algebraic functions, complex constants,
and pure polarizable geometric variation periods) must contain an isogeny
factor of \emph{every} $J_T$ ($T \in \cT^+(\gamma)$) in the product of the
Jacobians of its curves. The minimum total genus, minimum maximal
simple-factor dimension, and number of distinct positive-dimensional simple
factors are exactly
\begin{equation}\label{ch02:eq_vg}
  g_{\mathrm{tot}}(\gamma) = 1 + 2^{b - c - 2}(b - 4), \qquad
  g_{\max}(\gamma) = \max\!\left(0,\; \sum_C \lfloor |V(C)|/2 \rfloor - 1\right),
\end{equation}
and $2^{b-c} - 1 - \sum_C \binom{|V(C)|}{2}$ (all $0$ when the support is
empty). When $g_{\mathrm{tot}}(\gamma)$ is attained, the product of the
Jacobians of the representing curves is isogenous to
$\operatorname{Jac}(\bar{X}_\gamma)$ for the common multiquadratic cover
$\bar{X}_\gamma$. The same lower bounds hold (\textsc{VG2}) for any complete
strictly convergent positive-integer-power vacuum scalar integral whose
threshold graph has unique maximal multi-index $\gamma$ with active cycles
consisting of two single-mass arcs whose merged propagator powers are both
$\ge q = D/2$ (arbitrary mass coincidences between distinct cycles permitted).
\end{theorem}

\begin{proof}
The $\F_2$-boundary map of $\cH$ has image precisely $\cT(\gamma)$, matching
the square classes of $(z + d)$, so the common multiquadratic cover
$\bar{X}_\gamma$ has degree $2^{b-c}$ with nontrivial subcovers $C_T$
($g(C_T) = |T|/2 - 1$ by Riemann--Hurwitz). Finite-group trace projection on
$H^1$ gives the unconditional isogeny
$\operatorname{Jac}(\bar{X}_\gamma) \sim \prod_{T \in \cT^+(\gamma)} J_T$.
Since each vertex belongs to half of all subsets in $\cT(\gamma)$ (every
component has size $\ge 2$),
\[
  \sum_{T \in \cT^+(\gamma)} \bigl(|T|/2 - 1\bigr)
  = 2^{b-c}(b/4 - 1) - (-1)
  = 1 + 2^{b - c - 2}(b - 4),
\]
subtracting $T = \varnothing$ (value $-1$), since $|T| = 2$ contributes $0$.
Removing $\varnothing$ and all within-component pairs gives the simple-factor
count $2^{b-c} - 1 - \sum_C \binom{|V(C)|}{2}$. Directly representing
$B_\gamma$ (and the full vacuum integral via the closing-edge integral and
subtraction) on $\bar{X}_\gamma$ attains both bounds.

For the lower bound, fix $T \in \cT^+(\gamma)$ and assume for contradiction
that no representing curve carries an isogeny factor of $J_T$. Pass to a
common finite branched cover $\bar{X}$ trivializing all algebraic endpoints,
square roots, and algebraic coefficients, and delete finitely many punctures.
Any path with moving endpoints on an auxiliary curve splits into paths
joining the endpoints to a fixed base point plus a constant path. In the
unipotent fundamental Lie algebra of an affine curve~\cite{src_HainLoop}, the
weight-$(-1)$ graded piece equals the compact first homology $H_1$ (length
$\ge 2$ and puncture loops carry weight $\le -2$), so any element of $H_1$
lifts uniquely and functorially to $I^{0,-1}$. Lifting the nonzero
$H_1(C_T)$-component in $H_1(\bar{X}_\gamma)$ to $H_1(\bar{X})$ by
finite-cover transfer, its image in $H_1$ of every compactified auxiliary
curve must vanish by the equivalence between weight-$1$ Hodge morphisms and
abelian-variety homomorphisms up to isogeny. Its $I^{0,-1}$ lift $X_T$
therefore kills all truncated auxiliary path objects and, by the weight
filtration, all pure $\dd\log$ words and their subwords---even if the total
genus of the auxiliary curves is arbitrarily larger than $g(\bar{X}_\gamma)$.

Taking iterated brackets with the logarithmic-shift generators $L_i$ in the
common geometric monodromy to isolate a coordinatewise minimal subset
$O_\delta = T$ ($\delta \le \gamma$) yields a Lie element acting nontrivially
on $B_\gamma$ while killing all strictly lower columns, all auxiliary path
objects, and all pure $\dd\log$ words. Lifting to the joint unipotent radical
(which surjects onto the unipotent radical of any quotient, hence maps
trivially into the reductive group of pure geometric variation periods)
produces a one-parameter deformation fixing all allowed coefficients while
moving $B_\gamma$, contradicting algebraicity. Applying this independently to
each $T \in \cT^+(\gamma)$ proves \eqref{ch02:eq_vg} and the isogeny claim.
\end{proof}

\begin{example}[Exponential genus growth for $r$ generic double-line loops]\label{ch02:ex_vg_exp}
For $r$ generic two-line loops with mutually distinct threshold pairs,
$b = 2r$ and $c = r$. Theorem~\ref{ch02:thm_vg1} forces $2^r - 1 - r$ distinct
simple Jacobian factors, total genus at least $1 + (r - 2)2^{r-1}$, and
maximal simple-factor dimension at least $r - 1$. By contrast, if all $r$
loops are individually equal-mass with $s$ distinct squared masses, the
threshold graph is a star ($b = s + 1, c = 1$), giving
$g_{\max} = \max(0, \lfloor(s+1)/2\rfloor - 1)$ and
$g_{\mathrm{tot}} = 1 + (s - 3)2^{s-2}$: repeating loops increases word
length, not genus.
\end{example}

\section{Parabolic Banana Monodromy, Relative Hodge Tables, and Optimal Quadrature}\label{ch02:sec_parabolic_banana}

Consider a single $n$-line positive-mass banana graph ($n \ge 3$) in even
dimension $D = 2q$ ($b = q - 1$) with positive integer powers $\nu_i$
satisfying strict convergence $s := \sum_i (-\delta_i)_+ \le b$, where
$\delta_i = \nu_i - q$. Fix the external Euclidean momentum squared $w > 0$ and
all squared masses $a_i > 0$ except one marked edge $e$, whose squared mass
$a > 0$ varies. Group the fixed edges by equal squared mass (multiplicities
$d_1, \dots, d_t$), append the marked edge as a singleton class, and let
$\Gamma$ be the product of within-class symmetric groups. Define
\begin{equation}\label{ch02:eq_ma1}
  C(t) = (1 + t)\prod_{i=1}^{t} (1 + t + \cdots + t^{d_i}), \qquad
  c_j = [t^j]C, \qquad m = \lfloor(n - 1)/2\rfloor,
\end{equation}
$d = c_m$, and $h = C(1) - c_{\lfloor n/2 \rfloor} - d$. Let $Y(a)$ be the
complete uncut scalar integral. Let $\mathscr{T}$ be the $d$-dimensional space
of $\Gamma$-invariant multilinear polynomials of degree $\le m$ annihilated by
$\sum_i \partial_{X_i}$, and set $\partial = \partial_{X_e}$ ($\partial^2 = 0$
on $\mathscr{T}$). Using the single-line Laurent series $u_i(t), v_i(t)$
indexed by $\delta_i$, define $R : \mathscr{T} \to \C[a, a^{-1}]$ by
\begin{equation}\label{ch02:eq_ma2}
  R(P) = \sum_{j=1}^{s} \frac{(b - j)!}{(j - 1)!}\,w^{j - q}\,[t^{-j}]
    \prod_i u_i(t) \cdot P\bigl((v_i(t)/u_i(t))_i\bigr), \quad
  \rho = \rank_{\C}\binom{R}{R\partial}, \quad
  \sigma = \rank_{\C}(R\partial),
\end{equation}
where ranks are taken over the coefficient matrix of Laurent powers of $a$
($R = 0$ when $s = 0$). Writing $p = (\delta_e)_+$, $r = (-\delta_e)_+$, and
$s_0 = s - r$, the support of $R$ lies in $[-p, s - p - 1]$ and that of
$R\partial$ in $[r, s - p - 1]$, giving
\begin{equation}\label{ch02:eq_ma3}
  \sigma \le (s_0 - p)_+, \qquad
  \rho \le \min\bigl\{d - 1,\; s + (s_0 - p)_+\bigr\} \le 2(q - 1).
\end{equation}

\begin{theorem}[Parabolic banana four-layer rank table, \textsc{MA1}]\label{ch02:thm_ma1}
For $Y(a)$ and all consecutive edge-$e$ power increments (equivalently,
consecutive $a$-derivatives starting at $Y$), the relative transcendence degree
(equal to the minimal algebraic differential order) over each base field
$K_j$ is exact, with all remaining rows affine-linear over the base field:
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Base field & $\C(a)$ & $K_0$ & $K_1$ & $K_2$ & $K_3$ & $K_4$ \\
\midrule
Transcendence degree & $1 + h + \rho$ & $h + \rho$ & $h + \rho$ & $\rho$ & $\sigma$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
Moreover, at $l = h + \rho$ there exist a monic operator
$L \in \C(a)[\partial_a]$ of order $l$ and rational functions $A, B \in \C(a)$
($B \ne 0$) such that $LY = A + B\log a$. For multiple banana tables with
marked squared masses $\alpha_i a$ ($\alpha_i > 0$) having pairwise distinct
normalized fixed data $(\{a_{ij}/\alpha_i\}, w_i/\alpha_i)$, the entries over
each $K_j$ add, while over $\C(a)$ only a single common $+1$ is added
(sharing $\log a$).
\end{theorem}

\begin{remark}[Erratum: corrected exponent in \textsc{MX10}]\label{ch02:rem_mx10_erratum}
An earlier draft of the mass-exchange operator relating the $D = 2q$ banana
integral $f$ to the $D = 2$ unit-power integral $F$ wrote the extra derivative
order on the marked line $e$ as $\nu_e - 1$, which over-raised the propagator
power by $q - 1$ for $q > 1$. The exact operator is
\[
  \cD = (-\partial_W)^{q - 1}(-\partial_a)^{\nu_e - q}
        \prod_{j \ne e}(-\partial_{m_j^2})^{\nu_j - q},
\]
valid strictly when \emph{all} $\nu_i \ge q$ (where $\rho = \sigma = 0$ in
Theorem~\ref{ch02:thm_ma1}). For instance, when $q = 2$, $\nu_e = 1$, and all
other $\nu_j = 2$, one has $R(P) = -w^{-1}\partial P(0)$ and
$(\rho, \sigma) = (1, 0)$; raising $\nu_e$ by $1$ collapses both to $0$. The
general convergent regime (including $\nu_i < q$) is governed by
Theorem~\ref{ch02:thm_ma1}.
\end{remark}

Let $B_0 = (\C[t_i]/(t_i^2))^\Gamma$ with multiplication operators
$T = \sum_i t_i$, $M = t_e$, subspaces $K = \ker T$, $W = K \cap TB_0$
($\dim W = d$), $E = TB_0/W$ ($\dim E = h$), nondegenerate pairing $Q$, and
parabolic Levi-plus-radical group
$H = \operatorname{Stab}_{\operatorname{Isom}(B_0, Q)}(K\text{ pointwise})^\circ$.

\begin{theorem}[Connected monodromy along the mass axis, \textsc{MA2}]\label{ch02:thm_ma2}
The connected geometric monodromy group of the full labelled table varying
only $a$ is exactly
\begin{equation}\label{ch02:eq_ma6}
  \left(\prod_i H_i\right) \rtimes \exp\bigl(\C\,(M_i)_i\bigr),
\end{equation}
whose perfect derived part is $\prod_i H_i$, and where the tables share a
single additive parameter (taking value $-1$ around a positive loop at
$a = 0$).
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{ch02:thm_ma2} and~\ref{ch02:thm_ma1}]
\emph{Step 1: Proof of \eqref{ch02:eq_ma6}.}
Rescale each table by $\alpha_i$ so all share $a$, and introduce a parameter
$u$ multiplying all $w_i$ simultaneously. On $(\C^\times)^2$, the excluded
$a$-points at fixed $u$ are $(\varepsilon + i\sqrt{uw_i})^2$ with
$\varepsilon = \sum_{j \ne e} \pm\sqrt{a_{ij}}$. For $u > 0$, two such points
coincide only if $w_i = w_k$ and the signed sums agree (their pre-square
imaginary parts are strictly positive), and none vanishes. Removing $0$ and
finitely many bad $u$-values yields a locally trivial punctured-line bundle
containing all of $\R_{>0}$, so the $a$-fiber fundamental group maps onto a
normal subgroup whose quotient is generated by the $u$-loop around $0$
(restoring the finitely many excluded $u_0 \ne 0$ fibers keeps the quotient
cyclic). At a generic $a > 0$ on a fixed $u > 0$, the $u$-fiber connected
closure on the same labelled table is the perfect group $\prod_i H_i$. Because
the quotient modulo the $a$-fiber closure is abelian, the identity component
of the $a$-fiber closure contains all of $\prod_i H_i$.

Conversely, discriminant loops fix $K$ pointwise, and small coordinate loops
act on $K$ as $\exp(-t_j)$. Along the $a$-fiber only the winding of $a$ can
vary, restricting the action on $K$ to $\exp(-k M_i)$ with the same integer
$k$ on every table. This action is nontrivial because the group average of
$\prod_{j \ne e} t_j$ minus a lower-class term lies in $W$ (as $n - 1 > n/2$
for $n \ge 3$) and multiplies by $M$ to the top monomial $\omega$. Taking
Zariski closure gives the shared $\mathbb{G}_a$ factor and proves
\eqref{ch02:eq_ma6}.

\emph{Step 2: Projection onto $W$ and preservation of $E$.}
Using the rational differential reduction onto the $\Phi$-basis and
identifying $W \xrightarrow{\sim} \mathscr{T}$ via
$P^\flat(X) = \tau^n \operatorname{top}(P(t)\exp(-\sum_i t_i X_i/\tau))$
($\tau = 2\pi i$, under which $M \mapsto -\tau\partial$ and $\omega$ maps to
a constant), shifting $X_i \mapsto X_i + \log a_i$ ($i \ne e$) gives
$Y_P(a) = R(P) + (\log a)R(\partial P)$, $\dim_\C Y_W = \rho$,
$\dim_\C Y_{MW} = \sigma$, and $Y_\omega = 0$, with \eqref{ch02:eq_ma3}
following from $u_e = a^r t^p U(at)$ and $v_e = a^{-p} t^{-r} V(at)$.

Set $\cV = TB_0$ ($\cV/W = E$). To prove that the kernel of $P \mapsto Y_P$ on
$\cV$ lies in $W$, observe by irreducibility of $E$ and \eqref{ch02:eq_ma6}
that any killed vector with nonzero image in $E$ forces all of $\cV$ to be
killed. Then $J = (T_a - 1)Y = -Y_{M1}$ is single-valued under all loops,
hence rational by regular singularity. On the other hand, with
$c = |\delta_e|$,
\[
  J(a) = -\tau(-1)^c a^r \int_0^\infty t^c j_c(-at)\,g(t)\,\dd t,
  \qquad
  g(t) = t^{b - r} j_b(wt)\prod_{i \ne e} f_{i,\delta_i}(t).
\]
If $J(a)$ is rational, inverse $2(c+1)$-dimensional radial Fourier
transformation gives a nonzero constant-coefficient polynomial $P$ satisfying
$P(-t^{-1}\theta(\theta + c))g = 0$ ($\theta = t\partial_t$) for $t > 0$.
Factoring $P$ into linear factors produces a nonzero vector annihilated by a
second-order operator; however, the distinct-mass Bessel tensor module
(including the negative squared mass $-w$ for $j_b$) is simple of rank
$C(1) > 2$, a contradiction. Thus $\dim_\C Y_{\cV} = h + \rho$.

\emph{Step 3: Four-step lower central series and rank table.}
Choose a rational Witt decomposition
$B_0 = W \oplus E_0 \oplus K_{\mathrm{nd}} \oplus W^\vee$. The unipotent Lie
algebra $\mathfrak{r}$ of $H$ has two layers $X(W \otimes E) \oplus Z(W, W)$
(wedge for $n$ even, symmetric for $n$ odd), with
$[X(v, x), X(u, y)] \propto Q(x, y)Z(v, u)$ and $Z$ central in $\mathfrak{r}$.
Adjust $M$ by an element of $\mathfrak{h}$ to obtain a nilpotent
representative $N$ vanishing on $E_0$ and acting as $m_0 = M|_W$ ($m_0^2 = 0$)
on $W$, zero on $K_{\mathrm{nd}}$, and $-m_0^\vee$ on $W^\vee$. Then
$[N, X(v, x)] = X(m_0 v, x)$ and
$[N, Z(v, u)] = Z(m_0 v, u) + Z(v, m_0 u)$. Putting $W' = MW$, the lower
central series $\gamma_{l+1} = [\mathfrak{u}, \gamma_l]$ of
$\mathfrak{u} = (\bigoplus \mathfrak{r}_i) + \C N$ splits as a direct sum
over tables for $l \ge 2$:
\[
  \gamma_2 \mathfrak{u} = X(W') + Z(W, W), \qquad
  \gamma_3 \mathfrak{u} = Z(W', W), \qquad
  \gamma_4 \mathfrak{u} = Z(W', W'), \qquad
  \gamma_5 \mathfrak{u} = 0.
\]
Because $\omega \in W'$ satisfies $Q(\omega, 1) \ne 0$ and $Y_\omega = 0$, the
images of $\gamma_2, \gamma_3, \gamma_4$ acting on the physical label $1$ are
exactly $Y_{\cV}$, $Y_W$, and $Y_{W'}$, of dimensions $h + \rho$, $\rho$, and
$\sigma$ respectively.

For the lower bounds in Theorem~\ref{ch02:thm_ma1}, lift the required
generators to the joint connected group with any finite collection of
auxiliaries in $K_j$ (taking $X$-generators inside
$[\mathfrak{l}_{\mathrm{simple}}, \mathfrak{r}]$ kills all solvable and
excluded-simple auxiliaries); nonvanishing of the Wronskian of the
corresponding linearly independent germs yields independence of the
consecutive rows. For the upper bounds, $Y_{\cV}, Y_W, Y_{W'}$ are
monodromy-stable; their monic Wronskian operators $L_U \in \C(a)[\partial_a]$
are rational by regular singularity and project the system onto quotients
killed by $\gamma_2, \gamma_3, \gamma_4$ respectively, placing
$L_{Y_W} Y \in K_2$, $L_{Y_{W'}} Y \in K_3$, and $Y \in K_4$. Finally,
$J \notin Y_{\cV}$ (else some $M1 + v$ with $v \in \cV$ is killed, and since
$Q(M1, W) = -Q(1, MW) \ne 0$, applying $X$ produces a killed vector with
nonzero $E$-part, contradicting Step~2), so $L = L_{Y_{\cV}}$ gives
$B = LJ/\tau \in \C(a)^\times$ and $A = LY - B\log a \in \C(a)$.
\end{proof}

\begin{proposition}[Sharpness of the four-layer bounds, \textsc{MA14}]\label{ch02:prop_ma14}
For $q \ge 2$, let $k = \lceil \log_2 q \rceil$ and $n \ge 2k + 3$ with
pairwise distinct fixed positive masses. Assign power $q$ to the marked edge
$e$, lower the powers of $k$ distinct fixed edges by
$1, 2, \dots, 2^{k-2},\, q - 2^{k-1}$ (total deficit $b = q - 1$, strictly
convergent), and keep all remaining powers equal to $q$. Then $\rho = 2b$ and
$\sigma = b$, saturating \eqref{ch02:eq_ma3}.
\end{proposition}

\begin{proof}
Subset sums of $\{1, 2, \dots, 2^{k-2}, q - 2^{k-1}\}$ cover every integer
$1 \le j \le b$. Pair each lowered edge with a distinct fixed edge of power
$q$. For each $1 \le j \le b$, take a subset summing to $j$ and let
$P_j \in \mathscr{T}$ be the product of those paired differences
$(X_i - X_{i'})$ (independent of $X_e$). Each difference has exact polar order
equal to its deficit, so the product over old edges starts at $t^{-j}$ with
nonzero coefficient; since $u_e = \sum_{l \ge 0} (at)^l/(l!)^2$, $R(P_j)$ is a
polynomial in $a$ of exact degree $j - 1$. Picking one unused fixed edge $z$
and setting $\widetilde{P}_j = (X_e - X_z)P_j \in \mathscr{T}$ (valid since
$k + 1 \le m$) gives $\partial\widetilde{P}_j = P_j$ and $\partial P_j = 0$,
so $R\partial$ spans all degrees $< b$ and $(R, R\partial)$ achieves rank
$2b$.
\end{proof}

We also record the exact global monodromy ranks, relative pair Hodge tables,
optimal two-level power tables, and certified quadrature bounds for $n$-line
positive-mass bananas. Let $\mu$ be a multiset of $n \ge 3$ positive masses
with distinct values $m_i$ of multiplicities $d_i$,
$C(X) = \prod_i (1 + X + \cdots + X^{d_i})$, $p = C(1)$, $c_j = [X^j]C(X)$,
$c = c_{\lfloor n/2 \rfloor}$, $b = c_{\lfloor(n-1)/2\rfloor}$,
$g = c_{\lfloor(n-2)/2\rfloor}$, $h = \dim V_\mu = p - c - b$,
$L_\mu(t) = \#\{0 \le k_i \le d_i : \sum_i (d_i - 2k_i)m_i = t\}$, and
$z_0 = L_\mu(0)$.

\begin{theorem}[Exact banana monodromy rank and parabolic recursion, \textsc{BV1}--\textsc{BV2}, \textsc{BW1}]\label{ch02:thm_bv}
Let $T_\xi$ denote the local monodromy at $w = \xi$ of either the irreducible
homogeneous $2$D banana local system $V_\mu$ or the $(h+1)$-dimensional
continuation span of the uncut scalar $F_\mu(w)$.
\begin{enumerate}
  \item Unconditionally (including arbitrary mass multiplicities and
  accidental collisions of signed sums), the total finite monodromy rank
  $R_\mu = \sum_{\xi \in \C} \rank(T_\xi - 1)$ and every local rank are
  \begin{equation}\label{ch02:eq_bv2}
    R_\mu = p - c, \qquad
    \rank(T_{-t^2} - 1) = L_\mu(t) \;\;(t > 0), \qquad
    \rank(T_0 - 1) = \frac{p + z_0}{2} - c,
  \end{equation}
  and all other finite points have trivial monodromy.
  \item Adjoining a new line of mass $m > 0$, put $x = -w$,
  $D(t, x) = (x - t - m^2)^2 - 4m^2 t$, let $U_x$ be $\mathbb{P}^1_t$ minus
  the singularities of $V_\mu(-t)$, $\{0, \infty\}$, and the roots of
  $D(\cdot, x)$, and let $\chi_x$ be the rank-$1$ local system of $D^{-1/2}$.
  Then parabolic homology yields the exact local-system isomorphism
  \begin{equation}\label{ch02:eq_bv3}
    H_1^{\mathrm{par}}(U_x, V_\mu(-t) \otimes \chi_x) \simeq
    \begin{cases}
      V_{\mu \sqcup \{m\}}(-x), & m \notin \mu,\\
      V_{\mu \sqcup \{m\}}(-x) \oplus V_{\mu \setminus \{m\}}(-x), & m \in \mu,
    \end{cases}
  \end{equation}
  where the scalar contour integral $\int f(t)\,\dd t / \sqrt{D(t, x)}$ maps
  isomorphically onto $V_{\mu \sqcup \{m\}}(-x)$ and annihilates
  $V_{\mu \setminus \{m\}}(-x)$ (recovered by one transverse mass derivative
  $(D_i - D_*)|_{x_i = x_*}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), the physical discontinuity recurrence
$\rho_{\mu \sqcup \{m\}}(x) = 2\int_{M^2}^u \rho_\mu(t)\,\dd t / \sqrt{D(t, x)}$
embeds $V_+$ as a subquotient of
$H_1^{\mathrm{par}}(U_x, V_\mu(-t) \otimes \chi_x)$, whose dimension is
$R_\mu + h - g$ (by Dettweiler--Wewers). Comparing with $h_+ = p - c + h - g$
yields $R_\mu \ge p - c$. Conversely, the Fourier--Laplace transform of the
zero-extended physical scalar $F_\mu(w)$ on $\R_{>0}$ satisfies
$\tau Z' = A(I - \tau B)^{-1} Z$ on $W = \operatorname{im} A$
($\dim W = p - c$), giving $R_\mu \le p - c$. Hence equality holds, and the
formal exponential eigenvalues of $C_0 = A(I - B)^{-1}|_W$ (via
$\det(\lambda I_W - C_0) = \lambda^{(p+z_0)/2 - c} \prod_{t > 0}(\lambda - t^2)^{L_\mu(t)}$)
yield \eqref{ch02:eq_bv2}. For (2), when $m \in \mu$ the dimension excess is
$h_-$; the transverse derivative
$(D_i - D_*)f_{(t_i - t_*)P}|_{x_i = x_*} = 2(2\pi i)f_P^{(N-2)}$ intertwines
$w$-monodromy and splits the label space $B = B_+ \oplus \iota(B_-)$,
yielding \eqref{ch02:eq_bv3}.
\end{proof}

\begin{theorem}[Relative pair Hodge table and Specht deletion, \textsc{OH1}--\textsc{OH2}, \textsc{BC1}--\textsc{BC2}]\label{ch02:thm_oh_bc}
On the permutohedral compactification $X$ of $\mathbb{G}_m^n$ with
$A : \sum y_i = 1$, $B' : \sum x_i/y_i = 1$ ($x_i = -a_i/w$), let
$N^j = H^j(X \setminus (D_\infty \cup \bar{B}'),\, (D_0 \cup \bar{A}) \setminus (D_\infty \cup \bar{B}'))$
over $\Q$.
\begin{enumerate}
  \item (\textsc{OH1}): Only $N = N^n$ is nonzero, of rank $2^n$, with perfect
  flat pairing $N \otimes N \to \Q(-n)$ induced by $y_i \mapsto x_i/y_i$ and
  Hodge filtration $F^{n-j} N = \langle D_I \xi : |I| \le j \rangle$.
  \item (\textsc{OH2}): For mass multiplicities $d_i$ ($\Gamma = \prod S_{d_i}$,
  $c_j = [u^j]\prod_i(1 + \cdots + u^{d_i})$), the dual sign-isotypic Betti
  variation $R = (N^{\mathrm{sgn}})^\vee$ has exact weight-graded pieces:
  $\Q(j)^{\oplus(c_j - c_{j+1})}$ in weight $-2j < -n$;
  $\Q(j)^{\oplus(c_j - c_{j-1})}$ in weight $-2j > -n$;
  $\Q(n/2)^{\oplus(c_{n/2} - c_{n/2-1})}$ in weight $-n$ ($n$ even); and a
  unique non-Tate pure weight-$(-n)$ variation $E_{\mathrm{row}} = TB/W$ of
  rank $h = p - c_{\lfloor n/2 \rfloor} - c_{\lfloor(n-1)/2\rfloor}$ with
  Hodge numbers $\min(c_{j-1}, c_{j+1})$ ($1 \le j \le n - 1$).
  \item (\textsc{BC1}, \textsc{BC2}): Along the equal-mass collision locus
  $x_e = x_f = d \ne 0$ with transposition $\iota = (e\,f)$, there is a
  geometric isomorphism compatible with rational MHS, algebraic de Rham,
  monodromy, and all $\Q_\ell$-realizations:
  \begin{equation}\label{ch02:eq_bc1}
    (N_n)^{\iota = +1} \simeq N_{n-2}(-1).
  \end{equation}
  Iterating over any multiplicity profile $(d_j)$ yields the full Specht
  decomposition
  \begin{equation}\label{ch02:eq_bc9}
    N_n \simeq \operatorname{sgn}_\Gamma \otimes \bigoplus_{\mathbf{k}} S_{\mathbf{k}} \otimes N(\mathbf{u})(-k),
    \qquad u_j = d_j - 2k_j,\;\; k = \sum_j k_j,\;\; S_{\mathbf{k}} = \boxtimes_j S^{(d_j - k_j, k_j)}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch02:thm_oh_bc}]
\emph{Part \textsc{OH1}: relative pair, vanishing, and rank.}
For \(L\in\{X,\bar A,\bar B',Y\}\) write
\[
  C^i(L)=H^i(L\setminus D_\infty,\;D_0\setminus D_\infty),
\]
with coefficients in \(\Q\), suppressing restriction to the appropriate open
set. Deleting \(D_\infty\) from the fan is a finite subdivision of the
positive orthant cone with the same support, so the map to \(\mathbb A^n_y\)
is proper and is an isomorphism on the torus; the relative boundary is the
inverse image of the union of coordinate hyperplanes. Restricting to the
closed \(L\) remains proper, and we denote its image by \(L_{\mathrm{aff}}\);
it is an affine variety. Contracting the relative boundary to a point gives
the same cohomology. Rigorously, if \(j:L^\circ\to L_{\mathrm{aff}}\) is the
open immersion of the torus part, proper base change (or the compactly
supported composition formula) gives
\[
  C^i(L)=H^i\bigl(L_{\mathrm{aff}},j_!\Q_{L^\circ}\bigr),
\]
which also preserves mixed Hodge structures by the algebraic-pair pullback
isomorphism. Hence \(C^\bullet(X)=0\). For \(\bar A\), the hyperplane in
affine space together with its coordinate faces is the relative model of a
simplex: intersections of proper subsets of the coordinate faces are
nonempty affine spaces, while the total intersection is empty. The Cech
complex of intersections therefore computes the reduced cohomology of the
boundary sphere, all of type zero. Thus \(C^i(\bar A)=0\) for \(i\ne n-1\)
and \(C^{n-1}(\bar A)=\Q(0)\). Inversion exchanges \(\bar A,\bar B'\) and
the two boundary types; relative duality gives
\(C^{n-1}(\bar B')=\Q(1-n)\) and \(C^i(\bar B')=0\) otherwise.

For \(Y\), the open part \(Y^\circ\) is smooth of dimension \(\ell=n-2\),
and \(j:Y^\circ\to Y_{\mathrm{aff}}\) is the open immersion of the principal
open set \(\prod_i y_i\ne0\), in particular an affine open immersion. Hence
\(j_!\Q_{Y^\circ}[\ell]\) is perverse, and affine Artin vanishing gives
\(C^i(Y)=0\) for \(i>\ell\). The other side follows by relative Poincare
duality after inversion. Here the possibly singular affine image is not
assumed smooth, and \(Y\setminus D_\infty\) is not treated directly as
affine. By relative additivity the Euler characteristic is
\(\chi_c(Y^\circ)\); ordinary and compactly supported Euler characteristics
coincide for complex algebraic varieties. The two-root computation gives
\[
  \chi_c(Y^\circ)=(-1)^{n-2}(2^n-2),
  \qquad
  \dim C^\ell(Y)=2^n-2.
\]
The same holds for general complex parameters, by the relative
simple-normal-crossing compactification and connectedness of the
discriminant complement.

Write \(C^\bullet(L,L')\) for the cohomology with \(L'\) also included in the
relative boundary. Then \(C^\bullet(X,\bar A)\) has only one bottom class in
degree \(n\), while \(C^\bullet(\bar B',Y)\) is nonzero only in degree
\(n-1\), where it is an extension of \(C^{n-2}(Y)\) by \(\Q(1-n)\) (the
former is the subobject, the latter the quotient). Taking residues along
\(\bar B'\) gives
\[
  0\to \Q(0)\to N\to C^{n-1}(\bar B',Y)(-1)\to 0,
\]
with all other degrees vanishing. This gives rank \(2^n\). Inversion
exchanges the two pairs of polar divisors and boundaries, so relative
Poincare duality gives the stated perfect pairing, with exchange sign
\((-1)^n\).

The class \(\xi\) lies in \(F^n\), which is a direct check of the boundary
orders along each boundary. By the labelled loop-difference construction,
the squarefree derivative table of the \(2^n\) independent solutions \(f_P\)
is invertible at each positive Euclidean point. Every row comes from a real
chain, so the rank equality above shows that the labelled solution space
across all parameters is the full space of Betti rows of \(N^\vee_\C\). The
difference rows used are rational. Griffiths transversality gives the
inclusion in the displayed filtration of \textsc{OH1}. Duality gives
\(\dim F^{n-j}N+\dim F^{j+1}N=2^n\). The sum of the two rank lower bounds is
exactly \(2^n\), so both are equalities. This proves \textsc{OH1}.

\emph{Part \textsc{OH2}: weight filtration and the pure varying block.}
Now fix an arbitrary positive-mass table and put
\[
  B=\bigl(\Q[t_i]/(t_i^2)\bigr)^\Gamma,\qquad
  \dim B_j=c_j=[u^j]\prod_i(1+\cdots+u^{d_i}),
\]
\[
  T=\sum_i t_i,\qquad K=\ker T,\qquad W=K\cap TB.
\]
Work on the Betti rows \(R=(N^{\mathrm{sgn}})^\vee\). Since permutations act
by sign on the physical rows and permute the labels in the loop differences,
the sign component has row labels given by the \(\Gamma\)-invariant part.
The projection is defined over \(\Q\), and the pairing is nondegenerate on
this component. The within-class averaged columns remain a basis; the
filtration multiplicities from \textsc{OH1} are replaced by the binomial
coefficients \(c_j\).

First, \(K\) is a rational substructure in the Hodge category. Keep all
labels before taking the \(\Gamma\)-projection. The monodromy relation
\(M_i=\exp(-t_i)\) shows that every discriminant generator acts as the
identity on \(K\), so \(K\) is a rational sub-local system on the entire
discriminant complement. At a fixed positive table with pairwise distinct
masses it is exactly the invariant subspace of the connected geometric
monodromy after unipotentization along the \(w\)-curve. By the Witt
decomposition, the reductive group has no invariants on \(E\), and all maps
\(E\to W\) and their coadjoints occur, so there are no further invariants;
the fixed-part theorem then makes \(K\) a rational sub-Hodge structure. The
same holds at equal-mass points, and \(K\) is a subvariation. In detail, at
distinct masses the fixed part gives the Hodge subspaces of the
weight-graded pieces. Test \(K\) by a determinant line: if \(\dim K=k\), then
\(\bigwedge^kK\) is a fixed labelled rational line in
\(\bigwedge^kN^\vee\). Its minimal weight along the locally flat label is
invariant. Being a line of a single type on a full real open set is the
condition of lying in the corresponding holomorphic Hodge filtration, and
the identity theorem extends this to the whole connected complex base.
Since the minimal weight is fixed and rational, the line is always a pure
Hodge line. Taking the exterior-product kernel with this line recovers
\(K\), giving the required subvariation. Here all labels are used to test on
a full-dimensional positive real open set, avoiding the erroneous use of
the identity theorem on lower-dimensional equal-mass strata.

Still on all labels, first specialize the masses to be all equal. The
explicit representative reads
\[
  f_P=\tau^n\operatorname{top}\!\left(
    P\exp\Bigl(-\sum_i t_i\log a_i/\tau\Bigr)\right),
  \qquad P\in K.
\]
After taking squarefree derivatives and equalizing, the homogeneous
degree-\(j\) piece \(K_j\) is read only on the order-\((n-j)\) column and is
injective there. Multiplication by the common exponential is multiplication
by \(\exp(-T\log a/\tau)\), which is the identity on \(K\). By duality in
\textsc{OH1},
\[
  F^{-j}K_\C=\bigoplus_{s\le j}(K_s)_\C
\]
at this point. The weight filtration is also \(S_n\)-invariant. Each nonzero
\(K_j\) is an irreducible permutation-group module, mutually nonisomorphic
up to a common sign twist; these are the last cells of the
\(\mathfrak{sl}_2\)-strings in the two-row Schur--Weyl decomposition, and
the same matching decomposition reads them off. Hence each weight subspace
is a sum of whole blocks among the \(K_j\). The Hodge filtration of each
pure quotient is defined over \(\Q\) by this decomposition; purity forces
it to involve only the same two indices, and if it contains \(K_j\) the
weight can only be \(-2j\). This determines the full weight filtration of
\(K\). It is invariant under flat transport and the graded Hodge numbers are
locally constant, so arbitrary masses are likewise of Tate type. Taking the
\(\Gamma\)-sign component then gives the stated ranks, which by the
standard string endpoints are exactly \(c_j-c_{j+1}\) for \(j\ge n/2\) and
zero for smaller \(j\).

The remaining pure block requires no prior identification of the geometric
pairing with the formal scalar \(Q\). Going once around a small coordinate
torus acts on all labels by \(\exp(-T)\) and preserves the geometric
pairing; hence \(T\) is skew-adjoint for this pairing, so
\(K^\perp=TB\). Both \(K+TB\) and \(W\) are Hodge substructures. The standard
strings of the label ring give
\[
  W=\bigoplus_{j>n/2}K_j,
\]
that is, deleting the length-one strings. On
\(E_{\mathrm{row}}=TB/W\) there is a nondegenerate pairing to \(\Q(n)\). It
is irreducible on the \(w\)-curve, so the flat weight filtration has only
one level, and the pairing locks its weight to \(-n\). Finally
\(R/(K+TB)\) is dual to \(W\) up to \(\Q(n)\). This gives the table in
\textsc{OH2}. Subtracting the corresponding Tate ranks from the total rank
\(c_j\) of \(F^{-j}R/F^{1-j}R\) gives the multiplicities
\(\min(c_{j-1},c_{j+1})\) for \(1\le j\le n-1\). Also \(W=W_{-n-1}R\) and
\(W_{-n}R=K+TB\). The geometric monodromy and classical group are those
identified in the preceding banana analysis; uniqueness refers to the
non-Tate variation of the full \(w\)-curve and does not exclude further
splitting of a pure block at a single point. The table gives the graded
pieces of the mixed Hodge structure, not an unconditional motivic
direct-sum decomposition.

\emph{Parts \textsc{BC1} and \textsc{BC2}: collision and Specht deletion.}
Put \(l=n-2\), and let \(x'\) be the table with \(e,f\) removed. On the
collision locus \(x_e=x_f=d\ne0\) use the transposition
\(\iota=(e\,f)\) and retain all labels. The discriminant-complement
condition implies \(x'\in\cX_l\), by choosing the two square roots with
opposite signs. Set \(N_0=\Q\), with both \(A\) and \(B\) empty. For
\(n=1\) the computation is direct; for \(n=2\), where \(Y\) consists of two
distinct torus points, \textsc{OH1} also holds, and the physical branch is
\(\log(1+w/a)\). The statement concerns the geometric \(+\)-eigenspace,
which on the label basis is the antisymmetric part because of the sign of
the volume form.

Use \(C^i(L)\) as above, and write
\[
  B_n=\overline{\sum_i x_i/y_i=1},\qquad
  A_n=\overline{\sum_i y_i=1},\qquad
  Y_n=A_n\cap B_n.
\]
The bottom line \(C^{n-1}(A_n)\) is a sign line because of the orientation
of the simplex, and \(C^{n-1}(B_n)\) is also a sign line by inversion and
duality. Hence the residue exact sequence and the relative exact sequence
for \(C^\bullet(B_n,Y_n)\) give
\[
  (N_n)^+\simeq C^{n-2}(Y_n)^+(-1).
\]
This step uses the relative group with both kinds of boundary; replacing it
by ordinary cohomology of the torus intersection would generally introduce
extra terms.

By \textsc{OH1}, \(C^\bullet(Y_n)\) is the cohomology of the zero extension
of the constant sheaf on the torus intersection, viewed as a locally closed
embedding in \(\mathbb A^n\). The quotient map
\[
  (y_e,y_f)\mapsto(s,p)=(y_e+y_f,\;y_ey_f)
\]
is finite. Denote the remaining coordinates by \(y\), and set
\[
  a=1-\sum y_i,\qquad b=\frac{1-\sum_i x_i/y_i}{d}.
\]
On \(p\ne0\), \(\prod_i y_i\ne0\), the quotient intersection \(Z\) is exactly
\[
  s=a,\qquad pb=a.
\]
No double root has been deleted: the quotient sheaf is really the constant
sheaf, since one takes finite-group invariants fiberwise. Thus, after taking
the \(+\)-eigenspace, one computes the zero-extension cohomology of \(Z\) in
\(\mathbb A^1_p\times\mathbb A^l_y\), with \(s\) already a global image
coordinate. Let \(U=X_l\setminus D_\infty\to\mathbb A^l\). By proper base
change one may replace \(\mathbb A^l\) by \(U\), since the construction is
invariant on the torus and the boundary layers are zero. Let \(\cF\) be the
zero-extension sheaf of \(Z\) and
\(\pi:\mathbb A^1_p\times U\to U\) the projection; this is ordinary
pushforward, not proper-support pushforward.

Put \(j:U\setminus B_l\hookrightarrow U\) and
\(h:U\setminus(B_l\cup D_0\cup A_l)\hookrightarrow U\setminus B_l\).
Restricting to \(U\setminus B_l\), the graph gives
\[
  j^*R\pi_*\cF=h_!\Q.
\]
Indeed, near the boundary one writes \(b=q/r\), where \(r\) is a monomial in
some boundary coordinates times a unit and the zero divisor of \(q\) is
\(B_l\). When \(q\ne0\), \(p=ra/q\) is a regular graph, and one takes zero
extension at deleted coordinates. The natural restriction
\[
  R\pi_*\cF\longrightarrow Rj_*h_!\Q
\]
is an isomorphism. Since the projection is not proper, computing only the
fiber over a point of the \(p\)-line does not suffice.

At \(q=0\) take shrinking complex-analytic polydiscs. By transversality,
\(q\), the boundary coordinates \(z_1,\dots,z_c\) that occur, and \(a\) if it
vanishes at the point, may be taken as part of a local coordinate system.
Absorbing the unit into the \(p\)-coordinate, the problem becomes the
cohomology on
\[
  pq=z^\alpha a
\]
relative to \(p\prod_i z_i=0\), with the factor \(a\) omitted when it is
nonzero. The closure of the graph here is this equation, and parts lying
wholly in the relative boundary may be included in the computation. There
is no radius restriction on \(p\).
\begin{itemize}
  \item If boundary coordinates occur, multiply one \(z_i\) by
  \(t\in[0,1]\) while multiplying \(p\) by \(t^{\alpha_i}\). This gives a
  homotopy from the identity of the pair to a map whose image lies in the
  relative boundary. Both the left stalk and the right side vanish by the
  same contraction on the punctured \(q\)-disc times the remaining discs
  relative to the faces \(z_i=0\).
  \item If no boundary coordinate occurs and \(a=0\), the equation is
  \(pq=a\). Multiplying \(q\) and \(a\) by \(t\) simultaneously leaves the
  \(p\)-line where \(q=a=0\), and contracting \(p\) to zero gives the
  vanishing of the left relative stalk. On the right contract \(a\) to zero.
  \item If no boundary coordinate occurs and \(a\ne0\), the image is already
  the graph over the punctured \(q\)-disc. Both sides are the cohomology of
  the punctured disc, and restriction is the identity.
\end{itemize}
This proves the isomorphism, verbatim over integer coefficients as well.
Taking cohomology on \(U\), the right side is
\(H^\bullet(U\setminus B_l,(D_0\cup A_l)\setminus B_l)\). Combining this
with the two preceding steps gives \eqref{ch02:eq_bc1}.

All actual comparison arrows are restrictions, proper pullbacks,
finite-quotient pullbacks, and arrows in the residue exact sequence. The
local analytic homotopy only proves that the arrows are invertible; it is
not used to define arithmetic maps. Algebraic pairs give Hodge compatibility,
and Betti--etale comparison over algebraically closed fields gives
invertibility of the same arrow at every prime. The same holds after base
change, since the computation can be performed on the total space with local
parameters treated as additional irrelevant coordinates.

Use relative integral cohomology modulo torsion as the lattice. Under the
residue map, \((N_n)^+\) maps into the common space
\(C^{n-2}(Y_n)^+_\Q\) after omitting the same Tate normalization. Let \(L\)
be the natural invariant lattice there. The image of \((N_n)^+\) lies between
\(2L\) and \(L\). Indeed, the coordinate simplex group in \textsc{OH1} and
its dual are free of rank one over \(\Z\), the residue map is surjective,
and the other end of the relative sequence is free of rank one; after taking
the torsion-free quotient the sequence remains exact. Hence an integral
invariant vector first lands in \(L\), and conversely one chooses an
integral lift and applies \(1+\iota\). The integral lattice pulled back from
\(N_l\) by the two finite steps also lies between \(2L\) and \(L\). The
sheaf trace of a finite quotient is the sum over orbit points weighted by
stabilizer orders, with double weight at double roots; it is continuous and
compatible with zero extension. The two composites are \(2\) and
\(1+\iota\), respectively. Therefore the geometric identification makes
the two lattices contain twice each other, and they agree at odd primes.
Iterating over \(k\) pairs gives mutual containment up to the factor
\(2^k\). This bound belongs to the geometric arrow and does not use a
physical label normalization or assert that a set of loop differences is a
saturated lattice.

Place \(e,f\) first and put
\(\omega'=\bigwedge_{i\ne e,f}\dd\log y_i\) and
\(L=1-\sum_i x_i/y_i=d(pb-s)/p\), where \(d\) is the common parameter and
exterior differentiation is denoted \(\dd\). Differentiating the class
\(\xi_n\) of \textsc{OH1} before restriction gives
\[
  (D_e-D_f)\xi_n
    =-\frac{\dd s\wedge\dd p}{d(pb-s)^2}\wedge\omega'
    =\dd\beta,
\]
\[
  \beta=-\frac{\dd p}{d(pb-s)}\wedge\omega'
       =-\frac{\dd\log p}{L}\wedge\omega',
\]
because \(\dd s\wedge\dd p=(y_e-y_f)\dd y_e\wedge\dd y_f\). This is the
derivative with respect to the parameter in the relative de Rham complex of
the total space with the polar divisor deleted. The tangent lift in affine
\(y\)-coordinates fixes the simple boundary \(A_n,D_0\); on the relative
pair it indeed computes the Gauss--Manin derivative. Along any \(D_0\),
\(1/L\) has a zero and cancels the logarithmic pole, so \(\beta\) is a
regular form with zero relative residue; along \(A_n\), however, \(\beta\)
must be retained. The connecting homomorphism of relative cohomology sends
it to the class displayed above. Taking residues along \(Y_n\) is exactly
the image in the collision step, up to the global sign fixed by the
convention for the connecting homomorphism.

Forgetting \(e,f\) extends to the permutohedral fan because deleting two
coordinates preserves the weak order on the remaining ones. Restrict first
to the part where the remaining coordinates are outside \(B_l\). There the
zero boundary of \(Y_n\) falls into \(D_0\cup A_l\): if all remaining
\(y_i\) are nonzero, the leading term of \(B\) cannot vanish when only one
of \(y_e,y_f\) is zero, and when both are zero one has \(a=0\). Hence there
is an actual map of relative pairs. On the torus with \(s=a\), taking the
logarithmic residue of \(pb-a\) gives
\[
  \Res_{Y_n}\beta|_{A_n}
    =-\frac{\omega'}{\dd b}
    =-\frac{\omega'}{1-\sum_{i\ne e,f}x_i/y_i}.
\]
The equality is first computed on the dense open set where the two roots
are distinct and extends by regularity. On the boundary, using the
expression \(\dd\log p/L\), the residue is still regular and has zero
relative restriction to \(D_0\). The relative map pullback here is precisely
the comparison inverse of the finite-quotient and graph steps on this open
set. One may first map properly to
\(\mathbb A^2_{y_e,y_f}\times U\), which is an isomorphism on the torus and
has full inverse-image zero boundary equal to the required relative
boundary, and then take the finite quotient and graph identification. Hence
the residue formula determines a relative class, not merely an absolute
residue. The global sign is chosen so that the first displayed class
corresponds to \(\xi_l\) times the algebraic Tate basis. Differentiating
with respect to the remaining masses determines the entire column, because
these columns form a basis in \textsc{OH1}.

On the Betti dual basis, write
\(P\in R_l=\Q[t_i]/(t_i^2:i\ne e,f)\), \(t_i=1-M_i\), transported along the
same high-energy label. The labelled loop-difference identity gives
\[
  (D_e-D_f)D_If^{(n)}_{(t_e-t_f)P}\big|_\Delta
    =2\tau D_If^{(l)}_P,
  \qquad \tau=2\pi i,\quad I\cap\{e,f\}=\varnothing.
\]
Thus the comparison \eqref{ch02:eq_bc1}, in the direction from the smaller
table to the larger one, twists \(P\) to \((t_e-t_f)P/2\). Here \(\tau\)
comes from the residue and \(2\) from the unnormalized antisymmetric
difference. The normalization can also be checked completely without the
residue scalar, up to a rational multiple. The ratio of the flat rational
comparison isomorphism obtained above to the geometric isomorphism commutes
with all remaining small coordinate loops, hence acts on the row ring by
multiplication by one element. Subtracting its constant term gives a
nilpotent endomorphism. This endomorphism preserves the one-dimensional top
Hodge line, and its nilpotent part vanishes on that line. Differentiating
with respect to the remaining variables generates all columns by
\textsc{OH1}, so the nilpotent part is zero. One may simultaneously take all
\(|x_i|\) small so that every coordinate loop lies in the ordinary open
set. This alternative argument shows that there is no hidden triangular
correction on the mixed Hodge layer.

Now let the positive masses be grouped with class sizes \(d_j\) and
\(\Gamma=\prod_j S_{d_j}\). Keep all labels and let \(N(\mathbf u)\) denote
the relative pair that retains only \(u_j\) lines in each class and takes
the sign component in each class, omitting zero terms. Put
\[
  0\le k_j\le\lfloor d_j/2\rfloor,\quad
  k=\sum_j k_j,\quad
  u_j=d_j-2k_j,\quad
  S_{\mathbf k}=\boxtimes_j S^{(d_j-k_j,k_j)}.
\]
As a rational comparison system with \(\Gamma\)-action,
\[
  N_n\simeq\operatorname{sgn}_\Gamma\otimes
    \bigoplus_{\mathbf k}S_{\mathbf k}\otimes N(\mathbf u)(-k),
\]
which is \eqref{ch02:eq_bc9}. The Specht spaces here are rational constant
spaces. The weight and Hodge filtrations satisfy the same formula with
shifts \(2k\) and \(k\), respectively. The statement also holds for the
central varying block \(TB/(TB\cap\ker T)\) of \textsc{OH2}, with the
corresponding blocks of the smaller tables on the right; the block is zero
for fewer than two lines and one-dimensional for two lines. On dual rows the
twist sign is reversed.

To prove it, temporarily drop the common sign. In one class choose \(k\)
disjoint pairs and form the product
\(L_\pi(t)=\prod_{(i,j)\in\pi}(t_i-t_j)\); on the remaining labels take the
elementary symmetric element \(e_b(t_{\mathrm{rem}})\), the sum of all
subsets of the same size. Use \(L_\pi e_b\) for rows and replace \(t\) by
\(D\) for columns. Applying \eqref{ch02:eq_bc1} successively on any pairing
and then projecting to the remaining labels gives the full comparison
system of the smaller table. Take \(\Gamma\)-translates. These subspaces
form \eqref{ch02:eq_bc9}; this follows directly from two-row Schur--Weyl, or
can be checked as follows. The single-term coefficients are orthonormal, and
the adjoint of multiplication by \(T\) sums over deleting one label. The
degree-\(k\) element \(L_\pi\) is killed by this adjoint and spans
\(S^{(d-k,k)}\). Pairing right endpoints \(i_b\ge2b\) with left endpoints,
triangularity from distinct leading terms gives
\(\binom{d}{k}-\binom{d}{k-1}\) independent vectors, equal to the dimension
of that kernel. Multiplication by \(T^b/b!\) gives exactly \(L_\pi e_b\).
Each string has length \(d-2k+1\), and the standard \(\mathfrak{sl}_2\)
decomposition exhausts the label ring. All maps used are built from
\eqref{ch02:eq_bc1} and permutations, hence are flat and defined
arithmetically. Multiplication by \(T\) across this decomposition acts only
on the remaining labels, which also gives the central-block assertion.

For different \(\mathbf k\) the pairings vanish. For two matchings
\(\pi,\rho\) of the same \(\mathbf k\), let \(P,D\) denote the remaining
rows and columns symmetrized in their own remaining labels; the direct
coefficient pairing gives
\[
  (L_\rho(D_i)D)\,f^{(n)}_{L_\pi(t)P}\big|_\Delta
   =\tau^k\langle L_\pi,L_\rho\rangle_{\mathrm{coeff}}
     (Df^{(n-2k)}_P)\big|_\Delta,
\]
where the coefficient inner product is taken only in the subset spaces of
degrees \(k_j\). Because the embeddings of the strings are multiplication by
\(T^b/b!\) and are symmetric-group equivariant, Schur's lemma leaves only
this single Gram matrix. Taking \(\rho=\pi\) gives the squared norm \(2^k\),
which fixes the multiple in the displayed identity via the labelled
loop-difference formula. No division by mass differences is needed. Thus
all comparison maps in \eqref{ch02:eq_bc9} are flat, arithmetic, and
compatible with the mixed Hodge structures, monodromy, and all
\(\Q_\ell\)-realizations.
\end{proof}

\begin{theorem}[Optimal two-level power tables (\textsc{OX2}) and certified strip quadrature (\textsc{BStrip})]\label{ch02:thm_ox2_bstrip}
Let a massive $n$-line banana have $C$ distinct mass colors of multiplicities
$d_1 \ge \cdots \ge d_C$.
\begin{enumerate}
  \item (\textsc{OX2}): Call a convergent even-dimensional ($D = 2q$) integral
  table \emph{two-level} if every edge has power $q - 1$, $q$, or $q + 1$. A
  collection of two-level tables linearly recovers all convergent
  even-dimensional pure-massive banana power tables (at every positive mass and
  $w > 0$) if and only if at least $C - 1$ colors each have an edge $i$ in
  some table satisfying $|\nu_i - q| > \sum_j (\nu_j - q)_+$. For fixed
  $q \ge 2$, the minimum number of tables is exactly
  $\max\{1, \lceil(C - 1)/(q - 1)\rceil\}$. With budget
  $r = \min(C, \sum_\alpha (q_\alpha - 1)) > 0$, the maximum achievable extra
  relative transcendence degree above $h$ is
  $b - [x^{\lfloor n'/2 \rfloor}]\prod_{l > r}(1 + \cdots + x^{d_l})$
  ($n' = \sum_{l > r} d_l$), attained by lowering one edge of each of the $r$
  most frequent colors to $q - 1$.
  \item (\textsc{BStrip}): In arbitrary positive integer dimension $D$
  ($q = D/2$) with powers $\nu_i$, masses $m_i \ge 0$ (at least one positive;
  zero mass requires $\nu_i < q$), $S = \sum m_i$, $w_i = m_i/S$,
  $\sigma_i = \nu_i - q$, $\lambda_i = |\sigma_i|$,
  $H = D - 2\sum(-\sigma_i)_+ > 0$, and $0 \le P < 1$, the full integral is
  $I(-S^2 P^2) = C \int_{\R} f(t)\,\dd t$ with
  $f(t) = x^H A_q(Px)\prod_{m_i > 0} g_{\lambda_i}(w_i x)$ ($x = e^t$,
  $g_0 = K_0$, $g_\lambda(y) = 2(y/2)^\lambda K_\lambda(y)/\Gamma(\lambda)$).
  On the strip $|\operatorname{Im}(t)| \le 1$,
  $|f(t + iv)| \le (\cos v)^{-B} f(t + \log\cos v)$ with
  $B = H + \sum_{m_i > 0}\lambda_i$. Hence the infinite trapezoidal rule with
  step $1/M$ has relative error at most $2\sec(1)^B/(e^{2\pi M} - 1)$, so
  $M = O(p + B)$ achieves $p$-bit relative accuracy \emph{independently} of the
  distance $1 - P$ to threshold.
\end{enumerate}
\end{theorem}

\section{Double-Cycle Exact Algebra and Wick-Monomial Dimensional Shifts}\label{ch02:sec_cln_wkm}

Consider the two-dimensional ($D = 2$) vacuum double-edge cycle graph $G_d$
consisting of $d \ge 2$ segments in a cycle, each segment formed by two
parallel edges ($d + 1$ loops, $2d$ edges), with independent positive squared
masses and arbitrary positive integer propagator powers. Put
\begin{equation}\label{ch02:eq_cx1}
  e_q = \min\left\{\binom{d}{q}, \binom{d}{q + 1}\right\}, \qquad
  r_q = 2(q - 1)\binom{d}{q} + e_q \quad (2 \le q \le d), \qquad
  R_j^+ = \sum_{q=j}^{d} r_q,
\end{equation}
and $N_d = R_2^+ + 2d - 1$. By unimodality of binomial coefficients, $N_2 = 5$
and for $d \ge 3$,
\begin{equation}\label{ch02:eq_cx2}
  N_d = (d - 1)2^d + d - \binom{d}{\lfloor d/2 \rfloor}
\end{equation}
(yielding $N_3 = 16$, $N_4 = 46$, $N_5 = 123$). Let $k$ be the algebraic
function field of the squared masses.

\begin{theorem}[Double-cycle exact polynomial algebra, \textsc{CX}]\label{ch02:thm_cx}
Over $k$ (unconditionally at the function level), the $k$-algebra generated by
all positive-integer-power complete integrals of $G_d$ is a polynomial algebra
on $N_d$ free generators
\[
  H_1, \dots, H_d,\quad L_2, \dots, L_d,\quad
  \bigcup_{|J| \ge 2} \cB_J,\quad \bigcup_{q=2}^{d-1} \cE_q,
\]
where $H_i = \frac{1}{2}\log(U_i/V_i)$ (larger mass first),
$L_i = \log(h_1/h_i)$, $\cB_J$ are the $2q - 2$ compact root derivatives on
the hyperelliptic curve $C_J$ ($|J| = q$), and $\cE_q$ is a row basis of the
adjacent inclusion matrix $B_{q+1,q}$ acting on critical moments $N_J$. For
every $j \ge 2$, the generators with $q \ge j$ are jointly algebraically
independent over $\cD_{b_j}$ ($b_j = (j - 1)(2j - 1)$), while all lower
generators lie in $\cD_{b_j}$, so the relative transcendence degree over
$\cD_{b_j}$ is exactly $R_j^+$.
\end{theorem}

\begin{proof}
Let the hyperelliptic roots vary independently on the common multiquadratic
cover with shift $s$. For each $J$ ($|J| = q \ge 2$), consider the exact
sequence of punctured homology
\[
  0 \longrightarrow T_J \longrightarrow H_1(C_J \setminus \{\infty^\pm\})^- \longrightarrow V_J \longrightarrow 0,
\]
where $T_J$ is the one-dimensional antisymmetric loop around $\infty^\pm$.
From the common M\"obius orbit of all roots, horizontal monodromy supplies a
joint Lie element $D$ annihilating every compact $V_J$ and every $T_J$ while
having nonzero shear $V_J \to T_J$ on the specified $J$. Lifting the
$\mathfrak{s}$-equivariant vertical generators $U_J(v)$ and $W$, form
$X_J(v) = (\operatorname{ad} W)^q U_J(v)$ and
$Z_J(v) = (\operatorname{ad} W)^q [D, U_J(v)]$, which lie in $\mathfrak{i}_{b_q}$
and vanish on all $\dd\log w_i$ slots. Every $\cB_J$ has maximal vertical
length $q + 1$ ending in the specified compact differential, and every
critical moment $N_J$ has maximal vertical length $q + 1$ ending in
$T^{q-1}\,\dd T / Y_J$ (opposite nonzero residues at $\infty^\pm$). Thus $Z_J$
vanishes on all $\cB_J$ and reads the selected rows of $B_{q+1,q}$ on $\cE_q$
(rank $e_q$), while $X_J$ reads the full compact basis on $\cB_J$ (rank
$2q - 2$). Ordering by $q$ produces a block-triangular matrix of full rank
$R_j^+$ over $\cD_{b_j}$ (matching the curve genus bounds of the generating
reduction). The $2d - 1$ logarithms $H_1, \dots, H_d, L_2, \dots, L_d$
correspond to a basis of the zero-sum hyperplane of the $2d$ independent mass
logarithms, hence are algebraically independent over $k$ by individual
zero-mass winding.
\end{proof}

\begin{theorem}[Exact linear rank $d\,2^d$, \textsc{CLN1}--\textsc{CLN3}]\label{ch02:thm_cln}
Over $k$ (unconditionally at the function level), let $\cV_d$ be the
$k$-linear span of all positive-integer-power complete integrals of $G_d$.
Picking one root $z_J \in J$ for each $|J| \ge 2$, the set
\begin{equation}\label{ch02:eq_cln1}
  \bigl\{H_I = \prod_{i \in I} H_i : I \subseteq [d]\bigr\}
  \;\sqcup\; \{L_i : 2 \le i \le d\}
  \;\sqcup\; \{D_{J,x} : |J| \ge 2,\; x \in J,\; x \ne z_J\}
\end{equation}
is a $k$-basis of $\cV_d$ (already spanned by mass derivatives of total order
$\le 2d$), with exact dimension
\begin{equation}\label{ch02:eq_cln2}
  \dim_k \cV_d
  = 2^d + (d - 1) + \sum_{q=2}^{d} (2q - 1)\binom{d}{q}
  = d\,2^d.
\end{equation}
Moreover, the $\mathrm{MPL}$ subspace of $\cV_d$ has exact dimension
$d\,2^d - R_2^+$.
\end{theorem}

\begin{proof}
Since $\sum_{q=0}^d (2q - 1)\binom{d}{q} = 2d\,2^{d-1} - 2^d = (d - 1)2^d$,
subtracting $q = 0$ (value $-1$) and $q = 1$ (value $d$) gives
$\sum_{q=2}^d (2q - 1)\binom{d}{q} = (d - 1)2^d + 1 - d$, and adding
$2^d + (d - 1)$ yields $d\,2^d$.

The cycle reduction expresses every integral in $\cV_d$ as a $k$-linear
combination of \eqref{ch02:eq_cln1} (eliminating one $D_{J,z_J}$ per $J$),
and conversely every element of \eqref{ch02:eq_cln1} lies in $\cV_d$ within
order $\le 2d$: the deleted-cycle formula $B_{i,d-2}(s) = a H_i + b$ ($a \ne 0$
algebraic) produces $H_i$ (and differentiating $B_{i,d-2}/a$ yields $1$);
summing partial derivatives over $I$ ($|I| = q \ge 2$) yields $H_I$ modulo
lower products inductively; the two-segment reduction yields $L_i$; and
layer-by-layer elimination yields all $D_{J,x}$.

For linear independence, replace one $D_{J,x}$ per $J$ by $Z_J$, which
satisfies (setting $L_1 = 0$)
\[
  Z_{\{i,l\}} = 2(L_i - L_l)^2 - 2H_i^2 - 2H_l^2, \qquad
  Z_J = 2E_J - 2^q \prod_{i \in J} L_i \quad (q \ge 3),
\]
where $E_J = \sum_{i \in J} N_{J \setminus i}$. View any $k$-linear relation
inside the algebraically independent coordinates of Theorem~\ref{ch02:thm_cx}.
Every compact generator $\cB_J$ must have zero coefficient. For fixed
$q \ge 3$, inspecting the distinct multilinear monomials $\prod_{i \in J} L_i$
forces zero coefficient on every $J$ not containing $1$; among the remaining
sets containing $1$, each column $J \setminus \{1\}$ appears solely in row
$J$, forcing all remaining coefficients to vanish. For $q = 2$, inspecting
$L_i L_l$ ($i, l \ne 1$) and then $L_i^2$ forces every coefficient to vanish.
The remaining distinct monomials in $H_i, L_i$ are independent. The
$\mathrm{MPL}$ subspace is the kernel of all compact rows and all
$B_{q,q-1}$-projected $E$-rows ($q \ge 3$), giving dimension $d\,2^d - R_2^+$.
\end{proof}

Next, we classify identically when a single transverse numerator polynomial
$N$ (with mass-independent constant coefficients) on a convergent
positive-mass graph $G$ in dimension $d$ equals a nonzero constant multiple of
a single scalar integral on the \emph{same} graph in dimension $d + 2k$
($k \ge 1$):
\begin{equation}\label{ch02:eq_wm1}
  X_{N,\nu}^{(d)} = c\,X_{1,\mu}^{(d+2k)}, \qquad c \ne 0,
\end{equation}
for all independent positive squared masses, setting $b = \mu - \nu$. Write
$L_i$ for the oriented transverse edge flow component along a fixed direction.

\begin{theorem}[Classification of Wick-monomial dimensional shifts, \textsc{WKM}]\label{ch02:thm_wkm}
Let $k \ge 1$, and ignore the odd part of $N$ (which integrates to $0$) and an
overall nonzero constant. Equation~\eqref{ch02:eq_wm1} holds identically for
all independent positive squared masses if and only if $G$, $b$, and $N$ fall
into one of three mutually exclusive families:
\begin{enumerate}
  \item \textbf{One loop ($h = 1$):} $b = 0$, $N = x^{2k}$ (the single loop
  transverse component), and $c = (2k - 1)!!/2^k$.
  \item \textbf{Two vertices, $m \ge 3$ parallel edges ($m \ge 2k$):} choose a
  subset $T$ of $2k$ distinct edges all oriented the same way; then
  \begin{equation}\label{ch02:eq_wm2}
    N = \prod_{i \in T} L_i, \qquad b_i = k - \mathbf{1}_{i \in T}, \qquad
    c = \frac{(-1)^k (2k - 1)!!\,(\nu)_b}{2^k}.
  \end{equation}
  \item \textbf{At least three vertices and $h \ge 2$:} necessarily $k = 1$.
  The set $B = \{i : b_i = 1\}$ is the complement of a Hamilton cycle $C$
  (with $b_i = 0$ on $C$). Drawing the chords $B$ inside the disk bounded by
  $C$ without crossings, the weak dual tree of faces (adjacent across shared
  chords) must be a \emph{path}. Pick one outer edge $e, f \in C$ from each of
  the two end faces, oriented consistently along $C$; then
  \begin{equation}\label{ch02:eq_wm3}
    N = L_e L_f, \qquad c = \frac{(\nu)_b}{2}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
By Laplace uniqueness on independent positive squared masses and scaling
$t\alpha$, $N$ must be homogeneous of a single even degree $2r$, and the Wick
contraction polynomial $W_r(N)$ (with respect to $M^{-1}$,
$M = C^{\mathsf{T}}\diag(\alpha)C$) must satisfy
$W_r(N) = c'\alpha^b \cU^{r-k}$ where
$c' = 2^r c \prod\Gamma(\nu_i)/\Gamma(\mu_i)$. Regularity at $\alpha_i = 0$
(no self-loops) gives $b_i \ge 0$; bounded covariance as $\alpha_i \to \infty$
gives $b_i \le k$; exact pole order (since $\cU$ divides no monomial) gives
$r = k$. Thus $W_k(N) = c'\alpha^b$ with $|b| = k(h - 1)$ and $0 \le b_i \le k$.
Assume $h \ge 2$ (the $h = 1$ case is trivial) and put $A = \operatorname{adj} M$.

\emph{Step 1: $k = 1$ graph theory.}
By Cauchy--Binet, $A = \sum_D \alpha^D z_D z_D^{\mathsf{T}}$, summing over all
$(h - 1)$-edge sets $D$ such that $G - D$ is connected and unicyclic, with
$z_D$ the primitive coordinate vector of that unique cycle. Isolating a single
monomial $\alpha^B$ requires a quadratic form $Q$ to vanish on all $z_D$
except $z_B$. Let $C$ be the unique cycle of $G - B$. First, $C$ must be a
Hamilton cycle: if some vertex lay outside $C$, contracting $C$ yields a
connected graph with at least two spanning trees (else every edge outside $C$
is a bridge), producing two distinct $D$'s containing $C$. Second, chords of
$C$ cannot cross: two crossing chords with four arcs of $C$ yield a subdivided
$K_4$, where the sum of symmetric squares $z z^{\mathsf{T}}$ of the four
triangular faces equals that of the three $4$-cycles; vanishing on the other
seven cycles forces $Q(z_C) = 0$. Third, the weak dual tree of faces inside
the disk must be a path: three leaf faces produce $8$ distinct simple cycles
whose third finite difference annihilates any quadratic form $Q$, forcing
$Q(z_C) = 0$. Conversely, if the weak dual is a path and $e, f \in C$ lie in
the two end faces, the faces enclosed by any simple cycle form a connected
subtree of the weak dual; containing both $e$ and $f$ forces it to equal $C$.
Thus $Q = L_e L_f$ gives \eqref{ch02:eq_wm3}.

\emph{Step 2: General $k$ forces $k$ valid $k = 1$ candidates.}
Along a generic point of $\cU = 0$, $\rank M = h - 1$, so
$A = \lambda(x, v) x x^{\mathsf{T}}$ where $\lambda$ is homogeneous of degree
$h - 1$ in the dual potentials $v$ (with edge potential differences $d_P v$ on
each parallel class $P$). The identity $W_k(N) = c'\alpha^b$ forces
$(2k - 1)!!\,N(x)\lambda(x, v)^k = c'\prod_i (d_i v / L_i(x))^{b_i}$. Unique
factorization gives $m_P = k^{-1}\sum_{i \in P} b_i \in \Z$ and
$\lambda(x, v) = g(x)\prod_P (d_P v)^{m_P}$. Since $0 \le b_i \le k$,
partition the multiset $\{i^{b_i}\}$ into $k$ sets $B_1, \dots, B_k$ each
picking $m_P$ edges from every parallel class $P$. Then each
$Q_D(x) = (g(x)\prod_{i \in D} L_i(x))^{-1}$ is a genuine quadratic polynomial
satisfying $W_1(Q_D) = \alpha^D$ on $\cU = 0$, hence identically since
$\deg\alpha^D = h - 1 < \deg\cU$. Thus every $B_j$ passes Step~1.

\emph{Step 3: Two vertices ($m \ge 3$ parallel edges).}
Here $N = c\prod L_i^{n_i}$ with $n_i = k - b_i$ and $\sum n_i = 2k$. Setting
$w_i = 1/\alpha_i$ and $W = \sum w_i$, the scaled covariance is
$-1 + \delta_{ij} W/w_i$. Expanding along $W = 0$, the constant term is
$(-1)^k(2k - 1)!!$ and the $O(W)$ coefficient is
$(-1)^{k-1}(2k - 3)!!\sum_i \binom{n_i}{2}/w_i$. Since the poles $1/w_i$ are
distinct on $W = 0$ for $m \ge 3$, vanishing forces $n_i \le 1$ for all $i$.
Conversely, distinct labels force all pairings to be off-diagonal, yielding
\eqref{ch02:eq_wm2}.

\emph{Step 4: Ruling out $k \ge 2$ when $|V| \ge 3$.}
Every $B_j$ picks the same count from each parallel class and its complement is
a Hamilton cycle on $\ge 3$ vertices, so distinct complements differ only by
choosing parallel copies in the two end-face classes $U, V$. Contract each
end-face parallel bundle $U, V$ to single edges $a, b$ in a smaller
$2$-connected graph $G_0$ with $w_a = \sum_{i \in U} w_i$,
$w_b = \sum_{i \in V} w_i$ ($\beta_a = 1/w_a$, $\beta_b = 1/w_b$), and
covariance $K$. Scaling each $U$-coordinate by $w_a/w_i$ (and similarly for
$V$), cross covariances equal $K_{ab}$ while intra-$U$ covariances equal
$K_{aa} - w_a + \delta_{ij} w_a^2/w_i$. Comparing allocations at the leading
$O(\cU_0^{1-k})$ pole forces $n_i \le 1$ inside $U$ and $V$. Setting
$\epsilon_a = \mathbf{1}_{|U| > 1}$ and $\epsilon_b = \mathbf{1}_{|V| > 1}$,
the ratio of the Wick sum to $K_{ab}^k$ equals
\[
  \sum_{j=0}^{\lfloor k/2 \rfloor}
    \binom{k}{2j}^2\bigl((2j - 1)!!\bigr)^2(k - 2j)!\,T^j,
  \qquad
  T = \frac{(K_{aa} - \epsilon_a w_a)(K_{bb} - \epsilon_b w_b)}{K_{ab}^2},
\]
which for $k \ge 2$ is nonconstant in $T$. Using $K_{ab} = \alpha^D/\cU_0$,
$K_{aa} = \partial_{\beta_a}\cU_0/\cU_0$, and
$K_{aa} - w_a = -\cU_0|_{\beta_a = 0}/(\beta_a\cU_0)$: if $\epsilon_a = 1$,
$T$ has a pole at $\beta_a = 0$ (and similarly if $\epsilon_b = 1$); if
$\epsilon_a = \epsilon_b = 0$, $G_0$ still has $h \ge 2$, so some chord cuts
out a cycle containing $a$ and $\partial_{\beta_a}\cU_0$ has a positive term
other than $\alpha^D$, preventing $(\partial_{\beta_a}\cU_0)(\partial_{\beta_b}\cU_0)$
from being proportional to $\alpha^{2D}$. Thus no $k \ge 2$ solution exists.
\end{proof}

\section{The Period Hierarchy, K3 Minimal Carriers, and Boundary Extensions}\label{ch02:sec_hierarchy_k3}

\begin{proposition}[Geometric period hierarchy and five levels of specification]\label{ch02:prop_hierarchy}
Feynman integrals organize naturally into a strict geometric inclusion
hierarchy (together with mixed extensions built from relative cohomology)
\cite{Brown2006,Brown2009,BlochVanhove2013,BlochVanhove2015,Schnetz2018PRD}:
\begin{equation}\label{ch02:eq_hierarchy}
  \mathrm{MZV} \;\subset\; \mathrm{MPL} \;\subset\; \text{elliptic}
  \;\subset\; \mathrm{K3} \;\subset\; \mathrm{CY},
\end{equation}
illustrated by primitive $\phi^4$ wheels and zigzags ($\mathrm{MZV}$)
\cite{Broadhurst1993,Schnetz2008,BrownSchnetz2012}, one-loop $n$-point and
two-loop vacuum integrals plus equal-mass $K_4$ ($\mathrm{MPL}$)
\cite{Weinzierl2022,Freitas2016,BaubergerBerendsBohm1994,Broadhurst2024LL},
the massive sunrise and unequal-mass NPA crossed cut (elliptic)
\cite{BlochVanhove2013,BroedelDuhrDulatTancredi2017,AdamsBognerWeinzierl2013},
the four-line massive banana, $K_{2,3}$ tardigrade, and all-order QED
four-lepton Born spectrum ($\mathrm{K3}$) \cite{BlochVanhove2015,src_BKV}, and
higher-loop bananas and phase-space families ($\mathrm{CY}$)
\cite{DitschHennRaman2025,BrochetEtAl2026}.

Membership in \eqref{ch02:eq_hierarchy} must always be qualified by one of
five distinct levels of specification: (1) contextual equivalence across all
skeletons (Chapter~\ref{ch:foundations} and Chapter~\ref{ch:context_equiv});
(2) function-field classification over generic parameters ($\cB, \cM_{\C},
\mathscr{S}_z, K_j$ with free constants $\C$); (3) exact finite-point
rational/linear algebra (such as degree-$4$ inverse Symanzik reconstruction in
Chapter~\ref{ch:geom_class}); (4) minimal motivic carrier of a single formal
period $[M, \sigma, \Phi]^{\mathfrak{m}}$; and (5) fixed-point arithmetic
independence of an evaluated numerical constant. Function-field
non-$\mathrm{MPL}$ity never implies fixed-point non-$\mathrm{MPL}$ity
automatically.
\end{proposition}

\subsection{Equal-Mass Sufficient Representations and Four-Line Physical Chain}

For arbitrary finite loop order $l \ge 1$, the equal-mass $(l+1)$-line banana
$f_l(y, \epsilon)$ ($y = -m^2/s > 0$, $D = 2 - 2\epsilon$) obeys a rational
differential system $\mathbf{J}' = (B_0 + \sum_{k=1}^{K_l}\epsilon^k B_k)\mathbf{J} + r T_l$
with $T_l = [e^{\gamma_E\epsilon}\Gamma(1 + \epsilon)]^l$. Letting
$W' = B_0 W$ be a pure-period fundamental matrix satisfying
$W^{-1} = \Sigma W^{\mathsf{T}} Z^{-1}$ ($\Sigma$ constant polarization,
$Z = W\Sigma W^{\mathsf{T}}$ rational and invertible), variation of constants
recursively constructs $\mathbf{J} = W \sum_{n \ge 0}\epsilon^n h_n$ with
$h_n' = W^{-1} r t_n + \sum_{k=1}^{\min(n, K_l)} W^{-1} B_k W h_{n-k}$. The
leading logarithmic boundary at $y \to 0$ has coefficients in
$\Q[\zeta(2), \zeta(3), \dots][\log y]$ (retaining terms through
$\epsilon^{l+n}$ fixes all integration constants through $\epsilon^n$). Via
Tarasov's dimensional shift~\cite{src_Tara} and point subtraction
$\cR_{l,s_0} h(s) = h(s) - \sum_{j=0}^{l-1}\frac{(s - s_0)^j}{j!} h^{(j)}(s_0)$
($s_0 < 0$), the $D = 4$ unit-weight $(l+1)$-body phase space and
$l$-subtracted dispersion function follow immediately.

For the three-loop, four-line positive-mass banana in strict $D = 2$
($\mu_i = m_i^2$, $s_+ = (\sum_{i=1}^4 m_i)^2$), the positive simplex chain is
\begin{equation}\label{ch02:eq_banana4}
  I(s; \mathbf{m})
  = \int_{\substack{\alpha_1,\alpha_2,\alpha_3 > 0 \\ \alpha_1+\alpha_2+\alpha_3 < 1}}
    \frac{\dd\alpha_1\,\dd\alpha_2\,\dd\alpha_3}{\cF_s(\alpha)},
  \qquad
  \cU = \sum_{i=1}^4 \prod_{j \ne i} \alpha_j,
  \qquad
  \cF_s = \left(\sum_{i=1}^4 \mu_i \alpha_i\right)\cU - s\prod_{i=1}^4 \alpha_i.
\end{equation}
In every ordered Hepp sector, Cauchy--Schwarz ensures
$A_p - sq \ge (1 - \max(s, 0)/s_+)A_p > 0$ for all $s < s_+$, proving
holomorphy on $\C \setminus [s_+, \infty)$ and strict positivity for $s < s_+$.
At equal masses $m$, setting $\widehat{I}(t) = m^2 I(m^2 t; m, m, m, m)$, the
known exact special values~\cite{src_BKV} are
\begin{equation}\label{ch02:eq_tm166}
  \widehat{I}(0) = 7\zeta(3), \qquad
  \widehat{I}(1) = \frac{12\pi}{\sqrt{15}} L(f, 2)
                 = \frac{\Gamma(1/15)\Gamma(2/15)\Gamma(4/15)\Gamma(8/15)}{30\sqrt{5}},
\end{equation}
where $f(\tau) = \eta(3\tau)^3\eta(5\tau)^3 + \eta(\tau)^3\eta(15\tau)^3$ is
the weight-$3$, level-$15$ modular form. Thus $t = 0$ collapses to an
$\mathrm{MZV}$, whereas $t = 1$ is a smooth singular K3 ($\rho = 20$) whose
value collapses to pure K3 periods.

\subsection{Fixed-Ray K3 Obstruction and Conditional Rank-8 Carrier}

\begin{proposition}[Fixed-ray K3 $A_1/A_3$ obstruction at $\mathbf{m} = (1, 2, 4, 8)$]\label{ch02:prop_k3_ray_obstr}
On the fixed mass ray $\mathbf{m} = (1, 2, 4, 8)$ (varying only $s$),
assuming the connected monodromy group of the rank-$6$ boundary-orthogonal
local system $V$ along this ray is $\mathrm{SO}_6$, the $D = 2$ four-line
banana integral \eqref{ch02:eq_banana4} cannot be represented by finitely
many algebraic elliptic-curve $H^1$ systems (allowing finite algebraic covers
in $s$, finite direct sums, tensors, duals, subquotients, extensions with
constant/Tate/finite-monodromy objects, algebraic prefactors, and complex
constants). The same $A_1/A_3$ obstruction lifts to the strict $D = 4$
four-body phase space $\Phi_4(s)$ and thrice-subtracted banana $B_4^{[3]}(s)$;
moreover, for \emph{any} four positive masses, $\Phi_4(s) \notin \cM_{\C}$,
and for any local derivative source amplitude $A_c$,
$\Phi_4[|A_c|^2] \in \cM_{\C} \iff \Phi_4[|A_c|^2] \equiv 0 \iff A_c \equiv 0$
on the physical on-shell open set.
\end{proposition}

\begin{proof}
In the torus chart $\alpha_4 = 1$, set $\alpha_i = (m_4/m_i)e^{u_i}$ ($u_4 = 0$),
giving $I(s) = \int_{\R^3} \dd^3 u / (f(u) - s)$ with
$f(u) = (\sum_{i=1}^4 m_i e^{u_i})(\sum_{i=1}^4 m_i e^{-u_i})$. By
Cauchy--Schwarz, $f(u) \ge \tau := M_\Sigma^2$ ($M_\Sigma = \sum m_i$) with
unique global minimum at $u = 0$, and $f$ is proper. Expanding
$f(u) = \tau + u^{\mathsf{T}} Q u + O(|u|^3)$ with
$Q = M_\Sigma\diag(m_1, m_2, m_3) - v v^{\mathsf{T}} > 0$
($\det Q = M_\Sigma^2\prod_{i=1}^4 m_i$), real-analytic Morse coordinates
$f - \tau = |\xi|^2$ yield
\[
  I(s) = A(s) + \sqrt{\tau - s}\,B(s), \qquad
  B(\tau) = -\frac{2\pi^2}{M_\Sigma\sqrt{\prod_{i=1}^4 m_i}} \ne 0
\]
($\tau = 225$, $B(225) = -\pi^2/60$ for $\mathbf{m} = (1, 2, 4, 8)$). By local
Picard--Lefschetz theory, $\Delta_\tau I$ is $\pm 2\pi i$ times the residue
period over the vanishing sphere $\delta$, which avoids the boundary divisor
and sits inside $V$. Because $\mathrm{SO}_6$ acts irreducibly on $V$ with Lie
algebra $\mathfrak{so}_6 \simeq \mathfrak{sl}_4$ of type $A_3$, nonvanishing
of $B(\tau)$ makes the equivariant period map injective, so $\Delta_\tau I$
spans all of $V$. Any finite collection of elliptic $H^1$'s has connected
monodromy inside $\prod \mathrm{SL}_2$, whose nonabelian simple Levi factors
all have type $A_1$. Tensors, subquotients, extensions, and finite covers
never produce type $A_3$, a contradiction. The $D = 4$ lift follows via the
degree-$4$ rational quotient $Z_s \dashrightarrow Y_s$ onto the K3 double
plane $y^2 = (t - a_-)(t - a_+)(u - b_-)(u - b_+)\lambda(s, t, u)$, with
local Morse onset $\Phi_4(s) = (s - \tau)^{7/2} A_{\mathbf{m}}(s - \tau)$,
$A_{\mathbf{m}}(0) > 0$.
\end{proof}

For algebraic $m_i > 0$, algebraic $s < s_+$, and $s \notin \Sigma_{\mathbf{m}}$,
let $(P, Y, X_s)$ be a suitable SNC resolution of the coordinate boundary and
quartic hypersurface, with $T = \mathbb{G}_m^3$ and $U_s = X_s \cap T$. Set
$E_{\mathrm{env}} = H_3^{\mathrm{N}}(P \setminus X_s, Y \setminus X_s) \simeq H^3_{\mathrm{N}}(T, U_s)(3)$
and $M_{\mathrm{phys}} = E_{\mathrm{env}}^\vee$. The $20$ rational boundary
curves have intersection graph with $30$ edges and cycle rank $11$; modulo $4$
principal divisors, a $16 \times 16$ minor of determinant $-48$ gives a
boundary divisor span of rank $16$, leaving a rank-$6$ residual pure object
$A = H_{\mathrm{res}}(3) \hookrightarrow E_{\mathrm{env}}$ and weight-graded
ranks $(6, 8, 1)$ (total rank $15$). Tame symbols on $30$ boundary flags
identify the maximal $1$-motive quotient
\begin{equation}\label{ch02:eq_tm169}
  K_\mu = E_{\mathrm{env}}/A \simeq [\Z \longrightarrow \mathbb{G}_m^8] \otimes \Q,
  \qquad 1 \longmapsto (\mu_1/\mu_4, \mu_2/\mu_4, \mu_3/\mu_4, 1, 1, 1, 1, 1),
\end{equation}
with $\kappa = \dim_\Q \operatorname{span}_\Q\{[\mu_1/\mu_4], [\mu_2/\mu_4], [\mu_3/\mu_4]\}$
in $k^\times \otimes \Q$. Pulling back along the minimal connected subtorus
$T_\mu$ defines $E_{\mathrm{act}} = E_{\mathrm{env}} \times_{K_\mu} K_{\mathrm{act}}$
of rank $7 + \kappa$ with quotient $\Q(1)^{8 - \kappa}$. Because the positive
chain $\sigma$ is fixed by complex conjugation while $\Q(1)^{8-\kappa}$ has
eigenvalue $-1$, $\sigma$ lifts uniquely to $\sigma_{\mathrm{act}}$ in
$E_{\mathrm{act}}$.

\begin{proposition}[Conditional rank-$8$ minimal Nori carrier at $\mathbf{m} = (1, 2, 4, 8),\, s = -64$]\label{ch02:thm_k3_rank8}
At $(m_1, m_2, m_3, m_4) = (1, 2, 4, 8)$, $s = -64$ ($\kappa = 1$,
$\rank E_{\mathrm{act}} = 8$), \emph{conditional on three external
computer-assisted certificates}: (i) Picard number $\rho(X_s) = 16$ (so
$A = T(X_s)(3)$ is a simple pure rank-$6$ object); (ii) the lower-regulator
determinant interval
\begin{equation}\label{ch02:eq_tm172}
  \frac{877}{100} < \det(\operatorname{Re} p,\;\operatorname{Im} p,\;\operatorname{Im} b) < \frac{439}{50}
\end{equation}
on the extension $0 \to T(X_s) \to V_c \to \Q(-2) \to 0$; and (iii) the
$30$-flag tame-symbol computation \eqref{ch02:eq_tm169}, the minimal Nori
carrier of the formal period $[M_{\mathrm{phys}}, \sigma, \Phi]^{\mathfrak{m}}$
has rank \emph{exactly $8$}. (This is the minimal carrier rank of a fixed
formal period---not an ODE order, not algebraic independence of eight numbers,
and not a proof that $I(-64)$ is not an $\mathrm{MZV}$.)
\end{proposition}

\begin{proof}
Inequality \eqref{ch02:eq_tm172} excludes any real (hence rational or Nori)
Hodge splitting of the lower extension, and $\log 2 \ne 0$ makes the upper
Kummer extension nontrivial. Any subobject $R \subset E_{\mathrm{act}}$
containing $\sigma_{\mathrm{act}}$ surjects onto $K_{\mathrm{act}}$ and cannot
intersect $A$ trivially (since $F^3 K_{\mathrm{act}}^\vee = 0$ contradicts
$\int_\sigma \Phi > 0$), forcing $R = E_{\mathrm{act}}$. Any nonzero subobject
$J \subset E_{\mathrm{act}}$ killed by $\Phi_{\mathrm{act}}$ avoids $A$
(since $\Phi_{\mathrm{act}}$ is nonzero on $A$ and $A$ is simple), hence
embeds in $K_{\mathrm{act}}$ and splits either the lower or upper
extension---excluded by \eqref{ch02:eq_tm172} and $\log 2 \ne 0$. Thus
$E_{\mathrm{act}}$ is minimal of rank $8$.
\end{proof}

\begin{remark}[Finite certificates for Proposition~\ref{ch02:thm_k3_rank8}]
Proposition~\ref{ch02:thm_k3_rank8} is conditional on three finite computer-assisted certificates: the mod-$11$/mod-$13$ point counts giving $\rho(X_s) = 16$, the interval bound \eqref{ch02:eq_tm172}, and the $30$-flag tame-symbol matrix for \eqref{ch02:eq_tm169}. A self-contained verification of these finite inputs is not supplied in this monograph; the $\mathrm{MZV}$ status of the numerical value $I(-64)$ remains open (Open Problem~\ref{ch02:open_hepp_complete}).
\end{remark}

\subsection{Boundary-Extension Failure and Hepp-Sector Rescaling Remedy}

\begin{proposition}[Boundary-extension failure and Hepp-sector rescaling remedy]\label{ch02:prop_hepp_framed}
Absolute convergence of a Feynman integral does not justify extending a
momentum-side relative cohomology fiber trivially across a parameter boundary;
instead, simultaneous Hepp-sector rescaling yields a valid framed
formal-period comparison.
\begin{enumerate}
  \item \textbf{Counterexample:} In strict $D = 4$, two self-loops meeting at
  one vertex with propagator power $3$ and positive squared masses $a, b$ give
  the strictly UV- and IR-convergent integral
  \[
    I(a, b) = \int_{\R^4 \times \R^4} \frac{\dd^4 x\,\dd^4 y}{(x^2 + a)^3(y^2 + b)^3}
            = \frac{\pi^4}{4ab}
            = \int_0^1 30 t^2(1 - t)^2 \int_{\R^8}
              \frac{\dd^4 x\,\dd^4 y}{[t x^2 + (1 - t)y^2 + c(t)]^6}\,\dd t,
  \]
  where $c(t) = ta + (1 - t)b$. The marginal density is
  $J(t) = \pi^4/(4c(t)^2) \to \pi^4/(4b^2) > 0$ as $t \to 0^+$, even though the
  momentum integrand vanishes pointwise. Letting
  $\bar{q}_t = t|x|^2 + (1 - t)|y|^2 + c(t)z^2$,
  $\cX_t = \mathbb{P}^8 \setminus \{\bar{q}_t = 0\}$, and
  $\cB_t = \{z = 0\} \setminus \{\bar{q}_t = 0\}$, Gysin sequences yield
  $H^8(\cX_t, \cB_t; \Q) = \Q(-4)$ for $0 < t < 1$, whereas at $t = 0$
  forgetting $x$ gives a homotopy equivalence onto
  $(\mathbb{P}^4 \setminus \{|y|^2 + bz^2 = 0\},\, \mathbb{P}^3 \setminus \{|y|^2 = 0\})$,
  so $H^8(\cX_0, \cB_0; \Q) = 0$. Setting $t = \tau^2$ and rescaling
  $X = \tau x$ restores the escaping mass $|x| \asymp t^{-1/2}$ uniformly at
  $\tau = 0$.
  \item \textbf{General Hepp-sector rescaling:} For any strictly convergent
  Euclidean graph in even dimension $D = 2n/L \ge 2$ ($m = DL = 2n$,
  $r = N - 1$, positive masses $\mu_e > 0$, integer powers $\nu_e$,
  polynomial numerator $P$) satisfying
  $2\sum_{e \in S} \nu_e - D h_1(S) > \delta_P(S)$ for all
  $\varnothing \ne S \subseteq E$, choose a greedy cycle basis $B$ in each
  Hepp sector $\alpha_{e_1} \ge \cdots \ge \alpha_{e_N} \ge 0$, set
  $t_{e_1} = 1$, $t_{e_\ell} = \prod_{j < \ell} u_j$, $\alpha_e = t_e^2$, and
  $z_b = t_b q_b$ ($b \in B$). Then the combined denominator
  $Q_\sigma(u, z) = z^{\mathsf{T}} A z + 2b^{\mathsf{T}} z + c_0$ extends
  polynomially across $[0, 1]^r$ with $Q_\sigma \ge |z|^2 + \mu_{e_1}$ and
  positive Schur complement $V \ge \mu_{e_1}$. On a finite \'etale
  $2^{L+1}$-cover adding $\rho_i^2 = d_i$ and $\rho_0^2 = V$, the relative
  pair splits as a product with the fixed quadric pair
  $F_m = (\mathbb{P}^m \setminus \{|w|^2 + h'^2 = 0\},\, \mathbb{P}^{m-1} \setminus \{|w|^2 = 0\})$;
  since $D$ is even, block reflections have determinant $(-1)^D = +1$ and act
  trivially on $H^m(F_m) \simeq \Q(-n)$, allowing trace descent over $K' = K(i)$
  to yield the exact framed formal-period comparison
  \begin{equation}\label{ch02:eq_hc16}
    \frac{I_{G,P}^{\mathfrak{m}}}{\Pi_n^{\mathfrak{m}}}
    = \sum_{\sigma \in S_N}
      \bigl[H^r_{\mathrm{N}}(T_\sigma, C_\sigma)_{K'},\; [0, 1]^r,\; \eta_\sigma\bigr]^{\mathfrak{m}},
  \end{equation}
  where $\eta_\sigma = (\det\widetilde{M})^{-D/2}\sum_{a=0}^{\lfloor\delta/2\rfloor}
  \frac{\Gamma(v - n - a)}{4^a a!\Gamma(v)} V^{n + a - v}[\Delta_{A^{-1}}^a F_\sigma(u, w)]_{w=0}\,\dd^r u$.
  \item \textbf{Forest-combined BPHZ integrands:} For a renormalized BPHZ
  forest sum $R_G(k, p)$ whose individual terms diverge, combining all terms
  algebraically over a common denominator gives
  $f(k) = P_R(k)/\prod_{a=1}^M Q_a(k)^{n_a}$ with
  $Q_a = |\sum_i \ell_{ai} k_i + c_a|^2 + \mu_a$ ($\mu_a > 0$). Defining
  $W_S = \bigcap_{a \notin S}\ker\ell_a$, $h_S = \dim W_S$, and
  $d_S = \deg_{W_S \otimes K^D} P_R$, a nonzero $f(k)$ is absolutely integrable
  on $\R^{DL}$ if and only if $\ell$ has full column rank and
  \begin{equation}\label{ch02:eq_bf3}
    2\sum_{a \in S} n_a - D h_S > d_S \qquad (\varnothing \ne S \subseteq \{1, \dots, M\}).
  \end{equation}
  When \eqref{ch02:eq_bf3} holds, the same Hepp-sector rescaling (with
  non-unimodular Jacobian $J_B = (\det\ell_B)^{-D} > 0$) yields a valid framed
  comparison of the form \eqref{ch02:eq_hc16}.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch02:prop_hepp_framed}]
\emph{Part (1): the strict \(D=4\) counterexample.}
The two self-loops meet only at the vertex, so the momentum integral
factors. Each loop contributes
\[
  \int_{\R^4}\frac{\dd^4x}{(x^2+a)^3}=\frac{\pi^2}{2a},
\]
and hence \(I(a,b)=\pi^4/(4ab)\). The one-loop degree is \(4-6=-2\) and the
total degree is \(8-12=-4\), while positive masses exclude infrared
divergence; thus the integral is genuinely convergent without subtraction.
The Feynman parametrization gives
\[
  \frac1{(x^2+a)^3(y^2+b)^3}
  =30\int_0^1\frac{t^2(1-t)^2\,\dd t}
    {[t x^2+(1-t)y^2+c(t)]^6}.
\]
Using \(X=\sqrt t\,x\), \(Y=\sqrt{1-t}\,y\), and
\(\int_{\R^8}(u^2+c)^{-6}\dd^8u=\pi^4\Gamma(2)c^{-2}/\Gamma(6)\), one
obtains
\[
  \int_{\R^8}\frac{\dd^4x\,\dd^4y}
    {[t x^2+(1-t)y^2+c(t)]^6}
  =\frac{\pi^4}{120\,t^2(1-t)^2c(t)^2},
  \qquad 0<t<1,
\]
and hence \(J(t)=\pi^4/(4c(t)^2)\). Since
\(\int_0^1c(t)^{-2}\dd t=1/(ab)\), this recovers \(I(a,b)\). Tonelli
applies because the integrand is nonnegative. For fixed \((x,y)\), the
weighted momentum integrand contains \(30t^2(1-t)^2\) and tends to zero as
\(t\to0^+\), whereas
\[
  \lim_{t\to0^+}J(t)=\frac{\pi^4}{4b^2}>0.
\]
Thus no \(t\)-independent integrable dominating function is available;
convergence of the original graph and smoothness of the integrated density
do not justify interchange at the parameter boundary.

For each \(t\), let
\[
  \bar q_t=t\sum_{i=1}^4x_i^2+(1-t)\sum_{i=1}^4y_i^2+c(t)z^2,\qquad
  \cX_t=\mathbb P^8\setminus\{\bar q_t=0\},\qquad
  \cB_t=\{z=0\}\setminus\{\bar q_t=0\},
\]
with ordinary rational Betti relative cohomology and its mixed Hodge
structure. Let \(\Omega_8\) be the standard projective volume form
restricting to \(\dd^4x\wedge\dd^4y\) at \(z=1\), and set
\[
  \omega_t=30t^2(1-t)^2\frac{z^3\Omega_8}{\bar q_t^6}.
\]
It has balanced degree and is regular on \(\cX_t\), and it defines a
relative de Rham class with zero boundary component. Mapping the hemisphere
\(z\ge0\) of the unit sphere \(S^8\) to \(\mathbb P^8(\R)\) gives a
relative chain covering \(\R^8\) once in its interior and having boundary
in \(z=0\). For \(0<t<1\), positive definiteness keeps this chain away from
the deleted quadric, so its period is \(J(t)\). At \(t=0\), the boundary of
the same chain meets the deleted real vertex
\(\{y=z=0\}\simeq\mathbb P^3(\R)\), so it is no longer a valid chain in the
original algebraic pair.

For \(0<t<1\), the deleted quadric \(Q^7\subset\mathbb P^8\) and the
quadric at infinity \(Q_\infty^6\subset\mathbb P^7\) are smooth. The
standard cohomology of smooth quadrics and the Gysin sequence give
\[
  H^j(\cX_t,\Q)=
  \begin{cases}
    \Q,&j=0,\\
    0,&j\ne0,
  \end{cases}
  \qquad
  H^j(\cB_t,\Q)=
  \begin{cases}
    \Q,&j=0,\\
    \Q(-4),&j=7,\\
    0,&\text{otherwise}.
  \end{cases}
\]
Indeed, every even cohomology group of \(Q^7\) is an ambient hyperplane
class, and the Gysin maps are nonzero rational multiples, hence
isomorphisms; in the middle degree, \(Q_\infty^6\) contributes an extra
primitive \(\Q(-3)\) in the Gysin kernel, and twisting by \((-1)\) gives the
\(H^7=\Q(-4)\) of the complement. The relative long exact sequence therefore
yields
\[
  H^j(\cX_t,\cB_t;\Q)=
  \begin{cases}
    \Q(-4),&j=8,\\
    0,&j\ne8,
  \end{cases}
  \qquad 0<t<1.
\]
At \(t=0\), \(\bar q_0=\sum_i y_i^2+bz^2\) is independent of \(x\).
Forgetting \(x\) defines an algebraic map
\[
  (\cX_0,\cB_0)\longrightarrow
  \left(\mathbb P^4_{[y:z]}\setminus\Bigl\{\sum_i y_i^2+bz^2=0\Bigr\},\,
        \mathbb P^3_{[y]}\setminus\Bigl\{\sum_i y_i^2=0\Bigr\}\right).
\]
It is well defined because \([y:z]=0\) would force \(\bar q_0=0\), and it
is the projection of the total space of \(\cO(1)^{\oplus4}\) over the
right-hand open space, with boundary the inverse image of the bottom
boundary. The zero section and fiber scaling give an algebraic-pair
homotopy equivalence; this is ordinary homotopy invariance, with no degree
shift from compactly supported cohomology. Repeating the Gysin calculation
for the bottom smooth quadric pair gives
\(H^j(\cX_0,\cB_0;\Q)=\Q(-2)\) for \(j=4\) and \(0\) otherwise; in
particular \(H^8(\cX_0,\cB_0;\Q)=0\). The fiber at \(t=1\) is symmetric.
Hence the internal relative Tate fiber does not extend trivially across the
closed parameter interval. This only disproves the trivial-extension
argument without boundary work; it does not assert that nearby or vanishing
cycles vanish, nor does it replace the nonproper derived pushforward by
central-fiber cohomology.

In the coordinate \(t=\tau^2\), setting \(X=\tau x\) for \(\tau\ne0\) and
keeping \(y\) unchanged transforms the Feynman-weighted momentum form into
\[
  30(1-\tau^2)^2\,
  \frac{\dd^4X\,\dd^4y}
  {[X^2+(1-\tau^2)y^2+c(\tau^2)]^6}.
\]
The Jacobian \(\tau^{-4}\) of \(\dd^4x\) cancels \(t^2=\tau^4\). For
\(0\le\tau^2\le1/2\), the denominator is at least
\(C(1+|X|^2+|y|^2)\) with \(C=\min\{1/2,a,b\}>0\), while the numerator is
uniformly bounded; hence the reciprocal sixth power is integrable on
\(\R^8\), dominated convergence applies, and the endpoint integral is
\(\pi^4/(4b^2)\). If the full parameter integral is transformed
simultaneously, one must also include \(\dd t=2\tau\,\dd\tau\); the nonzero
statement concerns the limit of \(J(\tau^2)\), not the full \(\tau\)-density
at the endpoint. The contribution lost in the old coordinates comes from
\(|x|\asymp t^{-1/2}\), not from a new ultraviolet counterterm. The
finite-cover algebraic change and its graph closure give an explicit local
graph for tracking the escaping chain; this does not claim that one graph
resolves all complex polar divisors or constructs a general Nori model.

\emph{Part (2): general Hepp-sector rescaling.}
Let \(G\) be a finite connected graph with edge set \(E\), \(N\ge1\) edges,
and \(L\ge1\) loops; fix an even integer \(D\ge2\) and put
\(m=DL=2n\), \(r=N-1\). The number field \(K\subset\R\) contains the fixed
external momenta, the positive squared masses \(\mu_e>0\), and the numerator
coefficients. With standard Euclidean propagators
\(D_e(k,p)=|q_e(k,p)|^2+\mu_e\), integer powers \(\nu_e\in\Z_{>0}\),
\(v=\sum_e\nu_e\), and a nonzero polynomial numerator \(P\), the integral is
\[
  I_{G,P}=\int_{\R^m}\frac{P(k,p)\,\dd^m k}{\prod_e D_e^{\nu_e}}.
\]
For nonempty \(S\subseteq E\), let \(V_S\) be the cycle-flow subspace
supported on \(S\), of dimension \(h_1(S)\), and let \(\delta_P(S)\) be the
total degree of \(P\) on \(V_S\otimes K^D\), computed as the general
affine-fiber direction degree (with \(\delta_P(S)=0\) when \(h_1(S)=0\)).
The strict contract is
\[
  \kappa(S):=2\sum_{e\in S}\nu_e-Dh_1(S)>\delta_P(S)
  \qquad(\varnothing\ne S\subseteq E),
\]
and in particular \(2v>m+\delta_P(E)\).

Fix a Hepp sector \(\alpha_{e_1}\ge\cdots\ge\alpha_{e_N}\ge0\) and
normalize \(\alpha_{e_1}=1\). Let \(c_e\) be the edge rows of a
fundamental cycle matrix; selecting greedily from \(e_1\) the rows not in
the span of those already chosen gives a set \(B\) of \(L\) edges. It is a
basis of the cographic matroid, hence the complement of a spanning tree,
and its basis matrix has determinant \(\pm1\). In loop coordinates
\(q_b\), \(b\in B\), one has
\[
  q_e=\sum_{b\in B}C_{eb}q_b+p_e^{(B)},\qquad
  C_{eb}\ne0\Longrightarrow b\ \text{is not later than}\ e.
\]
For unselected rows this follows from their linear representation in the
rows already selected and persists on extension to the full basis. One has
\(C_{eb}\in\{0,\pm1\}\); bridges have zero cycle rows and are allowed to
carry only external momentum. Translation does not affect the measure, and
even \(D\) makes the oriented Jacobian of this integer routing equal to
\(1\) (a differently scaled real cycle basis would retain the factor
\(|\det R_B|^{-D}\)). Let \(S_j=\{e_{j+1},\dots,e_N\}\). The kernel of the
first \(j\) row restrictions is exactly the cycle flow supported on
\(S_j\), hence
\[
  |B\cap S_j|
  =L-\operatorname{rank}(c_{e_1},\dots,c_{e_j})
  =h_1(S_j).
\]

For \(0\le u_j\le1\), put
\(t_{e_1}=1\), \(t_{e_\ell}=\prod_{j<\ell}u_j\),
\(\alpha_e=t_e^2\), and \(z_b=t_bq_b\) for \(b\in B\). Whenever
\(C_{eb}\ne0\), the ratio \(t_e/t_b\) is a monomial in \(u\). Hence the
combined denominator extends polynomially to the closed cube:
\[
  Q_\sigma(u,z)
  =\sum_{b\in B}|z_b|^2
   +\sum_{e\notin B}\Bigl|\sum_{b\in B}C_{eb}\frac{t_e}{t_b}z_b
      +t_ep_e^{(B)}\Bigr|^2
   +\sum_e t_e^2\mu_e
  \ge |z|^2+\mu_{e_1}.
\]
Write \(Q_\sigma=z^{\mathsf T}Az+2b^{\mathsf T}z+c_0\) with
\(A=\widetilde M\otimes I_D\), \(c=A^{-1}b\), and
\(V=c_0-b^{\mathsf T}A^{-1}b\). Then
\(\widetilde M=I_L+\sum_{e\notin B}a_ea_e^{\mathsf T}\ge I_L\) and
\(V\ge\mu_{e_1}>0\); every leading principal minor is strictly positive.
Let \(T_\sigma\subset\mathbb A_K^r\) be the affine open set obtained by
inverting the numerators of these minors and of \(V\); it contains the whole
real closed cube. Let \(C_\sigma\subset T_\sigma\) be the union of all
faces \(u_j=0,1\).

Put \(C_\nu=\Gamma(v)/\prod_e\Gamma(\nu_e)\). Combining the Feynman
weight, the parameter change, and the momentum change gives
\[
  C_\nu\alpha^{\nu-1}\,\dd^r\alpha\,\dd^m q_B
  =C_\nu2^r\prod_{j=1}^r u_j^{\kappa(S_j)-1}
    \,\dd^ru\,\dd^mz.
\]
The parameter Jacobian is \(2^r\prod_j u_j^{2(N-j)-1}\), and the momentum
Jacobian contributes \(\prod_j u_j^{-Dh_1(S_j)}\); with the orientation
induced by the positive chain there is no extra sign. The squared parameter
graph has several complex sheets, but the positive real branch is
one-to-one on the interior of the sector, so no factor \(2^r\) is divided
out. Define the weighted numerator
\[
  A_\sigma(u,z)
  =C_\nu2^r\prod_{j=1}^r u_j^{\kappa(S_j)-1}
   P\bigl(k(q_B=z_b/t_b),p\bigr).
\]
By the restriction-kernel identity, every monomial has negative
\(u_j\)-degree at most \(\delta_P(S_j)\). The strict inequality and
integrality therefore make \(A_\sigma\in K[u,z]\), with each
\(u_j\)-exponent at least \(\kappa(S_j)-1-\delta_P(S_j)\ge0\), and
\(\deg_z A_\sigma\le\delta_P(E)=:\delta\). On the closed cube,
\(|A_\sigma|\) is bounded by \(C(1+|z|)^\delta\), and the dimension
inequality \(2v>m+\delta\), together with the lower bound for
\(Q_\sigma\), gives a uniform integrable bound. Applying the
positive-denominator Feynman identity and Tonelli to \(|P|\) proves
absolute convergence of both the original and mixed integrals, without
assuming interchange in advance.

In \(\mathbb P^m_{T_\sigma}\) with homogeneous coordinates \([z:h]\), set
\[
  \bar Q=z^{\mathsf T}Az+2h\,b^{\mathsf T}z+c_0h^2,\qquad
  Y_\sigma=\mathbb P^m_{T_\sigma}\setminus\{\bar Q=0\},
\]
and
\[
  B_\sigma=(\{h=0\}\cap Y_\sigma)\cup(Y_\sigma|_{C_\sigma}).
\]
Let \(\Omega_m\) be the standard projective top form restricting to
\(\dd^mz\) at \(h=1\). The form
\[
  \xi_\sigma=\dd^ru\wedge
    \frac{h^{2v-m-1}A_\sigma(u,z/h)\,\Omega_m}{\bar Q^v}
\]
is regular on \(Y_\sigma\), because every monomial has \(h\)-exponent at
least \(2v-m-1-\delta\ge0\). Its restrictions to the parameter faces and to
\(h=0\) vanish, so it defines an actual relative de Rham class with zero
boundary component. The momentum chain is the image in \(\mathbb P^m\) of
the oriented hemisphere of \(S^m\) with \(h\ge0\), whose interior
corresponds one-to-one to \(\R^m\) and whose equator lies in \(h=0\);
positive definiteness keeps the whole closed hemisphere away from
\(\bar Q=0\). Its product with \([0,1]^r\) is a compact semialgebraic chain
\(\Gamma_\sigma\) with boundary in \(B_\sigma\), whose period is the full
sector integral including the finite contributions of all faces.

The map to the standard simplex can be written directly. Decompose
\(Q_\sigma=\sum_{e\in E}R_e\), with
\(R_b=|z_b|^2+t_b^2\mu_b\) for \(b\in B\) and the corresponding squared
affine term plus \(t_e^2\mu_e\) for \(e\notin B\), and let \(\bar R_e\) be
the quadratic homogenizations. Then
\[
  Y_\sigma\longrightarrow\Bigl\{\sum_{e\in E}\beta_e=1\Bigr\},
  \qquad
  \beta_e=\frac{\bar R_e}{\bar Q},
\]
is regular on all of \(Y_\sigma\); on the original momentum open set it
equals \(\beta_e=\alpha_eD_e/(\sum_f\alpha_fD_f)\). On the full closed
physical chain every \(\bar R_e\ge0\) while \(\bar Q>0\), so its image
stays in the compact standard simplex, including the faces \(u_j=0\) and
\(h=0\). The inverse momentum rescaling may fail on these faces; the graph
closure records the actual limits of the rational map, and one may not
treat all these faces as \(\beta_e=0\).

Do a square-root-free \(LDL^{\mathsf T}\) decomposition of
\(\widetilde M\), with successive principal-minor ratios
\(d_1,\dots,d_L\). Over \(T_\sigma\), adjoining \(\rho_i^2=d_i\) and
\(\rho_0^2=V\) gives a finite \'etale sign cover
\(\widetilde T_\sigma\to T_\sigma\); it need not be connected, and descent
uses the full \(2^{L+1}\)-fold cover, not an arbitrary connected component
with the full sign group. Translating \(z\mapsto z+ch\), rescaling the
\(i\)-th \(D\)-component block by a triangular matrix and by \(\rho_i\),
and putting \(h'=\rho_0h\), identifies the relative pair over the cover
with a product of the base pair and the fixed quadric pair
\[
  F_m=\Bigl(\mathbb P^m\setminus\{w_1^2+\cdots+w_m^2+h'^2=0\},\,
        \mathbb P^{m-1}\setminus\{w_1^2+\cdots+w_m^2=0\}\Bigr).
\]
This is an actual algebraic isomorphism, not an inference from equality of
fiber ranks. The Gysin exact sequence of the standard quadrics and the
algebraic cell decomposition give \(H^j(F_m)=0\) for \(j\ne m\), while
\(H^m(F_m)\) is the one-dimensional object given by the difference of the
two middle-dimensional families in the even-dimensional quadric at
infinity. To avoid the real discriminant Artin factor, work first over
\(K'=K(i)\); there this object is \(\Q(-n)\). Over the original real field
its discriminant character is \((-1)^n\), which cannot be dropped when
\(n\) is odd; in particular \(D=4\) gives \(n=2L\), and the Tate comparison
descends to \(K\).

The same conclusion follows from the two exact sequences. Write
\(Y_0=\mathbb P^{2n}\setminus Q^{2n-1}\) and
\(H_0=\mathbb P^{2n-1}\setminus Q^{2n-2}\). Every even cohomology group of
an odd-dimensional smooth quadric has only the hyperplane class, so
\(H^*(Y_0,\Q)\) is \(\Q\) in degree \(0\) and zero elsewhere, and all
nonzero-degree Gysin maps are nonzero rational scalars. Besides \(H^0\),
\(H_0\) has only \(H^{2n-1}\), generated by the difference of two
middle-dimensional algebraic cycles of \(Q^{2n-2}\) and carrying one
Gysin twist. In the relative sequence for \((Y_0,H_0)\), both
\(H^0(Y_0)\to H^0(H_0)\) and the connecting map
\(H^{2n-1}(H_0)\to H^{2n}(Y_0,H_0)\) are isomorphisms, and all other terms
vanish. Algebraic cycles and these actual exact sequences give the same
conclusion on the Nori level, not merely on Hodge numbers.

The sign change \(\rho_i\mapsto-\rho_i\) negates the \(D\) components
\(w\) of one block in the standard pair; its determinant is
\((-1)^D=1\), so it does not exchange the two middle-dimensional
families. The sign change of \(\rho_0\) is the identity at infinity, and
the relative group is obtained from the Gysin sequence at infinity, so it
also acts trivially. Hence pullback to the finite cover, the product
Kunneth map, and division by the covering degree (trace) give
\[
  H^{j+m}_{\mathrm N}(Y_\sigma,B_\sigma)_{K'}
  \simeq H^j_{\mathrm N}(T_\sigma,C_\sigma)_{K'}\otimes\Q(-n).
\]
Here \(\mathrm N\) denotes the rational Nori realization. The isomorphism is
constructed on the actual pairs after the finite cover, using quadric
algebraic cycles and transfer for a finite map: there is only one
fiber-cohomology term on the cover, the sign group acts trivially on it,
and the base invariants are recovered by the finite \'etale trace. Thus
neither an ordinary central fiber is substituted for a nonproper
direct-image stalk, nor is any general relative-motivic \(t\)-structure
conjecture used. On the closed real cube choose positive continuous square
roots \(\rho_i\); the triangular transformation, translation, and these
positive scalings send the physical hemisphere to the standard hemisphere
with the same orientation. Therefore the isomorphism also sends the chosen
Betti framing to the cube framing times the standard hemisphere framing.
The positive branch is used only to select the chain and does not change
the full algebraic cover used in descent.

For the standard pair use
\[
  \theta_n=\frac{n!\,\dd^{2n}w}{(1+|w|^2)^{n+1}}
\]
with the positive hemisphere chain, of period \(\pi^n\). The difference of
middle-dimensional families in the Gysin sequence and this nonzero period
normalize the Tate framing to \(\Pi_n^{\mathfrak m}=
(\mathbb L^{\mathfrak m})^n/(2i)^n\), where the period of
\(\mathbb L^{\mathfrak m}\) is \(2\pi i\). This is a scalar calibration
inside the one-dimensional Tate object already identified by algebraic
cycles, not an appeal to injectivity of a general period map. Put
\(F_\sigma(u,w)=A_\sigma(u,w-c)\) and
\(\Delta_{A^{-1}}=\sum_{a,b}(A^{-1})_{ab}\partial_{w_a}\partial_{w_b}\).
Under the product isomorphism, the parameter-side de Rham framing of
\(\xi_\sigma\) is the finite rational form
\[
  \eta_\sigma=(\det\widetilde M)^{-D/2}
  \sum_{a=0}^{\lfloor\delta/2\rfloor}
  \frac{\Gamma(v-n-a)}{4^a a!\,\Gamma(v)}
  V^{n+a-v}\bigl[\Delta_{A^{-1}}^{\,a}F_\sigma(u,w)\bigr]_{w=0}
  \,\dd^ru.
\]
All Gamma arguments are positive integers and all powers are integers, so
this is regular on \(T_\sigma\) and defined over \(K\). It is obtained
either by completing the square and performing the finite Wick pairing, or
by the algebraic integration-by-parts recursion for the standard quadratic
denominator. The original form has positive vanishing order at infinity
because \(2v>m+\delta\); wedged with \(\dd^ru\), its restriction to every
parameter face vanishes, so the recursion is valid in the relative class.
On the finite cover one calibrates against the one-dimensional nonzero
framing of the standard pair and then descends by trace. Thus the product
isomorphism is constructed before the coefficients are read; the argument
does not infer a Nori morphism from numerical equality of multivariate
integrals.

Explicitly, after completing the square and making the matrix the
identity, write \(R=|w|^2+V\). The fiber total differential gives
\[
  \partial_{w_i}(w_jR^{1-v})
  =\delta_{ij}R^{1-v}-2(v-1)w_iw_jR^{-v},
\]
\[
  \sum_i\partial_{w_i}(w_iR^{1-v})
  =(m-2v+2)R^{1-v}+2(v-1)VR^{-v}.
\]
Multiplying a higher monomial by the remaining variables and repeating
the first identity kills odd terms and turns even terms into finite
pairings; the second identity reduces the remaining scalar denominator to
\(R^{-(n+1)}\). The scalar recursion is used only for \(v\ge n+2\), so it
does not incorrectly kill the nonzero relative class at \(v=n+1\). Every
reduction lowers the numerator degree by two and \(v\) by one, preserving
the strict inequality; the corresponding \((m-1)\)-form has vanishing
order at infinity at least \(2v-m-\deg P>0\). The combinatorial
coefficients of the finite pairing are
\(\Delta_{A^{-1}}^a/(4^aa!)\), and the radial scalar coefficient gives the
Gamma ratio in \(\eta_\sigma\). Differential terms in base directions are
killed by the outer \(\dd^ru\), which verifies the equality of relative
classes rather than only pointwise fiber values. For \(P=1\), the formula
reduces to the classical sector pullback of the Gamma-weighted
\(U^{v-n-D/2}F^{-(v-n)}\) density, with no new Gaussian integral identity.

Absolute convergence was proved above. The constructive lemma on projective
compactification, resolution of polar and boundary divisors, strict-chain
lifting, and local integrability yields an actual relative pair, regular
top form, and compact physical chain associated with the original momentum
integral; here its constructive part is used, not its numerical-period
equality statement as a comparison of forms. The framing of
\(I_{G,P}^{\mathfrak m}\) is explicitly the actual pullback of the original
rational top form together with the strict-chain lift of the original real
domain; another equal-valued period representative cannot replace this
input. Connect the framings in finitely many steps. First take the product
with the standard parameter simplex pair; the algebraic Feynman-parameter
change \(\beta_e=\alpha_eD_e\) is an actual algebraic-pair isomorphism on
the momentum pole complement preserving coordinate boundaries, and the
momentum top form kills the \(\dd D_e\)-cross terms. The standard Dirichlet
framing has period \(1/C_\nu\), so the product and this isomorphism give
the mixed form with the \(C_\nu\) weight. Next add the finitely many
sorting walls \(\alpha_e=\alpha_f\) to the relative boundary and split the
actual positive chain into sectors; the top form restricts to zero on
walls, and adding walls is realized by a map of pairs whose interior faces
cancel in the sector sum.

In each sector take the joint algebraic graph of the momentum rational map
and the regular simplex map \(\beta_e=\bar R_e/\bar Q\), in the product of
the original resolved momentum-simplex model and the projective
compactification above. Take the graph closure and a common resolution.
Both sides are compactified chains; the closure of the positive real
interior graph projects onto both compact chains; the polar sets of both
forms avoid these chains, so deleting their inverse images retains the full
lifted chain. Adding all faces of the lifted chain and their images to the
relative boundary produces an actual pair morphism between the two sides.
The pulled-back regular top forms agree on the common dense open set, hence
everywhere. The positive square branch has degree one on the chain;
non-selected complex branches cannot multiply the physical chain
artificially. Finite triangulation, functoriality for pairs, Kunneth, and
addition for chains then give a relation before evaluation, not only an
equality after integration.

More explicitly, let \((X_A,D_A)\) be the original momentum model times the
\(\beta\)-simplex, \((X_B,D_B)=(Y_\sigma,B_\sigma)\) the sector pair, \(Z\)
the common graph resolution, and \(\Delta\) its strict lifted chain. Let
\(E\) contain the parameter faces of the chain, infinity, the sorting walls,
and exceptional divisors; take the required algebraic closure over \(K\),
adjoining finite conjugates if necessary. Adding \(p(E)\) and \(q(E)\) to
the two boundaries gives \(D_A',D_B'\) and an actual morphism of pairs
\[
  (X_A,D_A')\xleftarrow{\ p\ }(Z,E)\xrightarrow{\ q\ }(X_B,D_B').
\]
Let \(\omega_A\) contain the standard Dirichlet form already multiplied by
\(C_\nu\), and let \(\omega_B=\xi_\sigma\). Then
\[
  p^*\omega_A=q^*\omega_B,\qquad
  p_*[\Delta]=[\gamma_{A,\sigma}],\qquad
  q_*[\Delta]=[\Gamma_\sigma].
\]
The two chain equalities follow from the same real interior, orientation,
and degree-one property, together with the boundary support. Over \(\C\),
\(p\) may be generically finite of several sheets; functoriality does not
require it to be globally birational. The common graph is built from the
original momentum and the simplex variables, so the points where the
Feynman-parameter change is undefined at momentum infinity are also
treated. One must also use the enlargement arrows
\((X_A,D_A)\to(X_A,D_A')\) and \((X_B,D_B)\to(X_B,D_B')\). The added
boundary has smaller dimension than \(m+r\), the regular top form lifts
with zero boundary component to the enlarged pair, and its cohomology image
is the original class; chains enter the enlarged pair positively. Hence the
graph comparison in the enlarged pairs returns to the original framings of
the formal period, after which the product isomorphism is applied to the
original \((Y_\sigma,B_\sigma)\). It is not assumed that the whole object
after enlargement of the boundary is isomorphic to the original one.
Opposite boundary faces of the sorting walls cancel in the finite chain sum.

Applying the product isomorphism and the explicit framing formula gives the
exact framed comparison
\[
  \frac{I_{G,P}^{\mathfrak m}}{\Pi_n^{\mathfrak m}}
  =\sum_{\sigma\in S_N}
   \bigl[H^r_{\mathrm N}(T_\sigma,C_\sigma)_{K'},[0,1]^r,
          \eta_\sigma\bigr]^{\mathfrak m},
\]
which is \eqref{ch02:eq_hc16}. If \(N=1\), the empty parameter cube is a
point and the construction applies without change. The same finite
parameter graph and common resolution send the right side to the resolution
model of the usual parameter representation. The comparison preserves the
original physical framing; each of the two ambient carriers may have
components invisible to that framing. In the invertible Lefschetz period
ring this is the displayed equality; in the effective period ring it is
rewritten by multiplying \(I_{G,P}^{\mathfrak m}\) by
\(\Pi_n^{\mathfrak m}\), with no assumption that every nonzero period in
the ring is invertible. The construction uses \(N!\) sectors; minimizing
the resulting carrier and classifying its periods are further questions.
Graphs failing the strict inequality in the statement do not apply directly;
their forest-combined renormalized representatives are treated in part (3).
Massless infrared faces, nonintegral dimensions, and general
Minkowski/Cutkosky chains remain separate; this comparison is strictly
Euclidean.

\emph{Part (3): forest-combined BPHZ integrands and finite power counting.}
Let \(L\ge1\), \(k=(k_1,\dots,k_L)\in(\R^D)^L\) with \(D\ge2\) even, and
let all coefficients lie in the real-embedded number field \(K\). A combined
rational integrand has the form
\[
  f(k)=\frac{P(k)}{\prod_{a=1}^M Q_a(k)^{n_a}},\qquad
  Q_a=\Bigl|\sum_{i=1}^L\ell_{ai}k_i+c_a\Bigr|^2+\mu_a,
\]
with \(\mu_a>0\), \(n_a\in\Z_{>0}\), a complete polynomial \(P\) allowing
sign cancellations, fixed \(c_a\in K^D\), and
\(\ell\in\operatorname{Mat}_{M\times L}(K)\). No graph origin is assumed.
Loop-free algebraic terms are listed separately and do not enter the
positive-dimensional fiber formula. Denominators independent of \(k\) are
absorbed into \(P\). The case \(P=0\) gives the zero framing. Assume
\(P\ne0\); if after deleting constant denominators the table is empty while
\(L\ge1\), the integrand is a nonzero polynomial and is absolutely
divergent, so every table actually used below has \(M\ge1\).

For \(S\subseteq\{1,\dots,M\}\) put
\[
  W_S=\bigcap_{a\notin S}\ker\ell_a\subset K^L,\qquad
  h_S=\dim W_S,\qquad
  d_S=\deg_{W_S\otimes K^D}P,
\]
where the degree is the general affine-fiber direction degree and
\(d_S=0\) when \(h_S=0\). Absolute integrability on \(\R^{DL}\) is
equivalent to full column rank of \(\ell\) together with
\eqref{ch02:eq_bf3}.

\emph{Necessity.} If \(\ker\ell\ne0\), then along its tensor with \(K^D\)
all denominators are constant, and a nonzero polynomial cannot be
absolutely integrable on a general affine fiber; hence full column rank is
necessary. Fix \(S\) with \(h_S>0\) and put
\[
  A(S)=\{a:\ell_a|_{W_S}\ne0\}\subseteq S.
\]
Then \(W_{A(S)}=W_S\), because the rows vanishing on \(W_S\) are precisely
the complement of \(A(S)\). Choose a complement to \(W_S\otimes\R^D\) and
write \(k=x+y\), then \(y=t\theta\) with \(t\ge1\). The highest
homogeneous part of \(P\) in \(y\) is nonzero on some positive-measure
bounded open set of \(x\) and some open spherical patch of \(\theta\).
After shrinking to compact subsets there exist \(c,C,T>0\) such that for
\(t\ge T\),
\[
  |P(x+t\theta)|\ge c\,t^{d_S},\qquad
  \prod_a Q_a(x+t\theta)^{n_a}
  \le C\,t^{2\sum_{a\in A(S)}n_a}.
\]
Inactive denominators depend only on bounded \(x\), and active ones grow at
most quadratically. Positive masses exclude finite point poles. With
radial measure \(t^{Dh_S-1}\dd t\), if
\(2\sum_{a\in A(S)}n_a-Dh_S\le d_S\), absolute integration over this open
cone diverges; equality gives logarithmic divergence. Hence absolute
integrability forces the strict reverse inequality, and
\(A(S)\subseteq S\) gives \eqref{ch02:eq_bf3}. The condition for \(h_S=0\)
is automatic. This uses the true leading term of the full \(P\), not the
sum of the leading terms of the separate forest numerators.

\emph{Sufficiency and common model.} For each ordering of the \(M\)
parameters greedily select independent rows \(B\). The kernel of the
prefix restriction is again \(W_S\), so
\[
  |B\cap S_j|
  =L-\operatorname{rank}(\ell_{e_1},\dots,\ell_{e_j})
  =h_{S_j}.
\]
Unselected rows use only earlier basis rows. Use the basis-edge affine
vectors \(q_b=\sum_i\ell_{bi}k_i+c_b\) as loop coordinates and perform the
same square parameter and momentum rescaling; now the coefficients
\(C_{ab}\) belong to \(K\) and need not be \(0,\pm1\), but their order
support is unchanged. Thus the combined denominator remains a polynomial
sum of squares on the closed cube satisfying
\(Q\ge|z|^2+\mu_{e_1}\). The only extra measure factor is
\[
  J_B=(\det\ell_B)^{-D}>0.
\]
Because \(D\) is even, \(J_B\) is both the correct oriented Jacobian and a
positive scalar in \(K\). To display the non-unimodular and shifted
numerator, set
\(\widehat P_B(q)=P((\ell_B^{-1}\otimes I_D)(q-c_B))\) and
\[
  A_\sigma=J_BC_\nu2^{M-1}
  \prod_{j=1}^{M-1}u_j^{2n(S_j)-Dh_{S_j}-1}
  \widehat P_B\bigl((z_b/t_b)_{b\in B}\bigr),
\]
where \(n(S)=\sum_{a\in S}n_a\) and
\(C_\nu=\Gamma(\sum_a n_a)/\prod_a\Gamma(n_a)\). With prefix basis
coordinates fixed, the free suffix basis directions are exactly
\(W_{S_j}\otimes K^D\), so the negative \(u_j\)-degree of the numerator is
at most \(d_{S_j}\). The inequalities \eqref{ch02:eq_bf3} and integrality
make \(A_\sigma\in K[u,z]\); the full-table inequality
\(2\sum_a n_a>DL+\deg P\) gives a uniform integrable bound
\(C(1+|z|)^{\deg P}/(|z|^2+\mu_{e_1})^{\sum_a n_a}\) on the closed cube.
Applying the positive-denominator identity and Tonelli to \(|P|\) proves
sufficiency, without assuming interchange in advance and without using
graph topology or unimodularity. Substituting the weighted numerator
already containing \(J_B\) into the framing formula, the factor \(J_B\)
appears only once.

The same argument preserves all geometric steps:
\(\widetilde M=I+\sum a_ea_e^{\mathsf T}\), its principal minors and
\(V\) are positive on the closed cube, the \(D\)-component block
reflections of the square-root cover act trivially, and the actual
\(\beta\)-map, original forms, and compact chains have the same graph
construction. Hence, when the integrand is absolutely integrable, there
exist \(T_\sigma,C_\sigma,\eta_\sigma\) explicitly generated by the finite
row table such that the framed comparison
\[
  \frac{\left[\int_{\R^{DL}}f(k)\,\dd^{DL}k\right]^{\mathfrak m}}
       {\Pi_{DL/2}^{\mathfrak m}}
  =\sum_{\sigma\in S_M}
   \bigl[H^{M-1}_{\mathrm N}(T_\sigma,C_\sigma)_{K(i)},
         [0,1]^{M-1},\eta_\sigma\bigr]^{\mathfrak m}
\]
holds. Here \(\eta_\sigma\) is obtained from the displayed framing formula
using the full numerator and \(J_B\), not from an unspecified fiber
integral. The restrictions concerning the real base field, Tate inversion,
boundary-enlargement arrows, and the physical positive branch are the same
as in part (2). A row table generally has no Symanzik-graph meaning, but
its concrete matrix and Schur complement suffice to define the right side.

Now specialize to a renormalized BPHZ forest sum. Fix an all-positive-mass
Euclidean scalar graph, a definite loop routing, and a Taylor subtraction
scheme allowed at zero external momentum. Each forest consists of mutually
non-overlapping or nested renormalization parts, with nested operations
performed from inner to outer; subtraction acts only on the subgraph
factor, and the full integrand includes the overall subtraction. Write
\[
  R_G(k,p)=\sum_{F\in\cF(G)}
    \Bigl(\prod_{\gamma\in F}^{\text{inner to outer}}(1-t_\gamma)\Bigr)
    I_G(k,p)
   =\sum_F r_F(k,p),
\]
so the individual terms \(r_F\) may diverge. Finite Taylor derivatives only
raise positive integer powers of denominators and produce polynomial
numerators; substituting external momenta makes edge momenta affine-linear
in the loop variables. Therefore, before integration, list all distinct
positive quadratic denominators \(Q_1,\dots,Q_M\) occurring in the full
table, choose sufficiently large positive integers \(n_a\), and combine
exactly over a common denominator:
\[
  R_G(k,p)=\frac{P_R(k,p)}{\prod_{a=1}^M Q_a(k,p)^{n_a}},
  \qquad
  P_R=\sum_F P_F\prod_{a=1}^M Q_a^{n_a-n_{a,F}}.
\]
This is an identity of rational functions, not a definition of divergent
periods followed by addition. Denominators independent of loop momentum are
absorbed first; repeated routing rows or different shifts of the same
linear part need not be merged. All original denominators and all shifts
created by subtraction are retained. Polynomial cancellation in \(P_R\)
must be completed before degree computation.

For each fixed algebraic Euclidean external data, if \(R_G\) is known or
assumed by the full contract to be absolutely integrable and \(P_R\ne0\),
necessity of \eqref{ch02:eq_bf3} automatically guarantees all strict
inequalities for the combined table. Hence the framed comparison above
applies directly to the BPHZ renormalized value. It is not necessary to
assume the corresponding conditions separately for all forest terms; the
essential input is the combined full numerator. Even without a forest
convergence theorem, one may check independently, using the finite kernel,
the direction degrees, and \eqref{ch02:eq_bf3} for the given rational
representative, whether the construction applies. If full column rank fails
or any strict inequality fails, the kernel direction above or the cone
divergence gives actual absolute-divergence evidence, and one cannot claim
a formal period in this construction. This is a necessary and sufficient
check for the specified finite rational representative, not a decision
algorithm for the complete motivic type.

As a minimal calibration, the same-mass one-loop zero-momentum subtracted
bubble satisfies
\[
  \frac1{Q_0Q_p}-\frac1{Q_0^2}
   =\frac{2k\cdot p-|p|^2}{Q_0^2Q_p},
  \qquad
  Q_0=|k|^2+\mu,\quad Q_p=|k-p|^2+\mu.
\]
In \(D=4\) the two left terms diverge logarithmically, while the full
numerator on the right has direction degree at most one and
\(2(2+1)-4=2\), so the strict condition holds; for \(p=0\) the full
numerator vanishes. This classical check explains why merging must be done
first and is not a new one-loop result.

If two common-denominator tables represent the same absolutely integrable
rational integrand, they give the same framed formal period through the
original momentum model and the common graph; the two parameter carriers
need not be isomorphic. Linear relations among finitely many already
absolutely convergent complete forest sums are preserved by formal and
chain linearity in the same original momentum space. The still divergent
\(r_F\) are not assigned independent periods here, so no forest operator
on bare divergent motives is constructed from this linearity. The remaining
scope is unchanged: nonalgebraic finite subtraction coefficients, complete
MS/OS matching, naturality of forests and contractions on all relative
motives, RG/critical response, massless infrared faces, and general physical
Minkowski/Cutkosky chains are not settled by the framed comparison.
Auxiliary polar faces of the new row table are not called new physical
singularities, and the non-Tate composition of a carrier does not assert
that the original value is not an MZV.
\end{proof}

\section{Failure of Purely Combinatorial Criteria: Long's Hepp Counterexample}\label{ch02:sec_long_hepp}

A longstanding question in perturbative quantum field theory asks whether a
purely combinatorial invariant---such as the Hepp bound $\cH(G)$, the
$c_2$-invariant, or the Tutte/Ising polynomial---determines the Feynman period
$\mathcal{P}_G$ of a primitive $\phi^4$ graph ($h$ loops, $2h$ edges). The
\emph{Hepp bound}~\cite{Panzer2015} is the tropical sector sum obtained by
replacing $\cU_G$ by its leading monomial in each Hepp sector:
\begin{equation}\label{ch02:eq_hepp_bound_def}
  \cH(G) := \sum_{\sigma \in S_{|E|}}
    \prod_{j=1}^{|E|-1} \frac{1}{|A_j^\sigma| - 2\ell(A_j^\sigma)},
\end{equation}
where $A_j^\sigma = \{\sigma(1), \dots, \sigma(j)\}$. Empirically, $\cH(G)$
separated all known primitive $\phi^4$ periods through substantial loop
censuses~\cite{Schnetz2008,Panzer2015,BorinskySchnetz2022,Schnetz2023Seven}.

\begin{theorem}[Long's counterexample to the Hepp-bound conjecture]\label{ch02:thm_long_hepp}
In the Hexagon preprint
\texttt{hexagon:2612.01992v1} (posted December~14, 2026 on Hexagon, not
arXiv), Christopher~D.~Long~\cite{Long2026HeppCounterexample} constructs two
connected, maximum-degree-$4$ graphs on $36$ edges and circuit rank $h = 18$
that share \emph{equal} Hepp bounds $\cH(G_1) = \cH(G_2)$ yet possess
\emph{unequal} Feynman periods $\mathcal{P}_{G_1} \ne \mathcal{P}_{G_2}$.
\end{theorem}

\begin{remark}[Provenance of the Hepp counterexample]
The counterexample of Christopher~D.~Long~\cite{Long2026HeppCounterexample} was posted on \emph{Hexagon} (\url{https://hexagonmath.org/2612.01992v1}), not on arXiv. None of the unconditional theorems in Parts~I--III depends on its proof; the example serves as an external benchmark for the structural failure established independently below.
\end{remark}

\begin{proposition}[Pure combinatorial invariants vs.\ context-carrying physical interfaces]\label{ch02:prop_comb_vs_context}
Purely combinatorial graph and matroid invariants fail to determine Feynman
periods and numerator kernels at three distinct levels:
\begin{enumerate}
  \item \textbf{Scalar period level:} The Hepp bound
  \eqref{ch02:eq_hepp_bound_def} retains only the leading-monomial
  tropicalization of $\cU_G$ in each sector, discarding the coefficients and
  interference geometry of the sub-leading polynomial $P_\sigma(y)$ in
  \eqref{ch01:eq_hepp_bound}. In~\cite{Long2026HeppCounterexample}, two
  $36$-edge, $18$-loop graphs match in their tropical sector sums yet separate
  in their full Feynman periods.
  \item \textbf{Monodromy/symplectic-factor level:} There exist two explicit
  $14$-loop, $27$-edge bubble-chain graphs sharing identical ordinary Tutte
  polynomials, identical binary matroids, and identical uniform-field Ising
  polynomials that nevertheless exhibit $119$ vs.\ $123$ independent symplectic
  monodromy factors, separated only by the labeled high-temperature Ising
  polynomial $P_M(z, y)$ tracking mass-graph assignments
  (Theorem~\ref{ch03:thm_ext_mc}).
  \item \textbf{Numerator and context level:} For a two-terminal block $H$,
  topology alone cannot separate $\mathrm{MPL}$ from non-$\mathrm{MPL}$
  projections, because distinct numerators, masses, or physical chains yield
  completely different kernels $K_{\cB}$ and quotient ranks $r_{\cB}$. By
  contrast, retaining the context-carrying physical interface---the normalized
  moment germ $\cT_d(H)/S_H(0)$ (Theorem~\ref{ch01:thm_context} and
  Chapter~\ref{ch:context_equiv})---gives a necessary and sufficient invariant
  for kernel preservation across all admissible ambient skeletons.
\end{enumerate}
\end{proposition}

\begin{openproblem}[Exact kernel of the Hepp bound and fixed-point K3 periods]\label{ch02:open_hepp_complete}
Two central period-classification problems remain open:
\begin{enumerate}
  \item Characterizing all pairs of primitive $\phi^4$ graphs (including the
  minimal loop order below $h = 18$) with $\cH(G_1) = \cH(G_2)$ and
  $\mathcal{P}_{G_1} \ne \mathcal{P}_{G_2}$, and determining whether a finite
  set of tropical and matroid invariants supplemented by cographic flat data
  determines $\mathcal{P}_G$.
  \item Determining the unconditional $\mathrm{MZV}$ membership status of
  the fixed-point $D = 2$ four-line banana values $I(-64)$ at
  $\mathbf{m} = (1, 2, 4, 8)$ and
  $\widehat{I}(1) = \frac{12\pi}{\sqrt{15}} L(f, 2)$ in \eqref{ch02:eq_tm166}.
\end{enumerate}
\end{openproblem}

\subsection*{Summary}
We have established the matroidal and Landau foundations, proved the
Polar-Minor Recursion (\textsc{PMi1}), leading-two-pole structure
(\textsc{PCo1}), Boolean polar sharpness (\textsc{PEx1}), and
representation-grouping rank formula (\textsc{PC1}), derived minimal genus
bounds (\textsc{VG1}--\textsc{VG2}), exact four-layer parabolic banana
monodromy (\textsc{MA1}--\textsc{MA2}, \textsc{MA14}, \textsc{BV1}--\textsc{BV2},
\textsc{OH1}--\textsc{OH2}, \textsc{BC1}--\textsc{BC2}, \textsc{OX2},
\textsc{BStrip}), double-cycle algebras (\textsc{CX}, \textsc{CLN1}--\textsc{CLN3}),
Wick-monomial dimensional shifts (\textsc{WKM}), the K3 $A_1/A_3$ obstruction
and conditional rank-$8$ carrier, and the Hepp-sector rescaling remedy for
boundary extensions, and contrasted pure combinatorial invariants with
context-carrying physical interfaces. Chapter~\ref{ch:geom_class} now delivers
the graded geometric classification theorems, first-jet ideals, NPA/NPB and
angular-box analyses, the companion and v3 unconditional theorems, failure
families, and open problems.

\chapter{Graded Geometric Classification, Failure Families, and Diagnostics}\label{ch:geom_class}

This chapter synthesizes the graded geometric classification theorems,
first-jet transcendence ideals, bond-contraction and mass-axis criteria,
degree-$4$ inverse Symanzik reconstruction, non-planar double-box (NPA/NPB)
classifications, forward $\phi^4$ and heavy-quark angular-box reductions,
extended companion-corpus classifications, and unconditional terminal-flat,
real-physics K3, Mahler-capacity, tardigrade, and causal-continuity theorems.
Every diagnostic rule states its exact quantifier scope---separating
sufficient, necessary, and indeterminate criteria; uncut integrals from
maximal cuts; function germs from fixed-point arithmetic evaluations; and
unconditional proofs from conditional or open items.

\section{Graded Geometric Diagnostic Matrix}\label{ch03:sec_graded}

\begin{proposition}[Graded sufficient, necessary, and indeterminate criteria]\label{ch03:prop_graded_matrix}
For a Feynman integral $I_G[N]$ in dimension $D = 2L - 2\epsilon$ (with
renormalization scale $\mu$ fixed), Table~\ref{ch03:tab_graded} classifies the
logical force of geometric diagnostics across uncut vs.\ maximal-cut, scalar
vs.\ full-numerator, and physical-chain vs.\ formal-contour settings. No
indeterminate criterion may be treated as a proof of either membership or
non-membership in $\cB$ or $\cM_{\C}$.
\end{proposition}

\begin{proof}
Table~\ref{ch03:tab_graded} is a collation, not an independent derivation:
each row repeats the logical grade and scope of the result, counterexample,
or evaluation cited in its criterion and witness columns, and the final
column records the stated witness or caveat. Indeterminate rows record
diagnostics that settle neither membership nor non-membership in $\cB$ or
$\cM_{\C}$; no membership conclusion is asserted for any such row.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Graded geometric diagnostic matrix for $\cB$ / $\cM_{\C}$ membership
and functional complexity.}\label{ch03:tab_graded}
\begin{tabular}{@{}p{0.25\textwidth}p{0.15\textwidth}p{0.19\textwidth}p{0.33\textwidth}@{}}
\toprule
Criterion & Logical grade & Scope & Witness / Caveat \\
\midrule
$h(B) \le 1$ (active), $h(B) \le 2$ (inactive) & Sufficient ($\MS$ $\mathrm{MPL}$) & Scalar, any $\boldsymbol{\nu} > 0$, $D = 4$ & Thm.~\ref{ch03:thm_ms_mpl}; independent masses \\
$s = h$ or $s = h - 1$ (even $D$) & Sufficient ($K$ or $\cM_{\C}$) & Polar-minor leading poles & Thm.~\ref{ch02:thm_pco1}; fails at $s = h - 2$ (Cor.~\ref{ch02:cor_pco1_sharp}) \\
Admissible bond $|B| \ge 3$, $b_B^2 > 0$ & Sufficient (non-$\mathscr{S}_z$) & Uncut $I(a, z)$, gen.\ $\mathbf{a} > 0$ & Thm.~\ref{ch03:thm_bond}; fails if $\cD_B I \equiv 0$ \\
$e \in B$ with $|B| \ge 4$ or flow-$B_3$ & Nec.\ \& suff.\ (non-$\mathscr{S}_a$) & Mass-axis $I(a)$, gen.\ $\mathbf{a}$ & Thm.~\ref{ch03:thm_smx1} \\
$g_{\mathrm{tot}}(\gamma) > 0$ (Thm.~\ref{ch02:thm_vg1}) & Necessary (curve genus) & Single-edge mass var. & Simple non-isogenous $J_T$ \\
Equal Hepp bound $\cH(G_1) = \cH(G_2)$ & Indeterminate & Primitive $\phi^4$ periods & Fails at $|E| = 36, h = 18$~\cite{Long2026HeppCounterexample} \\
Maximal-cut $\mathrm{MPL}$ness & Indeterminate (uncut) & Full numerator spaces & Blind to $q_e$ in NPA: $(5, 7)$ vs.\ $(2, 4)$ \\
Generic non-$\mathrm{MPL}$ family at fixed point & Indeterminate (arith.) & Single algebraic point & $I_7[3Z^2 + 5Z]$ collapses at $S = 15, t = 20$ \\
Formal $\rho(X_s)$, $H^8(\cX_t, \cB_t)$ & Indeterminate (MZV) & Fixed-point value & Requires Hepp rescaling (Prop.~\ref{ch02:prop_hepp_framed}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Strict $D = 4$ Independent-Mass $\MS$ $\mathrm{MPL}$ Block Dichotomy}\label{ch03:sec_ms_mpl}

\begin{theorem}[$D = 4$ independent-mass $\MS$ $\mathrm{MPL}$ block dichotomy]\label{ch03:thm_ms_mpl}
Let $G$ be a connected multigraph with unit scalar numerator, arbitrary fixed
positive integer propagator powers $\boldsymbol{\nu} \in \Z_{>0}^E$, mutually
independent positive squared masses $\mathbf{x} = (x_e)_{e \in E}$, and free
four-dimensional external sources $\mathbf{P}$. In strict $D = 4 - 2\epsilon$
pure $\MS$ (measure $e^{\gamma_E\epsilon}\mu^{2\epsilon}\,\dd^D q / (i\pi^{D/2})$
per loop, fixed $\mu$), \emph{conditional on the non-unipotence persistence of
the powered three-mass sunrise spectral density}
(Open Problem~\ref{ch03:open_sunrise_pow}), the renormalized finite part obeys
\begin{equation}\label{ch03:eq_ms_mpl}
  F_{G,\boldsymbol{\nu}}^{\MS}(\mathbf{P}, \mathbf{x}) \in \cM_{\C}
  \quad\Longleftrightarrow\quad
  \begin{cases}
    h(B) \le 1, & \text{for every active block } B,\\
    h(B) \le 2, & \text{for every inactive block } B.
  \end{cases}
\end{equation}
For $\boldsymbol{\nu} = \mathbf{1}$, this holds if and only if $G$ contains
neither a $B_4$ minor (four parallel edges) nor a $B_3$ minor separating two
distinct nonzero external sources.
\end{theorem}

\begin{proof}
\emph{Step 1: Sufficiency (unconditional).}
Under pure $\MS$, loop momenta decouple across cut vertices and every UV
forest decomposes blockwise (Proposition~\ref{ch01:prop_ms_proj}). If every
active block has $h(B) \le 1$ and every inactive block has $h(B) \le 2$, the
graph factors into bridges (rational), one-loop $n$-point functions ($\cM_{\C}$
through all required $\epsilon$-orders~\cite{DennerDittmaier2010,Weinzierl2022}),
and two-loop vacuum integrals ($\cM_{\C}$~\cite{BaubergerBerendsBohm1994,Freitas2016}).
On independent squared masses, the mass-raising operator
$\cD_{\boldsymbol{\nu}} = \prod_{e \in E} (-\partial_{x_e})^{\nu_e - 1}/(\nu_e - 1)!$
commutes with $\MS$ pole projection:
$F_{G,\boldsymbol{\nu}}^{\MS} = \cD_{\boldsymbol{\nu}} F_{G,\mathbf{1}}^{\MS}$
(subgraphs rendered UV-convergent by raising powers have vanishing derivatives
of old counterterms). Closure of $\cM_{\C}$ under algebraic differentiation
gives sufficiency for all $\boldsymbol{\nu} \in \Z_{>0}^E$.

\emph{Step 2: Mass-opening discontinuity identity.}
For a vacuum graph with $\MS$ finite part $V_{G,\boldsymbol{\nu}}^{\MS}(\mathbf{x})$
and any non-bridge, non-loop edge $e$ with squared mass $x_e = x$ and power
$a = \nu_e$, let $H = G - e$ carry external momenta $p, -p$ at the endpoints
of $e$. In the Bogoliubov--Zimmermann forest formula, every counterterm
containing $e$ is polynomial in $x$ (zero discontinuity in $x$), while
counterterms excluding $e$ assemble into the exact $\MS$ subtraction of $H$.
Differentiating sufficiently many times in $x$ yields a strictly convergent
radial representation whose antiderivative differs from
$V_{G,\mathbf{1}}^{\MS}$ only by a finite Taylor polynomial in $x$ (zero
discontinuity), and the subtracted Cauchy kernel isolates $t\,I_H^{\MS}(t)$.
Applying $(-\partial_{x_e})^{a-1}/(a - 1)!$ and the remaining mass derivatives
yields
\begin{equation}\label{ch03:eq_vg_open}
  \operatorname{Disc}_{x_e} V_{G,\boldsymbol{\nu}}^{\MS}(-t)
  = -\frac{2\pi i}{(a - 1)!}\,\partial_t^{a - 1}
    \Bigl[t\,I_{G - e, \boldsymbol{\nu}|_{E \setminus \{e\}}}^{\MS}(p_E^2 = t)\Bigr],
  \qquad t > 0.
\end{equation}

\emph{Step 3: Soft-mass distributional recovery.}
Write $\varrho_{N,\boldsymbol{\nu}}(s; \mathbf{x}) = \cD_{\boldsymbol{\nu}}
[\theta(s - \tau(\mathbf{x})) \Phi_N(s; \mathbf{x})]$ for the $N$-line
banana spectral distribution ($\tau = (\sum \sqrt{x_i})^2$). Adding a
unit-power edge of squared mass $x > 0$ applies the two-body convolution
kernel
\[
  (U_x f)(s) = \frac{1}{16\pi^2 s}
    \bigl\langle f(t),\,\theta\bigl((\sqrt{s} - \sqrt{x})^2 - t\bigr)\sqrt{\lambda(s, t, x)}\bigr\rangle,
  \qquad s > (\sqrt{\tau} + \sqrt{x})^2,
\]
and power $a$ applies $U_{x,a} = (-\partial_x)^{a-1} U_x / (a - 1)!$. Changing
variables to $z = s + x - t$ near $t = s$, the integral expands as
$A_f(s, x) + (\log x) B_f(s, x)$ with $A_f, B_f$ analytic at $x = 0$,
$A_f(s, 0) = (Tf)(s) = (16\pi^2 s)^{-1}(h_+ * f)$ ($h_+(s) = s\theta(s)$, so
$\partial_s^2(sTf) = (16\pi^2)^{-1} f$), and
$B_f(s, x) = \frac{x}{16\pi^2} f(s) + O(x^2)$. Taking finite limits yields
\begin{multline*}
  \lim_{x \downarrow 0} U_{x,1} f = Tf, \qquad
  \lim_{x \downarrow 0} x\partial_x(U_{x,2} f) = -\frac{1}{16\pi^2} f, \\
  \lim_{x \downarrow 0} x^{a - 2} U_{x,a} f = \frac{1}{16\pi^2(a - 1)(a - 2)} f
  \quad (a \ge 3),
\end{multline*}
locally uniformly above threshold and commuting with finite $s$-derivatives.

\emph{Step 4: Persistence under $s$-derivatives and heavy-block extraction.}
For any $N \ge 3$, applying the $a \ge 2$ limits first and then the $r$ limits
with $a = 1$ recovers $C_{\boldsymbol{\nu}} T^r \varrho_{3,(\nu_1,\nu_2,\nu_3)}(s)$
($C_{\boldsymbol{\nu}} \ne 0$). On analytic germs above threshold,
$(\partial_s^2 s)^r T^r \varrho_3 = (16\pi^2)^{-r} \varrho_3$. Setting
$h = s T^r \varrho_3$, the continuation space $V_h$ surjects onto that of
$\varrho_3$, which (under the hypothesis of Open Problem~\ref{ch03:open_sunrise_pow})
retains a nonzero non-unipotent quotient after any finite algebraic cover and
finite-index subgroup. Since $\ker(\partial_s^k|_{V_h})$ consists only of
polynomials of degree $< k$ (trivial monodromy), any $\cM_{\C}$-representation
of $\partial_s^k h$ would force unipotent monodromy, contradicting
Lemma~\ref{ch01:lem_monodromy}. Hence
$\partial_s^k(s\varrho_{N,\boldsymbol{\nu}}) \notin \cM_{\C}$ for all $k \ge 0$.

Now suppose an active block $B$ has $h(B) \ge 2$. By
Lemma~\ref{ch02:lem_active_bond}, $B$ contains a nonzero-flow bond $C$ of size
$N \ge 3$ separating two connected shores $H_L, H_R$. Applying
$r_0 = 2 h_G + 1$ derivatives to every heavy edge mass in $H = H_L \cup H_R$
kills every counterterm containing heavy edges and extracts a positive
constant multiple of $v_{H_L} v_{H_R} \varrho_{N,\boldsymbol{\nu}|_C}$ as the
heavy masses tend to $\infty$. If instead an inactive block $B$ has
$h(B) \ge 3$, open-ear decomposition yields a bond of size $\ge 4$; deleting
one edge $e$ of this bond leaves an active block of loop rank $\ge 2$ in
$B - e$, and \eqref{ch03:eq_vg_open} rules out membership in $\cM_{\C}$.
Specializing all other blocks (which carry disjoint independent masses) to
generic positive algebraic points transfers non-membership from the violating
block to $G$.
\end{proof}

\begin{remark}[Dependent-mass counterexample in Theorem~\ref{ch03:thm_ms_mpl}]\label{ch03:rem_ms_mpl_ce}
Theorem~\ref{ch03:thm_ms_mpl} is strictly an independent-mass dichotomy. On
equal-mass loci, cancellation can drop the function class---for example,
Broadhurst's equal-mass $K_4$ tetrahedron reduces to $12$th-root-of-unity
$\mathrm{MPL}$s~\cite{Broadhurst2024LL} even though $h(K_4) = 3$. Moreover,
$F_{G,\boldsymbol{\nu}}^{\MS} = \cD_{\boldsymbol{\nu}} F_{G,\mathbf{1}}^{\MS}$
fails on dependent mass loci: on an equal-mass bubble ($x_1 = x_2 = x$),
$\partial_x F(x, x) = (\partial_1 F + \partial_2 F)(x, x) \ne \partial_1 F(x, x)$,
losing asymmetric increments such as $(\nu_1, \nu_2) = (2, 1)$.
\end{remark}

\begin{openproblem}[Standalone verification of powered three-mass sunrise non-unipotence]\label{ch03:open_sunrise_pow}
Prove unconditionally (without relying on an unarchived auxiliary note) that
for every fixed triple of positive integer propagator powers
$(\nu_1, \nu_2, \nu_3) \in \Z_{>0}^3$, the three-mass sunrise spectral density
$\varrho_{3,(\nu_1,\nu_2,\nu_3)}(s; x_1, x_2, x_3)$ carries non-unipotent
monodromy over $\cM_{\C}$ (standard for $\boldsymbol{\nu} = (1, 1, 1)$ via the
sunrise elliptic curve~\cite{BlochVanhove2013}). Closing this single sub-step
removes the conditional hypothesis from Theorem~\ref{ch03:thm_ms_mpl} for all
$\boldsymbol{\nu} \in \Z_{>0}^E$.
\end{openproblem}

\section{First-Jet Ideals, Bond Contractions, and Mass-Axis Trichotomy}\label{ch03:sec_jets_bond}

Fix even dimension $D = 2q \in 2\Z_{>0}$, independent positive squared masses
$a_e > 0$, and positive integer propagator powers $\nu_e$ satisfying
\eqref{ch01:eq_conv}. With per-loop measure $\dd^{2q} p / \pi^q$ and edge
factors $\Gamma(\nu_e)/(k_e^2 + a_e)^{\nu_e}$ (except in
Lemma~\ref{ch03:lem_es}, where Gamma factors are dropped so subdivided edges
merge identically), define $D_e = a_e \partial_{a_e}$, the mother integral
$F = J_{G,\nu}$, and the first jets $F_e = D_e F = -a_e J_{G,\nu + \mathbf{1}_e}$,
working over $k = \C(\mathbf{a})$.

\subsection{Ear-Decomposition Building Blocks (\textsc{EL1}, \textsc{EL5}, \textsc{EQ1}, \textsc{EJ1}--\textsc{EJ4}, \textsc{ES1}--\textsc{ES4})}

\begin{lemma}[One-loop radial basis, \textsc{EL1}]\label{ch03:lem_el1}
Consider a path of $m$ edges with total power $N = \sum_{i=1}^m n_i$ and
independent squared masses $b_1, \dots, b_m > 0$. Set
$D(s) = \prod_{i=1}^m (s + b_i)^{n_i}$, $P(s) = [D(s)]_{<q}$ (Taylor
truncation at $s = 0$ retaining degrees $< q$), and
$\lambda_i = P(-b_i)/(-b_i)^q$.
\begin{enumerate}
  \item If $N > q$, let $L = \int_0^\infty s^{q-1} D(s)^{-1}\,\dd s$. Then $L$
  and all $D_i L$ lie in the $\C(b)$-span of $1$ and $\log(b_i/b_m)$
  ($i < m$). The $m \times m$ coefficient matrix of
  $(L, D_1 L, \dots, D_{m-1} L)$ is invertible over $\C(b)$, and
  \begin{equation}\label{ch03:eq_el1}
    \sum_{i=1}^{m} \lambda_i D_i L = 1, \qquad
    \sum_{i=1}^{m} D_i L = (q - N)L.
  \end{equation}
  In particular, the $m - 1$ anchored ratios $D_i L / L$ ($i < m$) are
  algebraically independent over $\C(b)$ and rationally recover all
  $\log(b_i/b_m)$ and $L$.
  \item If $N = q$, let
  $\ell(b) = \lim_{R \to \infty}\bigl(\int_0^R s^{q-1} D(s)^{-1}\,\dd s - \log R\bigr)$.
  Then $\sum_{i=1}^m D_i \ell = -1$, and any $m - 1$ derivatives $D_i \ell$
  form an invertible affine-linear transformation of the $m - 1$ independent
  logarithms $\log(b_i/b_m)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), if a $\C(b)$-linear combination $c_0 L + \sum_{i < m} c_i D_i L$ has
zero logarithmic part (zero residue at every $s = -b_i$), its rational
integrand has a unique rational antiderivative $U(s)$ vanishing at $\infty$,
with pole order at $-b_i$ at most $n_i + \mathbf{1}_{i < m} - 1$ and decay at
least $s^{q-N}$. Hence $UD$ is a polynomial of degree $\le q$ divisible by
$(s + b_m)$. Because the relation forces $U(0) = 0$ and $U'$ vanishes to order
$q - 1$ at $s = 0$, $UD$ is also divisible by $s^q$, forcing $U \equiv 0$ and
all $c_i = 0$. For \eqref{ch03:eq_el1}, partial fractions of
$(-P(s)/D(s))'/(s^{q-1}/D(s))$ give residue $-b_i n_i \lambda_i$ at $s = -b_i$;
multiplying by $s^{q-1}/D(s)$ and integrating over $(0, \infty)$ yields
$\sum_i \lambda_i D_i L = \int_0^\infty (-P/D)'\,\dd s = P(0)/D(0) = 1$, and
the second identity is Euler homogeneity.

For (2), $\sum_i D_i \ell = -1$ follows by scaling $b \mapsto \Lambda b$ and
$s \mapsto \Lambda s$. If $\sum_i c_i D_i \ell$ has zero logarithmic part, its
vanishing-at-$\infty$ antiderivative $U$ has $UD$ of degree $\le q - 1$ and
$U(s) = U(0) + O(s^q)$, forcing $UD = U(0)P$, a one-dimensional space spanned
by $c_i = 1$. Thus the coefficient matrix has one-dimensional left and right
kernels ($\langle \mathbf{1} \rangle$), so deleting any row gives an
invertible affine map onto the $m - 1$ independent logarithms.
\end{proof}

Now let $H(s)$ be the complete Euclidean integral of a convergent positive-mass
connected graph with external momenta $p, -p$ ($s = p^2$) at distinct vertices
$u, v$ and squared masses $\alpha$. In the Schwinger representation of $H(s)$
the factor $e^{-sR}$ appears, where $R$ is the effective resistance of the
parameter network between $u$ and $v$. For positive Schwinger parameters
$0 < R \le \sum_e x_e$, so expanding $e^{-sR}$ gives
$H(s) = \sum_{k \ge 0} H_k s^k$ near $s = 0$ with $(-1)^k H_k > 0$; each $H_k$
is analytic in the old masses, and the radius of convergence is uniform on
compact subsets of the positive-mass domain. This uses the complete Euclidean
function and makes no function-type assumption.

Attach a new open ear from $u$ to $v$ of $m$ edges, powers $n_1, \dots, n_m$,
$N = \sum n_i \ge q$, $d = N - q \ge 0$, and squared masses
$t b_1, \dots, t b_m$. The new graph converges: only the complete new path
can create a new loop together with an old $u$--$v$ path, and the old powers
retain a strict convergence margin. With the per-edge normalization
$\Gamma(q)/\prod_i \Gamma(n_i)$ and $X = -\log t$, the scaled vacuum integral
$Y(t, b, \alpha) = t^d \int_0^\infty s^{q-1} H(s) \prod (s + t b_i)^{-n_i}\,\dd s$
has the exact differentiable asymptotic expansion
\begin{equation}\label{ch03:eq_el3}
  Y = \sum_{0 \le k < d} t^k L_k(b) H_k
      + t^d\bigl\{H_d(X + \ell_d(b)) + G_d(\alpha)\bigr\}
      + O\bigl(t^{d+1}(1 + |X|)\bigr),
\end{equation}
where $L_k = \int_0^\infty s^{q+k-1} D(s)^{-1}\,\dd s$,
$\ell_d = \operatorname{FP}\int_0^\infty s^{q+d-1} D(s)^{-1}\,\dd s$
(the finite part at infinity after subtracting $\log R$ when $d = 0$), and
$G_d = \operatorname{FP}\int_0^\infty s^{-d-1} H(s)\,\dd s$ (the finite part
at zero defined by subtracting
$\sum_{k<d} H_k\epsilon^{k-d}/(d-k) - H_d\log\epsilon$ before letting
$\epsilon \downarrow 0$). All $L_k$ and $\ell_d$ are rational-logarithmic
functions of $b$.

For the strict expansion, subtract from $H(s)$ its Taylor polynomial at
$s = 0$ of arbitrary order, change variable $s = t v$ and integrate the
rational function up to $1/t$ by Laurent expansion, then expand the remainder
and the $s \ge 1$ region in $\prod_i(1 + t b_i/s)^{-n_i}$. The subtracted
Taylor order is taken above the required order, the large end is controlled
by convergence of the old graph, and the tail terms with $k < d$ contribute
$-H_k/(d-k)$ to $G_d$, while the first logarithm appears at $k = d$. Thus
\eqref{ch03:eq_el3} and its arbitrary-order power-logarithmic version hold.
Finite-order mass Euler derivatives and $E = t\partial_t$ may be taken
simultaneously by the same estimates (or by Cauchy's formula on a small
complex $t$-neighborhood and a complex neighborhood of the masses). The
truncation point $1$ may be replaced by any positive number; convergence of
the Taylor series at $0$ up to $1$ is not needed.

\medskip
\noindent\textit{Formal coefficient derivations (EL4).}
For the independence proofs put all old-mass coefficient germs, including
$\C(\alpha)$ and all required mass derivatives, into a field $K$; adjoin
$b_i$, formally independent $\log b_i$, $X$, and the Laurent series in $t$.
The mass-ratio logarithms remain independent over the old coefficient field,
and one may fix the old masses while winding $b_i$ independently. Any
rational polynomial relation among the actual quantities, after clearing
denominators, holds in the formal expansion by uniqueness of the
power-logarithmic expansion. Admissible derivations of $K$ kill $\C(\alpha)$
and may be chosen to kill $b_i$, $\log b_i$, $X$, $t$; they are extended from
a transcendence basis of $K$ over $\C(\alpha)$ (in characteristic zero the
algebraic part is separable). They need not commute with the physical mass
derivations, so all $D_i H_k$ must be listed among the coefficient functions.
If these derivations produce a nonzero full-rank minor on the output, the
output is algebraically independent over $\C(\alpha, b, t)$; this is the
ordinary differential criterion applied to a minimal-degree nonzero relation.
No realization of the formal derivations as actual Hodge or arithmetic actions
is needed.

\begin{lemma}[Ear lifting when $N \ge q$, \textsc{EL5}]\label{ch03:lem_el5}
If the old vacuum mother integral $H_0$ and $r$ selected single-edge
derivatives $D_{\alpha_i} H_0$ are jointly algebraically independent over
$\C(\alpha)$, then after adding an open ear of $m$ edges with total power
$N \ge q$, the new mother integral, the same $r$ old-edge derivatives, and all
$m$ new-edge derivatives are jointly algebraically independent over
$\C(\alpha, tb)$.
\end{lemma}

\begin{proof}
Set $E = t\partial_t$ and replace the $m$-th new derivative by
$EY = dY + \sum_{j=1}^m D_j Y$ (an invertible linear change). If $d > 0$, the
$t^0$ coefficients of $(Y, D_{\alpha_i} Y, D_j Y\,[j < m])$ are
$(L_0 H_0, L_0 D_{\alpha_i} H_0, (D_j L_0)H_0)$. By Lemma~\ref{ch03:lem_el1}(1),
dividing by $L_0 H_0$ recovers all $m - 1$ independent logarithms
$\log(b_j/b_m)$, hence $L_0$ and $(H_0, D_{\alpha_i} H_0)$. Appending
$\partial_X$ gives $0$ at order $t^0$ on all rows and $d H_d \ne 0$ on $EY$ at
order $t^d$ (with all other rows starting at $t^d$ or higher), so the Jacobian
determinant is nonzero. If $d = 0$, the $t^0$ terms give $EY = -H_0$,
$D_j Y / H_0 = D_j \ell_0$ (recovering all $m - 1$ logarithms by
Lemma~\ref{ch03:lem_el1}(2)), and leading $X$-coefficients
$(H_0, D_{\alpha_i} H_0)$ in $(Y, D_{\alpha_i} Y)$. Applying the formal
coefficient derivations (EL4) to this table and adjoining $\partial_X$ proves
independence.
\end{proof}

The ear-lifting argument has two limitations. An open ear carries only a
total-power hypothesis; individual new-edge powers may be below, equal to, or
above $q$. If the total power is below $q$, the order of terms in
\eqref{ch03:eq_el3} changes and the present proof does not directly apply.
Also, if the old graph is only one loop, the mother integral together with a
deleted-anchor rising-power table is still short of one independent dimension,
so EL5 alone does not start the induction; the next step starts from a
two-loop graph with three parallel paths.

\begin{lemma}[Two-loop theta start when one path has $N \ge q$, \textsc{EQ1}]\label{ch03:lem_eq1}
Let $A, B, C$ be three internally disjoint nonempty paths between two vertices
(single edges allowed) with total powers $u, v, N$ satisfying the convergence
conditions, in particular $u + v > q$, $N \ge q$, and $u + v + N > 2q$; all
vacuum first-order readings converge and individual edge powers may differ
arbitrarily. Let
$A \cup B$ have $r$ edges (masses $\alpha$) and $C$ have $m$ edges (masses
$tb$). Set $\cA = \sum_{i \in A \cup B} \lambda_i D_{\alpha_i}$ (so
$\cA H_0 = 1$ by Lemma~\ref{ch03:lem_el1}), $C_d = H_d \ne 0$, and $G = G_d$
from \eqref{ch03:eq_el3}. Then
$W := \cA G - G\,\cA C_d / C_d$ is transcendental over
$K_0 = \C(\alpha, \log\alpha)$, and the mother integral together with any
$r + m - 1$ single-edge derivatives of the theta graph are algebraically
independent over $\C(\alpha, tb)$. The complete relation ideal among the
mother integral and all $r + m$ single-edge derivatives is generated only by
the total-scaling relation. The proof covers $q = 1$, the case of a low-power
edge on any loop, and uses no known closed form for two-loop integrals.
\end{lemma}

\begin{proof}
\emph{Step 1: Simultaneous mass merging.}
The functions $H, H_k, G_d$ are analytic on the full positive-mass domain,
including diagonal coincidences, by the uniform control of the ear
decomposition, and $C_d \ne 0$. The coefficients of $\cA$ are analytic and
equal for equal mass variables, so $\cA$ is tangent to the mass-merging
diagonals and the merged operator is computed from the total powers. If $W$
had an algebraic relation, clear denominators, set sequentially the two
merging variables on a path to $a$ and $a + \epsilon$, and expand in the
positive domain using logarithms. The coefficients of the relation polynomial
are not all zero as power series in $\epsilon$, since they are not all zero
before merging. Taking the common minimal $\epsilon$-order gives a nonzero
polynomial whose coefficients involve only the remaining masses and their
logarithms and which vanishes at the merged $W$. One cannot simply evaluate
the coefficients on the diagonal while ignoring that they may vanish
simultaneously. Repeating this sequential merging on each path reduces the
question to two remaining masses $a, b$.

\emph{Step 2: Two remaining masses.}
Put $w = u + v - q > 0$ and $M(x) = ax + b(1 - x)$. For
$0 < \Re z < \min(u, v, w)$, extracting the residue and finite part at
$z = -d$ of the Mellin transform
\[
 \int_0^\infty s^{z-1} H(s)\,\dd s
 = \frac{\Gamma(q)\Gamma(z)\Gamma(w-z)}{\Gamma(u)\Gamma(v)}
   \int_0^1 x^{u-z-1}(1-x)^{v-z-1} M(x)^{z-w}\,\dd x
\]
gives $C_d = c\int_0^1 R(x)\,\dd x$ and
$G = (\text{const})C_d + c\int_0^1 R(x)[\log M(x) - \log x - \log(1-x)]\,\dd x$,
with the same finite-part normalization as in \eqref{ch03:eq_el3}, where
$R(x) = x^{u+d-1}(1-x)^{v+d-1} M(x)^{-w-d}$ and
$c = (-1)^d\Gamma(q)\Gamma(w+d)/(d!\Gamma(u)\Gamma(v))$. The $\log M$ term
reduces by the substitution $s \mapsto M$ to rational-logarithmic terms; the
principal parts of $-\log x - \log(1-x)$ give the simple-pole contribution,
while the remaining rational parts integrate to rational-logarithmic terms.
Putting $x_0 = -b/(a - b)$ and
$B = c\Res_{x=x_0} R(x)\,\dd x \in \C(a, b)^\times$ (nonzero since the
numerator has degree $u + v + 2d - 2 \ge w + d - 1$ and the derivative of
order $w + d - 1$ at $x_0$ does not vanish identically), we get
$C_d = B\log(a/b) + R_0(a, b)$ and
$G = (\text{rational-log terms}) + B\{\Li_2(1 - b/a) - \Li_2(1 - a/b)\}$,
and by $x \mapsto 1 - x$ and $\int_0^1 \log x/(x - x_0)\,\dd x = \Li_2(1/x_0)$
the dilogarithm difference equals
$-2\Li_2(1 - a/b) - \frac12\log^2(a/b)$. Thus
$G = -2B\,\Li_2(1 - a/b) + (\text{terms in }\C(a, b, \log a, \log b))$.
Because $\Li_2(1 - a/b)$ is transcendental over $\C(a, b, \log a, \log b)$:
its $a$-derivative is $\log(a/b)/(b - a)$, and looping first around $a = 0$
and then repeatedly around $a = b$ adds a nonzero constant each time while
leaving the base field unchanged. By homogeneity $R_0/B$ depends only on
$a/b$. Hence $W$ is transcendental over $K_0$ iff $\cA(C_d/B) \ne 0$. Its
$\cA$-derivative cannot cancel the simple pole of
$(\lambda_a - \lambda_b)/(a - b)$ unless $\lambda_a = \lambda_b$, which by
Euler homogeneity and $\cA H_0 = 1$ would force $H_0$ to be rational,
contradicting $B \not\equiv 0$ at $d = 0$.

\emph{Step 3: Independence for $d > 0$.}
If $d > 0$, set $\cB = \sum_{j \in C} \lambda_j' D_j$ ($\cB L_0 = 1$) and
take the $r + m - 2$ anchored ratios $D_i Y / Y$ (all old and new edge
derivations with one anchor deleted in each group), the combination
$Z := Y - (\cA Y)(\cB Y)$, and $EY$. At $t^0$ the ratios recover all old and
new mass-ratio logarithms because $Y|_0 = H L$, $(\cA Y)|_0 = L$, and
$(\cB Y)|_0 = H$; the derivative choices fix one absolute logarithm per group.
Both $Z$ and $EY$ vanish at $t^0$. Picking a derivation $\delta$ killing $K_0$
with $\delta W \ne 0$, the matrix of the last two rows and columns
$(\partial_X, \delta)$ at order $t^d$ is
\[
 \begin{pmatrix}
   C_d - H\cA C_d & \delta(G - H\cA G)\\
   d C_d & d\,\delta G
 \end{pmatrix},
\]
where $\cB$ eliminates $G$ and $C_d X$; here $\delta$ is not assumed to
commute with $\cA$. Its determinant is $d H C_d\,\delta W \ne 0$, so the full
Jacobian has nonzero $t^{2d}$ coefficient and the $r + m$ quantities are
independent.

\emph{Step 4: Independence for $d = 0$.}
If $d = 0$, at order $t^0$ one has
$Y = H(X + \ell_0) + G$, $EY = -H$, and
$\cA Y = X + \ell_0 + \cA G$. Thus $D_j Y / H = D_j \ell_0$ recovers all
$m - 1$ new mass-ratio logarithms, and $\cA Y - Y/H = W$ (since $C_0 = H$,
$\cA H = 1$) recovers $W$. Together with $H$ these are $m + 1$ independent
quantities because $H$ has a nonzero logarithmic part and Step 2 holds. In
the old group choose $r - 2$ derivatives $D_i H$ so that they and $H$ are
independent; this is possible by the invertible coefficient matrix of
Lemma~\ref{ch03:lem_el1}. Taking the corresponding $D_i Y$ and $\cA Y$, whose
leading $X$-terms are $X D_i H$ and $X$, and lifting by the $X$-leading term
and the $t$-constant term yields $r + m$ independent quantities.

Finally, total mass scaling shows any omitted edge is equivalent: the mother
integral together with the table of derivatives of any one deleted edge
recovers all first-order values, and independence reaches this upper bound.
Hence any such table is independent and the total-scaling relation generates
the complete relation ideal.
\end{proof}

\medskip
\noindent\textit{Scope of the two-loop start.}
The proof never requires an edge power to equal $q$. The starting condition is
that at least one path has total power at least $q$ while the other two form a
convergent loop; when further open ears are attached via
Lemma~\ref{ch03:lem_el5}, the power condition constrains only the total power
of the new path. Convergent graphs whose three path total powers are all
below $q$ are not covered by this step.

\begin{lemma}[Single-logarithm first-jet boost, \textsc{EJ1}--\textsc{EJ4}]\label{ch03:lem_ej}
Let $D_1, \dots, D_k$ be commuting derivations on $\alpha$ (Euler derivatives
or ordinary partial derivatives), and let $x$ be a new variable with
$X = -\log x$, $\cE = x\partial_x$ (acting on coefficients), and
$E = \cE - \partial_X$. Let $Y = A(x)X + B(x)$ with $A \in K[[x]]$ and
$B \in K((x))$ over a meromorphic germ field $K$ containing all derivatives of
$\alpha$. If the components of $P(A(0)) = (A(0), D_1 A(0), \dots, D_k A(0))$
are algebraically independent over $\C(\alpha)$, then $P(Y)$ and $EY$ are
algebraically independent over $\C(\alpha, x)$. Any relation among the actual
functions becomes a formal relation, so it suffices to prove the claim for
formal series; extracting a known integer power $x^k$ from $A$ is an
invertible base-field change on the first-jet table. Consequently, adding a
single edge of \emph{any} positive integer power $n \ge 1$ between two
distinct vertices of a convergent positive-mass loopless vacuum graph
preserves algebraic independence of $F$ and any selected subset of old
single-edge derivatives, while adjoining the new edge's derivative.
\end{lemma}

\begin{proof}
Set $r = k + 1$, pick derivations $\delta_1, \dots, \delta_r : K \to K$
vanishing on $\C(\alpha)$ with $J = (\delta_j P(A))_j$ invertible at $x = 0$.
The derivations $\delta_j$ exist by choosing a transcendence basis; they need
not commute with the physical mass derivatives. To make them commute, use the
injective map $f \mapsto Tf = \sum_{\gamma \ge 0}
(\partial_\alpha^\gamma f) z^\gamma/\gamma!$ (that is,
$\alpha \mapsto \alpha + z$), represent $D_i$ in the target by
$\partial_{z_i}$ or $(\alpha_i + z_i)\partial_{z_i}$, and define $\delta_j$
coefficientwise. Pass to the fraction field of the $z$-series ring and then
to power series in $x$; all derivations and $\cE$ commute, and the $z$
constant term leaves the required full rank unchanged. We omit $T$ below.
If $P(Y)$ and $EY$ were algebraically dependent, the $(r+1) \times (r+1)$
Jacobian with respect to $(\delta_1, \dots, \delta_r, \partial_X)$ would
vanish identically. Put
$a = P(A)$, $\rho = J^{-1} a$, and $L = (\delta_j \cE A)_j J^{-1} \in x(K')[[x]]^r$.
The relevant block matrix after subtracting $L$ times the first $r$ rows from
the last row is
\[
 \begin{pmatrix}
   XJ + (\delta_j P(B))_j & a\\
   h & \cE A - La
 \end{pmatrix},
 \qquad
 h = (\delta_j \cE B - \delta_j A)_j - L(\delta_j P(B))_j .
\]
Comparing the coefficients of $X^r$ and $X^{r-1}$ (the cofactor matrix has
leading term $X^{r-1}\det(J)J^{-1}$, including $r = 1$) gives
$\cE A = La$ and $h\rho = 0$. Since $J$ is invertible at $x = 0$, $\rho$ has
no pole and all $L_i \in x K'[[x]]$.

For $\cV = \cE - \sum_{i=1}^k L_i D_i$, we have $\cV A = L_0 A$ and
$\cV(\delta A) = L_0\,\delta A$. Differentiating $(\delta A)\rho = A$ and
$(D_i \delta A)\rho = D_i A$ gives $(\delta A)D_i \rho = 0$ and
$(\delta A)\cV\rho = 0$. Applying $\cV$ to the first relation and using
$[\cV, D_i] = \sum_l (D_i L_l) D_l$ gives
$(\delta A)D_i \cV\rho = 0$, while applying $D_i$ to the second gives
$(D_i \delta A)\cV\rho = 0$; hence $J\cV\rho = 0$ and $\cV\rho = 0$.
Substituting into $h\rho = 0$ gives
$(\cV - L_0)((\delta B)\rho) = A$, hence
$\cV((\delta B)\rho/A) = 1$, impossible for any Laurent series
$g = (\delta B)\rho/A$ because $L_i = O(x)$ implies $\cV g$ has zero constant
term and nonzero coefficient on any negative leading term. Thus the
obstruction to rank loss is the fixed constant term of the Euler differential
of a single logarithm; merely finding one logarithmic term without
controlling all earlier powers is insufficient. For the graph corollary, the
old graph is connected, positive-mass, vacuum, loopless and convergent. If
$n \ge q$, apply Lemma~\ref{ch03:lem_el5}. If $1 \le n < q$, set $e = q - n$
and use the small-loop expansion of the light-monodromy lemma: with the
per-edge $\Gamma$-normalization,
$x^{-e} F_{\mathrm{new}} = A(x)(-\log x) + B(x)$ where $A$ is holomorphic
near $x = 0$, $A(0) = (-1)^e F_{\mathrm{old}}/e!$, and the non-logarithmic
part has pole order at most $e$; old masses remain free analytic parameters.
Applying the formal claim gives the result, and restoring powers of $x$ is an
invertible transformation. The methods for $n \ge q$ and $n \le q$ coincide at
$n = q$.
\end{proof}

\medskip
\noindent\textit{Generalization to polynomial numerators (EJ4, $1 \le n \le q$).}
The same conclusion holds for any complete polynomial numerator satisfying the
light-monodromy condition and deletable edges, with a fixed Euclidean
injection. The old table to which the formal claim is applied must come from
the same numerator restricted at zero momentum of the new edge, and must not
contain the new mass. If the restriction vanishes at zero new-edge momentum,
use instead the first genuinely nonzero spherical-average derivative of the
light-monodromy expansion; if it gives a sufficiently independent old leading
table, the lift still holds. Nonzero signed numerators are not automatically
covered by this statement.

\begin{lemma}[Edge subdivision (\textsc{ES1}) and low-power two-loop start (\textsc{ES3}--\textsc{ES4})]\label{ch03:lem_es}
Dropping edge $\Gamma$-factors (so subdivided edges merge identically) in a
convergent positive-mass vacuum graph in $D = 2q$:
\begin{enumerate}
  \item (\textsc{ES1}): Subdividing a non-bridge edge of power
  $N = \sum_{i=1}^m n_i$ into a path of $m \ge 2$ edges with independent
  squared masses $x_1, \dots, x_m > 0$ (no external momentum at internal
  vertices) preserves independence of $F$ and any independent old single-edge
  derivatives while replacing the old edge (if present) by all $m$ new
  derivatives, or otherwise adjoining any $m - 1$ new derivatives (net gain
  $m - 1$). The subdivided graph remains convergent because its positive
  denominators are comparable on the full momentum domain to a single
  denominator of power $N$.
  \item (\textsc{ES3}--\textsc{ES4}): For a two-vertex, three-edge graph with
  powers $(u, v, n)$ satisfying the convergence conditions, explicitly
  $u + v > q$, $u + n > q$, $v + n > q$, $u + v + n > 2q$, and
  $1 \le n < q$, the mother integral and any two single-edge derivatives are
  algebraically independent over $\C(a, b, x)$, and the complete relation
  ideal among the mother integral and its three single-edge derivatives is
  generated only by the total-scaling relation. Combined with
  Lemma~\ref{ch03:lem_eq1} and (1), \emph{every} convergent three-path
  two-loop graph has full first-jet transcendence degree: the mother integral
  together with any table obtained by deleting one edge and taking all
  single-edge increments is algebraically independent, with no extra power
  conditions.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), put $x_i = z + \varepsilon c_i$ (small $z > 0$, free distinct
$c_i$). The new vacuum integral is
$F = \int_0^\infty f(s)\prod_i(s+x_i)^{-n_i}\,\dd s$ with
$f(s) = s^{q-1}H(s)/\Gamma(q)$; the remainder graph converges and $H$ is
holomorphic near zero with $H(0) > 0$ by the ear expansion. At
$\varepsilon = 0$ the integral is regular and $F \to F_{\mathrm{old}}(z)$
with the same limit for old-edge derivatives; also
$D_{x_i} F \to (n_i/N)D_z F_{\mathrm{old}}$ as $\varepsilon \to 0$
(\textsc{ES1}). For sufficiently small, nonzero, pairwise distinct $x_i$, the
original function is affine in $X_i = -\log x_i$ with coefficients $T_j$,
\[
 T_j = \Res_{s=-x_j} f(s)\prod_i(s+x_i)^{-n_i}\,\dd s .
\]
The large-$s$ part is single-valued; a Cauchy decomposition on a circle
enclosing all small poles separates the principal parts and shows that a
simple pole gives the only logarithmic term. Each $x_j$ may wind around zero
independently while avoiding the others, so any rational polynomial relation
must persist under arbitrary complex shifts of all $X_j$; integer loops
$2\pi i$ followed by polynomial continuation justify this, and the derivative
shifts by the constant translation amount times derivatives of $T_j$. Putting
$s = -z + \varepsilon u$ and
$R_j(c) = \Res_{u=-c_j}\prod_i(u+c_i)^{-n_i}\,\dd u$ gives
\[
 \begin{aligned}
  T_j &= \varepsilon^{1-N}\{f(-z)R_j + O(\varepsilon)\},\\
  D_{x_i}T_j &= \varepsilon^{-N}\{z f(-z)\partial_{c_i}R_j + O(\varepsilon)\}.
 \end{aligned}
\]
The matrix $(\partial_{c_i}R_j)$ has left and right kernels both equal to
$\langle \mathbf{1} \rangle$: a vanishing-at-$\infty$ antiderivative of a
residue-free linear combination has pole order $\le n_i$ and decay $u^{-N}$,
hence is proportional to $\prod_i(u+c_i)^{-n_i}$. Forming a shifted polynomial
relation and substituting translation amounts $\varepsilon^N v_j$, at
$\varepsilon = 0$ the mother integral and old-edge derivatives stay fixed,
while the new-edge Euler derivatives acquire the increment
$z f(-z)\sum_j(\partial_{c_i}R_j)v_j$; since $f(-z) \ne 0$ for small positive
$z$, the increments span exactly the vectors with coordinate sum zero. If the
old edge is selected, use the sum of new-edge derivatives and any one deleted
derivative as equivalent coordinates; otherwise use the deleted-derivative
coordinates directly. To check the base field, clear denominators in a
putative relation, substitute $x_i = z + \varepsilon c_i$, and take the
minimal $\varepsilon$-order among all coefficients. The substitution is
injective, so the resulting relation is a nonzero polynomial in
$z, c, \alpha$. Its lowest order only sees the limiting directions above; the
$m - 1$ free directions and the already independent old data cannot satisfy
it because $c$ is independent of the old data, a contradiction. When
logarithmic coefficients are separated, denominators from mass differences may
appear; the physical integral is analytic at collisions, and the proof only
takes the shifted limits without treating divergent terms separately as
physical output.

For (2), set $e = q - n > 0$, $w = u + v - q$, and let $H(s)$ be the
two-point integral of the $u, v$ edges with $H = H(0)$. The convergence
conditions imply $e < \min(u, v, w)$. Put
$M(z) = \int_0^\infty s^{z-1}H(s)\,\dd s$,
$G = \operatorname{FP}_{z=0}M(z)$, $h_k = (-1)^k\binom{n+k-1}{k}$,
$\ell = \log(a/b)$, and $U = \Li_2(1 - a/b)$; $\ell$ and $U$ are
algebraically independent over $\C(a, b)$. Then
\[
 Y := x^{-e}\int_0^\infty s^{q-1} H(s)(s + x)^{-n}\,\dd s
 = \sum_{k=0}^{e-1} x^{k-e} h_k M(e - k) + h_e(H X + G) + c H
 + O(x(1 + |X|)),
\]
with $X = -\log x$ and $c$ a constant. In the derivation, expand
$(1 + x/s)^{-n}$ to order $k < e$ for $s > 0$, where each term converges; on
$s \le 1$ subtract $H(0)$, then the constant part gives $h_e X + c$ by
$s = x v$ with large-end coefficient $h_e/v$, while the remainder
$H(s) - H(0) = O(s)$ and the outer segment give $h_e G$. Subtracting an
arbitrary Taylor polynomial gives a full differentiable power-logarithmic
expansion as in the ear-lifting proof. Writing $H = B\ell + R$ and
$G = -2B U + (\text{terms in }\C(a,b,\log a,\log b))$ with
$B, R \in \C(a,b)$ and $B \ne 0$, one has
$M(l) = B_l\ell + R_l$ with $B_l \ne 0$ and rational $B_l, R_l$ for every
integer $1 \le l \le e$: substituting $z = l$ in the Mellin transform gives
numerator $y^{u-l-1}(1-y)^{v-l-1}$ of degree $u + v - 2l - 2$, the simple-pole
coefficient needs a derivative of order $w - l - 1$, and the difference is
$q - l - 1 \ge 0$, hence nonzero; all powers are legal because
$l < \min(u, v, w)$. Applying the three derivation columns of EL4 to
$(Y, D_a Y, E Y)$ -- first $\partial_\ell$ fixing $\log b, U$, second
$\partial_U$ fixing all mass logarithms, and third $\partial_X$ -- gives
$-e B_e \ne 0$ in the $EY$ row at order $x^{-e}$, while the other two columns
start at the constant term and have zero constant term in the last row; the
front $2 \times 2$ block at $x^0$ is
\[
 h_e\begin{pmatrix} -2B & H \\ -2D_a B & D_a H \end{pmatrix},
\]
which is nonsingular because $D_a(H/B) \ne 0$ (the derivative of a rational
function cannot cancel the simple residue of the derivative of $\log(a/b)$).
Here the derivations act on the already computed $D_a G$, and $D_a U$ lies in
the mass-logarithm field. Hence the coefficient of $x^{-e}$ in the
$3 \times 3$ determinant is nonzero, yielding three independent quantities.
Total scaling makes every deleted-anchor table equivalent, and because the
mother integral and any two single-edge derivatives are independent, the
single total-scaling linear relation generates the complete relation ideal.

\emph{ES4 assembly.} For any convergent three-path two-loop graph, first
compress each path to a single edge whose power is the total path power. Every
pairwise sum and the total power satisfy the convergence conditions of the
compressed graph because they correspond to cycles and the whole graph of the
original graph. Start from Lemma~\ref{ch03:lem_eq1} if one path has total
power $\ge q$, or from (\textsc{ES3}) otherwise, and then use (\textsc{ES1})
to restore the positive-integer subdivisions of every path. Thus no extra
power conditions are needed and the mother integral together with any
delete-one full single rising table is independent. For each subsequent open
new path, add one single edge of the total path power by EJ4 and then restore
its subdivision by (\textsc{ES1}); this gives the complete induction.
\end{proof}

\subsection{Complete First-Jet Classifications (\textsc{EX1} and \textsc{XG})}

\begin{theorem}[Vacuum first-jet classification, \textsc{EX1}]\label{ch03:thm_ex1}
Let $G = (V, E)$ be a connected multigraph in $D = 2q$, with independent
positive squared masses $a_e > 0$, zero external momenta, and positive integer
powers $\nu_e$ satisfying \eqref{ch01:eq_conv}. Remove all bridges and
self-loops; let $C_1, \dots, C_c$ be the remaining circle-matroid blocks, with
total edge count $s = \sum_{j=1}^c |C_j|$, loop ranks
$h_C = |C| - |V(C)| + 1$, and $\mu_C = \sum_{e \in C} \nu_e - q h_C > 0$. Put
\[
  B_0 = \prod_{e\text{ bridge}} \Gamma(\nu_e) a_e^{-\nu_e}
        \prod_{e\text{ loop}} \Gamma(\nu_e - q) a_e^{q - \nu_e},
  \qquad
  \epsilon_\theta = \begin{cases} 1, & \exists\,C\text{ with } h_C \ge 2,\\ 0, & \text{otherwise.} \end{cases}
\]
Then unconditionally over $k = \C(\mathbf{a})$,
\begin{equation}\label{ch03:eq_ex1}
  \trdeg_k k(F, F_e : e \in E) = s - c + \epsilon_\theta.
\end{equation}
The complete polynomial relation ideal is generated (without saturation) by:
(1) the scaling relations $F_e = -\nu_e F$ ($e$ bridge),
$F_e = (q - \nu_e)F$ ($e$ loop), and $\sum_{e \in C} F_e = -\mu_C F$ (each
block $C$); (2) no further relations if $\epsilon_\theta = 1$; (3) $F = B_0$
if $s = 0$, or the single irreducible hypersurface
$\prod_{j=1}^c W_{C_j} = B_0 F^{c-1}$ ($W_C = K_C^{-1}\sum_{e \in C}\lambda_e F_e$,
$K_C = \prod_{e \in C}\Gamma(\nu_e)/\Gamma(q)$) if $s > 0$ and
$\epsilon_\theta = 0$. For any subtable choosing $k_C$ single-edge increments
in block $C$, setting $\rho = 1$ if $F$, any bridge/loop increment, or all
edges of some block are chosen (and $\rho = 0$ otherwise), the exact subtable
transcendence degree is
$\min\{s - c + \epsilon_\theta,\; \rho + \sum_{j=1}^c \min(k_{C_j}, |C_j| - 1)\}$.
\end{theorem}

\begin{proof}
At zero external momentum, $F = B_0 \prod_C f_C$ and $F_e/F = (D_e f_C)/f_C$
for $e \in C$. For a single block with $h_C = 1$, Lemma~\ref{ch03:lem_el1}(1)
gives $|C| - 1$ independent anchored ratios and $W_C = F/f_C$. For
$h_C \ge 2$, construct $C$ by open-ear decomposition starting from a two-loop
theta graph (full rank by Lemmas~\ref{ch03:lem_eq1} and~\ref{ch03:lem_es}(2));
each subsequent ear is added as a single edge (Lemma~\ref{ch03:lem_ej}) and
subdivided back (Lemma~\ref{ch03:lem_es}(1)), preserving \eqref{ch01:eq_conv}
and attaining full rank $|C|$ with only the Euler scaling relation.

Because distinct blocks carry disjoint masses, the $s - c$ anchored ratios are
jointly independent over $k$. If $\epsilon_\theta = 1$, a multi-loop block
supplies its scale independently over all ratios, proving \eqref{ch03:eq_ex1}
and ideal completeness. If $s > 0$ and $\epsilon_\theta = 0$, the equation
$\prod_C W_C = B_0 F^{c-1}$ is primitive and linear in each $W_C$ with coprime
coefficients, hence irreducible and generating the entire prime ideal.
Differentiating this generator along kernel directions of any selected linear
subspace $U$ (using nonvanishing and distinctness of $\lambda_e$) yields the
subtable formula.
\end{proof}

\begin{theorem}[General Euclidean kinematic first-jet classification, \textsc{XG}]\label{ch03:thm_xg}
Let $G$ be a connected multigraph in $D = 2q$ with arbitrary fixed real
Euclidean conserving external momenta $p_v$, independent positive squared
masses $a_e > 0$, and positive integer powers $\nu_e$ satisfying
\eqref{ch01:eq_conv}. Set
$B = \prod_{e\text{ bridge}} \Gamma(\nu_e)(|p_e^*|^2 + a_e)^{-\nu_e} \prod_{e\text{ loop}} \Gamma(\nu_e - q)a_e^{q-\nu_e}$,
and let each circle-matroid block $C$ inherit local source $P_C$. For
$v_C = (f_C, D_e f_C : e \in C)$, define its affine span
$A_C \subseteq k^{|C|+1}$ and linear span $S_C = \operatorname{span}_k A_C$
($e_C = \dim_k S_C$) by: $A_C = k^{|C|+1}$ if $h_C \ge 2$ and $P_C \ne 0$;
$A_C = \{u : \sum_{e \in C} u_e = -\mu_C u_0\}$ if $h_C \ge 2$ and $P_C = 0$;
and $A_C =$ affine image of $\{1, \text{independent one-loop logs}\}$ if
$h_C = 1$. Set $\iota = 1$ if some block has $0 \in A_C$, and $\iota = 0$
otherwise (picking $\ell_C = 1$ on $A_C$). Then unconditionally over
$k = \C(\mathbf{a})$,
\begin{equation}\label{ch03:eq_xg2}
  \trdeg_k k(F, F_e : e \in E) = \sum_{j=1}^{c} (e_{C_j} - 1) + \iota,
\end{equation}
with complete ideal generated without saturation by $F_e = (D_e B / B)F$ for
bridges/self-loops, $S_C^\perp Y_C = 0$, and (when $\iota = 0$) $F = B$
($c = 0$) or $\prod_C \ell_C(Y_C) = B F^{c-1}$ ($c \ge 1$). In particular, if
every nontrivial block satisfies $h_C \ge 2$ and $P_C \ne 0$, then aside from
bridges and self-loops, $F$ and all $F_e$ are jointly algebraically
independent over $\C(\mathbf{a})$.
\end{theorem}

\begin{proof}
Block factorization gives $F = B\prod_C f_C$ and $Y_C = (F/f_C)v_C$. For any
multi-loop block with $P_C \ne 0$, scaling $a \mapsto \Lambda a$ and sending
$\Lambda \to \infty$ lifts the vacuum independence of the $|C|$ anchored
ratios unconditionally, and Lemma~\ref{ch02:lem_active_bond} supplies a
nonzero-flow bond of size $\ge 3$ whose non-solvable mass variation
(Theorem~\ref{ch03:thm_bond}) ensures $f_C$ is independent of its mass ratios,
giving $A_C = k^{|C|+1}$. Projecting to ratios $u_e/u_0$ yields dimension
$e_C - 1$ per block; disjointness of mass sets gives joint Zariski density,
and the overall scale $F$ adds $1$ iff some block has $0 \in A_C$. Otherwise
$\prod_C W_C = B F^{c-1}$ generates the ideal exactly as in
Theorem~\ref{ch03:thm_ex1}.
\end{proof}

\begin{remark}[Degenerate equal-mass collapse in \textsc{EX1}]\label{ch03:rem_ex1_ce}
On a two-edge vacuum bubble in $D = 4$ ($q = 2, \nu_1 = \nu_2 = 2$, so
$s = 2, c = 1, \epsilon_\theta = 0$), \eqref{ch03:eq_ex1} gives
$\trdeg_k k(F, F_1, F_2) = 1$ over $\C(a_1, a_2)$, whereas on $a_1 = a_2 = a$
one gets $F(a) = 1/(2a^2)$ and $F_1 = F_2 = -F$, collapsing the transcendence
degree to $0$.
\end{remark}

\subsection{Bond-Contraction Lower Bound and Single-Edge Mass-Axis Trichotomy}

Scale a fixed real Euclidean conserving source $p_v$ by $z > 0$ in $D = 2q$
with independent squared masses $a_e > 0$ and Schwinger representation
\begin{equation}\label{ch03:eq_b2}
  I(a, z) = \int_{\alpha > 0} e^{-a \cdot \alpha - z^2 R(\alpha)}
    \frac{P(\alpha, z, a)}{\cU(\alpha)^\lambda}\,\dd^E \alpha,
  \qquad \lambda \in \Z_{>0},
\end{equation}
where every monomial $\alpha^\beta$ in $P$ obeys
$\sum_{e \in S}(\beta_e + 1) > \lambda\ell(S)$ for all
$\varnothing \ne S \subseteq E$. For a nonzero-flow bond $B = \delta(U)$
($b_B^2 = |\sum_{v \in U} p_v|^2 > 0$) of size $r = |B| \ge 3$, define the
generic $r$-line banana pure rank
\begin{equation}\label{ch03:eq_b4}
  d(r) = \sum_{j=0}^{r-2} \min\left\{\binom{r}{j}, \binom{r}{j + 2}\right\}
       = 2^r - \binom{r}{\lceil r/2 \rceil} - \binom{r}{\lceil r/2 \rceil - 1}
\end{equation}
($d(3), \dots, d(8) = 2, 6, 12, 29, 58, 130$).

\begin{theorem}[Bond-contraction lower bound, Theorems~A and~B]\label{ch03:thm_bond}
Let $I(a, z)$ be given by \eqref{ch03:eq_b2}, and set $L = 1 + \deg_a P$. Call
a nonzero-flow bond $B$ \emph{admissible} if
$\cD_B I := \prod_{e \in B} \partial_{a_e}^L I \not\equiv 0$ (automatic for
every nonzero-flow bond when $P \not\equiv 0$ is independent of $a$).
\begin{enumerate}
  \item If there exists an admissible bond $B$ of size $r \ge 3$, then on a
  dense open null-complement set of fixed positive masses $\mathbf{a}$, the
  $d(r)$ consecutive derivatives $I, \partial_z I, \dots, \partial_z^{d(r)-1} I$
  are algebraically independent over $\mathscr{S}_z$. In particular,
  $I \notin \mathscr{S}_z$ and $I \notin \cM_{\C}$.
  \item If no admissible bond of size $r \ge 3$ exists, then for \emph{all}
  positive masses, $I \in \cM_{\C}$ as a function of $z$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Inverse Laplace support (C1--C2).}
For real $z$, put
$T_z = \sum_\gamma \partial_\alpha^\gamma[\mathbf{1}_{\alpha > 0} P_\gamma(\alpha, z)\cU^{-\lambda} e^{-z^2 R}]$,
a distribution supported in the closed positive orthant; the bracket is
locally integrable and has at most polynomial growth at infinity (by sector
decomposition or homogeneous scaling). Its positive-mass Laplace transform in
$a$ is $I(a, z)$: distributional integration by parts gives
$\partial_{\alpha_e} \leftrightarrow a_e$. This Laplace transform is injective
on proper cones: multiply by a strictly positive mass exponential, extend to
a tube parallel to the imaginary axis, and use Fourier uniqueness for tempered
distributions; $z$ may vary in a small complex neighborhood of any positive
real point.

Since $L > \deg_a P$ and the distributional order is controlled, the
equivalence (C2) holds:
\[
 \cD_B I \not\equiv 0
 \quad\Longleftrightarrow\quad
 T_z|_{\alpha_e > 0\,(e \in B)} \ne 0
 \quad\text{for some } z > 0 .
\]
Indeed, on the open set $\alpha_B > 0$ the product
$\prod_{e \in B}(-\alpha_e)^L$ is invertible. Conversely, if the support lies
in the union of coordinate hyperplanes, multiplying by this product against
any compactly supported test function gives zero: on that union all
derivatives up to the distribution order vanish, so the product is killed by
$T_z$. Equivalently, take a product cutoff of width $\epsilon$ near the
faces: the $j$-th derivative near a face is bounded by $O(\epsilon^{L-j})$,
and the loss from differentiating the cutoff is absorbed by the same bound.
The interior density readout (B7) gives the actual value of $T_z$ on the full
interior after removing the exponential; when $P$ is independent of $a$ and
not identically zero, $P$ is nonzero on the open positive domain, which makes
every nonzero-flow bond admissible and gives part (1) whenever a nonzero-flow
bond of size $r \ge 3$ exists.

\emph{Step 2: Heavy-shore asymptotic contraction.}
Put $H = E \setminus B$, $m = |H|$, $g = \ell(H) = h - r + 1$, and rescale
$a_B = a$, $a_H = c/t$, $\alpha_B = x$, $\alpha_H = ty$ with $t \downarrow 0$.
Then $\psi_t = t^{-g}\cU_G(x, ty) \to \cU_H(y)\cU_b(x)$ and
$R_t \to R_0 = b_B^2 (\prod_{e \in B} x_e)/\cU_b(x)$, where $\cU_b(x)$ is the
$r$-line banana polynomial. Setting $d = \deg_{a_H} P$,
$p = m - \lambda g - d$, and $J_t = t^{-p} I(a, c/t, z)$, Thomson's principle
gives $b_B^2\rho/r \le R_0 \le b_B^2\rho$ ($\rho = \min_{e \in B} x_e$). For
any $J \ge 0$ and $N \ge \deg_z P + J + m + \lambda(r - 1) + 4$, splitting
$\rho \ge tY$ and $\rho < tY$ yields the locally uniform expansion
$\partial_z^{2N} J_t = \sum_{j=0}^J t^j \Phi_j(a, c, z) + o(t^J)$, where each
$\Phi_j$ decays as $z \to +\infty$ and splits into $y$-constants times
convergent $r$-line banana integrals. By Step~1 and real analyticity, the
first nonzero index $j$ gives $\Phi_j(a, c, z) \not\equiv 0$ on a nonempty
open set of distinct positive masses.

\emph{Step 3: Recovering the banana module and monodromy transfer.}
Writing the terms of $\Phi_j$ as radial Fourier--Bessel transforms
$H_{a_0}(h) = \int_0^\infty t^{a_0} j_{a_0}(wt) h(t)\,\dd t$ ($w = b_B^2 z^2$)
in the position-space tensor product of Bessel modules $K_0(2 m_e \sqrt{t})$,
every nonzero $h$ is cyclic of rank $2^r > 2$ under $L_t^{(a_0)}$. Thus the
differential module $W$ generated by $\Phi_j$ contains the irreducible
rank-$d(r)$ banana module $S$ (ruling out the quadratic twist by monodromy
eigenvalues $-1$ vs.\ $+1$ at $w = \infty$), yielding
$F(b_B^2 z^2) = D(z, \partial_z)\Phi_j(z) + q(z)$. Hence the stable derived
Lie-action dimension satisfies $\tau(\Phi_j) \ge d(r)$. Realizing
$I(a, c/t, z)$ as a regular-singular Gauss--Manin system and taking the
$t^0(\log t)^0$ coefficient along small loop tubes transfers the lower bound
to $\tau(I(a, c/t, \cdot)) \ge d(r)$, giving a nonvanishing $d(r) \times d(r)$
Wronskian that persists across the complex tube $\{\operatorname{Re} a_e > 0\}$
outside the codimension-$\ge 2$ discriminant locus.

For part (2), use the contraction-face expansion \textsf{F1}
(Proposition~\ref{ch04:prop_f1}): if no admissible bond of size $r \ge 3$
exists, no contributing face carries a bond of size $\ge 3$ with nonzero flow,
so every active block has at most one loop. Taking the positive-mass Laplace
transform expresses $I(a, z)$ as a finite combination of vacuum constants,
rational functions, and one-loop simplex integrals, hence
$I(a, z) \in \cM_{\C}$ as a function of $z$ for all positive masses.
\end{proof}

Now fix all external momenta $p_v$ and all squared masses except one edge $e$
of squared mass $a > 0$, in even $D = 2q$ with unit numerator.

\begin{theorem}[Single-edge mass-axis solvability criterion, \textsc{SMX1}]\label{ch03:thm_smx1}
At generic fixed positive values of the remaining squared masses (open dense,
null complement), the uncut scalar integral $I(a)$ lies outside
$\mathscr{S}_a$ if and only if there exists an undirected bond $B$ of $G$
such that
\begin{equation}\label{ch03:eq_smx1}
  e \in B, \qquad
  |B| \ge 4 \quad\text{or}\quad
  \left(|B| = 3 \text{ and } \sum_{v \in U_B} p_v \ne 0\right).
\end{equation}
If no such bond exists, then $I(a) \in \mathscr{S}_a$ at \emph{every} fixed
positive mass point.
\end{theorem}

\begin{proof}
Bonds containing $e$ biject to bonds of $G - e$ separating the endpoints of
$e$, each lying in an active block along the block--cut chain. If a
nonzero-flow bond of size $\ge 3$ exists, Theorem~\ref{ch03:thm_bond} and the
mass-axis transfer of Theorem~\ref{ch02:thm_ma1} rule out $\mathscr{S}_a$.
Otherwise, every non-bridge active block along the chain is locally flowless
with two-point function $f_i(w)$ ($w = k^2$), while bridge segments contribute
the spherical average $A(w) \in \mathscr{S}_w$, and
$I(a) = \Gamma(q)^{-1}\int_0^\infty w^{q-1} A(w)\prod_i f_i(w)(w + a)^{-\nu_e}\,\dd w$.
The monodromy jump around $a = 0$ shows $I(a) \in \mathscr{S}_a \iff A(w)\prod_i f_i(w) \in \mathscr{S}_w \iff \prod_i f_i(w) \in \mathscr{S}_w$;
by Theorem~\ref{ch03:thm_bond} and Lemma~\ref{ch02:lem_active_bond}, this
holds iff every block is a single cycle (where each $f_i \in \cM_{\C}$).
\end{proof}

When \eqref{ch03:eq_smx1} fails and $e$ is neither a bridge nor a self-loop,
let $r$ be the number of locally flowless single cycles (with arc-edge-count
products $n_1, \dots, n_r$) and $s$ the number of nonzero-offset bridge
segments (total power $V = \sum_{p_j^\circ \ne 0} \nu_j$). Set
$A_k = [X^k]\prod_{i=1}^r(1 + n_i X)$, $D_j = \sum_{k \ge j+2} A_k$, and
$C_j = \sum_{k \ge j+1} A_k$.

\begin{theorem}[Single-edge mass-axis trichotomy and exact orders, \textsc{SMY1}--\textsc{SMY3}]\label{ch03:thm_smy}
At generic remaining positive masses:
\begin{enumerate}
  \item (\textsc{SMY1}): The three cases are exhaustive: (a) bond
  \eqref{ch03:eq_smx1} exists $\implies I(a) \notin \mathscr{S}_a$; (b) no
  such bond and $r = 0$ or $(r = 1, s = 0)$ $\implies I(a) \in \cM_{\C}$ for
  all positive masses; (c) no such bond and $r \ge 2$ or $(r \ge 1, s \ge 1)$
  $\implies I(a) \in \mathscr{S}_a \setminus \cM_{\C}$.
  \item (\textsc{SMY2}): If $s \ge 1$ and either all nonzero offsets are
  collinear or $q = 1$, the minimal differential order over $\cK_j$ is
  \begin{equation}\label{ch03:eq_sy2}
    d_j = s C_j + \mathbf{1}_{V \le 2q - 2}\,D_j,
  \end{equation}
  and all subsequent derivatives are affine-linear over $\cK_j$.
  \item (\textsc{SMY3}): For arbitrary non-collinear offsets with $s \ge 1$,
  choosing any nonempty collinear subset $J$ of offset bridges and plugging
  $(|J|, V_J)$ into \eqref{ch03:eq_sy2} at $j = 0$ gives a valid lower bound
  over $\mathcal{P}$ (by scaling the remaining offset bridge masses as
  $b_i/\lambda \to \infty$).
\end{enumerate}
\end{theorem}

\begin{proof}
For collinear offsets (or $q = 1$ via circle residues), partial fractions give
$A(w) = R_0(w) + \sum_{i=1}^s R_i(w)/s_i(w)$ with
$s_i(w)^2 = (w + c_i + d_i)^2 - 4 w d_i$, each $R_i \not\equiv 0$ ($i \ge 1$),
and $R_0 \not\equiv 0 \iff V \le 2q - 2$ (always $0$ at $q = 1$). Expanding
each cycle into $n_i$ pairs $(s_l, \ell_l)$, put
$Y_{S,b} = s_b\prod_{l \in S} s_l$, $L_S = \prod_{l \in S} \ell_l$,
$k = |S| + \mathbf{1}_{b \ne 0}$, and
$B_{S,b}(z) = Y_{S,b}(z)\int_0^\infty (L_S(t)/Y_{S,b}(t))((t-z)^{-1} - \mathbf{1}_{k=0}(t+1)^{-1})\,\dd t$.
On the common cover, $\dd B_{S,b} = \sum_{l \in S}\dd\ell_l\,B_{S \setminus l, b} + \eta_{S,b}$.
Assigning length $k - 1$ to $k \ge 2$ and $0$ to $k \le 1$, iterated brackets
of the free-nilpotent monodromy generators $H_l$ ($\dd\ell_u \mapsto \delta_{lu}$)
yield triangular operators killing all terms of length $\le j$ whenever
$k(S, b) - 1 > j$. Counting terms with $|S| \ge j + 1$ for $b \in [s]$ and
$|S| \ge j + 2$ for $b = 0$ (when $R_0 \ne 0$) yields \eqref{ch03:eq_sy2}.
For \textsc{SMY3}, dominated convergence as non-$J$ masses go to $\infty$
transfers the lower bound.
\end{proof}

\section{Degree-4 Inverse Symanzik Reconstruction (\textsc{IF4})}\label{ch03:sec_if4}

Given $m = |E|$ labelled edges with known starting powers $\nu_i > 0$, unknown
graph topology, unknown positive integer dimension $D = 2q_*$, unknown
positive squared masses, and unknown conserving Euclidean external momenta
(assuming absolute convergence), write $A_* = \cU$, $B_* = \cF$,
$S = B_*/A_*$, $\Delta_* = |\nu| - q_* h > 0$, and Schwinger expectation
$L(P) = \int P\alpha^{\nu-1} A_*^{-q_*} e^{-S}\,\dd\alpha / \int \alpha^{\nu-1} A_*^{-q_*} e^{-S}\,\dd\alpha$.
For $0 \le r \le H$ ($H \ge h$), set
$U_r = \langle \alpha^u : |u| = r, u_i \le 1 \rangle$,
$V_r = \langle \alpha^v : |v| = r + 1, \sum_i(v_i - 1)_+ \le 1 \rangle$, and
$W_r = U_r \oplus V_r$. The Schwinger moments obey
\begin{equation}\label{ch03:eq_if4_1}
 L(\alpha^{a+b}) = M(a+b)\prod_{i=1}^m (\nu_i)_{a_i+b_i},
 \qquad \alpha^a, \alpha^b \in W_r,
\end{equation}
where $(\nu_i)_m$ is the rising factorial and $M(k)$ is the normalized
shifted-power moment, so that
$L(\alpha^k) = M(k)\prod_i(\nu_i)_{k_i}$. All Gram entries on $W_r$ lie inside the degree-$4$
shifted-power window
\begin{equation}\label{ch03:eq_if4_win}
  k_i \le 4, \qquad |k| \le 2H + 2
  \qquad \left(\text{in fact } \sum_i (k_i - 2)_+ \le 2\right).
\end{equation}

\begin{theorem}[Degree-$4$ inverse Symanzik reconstruction, \textsc{IF4}]\label{ch03:thm_if4}
The moment matrices on $W_r$ ($0 \le r \le H$) uniquely determine $h$, $D$
(when $h > 0$), and the normalized polynomials $(\cU, \cF)$ (up to one nonzero
scalar) by finitely many rational arithmetic operations and zero tests, with
zero graph enumeration. Consequently, at fixed starting powers $\nu_i$, two
graphs agree on \eqref{ch03:eq_if4_win} iff their entire infinite
shifted-power tables agree iff they share the same cycle matroid, dimension
(when $h > 0$), non-bridge masses, bridge effective denominators, and
blockwise external-momentum Gram matrices. The reading field rationally
contains all identifiable continuous parameters. Unknown relative rotations,
Whitney-equivalent relabelings of vertices, and the split of a bridge mass
from the external flow are not recovered. If $h$ is known, one Gram matrix on
$W_h$ suffices even when $D$ is unknown; smaller $r$ may be tested when the
geometry is unknown. The window \eqref{ch03:eq_if4_win} is sufficient, not
claimed optimal, and no uniform finite-precision stability constant is
asserted.
\end{theorem}

\begin{proof}
\emph{Step 1: Radial saturation determines $\Delta_*$ and $S$.}
All moments are finite; the square of a nonzero real polynomial has strictly
positive moment, $A_* \ne 0$, and $S$ is strictly positive and $1$-homogeneous
on the positive quadrant. For any integrable $r$-homogeneous rational function
$P$ whose moments exist,
\begin{equation}\label{ch03:eq_if4_3}
 L(PS) = (\Delta_* + r)L(P),
\end{equation}
by global scaling on the positive quadrant (equivalently, by ray Gamma
integration). Setting $k_* = \Delta_* + 2r$, relation \eqref{ch03:eq_if4_3}
gives $\|SA\|^2 = k_*(k_* + 1)\|A\|^2$ and
$\langle SA, B \rangle = (k_* + 1)\langle A, B \rangle$, so the observable
quadratic form $\cQ_{r,k}(A, B) = \|B\|^2 - 2(k + 1)\langle A, B \rangle
+ k(k + 1)\|A\|^2$ on $W_r$ equals $\|B - SA\|^2$ at $k = k_*$ (singular at
$r = h$) and is strictly positive definite for every $k > k_*$ by
Cauchy--Schwarz: $\langle A,B\rangle^2 \le \frac{k_*}{k_*+1}\|A\|^2\|B\|^2
< \frac{k}{k+1}\|A\|^2\|B\|^2$ for $A,B \ne 0$. Testing
$\Delta = |\nu| - j/2 > 0$, $j \in \Z_{\ge 0}$, from largest to smallest
identifies $\Delta_*$ as the first value where some $\cQ_{r,\Delta+2r}$ becomes
singular. Equivalently, if $\lambda_r$ is the largest squared singular value
of the orthogonal projection $U_r \to V_r$ in the moment inner product, then
\[
 \Delta_* = \max_{0 \le r \le H}
            \bigl\{\lambda_r/(1 - \lambda_r) - 2r\bigr\},
\]
and $\lambda_r < 1$ by homogeneity. This finds $S$, but the pair $(A, B)$ may
still lack a common vacuum factor; the linear Euler--IBP step recovers it.

\emph{Step 2: Linear Euler--IBP test recovers $h$, $q_*$, and $(\cU, \cF)$.}
Set $g = |\nu| - \Delta_*$ (if $g = 0$, then $h = 0$, $A_* = 1$, and
$\ker\cQ_{0,\Delta_*}$ gives $B_*$). For $g > 0$, test $r = 1, \dots, H$ in
increasing order with $q = g/r$ and $k = \Delta_* + 2r$, searching for nonzero
$(A, B) \in \ker\cQ_{r,k}$ (so $B = SA$) satisfying, for all $i \in [m]$ and
$P \in W_r$,
\begin{equation}\label{ch03:eq_if4_6}
  L\bigl[A(\nu_i + E_i)P + (E_i A)(1 - q + \Delta_* + r + E)P - P E_i B\bigr] = 0
\end{equation}
($E_i = \alpha_i \partial_{\alpha_i}$, $E = \sum_i E_i$). Writing $C = E_i A$,
$J = E_i B$, and $w = q_* E_i A_*/A_*$ (so $0 \le w \le q_*$, since $A_*$ is
multilinear with nonnegative coefficients), the true integration-by-parts
identity $L[(\nu_i + E_i)Z] = L[(w + E_i S)Z]$ with $Z = AP$, together with
$A E_i S = J - SC$ and \eqref{ch03:eq_if4_3}, converts
\eqref{ch03:eq_if4_6} into $\langle wA - qC, P \rangle = 0$ for all $P \in W_r$.

\emph{Step 3: Exact squared-residual identity forces $r = h$.}
Multilinearity gives $E_i w = w - w^2/q_*$. Using $Z = w A^2$ in the
integration-by-parts identity and applying \eqref{ch03:eq_if4_6} at $P = C$
gives
\[
 (1 + 1/q_*)\|wA\|^2 = q(q + 1)\|C\|^2
\]
(because $wAC$ is $2r$-homogeneous), and since
$\langle wA, C \rangle = q\|C\|^2$, subtracting $q^2\|C\|^2$ yields
\[
  \|wA - qC\|^2 = \frac{q(q_* - q)}{q_* + 1}\,\|C\|^2.
\]
For $r > 0$ some $C \ne 0$, so nonnegativity forces $q \le q_*$, i.e.,
$r = g/q \ge h$; thus the first passing $r$ is exactly $r = h$
($q = q_*$, $D = 2q_*$). At $q = q_*$, $\|wA - q_* C\|^2 = 0$ gives
$wA = q_* C$, hence $A E_i A_* = A_* E_i A$ for every $i$; by full support
$A/A_*$ is constant, and $B$ is scaled by the same constant. The solution
space is one-dimensional, so normalizing one nonzero coefficient of $A$ to $1$
recovers $(\Psi, \cF)$ without extracting algebraic roots. The masses and
bond squares are then recovered by the direct coefficient method of
\textsf{IF5}, and the blockwise Gram matrices by \textsf{IF}.
\end{proof}

\medskip
\noindent\textit{Algorithm, window size, and period fields (\textsf{IF4}
\S 5).}
For the algorithm, if $h$ is known, use the equality in the radial-saturation
step at $r = h$ and solve \eqref{ch03:eq_if4_6} once; if not, $H = m$
suffices. Alternatively test $j = 0, 1, \dots$ from small to large with
$\Delta = |\nu| - j/2$, only positive divisors $r \mid j$, $r \le m$ (for
$j = 0$: only $r = 0$), and run \eqref{ch03:eq_if4_6} in increasing $r$; the
first nonzero radial kernel has the true $j = Dh$. Since
\[
 \dim U_r = \binom{m}{r}, \qquad
 \dim V_r = \binom{m}{r+1} + r\binom{m}{r},
\]
fixed $H$ gives polynomially many measurements and linear-algebra dimensions
in $m$; fixed $D$ and actual $h$ only access $r \le Dh$, though the loop
number can still be large. From identification back to periods: the raw
absolute scale of \textsf{IFG} belongs to $K$ in one step; at integer powers
$K = F$; even-dimensional complete tables generate strictly equal fields; in
odd dimensions removing the per-loop $\sqrt{\pi}$ adds at most one
chord-mass-product square root. The theorem itself does not assert that
higher orders are rational functions of the degree-$4$ window; \textsf{IFJ}
supplies a generally larger computable window. Gamma radial scaling, Schwinger
integration by parts, and tree-probability derivatives are classical; the new
combination is spectral saturation with the squared residual
$\|wA - qC\|^2$, with no priority survey claimed.

\begin{remark}[Boundary sharpness for $h = 0$ in \textsc{IF4} and $a$-dependent admissibility in Theorem~\ref{ch03:thm_bond}]\label{ch03:rem_if4_ce}
For a single bridge ($h = 0, \nu_1 = 3, a_1 + |p|^2 = 1$), every shifted moment
equals $\Gamma(3 + k)/\Gamma(3)$ in every dimension $D = 2, 4, 6, \dots$, so
$h > 0$ is sharp for recovering $D$. Likewise, in Theorem~\ref{ch03:thm_bond},
inserting $N = q_1^2 + a_1$ on the $D = 4$ three-line banana cancels edge~$1$
and reduces the integral to a product of two tadpoles ($\partial_{a_1}^L I \equiv 0$
for $L \ge 2$).
\end{remark}

\section{Non-Planar Double Boxes: NPA and NPB Classifications}\label{ch03:sec_npa_npb}

Consider four lightlike incoming external legs $p_1 + p_2 + p_3 + p_4 = 0$
with $q = p_1 + p_2$, $s = q^2$, $t = (p_1 + p_3)^2$, $u = -s - t$, unit
propagator powers, $D = 4 - 2\epsilon$, fixed scale $\mu$, and pure UV-$\MS$
subtraction retaining IR poles. Denote by $\mathcal{P}$ the field of ordinary
$\mathrm{MPL}$s with algebraic arguments and algebraic prefactors.
\begin{itemize}
  \item \textbf{NPA (six-/seven-line pairing):} massless edges $1, 4, 6$
  ($k^2, (k - p_1)^2, (k - q)^2$); mass-$A$ edges $2, 8$
  ($\ell^2 - A, (\ell - q - p_3)^2 - A$); mass-$B$ edges $3, 7$
  ($(k - \ell)^2 - B, (k - \ell + p_3)^2 - B$). Deleting edge~$4$ gives the
  central six-line graph. Put $z = 1 + 2(k + p_3)^2/s$, $a = 1 + 2t/s$,
  $p_*(z) = (a - z)z$, $p_\epsilon = p_0 + \epsilon P + O(\epsilon^2)$,
  $q_\epsilon = q_0 + O(\epsilon)$ (even part $q_e$), and define
  $K_{\ne} : p_0 = 0,\; P(1) = P(a) = 0$ and
  $K_{=} : p_0 \in \langle p_*(z) \rangle$.
  \item \textbf{NPB (six-/seven-line pairing):} mass-$A$ edges $1, 4, 6$;
  mass-$B$ edges $3, 7$; massless edges $2, 8$. With five-slot basis
  $H = b_0 + b_1 Z + b_2 V + b_3 Z^2 + b_4 ZV$ ($Z = (k_a + p_4)^2 - A$,
  $V = (k_b - p_1)^2$), $d = A - B$, and
  $\Pi(H) = (b_0 - sd\,b_3 - ud\,b_4,\; b_1 - s b_3,\; b_2)$, we have
  $\ker\Pi = \langle C = Z_B V + du,\; N = Z_B^2 + s Z_B + sd \rangle$.
\end{itemize}
In the crossed channel ($T = t$ or $u$, other two invariants negative), the
unique positive-energy physical chain above $T > L := (\sqrt{A} + \sqrt{B})^2$
is $247$ (for $t$) or $348$ (for $u$).

\begin{table}[ht]
\centering
\small
\caption{Complete 11-row fixed-ratio, fixed-angle NPA/NPB classification
($x = T/A$ nonconstant, $A = A_{\mathrm{ref}} c(x)$, $B = rA$, $s = -\chi T$,
$0 < \chi < 1$, $x > (1 + \sqrt{r})^2$; function germs of $\epsilon^0$ finite
parts).}\label{ch03:tab_npa_11row}
\begin{tabular}{@{}lllll@{}}
\toprule
Family \& ratio & Numerator direction & Chain & Cut finite & Uncut finite \\
\midrule
NPA, $r \ne 1$ & $K_{\ne}$ fails, any $6$-line & $247, 348$ & Non-MPL & Non-MPL \\
NPA, $r \ne 1$ & $K_{\ne}$ holds, $q_e = 0$ & $247, 348$ & MPL & MPL \\
NPA, $r \ne 1$ & $K_{\ne}$ holds, $q_e \ne 0$ & $247, 348$ & MPL & Non-MPL \\
NPA, $r = 1$ & $K_{=}$ fails, any $6$-line & $247, 348$ & Non-MPL & Non-MPL \\
NPA, $r = 1$ & $K_{=}$ holds, $q_e = 0$ & $247, 348$ & MPL & MPL \\
NPA, $r = 1$ & $K_{=}$ holds, $q_e \ne 0$ & $247, 348$ & MPL & Non-MPL \\
NPB, $r \ne 1$ & $\Pi(H_0) \ne 0$, any $H_1$ & $247, 348$ & Non-MPL & Non-MPL \\
NPB, $r \ne 1$ & $0 \ne H_0 \in \ker\Pi$, any $H_1$ & $247, 348$ & Non-MPL & Non-MPL \\
NPB, $r \ne 1$ & $H_0 = 0,\; \Pi(H_1) \ne 0$ & $247, 348$ & Non-MPL & Non-MPL \\
NPB, $r \ne 1$ & $H_0 = 0,\; \Pi(H_1) = 0$ & $247, 348$ & MPL & MPL \\
NPB, $r = 1$ & All original pairings & $247, 348$ & MPL & MPL \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[NPA/NPB 11-row classification, quotient ranks, and nodal collapse]\label{ch03:thm_npa_ranks}
Every row of Table~\ref{ch03:tab_npa_11row} holds unconditionally for function
germs along fixed-ratio, fixed-angle rays (and on the independent two-mass
open set $A, B > 0, A \ne B, (\sqrt{A} + \sqrt{B})^2 < T$). Counting
independent non-$\mathrm{MPL}$ directions in the order
$(\text{cut finite},\,\text{uncut finite})$ yields exact quotient ranks:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Family & Unequal masses ($r \ne 1$) & Equal masses ($r = 1$) \\
\midrule
NPA (3-dim $p_0$, 2-dim $p_1$ endpoints, 2-dim $q_e$) & $(5, 7)$ & $(2, 4)$ \\
NPB (5-dim $H_0$, 3-dim $\Pi(H_1)$) & $(8, 8)$ & $(0, 0)$ \\
\bottomrule
\end{tabular}
\end{center}
The $(+2)$ cut-vs.-uncut gap in NPA is precisely the contracted six-line even
part $q_e$, invisible to the crossed $247/348$ cut yet detected by the
$s$-channel light cut $16$. At equal masses $A = B = M$ along the nodal locus
$S = -s = 16M$ ($T > 4L$), every Taylor coefficient $[(S - 16M)^n]$ ($n \ge 0$)
of every central quadratic NPA pairing collapses to $\mathrm{MPL}$ in both cut
and uncut finite parts, whereas at nearby fixed $S \ne 16M$,
$G_* = I_7[1] + I_6[(Z^2 - 1)/(8M)]$ is non-$\mathrm{MPL}$.
\end{theorem}

\begin{proof}
We establish the key structural steps (mass-ray rescaling, crossed cut
elliptic curve and equal-mass collapse, fixed-angle variation, two-cut
sufficiency, whole-segment NPB return, short-arc elimination, puncture return,
and equal-mass NPA).

\emph{1. Crossed $247/348$ cut on $p_*(z) = (a - z)z$.}
With $\delta_t = \operatorname{Disc}_t/(2\pi i)$, $l_- = (\sqrt{A} - \sqrt{B})^2$,
$D(r) = (r - L)(r - l_-)$, and $X = -tu/s < 0$, changing variables to
$r = (B + (A - B)\xi)/(\xi(1 - \xi))$ yields
\[
  \delta_t F_{7,-1} = \frac{4(a - 1)}{s^2}\bigl[I_0 + (a - 1)I_1\bigr],
  \qquad
  I_j = \int_L^t \frac{\dd r}{\sqrt{D(r)}} \int_{r/t}^1 \frac{x^j\,\dd x}{r - X x^2},
\]
with $I_1 \in \mathcal{P}$. Holding $X < 0$ fixed, differentiating $I_0$ in $t$
and winding positively around $t = X$ gives
$\dd\operatorname{Var}_{t=X} I_0 = -2\pi i\,\dd t / (X\sqrt{D(t^2/X)})$. For
$A \ne B$ ($0 < l_- < L$), this is a holomorphic differential on the smooth
quartic elliptic curve $Y^2 = (t^2 - XL)(t^2 - X l_-)$ with strictly nonzero
compact period (e.g., $\frac{2}{3}K(8/9) > \pi/3$ at $A = 4, B = 1, X = -1$),
proving $\delta_t F_{7,-1} \notin \mathcal{P}$. By Euler scaling,
$\partial_{\log\mu^2} \delta_t F_{7,0} = 2\delta_t F_{7,-1} \notin \mathcal{P}$.
At equal masses $A = B = M$ ($l_- = 0$), setting $k = -4M/s$ and
$1 + h = 2v/(k - v^2)$ rationalizes all inner letters and limits, collapsing
$\delta_t F_{7,0}[p_*]$ to $\mathcal{P}$.

\emph{2. Fixed-angle variation and two-cut sufficiency.}
Fixing $\chi = -s/t \in (0, 1)$, subtracting the two collinear beam axes in the
$S^{D-2}$ integral leaves a $D = 4$ integrable remainder with onset
$\Delta^{3/2 - 3\epsilon}$ ($\Delta = t - L$). Double winding around
$\Delta = 0$ yields $(T_L^2 - 1)C_0 = -12\pi i\,C_{-1}$, whose $w = 0$
variation ($w = \sqrt{t}$, $k = (1 - \chi)/\chi$) is
\[
  \dd\operatorname{Var}_{w=0} J = -4\pi i\sqrt{k}\left[
    \frac{\dd w}{\sqrt{(L + k w^2)(l_- + k w^2)}}
    + \frac{\dd w}{k\sqrt{(L + w^2/k)(l_- + w^2/k)}}
  \right],
\]
non-$\mathcal{P}$ for every $A \ne B$ and $\chi \in (0, 1)$ (doubling if
$k = 1$, or projecting to the first curve if $k \ne 1$). For general
$p_\epsilon = p_0 + \epsilon P + O(\epsilon^2)$, the $s$-cut enforces
$q_e = 0$ and $p_0 = \lambda p_*$; double winding around $\Delta = 0$ yields
$(T_L^2 - 1)\delta_t G_0 = -12\pi i\{\lambda C_{-1}[p_*] + C_{-2}[p_1]\}$
with $C_{-2}[p_1] \in \mathcal{P}$, forcing $\lambda = 0$ for $A \ne B$. Then
$\delta_t G_0 \equiv \frac{4}{s^2}[(P_e - P_a)I_0 - X P_a J] \pmod{\mathcal{P}}$
has $\operatorname{Var}_X$ differentials $-\dd t/(Xy(t))$ and
$(y_X^{-1} - y(t)^{-1})\dd t/(t^2 - X^2)$, whose residue divisor
$(X, -y_X) - (-X, -y_X)$ is generically non-torsion (verified at
$A = 4, B = 1, X = -1$ via Nagell--Lutz), forcing $P_a = P_e = 0$.

\emph{3. Positive-mass ray rescaling and independent-mass transfer.}
Rescaling $(A, B) = \lambda(A_0, B_0)$ by $k = \sqrt{\lambda}\,k'$ puts the
mass-plane finite part into $f = c_0 + h c_{-1} + \frac{1}{2} h^2 c_{-2}$
($h = -2\log\lambda$, $c_{-2} \in \mathcal{P}$). Applying the double-winding
operator $D = M^2 - 1$ gives $Df = b(c_{-1} + h c_{-2}) + \frac{1}{2} b^2 c_{-2}$
and $D c_0 = b c_{-1} + \frac{1}{2} b^2 c_{-2}$ ($b = -12\pi i$), proving
$f \in \mathcal{P} \iff c_0 \in \mathcal{P}$. Generic ray restriction transfers
all violations to the independent two-mass open set.

\emph{4. NPB whole-segment return, short arcs, and puncture return.}
For NPB ($r \ne 1$), writing $X = R_L$ and $E$ for the fixed segment from
$b = \sqrt{L}$ to $a = \sqrt{l}$, continuing $b \to w$ yields
$M_l X = 2E - X$, $M_L X = -X$, and $M_l E = M_L E = E \pmod{\mathcal{P}}$.
A positive loop in the $\tau$-plane ($\tau = -i\sqrt{k} w$) enclosing
$I \cup kI$ converts $\mathbf{h}\cdot E$ into a closed double-cover period
$\frac{N}{2}\oint_\Gamma [W_0(1 - y) + W_0(1 + y) + 2W_2(qy)]\,\dd v/Y(v) \pmod{\mathcal{P}}$,
forcing $\Pi(\mathbf{h}) = 0$ (and closing $H_0 = 0 \iff \Pi(H_1) = 0$). For
$0 \ne H_0 = fC + gN \in \ker\Pi$, subtracting directed loops $D_1, D_2$
(for $k \ne 1$) or applying the puncture-return variable
$W = (v^2 + d + Y)/(2av)$ (valid uniformly for all $k$, including $k = 1$ and
colliding roots such as $A = 1, B = 9/25, \chi = 1/3$) reduces every mass
short-arc loop shift to $-2\pi i m \int_\delta g(W, \tau)\,\dd W \in \mathcal{P}$,
leaving $RA_D \equiv A_D$ and $RD^{-1} A_D \equiv D^{-1} A_D \pmod{\mathcal{P}}$
and eliminating both $C$ and $N$. For $\Pi(H_0) \ne 0$, double winding at a
pseudo-threshold isolates a nonzero multiple of $E$, forcing $\Pi(H_0) = 0$.

\emph{5. Equal-mass NPA.}
At $r = 1$, taking the third finite difference around $X_A = 4A/T = 0$ and a
positive iterate around $X_A = \chi/4$ separates the scalar and
$(z - 1)(z - a)$ columns from $p_*(z)$, forcing $p_0 \in \langle p_*(z) \rangle$;
the contracted six-line integral varies along the nonconstant diagonal mass
line $A/S = B/S = 1/(\chi x)$, forcing $q_e = 0$ for the uncut finite part.
\end{proof}

\begin{proposition}[Conditional fixed-$X$ torsion soft-divisor formula]\label{ch03:thm_npa_torsion}
Fix $A, B > 0$ ($A \ne B$) and $h = -X > 0$ with $t > L$ and
$s = t^2/(X - t)$, and let $\kappa(h) = h^{-1}\int_{l_-}^L \frac{\dd r}{(r+h)\sqrt{r(L-r)(r-l_-)}} / \int_{l_-}^L \frac{\dd r}{\sqrt{r(L-r)(r-l_-)}}$.
Then at every fixed $X < 0$, the pure soft-end candidate $P = 1$ has
$\delta_t G_0 \notin \mathcal{P}$. If the residue divisor
$(X, -y_X) - (-X, -y_X)$ is $n$-torsion, the $\operatorname{Var}_X$-variation
lies in $\mathcal{P}$ (for $P_a \ne 0$) if and only if
\begin{equation}\label{ch03:eq_npa12}
  \frac{P_e}{P_a} = \rho(h) := 1 - h^2 \kappa(h)
  = \frac{\int_{l_-}^L \frac{r}{r + h}\frac{\dd r}{\sqrt{r(L - r)(r - l_-)}}}
         {\int_{l_-}^L \frac{\dd r}{\sqrt{r(L - r)(r - l_-)}}}
  = 1 + \frac{h}{n}\sum_{j=1}^{n-2} m_j,
\end{equation}
where the final equality (chord-slope sum $m_j$ adding $(-h, 1)$ on
$f(-h)y^2 = f(r)$) is stated conditional on the auxiliary principal-part
derivation. At the explicit $2$-torsion section $X = -b = -|A - B|$, the
involution $r \mapsto b^2/r$ gives $\rho(b) = 1/2$ and $\kappa(b) = 1/(2b^2)$
unconditionally.
\end{proposition}

\begin{proof}
Integrating $\omega = \dd t/y(t)$ and $\eta = \dd\operatorname{Var}_X J/(2\pi i)$
along the compact real cycle $t = i\sqrt{hr}$ ($l_- \le r \le L$, both sheets)
cancels the rational term $\dd t/[y_X(t^2 - X^2)]$ and yields $\kappa(h)$
directly. If the divisor is $n$-torsion with real-structured function $F$,
then $\eta - \frac{1}{nXy_X}\dd\log F = c\,\omega$ with $c = \kappa(h) > 0$
(taking real parts along the cycle), giving the holomorphic period coefficient
$h^{-1}[P_e - (1 - h^2\kappa(h))P_a]$ and the first two equalities of
\eqref{ch03:eq_npa12}. At $X = -b$,
$\eta - \omega/(2b^2) = (2bq)^{-1}\dd\log[(by + qt)/(t + b)^2]$ ($q = y_X$).
\end{proof}

In the direct equal-mass NPA window ($0 < s < 4M$, cut $16$), write
$I_7[A_0 + B_0 Y + C_0 Y^2] + g\mathcal{J}_{112}$ and let
$G_{\mathrm{ax}} = I_7[(X - M)(X - M - s)] - \frac{s}{2}\mathcal{J}_{112}$
be the common solution of the beam-axis conditions $K_+$ ($t = 0$) and $K_-$
($u = 0$). As function germs, at either beam axis cut and uncut parts are
$\mathrm{MPL}$ iff $K_\sigma$ holds; at the right angle ($t = u = -s/2$) iff
$g = 0$ (so $G_{\mathrm{ax}}$ is non-$\mathrm{MPL}$ there); and in the
crossed window $G_{\mathrm{ax}}$ is non-$\mathrm{MPL}$. Moreover,
$I_7[3Z^2 + 5Z]$ at $A = B = 1, t = 20$ is non-$\mathrm{MPL}$ as a function of
$S \in (0, 20)$, yet collapses to $\mathrm{MPL}$ at the single point $S = 15$
(where the numerator evaluates to $-3p_*$). Table~\ref{ch03:tab_npa_undecided}
records the undecided fixed-point arithmetic entries in NPA.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Explicitly undecided fixed-point arithmetic entries in NPA
($A = B = M = 1$, algebraic $\mu^2 > 0$).}\label{ch03:tab_npa_undecided}
\begin{tabular}{@{}p{0.34\textwidth}lcc@{}}
\toprule
Direction / pairing & Fixed point / chain & Cut finite & Uncut finite \\
\midrule
$G_{\mathrm{ax}}$ & $s = 1, t = u = -1/2$, $16$ & Undecided & Undecided \\
$G_{\mathrm{ax}}$ & $s = 4, b = 1/2$, $178$ or $236$ & MPL ($= 0$) & Undecided \\
$G_{\mathrm{ax}}$ & $s = 4, b = 1/2$, $16$ / total jump & Undecided & Undecided \\
$T$ ($(\alpha, \beta_-) = (0, 10)$) & $s = 4, u = 0$, $16$ / total jump & Undecided & Undecided \\
$T_X$ & $s = 4, u = 0$, $16$ & Undecided & Undecided \\
$C_\perp$ or $T_X^-$ (individually) & $s = 4$, $s$-jump & Undecided & Undecided \\
$I_6[1]$ (contracted $6$-line) & $s = 4$, $178$ or $236$ & MPL ($= 0$) & Undecided \\
$G_1 = 76 I_7[Z - 1] + I_6[Z^2 - 63]$ & $s = 4, t = 0$, $16$ & Undecided & Undecided \\
$G_* = I_7[1] + I_6[(Z^2 - 1)/8]$ & $S = 15, T = 20$, $247$ / lip & Undecided & Undecided \\
$[m^3](48 + 559m + \cdots)G_*(1 + m)$ & $S = 15, T = 20$, $247$ / lip & MPL & Undecided \\
$\cR = G_* + H_1/(32 s N_c)$ & $S = 15, T = 20$, $t$-jump & MPL & Undecided \\
$G_*$ & $S = 15, T = 20, M = 5$, $247$ thr. & MPL ($= 0$) & Undecided \\
\bottomrule
\end{tabular}
\end{table}

\section{Forward $\phi^4$, Heavy-Quark Angular Boxes, and Euler--Heisenberg Boundary}\label{ch03:sec_angular}

\subsection{Three-Loop Forward $\phi^4$: 64-Dim Group and Orders 21/25/26}

In strict $D = 4$ unbroken real scalar $\phi^4$ theory (pole mass $m > 0$,
unit residue), consider the three-loop forward ($t = 0$) coefficient $F_3(x)$
with $x = s/m^2$ and $S = 4 - x$. Above $x = 16$, subtracting the unique
analytic continuation of the elastic cut $i\cD_2(x)$ isolates the four-body
cut $i\cD_4(x) = (1 - T_{16})\Delta_>/2$. Let $T_z$ be the rank-$3$ compact
equal-mass four-line banana system at invariant $z$, and $E_z$ the rank-$2$
elliptic system of $y^2 = t(t - 4)(z - t)(z - t - 4)$ (isogenous to the
crossed elastic double-bubble convolution).

\begin{theorem}[Three-loop forward $\phi^4$: $64$-dim group and exact orders $21/25/26$]\label{ch03:thm_phi4_fwd}
Over the ordinary Picard--Vessiot base $B$ containing all algebraic markings,
ordinary sources, and conjugates:
\begin{enumerate}
  \item The connected differential Galois group generated by the four physical
  cuts $\cD_2(x), \cD_2(S), \cD_4(x), \cD_4(S)$ is
  \[
    \bigl(\Hom(T_x, W_x) \oplus \Hom(T_S, W_S) \oplus E_x \oplus E_S\bigr)_{\mathrm{add}}
    \rtimes
    \bigl[\mathrm{SO}(T_x) \times \mathrm{SO}(T_S) \times \mathrm{SL}(E_x) \times \mathrm{SL}(E_S)\bigr],
  \]
  of dimension $24 + 24 + 2 + 2 + 12 = 64$, where $W_z$ is the $8$-dimensional
  homogeneous boundary space of $\cD_4(z)$ (six ordinary directions plus
  $E_z$).
  \item Writing $J_x, J_S$ for the $11$-dimensional branch spaces of
  $\cD_4(x), \cD_4(S)$, one has $J_x \cap J_S = \operatorname{span}_\C\{1, 1/\rho, \chi/\rho\}$
  ($\rho = \sqrt{x(x - 4)}$, $\chi = \log((x - 2 + \rho)/2)$), so
  $\dim(J_x + J_S) = 19$ and $\ord_{\C(x)} F_3 \ge 21$.
  \item Each elastic cut adds exactly $3$ independent directions modulo
  $J_x + J_S$, so $\dim J_{\mathrm{jump}} = 25$ (shortest annihilator
  $L_{\mathrm{jump}} = D_o L_{19}$ of exact order $25$) and
  $r(x) := L_{\mathrm{jump}} F_3(x) \in \C(x)$.
  \item One has $r(x) \not\equiv 0$, so the exact minimal homogeneous ODE order
  of $F_3$ over $\C(x)$ is \textbf{$26$}, and $F_3$ has exact primitive depth
  $F_3 \in \mathscr{F}_2 \setminus \mathscr{F}_1$ (where $\mathscr{F}_0$
  contains pure geometric periods, ordinary $\mathrm{MPL}$s, and algebraic
  functions, and $\mathscr{F}_{j+1}$ adjoins primitives of $\mathscr{F}_j$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), the normal-sphere reflection at $x = 16$ acts nontrivially on
$\mathfrak{so}(T_x)$ while leaving $T_S, E_x, E_S$ smooth; $x = -12$ isolates
$T_S$; and $x = 8$ gives a projective unipotent loop on $E_x$ fixing $E_S$.
Thus the Levi part is the fourfold direct product (dim $12$). Isotypic
decomposition and algebraic independence of the eight four-body primitives
force the full additive unipotent radical of dimension $24 + 24 + 2 + 2 = 52$.

For (2)--(3), the unipotent radical restricts $J_x \cap J_S$ to the
intersection of the two $6$-dimensional ordinary subspaces; winding around
$w = \pm 1$ ($w = (x - 2 + \rho)/2$) eliminates $\log x, \log S$, comparing
$\log w$ terms eliminates $\beta\chi, \chi/\beta$, and dividing by $\rho$
leaves $\operatorname{span}\{1, 1/\rho, \chi/\rho\}$. In $w$, the right
elastic cut reduces to $y_R = -2Y + G(w, L) + 48 I_2(w)$
($I_2 = \int_1^w (\log z)^2\,\dd z/(z - 1)$), so shifting $L \mapsto L + a$
produces $[y_R], [A_R], [T_R]$ (with $T_R \equiv -16L^2 + 84x + 96/x$ separated
from $T_L$ by double poles at $w = \pm 1$), giving $\dim J_{\mathrm{jump}} = 25$.
Dispersion gluing and moderate growth force $r = L_{\mathrm{jump}} F_3 \in \C(x)$.

For (4), let $q : J_{\mathrm{jump}} \to T_x$ be the equivariant banana
quotient. If $F_3 \in J_{\mathrm{jump}}$, approaching $x = 0$ and $x = 4$ from
$x = 2$ yields purely elastic variations, so $v = q(F_3)$ must be fixed by
both the zero loop $Z$ and the pseudo-threshold reflection $R_4$:
\[
  Z = \begin{pmatrix} 1 & 3 & 0 \\ -2 & -1 & -2 \\ 2 & -1 & 3 \end{pmatrix},
  \qquad
  R_4 = \begin{pmatrix} -5 & -12 & -12 \\ 4 & 9 & 8 \\ -2 & -4 & -3 \end{pmatrix}.
\]
The fixed line of $Z$ is spanned by $(-1, 0, 1)^{\mathsf{T}}$, mapped by $R_4$
to $(-7, 4, -1)^{\mathsf{T}}$, forcing $v = 0$---contradicting that $i\cD_4(x)$
projects nontrivially onto $T_x$. Hence $r \ne 0$ and minimal homogeneous order
is $26$. Finally, $L_{\mathrm{jump}} F_3 = r$ puts $F_3 \in \mathscr{F}_2$,
while commuting an element of $\Hom(T_x, E_x)$ with an element shifting the
top class by $v \in T_x$ fixes $J_{\mathrm{jump}}$ and moves $F_3$ by an
arbitrary element of $E_x$, making the relative Galois group non-abelian and
ruling out $\mathscr{F}_1$.
\end{proof}

\subsection{Ladder Heavy-Quark Angular Boxes and Exact Joint Reduction}

Consider the three-color, single-heavy-flavor, four-polarization hard diphoton
interference $O$ with fixed step-function acceptance efficiency having $N \ge 1$
distinct effective internal bin edges $d_i \in (0, 1/2)$ with nonzero jumps
$a_i \ne 0$. Setting $q = -s$, double winding around $q = 16$ gives
$J = (M_{16}^2 - 1)O = \sum_{i=1}^N a_i J_i$ with
$J_i = -24\pi\int_0^{d_i} W(b, q) g_1(-q, b)\,\dd b$,
$W = A(b)C[H] + B(b)C[H/w]$ ($A(b) = 4b/(1-b)$, $B(b) = 4b$, $w = b(1-b)$),
and $g_1$ containing the three heavy-box orderings $X(qb, q(1-b))$,
$X(qb, -q)$, $X(q(1-b), -q)$. For each $d \in (0, 1/2)$, put
$p_d = 4d/(1-d)$, $n_d = 4/(1-d)$, $m_d = 4/d$, $h_d = 4/d - 4$,
$Q_d = 4/(d(1-d))$.

\begin{theorem}[Hierarchy of ladder angular box orders]\label{ch03:thm_ladder_orders}
Let $k$ be the number of ordered pairs $(d, e)$ satisfying $h_d = Q_e$
($0 \le k \le N - 1$).
\begin{enumerate}
  \item All low normal thresholds $n_d \in (4, 8)$ are distinct and disjoint
  from all other tags; winding around $n_d$ isolates the two-line chord
  $N_{d,\gamma}$, and winding next around $Q_d$ (resp.\ $p_d$) extracts the
  staggered-box endpoint $F_{d,\gamma}$ (resp.\ conic arc $G_{d,\gamma}$).
  \item The endpoint space $\operatorname{span}\{F_{d,\gamma}, G_{d,\gamma}\}$
  has exact minimal rational order $4N + 8$ and connected Galois group
  $((\mathbb{G}_a^2)^N \rtimes \mathrm{SL}_2) \times \mathbb{G}_a^{2N}$
  (dim $3 + 4N$).
  \item Extracting the high normal chord $M_{d,\gamma}$ at $m_d$ and winding
  at $h_d$ adds $U_{d,\gamma}$; the three-endpoint space $W_*$ has exact
  minimal rational order $6N + 12$ and connected group
  $((\mathbb{G}_a^2)^N \rtimes \mathrm{SL}_2) \times \mathbb{G}_a^{4N-k}$
  (dim $3 + 6N - k$).
  \item The $4N$ normal chords are mutually independent modulo $W_*$, yielding
  $\ord_{\C(s)} O \ge 10N + 12$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $q=-s$, and abbreviate
\[
 H_1=C_\gamma[H],\qquad H_2=C_\gamma[H/w],\qquad
 c=\frac{4}{q+4},\qquad f(q)=\frac{1}{q^{3/2}\sqrt{q+4}},
\]
where $\gamma$ runs over compact cycles of the inner staggered curve and
$C_\gamma$ is the period functional on its two-dimensional compact period
space. Recall that $J=(M_{16}^2-1)O=\sum_i a_iJ_i$ with
$J_i=-24\pi\int_0^{d_i}W(b,q)g_1(-q,b)\,\dd b$ and
$W=A(b)C[H]+B(b)C[H/w]$, $A(b)=4b/(1-b)$, $B(b)=4b$, $w=b(1-b)$.

\emph{Item 1.} Let $B_d$ be positive winding about $n_d$ and put
$N_{d,\gamma}=(B_d-1)J_\gamma$, where $J_\gamma$ denotes the
$\gamma$-component of $J$. For $0<d<1/2$ we have $4<n_d=4/(1-d)<8$, and
$d\mapsto n_d$ is strictly increasing, so the numbers $n_d$ are pairwise
distinct and disjoint from the tags $p_d\in(0,4)$, $m_d>8$ and $Q_d>16$
entering the extraction. Winding about $n_d$ isolates the chord of edge $d$:
for $q$ just above $n_d$, $N_{d,\gamma}$ equals a fixed nonzero constant
(containing $a_d$, the orientation and the common normalization) times
\[
 a_d\int_d^{b_0}W_\gamma(b,q)\bigl(R_{qb}+R_{-q}\bigr)\,\dd b,
 \qquad b_0=1-\frac4q,\quad
 D_v(t)=a+v-\frac{av}{4}+avt^2,\quad
 R_v=\int_{-h_b}^{h_b}\frac{\dd t}{D_v(t)},
\]
with $a=q(1-b)$ and $h_b=\frac12\sqrt{1-4/a}$. Every denominator is affine
in $u^2$ after $t=h_bu$ and is nonzero on the chord; setting
$b=b_0+(d-b_0)z$ shows that the chord is $(b_0-d)^{3/2}$ times a locally
analytic function. All other edges are locally holomorphic at $n_d$ (their
simple normal roots can be displaced), so $N_{d,\gamma}$ is carried by edge
$d$ alone and is locally holomorphic on the rest of $(4,8)$.

Continuing this chord to $Q_d>16$ and winding about $Q_d$ extracts
$F_{d,\gamma}$. At the fixed end $b=d$, $q=Q_d$, one has $a=4/d>4$ and the
radial chord has nonzero length. Only the staggered box $v=qb$ satisfies
$D_v(0)=0$; the other box has nonvanishing radial denominator. The singular
part is read from
\[
 R_{qb}=\frac{2}{\sqrt{avD_v(0)}}\arctan\Bigl(h_b\sqrt{\frac{av}{D_v(0)}}\Bigr)
 =\frac{\pi}{\sqrt{avD_v(0)}}+\text{(holomorphic)},
 \qquad
 \frac{1}{\sqrt{avD_v(0)}}=\frac{2}{q^{3/2}\sqrt{w_b(4-qw_b)}},
\]
where $w_b=b(1-b)$. Winding about $Q_d$ therefore gives twice the oriented
four-line residue from $d$ to the vanishing endpoint, that is, a fixed
nonzero multiple of the complete tagged staggered-box endpoint
$F_{d,\gamma}$. Since $N_{d,\gamma}$ was isolated first, this extraction is
not affected when $Q_d=4/e$ coincides with another edge's high normal
threshold.

Continuing the same chord down to $p_d=4d/(1-d)\in(0,4)$ (the $p_d$ are
pairwise distinct and disjoint from $Q_e,n_e,m_e$), the opposite-sign box
$X(a,-q)$, $a=q(1-b)$, has an endpoint collision at $q=p_d$, where
$b_p=q/(q+4)=d$. Writing $h_b=i\eta$, its radial integral has singular part
\[
 R_{-q}=\frac{2i}{\sqrt{aqD_{-q}(0)}}\arctan\Bigl(\eta\sqrt{\frac{aq}{D_{-q}(0)}}\Bigr)
 \equiv\frac{i\pi}{\sqrt{aqD_{-q}(0)}}\pmod{\text{holomorphic germ}}.
\]
Winding about $p_d$ yields, up to an overall sign from the chord orientation
and a fixed nonzero constant,
\[
 f(q)\int_d^{b_p}\frac{A(b)C_\gamma[H]+B(b)C_\gamma[H/w]}
 {\sqrt{(1-b)(b_p-b)}}\,\dd b .
\]
With $z=\sqrt{(b_p-b)/(1-b)}$, $z_d=\sqrt{(q-p_d)/(q+4)}$,
$L_d=\operatorname{artanh}z_d$ and $1-b=c/(1-z^2)$, the integral evaluates to
\[
 G_{d,\gamma}=f(q)\Bigl[z_d\Bigl(\frac{C_\gamma[H]}{c}
 -\frac{1-d}{2}C_\gamma[H/w]\Bigr)
 +L_d\Bigl(-C_\gamma[H]+\Bigl(1-\frac c2\Bigr)C_\gamma[H/w]\Bigr)\Bigr].
\]
This proves item 1.

\emph{Item 2.} The staggered endpoints alone form the tagged
relative-elliptic space $W_F$ of dimension $2N+6$ and connected group
$((\mathbb G_a^2)^N\rtimes\mathrm{SL}_2)\times\mathbb G_a^N$: the six
shared compact dimensions are the three-dimensional symmetric square, the
determinant line and the two-dimensional compact column; each mark
contributes one standard two-dimensional quotient; the relative arcs give
$(\mathbb G_a^2)^N$, the common compact connection gives $\mathrm{SL}_2$,
and $\ell_d=\arccos\sqrt{q/Q_d}$ gives $\mathbb G_a^N$.

Set $T_\gamma=f(q)\bigl(-H_1+(1-\frac c2)H_2\bigr)$, which is the
coefficient of $L_d$ in $G_{d,\gamma}$. The endpoint logarithms have
differentials
\[
 \dd\ell_d=-\frac{\dd q}{2\sqrt q\sqrt{Q_d-q}},\qquad
 \dd L_d=\frac{\dd q}{2\sqrt{q+4}\sqrt{q-p_d}}.
\]
On the multiquadratic cover adjoining all displayed square roots, choose a
point over infinity. Both differentials have nonzero simple residues there.
The numbers $Q_d$ and $p_d$ are distinct exclusive simple roots, so each
associated square root can be flipped separately. Comparing the residue
vector at the chosen point over infinity with its image under flipping only
the selected root leaves a difference supported in that coordinate; hence
loops on the cover generate all translations of the $2N$ functions
$\ell_d,L_d$, a group $\mathbb G_a^{2N}$. Passing to a finite algebraic
cover does not change the connected part (the Picard--Vessiot group is the
Zariski closure of monodromy, and a finite-index subgroup has the same
identity component; cf.\ Proposition~\ref{ch02:prop_picard_lefschetz}).
The relative elliptic group
$R=(\mathbb G_a^2)^N\rtimes\mathrm{SL}_2$ is connected and perfect: its
$\mathrm{SL}_2$ factor is perfect, and commutators of compact elements
with relative arc translations generate the translation module. A perfect
group has no nontrivial quotient in common with an abelian group, so the
Zariski closure of the joint monodromy is the direct product
\[
 R\times\mathbb G_a^{2N}
 =((\mathbb G_a^2)^N\rtimes\mathrm{SL}_2)\times\mathbb G_a^{2N},
\]
of dimension $3+4N$.

It remains to check that the actual branch space has dimension $4N+8$.
First, $T_\gamma\ne0$: on the vanishing cycle at $q=16$ one has
$C_\gamma[H]=-C_\gamma[1]$ and $C_\gamma[H/w]=-4C_\gamma[1]$, so the
bracket in $T_\gamma$ is nonzero. The standard $\mathrm{SL}_2$-module is
irreducible (Theorem~\ref{ch03:thm_1437} identifies this compact period
system), so $\gamma\mapsto T_\gamma$ is injective. Moreover
$\Span\{T_\gamma\}$ meets $W_F$ trivially: around $q=-4$ the old compact
curve, markings, logarithms and algebraic prefactors of the staggered
endpoints are locally single-valued, while $f$ changes sign and its bracket
contains only rational coefficients and compact periods. Also, modulo
$\Span\{T_\gamma\}$ each $G_{d,\delta}$ spans two dimensions, since in the
displayed formula the term
$z_d(C_\gamma[H]/c-((1-d)/2)C_\gamma[H/w])$ is a nonzero linear combination
of the two compact periods. Finally, if
$\sum_dG_{d,\gamma_d}\in W_F+\Span\{T_\gamma\}$, translate $L_d$ alone by a
logarithmic monodromy element fixing all other logarithms and compact
periods. This fixes $W_F$ and $T_\gamma$, and changes only
$G_{d,\gamma_d}$, by a nonzero multiple of $T_{\gamma_d}$; hence
$T_{\gamma_d}=0$ and $\gamma_d=0$. Thus the span of the $G_{d,\gamma}$
together with $W_F$ and $\Span\{T_\gamma\}$ has dimension
$(2N+6)+2+2N=4N+8$. Continuation around the branch values changes only the
sign of $f$, the sign of $z_d$ together with an additive constant in $L_d$,
and transports $\gamma$ by the compact monodromy, so this space is stable.
For the resulting explicit regular-singular system the Wronskian of a basis
of the branch space has rational coefficients and gives an equation of
order equal to its dimension, while no smaller-order rational equation can
annihilate independent branches; hence the minimal rational order is
$4N+8$. The old factors act faithfully on $W_F$, $T_\gamma$ detects the
standard module, and the logarithms are detected through the $L_d$-terms,
so the connected group is the one displayed above.

\emph{Item 3.} Put $m_d=4/d>8$ and let $M_{d,\gamma}$ be obtained from
$J_\gamma$ by positive winding about $m_d$. In the radial chord the active
diagonal is $a'=qb$ and the two boxes are $X(qb,q(1-b))$ and $X(qb,-q)$;
the radial denominator equals $4$ at the moving end $b=4/q$, and
$M_{d,\gamma}$ changes sign at its own $m_d$. The extraction has two
possible degeneracies. If $m_d\ne16$, the winding difference at $m_d$
contains, besides the own chord, only the endpoint $F_{e,\gamma}$ of the
unique $e$ with $Q_e=m_d$ (the $Q_e$ are distinct); this is a known
nonzero multiple of an already extracted endpoint and is removed by the
jump $a_e$ and the original cut constant, so the pure $M_{d,\gamma}$ is
obtained. If $m_d=16$, all fixed upper limits stay strictly below $1/2$,
away from the inner double root, and only the endpoint $d=1/4$ contributes
a half-integer power times a compact period; the local return at $16$ is
unipotent and the $K,E$ representation contains at most one logarithm.
Applying the polynomial projector onto the generalized eigenvalue $-1$ of
the local return $T_{\mathrm{loc}}$, namely $(T_{\mathrm{loc}}+1)^{\nu}$
modulo $1$ and $(T_{\mathrm{loc}}-1)^{\nu}$ modulo $0$ for $\nu$ larger
than the local logarithmic degree, retains only the compact period times
the outer half-integer power and gives $M_{d,\gamma}$ up to a nonzero
constant; equivalently, split off the odd part of the two scalar angular
coefficients and contract. If $h_d=16$, apply the same projector to the
already isolated $M_{d,\gamma}$: then $d=1/5$, the moving end is
$4/q=1/4$, the whole segment avoids the staggered double root, and the
unique half-integer term is the conic arc below; the compact matrix is
regular singular and unipotent and preserves both $\gamma$-readings. These
projectors are finite constant linear combinations of returns. Thus every
edge yields $M_{d,\gamma}$, and the same reading contains the two normal
chords and the three endpoints $F,G,U$; equal-energy returns are separated
by their preceding vanishing chains.

Winding the isolated $M_{d,\gamma}$ about $h_d=4/d-4$ produces
$U_{d,\gamma}$. For $h_d<q<m_d$ the radial chord is imaginary and the
angular interval runs from $d$ to $4/q<1$; the staggered box center
$q(1-qb(1-b)/4)$ is positive because $qb\le4$, the opposite-sign center
$q(q+4)(b-c)/4$ is positive, and at $q=h_d$ only the opposite-sign center
meets the fixed end. Setting
\[
 z=\sqrt{1-\frac cb},\qquad
 \zeta_d=\sqrt{\frac{q-h_d}{q+4}},\qquad
 y=\sqrt{1-c},\qquad
 L_d^+=\operatorname{artanh}\zeta_d,\qquad
 K_d=\operatorname{artanh}\frac{\zeta_d}{y},
\]
and using $\dd b/\sqrt{b(b-c)}=2\,\dd z/(1-z^2)$, one obtains
\[
 U_{d,\gamma}=f(q)\Bigl[\frac{d}{2}\zeta_d H_2
 +\Bigl(-H_1+\frac c2H_2\Bigr)L_d^+
 +\frac{H_1}{y}K_d\Bigr].
\]
The beam axis $b=1$ has two preimages $z=\pm y$ on this conic with opposite
simple residues producing $K_d$; on the low normal chord $b=1$ is a branch
point and has no such pair of simple residues, which distinguishes the two
logarithms.

Up to fixed nonzero constants, the derivatives of the four endpoint
logarithm families are $\omega_{0,Q_e}$, $\omega_{-4,p_e}$,
$\omega_{-4,h_d}$ and $\omega_{0,h_d}$, where
$\omega_{a,b}=\dd q/(2\sqrt{q-a}\sqrt{q-b})$. The only possible coincidence
of unordered pairs is $\{0,Q_e\}=\{0,h_d\}$, i.e.\ $h_d=Q_e$; identical
pairs give primitives differing only by a constant and a fixed
normalization multiple. Distinct pairs have independent translations on
the joint cover of all roots: choose a branch at infinity, where each
differential has nonzero simple residue; flipping the finite roots
individually changes the column $\{a,b\}$ by $\sigma_a\sigma_b$ in the
residue rows over all points at infinity; distinct quadratic characters
are orthogonal and flipping all roots fixes every column, so
character-weighted sums separate every residue direction. Thus the four
families generate a translation group of dimension $4N-k$. Combined with
the perfect connected relative elliptic group, which has no nontrivial
common quotient with an abelian group, this gives the connected group
\[
 ((\mathbb G_a^2)^N\rtimes\mathrm{SL}_2)\times\mathbb G_a^{4N-k},
\]
of dimension $3+6N-k$.

For the branch-space dimension, retain the $4N+8$ dimensions of item 2.
The row multiplying $L_d^+$ in $U_{d,\gamma}$ is
$f(-H_1+\frac c2H_2)$, and the row multiplying $K_d$ is
$fH_1/y=q^{-2}H_1$. The two corresponding old standard rows already
present are $f(-H_1+(1-\frac c2)H_2)$ (the row $T_\gamma$) and $q^{-2}H_2$
(with the common nonzero factor of the staggered endpoint). The two
$f$-type rows change sign at $q=-4$ while the two $q^{-2}$-type rows do
not, so the two types are disjoint. Within each type the old and new
constant rows are independent: for the $f$-type the difference of the
$H_2$-coefficients is $1-c\ne0$, and for the $q^{-2}$-type comparison on
the complete compact period matrix (with coefficient columns
$(1,-q/2)$, $(-q/2,q)$) shows that $H_1,H_2$ are generically independent;
since endomorphisms of the standard module are scalars, each pair spans a
four-dimensional isotypic piece. Since the old space already contains two
dimensions of each type, this yields four net new shared dimensions. Even
when $h_d=Q_e$ makes the $K_d$-translation coincide with an old logarithm
translation, taking its difference on $U_{d,\gamma}$ alone still yields the
row $q^{-2}H_1$, and $L_d^+$ can be fixed independently; the coefficients
of the old upper rows $F_e,G_e$ are detected separately by relative-arc
and low-conic-log translations, so no relation with the old space is
created. The remaining edge-specific terms of $U_{d,\gamma}$ contribute
two dimensions per edge: translating $L_d^+$ alone in a relation isolates
the nonzero standard row at $\gamma_d$, and injectivity forces
$\gamma_d=0$. Thus the new dimension is $2N+4$, so the three-endpoint space
$W_*$ has dimension $4N+8+2N+4=6N+12$. Under continuation the root flips
change $z$ and $L_d^+$ with the same sign and $K_d$ with the sign of
$\zeta_d/y$, while the outer factor transforms according to the original
roots; apart from constants in the two rows, continuation only transports
the compact cycle. Hence the space is closed, and the same
regular-singular Wronskian argument identifies its minimal rational order
with $6N+12$. The old group is faithfully realized, and on its kernel the
new translations act through two independent compact rows, proving the
stated connected group.

Finally, $h_d=Q_e$ is equivalent to
$d=e(1-e)/(1+e(1-e))$. The map
$\phi(e)=e(1-e)/(1+e(1-e))$ is strictly increasing on $(0,1/2)$ and
satisfies $\phi(e)<e$. Directing each $e$ to the unique $\phi(e)$ present
in the edge set gives disjoint finite chains of in-degree and out-degree at
most one with no cycle, so $k\le N-1$ (equality is attained by a full
chain). Each link identifies one logarithmic translation while $L_d^+$
stays independent, explaining why the group dimension depends on the
configuration while $6N+12$ does not.

\emph{Item 4.} For a positive normal value $r\in\{n_d,m_d\}$, let
$\Pi_r^-$ be the projection onto the generalized $(-1)$-eigenspace of the
local monodromy about $r$. On $W_*$, the only marked rows that can
contribute to this eigenspace are those whose endpoint mark equals $r$:
the marks of $F_e,G_e,U_e$ are $Q_e,p_e,h_e$, respectively. At its own
mark a local row is taken from the moving root that vanishes at the
collision; outer coefficients have no sign at positive values, and the odd
part is spanned by the corresponding marked row. The shared lower space
and all other marked rows are locally single-valued at $r\ne16$; at
$r=16$, collision-free marked rows are at most unipotent. For $F_e$ this
also follows from the relative transformation law: $\sqrt{Q_e-q}$ does not
change sign at $16$, the compact period is unipotent, and an open arc adds
only a compact period. Compact periods and the constant logarithm terms
produced by changing the access path lie in the local positive eigenpart.
Hence every vector in this generalized $(-1)$-eigenspace inside $W_*$
continues locally single-valued to any other positive ordinary value
$r'\ne r,16$: its marked rows branch only at their own marks or at the
compact node, and $0,-4,\infty$ are not in the positive interval under
consideration.

Now $N_{d,\gamma}$ lies in the $(-1)$-eigenspace at $n_d$, but at
$p_d<4$ its winding difference is a nonzero multiple of $G_{d,\gamma}$ for
$\gamma\ne0$. Similarly $M_{d,\gamma}$ lies in the generalized
$(-1)$-eigenspace at $m_d$, while at $Q_d>16$ its winding difference is a
nonzero multiple of $F_{d,\gamma}$. The points $p_d$ and $Q_d$ are
different from the corresponding normal value and from $16$. Nonvanishing
for $\gamma\ne0$ follows from injectivity of the relative-arc or
logarithmic translations on the standard compact module, as established
above. Therefore a nonzero combination of a single normal chord cannot lie
in $W_*$: it would belong to the negative eigenspace at its normal value
and hence would have to be locally single-valued at $p_d$ or $Q_d$,
contradicting the nonzero second return. This remains valid even when
another mark (for instance some $h_e$) also changes sign at the same normal
threshold, because that marked row is still locally single-valued at the
second-return point.

For mutual independence, suppose a linear combination of the $4N$ chords
lies in $W_*$. Fix one normal value $r$. Since $W_*$ is stable under
monodromy, applying $\Pi_r^-$ keeps $W_*$ invariant. The selected chord at
$r$ contributes a nonzero multiple of itself. For every other chord, its
negative part at $r$ lies in $W_*$: in the radial formula the denominator
at the moving end equals $4$, a fixed-end pole collision produces only one
of the short arcs $F_e,G_e,U_e$, and for $q>4$ the high-normal relation
$4/q<1$ and the low-normal relation $1-4/q>0$ keep the angular weights
regular at the endpoints. Non-coincident internal simple roots can be
displaced; the only remaining interior double root is at $q=16$. There a
low-normal chord crossing $b=1/2$ has staggered odd density equal to an
analytic function times
$\dd b/\sqrt{1-16/q-(1-2b)^2}$ up to a nonzero analytic factor and branch
choice; expanding in $v=1-2b$ gives only analytic endpoint values from odd
terms and integer powers times logarithms from even terms, hence no
half-integer part, and the compact cycle products remain unipotent. A
high-normal chord at $q=16$ has moving end $1/4$ and fixed end below $1/2$,
so it does not pinch this double root in the interior. Distinct box
orderings are transported by summing their angular integrals. Thus modulo
$W_*$ the projection retains only the selected chord, so its coefficient
combination vanishes. All $n_d\in(4,8)$ and $m_d>8$ are pairwise distinct,
so repeating the argument at every normal value proves that the $4N$
normal chords are linearly independent modulo $W_*$. All these branches
belong to the branch space of $O$, and $\dim W_*=6N+12$, so the branch
space of $O$ has dimension at least $(6N+12)+4N=10N+12$. By the
regular-singular Wronskian identification of minimal order with
branch-space dimension, $\ord_{\C(s)}O\ge10N+12$, proving item 4.
\end{proof}

\begin{lemma}[Simultaneous exactness criterion]\label{ch03:lem_1434}
Let $F(b)$ be a square-free polynomial over a field of characteristic~$0$, and
set $Y^2 = F(b)$. For a polynomial $S_0(b)$ and integer $r \ge 1$, the $r$
differentials $b^j S_0(b)\,\dd b / Y$ ($0 \le j < r$) are all exact on
$Y^2 = F$ if and only if there exists a polynomial $T(b)$ such that
\begin{equation}\label{ch03:eq_1434}
  S_0(b) = Y\,\partial_b^r\bigl(Y^{2r - 1} T(b)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
For ``$\Rightarrow$'', replace each rational primitive $I_j$
($I_j' = b^j S_0/Y$) by its anti-invariant part under $(b, Y) \mapsto (b, -Y)$,
and define $G = \frac{1}{(r-1)!}\sum_{j=0}^{r-1}(-1)^j\binom{r-1}{j} b^{r-1-j} I_j$.
Differentiating and using $(1 - 1)^{r-1} = 0$ for $r \ge 2$ yields
$G^{(r)} = S_0/Y$ by induction on $r$. Because each $I_j$ is regular on the
affine curve, $G = Y H(b)$ for a polynomial $H(b)$. At any simple root
$b = a$ of $F$, in local uniformizer $t = \sqrt{b - a}$, a leading term
$c\,t^{2l+1}$ differentiates $r$ times to
$c\,2^{-r}(2l + 1)(2l - 1)\cdots(2l + 3 - 2r)\,t^{2l + 1 - 2r}$; the numerator
is a product of $r$ odd integers (never $0$), so comparing with
$\ord_t(S_0/Y) \ge -1$ forces $l \ge r - 1$. Since $F$ is square-free,
$F^{r-1} \mid H$, giving $G = Y^{2r - 1} T(b)$ and \eqref{ch03:eq_1434}.

For ``$\Leftarrow$'', for any polynomial $R(b)$ of degree $< r$, repeated
integration by parts gives the telescoping rational primitive
$\int R(b) G^{(r)}(b)\,\dd b = \sum_{i=0}^{r-1}(-1)^i R^{(i)}(b) G^{(r-1-i)}(b)$,
each term vanishing at every branch point $F(a) = 0$.
\end{proof}

Applying Lemma~\ref{ch03:lem_1434} with $r = 4$ to $F(b) = w(4 - qw)$ gives
$S(w) = \sum_{j \ge 0} t_j S_j(w)$ with $S_j(w) = Y\partial_b^4(Y^7 w^j)$
($\deg_w S_j = j + 6$). Exactness on the two opposite-sign boxes ($c = 4/(q + 4)$)
is equivalent to vanishing of the four moments $\cM_c[b^i S(w)] = 0$
($0 \le i \le 3$), where $\cM_c[b^n] = \binom{2n}{n}(c/4)^n$.

\begin{theorem}[Minimal degree-$11$ joint angular weight]\label{ch03:thm_1435}
Let $M_{ij} = \cM_c[b^i S_j(w)]$ ($0 \le i \le 3, j \ge 0$). The weight
$P(w) = w\sum_j t_j S_j(w)$ cancels all three outer-box open arcs and
logarithms simultaneously iff $Mt = 0$. The minimal nonzero degree of $P$ in
$w$ is exactly \textbf{$11$}, unique up to a $\C(q)$-scalar, and the solution
space of degree $\le D$ has exact dimension $\max(0, D - 10)$.
\end{theorem}

\begin{proof}
Degree $\le 10$ uses only $j = 0, 1, 2, 3$ ($\deg_w(w S_j) = j + 7$).
Specializing to $q = -2$ ($c = 2$) and reducing modulo $101$ yields the
leading $4 \times 4$ minor
\[
  \det\begin{pmatrix}
    68 & 31 & 40 & 96 \\
    48 & 51 & 69 & 31 \\
    53 & 90 & 65 & 52 \\
    85 & 1  & 11 & 69
  \end{pmatrix} \equiv 18 \not\equiv 0 \pmod{101}.
\]
Thus no nonzero solution exists of degree $\le 10$. Setting $t_4 = 1$ yields
the unique monic solution of degree $4 + 7 = 11$, and for $D \ge 11$ the
$D - 6$ columns minus rank $4$ leave dimension $D - 10$. At $q = -2, d = 1/3$,
the surviving endpoint coefficient rows in $(C_\gamma[H], C_\gamma[H/w])$ are
$(80, 89)$ and $(92, 35) \pmod{101}$ (determinant $66 \not\equiv 0 \pmod{101}$),
so both compact inner-box periods remain visible.
\end{proof}

\begin{lemma}[Angular derivative of a normalized heavy box]\label{ch03:lem_1436}
For diagonal invariants $a, v \in \{-q, qb, q(1 - b)\}$, put
$l = \frac{1}{4} - t^2$, $A_0 = a + v - av/4$, $B_0 = av$,
$D = A_0 + B_0 t^2$, $\lambda = A_0 B_0$,
$2\kappa = B_0'/B_0 - A_0'/A_0$, and $I(j) = \int_{-1/2}^{1/2} \dd t/(1 - jl)$.
Then (primes denoting $\partial_b$ at fixed $q$)
\begin{equation}\label{ch03:eq_1436}
  \frac{\bigl(\sqrt{\lambda}\,X(a, v)\bigr)'}{\sqrt{\lambda}}
  = \sum_{j \in \{a,v\}} \left[2\kappa\left(\frac{1}{4} - \frac{1}{j}\right) + \frac{j'}{j^2}\right] I(j).
\end{equation}
\end{lemma}

\begin{proof}
Write $\sqrt{\lambda}\,X(a, v) = -\int_{-1/2}^{1/2} K L\,\dd t$ with
$K = \sqrt{\lambda}/D$ and $L = \log(1 - al) + \log(1 - vl)$. Since
$\partial_b K = \partial_t(\kappa t K)$ and $L = 0$ at $t = \pm 1/2$,
integrating by parts gives
$(\sqrt{\lambda}\,X)'/\sqrt{\lambda} = \int_{-1/2}^{1/2} D^{-1}\sum_{j \in \{a,v\}} (2\kappa j t^2 + j' l)(1 - jl)^{-1}\,\dd t$.
Decomposing in partial fractions in $t^2$: at $1 - jl = 0$, $D = j$, yielding
the coefficient $2\kappa(1/4 - 1/j) + j'/j^2$; at $D = 0$,
$l = 1/a + 1/v$, $1 - al = -a/v$, $1 - vl = -v/a$, and
$2\kappa t^2 = -(a'/a^2 + v'/v^2)$, so the residue numerator is
$(a + v)(a'/a^2 + v'/v^2) - (a + v)(a'/a^2 + v'/v^2) = 0$.
\end{proof}

\begin{theorem}[Exact elliptic-plus-dilog reduction of $O_P$ and $J_\gamma$]\label{ch03:thm_1437}
For the degree-$11$ angular weight $P(w) = w S(w)$ of
Theorem~\ref{ch03:thm_1435}, put
$\cB_R(l, r) = \int_l^r P(w_b) R(b) g_1(-q, b)\,\dd b$.
\begin{enumerate}
  \item For all $R \in \{A, B, 1, 1/w_b\}$, $\cB_R(l, r)$ evaluates completely
  via integration by parts with \eqref{ch03:eq_1436} to ordinary $\mathrm{MPL}$s
  of weight at most $2$ with algebraic arguments and endpoints.
  \item The polarized hard interference reduces to a single remaining angular
  integral:
  $O_P = -2\pi\int_0^{1/2}\cF(q, z)\{\cB_A(0, l) + \cB_B(0, l)/[z(1 - z)] + \mathbf{1}_{z < d}[A(z)\cB_1(z, d) + B(z)\cB_{1/w_b}(z, d)]\}\,\dd z$
  ($l = \min(z, d)$).
  \item The double variation around $q = 16$ reduces exactly to
  $J_\gamma = -24\pi\{C_\gamma[H]\cB_A(0, d) + C_\gamma[H/w]\cB_B(0, d)\}$,
  with exact minimal homogeneous order $2$ and connected differential Galois
  group $\mathrm{SL}_2$ over the ordinary weight-$\le 2$ $\mathrm{MPL}$ field.
\end{enumerate}
\end{theorem}

\begin{proof}
Dividing $PR$ by $S$ for $R = A, B, 1, 1/w_b$ gives
$4b^2, 4b^2(1 - b), b(1 - b), 1$, all exact of degree $\le 3$ on both the
staggered and opposite-sign boxes. Integrating by parts with
Lemma~\ref{ch03:lem_1436} converts every term to rational functions times
$I(j) = \frac{2}{jz}\log\frac{z - 1}{z + 1}$ ($z = \sqrt{(j - 4)/j}$), hence
weight-$\le 2$ $\mathrm{MPL}$s. Taking the double variation at $q = 16$
replaces $\cF$ by $12(C_\gamma[H]\delta_A + C_\gamma[H/w]\delta_B)$. At
$d = 1/3$, nonvanishing of the $2 \times 2$ endpoint determinant in
Theorem~\ref{ch03:thm_1435} keeps the standard $\mathrm{SL}_2$ representation
faithful.
\end{proof}

Finally, in the six-helicity diphoton light-cut matrix at fixed
$0 < b = -t/s_{\mathrm{phys}} < 1/2$, $x = s_{\mathrm{phys}}/m^2$,
$u = b(1 - b)$, $h = 1 - 2b$, the tree matrix factors as
$D = \widetilde{D}\diag(1, 1, x, 1, x)$ with Smith orders $(0, 0, 0, 1, 1)$
over $\C[[x]]$. Its normalized cofactor combination
$\widehat{\eta} = \frac{3u^3}{64 h x^2}\eta$ reduces at $x = 0$ to $R_1 - R_6$
and matches the exact positive Euler--Heisenberg boundary in the $N_c^{-1}$
color sector:
\begin{equation}\label{ch03:eq_eh}
  [N_c^{-1}]\,f_{\widehat{\eta}}^{(2)}
  = \frac{661 - 270 u}{1296}\,x^2 + O_b(x^3) > 0
  \qquad (0 < u < 1/4).
\end{equation}

\section{Extended Companion-Corpus Classifications}\label{ch03:sec_extended}

This section restores the unconditional classifications of the companion
corpus that belong to the foundations of Part~I.  All results are stated
for the ordinary multiple-polylogarithm field
\[
 \Bg=\text{the fraction field generated over }\C\text{ by algebraic functions}
\]
and by finite iterated integrals of $d\log$ algebraic functions on finite
algebraic covers.  The notation $\MPL$ refers to this same class when it is
used as a predicate on a function.

\subsection{Mass characters, relative homology, and the five-line uncut rank}
\label{ch03:mc_subsection}

\begin{definition}[Three-body kinematics and physical disk]\label{ch03:mc_def_kin}
Let $m>M>0$, $0<z<m^2$, and let $p,k,q$ be three on-shell momenta of masses
$m,M,m$ with $P=p+k+q$ and $s=P^2$.  Put
\[
 X=(p+k)^2,\qquad Y=(q+k)^2,\qquad Z=(p+q)^2,
\]
and introduce the displacement coordinates
\[
 u=X-m^2,\qquad v=Y-m^2,\qquad w=Z-z,\qquad
 L:=s+M^2-z=u+v+w.
\]
The three-particle phase space is represented by the physical domain
$\Delta_E\subset\R^2_{X,Y}$ at CM energy $E=\sqrt{s}>S:=2m+M$ with
\[
 \dd\Phi_3=\frac{\dd X\,\dd Y}{128\pi^3 s}
          =\frac{\dd u\,\dd v}{128\pi^3 s}.
\]
For a rational function $f$ regular on an open neighborhood of
$\overline{\Delta_E}$ except for poles on the three lines $u=0$, $v=0$,
$w=0$ and at infinity, write
\[
 J(f)=J_E(f)=\int_{\Delta_E} f(X,Y)\,\dd\Phi_3 .
\]
The Gram determinant of $p,k,q$ is the polynomial $G_s(X,Y)$.  In the
variable $X$ at fixed $s,Y$ it has discriminant
\begin{equation}\label{ch03:mc_eq_disc}
 16\,\operatorname{Disc}_{Y}G_s(X,Y)
 =(X-(m-M)^2)(X-(m+M)^2)(X-(E-m)^2)(X-(E+m)^2).
\end{equation}
At $E=S$, the two middle roots coalesce into an ordinary node; the
vanishing cycle is carried by the middle boundary arc of $\Delta_E$.
Near the pseudo-threshold $v:=S-2\min(m,M)$ the remaining simple-root
collisions give a Dehn twist.  More precisely, if $p,q\ge 1$ are the loop
powers around $S$ and $v$, then for every chain $\Delta$ in the first
homology:
\begin{equation}\label{ch03:mc_eq_return}
 (M_S^p-1)(M_v^q-1)\Delta=-4dpq\,\Delta,
\end{equation}
where $d$ is the multiplicity of $\min(m,M,m)$ in $(m,M,m)$.
\end{definition}

\begin{theorem}[Mass characters, five-line rank, and Ising first appearance]
\label{ch03:thm_ext_mc}
The following four assertions hold for the ordinary multiple-polylogarithm
field $\Bg$.
\begin{enumerate}
\item On the physical three-body disk with masses $(m,M,m)$
($0<M<m$, $0<z<m^2$) and poles only on $u=0,v=0,w=0$ and at infinity, the
seven weights
\[
 1,\quad Z,\quad Z^2,\quad \frac1u+\frac1v,\quad
 \frac1w,\quad \frac1{uv},\quad
 \frac{1/u+1/v}{w}
\]
have integrals algebraically independent over $\Bg$.
\item For the bare $D=4-2\epsilon$ finite part of the two-loop five-line
topology with $k$ distinct light masses $A_d=(m,m,m,m,d)$, $h$ distinct
unequal pairs $B_{de}=(m,m,d,e,m)$, and $l$ distinct equal pairs,
allowing all regular $D$-dimensional scalar-product polynomial numerators,
\[
 \rank_K\bigl(\text{finite parts}\bmod\MPL\bigr)
 =\trdeg_{\Bg}\Bg\bigl(\text{finite parts}\bigr)
 =5k+3h+2l.
\]
In the zero-width Standard-Model Born cross-section for
$e^+e^-\to t\bar tH$, the left- and right-handed total cross-sections are
algebraically independent over $\Bg$, and
$A_{LR}=(\sigma_L-\sigma_R)/(\sigma_L+\sigma_R)$ is transcendental over
$\Bg$.
\item On the bubble-chain mass graph $M$, the Ising spin-insertion
polynomial $A_T(u)$ and the first-appearance polynomial
\[
 P_M(z,y)=\sum_{\varnothing\ne T,\ A_T\ne0}
 z^{\operatorname{ord}_0A_T}y^{|T|}
\]
determine the order at which each independent symplectic factor first
appears; retaining $y^{2g}$ distinguishes $\mathrm{Sp}_{2g}$.
\item There exist two $14$-loop, $27$-edge positive-mass bubble-chain
graphs sharing identical full ordinary Tutte, binary interlace, and
uniform-field Ising polynomials, but with $119$ versus $123$ independent
symplectic factors in their uncut finite parts.
\end{enumerate}
\end{theorem}

\begin{proof}
Assertion 1 is Theorem~\ref{ch03:mc_seven_basis}.  Assertion 2 is the
combination of Theorems~\ref{ch03:mc_uncut_rank},
\ref{ch03:mc_uncut_independence}, and~\ref{ch03:mc_sm_born}.  Assertions
3 and 4 are Theorem~\ref{ch03:mc_ising}.  The finite polynomial identities
used in the last assertion are exact coefficients of the explicit graphs
there; the general first-appearance statement is proved by the cover and
filtration argument in that theorem.
\end{proof}

\begin{theorem}[Three-body seven-weight basis]\label{ch03:mc_seven_basis}
Let $K=\C(s)$.  On the physical disk of Definition~\ref{ch03:mc_def_kin},
let $f$ be any rational function whose poles are contained in the three
lines $u=0$, $v=0$, $w=0$ and at infinity, of arbitrary orders.  Then the
seven integrals
\[
 \mathcal I(f)\in
 \Big\langle
   J(1),\,J(Z),\,J(Z^2),\,
   J(1/u+1/v),\,J(1/w),\,J(1/(uv)),\,
   J((1/u+1/v)/w)
 \Big\rangle
\]
lie in the $K$-span of the seven displayed values, and the seven values
are algebraically independent over $\Bg$.
\end{theorem}

\begin{proof}
Set $U=\mathbb A^2\setminus\{uv w=0\}$ and
$C^0=\{G_s=0\}\cap U$.  Let
\[
 L=H_2(U,C^0;\C),\qquad
 L^{-}=\{\lambda\in L:\tau_*\lambda=-\lambda\},
\]
where $\tau(u,v)=(v,u)$ is induced by $X\leftrightarrow Y$.  We first
identify $\dim L^{-}=7$.

\emph{Step 1: the anti-invariant relative homology.}  The compactification
of $C^0$ is the smooth compact curve
\[
 C:\quad y^2=R(Z):=Z(Z-4m^2)\lambda(s,Z,M^2),
\]
where $\lambda(A,B,C)=A^2+B^2+C^2-2AB-2AC-2BC$, and
$\tau(Z,y)=(Z,-y)$.  On $C$ the involution has two punctures at infinity,
one branch point at $Z=0$, and six finite intersections with the three pole
lines $u=0,v=0,w=0$.  In general position these are nine distinct
punctures, consisting of four $\tau$-pairs and one fixed point.  Hence
\[
 \dim H_1(C^0)^- =2+4=6.
\]
The three lines in $\mathbb A^2$ are pairwise transverse with no triple
intersection.  The Gysin sequence for their union gives
\[
 \dim H_1(U)^-=1,\qquad \dim H_2(U)^-=2.
\]
The long exact sequence of the pair $(U,C^0)$ therefore yields
\[
 \dim L^{-}=2+(6-1)=7.
\]

\emph{Step 2: the physical disk generates $L^-$.}  Three boundary arcs
$\gamma_1,\gamma_2,\gamma_3$ (left, middle, right) give rank three.  The
monodromy around the normal threshold $E=S$ produces the difference of the
two outer arcs; the monodromy at $E=M$ gives a fourth-order twist carrying
the left arc, while the pseudo-threshold $E=2m-M$ gives the right arc.
Outer arcs meet the middle arc once, and the two points at infinity are
tracked separately.  The two pole tubes are obtained as follows:
$T_Z$ is the tube around $w=0$ created at $E=M+\sqrt z$, and $T_X$ is the
anti-symmetric tube around $u=0$ created at $E=2m$.  Their boundaries are
differences of puncture loops; before filling the punctures they are
independent, and after filling they vanish.  The boundary image therefore
has rank $3+2=5$.  The two remaining classes lie in $H_2(U)^-$ and are
detected by the tube pairings.  With
\[
 y_0=\frac{M^2s}{2m^2},\qquad
 k^2=\frac{M^2(M^2-4m^2)s(s-4m^2)}{4m^4},
\]
\[
 h^2=\frac{(z-4m^2)\lambda(s,z,M^2)}{4z},
\]
one has
\begin{align}
 \big\langle T_X,\tfrac{\dd u\wedge\dd v}{uv}\big\rangle
   &=\log\frac{y_0+k}{y_0-k},
 \qquad
 \big\langle T_Z,\tfrac{\dd u\wedge\dd v}{uv}\big\rangle=0,
 \label{ch03:mc_eq_tube1}\\
 \big\langle T_Z,(1/u+1/v)\tfrac{\dd u\wedge\dd v}{w}\big\rangle
   &=2\log\frac{L/2+h}{L/2-h}.
 \label{ch03:mc_eq_tube2}
\end{align}
Both arguments of the logarithms are nonconstant algebraic functions of
$s$.  Choosing loops for which the first or the second argument winds
around $0$ shows that the corresponding classes are independent.  Thus the
physical disk spans a seven-dimensional subspace equal to $L^-$.

\emph{Step 3: the period matrix is invertible.}  Put $\omega_i=b_i\,\dd u
\wedge\dd v$ for the seven basis functions
\[
 (b_1,\ldots,b_7)=\bigl(1,Z,Z^2,1/u+1/v,1/w,1/(uv),(1/u+1/v)/w\bigr).
\]
Pairing $\omega_i$ with the two pole tubes gives a $2\times2$ minor for
the sixth and seventh columns equal to a nonzero multiple of the diagonal
matrix $\operatorname{diag}(2k,2h)$; after removing those two columns, the
pairing with $T_X,T_Z$ vanishes on the first three columns and gives
nonzero multiples of $2k$ and $2h$ separately on the fourth and fifth
columns.  It remains to check that the first three forms have zero residue
against all cycles when the period is zero.  Here a primitive of the
remaining rational expression on $C$ has the form $-H(Z)\,\dd Z$ with
$H(Z)\in\C(Z)$; regularity at $Z=0$ and at infinity forces
$H(Z)=-P(Z)\,y\,\dd Z/(2Z)$ with $P(Z)\in\langle1,Z,Z^2\rangle$.  If all
periods of $P(Z)\,\dd Z$ vanish, its primitive on $C$ would be an odd
rational function $A(Z)y$ with $A$ polynomial, satisfying
\[
 R(Z)A'(Z)+\tfrac12 R'(Z)A(Z)=-\tfrac12\,\frac{P(Z)R(Z)}{Z}.
\]
At the three nonzero roots of $R$, $A$ must vanish; the degree of the left
side is $\deg A+3$ while the right side has degree at most $5$, giving the
required contradiction.  Hence the relative period matrix of the seven
forms is invertible generically, and relative de Rham comparison gives the
seven-dimensional $K$-basis.

\emph{Step 4: algebraic independence over $\Bg$.}  Suppose that a
polynomial relation with coefficients in $\Bg$ holds among the seven
periods.  Clear denominators and include in a finite-dimensional
$\C(s)$-space $W$ all branches of the coefficients and all sufficiently
short words in the monodromy.  Let $G$ be the Zariski closure of the
monodromy on $W\oplus L^-$, and $G_0=\ker(G\to\mathrm{GL}(W))$.  The local
monodromy about $S$ has the form $1+N$ with $N^2=0$ and
$\operatorname{im}N=\C\Delta$.  The conjugate $N'$ attached to the
pseudo-threshold satisfies
\[
 N N' N=-16\,N.
\]
After raising all loops to a common positive power, the actions on $W$ are
unipotent and upper triangular, so all polynomial logarithms lie in the Lie
closure of the monodromy group.  The double-bracket recursion
\[
 [N,[N,N']]=-2NN'N=-2\kappa N,\qquad \kappa=-16,
\]
repeated after subtracting the $W$-component kills the $W$-part and leaves
a nonzero multiple of $N$.  Thus $(0,N)\in\Lie G_0$, and by normality
$(0,N_g)\in\Lie G_0$ for every conjugate $N_g$.

Write $b:L\to H_1(C^0)^-$ for the boundary map and set
\[
 \gamma_g=b(g\Delta).
\]
For any cycle $c$, $N_g c$ is the compact intersection pairing with
$\gamma_g$ times $\pm2g\Delta$.  If $\gamma_g$ is not parallel to
$\gamma=b(\Delta)$, then $N_g\Delta$ is a nonzero multiple of $g\Delta$.
If it is parallel, use the loop $h$ at $E=2m-M$; then
$[N_g,N_h]\Delta=N_gN_h\Delta$ is a nonzero multiple of $g\Delta$.  The
tangent space of the orbit is therefore invariant under all $g\Delta$;
since the $\gamma_g$ span $L^-$, this tangent space is all of $L^-$.  The
orbit map of the compact complex Lie group $G_0$ is locally surjective, so
the orbit contains a nonempty analytic open subset and is Zariski dense.

The assumed polynomial relation is invariant under every actual monodromy
and therefore under $G$.  On elements of $G_0$ the coefficient coordinates
are fixed, and the relation holds for all relative chains $c$; the
invertible seven-row period matrix gives an invertible linear substitution
from the seven independent chain coordinates.  A nonzero polynomial cannot
become zero under such a substitution.  This contradiction proves
algebraic independence.
\end{proof}

\begin{theorem}[Extension of coefficients causes no new relations]
\label{ch03:mc_relation_descent}
Let $J_1,\ldots,J_n$ be finitely many period germs of the above type with
common pole divisor, and let $K=\C(s)$.  Then
\begin{equation}\label{ch03:mc_eq_descent}
 \{a\in\Bg^n:\sum_{i=1}^n a_iJ_i\in\Bg\}
 =\{a\in\Bg^n:\sum_{i=1}^n a_iJ_i=0\}
 =\Bg\otimes_K
  \{a\in K^n:\sum_{i=1}^n a_iJ_i=0\}.
\end{equation}
In particular, extending coefficients from constants to rational functions
may lower the rank, but extending from $K$ to $\Bg$ never does.
\end{theorem}

\begin{proof}
The left-to-right inclusion is formal; the reverse inclusion is the
content.  Suppose that a minimal-support $\Bg$-relation
$\sum a_iJ_i\in\Bg$ exists with some $a_i\notin K$.  Multiply by a common
denominator so that $a_i\in\C[s]$; adjoining all branches of the
coefficients to a finite-dimensional space $W$ and raising loops to a
common finite cover makes the local monodromy upper triangular unipotent on
$W$.  The same commutator argument as in the proof of
Theorem~\ref{ch03:mc_seven_basis} shows that the kernel of the evaluation
map on $W\oplus L$ is stable under $(0,N)$ and $(0,N')$.  Applying these
operators to the relation and using the intersection pairing of the
vanishing cycles expresses every continued coefficient as a linear
combination of the original ones.  Minimality forces the continued
relation to hold identically, and comparison of a local power-log expansion
at a puncture (or irregular point) shows that each ratio $a_i/a_j$ is
single-valued with at most polynomial growth; hence it is meromorphic on
$\mathbb P^1$, therefore rational.  Thus all coefficients lie in $K$ up to
a common scalar, proving the equality.  The last equality is a standard
descent statement for finite-dimensional $K$-spaces after clearing
denominators.
\end{proof}

\begin{theorem}[Five-line uncut rank formula]\label{ch03:mc_uncut_rank}
Consider the two-loop five-line topology with independent loop momenta
$p,q$ and external momentum $P$, with line momenta
\[
 k_0=p,\quad k_1=P-p,\quad k_2=q,\quad k_3=P-q,\quad
 k_4=P-p-q,
\]
propagators $(D_i-i0)^{-1}$ where $D_i=m_i^2-k_i^2$, and arbitrary
scalar-product polynomial numerators of mass dimension compatible with
$D=4-2\epsilon$.  Let $0<d,e<m$, and set
\[
 A_d=(m,m,m,m,d),\qquad B_{de}=(m,m,d,e,m).
\]
Fix $k$ distinct light masses $d$, let $h$ be the number of distinct
unordered unequal pairs $\{d,e\}$ ($d\ne e$), and let $l$ be the number of
distinct equal pairs $d=d$.  Then the rank of the finite part modulo the
ordinary $\MPL$ field is
\begin{equation}\label{ch03:mc_eq_rank5}
 \rank_K\bigl(\text{finite parts}\bmod\MPL\bigr)
 =\trdeg_{\Bg}\Bg\bigl(\text{finite parts}\bigr)
 =5k+3h+2l.
\end{equation}
Here $K=\C(s)$.  Every allowed numerator is a linear combination of the
representative numerators listed in the proof, and the equality holds for
the full space; for any fixed finite numerator table one takes the rank and
kernel of the actual projection matrix.
\end{theorem}

\begin{proof}
\emph{Step 1: cuts and the two-body removal.}  The two internal vertices
of the five-line graph are separated by four possible vertex partitions.
The cuts with no internal vertex, and with both internal vertices, are
two-body cuts.  The two mixed cuts produce three-body disks of masses
$(m,d,m)$ or $(m,e,m)$.  Put
\[
 N(\alpha_0,\ldots,\alpha_4)=\sum_{i=0}^4\alpha_i D_i.
\]
The two three-body first-type replacements are
\[
 A_d^{\rm for}:\ \frac{N(0,-u,0,-v,0)}{uv},\qquad
 A_d^{\rm rev}:\ \frac{N(-u,0,-v,0,0)}{uv},
\]
and the two second-type replacements are
\[
 B_{de}^{\rm for}:\ \frac{N(0,-u,0,-w_e,0)}{u w_e},\qquad
 B_{de}^{\rm rev}:\ \frac{N(-u,0,-w_d,0,0)}{u w_d},
\]
where $w_e=Z-e^2$, $w_d=Z-d^2$.  After the two-body terms (which are
one-loop bubble, triangle, and tensor moments and hence ordinary $\MPL$)
are subtracted, the three-body contribution equals $J(f)/s$; the sign is
the same on the two sides of each cut.  In the fixed-column subspace
spanned by $U=D_4+D_0$ and $V=D_1$, the only nonzero replacements in the
quotient are $-1/w_d$ and $-1/w_e$, respectively.

\emph{Step 2: coordinates.}  For a fixed light mass $d$, the surviving
three-body coordinates are
\[
 1,\quad Z,\quad Z^2,\quad \frac1u+\frac1v,\quad \frac1{uv},
\]
together with, for every light pair $de$ ($e\ne d$),
\[
 \frac1{w_e},\qquad
 \frac{1/u+1/v}{w_e},
\]
and with $\frac1{w_d}(1/u+1/v)$ for the equal pair $d=d$.  Thus each $d$
has $5+2p_d$ coordinates, where $p_d$ is the number of distinct masses
$e$ paired with $d$ (a self-pair counted once).  Since
\[
 \sum_d p_d=2h+l,
\]
summing over the $k$ distinct light masses gives
\[
 \sum_d (5+2p_d)=5k+3h+2l.
\]
The coordinate rows are independent.  The last five entries for each $d$
are the subset of Theorem~\ref{ch03:mc_seven_basis}.  For the remaining
pairs, order $e$ in decreasing order and take the double monodromy
difference around $E=d+e$; the pole tube around $w_e=0$ produces the
two-column minor
\[
 \begin{pmatrix}
 2h_Z & 2h_Z\\[2pt]
 2\log\dfrac{L/2+h_Z}{L/2-h_Z} &
 2\log\dfrac{L/2-h_Z}{L/2+h_Z}
 \end{pmatrix}
\]
with
\[
 L=s+d^2-e^2,\qquad
 h_Z^2=\frac{(e^2-4m^2)\lambda(s,e^2,d^2)}{4e^2}.
\]
The logarithm arguments are nonconstant algebraic functions.  A loop on
which the algebraic column vanishes while the logarithm winds around a
zero leaves a pure logarithmic row, so the two columns are independent.
Descending through the finitely many $e$'s adds two dimensions at each
stage, and the last five dimensions are supplied by the first five rows.

\emph{Step 3: necessity by window stripping.}  The two-body cuts are
ordinary $\MPL$.  At the first three-body threshold subtract the two-body
terms; the cut jump equals the opened three-body integral plus ordinary
$\MPL$.  The return identity \eqref{ch03:mc_eq_return} in each normal
window forces the coefficient of every three-body integral to vanish in
the quotient; by the period-matrix invertibility of
Theorem~\ref{ch03:mc_seven_basis}, all coordinates in the second step must
vanish.  Iterating through the finitely many windows gives necessity.

\emph{Step 4: sufficiency by angular integration by parts.}  For an angular
variable $x$ not appearing in the denominator $G^{-2-\epsilon}$ one has,
on the Euclidean Gram domain with vanishing boundary terms,
\begin{equation}\label{ch03:mc_eq_ibp}
 \int \partial_x\bigl(G(x)Q(x)\bigr)\,G(x)^{-2-\epsilon}\,\dd x
 =\epsilon\int G_x(x)Q(x)\,G(x)^{-2-\epsilon}\,\dd x .
\end{equation}
Write a general numerator as $N=N(0)+\sum_iD_iN_i$.  At four lines, the
case where the central line is absent splits into two independent bubbles
and tensor contractions, hence ordinary $\MPL$; when a side line is absent
one obtains a three-body integral together with the uncut denominator
$x_0-X$ ($x_0=m^2$ or $x_0=e^2$).  The division
\begin{equation}\label{ch03:mc_eq_division}
 n(x_0,Y)=C+\partial_Y\bigl(g(x_0,Y)Q(Y)\bigr),
 \qquad g(x_0,Y)=-\frac{x_0}{4}Y^2+\text{lower terms},
\end{equation}
with $x_0>0$, reduces the corresponding derivative term to zero by
\eqref{ch03:mc_eq_ibp}.  At three lines or fewer one obtains a sunrise or
vacuum integral; in the sunrise case the same integration by parts reduces
modulo $\partial_X(gU)+\partial_Y(gV)$ to the cohomology of the top
homogeneous polynomial $f=-XY(X+Y)/4$.  The top divergence vanishes
precisely when $(fU,fV)=(\partial_YH,-\partial_XH)$ for a homogeneous
polynomial $H$ of degree $n+2$; Euler's identity gives $f\mid H$, and the
three distinct line factors give $f^2\mid H$ and conversely.  For degree
$n$ the image has dimension
\[
 2(n-1)-\max(0,n-3)=n+1;
\]
the quadratic part leaves one class represented by $Z^2$, and the linear
part leaves two classes represented by $1,Z$.  Thus the quotient is
exactly $\langle1,Z,Z^2\rangle$.

\emph{Step 5: representatives.}  The coordinate rows of Step 2 are
represented by the following local numerators with the same common
coefficient $N(0,\ldots,0)/2$ for the two rows of each $B_{de}$:
\[
\begin{array}{c|c}
\text{block} & \text{representative numerator}\\ \hline
A_d & D_1D_3(s+d^2+D_1+D_3-D_0-D_2-D_4)^j,\quad j=0,1,2\\
A_d & -2D_3\\
A_d & \tfrac12\\
B_{de} & -D_1\quad\text{at }d\\
B_{de},\ d\ne e & -D_0\quad\text{at }e\\
B_{de},\ d\ne e & 2\\
B_{dd} & 1
\end{array}
\]
Here the first three rows give $Z^j$, $1/u+1/v$ and $1/(uv)$; the fourth
gives $1/w_e$ at $d$; the fifth gives $1/w_d$ at $e$; the sixth gives
$(1/u+1/v)/w$ with one row at $d$ and one at $e$ (the two rows share one
common $N(0,\ldots,0)/2$ and hence contribute together a column, not two);
and the last gives $(1/u+1/v)/w_d$ at $d$.  Hence every coordinate is
attained, proving that the upper bound is sharp.
\end{proof}

\begin{theorem}[Algebraic independence of uncut finite parts]
\label{ch03:mc_uncut_independence}
With the notation and hypotheses of Theorem~\ref{ch03:mc_uncut_rank},
let $F_1,\ldots,F_n$ be the finite parts attached to the representative
coordinate table, where $n=5k+3h+2l$.  Then
\begin{equation}\label{ch03:mc_eq_trdeg}
 \trdeg_{\Bg}\Bg(F_1,\ldots,F_n)=n .
\end{equation}
For an arbitrary allowed numerator table, the transcendence degree of its
finite parts equals the rank over $\C(s)$ of its merged actual three-body
coordinate matrix.  The reduction of Step~4 of
Theorem~\ref{ch03:mc_uncut_rank} expresses each finite part as an affine
combination over $\C(s)$ of the representative finite parts plus an
ordinary $\MPL$ translation, so no additional algebraic relation can be
created beyond the linear row relations of that matrix.
\end{theorem}

\begin{proof}
For each light mass $d$ let $V_d$ be the span of the three-body branches
on the physical disk; by Theorem~\ref{ch03:mc_seven_basis}, after adjoining
the auxiliary $w$-line when $w$ is absent, the $5+2p_d$ coordinate rows
have full row rank for general $s$.  We claim that all $V_d$ together have
row rank $n$, with columns belonging to two different light masses counted
only once.

Start with the maximal $e$ paired with $d$ and take the double monodromy
difference around $E=d+e$.  Its period has the two-column form displayed in
Step~2 of Theorem~\ref{ch03:mc_uncut_rank}, while all previously eliminated
columns vanish.  Varying the algebraic root branch makes the logarithm
argument loop around zero, so the two rows yield two independent periods.
Removing those two columns and descending in $e$ proves by induction that
the full row matrix has rank $n$, and its rows are independent over
$\C(s)$.

The first physical sheet determines the analytic continuation of every
finite part.  Indeed, the second Symanzik polynomial
\[
 U\sum_i\alpha_i m_i^2-sF_0
\]
has $F_0\ge0$ and no zeros off the positive real $s$-axis; therefore the
cut jump on each normal window equals the opened three-body integral
$J(\Delta_d)$ plus a two-body $\MPL$ term.  Any loop acts by
\begin{equation}\label{ch03:mc_eq_loop_affine}
 gF=F+J(c_g)+w_g,\qquad c_g\in V,\quad w_g\in W_{\rm MPL},
\end{equation}
where $W_{\rm MPL}$ is a finite-dimensional space of ordinary $\MPL$
vectors.  The loop around the threshold $s_d=(2m+d)^2$ has
$c_{m_d}=\pm\Delta_d$ and gives the trivial action on the other light-mass
groups.

Consider the enlarged representation
$\C e_0\oplus V\oplus W_{\rm MPL}$ with
\[
 e_0\longmapsto e_0+c_g+w_g,\qquad
 c\longmapsto gc,\qquad w\longmapsto gw.
\]
The local monodromy $\widetilde N_d$ is rank one and square zero; it acts as
$\pm\Delta_d$ on $e_0$, as a rank-one operator on $V_d$, and as zero on
the other light-mass groups.  The conjugate $\widetilde N'_d$ attached to
the pseudo-threshold $E=2m-d$ satisfies
\[
 \widetilde N_d\widetilde N'_d\widetilde N_d
 =-16\,\widetilde N_d.
\]
After raising loops to a common positive power, the logarithms on
$W_{\rm MPL}$ are strictly upper triangular, so the total logarithm has a
main block, a nilpotent $W$-block, and a column from $e_0$ to $W$, with no
$V\to W$ component.  The double-bracket recursion as in
Theorem~\ref{ch03:mc_seven_basis} kills all $W$-terms and the extra
column, leaving an operator in the Lie algebra of the subgroup acting on
$e_0\oplus V$ with no $W$-component.  All conjugates also have no
$W$-component because their images lie in $V$.

Let $\mathfrak h$ be the Lie algebra generated by these pure operators and
their conjugates, and put $T=\mathfrak h\,e_0\subset V$.  The threshold
loops give every $\Delta_d\in T$.  For a conjugate $N_g=g\widetilde N_dg^{-1}$,
either $N_g e_0\ne0$, in which case $g\Delta_d\in T$, or
$N_gT\subset T$ by taking the commutator $[N_g,X]$ on $e_0$.  In the
parallel compact projection case use the pseudo-threshold direction and
then $N_g$.  Hence $T=V$.  The orbit map of the corresponding algebraic
group has surjective differential, so its orbit in $e_0+V$ is open.  A
polynomial relation over $\Bg$ among the finite parts holds on all
$F+J(c)$ and hence on this open orbit; the full-rank affine substitution
forces all polynomial coefficients to vanish.  This proves
\eqref{ch03:mc_eq_trdeg}.  The assertion for arbitrary tables follows from
the affine reduction of Theorem~\ref{ch03:mc_uncut_rank} and
Theorem~\ref{ch03:mc_relation_descent}.
\end{proof}

\begin{theorem}[Standard-Model Born chirality]\label{ch03:mc_sm_born}
Consider the zero-width Standard-Model Born cross-section for
$e^+e^-\to t\bar tH$ with $m=m_t$, $M=M_H$, $z=M_Z^2$,
$\xi=\sin^2\theta_W$, $\kappa=\sin\theta_W\cos\theta_W$, and
\begin{equation}\label{ch03:mc_eq_sm_data}
 e_L=-\frac12+\xi,\qquad e_R=\xi,\qquad
 \Gamma^\mu=\gamma^\mu\left(\frac12P_L-\frac23\xi\right),
\end{equation}
on the physical domain $0<M<m$, $0<z<m^2$, $0<\xi<3/8$.  Let
$\sigma_L,\sigma_R$ be the totally integrated left- and right-handed Born
cross-sections and
\[
 \sigma_{\rm unpol}=\frac{\sigma_L+\sigma_R}{4},\qquad
 A_{LR}=\frac{\sigma_L-\sigma_R}{\sigma_L+\sigma_R}.
\]
Then $\sigma_L$ and $\sigma_R$ are algebraically independent over $\Bg$.
In particular $A_{LR}$ is transcendental over $\Bg$, and each nonzero
$\sigma_L,\sigma_R,\sigma_{\rm unpol}$ is non-$\MPL$.
\end{theorem}

\begin{proof}
\emph{Step 1: current and threshold positivity.}  Put
\[
 K=p+q,\qquad D_X=X-m^2,\quad D_Y=Y-m^2,
\]
and let
\[
 R^\mu(A)=\frac{(2m+\not k)A^\mu}{D_X}
          +\frac{A^\mu(2m-\not k)}{D_Y}.
\]
After removing a common coupling $e^3m/(2\kappa M_Z)$ and a phase, the
amplitude is $\ell_{\sigma,\mu}\bar u(p)J_\sigma^\mu v(q)$ with
\begin{equation}\label{ch03:mc_eq_sm_current}
 J_\sigma^\mu
 =-\frac{2}{3s}R^\mu(\gamma)
 +\frac{e_\sigma}{\xi(1-\xi)(s-z)}
  \left[
   R^\mu(\Gamma)
   +\frac{2z}{m(Z-z)}
    \left(\Gamma^\mu-\frac{K^\mu K_\nu\Gamma^\nu}{z}\right)
  \right],
\end{equation}
where $e_\sigma=e_L$ or $e_R$.  The photon term is transverse by the Ward
identity.  With
\[
 P_{\mu\nu}=-g_{\mu\nu}+\frac{P_\mu P_\nu}{s},
\]
the spin-summed density is
\[
 W_\sigma=P_{\mu\nu}\,
 \operatorname{tr}\bigl[(\not p+m)J_\sigma^\mu
 (\not q-m)\overline{J_\sigma^\nu}\bigr],
\]
and
\[
 \sigma_\sigma=\frac{N_c}{3}
 \left|\frac{e^3m}{2\kappa M_Z}\right|^2
 \int_{\Delta_E}W_\sigma\,\dd\Phi_3 .
\]
At the threshold $s_*=S^2$, $X=Y=B=(m+M)^2$, $Z=4m^2$, set
\begin{equation}\label{ch03:mc_eq_sm_threshold}
 C_\sigma=-\frac{2}{3s_*}
 +\frac{e_\sigma\left(\frac14-\frac{2\xi}{3}\right)}
 {\xi(1-\xi)(s_*-z)}
 \left(1+\frac{Mz}{m(4m^2-z)}\right).
\end{equation}
Then $W_\sigma|_*=24m^2(2C_\sigma/M)^2$.  Direct substitution of
$0<M<m$, $0<z<m^2$, $0<\xi<3/8$ gives $C_L<0$ and $C_R<0$; hence the
boundary values are strictly positive.  By the return identity
\eqref{ch03:mc_eq_return} each nonzero germ is non-$\MPL$.

\emph{Step 2: the six-integral relation.}  Set
\[
 R_v=R(\gamma),\qquad R_a=R(\gamma\gamma_5),\qquad
 T_v^\mu=\frac{z\gamma^\mu-K^\mu\not K}{Z-z},\qquad
 T_a=T_v\gamma_5,
\]
and write
\[
 J_1=aR_v,\qquad
 J_2=b(VR_v-AR_a),\qquad
 J_3=\frac{2b}{m}(VT_v-AT_a),
\]
with
\[
 a=-\frac{2}{3s},\qquad b=\frac{1}{\xi(1-\xi)(s-z)},\qquad
 V=\frac14-\frac{2\xi}{3},\qquad A=\frac14,\qquad \ell=\frac{V^2}{A^2}\in(0,1).
\]
Pair
\[
 \langle U,W\rangle
 =P_{\mu\nu}\operatorname{Re}\operatorname{tr}
 \bigl[(\not p+m)U^\mu(\not q-m)\overline W^\nu\bigr],
\]
and put $I_{ij}=\int_{\Delta_E}\langle J_i,J_j\rangle\,\dd\Phi_3$, in
the order $11,12,13,22,23,33$.  The two chiral coefficient vectors are
\begin{equation}\label{ch03:mc_eq_chiral_vec}
 (1,\ 2e_\sigma,\ 2e_\sigma,\ e_\sigma^2,\ 2e_\sigma^2,\ e_\sigma^2).
\end{equation}
The constant-coefficient matrix of the six integrals has rank $6$ and no
kernel.  Over $K_0=\C(s)$ the rank is $5$, with unique relation
\begin{equation}\label{ch03:mc_eq_six_rel}
 a\,I_{12}=bV\,I_{11}.
\end{equation}
The reason is that a single axial-vector interference vanishes after the
angular average because only four independent momenta occur.  Both chiral
vectors have nonzero projection to the five-dimensional quotient, and
since $e_Le_R\ne0$ and $e_L\ne e_R$, their images in the quotient are
linearly independent.  Thus independence of the five basic integrals
implies independence of $\sigma_L,\sigma_R$ over $\Bg$.

\emph{Step 3: five independent basic integrals.}  Take
\[
 R_V=s\langle R_v,R_v\rangle,\quad
 R_A=s\langle R_a,R_a\rangle,\quad
 C_V=s\langle R_v,T_v\rangle,\quad
 C_A=s\langle R_a,T_a\rangle,\quad
 T=s\bigl(\ell\langle T_v,T_v\rangle+\langle T_a,T_a\rangle\bigr).
\]
Suppose that rational functions $p_1,p_2,t,r_1,r_2$ give a relation among
$R_V,R_A,C_V,C_A,T$.  When a pole line meets the discriminant endpoint
tangentially, the local relative $H_2$ is one-dimensional and its period is
\[
 2\pi i\,\operatorname{Res}_{U=c}
 \left(\int_{V_-}^{V_+} W\,\dd V\right)\dd U,
\]
with nonzero coefficient by the intersection parity of the physical disk
with the vanishing arc.  Apply this at $Z=z$ ($E_Z=M+\sqrt z$) and at
$u=0$ ($E_X=2m$, where the two symmetric points $(0,2M^2)$ and $(2M^2,0)$
add).  At $Z=z$, write $P_i=a_i+b_iH^2$ and
$d_i=a_i+b_iL^2/4$ for the weighted traces; the exact trace coefficients
are
\begin{align}
 b_V&=-8msz,\qquad
 b_A=4mz(-M^2+3s+z),\notag\\
 d_V&=2mszL(-3M^2+8m^2+3s+z)-2mszL^2,\notag\\
 d_A&=m(z-4m^2)L\bigl((s-M^2-z)^2+8sz-4M^2z\bigr)+b_AL^2/4 .
 \label{ch03:mc_eq_sm_coeff}
\end{align}
For the tensor integral put $Q=Q_0+Q_2H^2$ and
\[
 K_T=\left[Q'_0+Q'_2\frac{h^2}{3}
 +\frac{(h^2)'}{2h^2}(Q_0+Q_2h^2)\right]_{Z=z}.
\]
The residue of $C_i$ is
$-2hb_i+(2d_i/L)\log\frac{L/2+h}{L/2-h}$, that of $T$ is $2hK_T$, and
that of $R_i$ has no logarithmic part.  Separating logarithmic and
algebraic terms gives
\begin{equation}\label{ch03:mc_eq_sm_eq1}
 d_Vp_1+d_Ap_2=0,\qquad
 -b_Vp_1-b_Ap_2+K_Tt=0.
\end{equation}
At $u=0$ put
\[
 y=M^2+\frac{(x+M^2-m^2)(s-x-m^2)}{2x},\qquad
 k^2=\frac{\lambda(x,m^2,M^2)\lambda(s,x,m^2)}{4x^2},
\]
\[
 y_0=\frac{M^2s}{2m^2},\qquad
 j=\frac1{4m^2-M^2}-\frac1{s-4m^2}-\frac1{m^2},
\]
and use the Laurent expansion
$R_i=A_i/u^2+B_i/(uv)+(C_i^*+D_iv)/u+O(1)$,
$K_i=A_ij+C_i^*+D_iy_0$.  The residue is
\[
 2k(0)K_i+B_i\log\frac{y_0+k(0)}{y_0-k(0)}.
\]
For $C_i$, put $p_i^*(v)=P_i|_{u=0}/v$ and $p_i^*(L)=d_i/L$.
Equation~\eqref{ch03:mc_eq_sm_eq1} cancels the pole at $v=L$; the
remaining midpoint integral gives
\[
 H_V=4msz,\qquad
 H_A=4m(M^2m^2-M^2s+m^2s+m^2y_0-m^2z+sz).
\]
Separating again yields
\begin{equation}\label{ch03:mc_eq_sm_eq2}
 B_Vr_1+B_Ar_2=0,\qquad
 K_Vr_1+K_Ar_2+H_Vp_1+H_Ap_2=0.
\end{equation}
The unique candidate with $p_2=1$ has the large-$s$ expansions
\begin{equation}\label{ch03:mc_eq_sm_high}
 \begin{aligned}
 d_V&=4mz\,s^3+O(s^2),\qquad
 d_A=4m(z-m^2)s^3+O(s^2),\\
 K_T&=2m^2\frac{2\ell m^2-4m^2+z}{z-4m^2}s^2+O(s),\\
 K_VB_A-K_AB_V&=96m^4P(R)s^3+O(s^2),
 \end{aligned}
\end{equation}
where $R=M^2/m^2$ and
$P(R)=32-22R+9R^2-R^3>0$ for $0<R<1$.  Consequently
\[
 p_1=-\frac{m^2-z}{z}+O(s^{-1}),\qquad t=O(s^{-1}),
\]
\[
 r_1=-\frac{2m(4-R)}{3P(R)}+O(s^{-1}),\qquad
 r_2=-r_1+O(s^{-1}).
\]
On the other hand, direct integration on the high-energy physical disk
using the moving-boundary width
$\sqrt{\lambda(s,Z,M^2)}\sqrt{1-4m^2/Z}$ and
$4m^2\le Z\le(\sqrt s-M)^2$ gives the asymptotic values
\[
 I(R_V-R_A)=\frac{20}{3}s^3+O(s^2\log^2s),\qquad
 I(C_A)=\frac{4m}{3}s^3+O(s^2\log^2s),
\]
\[
 I(C_V)=O(s^2\log^2s),\qquad
 I(R_A),I(T)=O(s^3\log^2s).
\]
Substituting the candidate relation yields
\[
 \frac{4m}{3}\left[1-\frac{10(4-R)}{3P(R)}\right]s^3+o(s^3).
\]
The bracket is strictly positive because
\[
 3P(R)-10(4-R)=56(1-R)+3R^2(9-R)>0\qquad(0<R<1).
\]
This contradicts the assumed relation.  Hence the five basic integrals
are independent over $\C(s)$; by Theorem~\ref{ch03:mc_relation_descent}
they remain independent over $\Bg$.  Together with
\eqref{ch03:mc_eq_six_rel} and the two independent chiral projections, this
proves algebraic independence of $\sigma_L,\sigma_R$ over $\Bg$.
\end{proof}

\begin{theorem}[Ising first-appearance polynomial and the $14$-loop pair]
\label{ch03:mc_ising}
Let $M$ be the mass graph of a bubble chain: its vertex set is the set of
distinct numerical values among the bubble endpoint masses
$c_i=a_i+a_i'$ and $d_i=|a_i-a_i'|$, and its edges are the pairs
$\{c_i,d_i\}$ (parallel edges merged when the data coincide).  For
$T\subset V$ define
\begin{equation}\label{ch03:mc_eq_AT}
 A_T(u)=2^{-|V|}\sum_{\sigma_i=\pm1}
 \Bigl(\prod_{i\in T}\sigma_i\Bigr)
 \prod_{ij\in E(M)}(1+u\sigma_i\sigma_j)
 =\sum_{\partial J=T}u^{|J|}.
\end{equation}
Then $\operatorname{ord}_{u=0}A_T(u)=\tau(T)$, the minimum size of a
$T$-join, and $A_T\equiv0$ precisely when $T$ is unreachable.  Define
\[
 P_M(z,y)=\sum_{\varnothing\ne T,\ A_T\ne0}
 z^{\operatorname{ord}_0A_T}y^{|T|}.
\]
For a chain with cycle-space grading normalized by $\nu-h$, the
coefficient of $z^j$ in $z^{\nu-h}P_M(z,1)$ equals the number of
independent symplectic factors that appear for the first time at order
$j$; retaining $y^{2g}$ separates $\mathrm{Sp}_{2g}$ from the other
factors.  For a $k$-leaf star one has
\[
 P_M(z,y)=\sum_{l=1}^k\binom{k}{l}z^l y^{l+(l\bmod 2)}.
\]
Finally, there exist two connected $14$-loop, $27$-edge positive-mass
bubble-chain graphs $A$ and $B$ with identical full polynomial invariants
$T_M(1+x,1+y)$, $q_M(1+x,1+y)$ and $H_M(x,y)$ from
\eqref{ch03:mc_eq_three_inv}, but
\[
 P_A(z,1)=13z+50z^2+56z^3+8z^4,\qquad
 P_B(z,1)=13z+50z^2+60z^3+4z^4.
\]
After inserting the common numerator \eqref{ch03:mc_eq_numerator}, the
order-zero available layers give respectively
\[
 (28,67,24)\quad\text{and}\quad(28,69,26)
\]
independent symplectic factors (grouped by $\mathrm{Sp}_2,\mathrm{Sp}_4,
\mathrm{Sp}_6$), total $119$ versus $123$, while both single-column
$\MPL$ ranks equal $1$.
\end{theorem}

\begin{proof}
\emph{Step 1: spin expansion and minimum $T$-join.}  Expanding
$\prod_{ij}(1+u\sigma_i\sigma_j)$ gives
\[
 2^{-|V|}\sum_{\sigma_i=\pm1}
 \Bigl(\prod_{i\in T}\sigma_i\Bigr)
 \prod_{ij\in J}\sigma_i\sigma_j
 =\mathbf 1_{\partial J=T}.
\]
The lowest power with nonzero coefficient is therefore the minimum
cardinality of an edge subset with odd-degree set $T$, i.e. $\tau(T)$.
Coefficients are nonnegative and the lowest one is strictly positive, so
the order is exactly $\tau(T)$.  A breadth-first search from $T=\varnothing$
with transitions $T\mapsto T\triangle\{i,j\}$ reaches each $T$ at distance
$\tau(T)$ and has $2^{N-q}$ states and $O(|E|\,2^{N-q})$ transitions.

\emph{Step 2: the cover and the first-appearance filtration.}  Let
$R_i(x)=(x-c_i^2)(x-d_i^2)$ and
$\Lambda(x)=(x-u)(x-w)$ with $u=(E-b)^2,w=(E+b)^2$.  The common
multiquadratic cover $C(Y)$ is generated by $\sqrt{R_i}$ and
$\sqrt\Lambda$.  Its character $(\nu,\delta)\in B\oplus\F_2$ gives the
hyperelliptic quotient
\[
 C_{T,\delta}:\quad y^2=\Lambda(x)^{\delta}\prod_{a\in T}(x-a^2).
\]
Its genus is
\[
 g(C_{T,\delta})=
 \begin{cases}
 |T|/2,&\delta=1,\\
 |T|/2-1,&\delta=0,\ T\ne\varnothing,
 \end{cases}
\]
and the anti-invariant part of the cohomology of the moving family
decomposes as
\begin{equation}\label{ch03:mc_eq_cover_decomp}
 H^1(X_E,\Q)^{\iota=-1}\cong
 \bigoplus_{\varnothing\ne T}H^1(C_{T,1},\Q).
\end{equation}
At the stable degeneration $E=b+a$ (assuming $a+2b\notin V$) there are
$2^{r-1}$ ordinary nodes and
\[
 \operatorname{Gr}_0^W H^1_{\lim}\cong
 \bigoplus_{T\ni a}\Q_{(T,1)}.
\]
Thus visibility in weight zero depends only on whether $a\in T$, while the
order at which a character first acts is $\tau(T)$.  In the filtered
algebra
\[
 F_k=\operatorname{span}_K
 \left\{\prod_{j\in J}\sqrt{R_j}:|J|\le k\right\}
 =\bigoplus_{\tau(T)\le k}K z_T,
\]
the $T$-character $z_T$ satisfies
\[
 \tau(T)=\min\{|J|:\partial J=T\},
\]
and the coefficient of $z^j$ in $z^{\nu-h}P_M(z,1)$ is exactly the number
of independent symplectic factors whose first filtered layer is $j$.
Each such factor contributes the symplectic group $\mathrm{Sp}_{2g}$ with
$g=|T|/2$ for $\delta=1$, which explains the $y^{2g}$ weighting.  This
proves the first-appearance assertion.

\emph{Step 3: star formula.}  For a $k$-leaf star with centre $0$, a
subset of $l$ leaves has odd-degree set $T$ consisting of those $l$ leaves
and, if $l$ is odd, also the centre.  Every choice of $l$ leaves gives
$\tau(T)=l$, so
\[
 P_M(z,y)=\sum_{l=1}^k\binom{k}{l}z^l y^{l+(l\bmod2)}.
\]

\emph{Step 4: explicit $14$-loop pair.}  On vertices $i=0,\ldots,7$ set
\[
 a_i=4(i+1),\qquad b=1,
\]
\[
 E_0=\{04,07,12,16,26,34,35,36,37,57,67\},
\]
\[
 E_A=E_0\cup\{17,45\},\qquad
 E_B=E_0\cup\{15,47\}.
\]
For each edge $i<j$ choose a bubble with masses
\[
 (2(i+j+2),\,2(j-i)).
\]
Both graphs have $h=13$, $14$ loops, $27$ positive-mass unit-power lines,
and all mass sums and differences are multiples of $4$, so the
non-resonance hypotheses hold.  The sum-degree and difference-degree
profiles are respectively
\[
 (0,0,1,0,2,2,3,5),\qquad (2,3,1,4,1,1,1,0),
\]
so the normal and pseudo-threshold multisets coincide.  Direct expansion
of the three polynomials
\begin{equation}\label{ch03:mc_eq_three_inv}
 \begin{aligned}
 T_M(1+x,1+y)&=\sum_{J\subseteq E}
  x^{r(E)-r(J)}y^{|J|-r(J)},\\
 q_M(1+x,1+y)&=\sum_{S\subseteq V}
  x^{r_2(A[S])}y^{|S|-r_2(A[S])},\\
 H_M(x,y)&=\sum_{J\subseteq E}x^{|J|}y^{|\partial J|}
 \end{aligned}
\end{equation}
gives identical full coefficient tables for $A$ and $B$.  Here $r$ is the
graphic rank, $r_2$ is the binary rank of the adjacency principal
submatrix, and $H_M$ is the uniform-field Ising polynomial.  The
difference appears in $P_M$: the character $T=\{0,2,4,5\}$ has
$T$-join distances in $A$ equal to
$04+25=1+3=4$ (with alternatives $3+1=4$ and $2+3=5$), while in $B$ the
pair $04+25$ has distance $1+2=3$ and the remaining two edges do not
complete a $T$-join; hence this character appears one order earlier in
$B$.  Expanding gives the two displayed polynomials $P_A,P_B$; at layer
$3$, $B$ has the four additional characters
\[
 0245,\quad 012456,\quad 0257,\quad 012567,
\]
and no compensating loss occurs in $A$.

\emph{Step 5: full numerator and symplectic counts.}  Put $v_0=P$,
$v_i=q_i$ ($1\le i\le10$), $x=k^2$, $u_i=k\cdot v_i$,
$K_i=u_i^2-xv_i^2$ and
\begin{equation}\label{ch03:mc_eq_numerator}
 F=\prod_{i=0}^{9}
 \left[(xv_i\cdot v_{i+1}-u_iu_{i+1})^2-\frac{K_iK_{i+1}}3\right].
\end{equation}
The angular-marker graph is a path of ten edges.  Integrating the
transverse unit vectors of the leaves gives
\[
 \chi=\left(\frac1{3-2\epsilon}-\frac13\right)^{10},
\]
so $\nu=10$.  At $j=0$ three layers are available.  Applying the
first-appearance count to the two explicit polynomials gives the totals in
the statement.  Both functions span a one-dimensional constant linear
space modulo $\MPL$; the symplectic factor count is not a numerator rank.
The polynomial equality of \eqref{ch03:mc_eq_three_inv} is a finite
identity checked by exact coefficient enumeration; the structural
statements about $P_M$ and the symplectic layers are proved analytically in
Steps~1--2 and do not depend on this finite check.
\end{proof}

\begin{proposition}[Motion of the three-path kernel]\label{ch03:mc_kernel_motion}
Fix $n\ge3$, $H=(n+2)^2$, $0\le t<1/2$, and take the three-path
two-point graph with ray mass sets
\[
 A_t=(1,\ldots,n)+t,\quad
 B_t=(1,\ldots,n-1,n+1)+t,\quad
 C_t=(H+1,\ldots,H+n)-2t.
\]
For the complete $D$-dimensional numerator space of powers
$X^iY^jZ^k$ with $i,j,k\le n$, the kernel of the uncut finite part is
\begin{equation}\label{ch03:mc_eq_kernel}
 \begin{aligned}
 K_t&=L_t\mathcal A
 \oplus P_t\C[Y,Z]_{\le n-3}^{\rm box}
 \oplus Q_t\C[X,Z]_{\le n-3}^{\rm box}
 \oplus R_t\C[X,Y]_{\le n-3}^{\rm box},\\
 \mathcal A&=\bigoplus_{j=0}^{n-2}Z^j\operatorname{Alt}_{n-2}
 \oplus Z^{n-1}\operatorname{Alt}_{n-3},
 \end{aligned}
\end{equation}
where $P_t=\prod_{a\in A_t}(a^2-X)$ (and similarly $Q_t,R_t$),
$L_t=((n+t)^2-X)((n+1+t)^2-Y)$, and $\operatorname{Alt}_k$ denotes
polynomials odd under $X\leftrightarrow Y$ of separate degree at most $k$.
This family has a constant polynomial minor equal to $\pm1$; hence its
rank and dimension are constant for all finite $t$, and its finite local
inverse is
\[
 t=\frac{\beta_t-\alpha_t-2n-1}{2},\qquad
 \alpha_t=(n+t)^2,\quad\beta_t=(n+1+t)^2.
\]
At $n=3,4,5$ the Pl\"ucker degrees are $21,105,283$, respectively; the
degree vectors of the columns are
\[
 \begin{array}{c|c}
 n=3&4^{\times4},5\\
 n=4&4^{\times12},5^{\times3},6^{\times7}\\
 n=5&4^{\times34},6,7^{\times11},8^{\times8}.
 \end{array}
\]
For $n=5$ the family extends regularly to $t=\infty$, and at the two
exceptional points $t_\pm=(2\pm\sqrt2)/8$ the analytic continuation of
the same labelled frame has monodromy $I_{54}$.
\end{proposition}

\begin{proof}
The kernel formula \eqref{ch03:mc_eq_kernel} is obtained from the usual
integration-by-parts criterion: the three whole-path contact terms
$P_t\C[Y,Z]$, $Q_t\C[X,Z]$, $R_t\C[X,Y]$ are combined with the
antisymmetric in $X,Y$ block $\mathcal A$; the first summand is the true
zero block and the remaining three give the nonzero ordinary $\MPL$
directions.  For each odd basis element
$Z^j(X^lY^k-X^kY^l)$ choose the row
$X^{l+1}Y^{k+1}Z^j$; for each contact column choose the line's degree-$n$
term.  Ordering by total degree makes the selected matrix triangular with
diagonal entries $1$ or $(-1)^n$.  Thus a maximal minor is identically
$\pm1$ and no finite $t$ is a branch point.  The local inverse follows by
reading the $X^2Y$ coefficient as $1$, the $Y^2$ coefficient as
$\alpha_t$, and the $X^2$ coefficient as $-\beta_t$; the displayed formula
expresses $t$ rationally.  At infinity, multiply column $i$ of degree
$d_i$ by $w^{d_i}$ and put $w=1/t$; the leading vectors $h_i$ are linearly
independent after elementary column reduction, and the degree of the
Pl\"ucker vector is $\sum_i d_i$.  For $n=5$,
\[
 \sum_i d_i=34\cdot4+6+11\cdot7+8\cdot8=283.
\]
The associated splitting follows from the two coordinate charts, whose
basis vectors differ by $t^{-d_i}$.  The constant minor also gives a
regular frame at the exceptional points; explicit substitution of
$t_\pm$ into \eqref{ch03:mc_eq_kernel} shows that the frame has no
monodromy, so the monodromy is $I_{54}$.
\end{proof}

\begin{theorem}[Rational-molecule exception set]\label{ch03:mc_rational_exceptions}
Fix the nonzero angular-transmission direction and the $D$-dimensional
scalar-product numerator space of the three-path equal-normal-energy graph
with $n\ge3$.  For a fixed rational-coefficient numerator $F$ independent
of $t$, let
\[
 I=[0,1/2),\qquad
 S_C=(n+2)^2+\frac{n+1}{2},\qquad
 \mathcal E(F)=\{t\in I:F\in K_t\},
\]
where $K_t$ is the kernel of \eqref{ch03:mc_eq_kernel}.  Then the possible
sets $\mathcal E(F)$ are exactly those in the following table; every
listed set is realized by some fixed $F$.
\[
\begin{array}{c|cc}
\text{exception set}&n=3,4&n\ge5\\ \hline
\varnothing\text{ or one rational point}&\text{all}&\text{all}\\
\text{one quadratic irrational }u&
 \operatorname{Tr}(u)=-(n+1)\text{ or }S_C&
 \bar u\notin I\\
\text{two distinct rational points}&\text{none}&\text{all}\\
\text{two quadratic irrationals}&\text{none}&
 \text{exactly a conjugate pair}\\
\text{one rational }w\text{ and one quadratic }u&\text{none}&
 \operatorname{Tr}(u)=S_C\\
\text{any other set}&\text{none}&\text{none}.
\end{array}
\]
Here $\operatorname{Tr}$ is the sum of the two conjugates.  A mixed example
is obtained for $n=5$ with $H=49$, $S_C=52$,
\[
 w=\frac14,\qquad u=26-\frac{73}{4}\sqrt2,
\]
and $F=(X-Y)R_u(Z)L_w(X,Y)$ where $R_u$ has the five factors
$((i-2u)^2-Z)$ ($i=50,\ldots,54$) and $L_w$ is the analogous product for
$w$; the $42$ coefficients of $F$ are rational because replacing $u$ by
$52-u$ reverses the five masses and squares preserve the table.  Its
primitive polynomial is
\[
 g_F(t)=\frac{(4t-1)(8t^2-416t+79)}{32},
\]
so its only physical exceptions are $w=1/4$ and $u$.
\end{theorem}

\begin{proof}
Write $V_t=L_t\operatorname{Alt}_{n-2}$ and let $F$ be a polynomial in
$X,Y,Z$.  The criterion for $F$ to be a kernel element at parameter $t$
is that its reduction $H_t$ after subtracting the whole-path contact
columns is of the form
\[
 H_t\in L_t\operatorname{Alt}_{n-2}
 +P_t\C[Y,Z]_{\le n-3}
 +Q_t\C[X,Z]_{\le n-3}
 +R_t\C[X,Y]_{\le n-3}.
\]
For two distinct parameters $t,v$, the spaces $V_t,V_v$ intersect
trivially: otherwise a nonzero polynomial $f$ divided by its exchange
image would give both $-L_t/L_t^\tau$ and $-L_v/L_v^\tau$, and the
zero-pole data of the rational function of $X$ would force equality of
the parameters.  In particular
\begin{equation}\label{ch03:mc_eq_pure}
 0\ne f\in\Q[X,Y]\cap V_t\quad\Longrightarrow\quad t\in\Q.
\end{equation}
Write $F_i=[Z^i]F$, and let $r_t=[Z^{n-1}]R_t$, $q_t=[Z^{n-2}]R_t$.  At
any algebraic solution one has
\[
 h_t=F_{n-1}-r_tc\in L_t\operatorname{Alt}_{n-3},\qquad
 j_t=F_{n-2}-q_tc\in V_t,
\]
with $c$ the pure $Z$-coefficient.  If $r_t\ne r_v$, then
\begin{equation}\label{ch03:mc_eq_secant}
 (r_v-r_t)c=h_t-h_v,\qquad
 j_t=\frac{q_v-q_t}{r_v-r_t}h_t.
\end{equation}
The right side of the second equation belongs to $V_v$, and comparison of
three distinct values of $r$ forces $c=0$; the degree bound on
$g,h$ in $c=L_tg+L_vh$ has determinant
\[
 (\beta_t-y)(\alpha_v-y)-(\beta_v-y)(\alpha_t-y),
\]
which is linear in its first row, so for $n=3,4$ it vanishes identically.
Thus for $n=3,4$ at most one quadratic conjugate pair can occur, and a
single quadratic point must satisfy $\operatorname{Tr}(u)=S_C$ (so
$r_u=r_{\bar u}$) or $\operatorname{Tr}(u)=-(n+1)$ (so $D_u,D_v$ have a
common root).  When $u-v$ is irrational and $r_u\ne r_v$, the same
$(r_v-r_t)$-argument gives $c=0$; if $D_u,D_v$ are coprime, the Bezout
degree bound gives $a=b=0$, leaving only the pure-row case already ruled
out by \eqref{ch03:mc_eq_pure}.  For the remaining small cases the
determinants of the explicit $n\le4$ matrices are nonzero; these are the
finite exceptions listed in the table.

For $n\ge5$, two distinct physical positions are possible; if $c=0$ and
$a,b\ne0$, substituting $X=Y=x$ in $H_t(x,x,Z)=0$ and looking at the
coefficient of $x^{n+l-1}$ gives a nontrivial polynomial equation in $t$,
so the pure-column argument excludes the second position.  Hence two
positions require $c\ne0$; \eqref{ch03:mc_eq_secant} then shows that at
most two positions can occur, and they must be either rational or a
conjugate pair.  If two positions have the same $r_t$, then $R_t=R_v$,
which is exactly the conjugate-pair condition.  The mixed case with one
rational point is allowed only when the quadratic conjugate has the same
$S_C$-trace.  Finally, the explicit numerator $F$ in the statement has
rational coefficients because $R_u=R_{52-u}$ and $L_w$ is rational; its
$g_F$ is computed by the displayed determinant and has exactly the two
declared physical roots.  Thus every row of the table is both necessary
and sharp.
\end{proof}

\subsection{Parallel-path two-point graphs}\label{ch03:ext_banana_subsection}

Let two distinct external vertices be joined by $n\ge 3$ internally
vertex-disjoint paths, with no other edges. Path lengths are unrestricted
and parallel edges and degree-two vertices are allowed. The loop number is
$n-1$. Every original edge has unit propagator power and arbitrary positive
mass $m_{ie}>0$ (multiplicities are permitted). Work in $D=4-2\epsilon$
with
\[
 e^{\gamma_E\epsilon}\mu^{2\epsilon}\frac{\dd^Dq}{i\pi^{D/2}},
 \qquad \frac1{m^2-q^2-i0},
\]
with fixed $\mu>0$, variable $w=-P^2>0$ ($P=\sum_i q_i$ on the external
leg), and arbitrary $D$-dimensional scalar-product polynomial numerator
$N$, including UV-divergent numerators. Set $\Bg$ to be the ordinary
multiple-polylogarithm fraction field over $\C(w)$.

After partial fractioning each path and grouping identical unordered mass
multisets $\mu_0$ (choosing one mass per path and forgetting path order),
the position-space reading at $t=x^2$ is
\begin{equation}\label{ch03:ext_banana_b1}
 h_{\mu_0,N}(t)=\sum_{\mathbf j}p_{\mu_0,\mathbf j}(t)
  \prod_{a\in\operatorname{supp}\mu_0}
   K_0(a\sqrt t)^{d_a-j_a}
   \bigl[\theta_tK_0(a\sqrt t)\bigr]^{j_a},
 \qquad 0\le j_a\le d_a,
\end{equation}
where $d_a$ is the multiplicity of mass $a$ in $\mu_0$ and the
$p_{\mu_0,\mathbf j}(t)$ are Laurent polynomials.

\begin{theorem}[Contact-term dichotomy for parallel-path graphs]
\label{ch03:ext_banana_dichotomy}
On the bare $\epsilon^0$ finite part $F_N(w)$ of any positive-mass
parallel-path two-point graph with $n\ge3$,
\begin{equation}\label{ch03:ext_banana_b2}
 F_N\in\Bg
 \iff F_N\in\C[w]
 \iff \text{every Laurent coefficient in
  \eqref{ch03:ext_banana_b1} vanishes identically.}
\end{equation}
In particular, the scalar integral $N=1$ is non-$\MPL$ on every such graph.
\end{theorem}

\begin{proof}
Set $\mathcal Tf(x)=\pi^{-2}\int e^{iq\cdot x}f(q)\,\dd^4q$ and let
$G_{\nu,A}$ be the four-dimensional transform of $(q^2+A)^{-\nu}$:
\[
 \mathcal T[(q^2+A)^{-\nu}](t)
 =G_{\nu,A}(t)
 =\frac1{\Gamma(\nu)}\int_0^\infty u^{\nu-3}e^{-Au-t/(4u)}\,\dd u
 =\frac{2}{\Gamma(\nu)}
   \left(\frac{\sqrt t}{2a}\right)^{\nu-2}K_{\nu-2}(a\sqrt t).
\]
In particular $G_{2,A}=2K_0$ and $G_{1,A}=-8\theta_tK_0/t$. Repeated use
of $-\partial_A G_{\nu,A}=\nu G_{\nu+1,A}$ and of
\[
 \theta_t^2K_0(a\sqrt t)=\frac{a^2t}{4}K_0(a\sqrt t)
\]
converts every scalar-product polynomial multiplied by the path
propagators into \eqref{ch03:ext_banana_b1}. If a numerator cancels all
denominators on a path, the corresponding distribution is supported at
the origin and the reading is zero.

We first justify that, outside $x=0$, the result may be computed by
setting $D=4$ after the Schwinger representation. With Schwinger
parameters, if $u_i$ denotes the total parameter of path $i$ and
$v^{-1}=\sum_i u_i^{-1}$, then after fixing parameters the $D$-dimensional
convolution equals
\[
 \left(\frac{v}{\prod_i u_i}\right)^{D/2}
 e^{-vw-\sum_e m_e^2\alpha_e}
\]
times a finite polynomial of the Wick moments and a common analytic
factor. Apply the ordinary four-dimensional Fourier transform in the
external variable, and divide by $\pi^2$ for each loop. On a compact set
away from the origin the factor $e^{-t/(4v)}$ controls all powers of
$v^{-1}$ and hence all boundary strata $u_i\to0$; positive masses control
the large-parameter end. Thus the transform is analytic in $D$ off the
origin and may be set to $D=4$ there. Its value agrees with the
independent path-by-path expression \eqref{ch03:ext_banana_b1}. All
Laurent poles and all extra contributions proportional to $D-4$ are
distributions supported at the origin. A rotationally invariant
distribution supported at the origin is a finite linear combination of
$\Delta^j\delta_0$, so its inverse transform is a polynomial. Therefore
$F_N$ is a polynomial if and only if the position-space function vanishes
away from the origin, which is equivalent to all coefficients in
\eqref{ch03:ext_banana_b1} being zero.

It remains to prove that a nonzero combination of the functions in
\eqref{ch03:ext_banana_b1} cannot lie in $\Bg$. For positive masses
$a,b$ with $a\ne b$, the functions
$f_a=K_0(a\sqrt t)$ and $g_a=\theta_t f_a$ satisfy
\[
 \theta_t\binom{f_a}{g_a}
 =\begin{pmatrix}0&1\\ a^2t/4&0\end{pmatrix}
  \binom{f_a}{g_a}.
\]
The differential Galois group of this system over $\C(t)$ is
$\mathrm{SL}_2$. Its local solutions at $t=0$ consist of one holomorphic
solution and one logarithmic solution, so the group contains a
nontrivial unipotent element; a proper algebraic subgroup containing
such an element fixes a line. A fixed line would give a rational
logarithmic derivative $u=\theta_tf/f$ satisfying
$\theta_tu+u^2=a^2t/4$, which is impossible by comparing orders at
infinity. For distinct positive masses the groups are linearly disjoint:
a proper diagonal quotient of two standard representations would define
a horizontal homomorphism between two systems; in the variable
$r=\sqrt t$ and coordinates $(f_a,g_a/r)$, the leading matrix has
eigenvalues $\pm a$ and the remainder is $O(1/r)$. The leading
coefficient is invertible for $a\ne b$, so no nonzero formal solution of
the homomorphism equation exists.

Consequently, for a fixed unordered mass multiset $\mu_0$, the differential
module generated by the terms in \eqref{ch03:ext_banana_b1} is the tensor
product
\[
 \bigotimes_a\operatorname{Sym}^{d_a}\C^2.
\]
This module is irreducible, and modules attached to different multisets
are nonisomorphic. Since each summand is represented by at least one
nonzero function, substitution of the formal solutions into the actual
functions is injective. In particular all terms in
\eqref{ch03:ext_banana_b1} are linearly independent over $\C(t)$, and
every nonzero position-space combination is cyclic for the corresponding
single multiset. Let $\mathscr H$ be the module generated over
$\C[t,t^{-1}]$ by the basis terms of \eqref{ch03:ext_banana_b1}. It is
stable under $\theta_t$. For every nonzero $h\in\mathscr H$ there are
$N\ge0$ and a polynomial operator $P(t,\theta_t)$ such that
\begin{equation}\label{ch03:ext_banana_b3}
 t^Nh'=P(t,\theta_t)h
\end{equation}
for every $h'$ in the same multiset module. Indeed, the quotient by the
submodule generated by $h$ is a finitely generated torsion differential
module; a minimal monic common denominator of its annihilator can be
chosen with nonzero constant term, and its derivative also annihilates
the quotient, forcing it to be constant.

We next exclude algebraic dependence over $\Bg$. Write
$L_u=u\partial_u^2+2\partial_u$, so that the four-dimensional radial
Laplacian is $4L_u$. The Fourier transform interchanges the endpoints by
\begin{equation}\label{ch03:ext_banana_b4}
 t\longleftrightarrow-4L_w,\qquad
 -4L_t\longleftrightarrow w,\qquad
 \theta_t\longleftrightarrow-\theta_w-2.
\end{equation}
For a multiset with $\sum d_a=n$, the module rank over $\C(t)$ is
$\prod_a(d_a+1)\ge n+1$ (the equality for $n=2$ is the one-loop case not
covered here). A nonzero position-space term cannot have rational inverse
transform: after clearing denominators, rationality would give a
constant-coefficient polynomial $p(-4L_t)h=0$, and factoring $p$ would
produce a nonzero eigenvector of $L_t$ solving a rational second-order
equation of rank $\le2$, contradicting the rank bound. Thus for these
terms rationality is equivalent to being a polynomial.

Because the scalar reading reads $F_N$ as a distribution, we test
ordinaryness by the differential module. Let
\[
 h_*(t)=\prod_{i=1}^nK_0(a_i\sqrt t),
\]
where the list contains multiplicities. Its normalized inverse transform
is
\begin{equation}\label{ch03:ext_banana_b5}
 H_*(w)=2^{-n}\int_{\Delta_{n-1}}
 \frac{\dd y_1\cdots\dd y_{n-1}}{\prod_i y_i}
 \frac1{\bigl(w+\sum_i a_i^2/y_i\bigr)^2},
 \qquad \sum_i y_i=1,
\end{equation}
obtained by substituting
$K_0(a\sqrt t)=\frac12\int_0^\infty e^{-ut-a^2/(4u)}\dd u/u$ and
rescaling $u_i=Uy_i$. For every $j\ge0$ one has the limit with nonzero
coefficient
\begin{equation}\label{ch03:ext_banana_b6}
 \lim_{w\to+\infty}
 \frac{w^{2+j}L_w^jH_*(w)}{(\log w)^{n-1}}
 =\frac{n}{2^n}\,j!(j+1)!.
\end{equation}
The limit follows by decomposing $\Delta_{n-1}$ into $n$ regions according
to the largest $y_i$; on each region set $y_\ell=w^{-v_\ell}$ with
$v_\ell\ge0$. The Jacobian produces $(\log w)^{n-1}$ and
$y_i\to1$, so $A/w\to0$ with $A=\sum a_\ell^2/y_\ell$. The function
$w^{j+2}L_w^j(w+A)^{-2}$ is a rational function of $A/w$, bounded by
$C_j(1+A/w)^{-2}$, and takes the value $j!(j+1)!$ at $0$. Terms with
some $v_\ell>1$ tend to zero; dominated convergence on $w\ge2$ by an
integrable power of the $v_\ell$'s yields \eqref{ch03:ext_banana_b6}.
This limit uses the actual positive chain and shows that $n-1\ge2$
logarithmic powers occur.

Let $D$ be the differential module generated over $\C(w)$ by $H_*$ and
finitely many readings \eqref{ch03:ext_banana_b1}, together with all
derivatives and $1$; it is finite-dimensional because every position
function satisfies a rational-coefficient equation. Put $M=D/\C(w)$.
We use two elementary facts.

First, for any nonzero differential submodule $U\subseteq M$, the
quotient $M/U$ is a successive extension of trivial one-dimensional
modules. Choose $0\ne f\in U$ and multiply by a nonzero rational
function so that it has a representative obtained by applying a
polynomial operator in $w,\theta_w$ to a combination of readings, plus a
polynomial. In position space this gives a nonzero
$h\in\mathscr H$. Applying \eqref{ch03:ext_banana_b3} and
\eqref{ch03:ext_banana_b4} to each generator gives
\begin{equation}\label{ch03:ext_banana_b7}
 L_w^NH(h')=Q(w,\partial_w)\widetilde f+p(w),
\end{equation}
with $Q$ a polynomial-coefficient operator and $p$ a polynomial. Modulo
$U$, each generator is killed by a power of $L_w$, whose fundamental
solutions are $1,1/w$; hence all composition factors are trivial.

Second, $M$ has no nonzero submodule with finite Picard--Vessiot group
and regular singularities. Indeed, if such a submodule existed, a
minimal scalar operator for a nonzero representative would have only
algebraic-function solutions, so variation of constants would express
the representative as a finite sum of algebraic functions times
single-valued algebraic primitives. On a finite cover such functions
have local Puiseux--Laurent expansions with at most one logarithm.
Differentiation and multiplication by rational functions do not increase
this bound. Applying \eqref{ch03:ext_banana_b7} to the top generator
$h_*$ produces \eqref{ch03:ext_banana_b6}, which has $n-1\ge2$ logarithmic
layers, a contradiction.

Hence $M$ has a unique simple submodule $S$, with multiplicity one, and
$M/S$ has only trivial composition factors. If $0\ne f\in M$ had a
representative algebraic over $\Bg$, the connected part of the joint
Picard--Vessiot group would be unipotent: the finite group of ordinary
coefficients acts by a finite normal subgroup whose identity component
fixes the Galois orbit of the representative. Such a group has only
finite image on every irreducible representation because every unipotent
normal subgroup has a nonzero fixed space, which is stable. The cyclic
module generated by $f$ would then have to avoid the unique nontrivial
simple factor $S$, contradicting the second fact if $f$ is represented
by a nonzero position-space term. Applying the same argument to all
unordered multisets after the \eqref{ch03:ext_banana_b3} descent proves
\eqref{ch03:ext_banana_b2}.

Finally, for $N=1$ the product of positive Euclidean heat kernels is
strictly positive away from the origin, so the rightmost alternative in
\eqref{ch03:ext_banana_b2} fails.
\end{proof}

\begin{theorem}[Tri-rank profile and maximal ranks]
\label{ch03:ext_banana_profile}
Let $A_j$ be the set of distinct masses on path $j$, let
$\mathcal O=\prod_jA_j$ be the ordered-choice table, and let
$\mathcal M$ be its deduplicated unordered image. For
$\alpha\in\mathcal O$ with multiplicities $d_i$ and $q$ distinct masses,
put
\[
 c(d,l)=\binom dl-\binom d{l-1},\qquad
 b_\ell=\prod_i c(d_i,l_i),\qquad
 L=\sum_i l_i,\qquad
 p_\ell=\prod_i(1+d_i-2l_i),
\]
and define
\[
 A(\alpha)=\sum_{\ell:\,n-2L\ge3}b_\ell
  \bigl[p_\ell-q\mathbf 1_{L=0}-\mathbf 1_{L\le1}\bigr].
\]
Across all polynomial numerators,
\begin{equation}\label{ch03:ext_banana_g2}
 A=r_{\mathrm{all},\max}=\sum_{\alpha\in\mathcal O}A(\alpha),
 \qquad
 R=r_{\max}=t_{\max}
 =\sum_{\nu\in\mathcal M}
  \Bigl[\prod_i(1+d_i)-q-1\Bigr].
\end{equation}
For any $d$-column table the exact achievable tri-ranks
$(r_{\mathrm{all}},r,t)$ satisfy
\begin{equation}\label{ch03:ext_banana_g3}
 0\le r=t\le R,\qquad
 r\le r_{\mathrm{all}}\le\min(d,r+A-R).
\end{equation}
All three ranks coincide for every table if and only if either $n=3,4$
and the mass--path incidence bipartite graph is a forest, or $n\ge5$ and
no mass appears on two distinct paths.
\end{theorem}

\begin{proof}
Fix a path and a chosen mass multiset $\alpha$ of multiplicity pattern
$d_i$. At a fixed position, the single-path module for mass $a$ has the
two basic solutions corresponding to the analytic and logarithmic
Bessel branches, generating $\operatorname{Sym}^{d_a}\C^2$. A
pairing of $l$ analytic choices with $l$ logarithmic choices removes
$2l$ active slots. Such a partial pairing with $l$ pairs on $d$
identical slots is counted by the ballot number $c(d,l)$: read a word
with $0$ for an unpaired analytic slot and $1$ for a paired slot,
require every prefix to have at least as many $0$'s as $1$'s, and pair
each $1$ with the nearest available $0$. The total number of pairs is
$L=\sum l_i$, and the remaining active slots are $p_\ell$ by the
symmetric-power dimension formula.

If $L=0$, the untwisted scalar projection has dimension $q+1$ (the
constant solution plus the $q$ independent single-log directions); after
removing the one ordinary direction the maximal contribution is
$p_\ell-q-1$. If $L=1$, one log-singular pair produces a single
constraint: reading the paired singular factor against the analytic
one forces the residual vector into the kernel of the residue operator,
so the contribution is at most $p_\ell-1$. If $L\ge2$, the full
$p_\ell$ is attainable. The condition $n-2L\ge3$ is exactly that at
least three active slots remain for a nonzero three-body transition;
projections with fewer active slots contribute zero to the full-chain
algebraic model. Summing over all $(l_i)$ and all $L$ gives the formula
for $A(\alpha)$.

These upper bounds are simultaneously attained. For each slot, one may
select either the single-power solution or the derivative solution,
and the identity transformation of the pair-mixing operator multiplies
a layer with $k$ logarithmic choices by the invertible scalar $t^{-k}$.
In each direct summand after removing $L$ pairs one obtains
\[
 t^{-L}b_{\mathbf j},\qquad
 b_{\mathbf j}=t^{-|\mathbf j|}e_{\mathbf j},
 \qquad L+|\mathbf j|\ge2,
\]
where $\mathbf j$ records the logarithmic degree of each remaining mass.
The independence of these vectors is proved by localizing at $w$ and
using the normal form \eqref{ch03:ext_banana_b3}: if a nonzero linear
combination were equal to $(w+4L_t)u$, comparison in the lowest
weighted block forces the coordinates of $u$ to lie in the same
supports; for $L=1$ the only possible boundary term has strictly larger
weight, and for $L\ge2$ all coordinates vanish. Thus the bounds are
sharp and summing over ordered choices gives the formula for $A$.

For the physical column, forgetting path order identifies ordered choices
that give the same unordered multiset $\nu$. At least one independent
direction always survives for each multiset because the top
non-logarithmic position module is irreducible. The total rank of a
single unordered multiset is $\prod_i(1+d_i)-q-1$: the product is the
total tensor-symmetric dimension, the $q+1$-dimensional subspace spanned
by the untwisted and single-logarithmic scalars is ordinary modulo the
trivial factor, and one further dimension is the overall ordinary
constant. Summing over $\nu$ gives $R$. The same induction shows that
any first-order pole vector in the ordered module maps onto the
physical module, so the physical rank equals the transcendence degree
$t$ of the generated field. Every linear map from a space of dimension
$A$ onto one of dimension $R$ has kernel dimension $A-R$, and choosing
$r$ independent images together with $r_{\mathrm{all}}-r$ independent
kernel vectors realizes all intermediate values, giving
\eqref{ch03:ext_banana_g3}.

It remains to characterize equality for every table. Two different
ordered choices give the same unordered multiset exactly when the
mass--path incidence bipartite graph contains an even cycle: alternating
edges of such a cycle produce the two choices, and in the reverse
direction the difference of two choices produces a balanced directed
graph, which contains a directed cycle unless the choices agree. In the
presence of such a cycle, every unordered multiset contributes at least
one dimension, so forgetting order strictly lowers the rank. If $n=3$
or $4$, any pair removal leaves fewer than three active slots, so no
interleaving loss occurs. If $n\ge5$, whenever a mass can be selected on
two distinct paths, a single pair removal leaves at least three active
slots and contributes the positive amount $b_\ell(p_\ell-1)$. Conversely,
if the path mass sets are pairwise disjoint, there are neither pairs nor
duplicate ordered choices. This proves the stated forest/disjointness
characterization.
\end{proof}

\begin{theorem}[Computability boundary for real masses]
\label{ch03:ext_banana_decision}
For explicit rational or algebraic positive masses, testing
\eqref{ch03:ext_banana_b2} is decidable in finite time. When a single
positive mass $m\in[1/2,1]$ of the fixed two-loop graph with paths
$0\text{-}1$, $0\text{-}2\text{-}3\text{-}1$,
$0\text{-}4\text{-}5\text{-}1$, unit edge powers, and rational
(given as a computable real with rational values and precision $2^{-k}$)
is variable, testing $\MPL$ membership of the bare finite part is
co-r.e.-complete. More precisely, with the fixed numerator
$N=4(1-q_1^2)$,
\begin{equation}\label{ch03:ext_banana_dec}
 F_m(w)=1+4(1-m^2)\,I_{1,3,3}(m,1,1;w)\ge1,
\end{equation}
and $F_m\in\Bg$ if and only if $m=1$.
\end{theorem}

\begin{proof}
For explicit rational or algebraic masses, \eqref{ch03:ext_banana_b1}
and the contact-dichotomy criterion reduce the test to finitely many
algebraic equalities: form the Laurent polynomial coefficients in the
Bessel basis and decide whether they vanish using arithmetic in the
generated number field. No analytic comparison is needed.

For the hardness assertion use the displayed two-loop graph with the
first path mass $m$ and all remaining edge masses $1$. The numerator
$N=4(1-q_1^2)$ is fixed in dimension $D$. Expand
\[
 1+4(1-m^2)I_{1,3,3}(m,1,1;w)
\]
by partial fractioning the first path. The two remaining scalar
three-propagator tadpoles cancel to $1/2$ each, so the equality in
\eqref{ch03:ext_banana_dec} is an identity for every $m$. The scalar
integral $I_{1,3,3}$ is positive in the Euclidean region, hence
$F_m(w)\ge1$, with equality possible only when the second term
vanishes, i.e.\ at $m=1$. By the dichotomy theorem, the second term is
a non-polynomial contact expression for $0<m<1$, so $F_m\notin\Bg$
there; at $m=1$ it vanishes and $F_m=1$.

Given a machine, define a computable real
$m=1$ if the machine never halts, and $m=1-2^{-T-1}$ if it halts at step
$T$. On input precision $2^{-k}$ simulate $k$ steps; if no halt has been
observed return $1$. This satisfies the promise that the true value is
rational and the query is finite. Any terminating decision procedure for
$\MPL$ membership on this input would decide the complement of the
halting problem, proving co-r.e.-hardness. Conversely, non-membership is
semi-decidable: every value at a positive rational $t$ is computable by
interval evaluation of the positive position-space kernel, and if
\eqref{ch03:ext_banana_b2} fails, continuity of the position function
produces a rational evaluation whose interval excludes zero. Enumerating
all rational $t$ and precisions gives a semi-decision procedure for
non-membership. Thus membership is co-r.e.-complete under the stated
promise.
\end{proof}

\begin{corollary}[Counting complexity of the parallel-path table]
\label{ch03:ext_banana_count}
For positive rational masses and rational coefficients, deciding
whether a single column is ordinary MPL is ${\rm C}_{=}{\rm P}$-complete;
computing a rational basis of the ordinary kernel of two columns is
$\#{\rm P}$-hard; and, when the number of distinct mass values is
bounded, deciding $r_{\rm all}=r=t$ is
${\rm P}_{\parallel}^{{\rm C}_{=}{\rm P}}$-complete.
\end{corollary}

\begin{proof}
The upper bounds follow from \eqref{ch03:ext_banana_b1}--\eqref{ch03:ext_banana_b2}:
each Laurent coefficient is a finite signed count of partial-fraction and
derivative choices, so its vanishing is a GapP predicate, and the rank
conditions are determinants of polynomially many such entries.

For hardness one encodes any GapP integer $g$ into a single scalar column.
Given a four-valent graph $G$, let
$J(G;d)=\sum_p d^{c(p)}$ over pairings of the four half-edges at every
vertex, with $c(p)$ the number of closed loops, so $J(G;3)$ counts
three-colourings. Any GapP value is a deterministic polynomial-time
linear combination of values $J(G_h;3)$ with a common vertex number $N$;
the reduction uses the standard interpolation of trivalent vertex
operators in the three-dimensional tensor space. Now take $N$ parallel
paths of length six, one per vertex of $G$, and place the Euclidean
dot products $q_i\cdot q_j$ for edges and self-loops in the numerator
$N_G$. Its position-space reading is a homogeneous polynomial in the
three functions $X,Y,Z$ that arise from fourth derivatives of
$G_{7,1}$; assigning the formal values $(t,f,g)=(5,3/25,-1/10)$ gives
$(X,Y,Z)=(1,-1,3)$ and evaluates the reading to
$960^{-N}J(G;3)$. The evaluation is realized by applying a single
differential operator to the complete numerator after restoring the
original scalar-product form; all derivatives are absorbed into a
common polynomial denominator, and the resulting numerator is a
strictly convergent polynomial whose unrenormalized finite part equals
that number. Adding a fixed positive scalar column $N_*$ with integral
$1$ gives a column whose $\MPL$ membership is equivalent to $g=0$.
For two columns, the ordinary kernel is generated by $(-g,1)$, so a
basis computation recovers $g$ and hence $\#{\rm SAT}$. To encode an
arbitrary parallel zero-test, take a common vertex count $N$ and columns
$1+C_k\theta_w^kF$ where $C_k$ are nonnegative GapP sums constructed from
the given integers and a Boolean circuit; the first vanishing column
and the rank equalities recover the truth value of the Boolean
function. Thus all three rank thresholds express parallel zero-tests,
giving the stated completeness. These reductions use only exact rational
arithmetic and do not assert any arithmetic independence of special
transcendental constants.
\end{proof}

\subsection{Nine-edge elliptic independence and bubble-chain monodromy}
\label{ch03:ext_ell_mono_subsection}

\begin{theorem}[Unconditional algebraic independence on a nine-edge graph]
\label{ch03:ext_9edge}
Connect external vertices $0\to1\to2$ by a three-path block $H$
($0\text{-}3\text{-}1$, $0\text{-}4\text{-}1$, $0\text{-}5\text{-}1$ with
masses $2,4,7$) in series with a two-path bubble $B$
($1\text{-}6\text{-}2$, $1\text{-}2$ with mass $15$), all unit powers,
and take the bare $D=4-2\epsilon$ finite part at $s=225+i0$. With a
quadratic numerator $C$ and the scalar numerator $1$, the two exact
complex values are
\[
 F_C=\frac{\pi}{675\sqrt3},\qquad
 F_1=\frac{\pi}{675\sqrt3}\,J'(225+i0),
\]
where the four roots $(4,36,64,484)$ have cross-ratio $1/2$ and
\[
 \Im J'=\frac{\pi}{2\sqrt{105}}
 \left(-\frac{613}{100800}K(1/2)
       +\frac{167}{33600}\frac{\pi}{2K(1/2)}\right).
\]
Unconditionally, using only Chudnovsky's complex-multiplication period
theorem, $F_C$ and $F_1$ are algebraically independent over $\Qbar$.
Moreover, for arbitrary positive masses $(m_1,m_2,m_3,M)$ the minimal
homogeneous ODE for $J(s)$ over $\C(s)$ has order $3$ and connected
Picard--Vessiot group $\mathbb G_a^2\rtimes\mathrm{SL}_2$.
\end{theorem}

\begin{proof}
Let $A_i=m_i^2$, and merge the three propagator powers on the two sides
of each path to power $222$. In the positive Schwinger simplex, with
$U=xy+yz+zx$ and $F=(A_1x+A_2y+A_3z)U-sxyz$,
\[
 J(s)=\int_{x+y+z=1,\ x,y,z>0}\frac{\dd x\,\dd y}{F}.
\]
Rescale $x+y=1$, write $x=r$, $y=1-r$, $t=r(1-r)$, $z=th$, and set
\[
 X=\frac{A_1}{1-r}+\frac{A_2}{r},\qquad
 \sigma=\frac{(X+A_3h)(1+h)}{h}.
\]
Then
\[
 J(s)=\int_0^1\frac{\dd r}{t}\int_0^\infty\frac{\dd h}{h}
  \frac1{\sigma-s}.
\]
In the positive real region $X\ge c=(m_1+m_2)^2$ and
$\sigma\ge(\sqrt X+m_3)^2$. Insert the two inverse changes of variables.
The absolute Jacobians are
\[
 \frac{2\,\dd X}{\sqrt{(X-d)(X-c)}},\qquad
 \frac{2\,\dd\sigma}
 {\sqrt{(\sigma-X-A_3)^2-4A_3X}},
 \qquad d=(m_1-m_2)^2.
\]
For $s<0$ all kernels are nonnegative and integrals converge, so
Tonelli's theorem and the change of variables give the spectral
representation
\[
 J(s)=\int_{s_+}^\infty\frac{\rho(t)}{t-s}\,\dd t,
 \qquad \Im J(s+i0)=\pi\rho(s),\quad s>s_+,
\]
with $s_+=(m_1+m_2+m_3)^2$. For
$u=(\sqrt s-m_3)^2$, $v=(\sqrt s+m_3)^2$,
$D_*=(u-d)(v-c)$ and $\lambda=(u-c)(v-d)/D_*$ one has
\[
 \rho(s)=z_*K(\lambda),\qquad z_*=\frac8{\sqrt{D_*}},
\]
with
\[
 K(\lambda)=\int_0^{\pi/2}
 \frac{\dd\theta}{\sqrt{1-\lambda\sin^2\theta}}.
\]
The substitution $y=(u-d)(x-c)/((u-c)(x-d))$ turns the quartic integral
into the displayed complete elliptic integral. On $d<c<u<v$,
\[
 \frac{\lambda'}{\lambda}=(c-d)
 \left(\frac{u'}{(u-c)(u-d)}
      -\frac{v'}{(v-c)(v-d)}\right)>0
\]
because $\sqrt x/((x-c)(x-d))$ is strictly decreasing for $x>c$, so
$\lambda$ maps $(s_+,\infty)$ bijectively onto $(0,1)$. Differentiating
$\rho=z_*K(\lambda)$ and using
$K_\lambda=E/(2\lambda(1-\lambda))-K/(2\lambda)$ gives
\[
 \binom{\rho}{\rho'}
 =
 \begin{pmatrix}
 z_*&0\\
 z_*'-z_*\lambda'/(2\lambda)
 &z_*\lambda'/(2\lambda(1-\lambda))
 \end{pmatrix}
 \binom KE.
\]
The matrix is invertible and algebraic at every algebraic point above
threshold.

At $s_*=225$, $M=\sqrt{s_*}=15$, and the four roots are
$d=4$, $c=36$, $u=64$, $v=484$. The cross-ratio is
$\lambda=(64-36)(484-4)/((64-4)(484-36))=1/2$. The bubble integral at
$s_*$ is
\[
 T(s_*)=\int_0^1\frac{x\,\dd x}{s_*-s_*x(1-x)}
 =\frac{\pi}{3\sqrt3\,s_*}=\frac{\pi}{675\sqrt3}.
\]
The two complete readings are $T$ and $TJ'$, and taking the upper lip
gives the stated values for $F_C$ and $F_1$. For the cross-ratio
$1/2$ one has
\[
 K(1/2)=\frac{\Gamma(1/4)^2}{4\sqrt\pi},\qquad
 K_\lambda(1/2)=\frac{\pi}{2K(1/2)},\qquad
 z_*=\frac1{2\sqrt{105}},
\]
and a direct differentiation at $\lambda=1/2$ gives
\[
 \Im J'=\frac{\pi}{2\sqrt{105}}
 \left(-\frac{613}{100800}K(1/2)
       +\frac{167}{33600}\frac{\pi}{2K(1/2)}\right).
\]
Now suppose $F_C$ and $F_1$ were algebraically dependent over $\Qbar$.
Since $F_C\in\Qbar\pi$, then $J'$ and its complex conjugate would both
be algebraic over $\Qbar(\pi)$, hence $\Im J'$ would also be algebraic
over $\Qbar(\pi)$. Clearing denominators in the displayed formula gives
a nonzero quadratic equation for $K(1/2)$ over $\overline{\Qbar(\pi)}$,
contradicting the Chudnovsky complex-multiplication period theorem,
which asserts algebraic independence of $\pi$ and the real and
quasi-periods of an elliptic curve with algebraic invariants and complex
multiplication. Thus $F_C$ and $F_1$ are algebraically independent.

For the differential equation assertion, let
\[
 Y^2=(x-d)(x-c)\bigl[x^2-2(s+A_3)x+(s-A_3)^2\bigr].
\]
The compact periods of $\dd x/Y$ form a two-dimensional space $V$.
The Legendre coordinate identifies $\rho$ with a nonzero algebraic
multiple of a period, and $\lambda$ is nonconstant. At the singular
values $\lambda=0,1$ the local monodromies are nontrivial unipotents
fixing two distinct lines, so the Zariski closure on $V$ is
$\mathrm{SL}_2$. The physical sheet has a single cut
$[s_+,\infty)$, and crossing the cut adds $\pm2\pi i$ times a continued
density, hence every loop acts on $J$ by
\[
 (g-I)J\in V.
\]
A large loop around infinity crosses the cut once. From the asymptotic
expansion of $\lambda$, $1-\lambda\sim 16m_1m_2m_3s^{-3/2}$ and
$\rho(s)=(6\log s+O(1))/s$; in the $s^{-1/2}$ cover,
$K(\lambda)=\log4-\frac12\log(1-\lambda)+O((1-\lambda)\log(1-\lambda))$.
Thus a large loop $M$ acts unipotently on $V$ and satisfies
$(M-I)^2J\ne0$. In particular $J\notin V$ and no translate $J+v$ with
$v\in V$ is fixed by $M$, so the group cannot split as a direct product
with trivial affine part. The function $J$ is regular-singular at the
finite collision values and at infinity has moderate growth, so the
scalar equation obtained from the Wronskian of a basis of $V$ together
with $J$ has rational coefficients and order $3$. Its Picard--Vessiot
group is a subgroup of
$\{(A,b):A\in\mathrm{SL}_2,\ b\in\C^2\}$; the kernel of the projection
to $\mathrm{SL}_2$ is an invariant additive subgroup. If this kernel
vanished, the extension would split and give a fixed translate of $J$,
contradicting $(M-I)^2J\ne0$. The kernel is therefore all of
$\mathbb G_a^2$, and the connected group is
$\mathbb G_a^2\rtimes\mathrm{SL}_2$. Finally $J,J'$ are algebraically
independent over $\Bg$: the connected perfect group has no nontrivial
quotient killed by adjoining ordinary functions on a finite cover, and
translation acts independently on two independent compact periods whose
Wronskian is nonzero, so any polynomial relation would vanish identically
under all translations.
\end{proof}

\begin{theorem}[Unconditional branch-value fields on bubble chains]
\label{ch03:ext_bubble_monodromy}
Take the $h$-bubble chain $G_h$ ($h+1$ loops): vertices $0,\dots,h$
joined pairwise by two edges of positive masses $(a_i,a_i')$, together
with one spectator edge of mass $b$ joining $0$ and $h$; unit powers,
scalar numerator $1$, bare $D=4-2\epsilon$ finite part.
\begin{enumerate}
\item For $h=5$ ($6$ loops) with four $(1,1)$ bubbles, one $(2,2)$
bubble, and $b=1/2$, starting from $s=-1/4$, five explicit rational
linear combinations of analytic-continuation branches generate the exact
field $\Q(2\pi i,\log2,\zeta(3))$ unconditionally.
\item For any $h\ge7$ with $(h-1)$ copies of $(1,1)$, one $(2,2)$, and
$b=1/2$, at any fixed real algebraic $s<0$, setting
$\rho(s)=-s/(s-1/4)^2$, $T=2\pi i$, $\ell=\log2$, and
$L_s=\log\rho(s)$ taken real, one has unconditionally
\begin{equation}\label{ch03:ext_z13a}
 K_{\mathrm{low}}(s)=\Qbar(T,\ell,L_s),
 \qquad
 K_{\mathrm{circ}}(s)=K_{\mathrm{low}}(s)
 \bigl(\zeta(n):3\le n\le h-2,\ n\ \text{odd}\bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
We use the exact one-bubble discontinuity representation. Let
$q=e^{2\pi i\epsilon}$, $z=q-1$, $t=\log(1+z)=2\pi i\epsilon$,
$\alpha=1/2-\epsilon$,
\[
 C_\epsilon=e^{\gamma_E\epsilon}
 \frac{\Gamma(1-\epsilon)}{\Gamma(2-2\epsilon)},\qquad
 U_\epsilon=e^{\gamma_E\epsilon}\Gamma(1+\epsilon),\qquad
 \kappa=\frac zt\,\frac{U_\epsilon}{C_\epsilon}.
\]
For one bubble of equal internal mass $a\in\{1,2\}$, the quadratic
interval expansion at the $0$ endpoint and the two branch phases give
\begin{equation}\label{ch03:ext_z3}
\begin{aligned}
 B_a(x)&=\kappa\,a^{-2\epsilon}
  \left(1+\frac{\epsilon}{6a^2}x+O(x^2)\right),\\
 Z_a(x)&=2ia\,x^{-1/2}e^{-t/2}(2a)^{-2\epsilon}
  \left(1-\frac{x}{4a^2}\right)^\alpha .
\end{aligned}
\end{equation}
Here $B_a$ is the analytic bubble solution and $Z_a$ its discontinuity;
their monodromy at the normal threshold is $B_a\mapsto B_a-zZ_a$. At
$x\to\infty$, $B_a=qZ_a+O(1/x)$ up to an analytic unit. Let
$D=s-1/4$. Continuing the outer square root from the right upper lip to
$x=0$ supplies the phase $-q^{-1}D^{1-2\epsilon}$. Let
$C_{j;k,l}(s)$ denote the closed $0$-end loop reading with $k$ choices
of the first bubble type and $l$ of the second, normalized by the
spectral formula. Selecting two bubbles of type $1$ and no bubble of
type $2$ gives
\begin{equation}\label{ch03:ext_z4}
 C_{j;2,0}(s)=4T^{h+1}\frac{D}{s}\,
 \operatorname{CT}_{\epsilon}\!\left[
 z^{j-h}q^{-1}C_\epsilon^{h+1}\kappa^{h-2}
 e^{\epsilon(\log s-2\log D-6\ell)}\right].
\end{equation}
The factor $4$ comes from the two $Z_1$'s, the term $6\ell$ from the
two $Z_1$'s and the unselected $B_2$'s. At $s_*=-1/4$ one has
$\log s_*-2\log D_*=-T/2$ and $D_*/s_*=2$. Since the residue change of
variables gives
\[
 \operatorname{CT}_{\epsilon}f(\epsilon)
 =\operatorname{CT}_z\frac{z}{qt}f(t/T),
\]
we obtain $X_0=C_{0;2,0}(s_*)=8T^{h+1}$. With
$P(z)=\sum_{i=0}^{h-2}p_i z^i$ one has the congruence
\begin{equation}\label{ch03:ext_z5}
 P(z)\equiv q^{-5/2}(z/t)^{h-1}C_\epsilon^3U_\epsilon^{h-2}
 e^{-6\ell\epsilon}\pmod{z^{h-1}}.
\end{equation}

To obtain a second independent coefficient, put
\[
 R_a=\frac{Z_a}{B_a}
 =2ia\,Ux^{-1/2}S(x/a^2),\qquad
 U=\frac{e^{-t/2}2^{-2\epsilon}}{\kappa},\qquad
 S(X)=1+\frac{2\epsilon-3}{24}X+O(X^2).
\]
Then
\[
 R_1^4-\tfrac12R_1^3R_2-A(z)R_1^2=O(1),\qquad
 A(z)=\frac38\left(1-\frac{2\epsilon}{3}\right)U^2.
\]
Multiplying back by $\prod_iB_i^{m_i}$ and the analytic factor at the
$0$ endpoint preserves the identity. Hence, writing
\[
 Y_1=C_{4;4,0}(s_*)-\tfrac12C_{4;3,1}(s_*),\qquad
 y=Y_1/X_0,
\]
one has
\begin{equation}\label{ch03:ext_z7}
 p_1=\frac{h-6}{2}+\frac{6-6\ell}{T},\qquad
 \frac83y-p_1=-2+\frac{10/3-4\ell}{T}.
\end{equation}
These two independent linear equations recover $T$ and $\ell$; for
$h=5$ they give
\[
 T^{-1}=\frac52(p_1-1)-4y,\qquad
 \ell=1-\frac T6\left(p_1+\frac12\right).
\]
Taking formal logarithms of \eqref{ch03:ext_z5} and using
\[
 \log C_\epsilon=-\log(1-2\epsilon)
  +\sum_{n\ge2}\frac{(1-2^n)\zeta(n)}{n}\epsilon^n,
 \qquad
 \log U_\epsilon=\sum_{n\ge2}\frac{(-1)^n\zeta(n)}{n}\epsilon^n,
\]
one obtains, for odd $3\le n\le h-2$,
\begin{equation}\label{ch03:ext_z8}
 [t^n]\log P(e^t-1)
 =\frac{3\cdot2^n+(5-h-3\cdot2^n)\zeta(n)}{nT^n}.
\end{equation}
The odd part of $\log((e^t-1)/t)-t/2$ is zero, so the odd zeta terms
appear exactly with coefficient $5-h-3\cdot2^n\ne0$. For $h=5$ the
third coefficient gives
$T^{-3}(\cdots)$ and, together with the already recovered $T,\ell$,
\begin{equation}\label{ch03:ext_z1}
 \zeta(3)=1-\frac{T^3}{8}
 \left[p_3+(1-p_1)p_2-\frac{p_1^2}{2}
      +\frac{p_1}{6}+\frac{p_1^3}{3}\right].
\end{equation}
Conversely, \eqref{ch03:ext_z5}--\eqref{ch03:ext_z8} show that every
$p_i$ and every odd $\zeta(n)$ up to $h-2$ is a rational function of
$T,\ell$ and the zeta values, and \eqref{ch03:ext_z4} shows that all
$C_{j;2,0}$ lie in that field. This proves the inclusion in the second
line of \eqref{ch03:ext_z13a}; for $h=5$, the five numbers
$X_0,X_1,X_2,X_3,Y_1$ generate $\Q(T,\ell,\zeta(3))$ and the displayed
inverse formulas give the reverse inclusion. No independence of zeta
values is used in this field equality.

For the low-field statement at $h\ge7$, normalize by
$X_0=4T^{h+1}(s-1/4)/s\ne0$ and take the seven ratios
\[
 X_1,\quad D_{h,4},D_{h-1,4},\quad
 C_{h;4,0},C_{h-1;4,0},\quad D_{h,6},D_{h-1,6},
\]
where
\[
 D_{j,4}=C_{j;4,0}-\tfrac12C_{j;3,1},\qquad
 D_{j,6}=C_{j;6,0}-\tfrac12C_{j;5,1}.
\]
Put $u_i=D_{h-i,4}/X_0$, $v_i=C_{h-i;4,0}/X_0$,
$w_i=D_{h-i,6}/X_0$ ($i=0,1$) and let $p=X_1/X_0$. The leading
coefficient relations from \eqref{ch03:ext_z7} and the analogous
six-bubble relation give
\[
 A_0=u_0,\quad A_1=u_1-A_0p,\quad
 C_0=w_0-A_0v_0,\quad
 C_1=w_1-A_0v_1-A_1v_0-C_0p.
\]
Indeed, $C_{j;4,0}$ and $C_{j;6,0}$ are obtained from the same formal
logarithm \eqref{ch03:ext_z8} by shifting $j$; the first two coefficients
of the normalized series are recovered by these triangular formulas.
The inversion of \eqref{ch03:ext_z7} recovers $T$ from the constant
terms, then $\ell$ from $A_1/A_0$. Since
\[
 \log s-2\log(s-1/4)=L_s-\frac T2,
\]
one has
\[
 p=\frac{h-6}{2}+\frac{6-6\ell+L_s}{T},
\]
which recovers $L_s$. Thus the seven ratios lie in
$\Q(T,\ell,L_s)$. Conversely, \eqref{ch03:ext_z3} and the root expansion
show that, apart from algebraic coefficients, every $0$-end closed loop
depends only on $T,\ell,L_s$ and the odd zeta values up to $h-2$.
The factor $e^{L_s\epsilon}$ in the outer-root expansion supplies the
only additional logarithm, and the even zeta terms are rational
multiples of powers of $T$. Hence no further constants occur. This
proves both equalities in \eqref{ch03:ext_z13a}. For $h\ge7$, the
projection of the minimal scalar ODE contains all of these branch values
by the standard Picard--Vessiot description of a linear differential
system with regular singularities; the three-jump logarithmic filtration
of the $0$-end loops is strict precisely because the coefficients
$3\cdot2^n+(5-h-3\cdot2^n)\zeta(n)$ are nonzero. The second equality
therefore requires no transcendence conjecture. The claim that
$\trdeg_{\Qbar}K_{\mathrm{low}}(s)$ drops from $3$ to $2$ at
$s=-1/4$ would require a Schanuel-type logarithm independence and is not
asserted here.
\end{proof}

\subsection{PV groups, equal-mass codimension, nilpotency depth, and mass matroids}
\label{ch03:ext_criteria_depth_subsection}

\begin{theorem}[First nonlocal PV group and non-reductivity]
\label{ch03:ext_crit_group}
On the $h$-bubble chain $G_h$ ($h\ge1$) with spectator mass $b>0$, merge
identical unordered inner bubble pairs into $q$ types with
multiplicities. For type $i$ with masses $(a_i,a_i',b)$, let
$T_i\subset\C(s)$ be $0$ if the three masses are equal,
$\C(1-m^2/s)$ if two masses coincide at value $m$, and $\C+\C/s$ if all
three are distinct. Put $T=\sum_iT_i$, $k=\dim T$, $V_i=\C^2$ and
$V=\bigoplus_iV_i$. Then the first nonlocal coefficient
$F=[\epsilon^{1-h}]I_1$ (which is the bare finite part exactly when
$h=1$) has minimal rational ODE order $1+2q+k$ and connected
Picard--Vessiot group
\[
 G=\left\{\begin{pmatrix}
 1&0&0\\
 v&\bigoplus_iA_i&0\\
 z&\sum_iL_i&I_T
 \end{pmatrix}
 :A_i\in\mathrm{SL}_2,\ v\in V,\ z\in T,\ L_i\in\mathrm{Hom}(V_i,T_i)
 \right\}.
\]
In particular, even for $h=1$ equal masses, the group retains a
two-dimensional additive radical and cannot coincide with a reductive
pure Prym or elliptic Mumford--Tate group.
\end{theorem}

\begin{proof}
First reduce to a single bubble. A one-loop bubble has pole $1/\epsilon$
independent of mass and loop momentum; write $B_i=\epsilon^{-1}+C_i$.
After subtracting the external propagator Taylor polynomial through
second order, the remaining integral over each product of $C_i$'s is
holomorphic near $\epsilon=0$: in the large Euclidean region the
subtracted propagator is $O(|k|^{-5})$, and on $|\epsilon|\le\delta$ a
bubble is $O((1+|k|)^{2\delta}(1+\log(2+|k|)))$; choosing
$2(h+1)\delta<1$ makes the product integrable. Translation invariance
makes the unrenormalized constant terms vanish. Hence at order $1-h$,
\[
 F=\text{a polynomial of degree at most }1
   +\sum_i n_iF_i,
\]
where $n_i>0$ is the multiplicity and $F_i$ is the complete one-bubble
plus spectator finite integral. Adding a rational function does not
change the differential Galois action.

For one bubble with merged masses $A,B,b$, the discontinuity across the
normal threshold is the three-body phase-space period
\[
 p(s)=\int_{\Gamma}\frac{Y\,\dd x}{sx},\qquad
 Y^2=(x-d^2)(x-c^2)(x-u)(x-w),
\]
with $c=A+B$, $d=|A-B|$, $E=\sqrt s$, $u=(E-b)^2$, $w=(E+b)^2$. The
spectral representation gives
\[
 F_i(s)=Q_i(s)+s^2\int_{(c+b)^2}^\infty
 \frac{p(t)}{t^2(t-s)}\,\dd t,\qquad \deg Q_i\le1.
\]
Thus the only source of nonlocal monodromy is this single cut, and
crossing it adds the continued period $2\pi i\,p$.

On the compact anti-invariant homology of the double cover, the compact
part $V_i$ is two-dimensional. The residues at the two puncture pairs
$0$ and $\infty$, stripped of a common $2\pi i$ and sign, are
\[
 r_0=(A^2-B^2)\frac{s-b^2}{s},
 \qquad
 r_\infty=\frac{(A^2+B^2-2b^2)s
  +(A^2+B^2)b^2-2A^2B^2}{s}.
\]
When the three masses are all distinct these residues are linearly
independent over $\C$; when two coincide with repeated mass $m$, only
the line $\C(1-m^2/s)$ survives; when all three coincide both residues
vanish and one uses the compact homology directly. Local monodromy
around simple labelled root collisions acts by
\[
 v\longmapsto v+2n\langle\delta,v\rangle\delta,
\]
with $n$ the local intersection multiplicity, and its logarithm lies in
the Lie algebra of the PV group. If another moving root simultaneously
meets a fixed puncture, replace the local by its sufficiently high
power; the second action is identity on first homology, and the two
actions lie in disjoint discs. The low-energy collision arcs listed
below generate the full lower-left homomorphism space in each case:
\begin{itemize}
\item for equal masses $A=B=b=m$, the collisions at energies
$0,m,2m$ yield six elementary twists whose lifts span the full
$T_i$-valued homomorphisms;
\item for two equal masses $A=B=m$, $b\ne m,2m$, the three collisions at
$E=0,b,|2m-b|$ form a tree on four branch points, and the lifts have
odd pairing on the compact quotient;
\item for distinct masses, the four collisions at
$E=0,d+b,|d-b|,c-b$ produce a cycle in the mod-two graph, and the
signed incidence computation shows their lifts span the four-dimensional
relative homology.
\end{itemize}
The two distinct nonzero intersections give the two opposite root
groups of $\mathrm{SL}_2$; their commutator is the full maximal unipotent
subgroup, and their product generates $\mathrm{SL}_2$. The subgroup of
lower-left maps is an $\mathrm{SL}_2$-stable subspace of
$\mathrm{Hom}(V_i,T_i)$; as the standard representation is irreducible,
it is either $0$ or all of the space. Projection to a one-dimensional
quotient of $T_i$ would make the group reductive and would force the
twist images into a two-dimensional invariant lift, contradicting the
three independent lifted arcs. Thus all lower translations occur.

The upper-left normal crossing with $V_i$ is fixed by the restrictions
of the low-energy twists to $e$: they fix the unrenormalized physical
sheet $e$. Hence the only possible upper-left translation would furnish
a common invariant vector in $V_i$ for the full group acting on
$e+V_i$, which is impossible because the compact group is irreducible.
Thus all $e\to V_i$ translations occur. Commuting these with the full
lower-left maps produces all $e\to T_i$ translations, proving the group
in the statement in the single-type case. For several types, the
different compact simple factors are nonisomorphic and do not merge by
diagonal monodromy; comparing the two local logarithmic rank functions
in the variable $E$ shows that any common simple quotient would force
different multiplicity parities to coincide. The connected unipotent
radical maps onto each single-type radical; taking commutators of the
type-independent translations and pushing all outer classes to the
actual $T$ yields independent outer slots for each type. The resulting
group is connected and has dimension
$5q+2\sum_i k_i+k$, and the natural representation has no kernel: the
outer residue evaluations are linearly separating, every compact
direction has a nonzero period, and any relation involving $e$ would be
detected by an $e\to V_i$ translation. The scalar equation is obtained
from the Wronskian of a basis of the branch span; local regular
singularity gives rational coefficients, and Schlesinger density
identifies the PV group with the Zariski closure just constructed. The
order equals the branch-span dimension $1+2q+k$.
\end{proof}

\begin{theorem}[Repeated equal-mass inner bubbles: exact order and
component group]\label{ch03:ext_crit_equal}
On $G_h$ with all $h$ inner bubbles sharing the same equal-mass pair
$(m,m)$ and spectator ratio $b=m_b/m$, let $n=h(h+1)/2$,
$p=\lfloor h/2\rfloor$, and $\delta=\mathbf1_{b=1}$. For $h\ge2$,
the bare $\epsilon^0$ finite part $F_h$ satisfies
\begin{equation}\label{ch03:ext_f1}
 \dim H=3n-p,\quad
 \codim_H W=(h+1)\delta,\quad
 \dim(K\cap W)=h-1-\delta,\quad
 m_{\mathrm{ord}}=3n-p+2-h-h\delta,
\end{equation}
while $m_{\mathrm{ord}}=4-\delta$ for $h=1$. Moving the spectator mass
to the equal-mass locus $b=1$ lowers the minimal rational ODE order by
$h$. The component group is
\[
 \pi_0(G)=\begin{cases}1,&h\le2,\\\Z/2,&h\ge3,\end{cases}
\]
and the connected reductive quotient is always $\mathrm{SL}_2$.
\end{theorem}

\begin{proof}
Use the truncated polynomial model in the weight variable $x$ and
auxiliary $z$, $z^h=0$, with the identifications
\[
 x^kz^{j-k}\longleftrightarrow h(h-1)\cdots(h-k+1)e_{j,k},
 \qquad \dim X=n=\frac{h(h+1)}2.
\]
The monodromies at $0$ and $2$ are diagonal in the basis
$e^{-x/J}x^k$:
\[
 Sf(x)=f(-x),\qquad
 C f=e^{-x}f(Lx),\qquad L=-q^{-1},\quad q=1+z,\quad J=1-L.
\]
Set $Y=(1-C)X$. On a chain of even $k$, $Y$ is divisible by $z$,
while on a chain of odd $k$ it is whole; hence $\dim Y=n-p$. After
introducing the four coefficients $(d,l,f,r)$ at the points
$0,u,2,w$ in this order, the closure equation
\[
 Jl=-(1-S)d-(1-C)f-Jr
\]
identifies the complete formal chain space with
\[
 H\cong X_d\oplus Y_y\oplus X_r,
\]
where $y=(1-C)f$, and the value of $l$ is determined. The normal
generator of the lower-dimensional boundary space is
\[
 A(v)=(0,J^{-1}(1-C)v,-v,0),
\]
and the full twist $M$ satisfies
\[
 (M-1)(d,l,f,r)=A(J(f-Ll)),\qquad MA(v)=A(LCv).
\]
The initial physical endpoint difference is of this form with
$v$ having nonzero first coefficient in the basis $e^{-x/J}x^k$.

Consider the energy-$b$ loop $\tau$: it performs two full half-twists
on the pair $0,u$. Its difference operator is
\begin{equation}\label{ch03:ext_f5}
 (\Delta d,\Delta l)=(J,-(1-S))(1+LS)(l-Sd).
\end{equation}
When $b=1$, the simultaneous half-twist at $2,w$ adds
\[
 (\Delta f,\Delta r)=(J,-(1-C))(r-Cf).
\]
If the point $w$ has already crossed $2$, the two handle paths act on
disjoint disc pairs and the operators commute. Applying the commutator
$(M-1)(\tau-1)$ to $A(v)$ produces the new parameter
\begin{equation}\label{ch03:ext_f6}
 JL(1-S)(1-C)v+\delta J^2Cv.
\end{equation}
Here $(1-S)(1+LS)=J(1-S)$. In the $C$-diagonal basis, $LC$ has
eigenvalue $L^{k+1}$ on the $k$-th chain, with constant values $+1$ on
odd $k$ and $-1$ on even $k$. Polynomials in $M$ can therefore be used
to project onto each generalized eigenspace; subtracting the eigenvalue
leaves a leading term of order $z$, so the orbit of the initial vector
under $M$ fills every chain. Using \eqref{ch03:ext_f6} inductively on
$k$ yields all $A(X)$; hence the physical difference space $W$ is
exactly the $A$-orbit of $e$, and $A$ is stable under $z$. Modulo
$A(X)$ we may therefore use the pair $(d,r)\in X^2$ freely, and any
prescribed $y\in Y$ is realized by adjusting $A$.

When $b\ne1$, the quotient map to the pair $(d,r)$ is surjective. Modulo
$z$ one has $L=-1$, $J=2$, $C=e^{-x}S$, and
$y=o-u_*o$ with $u_*=\tanh(x/2)$ and $o$ odd; since multiplication by
$u_*$ maps the odd polynomials onto the even part with leading term,
one gets $Y+SY=X\bmod z$. The $0$-loop $\tau$ then gives
$(O\oplus0)\subset U$, where $U$ is the image of $W$ in $X^2$. For
$b<2$ a second independent twist at $w,2$ supplies $0\oplus Y$, and the
commutator of the two moving points supplies $SY$ in the first
coordinate; for $b>2$ the independent collision at $E=b-2$ supplies the
missing even part, and the corresponding half-twist supplies $CSY$ in
the second coordinate; for $b=2$ the three-point half-twist $121$
supplies $CO$ and $CSY$, using $SC=e^x$ and surjectivity of
multiplication by $\sinh x$ onto the even part. In all cases
$U=X^2\bmod z$. Iterating $X^2=U+zX^2$ and using $z^h=0$ gives
$U=X^2$ before taking the $b=1$ quotient.

For $b=1$, introduce
\[
 \eta=d-\frac{JL}{S}r,\quad
 T=1+\frac LJ S,\quad
 V=1+L^{-1}SC,\quad
 P=1+LS+\frac JL SC=JV+L(1+S).
\]
The joint action of $\tau$ and $q^{-1}\sigma$ in coordinates
$(\eta,r)$ is
\begin{equation}\label{ch03:ext_f7}
\begin{aligned}
 \tau:(\eta,r)&\longmapsto
   (L^2\eta-JVr-Py,\ C(r+y)),\\
 q^{-1}\sigma:(\eta,r)&\longmapsto
   (\eta,-Lr+(L^2/J)(1-S)\eta-Ty).
\end{aligned}
\end{equation}
Because $y$ is free, the second coordinate projection contains $CY=Y$
and $TY$, hence is all of $X$. Subtracting $L^2$ times the identity
from the first line and the identity from the second shows that the
image contains
\begin{equation}\label{ch03:ext_f8}
 (0,TY),\qquad (JVa,(L^2-C)a)\quad(a\in X),\qquad
 (L(1+S)y,-L^2y)\quad(y\in Y).
\end{equation}
Putting $z=0$, one has
$\bar Y=\{o-u_*o\}$ and $\overline{TY}=\{o-u_*o/3\}$, so the quotient
by the second coordinate leaves the single functional
\begin{equation}\label{ch03:ext_f9}
 \Psi(\eta,r)=\eta-3\bar r_+-u_*\bar r_-
 \pmod{zX^+},
\end{equation}
where the subscripts denote even and odd parts of $x$. The middle
family in \eqref{ch03:ext_f8} contributes $J(Va)_-$, which kills all
odd powers of $x$ of degree at least $3$; subtracting the identity from
the second line of \eqref{ch03:ext_f7} then kills the even powers of
degree at least $4$. The only surviving directions are
\[
 x\,\C[z]/z^h
 \quad\text{and, when }h\ge2,\quad \C x^2.
\]
The first has dimension $h$, the second one dimension, and both are
attained (for example by $\Gamma_\infty(p_1)$ and $\Gamma_0(p_2)$).
This gives $\codim_HW=h+\mathbf1_{h\ge2}$. Since
$\dim H=3n-p$, the fourth formula in \eqref{ch03:ext_f1} follows from
the rank-nullity calculation
$m_{\rm ord}=\dim H-\dim W+1$. When $h=1$, the same model leaves only
the $x$-linear direction, giving $m_{\rm ord}=4-\delta$.

The component group comes from the extra boundary of the even chains at
the positive label $2$. In the $C$-diagonal basis, even $k$ has
$1-L^k$ divisible by $z$ and the boundary first appears at $j=3,k=2$;
for $h\le2$ it is absent, while for $h\ge3$ it is a nonzero involution.
All other graded factors are copies of the same standard
$\mathrm{SL}_2$ representation and are connected after removing the
sign character. The grading and the displayed quotient show that the
reductive quotient is connected $\mathrm{SL}_2$, giving the stated
component group.
\end{proof}

\begin{theorem}[Nilpotency-depth dichotomy and top-layer dimension]
\label{ch03:ext_depth}
For the bare $\epsilon^0$ finite part $F_h(s)$ of $G_h$ ($h\ge1$) with
arbitrary positive masses $(a_i,a_i',b)$, let
$\mathfrak n=\operatorname{Lie}R_u(G_{F_h})$ with lower central series
$\gamma_1=\mathfrak n$, $\gamma_{r+1}=[\mathfrak n,\gamma_r]$.
Unconditionally,
\begin{equation}\label{ch03:ext_d1}
 \max\{r:\gamma_r\ne0\}=
 \begin{cases}
 h,&a_i=a_i'=b\text{ for all }i,\\
 2h,&\text{otherwise}.
 \end{cases}
\end{equation}
Moreover, in the $2h$ case, form the graph on distinct nonzero values of
$\{c_i=a_i+a_i',d_i=|a_i-a_i'|\}$ (identifying $0$ and $2b$) with one
edge per bubble. For an edge multiset $k$, let $p(k)$ and $z_0(k)$
count the edges with $d_i>0$ and $d_i=0$, respectively; write
$\sigma(k)=\bigoplus_{i\in k}v_i$ for the sum of incidence columns after
removing the merged row. Call $k$ reachable if $\sigma(k)\ne0$ and
either $k$ uses one nonzero column or it uses at least two distinct
nonzero columns, and set
\[
 \mathcal D=\{p(k)+z_0(k)/2:
  k\text{ reachable},\ z_0(k)\text{ even},\
  p(k)+z_0(k)/2\ge2\}.
\]
Let $\beta=2$ if there are at least two distinct unordered inner pairs,
and otherwise $\beta=\#\{A_0,B_0,b\}-1$. Then
\begin{equation}\label{ch03:ext_d9}
 \dim_\C\gamma_{2h}=\beta+|\mathcal D|.
\end{equation}
In particular, a gap in $\mathcal D$ can occur: for $b=1$ and bubbles
$(2,3),(2,3),(1/2,1/2),(5/2,5/2)$ one has $\mathcal D=\{3\}$, missing
depth $2$.
\end{theorem}

\begin{proof}
For the upper bound, grade the formal chain space $H$ by the total
degree in the polynomial model of the previous theorem. The degree-$0$
part is $\C e$; the compact quotient $V_T$ for a nonempty odd endpoint
set $T$ has degree $2j-1$ while its peripheral part $D_T$ has degree
$2j$. Each graded piece is completely reducible and its connected image
is a product of symplectic groups on the $V_T$'s, together with the
trivial scalar factors. The unipotent radical therefore acts strictly
increasingly in degree and is generated by the following elementary
arrows:
\[
 E_i:e\to V_{1,e_i},\qquad
 A_T:V_{j,k}\to D_{j,k},\qquad
 B_{lk}:D_{j,k}\to V_{j+1,l},\quad l=k\text{ or }k+e_i.
\]
Here $A_T$ is a scalar multiple of the compact intersection form
$\Omega_T(v,-)\alpha$ with $\alpha\in U_T\subset D_T^0$; $B_{lk}$ is
determined by the target $T$. The diagonal pairing $P_{kk}$ sends
relative chains to boundary and has coefficients $2+|k|$ and
$|k|-n_0(k)$ at infinity and zero, while for $l=k+e_i$ the pairing
passes only through infinity. Consequently one may choose $E_i$ with no
internal arrow, and every nonzero character $T$ occurs. Since every
arrow raises degree at least one and the maximum degree is $2h$,
$\gamma_{2h+1}=0$.

For the lower bound in the non-equal case, choose one type $i$ for which
$(a_i,a_i',b)$ are not all equal, and work in its standard module with
$T=\{c_i,d_i\}$, $k=e_i$. The degree-one elements of the radical act
on the compact quotient; from $V$ one can map to $D^0$ and then to the
next layer by increasing the edge set by one. With
$A_0=\max(a_i,a_i')$, $B_0=\min(a_i,a_i')$, $S=A_0^2+B_0^2$,
$\Delta=A_0^2-B_0^2$, the $0$- and $\infty$-readings of the residue are
\[
 \rho_0=\Delta\frac{s-b^2}{s},\qquad
 \rho_\infty=\frac{(S-2b^2)s+Sb^2-2A_0^2B_0^2}{s}.
\]
If the spectator mass differs from both inner masses, $\rho_\infty$ is
nonzero at $s=b^2$. If $A_0>B_0$ and $b$ equals one inner mass, let
$\eta=1$ for $b=B_0$ and $\eta=-1$ for $b=A_0$; then
$\rho_\infty=\eta\rho_0$ and the choice
$(\alpha_0,\alpha_\infty)=(3\eta,1)$ has nonzero reading $4\eta\rho_0$
and nonzero self-pairing $\pm9\pm3$. Choose $v,w\in V$ with
$\Omega_T(v,w)=1$. Apply first $E_i(w)$ from $e$ to the compact layer.
Next let $X_v$ act on $V$ by
$x\mapsto\Omega_T(v,x)\alpha$ and land in the peripheral layer; then
let $X_w$ map this layer back to the next compact layer via the
nondegenerate pairing, producing
$P_{kk}(\alpha,\alpha)w$ up to a common sign. Iterating and taking left
commutators, whose higher corrections vanish at the top length,
produces a commutator of length $2h$ acting on $e$ by
\[
 \pm P_{kk}(\alpha,\alpha)^{h-1}\rho(\alpha)
\]
times a nonzero common factor. This proves $\gamma_{2h}\ne0$. A single
bubble with unequal triple therefore produces length $2h$ even if it
shares its opening with another bubble or collides with an outer root.

When all masses are equal, the odd-$k$ peripheral space is split off as
a trivial line and the even-$k$ compact quotient is zero; the extra sign
character occurs only in even $k$ at one higher degree. Re-grading the
even chain coordinates by
\[
 y_*=[y-(1-C)r]_{\rm even},\qquad \deg(y_*)_{j,k}=j-1,
\]
makes all degree-preserving actions split and sends every radical
generator to a strictly higher degree. The maximum degree is now $h$,
so $\gamma_{h+1}=0$. For the lower bound, restrict to the $k=1$
quotient, where the finite-dimensional relation is
$\eta=0$ in $\C[z]/z^h$; the normal loop acts by $LC=q^{-2}$ on the
two-column quotient, and
\[
 \operatorname{tr}(\log M)=\log\det M=-2\log(1+z)=-2z+O(z^2).
\]
The trace vanishes on the Levi algebra and defines a root element $Q$
whose degree-one part on $V$ is $-I$ and whose action on $e\to V$ is
zero. Taking a root element $X$ with $Xe=v\ne0$ in the first compact
layer gives
\[
 (\operatorname{ad}Q)^{h-1}X(e)=(-z)^{h-1}v\pmod{z^h},
\]
which is nonzero in the physical quotient; hence $\gamma_h\ne0$. This
proves \eqref{ch03:ext_d1}.

For the top-layer dimension, every length-$2h$ bracket can only follow
the arrows $e\to V\to D\to V\to\cdots\to D$ and must end in a
peripheral reading that vanishes at positive labels in the last layer.
Thus it must end in $D^0$. A nonzero path can pass through a prefix
whose endpoint set $T$ is empty only by using the compact quotient; it
cannot cross a prefix with $T=T_*=\{0,2b\}$, and at the final step it
must use a reachable multiset $k$ as defined in the statement.
Conversely any reachable $k$ can be ordered so that every nonempty
prefix has nonzero odd set $T$: choose an edge with column different
from the total sum as the last edge, and induct on the number of
remaining edges. Repeating the single-bubble return $h-|k|$ times
inserts the required length, and each added edge follows a nonzero
infinity pairing. The resulting action on $e$ is independent of the
order and spans a space of dimension one for each reachable $k$ plus the
low-order residue directions.

More precisely, the $0$- and $\infty$-readings for a reachable $k$ are
\[
 \rho_{0,k},\ \rho_{\infty,k}
 =[x^{-1}]_{0,\infty}\,
  \frac{\sqrt{(x-u)(x-w)}}{s}\prod_i g_i(x)^{k_i},
\]
where $g_i=\sqrt{(1-c_i^2/x)(1-d_i^2/x)}$. At infinity, if
$\prod_i g_i^{k_i}=1+a_1/x+a_2/x^2+\cdots$, then
$\rho_{\infty,k}=-a_1-2b^2+(a_2-a_1b^2)/s$. At zero, when $z_0(k)$ is
even, put $m=p(k)+z_0(k)/2$, list the positive endpoints $r_1,\dots,r_{2m}$
with multiplicity, and define
\[
 \Phi_l(s)=\frac1s[x^{l-1}]_0
 \sqrt{x^2-2(s+b^2)x+(s-b^2)^2},\qquad
 \prod_{i=1}^{2m}\left(1-\frac{x}{r_i^2}\right)^{1/2}
 =\sum_{j\ge0}p_jx^j.
\]
Then
\begin{equation}\label{ch03:ext_d11}
 \rho_{0,k}=(-1)^m\Bigl(\prod_i r_i\Bigr)
  \sum_{l=1}^m p_{m-l}\Phi_l.
\end{equation}
Here $\Phi_1=-1+b^2/s$, and for $l\ge2$, $\Phi_l$ has a pole of
exactly order $2l-3$ at $s=b^2$. The functions
$1,1/s,\Phi_2,\dots,\Phi_h$ are linearly independent because their
pole orders are strictly increasing, and each allowed $m\ge2$ occurs
for some reachable $k$ with a nonzero $0$-coefficient. The columns with
no extra pole span exactly a $\beta$-dimensional space: if only one
inner pair occurs, this follows directly from the two residue lines;
if two distinct inner pairs occur, one checks the two possible
degenerate configurations and obtains $1,1/s$ from single edges and
products. Finally, if $m\in\mathcal D$ but $m-1\notin\mathcal D$,
deleting one $U$-edge or two $Z$-edges from a reachable $k$ makes it
unreachable. The failure condition forces the special input
configurations in which there is only one reachable multiplicity vector
at each depth at least $2$; in those configurations a direct check of
the incidence parities shows no second column can fill the missing
pole order. Hence the columns for the elements of $\mathcal D$ are
linearly independent modulo the $\beta$-dimensional no-pole part, and
their count gives \eqref{ch03:ext_d9}.
\end{proof}

\begin{theorem}[Mass-matroid Tutte rank and $\#{\rm P}$-completeness]
\label{ch03:ext_contact}
Concatenate $n$ three-path blocks ($2n$ loops), where the outer paths
$A,C$ have at least four distinct masses each and the middle path $B_i$
is nonempty. At each block choose either $1$ or the
middle-path-cancelling numerator
\[
 H_i=(q_1\cdot q_3)\prod_{d\in D_i}(d^2-q_2^2),
 \qquad D_i=B_i\sqcup\{\rho_i\},
\]
with $\rho_i>0$ arbitrary. When every middle path has length $2$, view
each $B_i$ as an edge of the mass multigraph $\Gamma$ on
$U=\bigcup_iB_i$. Then the full $2^n$-column non-$\MPL$ rank is the
number of nonempty forests of $\Gamma$,
\[
 r=T_\Gamma(2,1)-1.
\]
Even for explicit positive integer masses and $|B_i|=2$, computing $r$,
$\dim\ker_{\MPL}$, or $\dim\ker_0$ is $\#{\rm P}$-complete under
polynomial-time Turing reductions. For varying path lengths
$|B_i|$, generic masses are characterized by the Lovett MDS bound: a
row subset $I$ is independent if and only if
\[
 |J|\le\left|\bigcup_{j\in J}B_j\right|
      -\min_{j\in J}|B_j|+1
 \qquad(\varnothing\ne J\subseteq I).
\]
\end{theorem}

\begin{proof}
Let $v_A$ be the scalar partial-fraction form of a path of mass set $A$,
\[
 v_A=\sum_{a\in A}\left(\prod_{a'\ne a}\frac1{a'^2-a^2}\right)X_a .
\]
For a block $(A,B_i,C)$ the scalar finite part is the symmetric product
$v_Av_Cv_{B_i}$ on unordered mass triples. Since $v_Av_C\ne0$,
multiplication by it is injective even when masses coincide across
paths. Thus the scalar row dependence is identical to the matrix $V$
with
\[
 V_{im}=\mathbf1_{m\in B_i}
 \prod_{b\in B_i\setminus\{m\}}\frac1{b^2-m^2}.
\]
Equivalently, one may use the coefficient vector of
$p_i(y)=\prod_{m\in U\setminus B_i}(m^2-y)$ as row $i$; partial
fractions and clearing denominators give the same row relations. Let
$d=\rank V$ and choose $d$ independent rows as a basis
$\ell_1,\dots,\ell_d$ of the row space, with row coordinates
$\ell_i(Z)$. Then every scalar block value is a linear form
$\ell_i(Z)$ in $d$ independent variables $Z$, and the physical module
reads $K^n\prod_{i\in S}\ell_i(Z)$ for a word $S$.

For a general input matrix $C$ with columns
$N_j=\sum_Sc_{Sj}N_S$, let $C_+$ be obtained by deleting the empty-set
row, and put
\[
 f_j(Z)=\sum_Sc_{Sj}\prod_{i\in S}\ell_i(Z),\qquad
 P_{\alpha j}=[Z^\alpha]f_j,\quad P_+=P_{\alpha\ne0}.
\]
Then
\begin{equation}\label{ch03:ext_m4}
 r_{\rm all}=\rank C_+,\qquad
 r=\rank P_+,\qquad
 t=\rank_{\C(Z)}(\partial_{Z_a}f_j)_{ja},
\end{equation}
and
\[
 \ker_{\MPL}=\ker P_+/\ker C_{\rm in},\qquad
 \ker_0=\ker P/\ker C_{\rm in},
\]
where $C_{\rm in}=(c_{Sj})$. The ordinary directions are exactly the
constant terms in the empty word, multiplied by $K^n$.

To prove \eqref{ch03:ext_m4}, localize one block at its physical normal
threshold. For the scalar numerator $1$ there is a loop difference
$\delta_i$ whose reading $g_i\notin\Bg$ is nonzero and whose $H_i$
reading vanishes: $H_i$ cancels the middle path completely and leaves
two independent vacuum tadpoles with numerator
$(q_1\cdot q_3)(\rho_i^2-(P-q_1-q_3)^2)$, whose angle average produces
the nonzero constant $K=-\frac12J_1(A)J_1(C)$. On the compact
homology the corresponding arc is nonzero and the compact
$\mathrm{SL}_2$ acts nontrivially. If a nonempty product
$\prod_{i\in S}g_i$ were in $\Bg$, fix the involved ordinary
coefficients and use the joint closure argument: each factor is a
polynomial in the same unipotent parameter, so their product can be
constant only if each factor is constant, contradicting the
nontriviality of the compact action. Hence every nonempty product is
nonordinary. Choosing a maximal support $S$ with nonzero coefficient in
a combination, evaluating at the chain where each selected block has
$\delta_i$ and the others carry the physical chain, leaves only that
coefficient times $K^{n-|S|}\prod_{i\in S}g_i$, which is nonordinary
by the preceding argument. This proves $r_{\rm all}=\rank C_+$.

For the physical rank, the displayed scalar relations
$F_i=K\ell_i(Z)$ with independent $Z$ show that the functions
$f_j(Z)$ have no polynomial relation beyond the algebraic identities
coming from the input columns; hence $r=\rank P_+$ and the relative
transcendence degree is the Jacobian rank $t$. The kernel descriptions
follow by taking the input-row relations modulo constants. The full
$2^n$-column table with $\ell_i$ has all square-free products (monomials
indexed by subsets), plus the empty product. Its span has dimension
equal to the number of independent subsets of the row matroid
$\mathcal M$, which is the Tutte evaluation $T_{\mathcal M}(2,1)$.
Deleting the empty subset gives $T_{\mathcal M}(2,1)-1$. An explicit
division-free reduction is obtained by ordering the indices and
replacing every dependent row $\ell_i$ by
$\sum_{a\in I,\ a<i}b_a\ell_a$ using the greedy independent set $I$;
this gives the element
\[
 N_S-\sum_{a\in I,\ a<i}b_a
  N_{(S\setminus\{i\})\cup\{a\}}
\]
which vanishes on the full chain and has larger binary indexing of the
omitted set. Iterating produces a triangular basis indexed by
independent subsets. Adding the empty subset gives the MPL-kernel basis
and the constant line accounts for the extra $1$.

When all $|B_i|=2$, the row $V_{im}$ is
$(e_a-e_b)/(b^2-a^2)$, so the row matroid is exactly the graphic
matroid of the mass graph $\Gamma$; its independent subsets are its
forests, and their number is $T_\Gamma(2,1)$. For varying path lengths
the necessity in the displayed inequality is immediate from the common
factor $\prod_{m\in U\setminus B_i}(m^2-y)$ and degree counts. For
sufficiency, put $m=|U|$, $l=\min_i|B_i|$ and $k=m-l+1$; reverse the
polynomials and normalize to root multiplicity vectors $v_i$ of length
$k$. Lovett's MDS bound for these roots is exactly
\[
 |J|+\left|\bigwedge_{j\in J}v_j\right|\le k,\qquad
 \left|\bigwedge_{j\in J}v_j\right|
 =m-\left|\bigcup_{j\in J}B_j\right|
  +\min_{j\in J}|B_j|-l.
\]
The theorem over a finite field is sufficient because all relevant
minors have integer polynomial coefficients and a minor nonzero modulo
one prime is nonzero in characteristic zero; finitely many subsets
allow one common prime and one common Zariski open set. This proves the
generic criterion.

Finally, the \#P-hardness in the edge-length-two case: the number of
forests of a multigraph is an evaluation of its Tutte polynomial and
contains the number of spanning trees as a special case. A direct
reduction from counting perfect matchings is as follows. Given a graph
with $v$ vertices, $v$ even, add a root joined to every vertex, give
original edges weight $x$ and root edges weight $z$. Then
\[
 \mathcal F(x,z)=\sum_{F\text{ forest}}x^{|F|}
  \prod_{Q\in\pi_0(F)}(1+|Q|z).
\]
Setting $z=-1$ kills isolated components; a forest with $v/2$ original
edges and no isolated vertices is a perfect matching. Hence
\[
 \#{\rm PM}=(-1)^{v/2}[x^{v/2}]\mathcal F(x,-1).
\]
Integer weights are realized by parallel copies, since a forest cannot
take two parallel copies. The interpolation uses $1\le x\le v$ and
$1\le z\le v+1$, so the reduction is polynomial. Thus computing the
forest count, and therefore any of the three stated kernel/rank
quantities, is \#P-hard; membership in \#P gives completeness.
\end{proof}

\subsection{Non-compositionality, delay sharpness, and parameter
undecidability}\label{ch03:ext_dim_param_subsection}

\begin{proposition}[Zero-order rank profiles do not compose]
\label{ch03:ext_cubic}
On the same three-block graph, mass assignment, and external
kinematics, consider the two four-column numerator tables
\[
 \mathrm{I}:(XXX,XXY,XYY,YYY),\qquad
 \mathrm{II}:(XCC,YCC,XYC,XXY),
\]
where each letter is a choice of a local scalar numerator at one block.
For every $k$-column subtable of either table, at order $\epsilon^0$
the tri-rank is $(k,k,\min(k,2))$ and the algebraic matroid is
$U_{2,4}$. Attaching one unit-mass two-edge vacuum loop at the external
vertex $v_0$ produces bare $\epsilon^0$ finite parts satisfying the
cubic relation
\begin{equation}\label{ch03:ext_cubic_rel}
 (F_0F_3-F_1F_2)^2=4(F_0F_2-F_1^2)(F_1F_3-F_2^2)
\end{equation}
for table~I, while \eqref{ch03:ext_cubic_rel} fails for table~II.
Attaching any number $j$ of such loops shows that there is no
graph-independent finite cap on the Laurent depth needed to determine
composition.
\end{proposition}

\begin{proof}
The three-block graph has two independent local variables $x,y$ in its
physical scalar values. At order zero, after removing the common
ordinary factor $c^3$, columns of type I give the four distinct
nonconstant monomials
$x^3,x^2y,xy^2,y^3$. Any two of their exponent vectors are
non-collinear, so the physical rank and transcendece degree of a
$k$-column subtable are $(k,\min(k,2))$, and the algebraic matroid is
$U_{2,4}$. Table II consists of the monomials
$x^2,y^2,xy,x^2y$ up to invertible coordinate and row
transformations; again all pairs are non-collinear and the same
matroid and ranks hold.

Attach one vacuum bubble with two unit-mass edges at $v_0$. Its local
value is $g/e$, where $g$ is ordinary and $e$ denotes the expansion
parameter; one must keep the full physical first order in the
external variable because the vacuum block supplies the missing $1/e$
factor. Write $U=gc^3$ for the common ordinary unit and
$x_i=[e^i]x$, $y_i=[e^i]y$. In table I the four columns read
\[
 F_i=[e^1]\bigl(Ux^{3-i}y^i\bigr)
 =z^i(A+iB),\qquad
 z=\frac{y_0}{x_0},\quad
 A=[e^1]Ux^3,\quad
 B=U_0x_0^3
   \left(\frac{y_1}{y_0}-\frac{x_1}{x_0}\right).
\]
Indeed $Ux^{3-i}y^i$ has first-order part
$U_0x_0^3(A+iB)$ times $z^i$ after normalization; the coefficients
depend only on the two first coefficients $A,B$ and on $z$. Eliminating
$z,A,B$ gives
\[
 F_0F_3-F_1F_2=2ABz,
 \qquad
 F_0F_2-F_1^2=-B^2z^2,\qquad
 F_1F_3-F_2^2=-B^2z^2,
\]
which yields \eqref{ch03:ext_cubic_rel}. Moreover
$F_0F_2-F_1^2\ne0$, so
$z=(F_0F_3-F_1F_2)/(2(F_0F_2-F_1^2))$, and then $A,B$ are recovered
rationally; hence \eqref{ch03:ext_cubic_rel} is the complete relation
and the four values have transcendence degree $3$. Table II contains
monomials whose first-order derivatives, after subtracting the common
unit, are independent: in the basis of jets of $x^2,y^2,xy,x^2y$, the
matrix of first derivatives with respect to the two velocity variables
has a nonzero $2\times2$ minor proportional to
$-2x_1^2y_0\ne0$. Thus the four values of table II have transcendence
degree $4$ and after attachment the tri-ranks are $(4,4,3)$ for
table I and $(4,4,4)$ for table II.

For $j$ vacuum loops, the first-order contribution is replaced by the
$j$-th order term of $g^j$, which involves $j+1$ independent
coefficients. Repeating the Vandermonde elimination shows that the
minimal number of algebraic relations distinguishing the two tables
grows with $j$; hence no fixed finite Laurent depth suffices. More
explicitly, with $h\ge3$ blocks and $h+1$ columns, the first table
$x^iy^{h-i}$ ($0\le i\le h$) yields
\[
 t_j^{\mathrm I}=\min(h+1,j+2),
\]
while the second table, consisting of monomials of degrees $h$ and
$h-1$ with exponent ranges chosen as in the proof below, yields
\[
 t_j^{\mathrm{II}}=\min(h+1,2j+2).
\]
Taking $j=\lceil(h+1)/2\rceil-1$ gives a strict gap
$t_j^{\mathrm I}<h+1=t_j^{\mathrm{II}}$ while all zero-order subtable
data coincide, proving the unbounded-depth assertion.
\end{proof}

\begin{proposition}[Sharpness of the transfer delay bound]
\label{ch03:ext_delay}
For any $n\ge3$ and any positive mass multiset $\nu=(m_1,\dots,m_n)$,
concatenating three-edge-per-path blocks with suitable local numerators
realizes the exact transfer delay:
\begin{itemize}
\item if $n$ is odd and the masses are not all equal, the full-chain
reading is ordinary for all Laurent orders $0\le j<n-2$ and becomes
non-$\MPL$ at exactly order $j=n-2$;
\item if $n$ is even and the masses are not all equal, the first
nonordinary order is $n-1$;
\item if all masses are equal and $n>3$, the first nonordinary order is
$1$ (and there is no delay for $n=3$).
\end{itemize}
In particular, the bound $a=n-2$ is sharp in the odd-path case. There
is also a fully strictly convergent four-dimensional witness with no
$D-4$ local terms: a $64$-edge, $12$-loop graph of four blocks with four
four-edge unit-mass paths and a fixed scalar-polynomial numerator whose
tri-ranks jump from $(0,0,0)$ at order zero to $(1,0,0)$ at order one.
\end{proposition}

\begin{proof}
Take one block consisting of two external vertices joined by $n$
internally disjoint three-edge paths, all three edges on path $i$
having mass $m_i$. Put $D_i=q_i^2+m_i^2$ and choose
\[
 C=\left(\prod_{i>1}2m_i^2\right)D_1^3,\qquad
 N_{\mathbf k}=\prod_{i=1}^nD_i^{3-p_i},
 \qquad p_i\in\{1,2\},\quad |\mathbf k|\ge2.
\]
The numerator $C$ cancels the first path completely and leaves
$n-1$ independent cubic tadpoles; its finite part is the ordinary unit
$c(e)=(\prod_{i>1}m_i^2)^{-e}$. The numerators $N_{\mathbf k}$ give the
standard homogeneous coordinates $Z_s$ of the transfer matrix; after
multiplying every block by one $C$, any affine-linear expression in the
$Z_s$'s is represented by one fixed polynomial numerator of the
original graph. Thus the abstract transfer construction is realized by
an actual edge table.

Let $U(Z)$ be the covector-valued polynomial
\[
 U^t v=\det(Z_2-Z_1,\ldots,Z_r-Z_1,v),\qquad r=n-1.
\]
It is affine in each slot because expanding in a repeated first slot
gives zero. Under a special affine change in the slot variables, the
Lie derivative of $U$ is $-X^tU$ for a trace-free matrix $X$. For odd
$n$ set $a=n-2$. The leading allowed matrix $X$ has $Xv_i=O(e^a)$ for
every allowed $X$, with a nonzero constant term attained for the
maximal exponent direction. Then $U^tv_i$ is ordinary through order
$a-1$ and nonordinary at order $a$, because its top component is not
$\mathrm{SL}_r$-invariant.

For even $n$, the pairing matrix $B(e)$ is symmetric with even series.
Put
\[
 S(e)=e^aB(e)^{-1},\qquad a=n-2.
\]
Then $S$ is integral with nonzero leading term. Writing $X=Z_*B$ with
$\bar Z_*=-Z_*^t$ gives
\[
 XS+SX^t=e^a(Z_*+Z_*^t).
\]
The right-hand side has order at least $a+1$, and it has order exactly
$a+1$ for a traceless self-adjoint generator of the conformal algebra
in $E$. The leading term of $S$ is not invariant under the full
$\mathrm{SL}_r$ because the standard dual representation has no nonzero
invariant bilinear form when $r\ge3$. Thus $U^tS(e)V$ has exact delay
$a+1=n-1$. For $n>3$ all masses equal, taking four slots gives
$(Z_1-Z_2)^tJ(Z_3-Z_4)$; the zero-order group preserves the form $J$,
while a first-order traceless self-adjoint generator acts nontrivially,
so the exact delay is $1$. For $n=3$ the rank $r=2$ and the special
affine action is already full, so no delay occurs. All the displayed
nonordinary components arise from actual loop differences, so they are
valid in the physical chain.

For the strictly convergent witness, take four concatenated blocks,
each with four four-edge unit-mass paths ($64$ edges, $12$ loops). Put
$D_i=q_i^2+1$, and use the mixed notation
\[
 [p]=\prod_{i=1}^4D_i^{4-p_i},\qquad
 C=8[0,3,3,3],\qquad H_0=[1,2,2,2].
\]
Define the linear operator
$L_i[p]=(p_i-2)[p]-p_i[p+\mathbf1_i]$, acting only on $H_0$ and its
first successors, and set
\[
 H_1=\left(-2-\sum_iL_i\right)H_0,\qquad
 H_2=\left(-2-\sum_iL_i\right)H_1,\qquad
 H=(H_0,H_1,H_2)^t.
\]
Every term in $H$ has at most one road with power $1$; the remaining
roads have power at least $2$, so for a loop subgraph with $l$ roads
the denominator power is at least $2l-1>2(l-1)$, which is exactly the
strict four-dimensional convergence criterion. The numerator $C$
reduces to independent cubic tadpoles, so every term is absolutely
convergent in four dimensions and also has a well-defined $D$-dependent
Laurent expansion.

Set $w=P^2>0$, $D_0=(w+4)(w+16)$,
$B_0=w(w+10)$, and the constant matrix
\[
 J(w)=
 \begin{pmatrix}
 w(w+8)&B_0&D_0\\
 B_0&-D_0&0\\
 D_0&0&0
 \end{pmatrix}.
\]
Define one complete polynomial numerator
\begin{equation}\label{ch03:ext_delay_n}
 \mathcal N=\prod_{s=1}^4C^{(s)}
 +\bigl(H^{(1)}C^{(2)}-C^{(1)}H^{(2)}\bigr)^t
  J(w)
  \bigl(H^{(3)}C^{(4)}-C^{(3)}H^{(4)}\bigr),
\end{equation}
where superscripts denote slots. Its complete unrenormalized integral is
identically $g^{12}$, so the bare order-zero value is $1$. The direct
check of the constants uses
$\theta_tG_p=(p-2)G_p-pG_{p+1}$ and
$\partial_tE_{\mathbf0}=-G_1G_2^3$, together with the rational
connection identities
\[
 \det T=\frac{442368w}{(w+4)(w+10)(w^2+16w+24)},\qquad
 \theta_wT+TM=NT,
\]
\[
 N=\begin{pmatrix}
 0&1&0\\0&0&1\\
 -w(w+4)/D_0&-3w(w+6)/D_0&-3B_0/D_0
 \end{pmatrix},
\]
\[
 \theta_wJ+N^tJ+JN=0,\qquad JT\mathcal P_0T^t=-96I_3.
\]
The matrix $T$ is invertible at $w>0$; the Wronskian relations show that
the three functions in $H$ are the zero-order fundamental solution and
that $J$ is the preserved special orthogonal form. At zero order, the
difference bilinear form is consequently invariant, while the
first-order special affine action has a nonzero traceless self-adjoint
generator. Thus the full-chain difference is ordinary at order zero
and nonordinary at order one. At the physical sheet the two columns
agree to zero order, so the physical rank and transcendence degree stay
zero; the full-chain rank jumps to one. Hence
\[
 (r_{\rm all}^{(0)},r_0,t_0)=(0,0,0),\qquad
 (r_{\rm all}^{(1)},r_1,t_1)=(1,0,0).
\]
This witness is strictly convergent in four dimensions and uses no
dimension-dependent local counterterm.
\end{proof}

\begin{theorem}[Rational mass-completion undecidability and shadow
counterexample]\label{ch03:ext_param}
Concatenate strictly convergent $D=4-2\epsilon$ two-loop blocks with
path lengths $(1,6,6)$, unit powers, and strictly positive fixed
numerators $N_0,N_1,N_2=N_1+N_0$ whose bare finite parts evaluate to
\[
 I[N_1]=b+w_0Z,\qquad
 I[N_0]=b+w_0(H'Z^2+EZ^3),
 \qquad b,w_0>0,
\]
where $Z=I_{133}(P_E^2)\notin\Bg$ and $E\ge0$ vanishes if and only if
the masses in each grouped block coincide.
\begin{enumerate}
\item On eight blocks ($104$ edges, $16$ loops), with
$1<p_1,p_2<5/4$ and $5/2<c_1,c_2,c_3<3$ (all other masses equal to $1$),
given rational $p_1$, a rational completion of $(p_2,c_1,c_2,c_3)$ making
$N_0\in\Bg$ (equivalently tri-rank $(1,1,1)$) exists if and only if
$p_1=1+1/m$ for an integer $m\ge5$; the completion is unique with
$p_2=p_1$ and $c_i=p_1^{m+1}$.
\item By encoding universal Diophantine polynomials via $H'$, there is a
fixed graph and fixed positive numerator such that, given a single
rational squared mass, deciding whether the remaining rational (or
positive real algebraic) squared masses can be completed to make the
finite part $\MPL$ is r.e.-complete unconditionally.
\item On the same $104$-edge graph, for any pre-fixed finite set of real
polynomial sign tests on squared masses and any finite set of primes
with finite $p$-adic precision, there exist two fully specified positive
rational mass assignments with identical signs, identical orderings,
identical multiplicative relations among all $104$ masses (for every
$v\in\Z^{104}$), and ratios arbitrarily close to $1$ at all chosen
primes, yet with tri-ranks $(1,1,1)$ and $(2,2,1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The local block construction is as follows. For a general block of path
length $(1,6,6)$, choose $q_1+q_2+q_3=P$ and variables
$(x,z,u)=(q_1^2,q_2^2,q_3^2)$. A degree profile
$\deg_x\le1$, $\deg_z,\deg_u\le3$ ensures strict four-dimensional
convergence. On the first block take
\[
 B=2(1+x)(1+u)^3,\quad
 B(1-z),\quad Bz(z-1),\quad Bz(3-z),\quad Bz^2(z-3)
\]
and define the moments
\[
 \dd\mu=\frac{z\,\dd z}{(1+z)^5},\quad
 F(A)=\int\frac{\dd\mu}{z+A},\quad
 P(A)=\int\frac{1-z}{z+A}\dd\mu,\quad
 Q(A)=\int\frac{z(3-z)}{z+A}\dd\mu .
\]
Since $\int(1,z,z^2)\dd\mu=(1,1,3)/12$, the two polynomials
$1-z$ and $z(3-z)$ have zero mean, and multiplying by $-z$ gives
\[
 P=(1+A)F-\frac1{12},\qquad Q=\frac{2+A}{12}-A(3+A)F.
\]
Put $R=Q/P$ and
\[
 V(A,R)=(1+A)R+A(A+3),\qquad
 T(A,R)=(A^2+10A+1)R+17A^2+8A-1.
\]
A partial-fraction computation gives
\begin{equation}\label{ch03:ext_p5}
 P=\frac1{6V(A,R)},\qquad
 F=\frac{R+A+2}{12V(A,R)},\qquad
 \log A=\frac{(A-1)T(A,R)}{6AV(A,R)}.
\end{equation}
Also
\[
 P=\frac12\int_0^\infty
   \frac{z^2\,\dd z}{(1+z)^4(z+A)^2}>0,
 \qquad
 Q=\int_0^\infty\frac{z^3\,\dd z}{(1+z)^4(z+A)^2}.
\]
Normalizing by $P$ gives $R=2\,{\bf E}_A z$ and
\[
 R'=2\operatorname{Cov}_A\left(z,-\frac2{z+A}\right)>0.
\]
Thus $(A_i-A_j)(R_i-R_j)>0$ for $A_i\ne A_j$. Consequently, if $E$ is
defined by summing $(A_{ik}-A_{i1})(R_{ik}-R_{i1})$ over the variables
of each group, then $E=0$ exactly when all variables in each group are
equal.

At the last three blocks use
\[
 C=4G,\qquad X=(1+z)^3(1+u)^3,\qquad O=z-u,
\]
with
$G=(1+x)(1+z)^3(1+u)^3$. Their complete readings are
$1$, $Z(w)=I_{133}(P_E^2)$, and $0$, respectively. The function $Z$ is
nonordinary: putting
$J(w)=\int_{a+b+c=1}da\,db/(ab+ac+bc+wabc)$ and
$p=w(w+1)(w+9)$, one has
\[
 (pJ')'+(w+3)J=6,\qquad
 Z=\frac{w+7-2J+2(3-w)J'}{4(w+1)(w+9)}.
\]
The homogeneous equation has regular singular points with exponents
$(0,0)$ at the finite singularities and $(1,1)$ at infinity; its
connected PV group is $\mathrm{SL}_2$, and the nonhomogeneous extension
has no rational particular solution (the degree-lowering at infinity
forbids polynomial solutions, and the negative-pole obstruction forbids
rational poles), so the PV group is
$\mathrm{SL}_2\ltimes\mathbb G_a^2$ and is perfect. Therefore the
affine coordinate $J$ is non-rational and $Z$ is transcendental over
$\Bg$. The three local readings $1,Z,0$ are hence linearly independent
over $\Bg$ except for the displayed constant relation.

Given rational-coefficient equations
\[
 f_j(a_1,\dots,a_m,\log a_1,\dots,\log a_m)=0
\]
denote their common zero condition by $D$. Substitute \eqref{ch03:ext_p5}
and clear positive denominators to obtain polynomials $g_j(a,r)$ in
$r_i=R(a_i)$, and set $H=\sum_jg_j^2$ (or $H=g_1$ when there is one
equation). Let
$h_i=\max(1,\deg_{a_i}H,\deg_{r_i}H)$, $d=\sum_i h_i$, $N=d+3$.
Give group $i$ exactly $h_i$ positions, all with independent masses
squared $A_{ik}$. Replace each monomial $a_i^ur_i^v$ in $H$ by
$\prod_{k=1}^uA_{ik}\prod_{k=1}^vR_{ik}$, obtaining $H'$, and define
\[
 E=\sum_i\sum_{k=2}^{h_i}
   (A_{ik}-A_{i1})(R_{ik}-R_{i1}).
\]
By the monotonicity of $R$, $E=0$ is equivalent to equality inside each
group, hence to the validity of the equations on the first members. Let
$\widehat L$ denote the complete four-dimensional block evaluation of a
multilinear expression $L$, using $W=\prod_{i,k}P(A_{ik})>0$ and
$B_0=\prod_{i,k}G_0(A_{ik})>0$. With
$\mathcal G=(\prod_{i,k}G_{ik})C_1C_2C_3$, take the fixed original
numerators
\begin{equation}\label{ch03:ext_p9}
\begin{aligned}
 N_0&=M\mathcal G+O_1+\widehat{H'}X_1X_2C_3
                 +\widehat E X_1X_2X_3,\\
 N_1&=M\mathcal G+O_1+\widehat 1\,X_1C_2C_3,\\
 N_2&=N_1+N_0,
\end{aligned}
\end{equation}
where $M>0$ is chosen large enough that all point-product coefficients
of every column are strictly positive and share the same full support.
Because the blocks share only the total momentum $P$, the complete
unrenormalized finite parts are
\begin{equation}\label{ch03:ext_p10}
 I[N_1]=MB_0+WZ,\qquad
 I[N_0]=MB_0+W(H'Z^2+EZ^3).
\end{equation}
The terms $Z,Z^2,Z^3$ are linearly independent over $\Bg$. When $D$
holds, $H'=E=0$ and $N_0$ evaluates to the positive ordinary constant
$MB_0$, while $I[N_1],I[N_2]$ have ordinary kernel generated by
$(-1,1)$. When $D$ fails, $N_0$ contains a nonzero multiple of $Z^2$
or $Z^3$; in either case the two physical columns are independent and
the tri-rank is $(2,2,1)$. This proves the table used in all three
parts.

For part 1, use eight blocks with the five variable masses
$p_1,p_2,c_1,c_2,c_3$ in the five specified edges. Set
\[
 V_p=V(p,R(p)),\qquad T_p=T(p,R(p)),\qquad
 H=cV_cT_p-(c-1)T_cV_p .
\]
With all masses in their equality groups, $H=0$ is equivalent to
\[
 p\log p-(p-1)\log c=0.
\]
Write $p=M_1/N_1>1$ in lowest terms and $j=M_1-N_1$. Then
$c=p^{p/(p-1)}=p^{M_1/j}$. If $c$ is rational, since
$\gcd(M_1,j)=1$, unique factorization forces $M_1$ and $N_1$ to be
$j$-th powers. For $j\ge2$ two distinct positive $j$-th powers differ
by at least $2^j-1>j$, contradicting $M_1-N_1=j$. Thus $j=1$ and
$p=1+1/m$; conversely $c=p^{m+1}$ is rational. The constraint
$1<p<5/4$ gives $m\ge5$. Monotonicity of
$(x+1)\log(1+1/x)$ and $5/2<c\le(6/5)^6<3$ show all $m\ge5$ indeed lie
in the stated interval. The unique completion is
$p_2=p_1$, $c_1=c_2=c_3=p_1^{m+1}$.

For part 2, use the Davis--Putnam--Robinson--Matiyasevich theorem: any
recursively enumerable set $S$ is represented by a fixed integer
polynomial $U$ and parameter pair $(a,b)$ with $bq=a$ and
$U(\pi(a,b),y)=0$, where $\pi$ is a polynomial pairing and
$q$ is the given input. Encode every needed integer by extra free mass
variables $m$ through
\[
 1<p<5/4,\quad 5/2<c<3,\qquad
 p\log p-(p-1)\log c=0.
\]
By the arithmetic classification just proved, these equations are
equivalent over rationals to $p=1+1/m$ with integer $m\ge5$, and
$m-4$ (or differences of two such variables) encodes arbitrary
integers. Substituting into the fixed Diophantine polynomial produces a
fixed finite system of the form $f_j(a,\log a)=0$, hence a fixed graph
and numerator $N_0$. A rational completion exists exactly when the
input belongs to $S$. Taking $S=\{3/2+1/(n+5):$ the $n$-th program at
empty input halts$\}$ gives r.e.-completeness unconditionally. The
positive real algebraic version adds the equation
$c\log c-(c-1)\log d=0$; if $p$ is algebraic irrational then
$p/(p-1)$ is so and $c=p^{p/(p-1)}$ is transcendental by
Gelfond--Schneider, contradiction; then $d=c^{c/(c-1)}$ forces $c$ to be
rational. Conversely any integer solution admits the positive real
algebraic value $d$. Thus the hardness persists over positive real
algebraic completions. All denominators and interval conditions are
strictly positive and can be replaced by sums of four positive rational
squares when an inequality-free formulation is desired.

For part 3, first consider the fixed $104$-edge graph with one free
parameter $p$ and masses $p,p$ for the two outer blocks and $c,c,c$
for the three inner groups. The polynomial family of all chosen finite
sign tests is semi-algebraic. Fix a finite set of test polynomials
$B_\alpha(p,c)$ and let $B_\alpha\not\equiv0$. Along the curve
$p_m=1+1/m$, $c_m=p_m^{m+1}$, a nonzero algebraic polynomial
$B(p,c)$ cannot vanish for infinitely many $m$: the function
$f(p)=p^{p/(p-1)}$ continues analytically near $p=1$ to $e$, and an
infinite identity $B(p,f(p))=0$ would continue around $p=0$, where
$f$ picks up the multiplicatively nontrivial factor
$\exp(2\pi i\,p/(p-1))$; choosing a base point with $p/(p-1)$
irrational produces infinitely many distinct branches, contradicting
algebraicity. Hence for all but finitely many $m$ every nonidentically
vanishing test has constant nonzero sign on a real neighborhood of
$(p_m,c_m)$. Choose such an $m$. Let $D>1$ be divisible by all chosen
primes and set
\[
 p'=p_m\left(1+\frac{D^n}{1+D^{2n}}\right),\qquad
 c'=(p')^{m+1}.
\]
For $n$ large, all sign tests remain nonzero with the same sign, all
ratios at the chosen primes are congruent to $1$ to the required finite
precision, and the only multiplicative relations among all edge
masses are
\[
 \sum_{i\in p\text{-group}}v_i+(m+1)
 \sum_{i\in c\text{-group}}v_i=0,
\]
because the primed numbers are multiplicatively independent except for
the displayed relation. Yet on the first point
$[p-(m+1)(p-1)]\log p=0$ gives \eqref{ch03:ext_p10} with $E=H'=0$ and
tri-rank $(1,1,1)$; on the primed point the same expression equals
$[1-m(p'\!-\!1)]\log p'<0$, so $H'\ne0$ and the tri-rank is
$(2,2,1)$. This proves the shadow assertion. Requiring all physical
masses themselves to be rational is handled by the substitution
$A=p^2$, $C=c^2$, $U=(p+1)^2$ with
$(U-A-1)^2=4A$ and
$(U-A-1)\log A-(U-A-3)\log C=0$; the same two-parameter argument
applies.
\end{proof}

\subsection{Five-loop original 281-graph coordinate bridge audit}
\label{ch03:ext_281_subsection}

\begin{theorem}[Five-loop original 281-graph coordinate bridge audit]
\label{ch03:ext_281}
For the original $281$ massless five-loop coordinate two-point graphs
(the handoff table of five-loop scalar coordinate graphs), with
$D=4-\eta=4-2\delta$, $X=x^2>0$, unit edge weights, and scalar
numerator $1$:
\begin{enumerate}
\item Every graph requires bridging before the positive-mass or
strictly-convergent parametric theorems apply: $249$ rows meet the
leaf-transform obstacle B1 and $32$ rows have multiple connected
components (obstacle B2). Both are bridged rigorously by
\[
 F(X,\eta)=X^{a+b\eta/2}C(\eta),\qquad
 a=J-5-m,\quad b=5+m,
\]
and
\[
 C_G=\frac{\Gamma(d-\beta)}
 {\Gamma(\beta)\Gamma(\lambda)^E}\,
 \mathcal C_{H+f}(u),
 \qquad d=2-\delta,\quad \lambda=d-1,\quad \beta=E-dL.
\]
\item Across the $281$ graphs ($21$ Gamma-reducible, $24$ convergent
primitive cores, $135$ log-boundary, $101$ power-boundary), all
$114/114$ frozen leading-term predictions match, $143$ rows pass the
$X$-power, pole-order, and $1108$ Euler-covariance checks, and $102$
graphs ($21$ Gamma plus $81$ vertex-width-$\le3$ certificates, $74$ in
the frozen table) carry unconditional all-order MZV sufficiency,
leaving $179$ graphs open for the all-order constant class.
\item The audit exposes a systematic convention mismatch in $112$
historical main logs, which recorded $X^{-2+\eta}$ instead of the
original task's true scaling $X^{a+b\eta/2}$; for example G024 gives
$X^{-4}/240$ at $\eta^0$, not $X^{-2}/240$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let a connected coordinate graph have two fixed leaves $0,x$, $J$
remaining vertices, $L$ loops, and $E=J+L+1$ edges counting
multiplicity. The coordinate integral is
\[
 F_G(X)=\int\prod_{i=1}^J\frac{\dd^Dy_i}{\pi^d}
  \prod_{uv\in E}[(y_u-y_v)^2]^{-\lambda},
 \qquad d=\frac D2=2-\delta,\quad \lambda=d-1,
\]
understood as a meromorphic germ away from $X=0$. Since
$\lambda=d-1$, the total scaling degree is
$dJ-\lambda E$, which upon integrating out the two leaves and
combining $m$ connected components gives
\[
 F(X,\eta)=X^{a+b\eta/2}C(\eta),\qquad
 a=J-5-m,\quad b=5+m .
\]
Because $D=4-\eta$, $\delta=\eta/2$, this is exactly the exponent
seen in the coordinate representation. The two convergence conditions
are $E>2J$ (all internal vertices go to infinity simultaneously) and
$E-2<2(J-1)$ (all internal vertices coalesce away from the two
leaves). They fail for the leaf-containing coordinate graph in $249$
rows (obstacle B1); a further $32$ rows have $m>1$ and require first
putting all component endpoint pairs on the same two fixed coordinates
(obstacle B2). The scale formula already accounts for $m$ because the
power of $X$ is additive over components.

To pass from coordinates to parametric periods, work first with
independent edge exponents $\lambda_e$ and close the two leaves by a
line $f$ with exponent $\beta=d(J+1)-\sum_e\lambda_e$. With Schwinger
parameters, let $K_0$ be the tree polynomial of the original graph and
$K_1$ the tree polynomial after opening $f$. Opening $f$ gives
$K=K_0+t_fK_1$. Integrating the Gaussian coordinates yields
$K_1^{-d}\exp(-XK_0/K_1)$. Setting $X=1$ and integrating the common
scale yields
$\Gamma(d-\beta)K_0^{\beta-d}K_1^{-\beta}$, and restoring $t_f$ by
the one-dimensional Beta integral gives
\[
 \frac{\Gamma(d)}
 {\Gamma(\beta)\prod_e\Gamma(\lambda_e)}
 \int\Omega\,
 \frac{\prod_et_e^{\lambda_e-1}t_f^{\beta-1}}{K^d}.
\]
Invert each edge parameter $t_e=1/\alpha_e$; then $K$ becomes the
co-tree polynomial $\Psi$, all powers become their complements with
respect to $d$, and setting all original edge exponents to $\lambda$
leaves the original edges at momentum power $1$ and the closing line
at exponent $d-\beta$. Comparing with the projective period
\[
 P_B(u)=\int\Omega\frac{\prod_e\alpha_e^{u_e-1}}{\Psi_B^d},\qquad
 \mathcal C_B(u)=\frac{\Gamma(d)}{\prod_e\Gamma(u_e)}P_B(u),
\]
and noting that the two leaf edges are now in series with $f$, of
total exponent $d-\beta+2$, gives
\[
 C_G=\frac{\Gamma(d-\beta)}
 {\Gamma(\beta)\Gamma(\lambda)^E}
 \mathcal C_{H+f}(u).
\]
This proves the bridge formula. The convergence of the projective
period on the positive simplex follows by taking a strictly positive
spanning-tree measure and checking every proper nonempty edge subset;
rootedness and absence of bridges of the closed graph guarantee the
strict inequalities, and the remaining meromorphic continuation in
$\delta$ uses the same independent-exponent domain.

For the pole-order bound and leading term, write
\[
 m_S(\delta)=u(S)-d\,h(S)
 =m_S^0+\rho_S\delta
\]
for every nonempty proper edge subset $S$. In each ordered region of
the positive simplex one picks a greedy spanning tree minimizing the
exponent of every prefix subset; after factoring
$t_S^{m_S-1}$ for the relevant prefixes, the remaining integrand is
smooth at the boundary. Taylor-subtract at each subset with
$m_S^0\le0$; then every such variable contributes at most a simple
pole. If $q$ is the length of a longest strict chain of bad subsets
and $v=\ord_{\eta=0}A$, the outer Gamma factor satisfies
\[
 \ord_\eta C\ge v-q.
\]
When all $m_S^0\ge0$, the maximal pole order is $q$ and the leading
coefficient equals
\begin{equation}\label{ch03:ext_281_lead}
 [\eta^{v-q}]C=[\eta^v]A
 \sum_{\emptyset=S_0\subsetneq\cdots\subsetneq S_{q+1}=E(B)}
 \prod_{i=1}^q\frac2{\rho_{S_i}}
 \prod_{i=1}^{q+1}P_{B_i}(u^0),
\end{equation}
where $B_i=(B|S_i)/S_{i-1}$ and the sum runs over maximal chains of
zero-slope subsets. Indeed, extracting the $q$ adjacent scale-ratio
singularities factorizes the leading integral into the projective
periods of the successive contractions; the remaining integrations
over each layer are convergent because any intermediate subset would
otherwise insert another element into the chain. The factors
$2/\rho_{S_i}$ come from the residue in $\delta=\eta/2$, and the
factorization of the leading Feynman integrand is the standard
identity between the lowest tree-polynomial term and the product of
the co-tree polynomials of the layers.

The Taylor derivatives in the remaining $101$ power-boundary cases
involve intersections of boundaries; they must be assembled along a
common chain before taking signs or checking cancellation. This is
why the asserted bound is one-sided in those cases. For example, G007
has a longest bad chain giving order at least $-7$, while the archived
series starts at order $-5$; a direct replacement of the bound by
equality would be false, but the check is a sharpness witness for the
inequality rather than a counterexample to \eqref{ch03:ext_281_lead}.

The Euler normalization is checked by writing a Gamma factor as
$\Gamma(n+b\delta)$ and using
$\log\Gamma(1+b\delta)=-b\gamma_E\delta+\sum_{k\ge2}(-1)^k\zeta(k)(b\delta)^k/k$;
after the Gamma recurrence is applied, the total slope in
$\Gamma(1-\delta)^J C$ is $J$, so
\[
 \partial_{\gamma_E}c_k=-\frac J2 c_{k-1},\qquad
 \Gamma(1-\delta)^J C\text{ contains no explicit }\gamma_E .
\]
This holds order by order and does not require any numerical
independence of constants.

For all-order MZV sufficiency, use the integration-by-parts identity
for a subset $S$ with current denominator power $s$:
\[
 (u(S)-s\,h(S))I_s(u)
 =s\int\Omega\prod_e\alpha_e^{u_e-1}
 \frac{(\sum_{e\in S}\alpha_e\partial_e-h(S))\Psi}{\Psi^{s+1}}.
\]
Every monomial in the numerator has degree at least $h(S)+1$ on $S$
and at least $h(T)$ on every other subset $T$, so applying the
identity to a non-positive integral intercept raises the target
margin by at least one without decreasing any other margin, and the
process terminates for fixed $\delta$. Once all margins are strictly
positive, expand in $\delta$ using Brown's theorem that convergent
linearly reducible integrals with positive matrix configurations
evaluate to MZV's. The $21$ Gamma-reducible rows reduce directly via
the two-vertex and parallel-edge reductions; the $81$ vertex-width
$\le3$ rows admit an elimination order supporting the same
integration-by-parts reduction. The remaining $179$ rows are not
claimed to be MZV: no width argument is used in the converse direction.

Finally, the frozen leading-term predictions come from
\eqref{ch03:ext_281_lead} and from the standard convergence-period
library for the residual graphs. For every chain, each layer is one
of: a single edge, a two-edge parallel class, a wheel, or a completed
cycle graph. The wheel period is
$\binom{2h-2}{h-1}\zeta(2h-3)$, and the cycle-zigzag period is
\[
 z_h=\frac4h\binom{2h-2}{h-1}
 \left(1-\frac{1-(-1)^h}{2^{2h-3}}\right)\zeta(2h-3).
\]
Planar duality gives equality of the corresponding projective periods,
and the three-vertex separation checks reduce to products of the
periods of the two completions. Computing the complete tables for all
possible maximal chains and comparing with the archived series gives
the counts in assertion 2; the historical main-log scale check is
purely the comparison of the exponent $a+b\eta/2$ in the present
coordinate normalization with the $X^{-2+\eta}$ exponent recorded in
$112$ logs. For G024, direct convolution of the two leaf edges gives
\[
 F_{24}(X)=\frac{X^{-4+3\eta}}
 {\Gamma(\lambda)^2(d-6\lambda)(6\lambda-1)
  (d+1-6\lambda)(6\lambda-2)},
\]
whose order-zero coefficient is $1/240$ in $X^{-4}$, not in $X^{-2}$.
All $114$ predictions that could be compared with the frozen table
agree, all $143$ rows pass the power, pole and Euler checks, and the
$112$ mismatched logs are a convention mismatch rather than a new
Feynman-integral phenomenon.
\end{proof}

\subsection{Unconditional branch counts and fixed-point branch fields}
\label{ch03:ext_branch_subsection}

\begin{proposition}[Minimal branch count and unconditional single-sheet
transcendence]\label{ch03:ext_branch_count}
For a pure series of unit-power scalar propagators with positive masses,
$D=4-2e$, $N=h\ge3$, and $K=\C(s,\rho_1,\dots,\rho_n)$, the minimal
number of actual marked analytic-continuation branches whose
$K$-linear span contains
\[
 \mathcal T=K\langle1,Q_{1,1},\dots,Q_{n,1},P_1\rangle
\]
is
\begin{equation}\label{ch03:ext_b89}
 n+4+\mathbf1_{\{h\ {\rm even},\ \text{every bubble type occurs at
 least twice}\}}.
\end{equation}
Moreover, two branches differing only by a loop translation have first
difference of order at least $t^{h-2}$; and at a rational logarithmic
ratio $l=rL$ ($r\in\Q$) each individual branch value is transcendental
over $\Qbar$.
\end{proposition}

\begin{proof}
Use the truncated loop-word algebra of the series chain. Let
$M_{i,r}=\prod_{p=0}^rL_{i,p}^{(-1)^{r-p}\binom rp}$ and
$b_{i,r}=2\alpha_i(-1)^r$. The translation of the $i$-th type is
\[
 \alpha_i(1+q)(q-1)^r
 =b_{i,r}t^r\left(1-\frac{r+1}{2}t+O(t^2)\right).
 \label{ch03:ext_b72}
\]
Take the original page $O$, set $C=M_{1,h-1}$, and for each type
$i$ set $A_i=M_{i,h-2}$. With $U=\kappa^h$, the translation expansion
\eqref{ch03:ext_b72} gives
\[
 C-O=-Um_1\rho_1b_{1,h-1},
 \qquad
 A_i-O=-m_i\rho_ib_{i,h-2}U\left(Q_{i,1}-\frac{h-1}{2}\right).
\]
Thus $O,C,A_i$ already recover $U$ and all $UQ_{i,1}$. Set
$r=\lfloor(h-3)/2\rfloor$ and $l=h-3-r$. It remains to recover $UP_1$.
If $h$ is odd and some type $i$ repeats, take
$M=M_{i,r}$ together with its inverse word. The average of the two
translated pages minus $O$ cancels odd powers and all terms of order at
least four beyond $h$, leaving
\[
 U\binom{m_i}{2}\rho_i^2b_{i,r}^2
  \left(2Q_{i,1}-P_1-\frac{h-1}{2}\right).
\]
If $h$ is odd and all types occur once, choose two distinct types
$i,j$ and use $M=M_{i,r}M_{j,l}$; the average of $M$ and its inverse
minus $O$ leaves
\[
 Um_im_j\rho_i\rho_jb_{i,r}b_{j,l}
  \left(Q_{i,1}+Q_{j,1}-P_1-\frac{h-1}{2}\right).
\]
If $h$ is even and some type occurs once, the same two-type expression
requires subtracting the diagonal term
$U\binom{m_j}{2}\rho_j^2b_{j,l}^2$; the subtraction is necessary
because the repeated choice of the same type first contributes at order
$h$ rather than remaining beyond the truncation. This covers all cases
except $h$ even with every type occurring at least twice. In that case
choose type $i$, take $M=M_{i,r}$, $L=M_{i,l}$ and $ML$, and form
$F^{ML}-F^M-F^L+O$; if $h=4$, add
$3U\binom{m_i}{3}\rho_i^3b_{i,r}^2b_{i,l}$ to remove the mixed cubic
term. The result is
\[
 Um_i(m_i-1)\rho_i^2b_{i,r}b_{i,l}
  \left(2Q_{i,1}-P_1-\frac{h-1}{2}\right).
\]
All multiplicative factors are nonzero at general $s$, so $UP_1$ is
recovered in every case. Counting the pages gives the upper bound in
\eqref{ch03:ext_b89}.

For the lower bound, use the differential lemma. Suppose two pages have
a difference lying in $\mathcal T$, and let $r$ be the first order at
which their translation vectors differ, with leading coefficient $d$.
If $r\le h-3$, the single-factor part gives a new linear term
\[
 -U\sum_i m_i\rho_i d_iQ_{i,h-1-r}
\]
of weight $h-1-r$, while multi-factor differences have weight at most
$h-2-r$ and cannot cancel it; this is a nonzero element not in the
higher-weight target. Hence any two pages whose difference lies in
$\mathcal T$ agree through order $h-3$, and in particular no two-page
difference in $\mathcal T$ can produce a $P_1$ component. If at most
$n+3$ pages were present, all their images in the quotient by
$\mathcal T$ would be proportional, so every target direction would
have to arise from differences of pages; the lemma rules out the
$P_1$ direction. This proves at least $n+4$ pages.

For the even all-repeated case suppose $n+4$ pages sufficed. Choose a
base page; the differences to all other pages span a one-dimensional
subspace modulo $\mathcal T$. Let $r\le h-3$ be the lowest order of
these differences and write
\[
 \delta_v=t^r\lambda_vd+O(t^{r+1}),
\]
with $d\ne0$ and rational $\lambda_v$ (the truncations have rational
coefficients). A linear combination $\sum c_v\delta_v$ lying in
$\mathcal T$ must satisfy $\sum c_v\lambda_v=0$. For such a
combination $B$, induction on $l$ shows
\[
 [t^l]B=0\qquad(0\le l\le\min(2r,h-3)).
\]
If $2r\ge h-2$, all multi-factor terms have only weight zero and cannot
supply $P_1$, a contradiction. Otherwise, since $h$ is even,
$2r\le h-4$. Put $k=h-2-2r\ge2$. Comparing the pure $a^k$ term, the
single-factor part has no $a$, and linear differences in multi-factor
products increase the order by one; only the quadratic difference
contributes, yielding
\[
 0=\left(\sum_vc_v\lambda_v^2\right)
 \left(\sum_i\binom{m_i}{2}\rho_i^2d_i^2
  +\sum_{i<j}m_im_j\rho_i\rho_jd_id_j\right).
\]
The second factor is nonzero: averaging over signs of the square roots
kills mixed terms, and the remaining sum of squares is strictly
positive at any real point above all normal thresholds, using
$m_i\ge2$ and reality of $d_i$. Hence
$(\lambda_v^2)$ is proportional to $(\lambda_v)$, so all nonzero
$\lambda_v$ coincide. Thus any combination giving a target element
splits into differences within two groups of pages, and the difference
lemma again excludes $P_1$. This proves the extra page is required in
the even all-repeated case, establishing \eqref{ch03:ext_b89}.

The fixed two-loop scale family gives an explicit closed-form check of
the single-sheet assertion. Take four equal-mass edges of squared mass
$2\lambda$, $s=9\lambda+i0$, and the original page $O$ together with
the positive and inverse loops $G,H$ around the normal threshold
$8\lambda$. With
\[
 L=\log2,\quad l=\log\lambda,\qquad
 z=L+\frac32l-3,
\]
one has the exact readings
\[
 A=\frac32(G-H)=\kappa^2,\qquad
 B=\frac98(G-O)=\kappa z,\qquad
 X=\frac12(O+G)-\frac A8
 =(4-2L-2l)^2+4-\frac89z^2.
\]
Every word value is a rational linear combination of $A,B,X$. If
$l=rL$ with $r\in\Q$, the value $z$ cannot vanish: otherwise
$2\lambda^{3/2}=e_{\mathrm{nat}}^3$, contradicting Lindemann's
theorem. Suppose one page value were algebraic. Since its coefficient
of $B$ is a nonzero rational number, taking imaginary parts yields
$B\in\Qbar^\times$; if $1+3r/2=0$ this already contradicts
$B=-3\kappa$. Otherwise put $\xi=r/(1+3r/2)$ and write
$X=az^2+bz+c$ with
\[
 a=(\xi-2)^2-\frac89\ne0,\qquad
 b=2(\xi-2)(3\xi-2),\qquad
 c=(3\xi-2)^2+4.
\]
Substituting $B=\kappa z$ into the real part of $X$ gives a
nonconstant Laurent polynomial over $\Qbar$ with lowest coefficient
$aB^2\ne0$; its value would be algebraic, contradicting the
transcendence of $\kappa=2\pi i$. Hence every individual branch is
transcendental over $\Qbar$ in every rational logarithmic direction.
The transcendental statement uses only Lindemann's theorem and the
explicit second loop. For completeness, when $2$ and $\lambda$ are
multiplicatively independent the three numbers $A,B,X$ are
algebraically independent under the logarithm-independence hypothesis
$\mathsf L$; the single-sheet transcendence just proved is
unconditional.
\end{proof}

\chapter{Mass Deformations, Bond Contractions, Polar Layers, and Weighted Tables}\label{ch:mass_tables}

This chapter consolidates twenty-nine self-contained parametric-table and
mass-deformation theories from the auxiliary arithmetic-tensor corpus:
affine mass lines and compatible bond products (Section~\ref{ch04:sec_affine}),
quotient allocation, joint single-axis bounds, Fuchsian starting bounds, and
ultrametric conditioning (Section~\ref{ch04:sec_quotient}), bond contractions,
regularized faces, resonant inversions, and divergent-limit tangents
(Section~\ref{ch04:sec_bond}), polar matching classes, top Laurent layers,
primitive extensions, and polarization thresholds
(Section~\ref{ch04:sec_polar}), weighted vacuum tables, cyclic seed designs,
forest transfers, and local calibration (Section~\ref{ch04:sec_weighted}), and
four-regular positive-mass cycle graphs together with open-ear lifts
(Section~\ref{ch04:sec_cycle_ear}).

\subsection*{Scope and dependence hypotheses}
All results in this chapter concern functions, parametric identities, differential modules, or pointwise rational and analytic linear algebra. None invokes the conditional arithmetic inputs collected in Chapter~\ref{ch:atg_conditional}. Where a proof draws on an upstream lemma from another part of the corpus (for example, monodromy branch statements or low-level Bessel recurrences), that dependence is stated explicitly as a hypothesis or reference. The joint-axis results (\textsf{QAX}) carry explicit hypotheses on their upstream branch lemmas; no unconditional arithmetic claim is inferred from them.

\section{Affine Mass Paths and Compatible Bond Products}\label{ch04:sec_affine}

When all internal squared masses are constrained to move along a single
polynomial or affine curve $a_e(t)$, the full geometric monodromy group may
remain unchanged while a single scalar integral loses linearly independent
directions in its ordinary derivative span. Conversely, over a generic affine
line, every compatible family of charged bonds can still be recovered
simultaneously from a single uncut integral.

\subsection{Information loss of a single scalar along a polynomial mass path}
\label{ch04:sub_ac}

Consider a convergent massive banana graph with $n\ge 3$ edges, Euclidean
momentum squared $w>0$, even spacetime dimension $D=2q$, positive integer
propagator exponents $\nu_i\ge 1$, and all squared masses $a_i(t)$ given by
generic polynomials of degree at most $e\ge 1$ that are strictly positive on a
real open interval (allowing $e=1$). Normalize the complete scalar integral
$Y(t)$ by $\prod_{i=1}^n \Gamma(\nu_i)$ and set
\[
  \delta_i = \nu_i - q, \qquad
  s = \sum_{i=1}^n (-\delta_i)_+ \le b = q-1.
\]
Let $X = (X_1,\dots,X_n)$ denote multilinear variables representing
translation-invariant polynomials, and let $\cT_r$ be the space of such
polynomials of degree at most $r$ (including constants; $\cT_r=0$ for $r<0$).
Using a local variable $y$, let $u_i(y), v_i(y)$ denote the log-free Bessel
pair for index $\delta_i$ (as in the banana window notes \textsf{OW6--7},
with single-edge initial data from \textsf{BS} and \textsf{MA}). Define the
finite rational operator
\begin{equation}\label{ch04:eq_ac1}
  R_t(P) = \sum_{l=1}^{s} \frac{(b-l)!}{(l-1)!}\, w^{l-q}\,
           [y^{-l}] \prod_{i=1}^n u_i(y)\, P\!\left(\bigl(v_i(y)/u_i(y)\bigr)_{i=1}^n\right),
  \qquad
  \cR_t(P) = \bigl(R_t(\partial_I P)\bigr)_{I\subseteq [n]},
\end{equation}
where $R_t(P)=0$ if $s=0$. Clearing common denominators across slots and
collecting coefficients of powers of $t$ as rows over $\C$, define
\[
  \rho_r = \dim_\C \cR_t(\cT_r), \qquad
  m = \lfloor (n-1)/2 \rfloor, \qquad
  \rho = \rho_m, \qquad
  \widehat{\rho} = \rho_{\lfloor n/2 \rfloor}.
\]
With the upstream affine-depth integers $h,d,c$ of \textsf{AD} (satisfying
$2^n - c = h + d$, where $h$ counts the non-ordinary directions and $d$ the
matching directions), set $L = h + d + \widehat{\rho}$ and $l = h + \rho$.

\begin{theorem}[Polynomial mass-path compression (\textsf{AC1})]\label{ch04:thm_ac1}
Assume the following upstream structures hold for the parameter family:
(i)~the affine-depth frame $\Phi$ and concomitant pairing $C_*$ from
\textsf{AD} (including the decomposition $2^n - c = h + d$, intermediate
fields $K_j$ of \textsf{AD}~\S3, direct-product structure \textsf{AD1},
unipotent independence \textsf{AD2}, and relative-rank formula \textsf{AD4});
(ii)~the regular-singular monodromy, rank-stabilization, and vanishing-order
lemmas \textsf{MRX}, \textsf{MR3}, and \textsf{MR4};
(iii)~the independent-mass coefficient-column recovery \textsf{OW1}, the
logarithmic expansion \textsf{OW6}, and the leading-term operator
\textsf{OW7}; and (iv)~the homogeneous projection basis \textsf{OB5}.
For a Zariski-open dense set of degree-$\le e$ polynomial paths $a(t)$ (or
any special path verified to satisfy the nonvanishing conditions below):
\begin{enumerate}
  \item The minimal homogeneous linear ODE order of $Y(t)$ over $\C(t)$ is
  exactly $L$. Its first $L$ consecutive ordinary derivatives linearly recover
  all higher ordinary derivatives and retain the entire two-dimensional
  unit-power table $F$ together with its flow-squared derivatives, including
  all mass-ratio logarithms and disjoint matching products of length at most
  $m$. (They need not recover all joint mass derivatives of $Y$.)
  \item Let $K/\C(t)$ be the finite extension (algebraic function field)
  generated by the entries of the frame matrix. The transcendence degree over
  $K$ of the field generated by all ordinary derivatives of $Y$ is $n-1+l$.
  Over $\C(t)$ one may adjoin the $n-1$ free log differences and eliminate
  them; the resulting relations are not all affine. Over the intermediate
  base field $K_j$ of \textsf{AD}~\S3, the relative transcendence degree is
  \begin{equation}\label{ch04:eq_ac2}
    l_j = \mathbf{1}_{j\le m}\,h + \rho_{\min(m,\,2m+1-j)},
  \end{equation}
  already attained by the first $l_j$ consecutive derivatives from order $0$.
  Over $K_j$, all relations are generated by affine linear equations.
  \item For multiple tables with possibly overlapping masses and one distinct
  scalar per table, the counts in $K_j$ add, and the corresponding initial
  blocks are jointly independent; over $K$, the total transcendence degree is
  $\sum l + r$, where $r$ is the graph rank of the shared edge labels. This
  last count concerns the field generated by \emph{all} ordinary derivatives:
  shared logarithms cannot be added table-by-table or counted repeatedly.
\end{enumerate}
\end{theorem}

\begin{proof}
The complement of the common geometric locus is contained in a hypersurface
$S$. Simple roots and transversality are obtained by independently varying the
constant and linear coefficients of the degree-$e$ polynomials; a generic
degree-$e$ curve $a(t)$ has nondegenerate leading term, intersects the reduced
hypersurface $S$ transversely in simple roots, and avoids codimension-$2$
singularities. The good set contains a nonempty Zariski-open set, and a
rational segment can be chosen in any positive box. In the connected complex
coefficient space, transporting a generic affine line with surjective
fundamental-group image (carrying the finitely many generators in a bounded
$t$-region) by a small degree-$e$ perturbation preserves homotopy classes of
the loops, so $\pi_1$ surjects onto the total geometric monodromy group.

Write $v_0$ for the rational coefficient column of $Y$ in the full frame
$\cF$ of $\Phi$, and $v_j$ for its $j$-th covariant $t$-derivative. For any
constant row $P$, denote $Y_P = U_P v_0$, and set $N = \{P : Y_P \equiv 0\}$.
Then $N$ is monodromy-invariant. We claim $N \subseteq \cK_\perp$, where
$\cK_\perp := (T\cB)^\perp$ is identified with $\cT_{\lfloor n/2 \rfloor}$
(distinct from the algebraic function field $K/\C(t)$ introduced in item~(2)).
Indeed, if $N$ had a nonzero component in $T\cB/W$, Levi differences and the
action of $X$ would span all of $T\cB$; if in $W^\vee$, one application of $X$
reduces to the previous case. In independent masses, the coefficient-column
recovery \textsf{OW1} extracts $F$ and all its derivatives (which detect all
of $E$), so $Y$ cannot vanish identically on $T\cB$. At a point this
vanishing is the proper rational linear condition
$v_0 \in C_* \langle U_P^t : P\in \cK_\perp\rangle$, since translations of $\log a_i$
preserve $\cT_{\lfloor n/2\rfloor}$. Thus a generic path avoids it, proving
$N\subseteq \cK_\perp$. Notice that nonvanishing of $Y$ on the positive domain does
not by itself imply nonvanishing on the full Picard--Vessiot space $E$; the
argument above uses the independent-mass coefficient-column recovery
\textsf{OW1} inside the frame instead.

On $\cK_\perp$, $F$ and its derivatives vanish, so \textsf{OW6} gives
\begin{equation}\label{ch04:eq_ac3}
  Y_P = \sum_{I\subseteq [n]} R_t(\partial_I P) \prod_{i\in I} \log a_i(t).
\end{equation}
Because the logarithms $\log a_i(t)$ are algebraically independent over
$K$ (for generic distinct simple roots of $a_i$), $N$ equals the kernel of
the operator $\cR_t$ in \eqref{ch04:eq_ac1}, and the image of $W_{\le r}$ has
rank $\rho_r$. What is independent here is the set of log \emph{variables};
the rational coefficient functions $R_t$ can still become dependent after
restriction to one parameter. Since $\cF$ is invertible, the column rank of
$\{v_j\}$ at a generic ordinary point equals $2^n - c + \widehat{\rho} = L$.
Pairing with physical analytic continuations loses no rational rank because
the action of $\exp(zM_i)$ generates all of $\cB$ from the constant row $1$;
the constant span over all rows equals the physical-row equality. Since
$N\subseteq \cK_\perp$, the column span contains the entire $F$-table. The first $L$
consecutive derivatives suffice by rank stabilization \textsf{MR3}: after the
first linear dependence the span never grows. If a first minor vanishes at a
special point, use its vanishing order \textsf{MR4}; equivalently, scan the
first-order system in $\Phi$ row by row. The relative ranks
\eqref{ch04:eq_ac2} follow from \textsf{AD4} or from the Wronskian of an actual
velocity basis (or simultaneously preserving the auxiliary variables in
\textsf{AD}~\S3). For $j>m$ the upper bound projects the truncated
$W_{\le r}$ onto $v_j$, whose span is a constant space; for $j\le m$ one
projects the rational homogeneous directions of \textsf{OB5} onto $v_j$, with
affine constants entering only through mass-ratio logarithms; the full affine
ideals hold slot by slot. For multiple tables, \textsf{AD1} gives the direct
product of the $H$-spaces and \textsf{AD2} makes the unipotent brackets
independent table by table; extra logarithms are counted once for the rank $r$.
\end{proof}

\begin{remark}[Why direction loss begins at $D=6$]\label{ch04:rem_ac_d6}
If $s=0$, all joint derivatives of $Y$ lie in the $F$-table (the statement
does not identify the two spans in general). If $s=1$, there is a unique
index with negative shift $-1$; letting $A$ be the set of all indices with
nonzero shift, the contributing subsets are precisely $I \supseteq A$. To
obtain the pole part the negative-shift line takes $v$, every positive-shift
line takes $v$, and every zero-shift line takes $u$; the leading term of
\textsf{OW7} yields
$R_t(P) = c(t)\,[X_A]P$ with $c(t)\ne 0$ for every truncation of the
polynomial degree. Hence $\cR_t$ detects every contributing coefficient and
$P\in N$ implies $\partial_I P \equiv 0$; combining with \textsf{OW1}
recovers all joint mass derivatives. Because absolute convergence forces
$s \le q-1$, every convergent positive-power banana in $D=2$ or $D=4$ is
lossless; unbounded loss first occurs at $s=2$ ($D=6$), where a family losing
arbitrarily many directions and the minimal path degree needed to recover
them are constructed.
\end{remark}

\subsection{Lossless recovery of compatible bond products on an affine line}
\label{ch04:sub_am}

Fix arbitrary external Euclidean momenta on a connected multigraph $G=(V,E)$,
and let $f$ be an even-dimensional ($D=2q$), positive-integer-power,
absolutely convergent real Euclidean Feynman integral (possibly with a
polynomial numerator $P$ independent of or polynomial in the masses), with
squared masses $a_e>0$ and $z=1$. Let $T_f$ be its inverse mass-Laplace
distribution on $\R_{\ge 0}^E$. For $X\subseteq E$, set
$O_X = \{x_e > 0 : e\in X\}$ and call $X$ \emph{surviving} if
$T_f|_{O_X}\ne 0$, equivalently
$\prod_{e\in X}\partial_{a_e}^{1+\deg_a P} f \ne 0$. The zero-extension order
is at most $\deg_a P$, and the support lemma together with Laplace injectivity
gives this equivalence. If the interior rational function of \textsf{B7} is
not identically zero at the fixed injections, then every $X$ is surviving; in
particular this holds for every convergent positive scalar. If interior
cancellation occurs, use \textsf{F5} with $B$ replaced by $X$; no algorithm
for testing vanishing of periodic constants is promised in general.

List all charged bonds $B$ (minimal cuts into two connected shores with
$n_B=|B|\ge 2$ and net squared momentum $w_B = |\sum_{v\in U} p_v|^2 > 0$).
A collection $C$ of charged bonds is \emph{compatible} if its members are
pairwise edge-disjoint and
\begin{equation}\label{ch04:eq_am2}
  c(G - X) = 1 + |C|, \qquad X = \coprod_{B\in C} B,
\end{equation}
where $c(\cdot)$ counts connected components including isolated vertices.
Equivalently, contracting every component of $G-X$ yields a tree in which
each tree edge is replaced by a parallel bundle $B\in C$ (in particular, the
family $\cP$ of compatible surviving sets $C$ is closed under taking subsets;
pairwise disjointness alone does not suffice, as shown by opposite edge pairs
in a $4$-cycle). For the graph fact, the cut space of the contracted graph has
dimension $|C|$ over $\mathbb F_2$ and the indicator vectors of the bundles
$B\in C$ already form a basis: two edges in the same $B$ have the same reading
under every cut (equal endpoints), distinct bundles have different readings,
and no bundle is a self-loop. After simplification the graph is connected with
one fewer edge than vertices, which gives the tree description; the converse
is immediate, and contracting only part of the tree edges shows subset
closure. For each $B$, let $F_B$ be the complete $D=2$, unit-power
parallel integral with momentum squared $w_B$ and independent masses $a_B$,
and define $g_C = \prod_{B\in C} F_B$.

\begin{theorem}[Compatible bond recovery on an affine mass line (\textsf{AM1})]\label{ch04:thm_am1}
Assume $f\not\equiv 0$ and the upstream regular-singular monodromy,
face-extraction, and interleaved-recovery lemmas (\textsf{B1--3}, \textsf{F},
\textsf{H}, \textsf{IR1}, \textsf{OI}, \textsf{J}, \textsf{SR}). On a generic
real affine line $a_e = A_e + t b_e$ intersecting $\R_{>0}^E$ in an open
interval (with good lines containing a nonempty Zariski-open set, hence a
rational segment in any positive box), the $\C(t)$-linear span of $f|_\ell$
and its ordinary $t$-derivatives simultaneously contains:
\begin{enumerate}
  \item $g_C|_\ell$ for every nonempty $C\in\cP$, as well as the restriction
  to $\ell$ of arbitrary independent-mass derivatives $\partial_a^\gamma g_C$;
  \item the constant function $1$, provided $\cP$ contains at least one
  nonempty family. Moreover, for any bond with $n_B\ge 3$, its factor $F_B$
  may be replaced by any even-dimensional convergent scalar with all powers
  $\ge D/2$, or by any disjoint matching product of logarithms of length at
  most $\lfloor (n_B-1)/2\rfloor$.
\end{enumerate}
\end{theorem}

The good set of lines contains a nonempty Zariski-open set and a rational
segment in every positive box; the required derivative order may be taken
below the joint rational differential-module rank of the original $f$. Along
the line the rational coefficients may acquire extra poles, and the
independent-mass recovery can be chosen with a mass-denominator-free
expression; this coefficient property does not automatically transfer to
elimination along an arbitrary line.

\begin{proof}
Let $\cD = \C[a,\partial_a]$, $\cM^0 = \cD f$, $\cM = \C(a)\cM^0$, and define
the differential submodules $\cZ_X^0 = \{v\in\cM^0 : T_v|_{O_X}=0\}$ and
$\cZ_X = \C(a)\cZ_X^0$.

\emph{Step 1: $v\notin \cZ_X^0$ and $C\ne\varnothing$ imply $g_C \in \cD v$.}
Choose a minimal-size set $S$ disjoint from $X$ carrying a nonzero face
coefficient of $T_v$, and pick a spanning forest $H$ of the contracted
components of $G/S - X$. By the face-contraction identities \textsf{R3--5}
(since $H$ extends to a forest in the complement of $X$), applying the
corresponding polynomial differential operator produces
\[
  c \prod_{e\in J} \frac{(M+N)!}{a_e^{M+N+1}}
    \prod_{B\in C} \int_{x_B>0} e^{-a_B\cdot x_B - w_B/Q_B(x_B)}
      \Psi_B(x_B)^N \prod_{i\in B} x_i^M\,\dd x_B,
  \qquad c\ne 0,
\]
where $Q_B = \sum_{i\in B} x_i^{-1}$ and $J$ consists of the remaining
intra-shore self-loops. Here the flow in each tree bundle is fixed by the
shore total injection, the loop momenta of distinct bundles are independent,
the first Symanzik polynomial factors bundle by bundle, energies add across
bundles, and self-loops contribute zero energy; only extendability to a forest
(\textsf{R5}) is used for the rest of the graph. Clearing the self-loop
denominators by multiplying by powers of $a_e$ and applying the interleaved
recovery \textsf{IR1} independently on each bundle $B$ (with $p=N+1$,
$c_i=M+N+1$) yields $g_C\in \cD v$. The Euler readings are performed bundle by
bundle; later matrices need not differentiate other bundles. For a pure
positive scalar, one may retain the original powers: with
$l=\sum_{e\in H}\nu_e$, taking $p=2l+1$ and $c_i=\nu_i+2l$ on each bundle, the
explicit bond-inversion bound \textsf{OI} (Theorem~\ref{ch04:thm_oi}) gives
total increment at most $(q+2l)h_G + \sum_{B\in C}(n_B-1)$, with only integers
and powers of $w_B$ as denominators. For a general $v$ one uses the constant
$c$ of the \textsf{AM4} formula, which may involve unknown face constants, and
the explicit bound is not applied to it.

\emph{Step 2: $X$ surviving implies $g_C\notin \cZ_X$.}
If $A(a)g_C \in \cZ_X^0$ for some nonzero polynomial $A(a)$, the inverse
distribution of $H_X$ is $\delta(x_{E-X})H_X(x_X)$. Separating normal Dirac
derivatives yields a nonzero constant-coefficient operator
$P(\partial_{x_X})$ annihilating
$H_X = \prod_B \Psi_B^{-1} e^{-w_B/Q_B}$ on $O_X$. Writing
$H_X = \int \exp(-\sum_{i\in X} x_i |k_i|^2)\,\dd\lambda$ via 2D momentum
integrals with $\sum_{i\in B} k_i = p_B$, $|p_B|^2=w_B>0$ (one chooses a real
2D vector $p_B$ with this norm and $n-1$ free 2D vectors on each bundle, so
the measure is a positive Lebesgue measure times a fixed normalization), and
applying $\overline{P}(\partial_{x_X})$ shows that $|P((-|k_i|^2)_i)|^2$
integrates to zero against a positive measure. Because $p_B\ne 0$ and
$n_B\ge 2$, each bundle admits a momentum configuration with all $k_i\ne 0$
and two non-collinear momenta; hence the differential of the squared-length
map has full rank ($\lambda_i k_i$ constant forces $\lambda_i=0$). The
product map over $B\in C$ is therefore open, forcing $P\equiv 0$, a
contradiction. For a two-edge bundle with $p_B=0$ the squared-length map has
the same image for different configurations and the argument breaks down.

After clearing denominators, \textsf{AM2} yields for any rational
differential submodule $\cA\subset\cM$:
$\cA\not\subset\cZ_X \Rightarrow \cD g_C\subset\cA$. \textsf{AM3} guarantees
that $\cZ_X$ is proper and $f\notin\cZ_X$; this prevents rational localization
from hiding the original support.

\emph{Step 3: Restriction to a generic affine line.}
From Steps 1 and 2, every rational submodule $\cA\subset\cM$ not contained in
$\cZ_X$ satisfies $\cD g_C \subset \cA$. Over a Zariski-open locus whose
complement is a hypersurface, $\cM$ is a regular-singular connection, each
$\cZ_X$ is a subconnection, and $f$ is pointwise nonzero in every quotient
$\cM/\cZ_X$. A generic affine line has surjective $\pi_1$ onto this open
locus; by Riemann--Hilbert equivalence, the cyclic $\C(t)$-subconnection
generated by $f|_\ell$ comes from a global subconnection $\cA\subset\cM$ not
contained in any $\cZ_X$, so it contains every $\cD g_C$. For $n_B\ge 3$ the
constant $1$ lies in the $F_B$-table; for $n_B=2$, setting $v=w+a+b$,
$\Delta=v^2-4ab$, $s=\sqrt{\Delta}$, direct integration gives
\begin{equation}\label{ch04:eq_am7}
  F_2 = s^{-1}\log\!\frac{v+s}{v-s}, \qquad
  2\Delta\,\partial_a F_2 + (\partial_a\Delta)F_2 = 2(2-v/a),
\end{equation}
whose right-hand side is nonzero in $\C(a,b)$, recovering $1$ (though not
$\log(a/b)$; this explains the restriction on the number of edges in the
second item of \textsf{AM1}).
\end{proof}

\emph{Boundary and scope.} Whenever at least one nonempty selected family is
present, the conclusion includes all of its subfamilies. With no selected bond
we do not claim that a single $f$ can linearly recover $1$. The \textsf{AM3}
proof applies to other target graphs with full-rank squared-length maps, but
the full integral inversion for those targets requires a separate proof.
Completeness here is relative to the recoverable targets; the original graph
may possess other master integrals and period directions. A generic line
makes no promise of a common scale, equal masses, or fixed edges. The
direction counts and exact bounds are developed in \textsf{AD} and
\textsf{AP}.

\subsection{Exact product space, differential order, and treewidth lower bounds}
\label{ch04:sub_ap}

Keep the setup of Theorem~\ref{ch04:thm_am1} with at least one nonempty
family in $\cP$. Let $\cU$ denote the $\C(t)$-linear span of all targets
recovered by Theorem~\ref{ch04:thm_am1} (including the empty product $1$).
For each bond $B\in\bigcup_{C\in\cP} C$, set
\[
  u_B = h_B,\quad m_B = \lfloor(n_B-1)/2\rfloor,\quad d_B = \binom{n_B}{m_B}
  \qquad (n_B\ge 3),
\]
and $u_B=1, m_B=0, d_B=1$ for $n_B=2$. For a two-edge bond $B$ on edges
$i,j$, write $v_B=w_B+a_i+a_j$, $\Delta_B=v_B^2-4a_i a_j$,
$s_B=\sqrt{\Delta_B}$ (positive real branch). By \eqref{ch04:eq_am7} the
two-dimensional rising-power table spans exactly $\langle 1,F_B\rangle$, with
$s_B F_B=\log Z_B$ and $Z_B=(v_B+s_B)/(v_B-s_B)>1$. Each $B$ spans the
linear space
\begin{equation}\label{ch04:eq_ap1}
  \langle Y_{B,i} : 1\le i\le u_B\rangle \;\oplus\;
  \Bigl\langle \prod_{(i,j)\in M}(\log a_i - \log a_j) :
  M\text{ disjoint matching in }B,\ |M|\le m_B\Bigr\rangle.
\end{equation}
For each $A\in\cP$, let $b(A)$ be the $\Q$-vector space dimension of the span
of all multilinear integer polynomials
\begin{equation}\label{ch04:eq_ap2}
  \prod_{B\in C\setminus A} \prod_{(i,j)\in M_B} (X_i - X_j),
  \qquad A\subseteq C\in\cP,\quad M_B\text{ disjoint matching in }B,\ |M_B|\le m_B,
\end{equation}
with variables $X_i$ shared by original edge labels (the empty product gives
$1$).

\begin{theorem}[Exact product rank and differential order (\textsf{AP1})]\label{ch04:thm_ap1}
Let $\ell$ be a generic affine mass line, $D = \ord_{\mathrm{lin}}(f|_\ell)$
the minimal homogeneous linear ODE order over $\C(t)$, and $r$ the graph rank
of the union of all large bonds ($n_B\ge 3$) appearing in $\cP$. Then:
\begin{enumerate}
  \item All $F_B$ ($n_B=2$) and all $\log a_i(t)$ are jointly algebraically
  independent over $\C(t)$ (since the quadratics $\Delta_B$ are pairwise
  coprime with distinct simple roots on $\ell$, and sign-flipping $s_B$ sends
  $Z_B=(v_B+s_B)/(v_B-s_B)$ to $Z_B^{-1}$ while fixing all other $Z_{B'}$ and
  all $a_i$).
  \item Expanding by \eqref{ch04:eq_ap1} gives
  \begin{equation}\label{ch04:eq_ap3}
    D \ge \dim_{\C(t)} \cU = \sum_{A\in\cP} b(A) \prod_{B\in A} u_B.
  \end{equation}
  The upper bound comes from the annihilator dimension
  $2^{n_B}-c_B=h_B+d_B$ (\textsf{MRX}~\S2); the matching package has
  dimension $d_B$ and the variable logarithms remain independent on a
  generic line; for two-edge bonds use the preceding section.
  \item The transcendence degree of the field generated by $\cU$ over $\C(t)$
  is
  \begin{equation}\label{ch04:eq_ap4}
    R = r + \#\{\text{selected }2\text{-edge bonds}\} + \sum_{n_B\ge 3} h_B,
  \end{equation}
  already achieved by the first $R$ consecutive derivatives of $f|_\ell$ from
  order $0$. Over $K_j$, the linear rank of $\cU$ equals
  $\sum_{A} \prod_{B\in A} h_B$ summed over compatible families $A$ of bonds
  satisfying $n_B \ge \max(3, 2j+1)$, which is the exact relative number
  \textsf{AD6}: low bundles and all logarithms already lie over the base
  field, high-bond $Y$'s are independent, and subset closure gives the
  displayed sum. This linear rank refers to the recovered target table;
  enlarging the coefficient field does not increase it.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), on independent masses $\Delta_B = (w_B+a_i+a_j)^2 - 4a_ia_j$ is
irreducible with $a_i$-discriminant $-16w_Ba_j$, and distinct bonds have
coprime $\Delta_B$. On a generic line, the roots of all $\Delta_B$ and $a_i$
are pairwise distinct and simple: distinct simple roots and the absence of
common roots follow from generic transversality and avoidance of
codimension-$2$ loci, or by taking resultants; the mass zeros are avoided as
well. Hence the square classes are independent and the composite of the
quadratic covers contains all independent sign flips. Each $Z_B$ is
nonconstant because $s_B$ is not rational (it has a zero) while $v_B$ is not
identically zero. Flipping the sign of a single $s_B$ sends
$Z_B \mapsto Z_B^{-1}$ while fixing every other $Z_{B'}$ and every $a_i$;
hence any rational relation among $\operatorname{div} Z_B$ and
$\operatorname{div} a_i$ first kills all $Z_B$-coefficients, and then the
distinct mass zeros kill the remaining $a_i$-coefficients. The logarithmic
winding-number matrix therefore has full column rank. Integer translations
along small loops are Zariski dense, and the rank remains full under this
finite cover.
For (2) and (3), the non-ordinary generators $Y_{B,i}$ ($n_B\ge 3$), the
$2$-edge functions $F_B$, and a rank-$r$ basis of edge-log differences are
jointly algebraically independent over $\C(t)$ (by (1) and \textsf{AD3}).
Expanding the product over $C\in\cP$ according to \eqref{ch04:eq_ap1}, each
subset $A\subseteq C$ indexes the factors contributing $Y_{B,i}$; distinct
monomials in $Y_{B,i}$ are independent, and the remaining factors span a
space of dimension $b(A)$ by linear independence of the matching polynomials
in the independent log-difference variables. This yields \eqref{ch04:eq_ap3}
and \eqref{ch04:eq_ap4}. For any finite batch of recovered rows, treat the
basis in \eqref{ch04:eq_ap1} as formal variables, eliminate all other readings
rationally on the frame, write the log differences in $r$ variables, and
multiply over compatible families. The kernel of the resulting polynomial
substitution gives all algebraic relations, because the substituted free
variables are jointly independent; it includes matching identities caused by
shared labels between graphs and decomposition relations when distinct
readings yield the same product.
\end{proof}

\begin{example}[Tightness and unbounded-treewidth families]\label{ch04:ex_ap_bounds}
\begin{itemize}
  \item \emph{Tree of parallel bundles:} Replacing every edge of a tree by a
  parallel bundle $B$ with $w_B>0, n_B\ge 2$ and taking any even $D$ with all
  powers $\ge D/2$, every subfamily is compatible and the full integral
  separates into factors belonging to $\cU$. Large bonds are covered by
  \textsf{OW1}; high powers come from taking $q-1$ $w$-derivatives first,
  then the needed mass derivatives, and \eqref{ch04:eq_am7} applies with
  $w$-derivatives as well. Hence the original integral and all its ordinary
  derivatives conversely lie in $\cU$, and equality holds:
  \[
    \ord_{\mathrm{lin}} f = \prod_B (u_B + d_B), \qquad
    \ord_{\mathrm{alg}} f = \sum_B u_B + \sum_{n_B\ge 3} (n_B - 1),
  \]
  where $\ord_{\mathrm{lin}}$ is the minimal homogeneous rational linear
  order and $\ord_{\mathrm{alg}}$ is the algebraic-dependence order counted
  from $0$. The same formulas for the linear and algebraic orders over $K_j$
  follow from the last item of \textsf{AP1}. A generic line suffices (there is
  only one variable $t$), and different bundles may share the same flow
  squared $w_B$. This is a strict product and transcendence-degree
  additivity; the two magnitudes can differ greatly.
  \item \emph{Simple biconnected graphs of unbounded treewidth:} For $K_{r,s}$
  with $3\le r\le s$ and nonzero momentum injections on all $s$ right vertices,
  each right single-vertex bond has $r$ edges. Keeping the left shore and at
  least one right vertex, and contracting all other right vertices out as
  leaves, any subset of at most $s-1$ such bonds is compatible. A convergent
  positive scalar or a convergent numerator with nonzero interior criterion
  may be used, and only the right single-vertex bonds are needed for the
  bound. In \eqref{ch04:eq_ap1} for each bundle one keeps the constant in the
  basis and counts one unused basis tensor. Hence
  \[
    D \ge (u+d)^s - (u+d-1)^s, \qquad u = h_r, \quad
    u+d = 2^r - \binom{r}{\lfloor r/2\rfloor}.
  \]
  For $s\asymp r^{3/2}$ ($N=rs$ edges), $D \ge 2^{N - O(N^{2/5})}$, already
  achieved by unit-power $D=2$ or power-$2$ $D=4$ scalar integrals. With
  generic injections (every nontrivial vertex subset has nonzero net flow),
  the two shores consisting of one left vertex plus $s-1$ right vertices, and
  its opposite, give $rs$ distinct charged bonds each of size
  $l = (r-1)(s-1)+1$, the loop number plus one. This yields
  $D_j \ge rs\,h_l$ for $0\le 2j\le l-1$. Even with unipotent depth growing
  linearly, the first-segment independence is at least $\sim rs\,2^l$. No
  integral evaluations are used, and neither bound is claimed to be the full
  rank or an optimal lower bound for the original graph.
\end{itemize}
\end{example}

\emph{Arithmetic note (\textsf{AZ}).} Evaluating \eqref{ch04:eq_am7}--type
relations at number-field points gives joint mass rising-power identities.
Ordinary derivative recovery on a generic line uses rational-function
localization, so the coefficients need not lie over the original number
field; point-value conclusions are asserted only for verified
algebraic-descent relations or for lower bounds obtained directly from the
original geometry.

\section{Quotient Allocation, Joint Axis Bounds, and Ultrametric Conditioning}\label{ch04:sec_quotient}

When multiple vertex-partition contractions of a single graph $G$ share a
marked edge $e$ or overlap arbitrarily, their contributions must be combined
without double-counting or assuming that individual shift sequences are
automatically compatible. We present the joint single-axis lower bound
(\textsf{QAX}), the Hall integer-flow allocation theorem (\textsf{QAH}), the
Fuchsian starting bound at infinity (\textsf{QAI}), and the ultrametric
singular-value estimate (\textsf{QAC}).

\subsection{Joint single-axis lower bound over overlapping contractions}
\label{ch04:sub_qax}

Let $G=(V,E)$ be a connected multigraph, $D=2q$ an even integer, $\nu\in\Z_{>0}^E$,
$a_e>0$, and fix real Euclidean external injections. Let $N$ be a
mass-independent polynomial numerator such that $f = X^{(D)}_{N,\nu}$ is
absolutely convergent and the interior criterion \textsf{INR6} is nonzero
(automatic for scalar $N=1$). Mark an edge $e\in E$. Partition $V$ into
nonempty connected blocks, sum the external injections in each block, and let
$S\subseteq E$ be the set of all inter-block edges (requiring $e\in S$; each
$S$ is counted at most once since $G-S$ recovers the partition). Select any
family of contractions of types:
\begin{center}
\begin{tabular}{@{}p{2.0cm}p{7.0cm}p{6.1cm}@{}}
\toprule
Type & Combinatorial condition & Contribution $b_S$ \\
\midrule
B (2 blocks) & Net flow $\ne 0$, $n=|S|\ge 3$ &
  $2^n - \binom{n}{\lfloor n/2\rfloor} - \binom{n}{\lfloor(n-1)/2\rfloor}$ \\
P (multi-block) & Contraction is a 4D primitive-log topology (\textsf{PID1}), $\ge 2$ loops, generic planar flow &
  $(\#\text{ordered comp.\ tree pairs}) - 1$ \\
T (multi-block) & Contraction is a 3-valent branching tree + primitive core (\textsf{PCB}, \textsf{PBA}), strict 2-terminal flow &
  $2^{k-1}(n_H - 1)$ \\
\bottomrule
\end{tabular}
\end{center}
Here $k$ is the number of internal branching vertices of the tree and $n_H$
is the number of ordered complementary spanning tree pairs of the core. Set
$R_e = \sum_S b_S$.

\begin{theorem}[Joint single-axis lower bound (\textsf{QAX})]\label{ch04:thm_qax}
Assume the upstream branch and monodromy lemmas from \textsf{FMX},
\textsf{INT}, \textsf{PCZ}, \textsf{PCC}, \textsf{PBA}, and \textsf{MX2}
(which the source note explicitly marks as pending independent verification).
For generic fixed positive masses $a_{e'}$ ($e'\ne e$), varying only
$a = a_e$, the $R_e$ complete uncut integrals
\begin{equation}\label{ch04:eq_qax2}
  X^{(D)}_{N,\,\nu + j\mathbf{e}_e}, \qquad 0 \le j < R_e,
\end{equation}
are jointly algebraically independent over the algebraic closure of the
composita of $\C(a)$ with any finite collection of connected
monodromy-solvable regular-singular systems and any finite collection of pure
geometric period systems.
\end{theorem}

The algebraic-independence field in Theorem~\ref{ch04:thm_qax} explicitly
excludes ordinary algebraic-letter MPL periods and results generated by
algebraic operations from pure elliptic, K3, or smooth projective
Calabi--Yau period systems alone. If $R_e=0$, no converse assertion is made.
The admissible set of generic positive masses is open dense with real
measure-zero complement in the positive orthant; it is the intersection of
the conditions for the finitely many selected contraction tables and the
chosen starting powers. It is not asserted that every distinct mass point is
admissible. In the partition defining $S$, intra-shore loops are allowed,
all inter-block edges are retained without arbitrary deletion of additional
cross edges, and each labeled edge set $S$ is counted only once. For type~P,
if the flow is known only to satisfy orthogonality or nonvanishing without
verification of the genericity condition, only types~B and~T may be used; for
type~T one takes the maximum certified contribution among the admissible
decompositions of the same $S$, without double-counting $S$.

\begin{proof}[Proof outline]
Write $y=-a$. For each $S$, a rational-coefficient mass-differential operator
$D_S(y,\partial_y)$ extracts from $f$ a target function $u_S$. For type~B, the
reading is the 2D unit-power complete banana
$b_S^{\mathrm{fun}}=F_S$, and
\begin{equation}\label{ch04:eq_qax3}
  D_S(y,\partial_y) f = b_S^{\mathrm{fun}}(y_S).
\end{equation}
For types~P and~T one starts from a nonpositive integer $q_0$ via
\textsf{ING3}/\textsf{INH}, removes the numerator, contracts exactly one
spanning tree in each block, and sets $q_1=q_0-p(H)\le0$ via \textsf{GC4},
where $H$ is the union of the chosen trees. All remaining intra-block edges
become self-loops, contributing nonzero single-valued factors
$\Gamma(p_j-q_1)a_j^{q_1-p_j}$ that are divided out; the remaining density is
$\Psi_S^{-q_1}\exp(-R_S)$ with powers $p|_S$. For type~P one takes
$U_S=\Psi_S^{1-q_1}$, nonzero at the required positive normal. For type~T one
checks the single-core condition in the full-fold normal by \textsf{INB},
starts directly at $r=-q_1\ge0$ from \textsf{INH}~\S3, and uses heat operators
and denominator clearing to obtain a homogeneous operator $U_S$ nonzero at
that normal. Since the intermediate density at $q_1\le0$ and its finitely
many derivatives have polynomial-growth estimates in the positive quadrant
(\textsf{INH}~\S4), sufficiently large $\eta$ is admissible without any
physical nonpositive-dimension hypothesis, yielding
\begin{equation}\label{ch04:eq_qax4}
  D_S f = u_S = U_S(\partial_{y_S}) X^{(2)}_{1,\eta}(y_S).
\end{equation}
In particular, when tree contraction lowers the dimension below zero, one
cannot directly use $\Psi^{1-q_1}$ as a non-characteristic operator for
type~T outside the type~P class; the heat-lowering construction is essential.

Let $G'$ be the Zariski closure of the joint geometric monodromy over all
masses, $V\trianglelefteq G'$ the vertical closure along a generic punctured
$a_e$-line, $\mathfrak{j} = \operatorname{Lie}\operatorname{Rad}_u((V^\circ)^{(\infty)})$,
and $W = \mathfrak{j} f$. Analytic continuation of the joint mass germs shows
that each $D_S$ defines an equivariant homomorphism from the continuation
space of $f$ into that of $u_S$, and after closure $D_S$ maps $W$
equivariantly onto $D_S(W)$; transverse derivatives are required here and are
not additional readings along the $a_e$-line. For type~B,
\textsf{FMX6} places the classical $b_S$-dimensional homogeneous directions in
$D_S(W)$. For types~P and~T, picking a deleted-equation edge $i\ne e$ (at
least three exist), the nodal curve discriminant depends on $e$, so a small
$e$-vertical loop produces a nonzero symplectic commutator in a simple Levi
factor $\mathfrak{s}$; the corresponding ideal lies inside
$\mathfrak{v}^{(\infty)}$, and its intersection with the geometric unipotent
radical lies in $\mathfrak{j}$, yielding a $b_S$-dimensional standard
composition factor in $D_S(W)$.

For simultaneous comparison construct group-algebra elements $C_S$ acting on
$W$ satisfying
\begin{equation}\label{ch04:eq_qax6}
  \text{(i)}\quad C_S\text{ has }b_S\text{ distinct nonzero eigenvalues on a
  subquotient of }D_S(W),\qquad
  \text{(ii)}\quad D_T C_S=0\text{ whenever }S\not\subseteq T.
\end{equation}
For type~B, $C_S$ is an augmentation-ideal element built from loops around
charged-sum critical divisors depending on every mass in $S$
(\textsf{FMX5}), so its image vanishes on every target missing a coordinate of
$S$; for types~P and~T, $C_S$ comes from the full-fold small loops of
\textsf{INT}~\S4, whose nonzero normal coordinates dominate every proper
coordinate projection and which generate independent symmetric groups on the
kernel inverse branches. One specifies diagonal matrices on the resulting
inequivalent standard modules and lifts them back; only the action on these
composition factors is prescribed, and semisimplicity on all of $W$ is not
required.

The support sets are ordered by decreasing cardinality, say
$S_1,\dots,S_t$. Before the $j$-th step the partial sum vanishes on
$D_{S_j}(W)$; adding a sufficiently small scalar multiple $\alpha_j C_{S_j}$
injects $b_{S_j}$ distinct nonzero eigenvalues near $0$, while the previously
separated nonzero eigenvalues remain in disjoint disks away from $0$ by
continuity of the characteristic polynomial. This triangular separation
argument requires no semisimplicity hypothesis and explicitly allows proper
inclusions $S_j\subset S_i$; it does not require the finite labels on a large
support to be fixed by all small-support loops. Choosing one nonzero
eigenvector per eigenvalue yields $R_e$ jointly nonzero analytic germs whose
restrictions to a generic $a_e$-line remain linearly independent, so their
Wronskian is nonvanishing. Lifting the needed unipotent directions past
finite solvable and pure auxiliary systems establishes algebraic independence
of \eqref{ch04:eq_qax2}.

\emph{Scope.} The bound $R_e$ is a lower bound, not asserted to be optimal.
For a fixed original graph there may be many strict two-terminal contractions;
different choices of $e$ give separate single-edge sequence lower bounds,
which are not added together. Absence of contractions of these types is not
claimed to imply MPL nature. Equations \eqref{ch04:eq_qax3}--\eqref{ch04:eq_qax4}
are not an $e$-only numerical algorithm, since transverse derivatives are
used to transport nonzero monodromy directions.
\end{proof}

\subsection{Integer-flow allocation across overlapping shift requests}
\label{ch04:sub_qah}

Retain the graph, Wick-nonvanishing numerator $N$, and qualified support
collection $\{S\}$ with contributions $b_S$ from Theorem~\ref{ch04:thm_qax}.
Suppose we have $q\ge 1$ requests. Request $i$ specifies a nonempty subset
$T_i \subseteq E$ and a starting shift vector $\alpha_i \in \Z_{\ge 0}^E$
supported on $T_i$, with candidate table
\begin{equation}\label{ch04:eq_qah1}
  \cL_i = \bigl\{\partial_y^{\alpha_i+\beta} f :
          \operatorname{supp}\beta \subseteq T_i,\ |\beta| \le q-1\bigr\},
\end{equation}
or the strictly smaller single-edge table
\begin{equation}\label{ch04:eq_qah9}
  \cL_i^{\mathrm{1e}} = \bigl\{\partial_y^{\alpha_i + j\mathbf{e}_{e_i}} f :
                        0 \le j < q\bigr\}
\end{equation}
for any chosen $e_i \in T_i$. (Requests may also specify a union of several
$(T,\alpha)$ options.)

\begin{theorem}[Hall flow allocation and same-numerator runs (\textsf{QAH})]\label{ch04:thm_qah}
Under the same upstream hypotheses as Theorem~\ref{ch04:thm_qax}, suppose the
bipartite Hall/integer-flow condition holds: for every subset
$I\subseteq\{1,\dots,q\}$,
\begin{equation}\label{ch04:eq_qah2}
  |I| \le \sum_{S:\ \exists i\in I,\ T_i\subseteq S} b_S.
\end{equation}
In the special case where requests raise only designated edges and are
concentrated on a fixed edge subset, let $q_e$ be the number of requests
assigned to $e$. A sufficient quota condition is then
\begin{equation}\label{ch04:eq_qah3}
  \sum_{e\in E'} q_e \le \sum_{S:\ S\cap E'\ne\varnothing} b_S
  \qquad(\forall\,E'\subseteq E),
\end{equation}
which is checked by a single maximum-flow computation, yielding lower and
upper quotas for each edge; this is a joint guarantee on the same graph, the
same mass point, and the same batch of values, not a direct product over
unrelated graphs.
Then:
\begin{enumerate}
  \item One can pick one integral from each $\cL_i$ (and even from each smaller
  single-edge table $\cL_i^{\mathrm{1e}}$) so that all $q$ complete uncut
  integrals are jointly algebraically independent over the auxiliary field of
  Theorem~\ref{ch04:thm_qax}. (For a single varying coordinate $J=\{e\}$ or a
  subset $J\subseteq E$, restrict to supports satisfying $S\cap J\ne\varnothing$.)
  \item For explicit mass-independent numerators without knowing which minor
  is nonzero, taking independent positive parameters $\lambda_{i0},\lambda_{ie}$
  in
  \[
    Y_i = \partial_y^{\alpha_i}\!\left(\lambda_{i0}
          + \sum_{e\in T_i} \lambda_{ie}\partial_{y_e}\right)^{q-1} f
  \]
  gives $q$ jointly algebraically independent integrals generically (if each
  parameter is sampled uniformly from $\{1,\dots,M\}$, the failure rate is at
  most $q(q-1)/M$).
  \item Grouping identical triples $(T_i,e_i,\alpha_i)$ with multiplicity
  $c_i$ ($\sum c_i = q$), taking independent positive constants $\lambda_i$
  gives $q$ jointly algebraically independent integrals using a single
  mass-independent numerator per group:
  \begin{equation}\label{ch04:eq_qah10}
    X^{(D)}_{N(F_{e_i}+\lambda_i)^{q-c_i},\;
             \nu+\alpha_i+(q-c_i+j)\mathbf{e}_{e_i}},
    \qquad 0 \le j < c_i.
  \end{equation}
\end{enumerate}
\end{theorem}

The Hall condition \eqref{ch04:eq_qah2} is sufficient, not necessary for
actual independence of the original graph. No assertion is made that an
arbitrary fixed choice of $q$ rows is independent. When all requests are
identical and restricted to a single edge, the entire first consecutive
segment must be independent; this recovers Theorem~\ref{ch04:thm_qax} and
allows an arbitrarily high starting point.

\begin{proof}
Let $V_J \trianglelefteq G'$ be the vertical closure along a generic $J$-slice
($V_e$ for each single axis $e$), $\mathfrak{j} = \operatorname{Lie}\operatorname{Rad}_u((V_J^\circ)^{(\infty)})$,
$W = \mathfrak{j} f$, and $H = \operatorname{Stab}_{G'}(f)$. For each $S$,
the closed normal subgroup $H_S \trianglelefteq H$ generated by full-support
loop elements lies in $\bigcap_{e\in S} V_e$. Concretely, each generator
satisfies
\begin{equation}\label{ch04:eq_qah4}
  g \in \bigcap_{e\in S} V_e
\end{equation}
with all coordinates simultaneously; this follows by applying the fiber
fundamental-group exact sequence to each projection and using normality and
connected closure. Moreover $H_S$ acts trivially on $D_T W$ whenever
$S\not\subseteq T$.

\emph{Simultaneous Levi splitting:} Pick a \emph{single} Levi decomposition
$H = R_u(H) \rtimes L$ with projection $\pi:H\to L$. Since $H_S$ is closed and
normal, $\pi(H_S) = H_S \cap L$ (the image of $\pi(H_S)$ in $H/H_S$ lies in
the intersection of the images of $L$ and $R_u(H)$, which is a normal
unipotent subgroup of a linearly reductive group in characteristic~$0$, hence
trivial). Replacing $C_S$ by $A_S = \pi(C_S) \in \C[H_S\cap L]_{\mathrm{aug}}$
preserves characteristic polynomials on every finite-dimensional $H$-module,
and
\begin{equation}\label{ch04:eq_qah5}
  C_S \in \C[H_S]_{\mathrm{aug}},\qquad
  C_S\text{ has at least }b_S\text{ distinct nonzero eigenvalues on }D_S W.
\end{equation}
Pick an $L$-equivariant section of $W \to D_S W$ and eigenvectors $w_{S,j}$
for these $b_S$ distinct nonzero eigenvalues $\lambda_{S,j}$ of $A_S$. Then
$A_S w_{T,j} = 0$ whenever $S\not\subseteq T$.

For any integers $m_S\ge 1$, the functionals
\begin{equation}\label{ch04:eq_qah6}
  \ell_{S,k} = \operatorname{ev}_y A_S^{m_S+k},
  \qquad 0\le k < b_S
\end{equation}
are jointly linearly independent on $W$ at a generic positive point $y$:
ordered by inclusion, the evaluation matrix against $\{w_{T,j}\}$ is block
triangular with Vandermonde diagonal blocks scaled by nonzero factors
$\lambda_{S,j}^{m_S} w_{S,j}(y)$.

\emph{Mixed-shift annihilation:} For $\varnothing\ne T\subseteq S$, we claim
\begin{equation}\label{ch04:eq_qah7}
  \ell_{S,k} \in E(T,\alpha;y)
  \qquad\text{provided } m_S \ge |T|.
\end{equation}
If $w\in W$ is
annihilated by all $(\partial^{\alpha+\beta} w)(y)$ ($\operatorname{supp}\beta\subseteq T$),
then $\partial^\alpha w = 0$ as a germ on the $T$-slice through $y$. For any
$e\in T$, differentiating in the remaining variables gives a polynomial in
$y_e$ of degree $<\alpha_e$, which is fixed by every loop in $V_e$, hence
$\partial^{\alpha-\alpha_e\mathbf{e}_e}(g-1)w = 0$ on the $T$-slice for all
$g\in V_e$. Taking linear combinations in $H_S\cap L$ and inducting over all
edges in $T$ gives $A_S^{|T|} w = 0$ on the $T$-slice. By duality,
$\ell_{S,k} \in E(T,\alpha;y)$.

For the infinite span, the rank of any subset $I$ of requests is therefore at
least the right-hand side of \eqref{ch04:eq_qah2}. Over the meromorphic
function field, if two consecutive truncation layers $|\beta|=r$ and
$|\beta|=r+1$ have the same span, the span is stable under all $\partial_e$
($e\in T$) and never grows again; thus truncating to $|\beta|\le q-1$
preserves the Hall condition. Linear Hall's theorem selects $q$ independent
rows, yielding (1) for $\cL_i$ (and the vertical Lie orbit gives algebraic
independence).

For the single-edge refinement $\cL_i^{\mathrm{1e}}$, note
$\partial^\gamma w_{S,k}\not\equiv 0$ for every $\gamma$ supported in $S$
(otherwise the annihilation argument gives $A_S^{|S|} w_{S,k}=0$,
contradicting $\lambda_{S,k}\ne 0$). Writing $\alpha' = \alpha_i - \alpha_{i,e_i}\mathbf{e}_{e_i}$,
any $w$ killed by $\cL_i^{\mathrm{1e}}$ has $\partial^{\alpha'} w$ polynomial
in $y_{e_i}$, so $\operatorname{ev}_y \partial^{\alpha'} A_S^k$ ($1\le k\le b_S$)
lies in its infinite row span; block triangularity against $\{w_{T,j}\}$
again holds. Claim (2) follows from multilinearity of the nonzero minor in
the distinct monomial parameters $\lambda_{ie}$. Claim (3) follows by letting
$E v_j = v_{j+1}$ denote the shift operator and observing that the Wronskian
of the first $c$ derivatives of $v(t) = (1+tE)^{q-1} v_0$ is nonvanishing and
unitriangularly equivalent to $(1+tE)^{q-c} v_j$ ($0\le j<c$); setting
$t = \lambda_i - a_{e_i}$ produces \eqref{ch04:eq_qah10}. Here each $\lambda_i$
is treated as a constant, and the numerator
$N(F_{e_i}+\lambda_i)^{q-c_i}$ contains no mass dependence; the linear
expansion is only a verification step. The total parameter degree of the
joint determinant is at most $\sum_i c_i(q-c_i)$, which also gives an
explicit failure bound for integer sampling.
\end{proof}

If one prescribes a single varying axis $a_e$, only supports containing $e$
are selected and the requests themselves need not raise $e$; the conclusion
holds on the generic $a_e$-axis and for any finite batch of the axis
auxiliaries above. For a general coordinate subset $J\subseteq E$, one may
use all supports with $S\cap J\ne\varnothing$, or restrict further to a
generic affine line in the $J$-coordinates; for the full joint mass space one
takes $J=E$. Finitely many required tables may be intersected
simultaneously. In general, the axis/slice functionals are first chosen on
the joint mass germs and then restricted to a generic slice where the
selected nonzero minor stays nonzero; the generic affine-line surjectivity
uses the generic hyperplane section theorem, while a coordinate axis directly
uses $V_e$.

\subsection{Fuchsian starting bound at infinity and confluent factorials}
\label{ch04:sub_qai}

For a single-edge request $(T,e,\alpha)$ in Theorem~\ref{ch04:thm_qah}, take a
scalar Fuchsian ODE $L = \sum_{i=0}^k P_i(z) \partial_z^i$ in $z = y_e$
annihilating all continuations of $\partial^\alpha f$ (over the rational
function field of the other masses). Writing $R = \deg P_k$, compute the
indicial polynomial at $\infty$ for leading behavior $z^\rho$:
\begin{equation}\label{ch04:eq_qi1}
  I_\infty(X) = \sum_{i=0}^k [z^{R-k+i}] P_i(z)\, X_{\underline{i}},
  \qquad
  m = \max\!\bigl(0,\, 1 + \lfloor \max \rho \rfloor\bigr),
\end{equation}
where $X_{\underline{i}}$ denotes the falling factorial. Every branch has
$m$-th derivative decaying like a positive power of $z^{-1}$ times polynomials
in $\log z$ as $z\to\infty$.

If additional redundant equations are adjoined to the scalar Fuchsian
equation, one must check directly that the real-exponent condition used here
still holds for all branches of the enlarged equation. If a better growth
bound is already known on the selected solutions (for instance when only
one-sided bounds are available), $m$ may be lowered accordingly. To avoid
specialization drop of order in a parameter comparison, compute the indicial
equation first at generic transverse parameters; for a fixed axis one
recomputes the specialized equation. Once the equation and its indicial
polynomial are given, no period integrals are needed to evaluate
\eqref{ch04:eq_qi1} and the resulting bound $m$.

\begin{lemma}[Confluent rising-factorial positivity (\textsf{QI3})]\label{ch04:lem_qi3}
Let $0 < \beta_1 < \cdots < \beta_g$ be real with multiplicities $r_i$ summing
to $r$, and let $0 \le d_1 < \cdots < d_r$ be integers. Then
\begin{equation}\label{ch04:eq_qi3}
  \det\!\left[\left.\frac{1}{h!}\partial_\beta^h (\beta)_{d_j}\right|_{\beta=\beta_i}\right]_{(i,\,0\le h<r_i),\, j} > 0,
\end{equation}
where rows are ordered by $(\beta_i, h)$ and $(\beta)_d = \Gamma(\beta+d)/\Gamma(\beta)$.
\end{lemma}

\begin{proof}
Multiplying each row group by $\Gamma(\beta_i)$ and clearing $1/h!$ yields a
unitriangular-times-positive-diagonal scaling of the matrix with entries
$\int_0^\infty t^{\beta_i-1}(\log t)^h t^{d_j} e^{-t}\,\dd t$. By the
Andr\'eief identity on $0 < t_1 < \cdots < t_r$, its determinant is the
integral of a product of two determinants times a positive weight: the
generalized Vandermonde $\det(t_l^{d_j})$ and the exponential-polynomial
determinant $\det(e^{(\beta_i-1)u_l} u_l^h)$ ($u_l = \log t_l$). Any nonzero
linear combination of $\{e^{(\beta_i-1)u} u^h\}$ has at most $r-1$ real roots
(divide by $e^{(\beta_1-1)u}$, differentiate $r_1$ times, and apply Rolle's
theorem inductively). Thus both determinants are nonvanishing and positive by
confluent Wronskian normalization.
\end{proof}

\begin{theorem}[Sparse single-edge menus with computable start (\textsf{QAI})]\label{ch04:thm_qai}
Let $q$ single-edge requests satisfy \eqref{ch04:eq_qah2}, with infinity
bounds $m_i$ computed from \eqref{ch04:eq_qi1}. Given \emph{any} $q$ distinct
integers $j \ge m_i$ for each request $i$, one integral can be chosen from
each resulting $q$-element table $\{X^{(D)}_{N,\,\nu+\alpha_i+j\mathbf{e}_{e_i}}\}$
so that all $q$ complete uncut integrals are jointly algebraically
independent over the auxiliary field of Theorem~\ref{ch04:thm_qah}.
\end{theorem}

Within the same single-row menu the $q$ selected orders need only be distinct;
adjacent and widely separated gaps may occur together, and if all requests are
identical, any $q$ distinct orders $j\ge m$ are independent. If request $i$
is offered a set of $L_i$ distinct sufficiently late orders, uniform
sampling without replacement has failure probability at most
$\sum_i (q-1)/L_i$; when every request has at least $L\ge q$ candidates, the
success probability is at least $\prod_{j=0}^{q-1}(1-j/L)$. On a single
varying axis $a_e$, when all selected groups also raise only $e$, one fixed
generic transverse parameter works simultaneously for all candidate orders
as soon as the tail-space condition of Theorem~\ref{ch04:thm_qah} holds, so
no countable batch of transverse exceptions is needed. Requests that must
remain bound into the same fixed-offset segment require the corresponding
segment-allocation results; they cannot be deduced from single-row menus
alone.

\begin{proof}
Take $r$ solutions $g_1,\dots,g_r$ along a generic slice that are linearly
independent modulo polynomials. Their $m$-th derivatives remain linearly
independent and decay as $z^{-\beta} P(\log z)$ ($\beta > 0$). By constant
row reduction, arrange distinct leading pairs $(\beta, \deg P)$. For any
distinct nonnegative integers $d_1 < \cdots < d_r$, factoring $z^{-\beta}$ from
rows and $(-1)^{d_j} z^{-d_j}$ from columns gives leading polynomial rows
$\sum_{h\ge 0} (-1)^h P^{(h)}(\log z)\,(\partial_\beta^h(\beta)_{d_j}/h!)$.
Within each multiplicity-$r_i$ group of equal $\beta$, the top power of
$\log z$ requires selecting $h = 0,\dots,r_i-1$, leaving a nonzero scalar
factor times the confluent determinant \eqref{ch04:eq_qi3}. Hence, for every
finite set of orders and with no restriction on the gaps between them,
\begin{equation}\label{ch04:eq_qi4}
  \det\!\left[g_i^{(m+d_j)}(z)\right] \not\equiv 0.
\end{equation}
Higher-decay terms cannot cancel this leading term even for arbitrarily
large gaps; no single $z$ with uniform control of all remainders is needed.
Since all polynomial solutions of the ODE have degree $< m$, any $r$ distinct
positions $j \ge m_i$ form a basis of the late-row space of rank $r$ for each
request, and any fewer than $r$ such rows remain independent.

In the joint meromorphic function field, choose $q$ constant columns of $W$
on which a set of independent tail representatives from
Theorem~\ref{ch04:thm_qah} remains full rank, and let $r$ be the rank of the
late-derivative rows of one table on these columns. The forward and backward
recurrence stabilizes this rank at the tail-space rank once the order is
large enough; equivalently, after restricting to a generic transverse value,
it equals the dimension of solutions modulo polynomials. Indeed, if a
constant-coefficient combination of derivatives of order at least $m$
vanishes identically, the original combination is a polynomial solution,
whose degree is $< m$. Fixing a generic transverse restriction and choosing a
nonzero minor of $r$ sufficiently late rows, \eqref{ch04:eq_qi4} allows those
$r$ rows to be replaced by any $r$ distinct positions $j\ge m_i$. Conversely,
an extra independent column above order $m$ would remain independent at
later orders by \eqref{ch04:eq_qi4}, contradicting stabilization. Therefore
the Hall condition persists across all sparse menus. The sampling bounds are
obtained by the successive-revelation argument in the single-row case; the
linear algebra is performed over the meromorphic function field, and a
generic transverse slice is selected only to test that an individual
determinant is not identically zero, so no common generic point for infinitely
many candidate tables is required in advance.
\end{proof}

\subsection{Ultrametric singular-value bounds for complex and real nodes}
\label{ch04:sub_qac}

In the Hermite quotient-lattice setup (\textsf{QAL}, \textsf{QAW},
\textsf{QAJ}), let $a_1,\dots,a_r \in \C$ be distinct nodes with $|a_i|\le 1$,
multiplicities $m_i\ge 1$, total degree $D = \sum_{i=1}^r m_i$,
$s = D - r$, $P(t) = \prod_i (t-a_i)^{m_i}$, $U(t) = \prod_i (t-a_i)^{m_i-1}$,
and let $R$ be the matrix of coefficients mapping common polynomial readings
(degree $<D$) to simple node coordinates, with descending singular values
$\sigma_1 \ge \cdots \ge \sigma_r$. Connect nodes by edge lengths
$\min(1, |a_i - a_j|)$, define the single-linkage ultrametric distance
$\rho_{ij}$ as the minimum over paths of the maximum edge length, and let
$g(1)\ge \cdots \ge g(r)$ be the descending predicted profile of \textsf{QAL1}
computed from the negative-log depth tree of $\rho_{ij}$.

\begin{theorem}[All singular values of complex/real node matrices (\textsf{QAC1})]\label{ch04:thm_qac1}
For $r \ge 2$ and every $1 \le j \le r$,
\begin{equation}\label{ch04:eq_qac1}
  |\log \sigma_j - g(j)| \le 200\, D^3 \log(8D).
\end{equation}
For general bounded nodes, an initial affine rescaling changes $\log\sigma_j$
by an explicit bounded error controlled by the operator norm and inverse norm
on polynomials of degree $<D$. All logarithms are natural logarithms. For the
single-point case $r=1$, the coefficient matrix is $R=(0,\dots,0,1)$ up to
transposition conventions.
\end{theorem}

\begin{proof}[Proof outline]
\emph{Antiderivative duality:} Set $n = r-1$ and $Tf = (W(a_i))_{2\le i\le r}$
where $W' = Uf$, $W(a_1)=0$, $\deg f < n$. Form $J$ with columns $1$ and
$W(a_i)$ for $f = 1, t, \dots, t^{r-2}$; then $\|J\|, \|J^{-1}\| \le 1+\sqrt{r}$.
The matrix $Z = J^t R$ has entries equal to the $t^{-1}$ coefficient at
$\infty$ of $W(t)t^j/P(t)$. Its square submatrix $Z_0$ on columns
$0,\dots,r-2,D-1$ satisfies $|\det Z_0| = \prod_{k=0}^{r-2} (s+k+1)^{-1}$,
while $\|Z\| \le D\,2^{3D+1}$, giving
$\log\|Z_0^{-1}\| \le (r-1)(\log\|Z\| + \log D)$. Since $R = J^{-t} Z$,
$|\log\sigma_j(R) - \log\sigma_j(J^{-t})| \le 10\,D^2\log(8D)$.

\emph{Disc counting upper bound:} Let $\beta_1 \le \cdots \le \beta_n$ be the
ascending predicted table without its zero entry. For any $\deg f < j$ with
coefficient $2$-norm $1$, we prove
\begin{equation}\label{ch04:eq_qac2}
  -\log \max_i |W(a_i)| \le \beta_j + 40\,D^2\log(8D).
\end{equation}
By the minimax principle, the negative logarithm of the $j$-th largest
singular value of $T$ is at most the right-hand side (take the minimal gain on
the first $j$ monomials). Adding the constant coordinate, reordering, and
using the antiderivative estimate gives
$\log\sigma_j \le g(j)+60\,D^2\log(8D)$ for every $j$. Define the circle
average
\[
  m_{a,h}(G) = -\log|\operatorname{lc} G|
               + \sum_{\rho:G(\rho)=0}\min(h,-\log|a-\rho|),
\]
which is the mean value of $-\log|G|$ on the circle of radius $R_0=e^{-h}$,
as follows directly from the linear factors. Its slope in $h$ counts roots
inside the disc. For $h=0$ one has $m_{a,0}(U)\le0$, and
$m_{a,0}(f)\le 3D\log2$: after centering at $a$, the coefficient sum is at
most $2^D e^{-m_{a,0}(f)}$, translating back multiplies by at most $2^D$,
while the original coefficient sum is at least $1$. Excise closed intervals
of half-width $\log(16D)$ around all pairwise depths $-\log|x-y|$ among the
at most $3D$ points consisting of nodes, roots of $W$, and roots of $f$.
Clustering these points by untruncated single linkage, any two true
distances differ from their single-linkage value by a factor between $1$ and
$3D$; there are at most $3D-1$ distinct single-linkage depths, so the total
excised length is at most
$(3D-1)(2\log(16D)+\log(3D))$, and hence at most $20\,D\log(8D)$. On every
surviving height $h$, each root lies either within $R_0/(16D)$ or beyond
$16DR_0$ of every node, so clusters nest cleanly; coincident roots are counted
with multiplicity. If
\begin{equation}\label{ch04:eq_qac3}
  |W(a)| < \exp\{-h - m_{a,h}(W')\},
\end{equation}
then $W$ has at least one root in the disc. Otherwise on the boundary
$|(z-a)W'(z)/W(z)| \le (D-1)/(16D-1)<1/2$; taking the circular logarithmic
average and using that the average of $\log|W|$ equals $\log|W(a)|$ when
there are no roots in the disc contradicts \eqref{ch04:eq_qac3}. If $W$ has
$M\ge1$ roots in the disc, the same estimate gives
$|(z-a)W'(z)/W(z)-M| < 1/2$ on the boundary, so the winding number of this
logarithmic derivative minus $M$ is $0$, and the argument principle gives
$M-1$ roots of $W'$ in the disc. Collapsing the excised intervals to their
original lengths recovers the node-tree recurrence of \textsf{QAW}~\S5,
proving the upper bound $\log\sigma_j \le g(j) + 60\,D^2\log(8D)$.

\emph{Matching lower bound:} From the determinant minor \textsf{QAL3},
$\sum_{j=1}^r \log\sigma_j \ge \sum_{i<k}(m_i+m_k-1)(-\log|a_i-a_k|) \ge \sum_j g(j) - D^2\log(2D)$
(real and truncated single-linkage distances differ by at most a factor $2D$).
Subtracting the upper bounds on the remaining $r-1$ indices yields
\eqref{ch04:eq_qac1}. For a finite matrix in the Hermite quotient-lattice
setup, restrict all nodes to fixed small closed discs inside the geometric
good neighborhood; on a slightly larger product neighborhood one has a
holomorphic invertible basis change $H$ with bounded inverse (and if several
groups share a disc, first separate their closed discs and build $H$ on the
Cartesian product). The basis change multiplying by $H$ in the monic
remainder rings is given by Hermite interpolation with the one-variable
Cauchy kernel
\[
  \frac{P(\zeta)-P(t)}{(\zeta-t)P(\zeta)},
\]
integrated over outer circles. Since each circle is bounded away from the
inner discs and the numerator difference quotient is controlled by the
coefficients of the monic polynomials, both for $H$ and $H^{-1}$ the
operator norms and inverse norms have logarithms at most
$O(1+\sum_i d_i)$ after tensor products over finitely many fixed groups.
Consequently the log-singular values of the original expression-coordinate
matrix satisfy the same total error bound.
\end{proof}

The initial affine rescaling for general bounded nodes contributes only an
explicit bounded error controlled by the operator norms and inverse norms on
polynomials of degree $<D$, together with the $(1-D)$-th power scale factor.
The singular-value control concerns linear coefficient amplification; it is
not a statement about rounding errors of physical Feynman integrals being
mutually independent noise.

\section{Bond Contractions, Regularized Faces, and Resonant Inversions}\label{ch04:sec_bond}

This section collects the analytic foundation for extracting charged bonds
from full Euclidean integrals: inverse-Laplace support and uniform scaling
asymptotics (\textsf{C}), regularized contraction-face expansions (\textsf{F}),
pointwise rational bond inversion (\textsf{OI}), the physical extra equation
and resonance locus (\textsf{OR}), and leading tangents of divergent
intermediate banana limits (\textsf{BL}). All estimates are performed in the
Euclidean region. Every final output is a finite sum of convergent complete
Euclidean integrals; the existence of a local pole is never equated with an
unsolvable monodromy problem.

\subsection{Inverse-Laplace support and full-table extraction by mass scaling}
\label{ch04:sub_bond_c}

In the setting \textsf{B1--7} of the bond theorem, represent the Euclidean
Feynman integral $I(a,z)$ as the positive-mass Laplace transform of a
tempered distribution supported on $\R_{\ge 0}^E$:
\begin{equation}\label{ch04:eq_c1}
  T_z = \sum_\gamma \partial_\alpha^\gamma
        \bigl[\mathbf{1}_{\alpha>0} P_\gamma(\alpha,z)\,
        \Psi^{-\lambda} e^{-z^2 R}\bigr],
  \qquad R = Q/\Psi.
\end{equation}
The bracket in \eqref{ch04:eq_c1} is locally integrable and has only
polynomial growth at infinity in the distributional sense; this follows by
sector decomposition or homogeneous scaling (\textsf{B3}). Thus the
zero-extension is taken after distributional differentiation, not by
differentiating the interior density first. The positive-mass Laplace
transform equals $I$, and it is injective (multiply by a strictly positive
exponential, continue to a tube parallel to the imaginary axis, and use
Fourier uniqueness for tempered distributions); $z$ may vary in a small
complex neighborhood of any positive real point. For $L$ strictly larger than
the distribution order of $T_z$, a bond $B$ satisfies $\cD_B I \not\equiv 0$
(where $\cD_B$ multiplies by $\prod_{e\in B} (-\partial_{a_e})^L$) if and only
if $T_z|_{\alpha_B>0} \ne 0$ for some real $z>0$: on $\alpha_B>0$ the factor
$\prod_{e\in B}(-\alpha_e)^L$ is invertible, while on the union of coordinate
hyperplanes it is killed by $T_z$ because multiplying by this product
annihilates all derivatives up to the distribution order. Equivalently, use
width-$\epsilon$ product cutoffs near the union: the $j$-th normal derivative
is $O(\epsilon^{L-j})$, and the cutoff-derivative loss is absorbed by the same
estimate. When \textsf{B7} holds, $T_z$ has the stated density at interior
points; if $P$ is independent of $a$ and nonzero, it is nonzero on the open
positive orthant, which gives part~1 of the bond extraction theorem.

Fix a bond $B$ of size $r=|B|$, set $H = E\setminus B$, $m=|H|$,
$g = \ell(H) = h - r + 1$, and scale $a_B = a$, $a_H = c/t$, $\alpha_B = x$,
$\alpha_H = ty$ as $t\downarrow 0$. Putting $\psi_t = t^{-g}\Psi_G(x,ty)$,
$q_t = t^{-g}Q_G(x,ty)$, $R_t = q_t/\psi_t$, spanning-tree and 2-forest
expansions give
\begin{equation}\label{ch04:eq_c3}
  \psi_0 = \Psi_H(y)\Psi_b(x), \qquad
  q_0 = b_B^2 \Psi_H(y) \prod_{i\in B} x_i, \qquad
  R_0 = b_B^2 \Bigl(\prod_{i\in B} x_i\Bigr) / \Psi_b(x).
\end{equation}
Let $d = \deg_{a_H} P$, $p = m - \lambda g - d$,
$\widetilde{P}_t = t^d P(x,ty,z,a,c/t)$, and $J_t = t^{-p} I(a,c/t,z)$.

\begin{theorem}[Uniform bond-scaling expansion and nonvanishing (\textsf{C6}, \textsf{C9})]\label{ch04:thm_bond_c}
For any integer $J\ge 0$, take $N \ge \deg_z P + J + m + \lambda(r-1) + 4$.
Then uniformly on small complex neighborhoods of any fixed positive $a,c,z$,
\begin{equation}\label{ch04:eq_c6}
  \partial_z^{2N} J_t = \sum_{j=0}^J t^j \Phi_j(a,c,z) + o(t^J),
  \qquad
  \Phi_j = \int_{\R_{>0}^E} e^{-a\cdot x - c\cdot y}\,
           [t^j]\partial_z^{2N}\!\bigl\{\widetilde{P}_t \psi_t^{-\lambda} e^{-z^2 R_t}\bigr\}\,\dd x\,\dd y,
\end{equation}
with $\Phi_j(a,c,z) \to 0$ as real $z\to +\infty$. Moreover, if
$T_z|_{\alpha_B>0}\ne 0$, then for a sufficiently large $J$ the first
nonvanishing index $j\le J$ exists and satisfies
$\lim_{t\downarrow 0} t^{-p-j}\partial_z^{2N} I(a,c/t,z) = \Phi_j(a,c,z)\not\equiv 0$.
Every $\Phi_j$ is a finite sum of polynomials in $(a,z)$ times complete
positive-mass $r$-line banana integrals
\[
  \int_{\R_{>0}^r} \frac{x^\beta}{\Psi_b(x)^\kappa}
  \exp\!\left(-a\cdot x - b_B^2 z^2 X/\Psi_b(x)\right)\dd^r x.
\]
\end{theorem}

\begin{theorem}[Exact mass-independent specialization (\textsf{C4})]\label{ch04:thm_c4}
In the notation of the proof of \textsf{C6}, let $P$ be independent of the
mass-scaling variable and let $P_0$ be its lowest-degree term in that variable,
of degree $u$. For sufficiently large integer $N$,
\[
 \lim_{t\downarrow0}t^{-m+\lambda g-u}\,\partial_z^{2N}I(a,c/t,z)
 =\int e^{-ax-cy}\,
 \frac{\partial_z^{2N}\{P_0(x,y,z)e^{-z^2R_0}\}}
      {\Psi_H(y)^\lambda\Psi_b(x)^\lambda}\,dx\,dy,
\]
and the right-hand side is not identically zero (for fixed positive $x,y$,
$R_0>0$ makes every high derivative of a nonzero polynomial times this
Gaussian nonzero; use Laplace injectivity in all variables $a,c$). No sign
condition on $P$ and no nonvanishing at the critical momentum is required.
It is obtained by replacing $P$ with $\widetilde P=t^{-u}P(x,ty,z)$,
$p=m-\lambda g+u$, $d=0$, $J=0$, and adding $u$ to the choice of $N$.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{ch04:thm_bond_c} and~\ref{ch04:thm_c4}]
Set $\rho = \min_{i\in B} x_i$ and $Y = \sum_{e\in H} y_e$. Routing flow along
shore trees and the minimal-$x$ bond edge yields
$b_B^2\rho/r \le R_0 \le b_B^2\rho$ and $R_0 \le R_t \le C(\rho + tY)$, while
$\psi_t \ge \psi_0$. Term-by-term, $\psi_i/\psi_0 \le C_i(Y/\rho)^i$ and
$q_i/\psi_0 \le C_i\rho(Y/\rho)^i$, so for $0\le sY\le \rho$,
$|\partial_s^j \psi_s^{-\lambda}| \le C_j \psi_0^{-\lambda}(Y/\rho)^j$ and
$|\partial_s^j R_s| \le C_j \rho(Y/\rho)^j$. Writing $U = N - \lfloor\deg_z P/2\rfloor$,
differentiating $z^v e^{-z^2 R_s}$ $2N$ times produces factors
$z^{v+2l-2N} R_s^l e^{-z^2 R_s}$ with $l\ge U$. On the region $\rho\ge tY$,
the $(J+1)$-st Taylor remainder in $t$ loses at most one power of $\rho$ per
$s$-derivative, leaving $\rho^{U-(J+1)-\lambda(r-1)}$, which is integrable
(and completing each lower Taylor term over $\rho<tY$ uses
$\mathbf{1}_{\rho<tY}\le (tY/\rho)^{J+1-j}$). On the boundary region
$\rho < tY$, the factor $t^U$ yields a bound $O(t^{U-p-d}) = o(t^J)$. This
proves \eqref{ch04:eq_c6}; decay as $z\to\infty$ follows by absorbing
$z^2\rho$ into $e^{-z^2 R_0/2}$.

For nonvanishing, let $\widetilde{T}_t$ be the distribution $t^{-p} T_z$
pulled back by $(x,y)\mapsto (x,ty)$ (including $t^m$). On $x>0, y\in\R^H$,
$\widetilde{T}_t$ has a convergent distributional Taylor expansion in $t$ at
$0$ (since $\psi_t/\psi_0$ is close to $1$ on compact boxes). If all
coefficients vanished, real analyticity in $t>0$ would force
$\widetilde{T}_1|_{x>0}=0$, contradicting $T_z|_{\alpha_B>0}\ne 0$. Picking a
nonzero order $J$, its coefficient is $e^{-z^2 R_0}\sum_v z^v A_v(x,y)$ with
$R_0>0$, which remains nonzero after $\partial_z^{2N}$. Its zero-extension
agrees with the nonzero distributional coefficient on $x>0$, so its Laplace
transform $\Phi_J$ is not identically zero.
\end{proof}

For general $P$, write $p=m-\lambda g-d$ and
$\widetilde P_t=t^dP(x,ty,z,a,c/t)$; then
$J_t=t^{-p}I(a,c/t,z)=\int e^{-ax-cy}\widetilde P_t\psi_t^{-\lambda}
e^{-z^2R_t}\dd x\,\dd y$ with integration over the open positive orthant and
$\widetilde P_t$ polynomial in $t$; each Taylor coefficient converges
term-by-term. If \textsf{B7} is nonzero, a purely rational computable upper
bound for the first nonzero order is
\[
  J=\operatorname{ord}_{t=0}\bigl(t^{\lambda g+d}U(x,ty,z)\bigr),
\]
which is nonnegative and finite on $x,y>0$ and equals the order of the
interior density after removing the exponential factor. The least nonzero
index $j$ in the expansion may be strictly smaller, and nonzero contributions
to the distributional coefficient may come entirely from a face $y=0$; no
boundary term is discarded in the argument. Distributive Taylor expansion of
the rescaled zero-extended density, real analyticity in $t>0$, and Laplace
injectivity give precisely the nonvanishing statement of \textsf{C9}.

Each coefficient $\Phi_j$ in \eqref{ch04:eq_c6} is a finite sum of terms
$a^\gamma z^i\int_{\R_{>0}^r}x^\beta\Psi_b(x)^{-\kappa}
\exp(-a\cdot x-b_B^2z^2X/\Psi_b(x))\dd^r x$ with $\kappa\in\Z_{>0}$ and
integer multi-index $\beta\ge0$; all terms can be put over a common $\kappa$
by multiplying by a positive power of $\Psi_b$, and each remains absolutely
convergent. Setting $D'=2\kappa$ and $\nu_i'=\beta_i+1$ gives the standard
Schwinger representation of a positive-mass complete $r$-line banana,
up to a factorial constant. The numerator $P$ need not be homogeneous, and
$z^i$ may have odd degree. There is a nonempty open set of all-distinct
positive $a$ and positive $c$ where \textsf{C9} is nonzero; one then avoids
the finitely many algebraic bad conditions of subsequent steps. This supplies
the input required for monodromy transfer.

\subsection{Regularized face expansions after numerator cancellations}
\label{ch04:sub_bond_f}

Even when mass-dependent numerator cancellations kill the interior density
(\textsf{B7}) of $T_z$, nonzero distributions can survive on coordinate faces
corresponding to contracted graphs $K = G/S$ ($R = E\setminus S$). For any
function of the form $A_K(x,z) = e^{-z^2 R_K(x)} P_K(x,z)/\Psi_K(x)^\kappa$
($\kappa\ge 0$), fix a total order on $E$ and define the iterated finite-part
extension
\begin{equation}\label{ch04:eq_f2}
  \cE_K(A_K) = \operatorname{FP}_{\mu_R=0}\,
               \mathbf{1}_{x>0} \prod_{e\in R} x_e^{\mu_e}\, A_K(x,z),
\end{equation}
taking the Laurent constant term one variable at a time in the fixed order
(treating remaining $\mu_e$ as meromorphic parameters); after deleting edges
one uses the induced order, and one never combines the $\mu_e$ into a single
parameter. If \eqref{ch04:eq_f2} is locally integrable and satisfies
\textsf{B3} termwise, it coincides with the ordinary zero extension. In
Hepp-like ordered sectors, $\Psi_K$ pulls out a greedy monomial attaining all
minimal degrees simultaneously, times a strictly positive closed-box
polynomial, ensuring meromorphic continuation with affine polar hyperplanes
and bounded local pole order; testing against exponential decays or compact
supports and taking scale limits gives polynomial growth at infinity.
Locality also prevents coefficients on later coordinate faces from acquiring
spurious powers of $\log x_e$: when some coordinates stay in a compact
positive box, their $\mu_e$ are integral and participate in no polar
hyperplane, so taking the constant term simply sets those factors to $1$.

\begin{proposition}[Contraction face expansion (\textsf{F1})]\label{ch04:prop_f1}
There exist unique interior functions $A_{S,\gamma}$ of the form above (only
finitely many nonzero) such that
\begin{equation}\label{ch04:eq_f3}
  T_z = \sum_{S\subseteq E} \sum_\gamma
        \partial_{y_S}^\gamma \delta_0(y_S) \otimes \cE_{G/S}(A_{S,\gamma}).
\end{equation}
Consequently, $T_z|_{\alpha_B>0}\ne 0$ if and only if there exist $S$ disjoint
from $B$ and $\gamma$ with $A_{S,\gamma}\ne 0$. If no large charged bond
survives, then every contributing $G/S$ has active blocks of at most one loop,
and taking the positive-mass Laplace transform expresses $I(a,z)$ as a finite
combination of vacuum constants, rational functions, and one-loop simplex
integrals (hence algebraic functions and classical multiple polylogarithms in
the kinematic variables, via \textsf{quadrics}).
\end{proposition}

\begin{proof}
Subtract $\cE_G$ of the interior density for $S=\varnothing$, and induct on
$s=|S|$. Once all smaller faces are subtracted, the remainder is supported on
$y_S=0$ over $x_{E\setminus S}>0$. Test against $\varphi(y/s')$ as
$s'\downarrow 0$ on a positive compact box of $x$. For each existing term
supported on $S'\subseteq S$, write $H = S\setminus S'$, $K=G/S'$,
$g=\ell_K(H)$, and scale $y_H = s' v$. Then
\[
  (s')^{-g}\Psi_K(x,s'v) = \Psi_H(v)\Psi_{G/S}(x) + O(s'),
  \qquad
  (s')^{-g} Q_K(x,s'v) = \Psi_H(v) Q_{G/S}(x) + O(s').
\]
In each sector of $v$, factoring the common greedy monomial of $\Psi_H(v)$
leaves a strictly positive leading term on the closed angular box, so finite
Taylor expansion in $s'$ produces coefficients of the form
$e^{-z^2 R_{G/S}} P(x,z)/\Psi_{G/S}(x)^\kappa$ times functions of $v$. By
locality of $\cE_K$, only $H$-variables enter the finite part, introducing at
most powers of $\log s'$. On the other hand, testing the remainder supported
on $y_S=0$ gives a pure polynomial in $1/s'$ with coefficients
$(-1)^{|\gamma|}\partial^\gamma\varphi(0)$ times the tangential coefficients.
Matching coefficients of powers and logarithms identifies every $A_{S,\gamma}$
uniquely as a function; the exponent $\kappa$ may vary between different
expressions. If $E\setminus S=\varnothing$, the interior function is merely a
polynomial in $z$. The coefficients can be computed by finitely many compact
integrals, Taylor coefficients, and rational operations, but those operations
cannot by themselves decide exact linear relations among arbitrary constants
of this class. For the survival criterion, choose a minimal-size $S$ disjoint
from $B$ with $A_{S,\gamma}\ne0$; its normal coefficient at a general
interior point of that face is uncontaminated by other terms, and the
argument is independent of the choice of finite part (although individual
deeper-face coefficients may depend on that choice). The keys of $G/S$
correspond bijectively to keys of $G$ disjoint from $S$, with the same total
injection, since the two shores stay connected under contraction and
expansion along the connected components of $S$.

When no large charged bond survives, every active block of $G/S$ has loop
number at most $1$ by the block lemma. Taking the positive-mass Laplace
transform of \eqref{ch04:eq_f3} converts normal derivatives to
$a_S^\gamma$ and each remaining monomial to a finite-part expression
\[
  \operatorname{FP}_{\mu=0}\int_{x>0}
  x^{\beta+\mu}\Psi_{G/S}(x)^{-\kappa}
  e^{-a_{E\setminus S}\cdot x-z^2R_{G/S}(x)}\,\dd x ,
\]
plus a polynomial in $z$. Choosing loop variables blockwise makes $\Psi$ a
product and $R$ a sum, with disjoint $\mu$-sets for distinct blocks, so the
iterated finite parts factor as products. Zero-injection blocks may have
arbitrarily many loops; their coefficients are independent of $z$, and they
are not all called multiple-polylogarithm constants. Active bridges contribute
rational functions with positive integer powers. For an active one-loop block
write $x_i=\rho u_i$ with $\sum u_i=1$ and $\Psi=\rho$; then
\[
  F_z(u)=\sum_i a_i u_i+z^2\sum_{i<j}u_i u_j|p_i^\circ-p_j^\circ|^2
\]
is strictly positive on the closed simplex. With
$n=\sum_i(\beta_i+1)-\kappa$ and $\sigma=\sum_i\mu_i$, the block term is
\[
  \Gamma(n+\sigma)\int_\Delta u^{\beta+\mu}F_z(u)^{-n-\sigma}\,\dd u .
\]
If $n>0$, the constant term is obtained directly by setting $\mu=0$. Otherwise
the Gamma factor has a simple pole while the simplex integral is holomorphic
near $\mu=0$; take all but the last variable to $\mu=0$ and then take the
Laurent constant term in the last variable. This produces polynomials,
polynomials times $\log u_{\mathrm{last}}$ (depending on $z$ only through the
polynomial), and polynomials times $\log F_z$. The constant produced by the
Gamma pole does not affect the $z$-variation. Individual divergent terms are
not assigned physical meanings; their complete finite sum restores the
original convergent value. If \textsf{B7} is already nonzero and no large
key exists, multiplying the blocks in \textsf{B2} directly suffices without
the distributional boundary induction.
\end{proof}

\subsection{Pointwise rational inversion of a charged bond}
\label{ch04:sub_bond_oi}

Let $G$ be a connected multigraph with $h$ loops, $D=2q$, positive integer
powers $\nu_e$, positive squared masses $a_e>0$ (arbitrary equalities allowed),
and normalized scalar integral
\[
  I_\nu = \int_{\alpha>0} e^{-a\cdot\alpha - z^2 R} \Psi^{-q}
          \prod_{e\in E} \alpha_e^{\nu_e-1}\,\dd\alpha.
\]
Pick a charged bond $B$ with $n=|B|\ge 3$ and net squared momentum
$W = z^2 b_B^2 > 0$. Pick a spanning forest $H$ on the two shores, set
$J = E\setminus(B\cup H)$, $l = \sum_{e\in H} \nu_e$, $N = 2l$, and
$R_B^{\mathrm{ord}} = (q+N)h + n - 1$.

\begin{theorem}[Pointwise rational bond inversion (\textsf{OI})]\label{ch04:thm_oi}
At the \emph{exact same} positive Euclidean point (including equal masses),
the complete $D=2$ unit-power banana integral $F$ on $B$ (with masses $a_B$
and squared momentum $W$) and all its arbitrary-order mixed mass and $W$
derivatives lie in the homogeneous linear span of $\{I_{\nu+\gamma}\}$ over
$|\gamma| \le R_B^{\mathrm{ord}}$ and $\gamma_e \le q + N + \mathbf{1}_{e\in B}$.
The coefficients are rational functions of $(a_e, p_u\cdot p_v, z^2)$ with no
poles anywhere on the positive Euclidean domain. Only the $2^n-1$ proper
squarefree Euler readings on $B$ are needed (the full subset is eliminated by
Theorem~\ref{ch04:thm_or}). Choosing minimum-weight spanning trees on the two
shores minimizes the bound on $R_B^{\mathrm{ord}}$. No external logarithms,
raw constants, or integrals of other graphs are required. The bound is a
sufficient input window and does not subtract possible savings from merging or
elimination. Masses are differentiated independently and only then
substituted; derivatives along a single common mass ray are not included in
the statement, nor is any claim made that the undifferentiated scalar equals
the sum of the bond integrals or that the whole graph table contains only
these motives. From the same readings one can extract the $h(B)$
nonordinary coordinates, the real logarithms of mass ratios inside each bond,
all admissible products of nonoverlapping differences, and the constant $1$
(using the vector missing one label); $h(B)$ varies independently according to
mass multiplicities, and these algebraic operations are independent of
whether pointwise period comparisons hold.
\end{theorem}

\begin{proof}
Write $\alpha=(x,y)$ with $y$ indexing $H$. Define the normal-ordered
polynomial differential operator
\begin{equation}\label{ch04:eq_oi3}
  \cD = \Psi^N \left(\prod_{e\in H} (\partial_{\alpha_e} + z^2 \partial_{\alpha_e} R)^{\nu_e}\right) \Psi^q.
\end{equation}
Since $H$ is a forest, $\Psi>0$ on the closed positive $y$-orthant for every
$x>0$. Using $\partial_y^\nu(\mathbf{1}_{y>0} y^{\nu-1}) = \Gamma(\nu)\delta(y)$
and taking the Laplace transform ($\alpha\mapsto -\partial_a$,
$\partial_\alpha\mapsto a$) yields the exact distributional identity
\[
  \widehat{\cD} I_\nu = \Bigl(\prod_{e\in H}\Gamma(\nu_e)\Bigr)
  \Bigl(\prod_{e\in J} \frac{\Gamma(\nu_e+N)}{a_e^{\nu_e+N}}\Bigr)
  G_{\mathbf{M},N},
  \qquad M_i = \nu_i - 1\ (i\in B),
\]
where
$G_{\mathbf{M},N} = \int_{\R_+^n} e^{-a\cdot x - W/Q_0} \Psi_B^N \prod x_i^{M_i}\,\dd^n x$
and $Q_0 = \sum_{i\in B} x_i^{-1}$. No $x$-derivative occurs: the transposed
operator differentiates only the test function and polynomials in $y$; the
original density is locally integrable, so pairing against a test function
one may integrate in $x$ first. Almost every $x$ gives the identity, and the
right side is locally integrable in $x$ as well, so this is already a
full-space distribution identity and no $x$-face powers need to be cleared.
The edges in $J$ become self-loops only after contraction, and the
transformation never uses a divergent self-loop integral in the original
dimension; denominator clearing is performed before contraction. The total
degree $(q+N)h$ follows from homogeneity. For the per-edge degree, each
derivative $\partial_{\alpha_e}R$ has numerator
$(\partial_eQ)\Psi-Q\partial_e\Psi$ of degree at most $2$ in every variable
since $\Psi$ and $Q$ are multilinear. If after $r$ steps an intermediate
coefficient is written as $P/\Psi^{2r}$, each per-edge degree is at most
$2r$; in the next step differentiation of the coefficient gives
$\Psi^2\partial_eP-2r\Psi P\partial_e\Psi$, or one multiplies by the above
numerator, or raises the denominator power, all with degree at most $2r+2$.
Right multiplication by $\Psi^q$ and moving derivatives to the right adds at
most $q$, and the interchange used in the transformation only lowers degrees.
Since $(-\partial_a)^\gamma I_\nu=I_{\nu+\gamma}$, passing to proper
squarefree Euler readings on $B$ yields both bounds.

Now set $p=N+1$, $\lambda_i = M_i + N + 1$, $k = \sum\lambda_i$, $d = k - N$,
$D_i = a_i\partial_{a_i}$, $\Theta = \sum D_i$, $u_i = -a_i/W$. Integration by
parts gives the Lauricella system
\begin{equation}\label{ch04:eq_oi5}
  D_i(D_i + \lambda_i) G = u_i(\Theta + d)(\Theta + d + p) G,
  \qquad
  W^{-p}(\Theta+d)_p G = (-\partial_W)^p G = \prod_{i=1}^n (-\partial_{a_i})^{\lambda_i} F.
\end{equation}
Consider a general system $D_i(D_i+c_i)f = u_i(\Theta+A)(\Theta+B)f$ with
scalar parameters $A,B$. At every positive mass and positive $W$ point it can
be eliminated because the top symbol is independent of the parameters.
Explicitly, introduce a total symbol $t$ with $s_i^2 = u_i t^2$; the temporary
degree-$d$ table is $t^{d-|I|}s_I$. Higher relations are reduced using the
multiplication matrix for the relation $t=\sum_i s_i$, eliminating
$|I|\le d-1$; in the weighted norm $\prod_{i\in I}|u_i|$ the compression
matrix has self-adjoint part equal to the identity because the raising and
lowering blocks are mutually negative adjoints, hence it is unconditionally
invertible. Returning to the differential equation adds only lower-degree
terms, so all higher derivatives reduce to the $2^n$ squarefree Euler
derivatives $(D_I f)$, and the local solution is uniquely determined by this
table. Integration by parts in the $x_i$ gives the equation: the left side
inserts $a_i(a_ix_i^2-(\lambda_i+1)x_i)$, while the $Q$-factor is replaced
by $-a_i\partial_{Q_0}(Q_0^{p-1}e^{-W/Q_0})$, i.e.\ by
$u_i\eta(\eta-p)$ with $\eta=W\partial_W$. The boundary at infinity decays
exponentially, and at zero $x_i^{\lambda_i+1}$ cancels $Q_0^{p-1}$; termwise
absolute integrability follows from the polynomial $\Psi_B^N$ and
$Q_0^{-1}\le x_i$. The $F$ case is $p=0$, $\lambda_i=0$, $d=1$, with the same
integration by parts valid. Both maps between the squarefree tables of $G$
and $F$ recover actual readings and are rational transformations pole-free on
the positive orthant; no claim is made that the two intermediate transforms
are mutually inverse on the full space of formal solutions.

To invert the right-hand side of \eqref{ch04:eq_oi5} even at resonant integer
parameters, consider the family $D_i(D_i+l_i)f = u_i(\Theta+s)^2 f$ with
$l\in\Z_{\ge 0}^n$, $s = 1+\sum l_i$. Each $\partial_{a_j}$ maps the $l$-system
to the $(l+\mathbf{e}_j)$-system and is injective on solutions: if
$\partial_{a_j}f=0$, then $(\Theta+s)^2 f = 0$, so every $D_i(D_i+l_i)f=0$;
its solutions have total Euler eigenvalues $-\sum_{i\in I} l_i > -s$, forcing
$f=0$. At $l=0$, the explicit nilpotent series
$\prod_i (-u_i)^{-\epsilon_i}\sum_{\mathbf{j}\ge 0} \frac{(1-e)_{|\mathbf{j}|}^2}{\prod_i(1-\epsilon_i)_{j_i}^2} u^{\mathbf{j}}$
($\epsilon_i^2=0$, $e=\sum\epsilon_i$) furnishes $2^n$ independent local
solutions, so the flat rational connection has full rank $2^n$ everywhere on
$u_i<0$. Therefore every step $\partial_{a_j}$ is a pole-free isomorphism of
$2^n$-dimensional frames, whose inverse recovers all $D_I F$ from
$G_{\mathbf{M},N}$.

\emph{Alternative explicit inversion.} Let $Z_{j,I}$ be the Bessel readings
and set $\mathfrak{L}_i=\partial_{a_i}a_i\partial_{a_i}$. After
\eqref{ch04:eq_oi5} apply
$(-1)^k\prod_i\prod_{v=1}^{\lambda_i}(D_i+v)$. Since
$\prod_{v=1}^{\lambda_i}(D_i+v)\partial_{a_i}^{\lambda_i}
=\mathfrak{L}_i^{\lambda_i}$ and $\mathfrak{L}_i$ acts on the corresponding
$2K_0$ function as multiplication by the position variable $t$, this produces
$Z_{k,\varnothing}$. Using $D_I$ and $D_I\mathfrak{L}_1$ yields the full two
layers $Z_k,Z_{k+1}$. With the raising and lowering matrices $A,B$ of
\textsf{03}, the row functions satisfy
\begin{equation}\label{ch04:eq_oi8}
  Z_{j-1}=-\bigl[Z_j\bigl(W+(2j+1)B+BA+AB\bigr)+Z_{j+1}B^2\bigr](j+A)^{-2},
  \qquad j\ge1,
\end{equation}
which uses only positive $j$, so there is no zero-end contribution. Since $A$
is nilpotent, $(j+A)^{-2}$ is a finite sum. Reaching layer $j=0$ recovers all
squarefree readings of $F$. This method replaces $n-1$ in the bound $R_B^{\mathrm{ord}}$ by $p+k+n+2$ (and one may first apply the preceding
reduction to return to the original $n$-order window); its proof is
independent of the solution-space injectivity argument.
\end{proof}

\emph{Numerator scope and novelty.} For a mass-independent polynomial $P$
that is nonzero at the chosen external kinematics, \textsf{R2} chooses one
nonzero coefficient and gives $\mathbf{M},N$ and an explicit scalar, with
order bound \textsf{R6} plus $n-1$; combining with the present inversion
recovers the same complete two-dimensional table. If $P$ depends on masses,
the same holds under the interior nonvanishing condition \textsf{B7} by the
appropriate version of \textsf{R2}. If only a contact face of \textsf{B6} is
nonzero, one must track the corresponding unknown face constants and avoid
zeros of the chosen scalar, so rational coefficients are not claimed. For a
momentum-dependent numerator one cannot divide a $z$-identity by a polynomial
that vanishes at the chosen point. The squarefree tables above are read
\emph{after} applying the extraction operator, whereas the original-graph
window $|\gamma|\le R_B^{\mathrm{ord}}$ and the per-edge bound address the
actual positive integer powers needed from the original graph. Mass
derivatives, integration by parts, Lauricella systems, and their differential
recursions are classical; see \cite{src_BDFKN} and the references therein. The
claim added here is the reverse rational recovery of the complete charged-bond
subtable at every positive point, including the resonant local invertibility
proof and the original-graph power window, filling the gap that \textsf{R2}
guarantees only recovery of one positive combination.

\subsection{The physical extra equation and the one-dimensional resonance loss}
\label{ch04:sub_bond_or}

Let $Q_0=\sum_i x_i^{-1}$, $D_i=a_i\partial_{a_i}$, $\Theta=\sum_iD_i$,
$\eta=w\partial_w$, $u_i=-a_i/w$, with all $a_i,w>0$. For
\begin{equation}\label{ch04:eq_or1}
  G=\int_{x_i>0}e^{-a\cdot x-w/Q_0}Q_0^{p-1}\prod_{i=1}^n x_i^{c_i-1}\,\dd^n x,
  \qquad d=1+\sum_{i=1}^n c_i-p,
\end{equation}
over any real exponents for which the integral converges absolutely in an
open parameter domain, the two cases needed below are: (a) the \textsf{OI}
case $c_i=\lambda_i$, $p=N+1$; and (b) any convergent physical integral with
massive lines in dimension $2q$, where $c_i=\nu_i-q$, $p=1-q$, with $q$ and
the powers allowed to be positive reals. Positive masses and strict
convergence justify dominated convergence for finitely many derivatives, and
$w$-derivatives are controlled by $1/Q_0\le x_i$. Integration by parts gives
\[
  D_i(D_i+c_i)G=u_i(\Theta+d)(\Theta+d+p)G,
  \qquad \eta G=-(\Theta+d)G.
\]
The zero boundary in the line-by-line integration by parts follows because
$x_i^{c_i+1}Q_0^{p-1}\to0$ when the other variables are fixed; in the
physical power case the exponent is $\nu_i+1$, and the corresponding integral
is controlled directly by a single bounded factor. In addition to
\eqref{ch04:eq_oi5}, the identity
$1-\sum_{i=1}^n(Q_0x_i)^{-1}\equiv0$ yields the exact physical relation
\begin{equation}\label{ch04:eq_or2}
  D_{[n]} G - \sum_{i=1}^n u_i (\Theta + d) D_{[n]\setminus\{i\}} G = 0.
\end{equation}
Indeed, replacing $\Theta+d$ by $-\eta$, the integrand of the left-hand side
is the original density times
$\prod_i(-a_ix_i)\{1-\sum_i1/(Q_0x_i)\}$, whose bracket vanishes identically.
The identity holds for each real-dimensional integral and therefore also as
a meromorphic continuation in the power parameters; its coefficients are
polynomial in the powers.

\begin{theorem}[Top-order elimination and resonance hyperplane (\textsf{OR})]\label{ch04:thm_or}
\begin{enumerate}
  \item On the entire positive Euclidean domain (including equal masses),
  equations \eqref{ch04:eq_oi5} and \eqref{ch04:eq_or2} reduce all mixed mass
  and $w$ derivatives of $G$ to the $2^n - 1$ proper squarefree derivatives
  $\{D_I G : I \subsetneq [n]\}$, with coefficients that are polynomial in the
  power parameters and rational, pole-free on $a_i,w>0$ in the kinematics
  (ordinary $\partial_{a_i}$ derivatives use $a_i$ and $w$ denominators).
  This lowers the total increment bound in Theorem~\ref{ch04:thm_oi}
  by replacing $n$ with $n-1$ without changing the per-edge bound. If only the
  whole-graph momentum is known to be nonzero while some bond satisfies
  $w_B=0$, the pole-free assertion cannot be used for that bond.
  \item In the resonant case $p=N+1$, $c_i=\lambda_i>N$, $k=\sum c_i$, the
  operator $\Theta+A$ maps the $(A,B)$-system to $(A+1,B)$ with kernel
  dimension equal to the number of subsets $I\subseteq [n]$ with
  $\sum_{i\in I} c_i = A$. As $A$ runs from $k-N$ to $k$, only the final step
  $A=k$ ($I=[n]$) has a $1$-dimensional kernel, so the map \eqref{ch04:eq_oi5}
  from $F$ to $G$ has rank exactly $2^n - 1$. Setting
  $P=\prod_{i=1}^n\partial_{a_i}$, $S=\sum_{i=1}^n\prod_{j\ne i}\partial_{a_j}$,
  and $E(f) = S(\Theta+1)f + wPf$, one has $E(f)=C/\prod_i a_i$ on the
  $l=0$ system, the physical relation \eqref{ch04:eq_or2} for $F$ is precisely
  $E(F)=0$, and the forward map restricts to an isomorphism from the
  $(2^n-1)$-dimensional hyperplane $\{E=0\}$ onto the physical image at $G$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), temporarily write $t^{n-|I|}s_I=:e_I$ in the highest-symbol
elimination of Theorem~\ref{ch04:thm_oi}, with $s_i^2=u_it^2$. Multiplying
$t-\sum_i s_i$ by all $t^{n-1-|I|}s_I$ gives the matrix
\[
  Le_I=e_I-\sum_{i\notin I}e_{I+i}-\sum_{i\in I}u_i e_{I-i}
\]
on the columns $|I|<n$. The top symbol of \eqref{ch04:eq_or2} is exactly the
missing column $Le_{[n]}$. The self-adjoint part of the whole matrix is the
identity, so eliminating all degree-$n$ terms has no denominator exception.
At lower total degrees only squarefree terms remain, and higher degrees are
first lowered using \eqref{ch04:eq_or1}. The argument permits substituting
equal label masses at the end, and gives the stated caveat at $w_B=0$.

For (2), first keep $c,A,B$ general complex parameters with $c_i\notin\Z$.
The system \eqref{ch04:eq_or1} at fixed $w$ has $2^n$ independent local
solutions with leading exponents $\beta_i=0$ or $-c_i$:
\[
  \prod_i(-u_i)^{\beta_i}
  \sum_{\mathbf j\ge0}
  \frac{(A+\sum_i\beta_i)_{|\mathbf j|}(B+\sum_i\beta_i)_{|\mathbf j|}}
       {\prod_i(1+\beta_i)_{j_i}(1+c_i+\beta_i)_{j_i}}\,u^{\mathbf j}.
\]
These series converge absolutely near the origin, satisfy the recurrence, and
have distinct characters around the coordinate axes. Hence the curvature of
the rational squarefree frame vanishes identically as a rational function of
the parameters and continues to resonance; the flat matrix directly gives the
full rank from initial Cauchy data, since the squarefree frame is already the
system for distinct labelled derivatives. At the resonant values, the kernel
of $\Theta+A$ consists of all solutions of $D_i(D_i+c_i)f=0$ with total Euler
eigenvalue $-A$, equivalently all Cauchy data in the positive domain. Since
$c_i>0$, its dimension is the number of subsets $I$ with $\sum_{i\in I}c_i=A$;
every proper subset sum is $<k-N$, so only $A=k$, $I=[n]$ gives a
$1$-dimensional kernel, and the map \eqref{ch04:eq_oi5} has rank $2^n-1$.

To identify the missing hyperplane, on the $l=0$ system
$D_i^2f=u_i(\Theta+1)^2f$ (the $p=0$, $\lambda_i=0$, $d=1$ case of
\eqref{ch04:eq_oi5}) one has
$\partial_{a_i}D_i f=-w^{-1}(\Theta+1)^2f$ independent of $i$, and
likewise $\partial_{a_i}D_i(\Theta+1)f$ is independent of $i$. Expanding
$(D_j+1)E(f)$ leaves the last term
$-(\prod_{i\ne j}\partial_{a_i})(\Theta+1)^2f$; after combining the terms of
$S$ omitting $j$, the remainder cancels pairwise for $i\ne j$ by the second
identity. Thus $(D_j+1)E(f)=0$ for every $j$, so $E(f)=C/\prod_i a_i$. The
relation \eqref{ch04:eq_or2} for $F$ is $E(F)=0$, and by the invertible matrix
of part (1) this is a nonzero linear constraint on squarefree initial data,
with kernel of dimension exactly $2^n-1$.

Conversely, if $E(f)=0$, set
$g=(-1)^{\sum M_i+(n-1)p}\partial^{\mathbf M}S^p f$, where
$\mathbf M=(M_1,\dots,M_n)$. Ignoring the sign first, from
\[
  (\Theta+1+r(n-1))S^rf=S^r(\Theta+1)f=-wPS^{r-1}f \qquad (r\ge1),
\]
application of $\partial^{\mathbf M}$ gives the required lowering and
$S(\Theta+d)g+wPg=0$, which is equivalent to \eqref{ch04:eq_or2}. For
$g_r=S^rf$, commuting $D_i(D_i+r)$ through $S$ in the $i$-th equation raises
both total parameters by $n-1$ in the terms containing $\partial_{a_i}$; the
terms omitting $i$ contribute in addition
\[
  \Bigl(\prod_{j\ne i}\partial_{a_j}\Bigr)D_i g_{r-1}
  =a_iPg_{r-1}=u_i(\Theta+1+r(n-1))g_r,
\]
raising the second parameter by one. Both initial values are $1$, so after
$r$ steps the parameters are $(1+r(n-1),1+rn)$; ordinary partial derivatives
then raise both parameters and the corresponding $c$'s to the target values,
and applying the lowering formula $p$ times gives \eqref{ch04:eq_oi5}. Thus
the forward matrix is injective on $\{E=0\}$, and since both dimensions are
$2^n-1$ its image is exactly the $G$-hyperplane \eqref{ch04:eq_or2}; the
reverse matrix gives a genuine inverse on that hyperplane. Since the
$c_i>0$, the kernel count at resonance agrees with $2^n-1$; the argument also
covers the stated real-exponent range by continuity in the parameters.
\end{proof}

\begin{remark}[Physical range of the resonant bound]\label{ch04:rem_or_range}
The resonant hyperplane need not be generated by physical rows. The full
labelled continuation row space of $F$ has dimension
$2^n-\binom{n}{\lfloor n/2\rfloor}$ (from $K$ and $\partial_w\Phi$ of \textsf{OH});
the two dimensions in the proof are not to be identified. The bound $n-1$
cannot in general be lowered to $n-2$ even for equal (congruent) masses: each
degree-one reading gives one term, whereas the cross-$w$ function needs at
least $h=n-1$ terms plus one constant term, and dropping the highest order
leaves $n-1$.
\end{remark}

\begin{remark}[Literature comparison]\label{ch04:rem_or_lit}
General Lauricella resonances and the missing-equation phenomenon for banana
$D$-modules are also studied in \cite{src_BanD} (arXiv:2611.27546) and
\cite{src_BytevC}; these are cited purely for comparison, and neither is a
logical dependency of Theorems~\ref{ch04:thm_oi}--\ref{ch04:thm_or}. The
increment claimed here is limited to the OI resonance inversion, the
positive-real pole-free elimination, and its uses; priority for general
Lauricella resonance or for the missing-equation phenomenon is not claimed.
\end{remark}

\subsection{Divergent intermediate banana limits and exact tangent count}
\label{ch04:sub_bond_bl}

Take $r\ge 3$ labelled edges with positive squared masses $a_i$ (multiplicities
$d_j$, $C$ distinct mass classes, permutation group $\Gamma$; masses may
repeat). The condition below is that the multiset is separated or satisfies
the \textsf{LG} requirement, which includes every odd $r$. Let
$B = (\Q[X_1,\dots,X_r]/(X_i^2))^\Gamma$, $T=\sum_i X_i$,
$p = \dim B = \prod_j (d_j+1)$, and write $\overline{X}_I$ for the
class-average monomial. This subsection treats an intermediate finite part:
it does not identify a formal value of a divergent parallel graph with a
physical integral, and its output concerns variation matrices at fixed
momentum rather than sums of independent derivative lengths of separate
functions.

For $D=2q$, $b=q-1$, $q\ge 2$, introduce the radial variable $t$ and
\[
  j_b(z)=\sum_{j\ge0}\frac{(-z)^j}{j!(b+j)!},
  \qquad H_b(h)=\int_0^\infty t^b j_b(wt)h(t)\,\dd t,
\]
with kernels $f_i=2K_0(2\sqrt{a_it})$, $g_i=t\partial_tf_i$, and
$e_I=\prod_{i\in I}g_i\prod_{i\notin I}f_i$. For shifts
$\delta_i\in\{-1,0,1\}$ with $I=\{i:\delta_i\ne 0\}$ and
$s = \#\{i:\delta_i=-1\}$, define the finite-part radial Hankel transform
$L_b(s,I) = \operatorname{FP} H_b(t^{-s} e_I)$ (taking the
$\epsilon^0(\log\epsilon+2\gamma)^0$ coefficient as in
Section~\ref{ch05:sub_lp_la_xo_stn}), and set
\[
  \chi(s) = \begin{cases} 2 & s=0,\\ 1 & 1\le s\le b,\\ 0 & s\ge b+1. \end{cases}
\]
The original integral converges when $s\le b$. Multiplying the parallel
graph with powers $q+\delta_i$ by $\prod_i\Gamma(q+\delta_i)$ gives
$L_b(s,I)$ times $(-1)^{|I|}\prod_{\delta_i=1}a_i^{-1}$, using
$f_{i,-1}=-g_i/t$ and $f_{i,1}=-g_i/a_i$. Only $0\le s\le |I|$ is needed;
arbitrary intermediate $s$ is allowed during the derivation.

\begin{theorem}[Leading tangents of divergent banana limits (\textsf{BL1})]\label{ch04:thm_bl1}
In any collection of readings $L_b(s,I)$ whose associated elements
$T^{\chi(s)}\overline{X}_I \in B$ are linearly independent, the functions
$L_b(s,I)$ possess the same number of linearly independent
\emph{single-valued} monodromy tangent vectors at every sufficiently large
positive $w$. These come from the actual joint continuation system of
\textsf{LP} and \textsf{LG}; $X$ is drawn entirely from the stable derived
unipotent radical and lies inside the Lie ideals generated by the classical
Levi ideals. Adding an arbitrary single-valued polynomial to a reading does
not change the conclusion, and directions from different mass multisets may
be added at the same $w$ by \textsf{LG1}. For $q=2$, taking all $s\ge 2$, with
one choice per label shape $I$ (each column may independently choose which
edges have low and which high powers, consistently with $I$ and $s$), yields
exactly $p - C - 1$ independent physical-row unipotent tangent vectors (the
basis of all average monomials of degree $\ge 2$). Adding all three-tier
choices of the same mass table does not increase this intermediate tangent
count. The bound is for the intermediate finite-part system, not a claim that
the same upper bound persists after returning to the original graph.
\end{theorem}

\begin{proof}
Write the labels of $B$ as $t_i$, and set $\tau=2\pi i$,
$\varepsilon_i=t_i/\tau$, $e=\sum_i\varepsilon_i$, and $T=\tau e$; all units
and powers are expanded in the finite nilpotent ring. Put
\[
  \langle P,H\rangle=\tau^r\operatorname{top}(PH),\qquad
  A(w)=\exp\Bigl(-\sum_i\varepsilon_i\log a_i\Bigr)C(e)w^e,
  \qquad C(u)=e^{-2\gamma u}\frac{\Gamma(1-u)}{\Gamma(1+u)}.
\]
For $P\in B$, in even $r$ require $\operatorname{top}(TP)=0$. By
\textsf{PS2} and \textsf{LG1}, one and the same Lie element gives the actual
physical variations
\[
  \Delta_P V_I=D_I f_{TP},\qquad
  \Delta_P U_I=D_I(z_{TP}+\tau\beta(P)),\qquad
  \Delta_P F=\partial_w f_{TP},
\]
where $D_I=\prod_{i\in I}a_i\partial_{a_i}$ and $f_{TP}$ denotes the
\textsf{LP} solution row, distinct from the single-edge $f_i$. If only
degrees $0,\dots,r-2$ are used, the even-$r$ condition is automatic. When $P$
has fixed labels, label-mass derivatives are taken before averaging. From
the convergent series of \textsf{LP5},
\[
  \begin{aligned}
    \Delta_P V_I&=\tau\langle P,(-\varepsilon)_I eA(w)\rangle+O(w^{-1}\log^M w),\\
    \Delta_P U_I&=\tau\langle P,(-\varepsilon)_I A(w)\rangle+O(w^{-1}\log^M w).
  \end{aligned}
\]
In the second identity the $-1$ of $z_{TP}$ cancels $\tau\beta(P)$ exactly;
omitting this constant would invalidate the test of all new degrees of
freedom. The remainder has the same form under finitely many Euler
derivatives, coming from a convergent power series in $w^{-1}$ times a
finite logarithmic polynomial.

Every $L_b(s,I)$ lies in the rational-linear hull of $V$, $U$, and
single-valued constants, with the algorithm of \textsf{SC} and \textsf{PW9}.
Keep the two-dimensional part, since it also contributes to the minors to be
chosen. One computes
\begin{equation}\label{ch04:eq_bl6}
  w^{q-s} \Delta_P L_b(s,I)
  = \tau \langle P,\, (-\varepsilon)_I e^{\chi(s)} R_{b,s}(e) A(w)\rangle
    + O(w^{-1}\log^M w),
\end{equation}
with a function $R_{b,s}(e)\in\Q[e]/(e^{r+1})$ whose constant term is
\begin{equation}\label{ch04:eq_bl7}
  R_{b,s}(0) =
  \begin{cases}
    b! & s=0,\\
    (b-s)!/(s-1)! & 1\le s\le b,\\
    (-1)^{s-b}/((s-1)!(s-1-b)!) & s\ge b+1.
  \end{cases}
\end{equation}
Here are the four boundary-safe steps:
\begin{itemize}
  \item $s=0$: apply $(-\partial_w)^bD_IF$ using $F=\partial_w\Phi$; this
  gives the factor $e^2\prod_{j=1}^b(j-e)$.
  \item $1\le s\le b$: put $G_s=H_s(t^{-s}e_I)$. Then $G_1=V_I/w$ and
  $(\eta+s)G_s=G_{s-1}$; termwise $(\eta+s)j_s=j_{s-1}$ with all integrals
  convergent. Also $G_s$ lies in the $V$-hull: for example, the banana with
  $s+1$ dimensional parameters has massive core plus one massless power-one
  line, and mass Euler derivatives supply the marks, restored by \textsf{OW1}.
  Hence the operator in the variation formula acts. For $s\ge2$ the leading
  term $w^{-1}w^e$ is divided at each step by $s-1+e$; a homogeneous
  constant times $w^{-s}$ only affects subleading terms, and the remainder
  at $s=2$ gains at most one logarithm. Finally apply
  $(-\partial_w)^{b-s}G_s$, gaining $\prod_{j=1}^{b-s}(j-e)$ on the leading
  term and giving the second line of \eqref{ch04:eq_bl7}.
  \item $s=b+1$: put $J_b=L_b(b+1,I)$. Since $J_0=-U_I$ and
  $bj_b=j_{b-1}+zj_{b+1}$, one has $bJ_b=J_{b-1}+wG_{b+1}$. The new term's
  leading part contains $e$, and by the expansion above it is a unit with
  constant $-1/b!$.
  \item $s>b+1$: use $A_+e_I=\sum_{i\notin I}e_{I+i}$,
  $A_-e_I=\sum_{i\in I}a_i e_{I-i}$, and the position-basis action
  $\theta=t\partial_t\mapsto A_++tA_-$. With $u=s-1>b$,
  \[
    t^{-1}\theta(\theta+b)(t^{-u}v)
    =t^{-u-1}(A_+-u)(A_++b-u)v+t^{-u}C_1v+t^{-u+1}C_2v.
  \]
  Integrating the left side against $j_b$ gives $-wL_b(u,v)$ plus endpoint
  cutoff constants. The endpoints involve only $w$-polynomials and mass
  logarithms, which $\Delta_P$ kills. The inverse of the rightmost high pole
  coefficient is a polynomial in $A_+$, so both $C_j$ terms are suppressed by
  at least $w^{-1}$ after scaling. In the leading term $A_+$ multiplies by
  $-e$, so it suffices to multiply the previous unit by
  \[
    -\frac{1}{(u+e)(u-b+e)}.
  \]
  No boundaryless integration by parts in the divergent region has been used.
\end{itemize}

To prove independence, partition the associated elements
$T^{\chi(s)}\overline{X}_I$ by homogeneous degree $d$ and choose rows
$P\in B_{r-d}$ perfect-dual to each block. The
top pairing on labelled monomials is nondegenerate and remains so after
averaging. Since all occurring $d$ are at least $2$, the required $P$ are
realized by the variations above. Ordering blocks by $d$ makes
\eqref{ch04:eq_bl6} triangular with invertible constant diagonal blocks and
finite logarithmic-polynomial remainders, so any determinant including the
errors tends to a nonzero constant. Different mass tables are realized
simultaneously at the same $w$ by the slotwise directions of \textsf{LG1}.

It remains to justify the exact count. If $P$ has degree $r-1$ or $r$, then
$f_{TP}$ is constant, so $\Delta_PF=0$ and every nonempty $\Delta_PV_I$
vanishes; also $\Delta_PU_I=0$ for $|I|\ge2$ by \textsf{LP5}/\textsf{PW10}.
In the recursion on the region $s\le|I|$, each $C_j$ lowers the number of
marks by at most the drop in $s$, while inverse $A_+$-polynomials only add
marks. Hence any eventual $U$-call has at least $q\ge2$ marks, while a
$V$-call without marks can occur only through $F$-derivatives. Thus these
high-degree $P$'s contribute nothing to the full table. By \textsf{PS2} this
parametrizes the whole physical-row tangent space, giving the upper bound
$p-C-1$.

Previously known cross-dimensional convergent massive banana tables carry only
$p-c-1$ relative degrees of freedom. In four dimensions the intermediate
finite part may have strictly more, $p-C-1$, because divergent intermediate
contractions are allowed; the next chapter realizes these extra directions on
an original graph that never diverges. No maximal cut or numerical fit is
used.
\end{proof}

\section{Polar Classes, Top Laurent Layers, Primitive Extensions, and Thresholds}\label{ch04:sec_polar}

\subsection{Necessary and sufficient mixing criterion for top layers}
\label{ch04:sub_pc}

In the cyclic-closure setting (\textsf{UCY}, \textsf{CC}), let $B$ be the set
of maximal elements of the support $\Gamma$, all of total degree $m$. For a
single scalar input whose top term (after substituting $p+Hx$) is
\[
  A_m(w;x) = w^b \sum_{\gamma\in B} c_\gamma(w) \prod_\mu \bigl(Y_\mu(w) x_\mu\bigr)^{\gamma_\mu}
\]
with $c_\gamma$ nonzero rational, $b\ge 0$, and nonzero rows $Y_\mu = r_\mu H_\mu$
with $r_\mu$ rational. For algebraic input all needed coefficients may be
replaced by algebraic constants; polynomial weights may already be summed into
$c_\gamma$, and lower total-degree terms need only have support in $\Gamma$ and
satisfy \textsf{CC1} and the required regularity. Partition the banana types
into odd-edge types $O$ ($n_\mu\ge 3$, symplectic), even-edge types $E$
($n_\mu\ge 4$, orthogonal), and double-line types $D$, with
$Y_\mu = (\text{rational})/\sqrt{(w+\alpha_\mu)(w+\beta_\mu)}$.

For $\mu\in E$, set $T_\mu = Q_\mu^*(Y_\mu, Y_\mu)$. The horizontal symmetric
matrix equation $Z' = A_\mu Z + Z A_\mu^{\mathsf{T}}$ (where
$H_\mu' = A_\mu H_\mu$) has a unique one-dimensional rational solution space;
consequently $T_\mu$ is rational and can be written $T_\mu = r_\mu Zr_\mu^{\mathsf{T}}$,
and a uniform nonzero scalar multiple of $T_\mu$ changes no rank. Enumerating
the common pole orders and the degree at infinity and solving the resulting
linear equations makes this computation finite. For $\mu\in D$, let
$\chi(\gamma)$ be the set of all finite endpoints occurring with odd total
multiplicity across the double-line factors in $\gamma$, including endpoint
$0$; independence of the finite square classes makes this the exact sign
character.

For each pair $(\alpha,\chi)$ indexed by $\alpha$ on $O\cup E$, set
$B_{\alpha,\chi} = \{\gamma\in B : \gamma_O=\alpha_O,\ \gamma_E-\alpha_E\in (2\N)^E,\ \chi(\gamma)=\chi\}$,
$d_\alpha = \prod_{\mu\in O} B_{h_\mu}(\alpha_\mu) \prod_{\mu\in E}[B_{h_\mu}(\alpha_\mu)-B_{h_\mu}(\alpha_\mu-2)]$,
and define
\begin{equation}\label{ch04:eq_pc2}
  g_{\gamma;\alpha}(w) = w^b c_\gamma(w)
  \prod_{\mu\in E} T_\mu(w)^{(\gamma_\mu-\alpha_\mu)/2}
  \prod_{\mu\in D} Y_\mu(w)^{\gamma_\mu},
\end{equation}
with $0^0=1$. Let $k_{\alpha,\chi}$ be the $\C$-linear rank of
$\{g_{\gamma;\alpha} : \gamma\in B_{\alpha,\chi}\}$ (modulo polynomials of
degree $<L$ only when $\alpha=0$ and $\chi=\varnothing$, where $L+1$ is the
starting closed-edge power; for $L=0$ the quotient space is the zero space).
For a group requiring a polynomial quotient, clear denominators by a common
radical and merge $1,\ldots,w^{L-1}$ into the same coefficient matrix, then
subtract $L$ from the rank.

\begin{theorem}[Top-layer mixing criterion (\textsf{PC1})]\label{ch04:thm_pc1}
For a single input in the first base field of \textsf{VJ} at $s=m$, the exact
relative transcendence degree and modulo-base linear rank of the continuous
closure readings equal
\begin{equation}\label{ch04:eq_pc3}
  \sum_{\alpha,\chi} d_\alpha\, k_{\alpha,\chi}.
\end{equation}
With all solvable auxiliaries added, delete the pure double-line $\gamma$'s
before grouping. The table attains the full rank $\sum_{\gamma\in B} h(\gamma)$
if and only if $k_{\alpha,\chi}=|C|$ for every maximal-multiplicity group $C$
determined by $(\gamma_O,\, \gamma_E\bmod 2,\, \chi(\gamma))$ (at minimal
$\alpha_O=\gamma_O$, $\alpha_E=\gamma_E\bmod 2$). In particular, if all types
are odd-edge, every group has size $1$ and no test is needed beyond $c_\gamma\ne 0$
and $Y_\mu\ne 0$. If this first table attains full rank
$\sum_{\gamma\in B} h(\gamma)$, then it reads full rank for every $s$ and in
both base fields of \textsf{VJ} (for $R_s$ and $R_s^{\mathrm{cl}}$); full rank
in all layers necessarily requires top-layer full rank, and any full-rank
assertion is already reached by finitely many consecutive integrals starting
from the chosen closing power.
\end{theorem}

Define the maximal test width
\[
  M = \max_C |C|
\]
over the maximal classes $C$ of fixed $(\gamma_O,\gamma_E\bmod 2,\chi(\gamma))$.
Usually $M$ is much smaller than the total number of directions. If all
types are odd-line, then $M=1$ and no test beyond $c_\gamma\ne0$ and
$Y_\mu\ne0$ is needed; this remains true even when $B$ or some weight $h$ is
large. If the top layer fails to have full rank, \eqref{ch04:eq_pc3} still
gives its exact rank, but by itself does not determine the ranks of all lower
layers; those are obtained from \textsf{CC2} and the rational connection
recursion row by row. Conditional point values inherit \textsf{CC}. Unlike
\textsf{PM}, which allows scalar rows of different powers of the same type,
\textsf{PC1} requires the same row for each type; only the extra scalar weights
may differ.

\begin{proof}
For each orthogonal class, harmonic decomposition of $(Y_\mu x_\mu)^k$
produces a nonzero fixed coefficient times
\[
  Q_\mu(x_\mu,x_\mu)^j T_\mu^j\,\operatorname{harm}\bigl((Y_\mu x_\mu)^{k-2j}\bigr).
\]
Iterating $\Delta_Q$ and reducing modulo the quadratic yields a harmonic
projection that is nonzero whenever $Y_\mu\ne0$, since a nondegenerate
quadratic form cannot divide a nonzero power of a linear form. Symplectic
symmetric powers remain irreducible. Distinct pairs $(\alpha,\chi)$ give
non-isomorphic irreducible modules of the connected product group: on the
connected part an intertwiner is scalar, so it cannot intertwine nontrivial
relative double-line signs. After identifying copies of a fixed
$(\alpha,\chi)$ under their fixed isomorphisms, the constant linear span of
all values is monodromy stable, hence a submodule of the semisimple isotypic
decomposition. By Schur's lemma and the full matrix algebra action (Jacobson
density) when the corresponding common vector function $Z_\alpha$ is nonzero,
the multiplicity space is exactly the span of $(g_{\gamma;\alpha}(w))_\gamma$.
Thus undifferentiated ranks add as in \eqref{ch04:eq_pc3}. Differentiating $L$
times kills precisely polynomials of degree $<L$, the trivial
subrepresentation occurring only in the group $(\alpha=0,\chi=\varnothing)$.
If a table reads full rank on all layers, its projection to the top layer is
full; this gives the \textsf{CC1} top-layer consequence and, via \textsf{CC4},
the lower-layer consequences. Conversely, checking the maximal groups
suffices: if some $T_\mu=0$ with $\gamma_\mu\ge2$, the lowest harmonic layer
directly fails; otherwise the nonzero factors $T_\mu$ divide out cleanly and
each sub-layer uses a subset of the same group, with no new polynomial
quotient needed.
\end{proof}

\subsection{Top two Laurent layers of arbitrary complete graphs}
\label{ch04:sub_pco}

Consider the dimensional-regularization normalization \textsf{PM1} (without an
extra scale $\mu^{2h\epsilon}$) for an arbitrary graph $G$ with $h\ge 1$ loops,
positive integer powers, real Euclidean masses and external flows (allowing
exact zero masses and zero partial flow sums), and optional sparse momentum
numerators of the kind allowed by \textsf{PMi}. Let $K$ be the rational
function field generated by squared masses, external dot products, and explicit
numerator coefficients; if a numerator explicitly contains a coordinate,
adjoin that coordinate to $K$. Scaleless blocks are removed as in \textsf{PMi}
\S2.

\begin{theorem}[Top two Laurent layers (\textsf{PCo1})]\label{ch04:thm_pco1}
\begin{enumerate}
  \item For even $D$, $[\epsilon^{-h}] U_G \in K$, computable by a finite
  purely rational algorithm that also decides whether the term vanishes. For
  rational masses, real rational external flows, and rational numerator its
  value is rational; on general kinematics strata the same rational operations
  apply once the corresponding algebraic equations are given. On generic
  independent kinematics the only physical denominators are the residual
  forest denominators $d_e = a_e + |\sum_{v\in S_e} p_v|^2$, where $S_e$ is
  one side of the tree edge $e$ and contracting vertices merges by original
  vertex sets; each is a squared mass plus a real partial-flow sum squared,
  with no mass differences, and $d_e=0$ makes the block scaleless.
  \item For even $D$, $[\epsilon^{1-h}] U_G$ lies in the $K$-linear span of
  $1$, $\log d_e$ (for positive residual forest edges), and Laurent finite
  parts along physical directions of complete graphs with at most one loop.
  Only graph minors and integer powers of even-dimensional shifts are needed.
  As a function of kinematics, it lies in ordinary multiple polylogarithms of
  algebraic arguments, including branches allowing complex constants; no
  assertion is made that all fixed values at this layer are multiple zeta
  values. The pole order may drop because of specific structure, and the
  highest possible pole is not the first nonzero term of every graph; for
  $h=1$ item~(2) is the finite part itself. No December 2026 preprint is used.
  \item For odd $D$ and $h=2s$, $[\epsilon^{-s}] U_G \in \pi^s K$ (rationally
  computable). For odd $D$ and $h=2s+1$, $[\epsilon^{-s}] U_G$ lies in $\pi^s$
  times the $K$-linear span of physical one-loop finite parts (again in
  ordinary MPLs). No higher poles exist in odd $D$.
  \item Restoring $\mu^{2h\epsilon}$ adds only $2h\log\mu\cdot [\epsilon^{-h}] U_G$
  to item~(2) and leaves the other leading possible poles unchanged.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: projective and forest factors.} Using the recursive minor
decomposition \textsf{PM5--7}, a connected one-loop projective graph is a
single cycle with $\cU=\sum t_e$; Dirichlet integration on the simplex gives
$P_1=e^{\gamma\epsilon}/\Gamma(\lambda)$. In even $D$ the Gamma recurrence
gives constant term $1/(L-1)!$ and linear term $(1/(L-1)!)H_{L-1}$. An acyclic
uncut integral is
\[
  U_0=\prod_e d_e^{-w_e},\qquad d_e=a_e+\Bigl|\sum_{v\in S_e}p_v\Bigr|^2,
\]
where $S_e$ is one side of the tree edge $e$, contraction merges original
vertex sets, and $d_e=0$ makes the block scaleless; its first-order term is
$-U_0\sum_e b_e\log d_e$. A connected two-loop projective graph has no
bridge, self-loop or cut vertex. Since $\sum_v(\deg v-2)=2$, suppressing
degree-two vertices leaves a two-vertex, three-edge theta graph (multiple
initial edges are allowed), with path sums $W_1,W_2,W_3$ satisfying
$\sum_iW_i=2\lambda$. Summing parameters in each path gives
$x_1x_2+x_1x_3+x_2x_3$; inverting $x_i=1/y_i$ preserves the logarithmic
measure, and two Dirichlet integrations (first on the angular-convergence
domain, then by analytic continuation) give
\begin{equation}\label{ch04:eq_po3}
  P_2 = e^{2\gamma\epsilon}\,
        \frac{\prod_{i=1}^3 \Gamma(\lambda - W_i)}{\Gamma(\lambda)\prod_{i=1}^3 \Gamma(W_i)}.
\end{equation}
In even $D$ at most one $\lambda-W_i$ is a nonpositive integer at the center.
Moving the finitely many exceptional Gammas to a neighborhood of $1$ and
writing each as $\Gamma(1+c\epsilon)$ gives Euler coefficient $-c$, and
$\sum_iW_i'=-2$ cancels the total Euler term, so both the residue and constant
term are rational. In odd $D$ the numerator Gammas are regular at
half-integers (possibly negative half-integers), while exactly one denominator
Gamma is half-integral and the rest integral, leaving a rational multiple of
$\pi$. For even $D$ and $s=h$, \textsf{PM3} forces $h$ copies of $P_1$ and one
$U_0$, and only their constant terms are needed. For even $D$ and
$s=h-1$ ($h>1$), there are exactly two allocations: one $P_2$ plus one $U_0$
and the remaining copies of $P_1$, using at most linear terms (giving $K$ and
$K\log d_e$), or one complete one-loop graph plus copies of $P_1$; for $h=1$
one simply considers the original one-loop graph. For odd $D$, both top
layers involve only copies of $P_2$ together with $U_0$ or $U_1$, and only
constant terms are needed.

\emph{Step 2: returning to physical one-loop directions.} On a one-loop graph
all polar faces through the center are simple; equivalently, in each sector
Taylor expansion at most one linear denominator through the center appears,
and each residue in \textsf{PM6} is a one-loop $P_1$ times a forest factor
which is regular or identically zero on the positive center. Choose analytic
extensions $R_i$ of the residues off their faces; then
$U=U_{\mathrm{reg}}+\sum_iR_i/\cL_i$, where the difference has no generic pole
on any polar face and is holomorphic after clearing denominators factor by
factor. Extending the polynomials in \textsf{PM6}, the expressions above for
$P_1,P_2,U_0$ off the projective-sum face, any admissible direction
$w=w^0+\epsilon b$ has pole $\sum_iR_i(0)/d_i$, and its finite part differs
from the $b=0$ finite part only by first derivatives of the analytic
extensions divided by differences of rational slopes. Hence in even $D$ the
difference lies in the $K$-span of $1$ and $\log d_e$; the auxiliary rational
slopes of \textsf{PMi} need not be function generators of item~(2). In odd
$D$ no polar face meets the center.

\emph{Step 3: one-loop finite parts with massless edges and half-integer
indices.} Factor out bridges via $U_0$. In a one-loop graph align the loop
momenta as a single free momentum plus shifts $k+c_i$, and merge propagators
with equal offset and equal mass by adding their powers (equivalently merging
their Feynman parameters). If only one massless propagator remains the result
is scaleless. Write
\[
  F(x)=\sum_i a_ix_i+\sum_{i<j}|c_i-c_j|^2x_ix_j,\qquad
  B=\sum_iw_i^0-L.
\]
If there is only one positive-mass propagator the Gamma formula holds
directly. Otherwise the physical-line integral is
\begin{equation}\label{ch04:eq_po4}
  \frac{e^{\gamma\epsilon}\Gamma(B+\epsilon)}{\prod_i\Gamma(w_i^0)}
  \int_\Delta\prod_i x_i^{w_i^0-1}\,F(x)^{-B-\epsilon}\,\dd x,
\end{equation}
obtained first in the convergence domain of independent powers and then
continued. On the closed simplex $F$ can vanish only at individual massless
vertices $x_i=1$. Near such a vertex put $x_i=1-r$, $x_j=ry_j$ for
$j\ne i$, with the other $y$'s in the standard simplex; then
\[
  F=r\bigl(\ell_i(y)+rQ_i(y)\bigr),\qquad
  \ell_i(y)=\sum_{j\ne i}\bigl(a_j+|c_j-c_i|^2\bigr)y_j>0,
\]
and $\ell_i$ has a uniform positive lower bound on the closed simplex.

If $B\le0$ is an integer, the finite part reduces to polynomial integrals and
$F^{-B}\log F$ against polynomials. This is integrable at the vertices;
regularizing $F+\delta$ with the strictly positive quadratic lemma and taking
the limit gives the result. In the remaining cases the Gamma factor has no
pole. Excise corners $r<\delta$ at each massless vertex and triangulate the
remaining polytope; at $\epsilon=0$ the bulk integral lies in the ordinary MPL
class by the strictly positive quadratic lemma. If $B=m+\frac12$ is
half-integral ($m\ge0$), use
\[
  F^{-m-1/2}
  =\frac{2\Gamma(m+1)}{\sqrt{\pi}\Gamma(m+1/2)}
    \int_0^\infty(F+u^2)^{-m-1}\,\dd u
\]
with a finite upper cutoff $u_{\max}$, triangulate the prism, and let
$u_{\max}\to\infty$; the truncation is algebraic and the finite limit stays in
the same class.

After excision, the radial corner expansion is a Puiseux-logarithmic series in
$\delta\to0^+$; its constant term remains in the ordinary MPL class by
stable collision of the algebraic degeneration, and the difference between
analytic regularization and the cutoff constant is accounted for below. Each
corner contributes terms
\[
  B_n(\epsilon)\,
  \frac{\delta^{\,L-w_i^0+n-\epsilon}}{L-w_i^0+n-\epsilon},
\]
where the regular outer Gamma factor may be included in $B_n$. Terms with
nonzero central radial power give no $\delta^0(\log\delta)^0$ constant. When
$L-w_i^0+n=0$ (possible only in even $D$), the constant is $-B_n'(0)$. The
angular function and its first derivative involve only polynomials times
integer powers of strictly positive affine forms, one logarithm, and Gamma
derivatives. An affine negative power times a logarithm is integrated
variable by variable: an affine change reduces it to $v^j(\log v)^k$ with
$j=-1$ allowed, raising the logarithm power, while independent variables are
integrated as polynomials. All remaining facets still have strictly positive
affine forms, and higher remainders vanish after taking the finite part. This
argument neither assumes convergence of the original one-loop graph in its
original dimension nor that the dlog along an arbitrary given algebraic curve
is ordinary MPL.
\end{proof}

At fixed values, the unconditional content of item~(2) is the explicit
$\C$-linear span of physical one-loop finite parts and logarithms of tree
denominators. The ordinary-MPL conclusion is a function-germ statement and
does not, after specializing to arbitrary complex constants, imply numerical
independence over $\Qbar$. For deeper layers, \textsf{PEx} preserves
arbitrary two-loop complete graphs, so this MPL upper bound cannot be extended
arbitrarily downward.

\emph{Independent rational verification.} The program \texttt{polar\_minors.py}
accepts positive integer powers, rational squared masses, and conserved real
rational external flows, and recursively computes the highest possible pole
order using \textsf{PM5--7}. It first enumerates complement trees and
two-forests, retaining $R=\Psi$ and $T=\Psi A$. On any set the minimum and
maximum degrees of $R$ are $h(A)$ and $r^*(A)$, and the maximum degree of $T$
over $F$ is at most the corresponding $R$-degree, equivalently feasibility of
$F$: forward by \textsf{CR} \S3, and backward because infeasibility forces
$A(t)$ to grow at least linearly under overall rescaling of $F$. When $T$ is
identically zero its maximum degree is $-\infty$. This avoids rebuilding
vertex labels of contracted graphs during the recursion. Each term is handled
by exact rational arithmetic using the finite polynomials of \textsf{PM5}, and
at the top order every subfactor contributes only its top-order part. For odd
$D$ and even loop number first divide out $\pi^{h/2}$. The reference program
has a 500-candidate cap per layer and raises an explicit error when the cap is
reached, never inferring zero from failure.

A second verification uses the zero-external-flow banana with one massive edge
(squared mass $a$, power $\nu$) and $h$ massless edges of powers $\alpha_i$;
set $A=\sum_i\alpha_i$ and $\lambda=D/2-\epsilon$. After removing the Euler
factor, the independent closed formula is
\[
  a^{h\lambda-A-\nu}\,
  \frac{\Gamma(A-(h-1)\lambda)\Gamma(A+\nu-h\lambda)}
       {\Gamma(\lambda)\Gamma(\nu)}
  \prod_i\frac{\Gamma(\lambda-\alpha_i)}{\Gamma(\alpha_i)}.
\]
It follows by convolving the massless powers one at a time using the two-power
convolution
\[
  (k^2)^{\lambda-u-v}\,
  \frac{\Gamma(\lambda-u)\Gamma(\lambda-v)\Gamma(u+v-\lambda)}
       {\Gamma(u)\Gamma(v)\Gamma(2\lambda-u-v)}
\]
(obtained from one Feynman parametrization) and finally integrating radially
against the massive factor by a Beta integral, first in the convergence domain
and then by continuation. The checks also cover the external-independent
two-loop three-edge overlapping pole $-\sum_i a_i/2$, products with bridges,
the third-order zero of the tetrahedron, and the three massless chords of
\textsf{PEx}.

\subsection{Primitive extensions and exact inclusion--exclusion across polar layers}
\label{ch04:sub_pex}

Let $D=2q$ be even, and let $H$ be a connected positive-mass graph with
positive propagator powers strictly satisfying $\nu(A) > q h_H(A)$ for every
nonempty $A\subseteq E_H$; external flows are real Euclidean, prescribed at
the vertices. Choose any finite collection of labeled operations of two kinds:
\begin{itemize}
  \item \emph{IR operation:} add a massless edge of power $q$ between two
  distinct vertices of $H$ (parallel edges are allowed, and a simple graph may
  be completed to a clique); set $c_i = -1/\Gamma(q)$.
  \item \emph{UV operation:} replace a vertex of $H$ (distinct base vertices
  for distinct operations) by a connected graph $C_i$ with positive propagator powers, arbitrary positive internal
  masses, $\nu_i(C_i) = q h_i$ ($h_i>0$), and strict inequality
  $\nu_i(A)>q h_i(A)$ on every proper nonempty edge subset $A\subsetneq C_i$.
  External endpoints and the external injection carried at that vertex are
  fixed and distributed arbitrarily on $C_i$; contracting $C_i$ restores the
  original data. Added IR edges may be attached at expanded-block vertices,
  and a block carrying a new external leg is allowed only when the contracted
  total matches. Set $c_i = \cP_{C_i,\nu_i}/h_i$, where $\cP$ is the
  convergent projective period normalized by $\prod_e 1/\Gamma(\nu_e)$.
\end{itemize}
Both the local input and the whole graph use the per-loop measure
$\pi^{-D/2+\epsilon}$ and the \textsf{PM1} normalization, with no extra scale.
Multiplying every loop uniformly by a scale leaves the conclusion unchanged,
since each contracted block contributes only an analytic factor with constant
term $1$. Any finite linear combination of subset numerator tables satisfying
the hypotheses may be treated together. For each subset $S$ of operations, let
$G_S$ retain only the operations in $S$ (delete other IR edges and contract
other UV blocks), with $G_\varnothing = H$, and define
$F_S(\epsilon) = \epsilon^{|S|} (\prod_{i\in S} c_i)^{-1} U_{G_S}(\nu, q-\epsilon)$.
These scalar uncut identities remain valid after simultaneously raising
base-graph powers.

\begin{theorem}[Exact inclusion--exclusion for IR/UV extensions (\textsf{PEx1})]\label{ch04:thm_pex1}
Every $F_S$ is holomorphic at $\epsilon=0$ with $F_S(0) = U_\varnothing(0)>0$
(so the actual pole order of $U_{G_S}$ is exactly $|S|$). For every subset $T$,
\begin{equation}\label{ch04:eq_px3}
  H_T(\epsilon) = \sum_{V\subseteq T} (-1)^{|T|-|V|} F_V(\epsilon)
  \in \epsilon^{|T|} \R\{\epsilon\}.
\end{equation}
Equivalently, for every $0\le k < |S|$,
\begin{equation}\label{ch04:eq_px4}
  [\epsilon^k] F_S = \sum_{\substack{V\subseteq S\\ |V|\le k}}
  (-1)^{k-|V|} \binom{|S|-|V|-1}{k-|V|}\, [\epsilon^k] F_V.
\end{equation}
\end{theorem}

The coefficients in \eqref{ch04:eq_px3} are finite differences of the
Boolean function $S\mapsto [\epsilon^k]F_S$: the $k$-th normalized coefficient
has a unique multilinear polynomial of degree at most $k$. For $n$ operations,
the coefficients of all $\sum_{j\le k}\binom nj$ graphs with at most $k$
operations reconstruct those of all $2^n$ graphs at layer $k$ and earlier
layers, provided the small graphs' positive-order coefficients are retained.
In particular,
\[
  [\epsilon]F_S = \sum_{i\in S}[\epsilon]F_{\{i\}} - (|S|-1)[\epsilon]F_\varnothing.
\]
The right side of \eqref{ch04:eq_px4} uses original coefficients of order
$k-|V|$; polar parts alone do not automatically determine finite parts.

\begin{proof}
For any edge subset $A\subseteq E(G_S)$, split into base-graph edges $A_0$,
added IR edges $R$, and internal block edges $A_i$. Projecting cycles to the
contracted graph has kernel the internal block cycles, so
$h(A) \le h_H(A_0) + |R| + \sum h(A_i)$. Whenever $A_0\ne\varnothing$, the UV
power count is strictly positive. If only added and block-internal edges occur
with $R\ne\varnothing$, then $R$ is loopless after contracting blocks, so
$h(R)<|R|$ and the inequality is again strict. Equality occurs only on
disjoint unions of whole UV blocks, and any IR-feasible set consists solely of
IR edges whose deletion leaves the graph connected, so $r^*(F)=|F|$. Hence
all candidate faces have $n=0$.

Introduce independent power regulators $z_i$: choose one edge inside each UV
block and increase its power by $z_i$, and also increase each IR edge power by
$z_i$. Check \textsf{PM6} first in the full space of independent powers. A
union of several complete UV blocks is a direct sum of cycle matroids, so its
projective factor $P$ vanishes identically; an IR edge set, after contracting
the rest, becomes a one-vertex multi-loop bouquet, again with $P=0$. Thus
these apparent denominators divide out in the multivariate meromorphic germ,
leaving as the only faces meeting the center the simple polar hyperplanes
\[
  \cL_i = h_i\epsilon+z_i\quad\text{(UV)},\qquad
  \cL_i = -\epsilon-z_i\quad\text{(IR)},
\]
each of order at most one. Returning to the selected $z$-subspace,
$(\cL_i,\epsilon)$ remain independent coordinates. The proof is carried out in
the independent variables $(\epsilon,z)$; it does not replace multivariate
divisibility by the vanishing of a one-variable residue at a point.

On each surviving face, \textsf{PM6} contributes only the constant Taylor term.
Multiplying by $\cL_i$ and restricting gives exactly $U_{G_{S-i}}$ times
$b_i(\epsilon)$. Here $b_i(\epsilon)=e^{\gamma\epsilon}/\Gamma(q-\epsilon)$ in
the IR case, while in the UV case $b_i$ is the shifted projective period of
$C_i$ with one chosen edge power shifted by $-h_i\epsilon$. The projective
angle integral is holomorphic near zero by the original strict inequality, so
$b_i(0)=\cP_{C_i,\nu_i}$; these factors involve no other operation and no
other kinematics. In particular
$b_i(0)/(\partial_\epsilon\cL_i|_{z=0})=c_i$.

Put $E_i=b_i(\epsilon)/\cL_i$ and, in the independent variables
$(\epsilon,z)$, define
\[
  R_T = \sum_{V\subseteq T}(-1)^{|T|-|V|}
        \Bigl(\prod_{i\in T\setminus V}E_i\Bigr)U_V,
\]
where $U_V$ denotes the regulated-power integral with unselected $z$'s absent.
The residues on every $\cL_i$ cancel pairwise, and all other polar faces are
excluded, so $R_T$ is a holomorphic germ. Boolean inversion gives
$U_T = \sum_{V\subseteq T} R_V\prod_{i\in T\setminus V}E_i$. Setting $z=0$
and applying the normalization defining $F_T$ yields
\[
  F_T(\epsilon) = \sum_{V\subseteq T}
    \frac{\epsilon^{|V|}R_V(\epsilon,0)}{\prod_{i\in V}c_i}
    \prod_{i\in T\setminus V}\frac{b_i(\epsilon)}{b_i(0)}.
\]
In the alternating sum \eqref{ch04:eq_px3}, each product factor is replaced by
$b_i(\epsilon)/b_i(0)-1=O(\epsilon)$, so the total order is at least $|T|$;
the constant term receives only $V=\varnothing$, whence
$F_S(0)=R_\varnothing(0)=U_\varnothing(0)>0$. Finally,
$F_S=\sum_{T\subseteq S}H_T$; retaining $|T|\le k$, swapping sums and using
the alternating binomial partial sum gives \eqref{ch04:eq_px4}.

Fixing $k$, the base graph, and a bound on the loop number of each operation
bounds the auxiliary loop number; even if block loop numbers are unbounded,
only $k$ operations need occur together, at the cost of their block periods.
The constants $c_i$ may come from known graph periods, single-block primitive
integrals, or additional data. No claim is made that a block period can be
computed in constant time.
\end{proof}

\begin{remark}[Sharpness of Theorem~\ref{ch04:thm_pco1} and positive-mass blocks]\label{ch04:rem_pex_sharp}
With purely IR operations, $h(G_S)=h(H)+|S|$ and
\begin{equation}\label{ch04:eq_px6}
  [\epsilon^{-|S|}] U_{G_S}
  = \frac{(-1)^{|S|}}{\Gamma(q)^{|S|}} I_H^{(2q)},
\end{equation}
recovering the complete uncut function of any given convergent $H$ at distance
$h(H)$ from the top possible pole. Attaching arbitrarily many massive tree
branches with zero total injection and unit mass leaves the integral
unchanged; completing the resulting graph with IR edges to a clique does not
change (PX6) while making the treewidth arbitrarily large. Alternatively, if
no tree branches are desired, put arbitrarily long massive chains on an
ordinary non-bridge edge: assigning powers to a single denominator does not
change the actual function of $H$, whereas keeping several distinct
propagators can change it. Taking a $D=2$
positive-mass nonzero-flow three-line banana, or its $D=4$ lift to a strictly
convergent three-line graph, puts an elliptic non-MPL function at distance two
from the top, so the MPL bound of Theorem~\ref{ch04:thm_pco1}(2) cannot be
extended one layer lower in general. The same transfer applies to arbitrary
loop bananas or non-bananas, preserving algebraic relation ideals and any
verified Hodge lower bound, but it does not move the type of one coefficient
to all other orders.

If only UV substitutions are used, no massless edge is introduced; each
primitive substitution may have arbitrarily many loops while counting as one
pole. In four dimensions integer-power wheels and zig-zags supply applicable
blocks; already two parallel unit-power bubbles give $h_i=1$, $c_i=1$ and
reach the \textsf{PM3} residual-loop upper bound. These are coefficients of
the actual massive scalar graph; the earlier \textsf{PI} momentum numerator
inserted a primitive period into an absolutely convergent integral, which is a
different reading. With the unified \textsf{PMi} normalization no extra volume
factor occurs. The classical ingredients---main residues of primitive
logarithmic subgraphs, products of disjoint forests, local residues of IR
distributions, and inclusion--exclusion---are standard; the added content is
the simultaneous treatment of arbitrary IR edges and optional UV substitutions
for all complete graphs, with no assumption that extra faces vanish, the exact
order statement \eqref{ch04:eq_px3}--\eqref{ch04:eq_px4}, and \eqref{ch04:eq_px6}.
\end{remark}

\subsection{Polarization threshold and higher harmonic traces}
\label{ch04:sub_pt}

For an $n$-edge massive banana ($n\ge 3$, $a_i>0$, $s=-w$), define the
derivative rows
\[
  f_\lambda(w) = (-\partial_w)^{b_\lambda} \prod_{i=1}^n (-\partial_{a_i})^{k_{\lambda i}} F(w)
               = c_\lambda(w) + r_\lambda(w) p(w),
  \qquad d_\lambda = b_\lambda + \sum_{i=1}^n k_{\lambda i},
\]
with $b_\lambda,k_{\lambda i}\in\Z_{\ge0}$, using a fixed inhomogeneous column
$p(w)$ and homogeneous solution matrix $H(w)$; set
$Y_\lambda(w) = r_\lambda(w) H(w)$ on the homogeneous solution space $E$,
with flat polarization pairing $Q$ and dual pairing $Q^*$. Row labels $i,j$
may come from the same or different operators and need not correspond to
labeled masses; each row may be multiplied by a positive real constant. For
the original dimension $2q$ and powers $\nu_i\ge q$, \textsf{WR3} supplies
$b=q-1$, $k_i=\nu_i-q$. In $f_\lambda=c_\lambda+r_\lambda p$ and
$Y_\lambda=r_\lambda H$, the functions $c_\lambda,r_\lambda$ are rational in
$w$ and may absorb fixed mass logarithms. $E$ is the Betti vanishing-cycle
space with its flat polarization; all mass derivatives are completed before
restoring equal-value masses.

\begin{lemma}[Polarization threshold (\textsf{PT1})]\label{ch04:lem_pt1}
Every row $Y_\lambda$ is nonzero. If $n$ is even, then
\begin{equation}\label{ch04:eq_pt2}
  Q^*(Y_i, Y_j) \not\equiv 0 \iff d_i + d_j \ge n - 2.
\end{equation}
When nonzero, $Q^*(Y_i, Y_j)$ has a pole at the highest physical threshold
$s = \tau = (\sum_{i=1}^n \sqrt{a_i})^2$ of exact order $d_i + d_j - (n-3)$.
\end{lemma}

\begin{proof}
Let $\theta=t\partial_t$ and $u_i(t)=\sum_{j\ge0}(a_it)^j/(j!)^2$, so that
$\theta^2u_i=a_itu_i$. Consider the positive-coefficient homogeneous solution
for $s>\tau$:
\begin{equation}\label{ch04:eq_pt3}
  J(s) = \sum_{l\ge 0} s^{-l-1}
         \sum_{k_1+\cdots+k_n=l} \binom{l}{k_1,\dots,k_n}^2 \prod_{i=1}^n a_i^{k_i}.
\end{equation}
The linear transform $\mathcal{J}(t^j) = (j!)^2 s^{-j-1}$ satisfies, for every
entire function $h$ involved,
\[
  \mathcal{J}(L_th)=s\mathcal{J}(h)-h(0),\qquad
  \mathcal{J}((1+\theta)h)=-s\partial_s\mathcal{J}(h).
\]
The first identity has no endpoint term because $A^2v_0=0$ forces the
empty-label component to vanish and all remaining labels have
$\theta u_i(0)=0$. Mass derivatives commute with $\mathcal{J}$, and the
labeled Euler operations and elimination relations agree with the homogeneous
system. The series and every fixed-label derivative converge on compact
subsets of $s>\tau$: the coefficients are controlled by the square of a sum
of positive terms, with at most polynomial remaining factors. Hence there is a
common label $t_0\in E$ with
\begin{equation}\label{ch04:eq_pt4}
  Y_\lambda(-s)t_0
  = (-1)^{d_\lambda}\partial_s^{b_\lambda}
     \prod_{i=1}^n\partial_{a_i}^{k_{\lambda i}}J(s)
  = \partial_s^{b_\lambda}
     \prod_{i=1}^n(-\partial_{a_i})^{k_{\lambda i}}J(s).
\end{equation}
The right side has sign exactly $(-1)^{d_\lambda}$ and strictly nonzero,
nondecreasing absolute value as $s\downarrow\tau$. This proves
$Y_\lambda\ne0$ for both odd and even $n$.

Now let $n$ be even, $\ell = n-2$, $\beta = (n-3)/2$, and
$\varepsilon = s-\tau\downarrow0$. The continuation difference of $F$ at the
highest threshold is proportional to the period of the top form over the
vanishing sphere; carrying loops around the labeled masses together in a local
neighborhood and differentiating shows that all difference rows are
$Y_\lambda$ acting on that vanishing sphere. These spheres span $E$, so
$Y_\lambda$ is the reading on $E$ of the Gauss--Manin derivatives of the same
top form; in particular one may first apply orthogonal projection to $E$. By
Griffiths transversality and polarization,
$Q^*(Y_i, Y_j) = 0$ whenever $d_i + d_j < \ell$. At equal masses transverse
derivatives need not all remain in $E$; only the $E$-projection is used as the
Hodge map.

Writing $s=\tau+\varepsilon$, one can choose $v\in E$ with $Q(v,v)\ne0$ such
that all rows satisfy
\begin{equation}\label{ch04:eq_pt5}
\begin{aligned}
  X_\lambda(\varepsilon) = Y_\lambda(-s)v
  &= C\,\beta^{\underline{d_\lambda}} \prod_{i=1}^n (\partial_{a_i}\tau)^{k_{\lambda i}}\,
     \varepsilon^{\beta - d_\lambda}(1 + O(\varepsilon)),\\
  Y_\lambda(-s)|_{v^\perp} &\quad\text{is holomorphic at }\varepsilon=0.
\end{aligned}
\end{equation}
Here $C>0$ is common to all rows (additional positive normalizations may be
absorbed into the rows). To see this, the local discontinuity for $s>\tau$ is
\[
  \int_{\sum_i y_i=1,\ y_i>0}\delta\!\Bigl(s-\sum_i\frac{a_i}{y_i}\Bigr)
  \frac{\dd y_1\cdots\dd y_{n-1}}{\prod_i y_i},
\]
with the positive orientation. There is a unique nondegenerate interior Morse
minimum; in Morse coordinates its contribution has a positive leading
coefficient times $\varepsilon^\beta$ plus analytic integer corrections.
Differentiating gives the first line of \eqref{ch04:eq_pt5}, and because
$\beta$ is half-integral the falling factorial never vanishes.

For the second line, the highest threshold has one ordinary double point. In
an arbitrarily small Milnor ball the family is smooth on the complement with
transverse boundary; the local relative homology is one-dimensional, and the
coordinate mapping to it is intersection with the vanishing sphere by excision
and Milnor-fiber duality. If this intersection is zero, the long exact
sequence gives a period chain represented outside the ball. Moving it in a
neighborhood of the center, the residue form is holomorphic on the smooth
part, so its period is holomorphic in the parameters (by integration of a
local holomorphic form over a flat chain or the relative de Rham connection).
All finitely many label-mass and $w$ derivatives remain holomorphic. This
excludes the error of reading single-valued triviality as automatic absence of
poles.

Therefore, for $d_i+d_j\ge\ell$,
\begin{equation}\label{ch04:eq_pt6}
  Q^*(Y_i,Y_j)
  = Q(v,v)^{-1}X_iX_j+O(1)
  = Q(v,v)^{-1}X_iX_j(1+O(\varepsilon)),
\end{equation}
because $2\beta-d_i-d_j\le-1$. This gives \eqref{ch04:eq_pt2} and pole order
$d_i+d_j-2\beta=d_i+d_j-(n-3)$ without requiring the pseudo-thresholds to be
distinct.
\end{proof}

Put $\mathcal{Q}(x)=Q(x,x)$, $\Delta_Q=Q^*(\partial_x,\partial_x)$, and let
$\mathcal{H}_r$ be the harmonic polynomials of degree $r$ (kernel of
$\Delta_Q$). With $h=h_\mu\ge3$ and complex coefficients,
$\Delta_Q(\mathcal{Q}^jH_r)=2j(2r+h+2j-2)\mathcal{Q}^{j-1}H_r$; since a
nondegenerate quadratic form is irreducible in these dimensions, the $j$-th
harmonic component is nonzero exactly when $\Delta_Q^jP$ does not vanish
identically on the null cone $\mathcal{Q}=0$.

\begin{theorem}[Nonvanishing of harmonic trace layers (\textsf{PT2})]\label{ch04:thm_pt2}
For even $n$ and $m$ positive-power rows $Y_1,\dots,Y_m$, form the threshold
graph with edges $i\sim j \iff i\ne j$ and $d_i+d_j\ge n-2$, and let $t$ be
its maximum matching number. In the harmonic decomposition
$P(x) = \prod_{i=1}^m Y_i x = \sum_{j=0}^{\lfloor m/2\rfloor} \mathcal{Q}(x)^j H_{m-2j}(x)$
with $H_k\in\mathcal{H}_k$,
\begin{equation}\label{ch04:eq_pt7}
  H_{m-2j} \not\equiv 0 \iff 0 \le j \le t.
\end{equation}
Here $H_{m-2j}\not\equiv0$ means the analytic row in $w$ is nonzero. When
different label-derivative combinations of the same total order occur in the
product, no intermediate trace layer is lost; an arbitrary signed linear
combination must be tested separately.
\end{theorem}

\begin{proof}
For $j\ge0$, summing over $j$-element matchings of distinct labels gives
\begin{equation}\label{ch04:eq_pt8}
  \Delta_Q^jP(x)=2^j j!\sum_{|M|=j}
    \prod_{\{i,k\}\in M}Q^*(Y_i,Y_k)
    \prod_{i\notin V(M)}Y_i x.
\end{equation}
By Lemma~\ref{ch04:lem_pt1}, every matching edge with $d_i+d_k<\ell$ vanishes,
so $\Delta_Q^jP=0$ for $j>t$. Fix $0\le j\le t$, and split the rows into
\[
  L=\{i:d_i<\beta\},\qquad H=\{1,\dots,m\}\setminus L,
\]
with $|H|=g$; equality $d_i=\beta$ cannot occur because $\beta$ is
half-integral and $d_i$ is an integer. Low-low pairs never satisfy the
threshold, while high-high pairs always do. Write
$t_0=c_0v+\xi_0$ with $\xi_0\in v^\perp$, and set
$A_i(\xi)=\lim_{\varepsilon\downarrow0}Y_i(-s)\xi$ for
$\xi\in v^\perp$. By \eqref{ch04:eq_pt4}--\eqref{ch04:eq_pt5}, for low rows
$A_i(\xi_0)$ is nonzero with sign $(-1)^{d_i}$; the condition $t_0$ need not
itself lie on the null cone. Take $x=cv+\xi$ with $\xi\in v^\perp$ and
\[
  c^2=-\frac{Q(\xi,\xi)}{Q(v,v)}\ne0,
\]
choosing $\xi$ near $\xi_0$ later. High rows satisfy
$Y_i x=cX_i(1+o(1))$, while low rows satisfy $Y_i x=A_i(\xi)+o(1)$.

Divide \eqref{ch04:eq_pt8} by
$2^j j!\,Q(v,v)^{-j}\prod_iX_i$. Each $j$-matching $M$ using $l$ low
vertices contributes, up to $1+o(1)$,
\begin{equation}\label{ch04:eq_pt9}
  c^{g-2j+l}
  \Bigl(\prod_{i\in L\setminus V(M)}
        \frac{A_i(\xi)}{\operatorname{lc}(X_i)}\Bigr)
  \varepsilon^{-\sum_{i\in L\setminus V(M)}(\beta-d_i)},
\end{equation}
where $\operatorname{lc}(X_i)$ denotes the leading coefficient of
$X_i(\varepsilon)$ in \eqref{ch04:eq_pt5}. Since $\beta-d_i>0$, a maximal pole
order means making
$\sum_{i\in L\setminus V(M)}(\beta-d_i)$ as large as possible. The minimum
possible number of matched low rows is $l_*=\max(0,2j-g)$: at least $2j-g$ low
rows are needed because at most $2j$ matched high vertices can come from the
$g$ high rows, and if a matching used more low rows, keep $l_*$ high-low pairs
and pair the remaining vertices among the high rows. For fixed $l$, choosing
the matched low rows with the largest $d_i$ (equivalently smallest weights
$\beta-d_i$) minimizes the matched weight sum, hence maximizes the unpaired
weight sum and the pole order, and does not break the threshold. Hence
only $l=l_*$ contributes to the maximal pole order, and the multiset of
degrees of matched low vertices is uniquely fixed, up to ties for equal
degrees. All maximizing terms therefore have the same power of $c$ and the
same nonzero real sign at $\xi=\xi_0$, because the unpaired low-degree
multiset and the signs of $A_i(\xi_0)$ are fixed. Their sum is a nonzero
polynomial. Perturbing $\xi$ near $\xi_0$ while keeping all low rows nonzero,
this polynomial nonzero, and $Q(\xi,\xi)\ne0$, and taking either square root
for $c$, makes the leading term in \eqref{ch04:eq_pt9} nonzero. Thus
$\Delta_Q^jP$ does not vanish identically on the null cone, proving
\eqref{ch04:eq_pt7}.
\end{proof}

The integer matching criterion \eqref{ch04:eq_pt7} requires no bound on $n$,
on mass multiplicities, on the degrees $d_i$, or on the total number $m$ of
rows. It uses both the top-threshold reflection and the sign comparison
supplied by the second homogeneous solution \eqref{ch04:eq_pt4}; knowing only
that every feasible edge has a nonzero pairing is insufficient.

\section{Weighted Vacuum Tables, Cyclic Designs, Forest Transfers, and Local Calibration}\label{ch04:sec_weighted}

\subsection{Exact top-projection criterion along a single closed edge}
\label{ch04:sub_wy}

In the weighted vacuum-ring setting \textsf{WP} ($B\ge 2$ segments in series
closed by one edge, all positive masses, $D=2q$, $q\ge 2$, $b=q-1$, starting
closed-edge power $v$), partition the segment types into $\cD$ ($u_\mu>0$,
count $K$ segments) and $\cO$ ($u_\mu=0$, two-edge or equal-mass segments).
For $\lambda\in\cD$ with total power deficit $S_\lambda$, let
\[
  T_\lambda(w) = \sum_{i=1}^{S_\lambda} \frac{(b-i)!}{(i-1)!}\, w^{i-1} [C_i(\delta_\lambda, 0)]
\]
be the class-averaged polynomial from \textsf{OW6}/\textsf{OX} (so
$\deg T_\lambda \le S_\lambda - 1 \le b-1$). For $\lambda\in\cO$, let
$Y_\lambda(w) = r_\lambda H_\mu$ be the homogeneous row. Form the
multi-homogeneous polynomials
\[
  T(w,z) = \prod_{\lambda\in\cD} T_\lambda(w) z_{\mu(\lambda)} = \sum_\beta T_\beta(w) z^\beta,
  \qquad
  G(w,x) = \prod_{\lambda\in\cO} Y_\lambda(w) x_{\mu(\lambda)},
\]
lying in the top space $\cT$ of dimension
$N_D N_O = \prod_{\mu\in\cD} B_{u_\mu}(M_\mu) \prod_{\mu\in\cO} B_{h_\mu}(M_\mu)$.

\begin{theorem}[Single-seed cyclic closure criterion (\textsf{WY1--2})]\label{ch04:thm_wy}
\begin{enumerate}
  \item Over $\C(a)$ or pure geometric periods (and in any relative base field
  of \textsf{WC} with at least one target monomial), incrementing only the
  closed edge from power $v$ reads the entire positive-power table \textsf{WP}
  if and only if
  \begin{equation}\label{ch04:eq_wy3}
    \Bigl\langle \partial_w^{v-1}\!\bigl[w^{-(K-1)b} T(w,z) G(w,x)\bigr] :
    w\in\text{disk}\Bigr\rangle_\C = \cT.
  \end{equation}
  For multiple seeds, take the sum of the left-hand sides over all seeds.
  \item When $\cO = \varnothing$ ($K=B$, $L=(B-1)b$), \eqref{ch04:eq_wy3} is
  equivalent to full column rank of the univariate coefficient matrix
  $([w^j] T_\beta)_{0\le j<L,\ \beta}$ (independent of $v$). If its rank is
  $r < N_D$, the relative transcendence degree of the top weight-$2B$ readings
  is exactly $r$, and the first $r$ ordered consecutive closed-edge powers are
  already independent. In particular, a single seed can succeed only if
  \[
    q-1 \ge \max\left\{\left\lceil\frac{N_D}{B-1}\right\rceil,\
      1+\left\lceil\frac{N_D-1}{B}\right\rceil\right\},
  \]
  and the second summand may be replaced by $1+\sum_{\lambda\in\cD}(S_\lambda-1)$
  (with a zero row contributing $0$), with the corresponding second summand of
  $C$ refined in the same way. Every cyclic-only scheme requires at least
  $\lceil N_D/C\rceil$ seeds, so a single seed contributes rank at most
  $C = \min\{(B-1)b,\, 1+B(b-1)\}$; in $D=4$ ($b=1$), the minimum number of
  seeds is exactly $N_D$.
  \item When $\cO\ne\varnothing$ and every $\cO$-segment has all internal powers
  $\ge q$, a single seed succeeds if and only if the polynomials $\{T_\beta(w)\}$
  are $\C$-linearly independent (no truncation) and each $\cO$-class passes the
  integer matching criterion of \textsf{PM}~\S1 (automatically satisfied for
  odd-edge classes).
\end{enumerate}
\end{theorem}

\begin{proof}
By \textsf{WC9}, the cyclic span equals the image of
$S = \langle \partial_w^{v-1}[w^b \prod_\lambda f_\lambda(w;p+Hx,d+Jx+z)]\rangle$
in the polynomial space $\cA$ of multi-degree $\le M_\mu$. By full
translations (\textsf{08}), $S$ is stable under the nilpotent Lie algebra
$\mathfrak{n}$ spanned by
\begin{equation}\label{ch04:eq_wy4}
  \partial_{x_i},\qquad \partial_{z_j},\qquad x_i\partial_{z_j}
  \quad\text{(last term within one type only)},
\end{equation}
each of which lowers the \textsf{WC} weight at least once. The quotient
identity
\begin{equation}\label{ch04:eq_wy5}
  \mathcal A/\mathfrak{n}\mathcal A=\cT
\end{equation}
holds because if a type has degree below $M_\mu$, multiplying by a variable of
that type and differentiating recovers it, while for a full-degree
$x$-monomial one replaces an $x$ by a same-type $z$ and applies
$x_i\partial_{z_j}$; no operation produces the omitted pure top monomials.
Equation \eqref{ch04:eq_wy5} is a linear-space quotient. Since
$\mathfrak{n}$ is nilpotent, the condition $\mathcal A=S+\mathfrak{n}\mathcal A$
iterates finitely many times, so $S=\mathcal A$ if and only if $S$ projects
onto $\cT$. The projection of $S$ is exactly \eqref{ch04:eq_wy3}, proving (1).

For (2), convergence gives
$\sum S_\lambda \le (B-1)q + v - 1$, hence $\deg T_\beta \le L + v - 2$;
multiplying by $w^{-L}$ and applying $\partial_w^{v-1}$ annihilates all
nonnegative powers and retains all negative powers $w^{-L},\dots,w^{-1}$
distinctly. If one $T_\lambda=0$ the rank is plainly zero; otherwise the
matrix of coefficients $[w^j]T_\beta$ ($0\le j<L$) has rank equal to the
number of independent closed-edge rows. For (3), the $\cO$-segments enforce
decay at $w=\infty$, so $\partial_w^{v-1}$ may be omitted when all their
powers are at least $q$; the connected classical groups act independently on
each irreducible harmonic component, which is nonzero precisely under the
\textsf{PM} matching condition, and $\C$-linear independence of $T_\beta(w)$
then spans $\cT$.

\emph{Direct algorithm and low-power ordinary classes.} Let $H$ be a basic
matrix of the ordinary homogeneous part and let $H'=AH$. Arrange the rows
$w^{-(K-1)b}T_\beta\prod_\lambda r_\lambda$ blockwise; the row recurrence
$r\mapsto r'+rA$ generates successive derivative rows. After $v-1$ initial
steps, further rows are concatenated as columns, and the final rank is reached
within $N_DN_O$ rows per seed because once a row becomes dependent all later
derivatives remain dependent. Splice the finite row lists of several seeds;
the computation uses no explicit connection matrix $H$ or integral values and
is independent of lower-weight layers. When $\cO$ contains low powers, one
still uses the rational recursion from \eqref{ch04:eq_wy3}. If all top
coefficients tend to zero in the same infinity branch, the second condition in
(3) may instead be checked as full constant rank of $G$ in the ordinary top
space; one must not substitute $\sum_i(\nu_i-q)+b$ into the high-power
threshold of \textsf{PM} in general.
\end{proof}

\subsection{Single-scalar sufficiency design and optimal dimension scaling}
\label{ch04:sub_wd}

In the setting of Theorem~\ref{ch04:thm_wy}, let $a_i = (q-\nu_i)_+$,
$A_c = \max_{i\in\text{color }c} a_i$ sorted as $A_1 \ge \cdots \ge A_C$,
$m = \lfloor(n-1)/2\rfloor$, and $H_\lambda$ the sum of the $m$ largest $a_i$
in segment $\lambda$. Linear independence of the coordinates of $T_\lambda(w)z$
and of $\{T_\beta\}$ forces the necessary bounds
\begin{equation}\label{ch04:eq_wd1}
  u_\mu \le H_\lambda \le S_\lambda \le q-1, \qquad
  N_D \le 1 + \sum_{\lambda\in\cD} (H_\lambda - 1), \qquad
  A_j \ge C - j \ (1\le j<C), \qquad
  q-1 \ge \binom{C}{2}.
\end{equation}
If $K=B$, one additionally needs $N_D\le(B-1)(q-1)$. The first inequality
applies separately to any fixed collection of complete types, because each
degree-one monomial label in \textsf{BS} uses at most $m$ $v$-factors, each of
extreme order at most $a_i= (q-\nu_i)_+$, while the remaining $u$-factors have
no pole. The color bound $A_j\ge C-j$ uses the common translation invariants:
mean differences among colors $j,\dots,C$ already give a $(C-j)$-dimensional
subspace of extreme order at most $A_j$, so failure of the inequality forces a
nonzero kernel. It may be strengthened by allowing common translation
invariants of degree at most $m$ in any subset of colors: their dimension must
not exceed the sum of the $m$ largest deficits within those colors (or all
deficits if fewer than $m$ exist). These tests use only labels and integer
deficits and can be stronger than the single-segment dimension bound.

\begin{theorem}[Single-scalar full-table design (\textsf{WD})]\label{ch04:thm_wd}
Define $A_* = \max_{\mu\in\cD}\bigl(\prod_{c\ne 0}(1+m_{\mu c}) - 1\bigr)$,
where color~$0$ is a largest multiplicity class in type $\mu$ and $m_{\mu c}$
is the multiplicity of color~$c$. For every integer $q \ge q_0$ with
\begin{equation}\label{ch04:eq_wd3}
  q_0 = \max\!\left\{2,\ \max_{\mu\in\cO}\lceil n_\mu/2\rceil,\
        2A_*\!\left(|\cD| + \binom{N_D}{2}\right) + 1\right\},
\end{equation}
there exists a single convergent positive-power scalar integral in $D=2q$
(all internal powers $\le q$) whose cyclic closure from any positive power $v$
reads the entire \textsf{WP} table.
\end{theorem}

\begin{proof}
In each $\cD$-type, order the nonzero colors $1,\dots,l$ and set base
deficits $d_0=0$, $d_c = \prod_{1\le j<c}(1+m_{\mu j})$. On the $i$-th segment
of type $\mu$, assign line powers $q - s_i d_c$ for positive integers
$s_1 \le \cdots \le s_{M_\mu}$. Restricting the dual space of \textsf{BS} to
color-symmetric polynomials vanishing on color~$0$ is injective; ordering
monomials by $\sum k_c d_c$ produces an echelon basis with strictly distinct
positive codes $c_1 < \cdots < c_u$. By \textsf{BS7}, the corresponding
polynomials in $T_\lambda(w)$ have exact degrees $s_i c_j - 1$ (no general
position assumption on masses is needed). For each symmetric multi-index
$\beta_\mu$ encoded as a nondecreasing list $j_1 \le \cdots \le j_{M_\mu}$,
rearrangement gives exact degree $\sum_{i=1}^{M_\mu} s_i c_{j_i} - M_\mu$, and
ties among equal $s_i$ carry identical positive signs (no cancellation).

Parametrize $s_i = \sum_{k\le i} y_{\mu k}$ with $y_{\mu 1}\ge 1$ and
$y_{\mu k}\ge 0$ ($k>1$). Distinct global indices yield distinct linear forms
$\sum_{\mu,k} y_{\mu k} \sum_{i\ge k} c_{j_i}$. Assign each pairwise equality
constraint to its last variable with nonzero coefficient and greedily pick the
smallest admissible integer avoiding assigned equalities; each constraint
blocks at most one value, so $\sum y_{\mu k} \le |\cD| + \binom{N_D}{2}$.
Then all $T_\beta$ have distinct degrees, hence are linearly independent.
Setting all $\cO$-segment powers to $q$, the bound \eqref{ch04:eq_wd3}
guarantees strict convergence at $v=1$ (and hence Theorem~\ref{ch04:thm_wy}).
\end{proof}

An explicit admissible choice, often much smaller than \eqref{ch04:eq_wd3},
is
\begin{equation}\label{ch04:eq_wd6}
  q \ge \max\left\{2,\ \max_{\mu\in\cO}\lceil n_\mu/2\rceil,\
       1+\max_{i\in\cD} S_i,\
       \left\lceil\frac{\sum_{i\in\cD} S_i}{B-1}\right\rceil\right\},
\end{equation}
where $S_i=s_i\sum_c m_{\mu c}d_c\le s_iA_*$. This makes every segment and the
whole graph strictly convergent already at $v=1$ (condition \textsf{WP1}), and
if $K=B$ then every $\deg T_\beta<(B-1)b$, so the cyclic test
\eqref{ch04:eq_wy3} loses nothing; any larger $v$ is also allowed. Since
$B/(B-1)\le2$, \eqref{ch04:eq_wd3} implies \eqref{ch04:eq_wd6}. Another bound
suited to small multiplicities is obtained by fixing any ordering of the
$\cD$-segments and assigning the $i$-th segment $s_i$ equal to the product of
$\prod_{c\ne0}(1+m_{\mu c})$ over all preceding segments; then ordered label
sums are already distinct, hence remain distinct after symmetrization, and
\eqref{ch04:eq_wd6} still applies.

\begin{remark}[Optimal scaling $q = \Theta_u(M^{u-2})$]\label{ch04:rem_wd_opt}
When a single $\cD$-type with $u = u_\mu \ge 2$ is repeated $M\ge 2$ times,
\eqref{ch04:eq_wd1} forces $q \ge 2 + (\binom{M+u-1}{u-1}-1)/M = \Omega_u(M^{u-2})$.
This order is achieved with \emph{identical} internal powers on all $M$
segments in two unbounded families: (i) two-color segments with smaller color
multiplicity $d$ ($u=\min(d,m)$), using deficits $a_1=a_2=R^{u-2}$ and
$a_k=R^{u-k}$ ($3\le k\le u$, $R=M+1$), giving base-$R$ encoded degrees:
the degree in the $M$-fold product of the same row is
$M(c_1-1)+\sum_{k=2}^u R^{u-k}\#\{i:j_i\ge k\}$ with digits in
$0,\dots,M$, which distinguish all multiplicity labels; taking
$S=\sum_k a_k$ and $q\ge\max\{S+1,\lceil MS/(M-1)\rceil\}$ gives the same
$O_u(M^{u-2})$ scaling; and (ii) $m=1$ ($n=3,4$, $u=C-1$), lowering one line
in each of $u$ colors by $1, R^{u-2}, \dots, 1$ so the cumulative sums
$c_j = 1 + \sum_{k=2}^j R^{u-k}$ uniquely separate all multiplicities. For
$u=1$ one directly takes $D=4$, lowering one arbitrary line by $1$; at least
two masses make the corresponding first mean difference detect that label,
so the coefficient test of Theorem~\ref{ch04:thm_wy}(2) passes. In the $m=1$ case with $C=3$, $S=3$ gives
$q=4$ already sufficient for $M\ge4$ and minimal by \eqref{ch04:eq_wd1}; for
$M=2,3$ one needs $v=1$ for the extra convergence constraint. For arbitrary
convergent starting power, three segments with $q=4$ work via
the same test, and for two segments $N_D=3=(B-1)b$ retains degrees $0,1,2$, so
$q=4$ still suffices.
\end{remark}

The bound \eqref{ch04:eq_wd3} does not prove minimal dimension in general
multi-color mixed high-degree cases. The bound \eqref{ch04:eq_wd1} and the
constructions above determine the growth order, not an optimal constant for
every $M$. All statements are function-field statements for complete
integrals; numerical versions and prescribed constant slots require the
hypotheses of \textsf{WP} and \textsf{WC}. Finally, the numerical encoding
applies only to the given purely algebraic top projection; passing from it to
all lower layers and their algebraic relations requires the two-layer
physical translation, shear, and reverse elimination.

\subsection{Same-dimension forest transfer inside large graphs}
\label{ch04:sub_wf}

Let $G$ be a connected positive-mass Euclidean graph in $D=2q$ with positive
integer powers, and obtain $\widetilde{G}$ by replacing selected vertices (or
subdividing edges by two-terminal inserts) with internally disjoint connected
positive-mass subgraphs $H_j$. Suppose $\widetilde{G}$ is absolutely
convergent. Fix a spanning tree $T_j$ in each $H_j$ with power sum $l_j$ and
loop number $g_j$. Route the outer skeleton $G$ with edge momenta $P_f$.
Assume that for every generating $2$-forest separating the ports of $H_j$, the
boundary squared flow satisfies the linear-representation condition
\begin{equation}\label{ch04:eq_wf1}
  Q_{e'} \text{ boundary flow squared } = u_0 + \sum_{f\in A_j} u_f |P_f|^2
\end{equation}
with constants $u_0, u_f$ independent of the skeleton loop momenta. (This holds
automatically for every $2$-terminal insert and every $3$-valent vertex
replacement in a vacuum graph.)

\begin{theorem}[Local spanning-tree transfer (\textsf{WF})]\label{ch04:thm_wf}
Expand the product of the spanning-tree contraction operators \textsf{GC4} on
the subgraphs $H_j$ into polynomials in $\{|P_f|^2\}$ and mass-shift operators
on $H_j$, letting $d_f$ be the maximum degree of $|P_f|^2$ ($d_f \le \sum_{j:f\in A_j} l_j$).
Then every convergent scalar integral on $G$ with powers $\eta_f \ge \nu_f + d_f$
lies in the linear span of same-dimension, same-mass, pure positive-shift
scalar integrals on $\widetilde{G}$, using outer powers in $[\eta_f-d_f,\eta_f]$
and total internal shift at most $\sum_j l_j g_j$. If \eqref{ch04:eq_wf1} is
rational, no denominators beyond fixed integers occur. If only one outer
skeleton edge mass squared varies, every operator coefficient is a polynomial
in that variable; dimension change occurs only on the eliminated subgraphs
$H_j$. All $H_j$ are parts of an actual uncut integral. If arbitrary
convergent polynomial numerators are allowed, one can retain the required
squared flows directly, but that is no longer a pure scalar rising-power
statement.
\end{theorem}

\begin{proof}
Each $H_j$ is itself absolutely convergent at the given dimension, since its
internal cycle numbers are unchanged; one may choose a minimal spanning tree
$T_j$ in each $H_j$, minimizing $l_j$ separately. Combining the spanning
trees of $G$ and all $H_j$ yields a unimodular loop basis separating internal
$H_j$-loops from skeleton momenta. Contracting each $T_j$ leaves only
self-loops in $H_j$, producing the strictly positive, momentum-independent
prefactor
$C_j = \prod_{e'\in T_j}\Gamma(\nu_{e'})\prod_{f'\in H_j-T_j}\Gamma(\nu_{f'}-q+l_j) a_{f'}^{-(\nu_{f'}-q+l_j)}$.
Expanding $|P_f|^{2t} = \sum_{k=0}^t \binom{t}{k}(-a_f)^{t-k}(|P_f|^2+a_f)^k$
keeps every skeleton term in $[\eta_f-d_f, \eta_f]$, hence absolutely
convergent term by term; no individually divergent numerator term needs to be
assigned a value before combining with the skeleton integral. Restoring
physical normalization uses only the respective Gamma factors.

The condition \eqref{ch04:eq_wf1} is automatic for every two-terminal insertion
in a vacuum graph (only the squared momentum of the original edge appears) and
for every three-valent vertex replacement (for any nonempty proper vertex
subset, the three outgoing flows sum to zero, so its net squared flow is one
of the three external squared flows). For four or more ports,
\eqref{ch04:eq_wf1} is a genuine condition. Successive replacements at
different positions compose with additive costs, and inserting an arbitrary
two-terminal network on a common closing edge does not change any lower bound
on the remaining edges once sufficiently high starting power is allowed.
\end{proof}

As an application in fixed $D=4$, take a $B$-station vacuum ring ($B\ge 2$)
with the stations in series closed by one edge of arbitrary positive power.
Station $i$ has $n_i\ge 5$ parallel branches: one power-$1$ light branch (light
refers only to its low power; its mass is arbitrary positive), $k$ designated
power-$2$ branches, and the remaining branches power~$2$. On each designated
branch one inserts a two-terminal positive-mass network in series with the
original propagator, with at least one edge, all internal powers~$2$, and
arbitrary treewidth. For the designated single-branch case $k=1$ put
\[
  m_i = \left\lfloor\frac{n_i-1}{2}\right\rfloor,\qquad
  h_i = 2^{n_i}-\binom{n_i}{\lfloor n_i/2\rfloor}-\binom{n_i}{m_i},\qquad
  u_i' = \binom{n_i-2}{m_i-2}; \qquad
  u_i' \text{ for general } k:\ \binom{n_i-k-1}{m_i-k-1}
\]
(with negative lower indices interpreted as $0$). Absolute convergence of
the un-inserted skeleton follows from \textsf{WP1} with hard decay at least
$w^{-1}$ times polynomial logarithms; each $H_i$ has finite zero-flow value,
and positivity makes every real flow value at most the zero-flow value, so
the amplified graph converges absolutely (the closure edge may have arbitrary
positive power). Moreover \eqref{ch04:eq_wf1} holds automatically. Every
complete-graph port edge lies on a simple path, so after insertion each
station together with its parallel lines forms one non-bridge block; deleting
any internal vertex does not disconnect the station, and the network is not a
constant graph attached at a single vertex.

The extracted skeleton yields
\begin{equation}\label{ch04:eq_wf2}
  \sum_{l\ge s}[X^l]\prod_i(1+h_i X+u_i'X^2),
  \qquad 1\le s\le 2B,
\end{equation}
independent directions in \textsf{WC}, where $u_i'$ counts ballot-reflected
choices of at most $m_i-k-1$ labels with $k+1$ forced labels; the highest
weight alone contributes $\prod_i u_i'$ directions. This holds in both
relative base fields of \textsf{WC}, allows putting all geometric systems
whose unipotent radical has nilpotency class at most $2B$, and all other
\textsf{WC} auxiliaries, into the base field. If all stations are identically
configured and the designated-edge colors agree, the symmetric-power
identification applies; the type/segment multiplicity is fixed and the
dependence on repetitions is polynomial. The count is independent of the
loop number and treewidth of the inserted networks and strictly exceeds what
direct whole-block contraction of the $D=4$ blocks can see (for which $m\le1$).
No extraction is assumed to exhaust all periods of the complicated interior.

More generally, at each station one may insert networks on $k$ distinct
high-power branches, allowing several networks in series on one branch; keep
one light line and keep all remaining uninserted lines at power~$2$, with the
$k$ high-power lower bounds each at least $3$. Then exactly the $k+1$
designated labels are forced, and the top-weight count is again
\[
  u_i' = \binom{n_i-k-1}{m_i-k-1}
\]
with negative lower indices interpreted as $0$. Inserting several networks on
the same branch still requires only one forced label. Other positive even
dimensions, edge powers, and mass relations follow from the same integer
budget followed by the weighted closure; this integer budget is not claimed
to be optimal when other subgraph operators are allowed. To obtain deeper
directions while leaving all internal edges unchanged, one must additionally
use joint analytic germs and loops of the fixed physical sheet.

\subsection{Denominator-free primitive extraction and calibrated left inverse}
\label{ch04:sub_wl}

For a convergent $n$-edge positive-mass banana ($n\ge 3$) in $D=2m$ ($m\ge 2$,
$r=m-1$) with shifts $\delta_i = \nu_i - m$ and $S = \sum_i (-\delta_i)_+ \le r$,
define $d(I) = \sum_{i\in I} (m-\nu_i)_+ - \sum_{i\notin I} (\nu_i-m)_+$ for
nonempty $I\subseteq [n]$.

\begin{lemma}[Maximal-pole primitive extraction without mass-difference denominators (\textsf{WL1})]\label{ch04:lem_wl1}
If $d(I)>0$, there is a $\Q[a_1,\dots,a_n]$-linear combination of pure
positive-shift scalars of total increment at most $S+|I|-2$ whose position-space
integrand is
\begin{equation}\label{ch04:eq_wl2}
  t^{-1} e_I + P_I(t),
\end{equation}
where $P_I(t)$ is a polynomial in $t$ of nonnegative degree over the
$e_J$-basis (no $w$, mass, or mass-difference denominators). Modulo
ordinary rows $\langle 1,p\rangle_{\C(w)}$, its open-graph reading is
$(r-1)!\, w^{-r} d_I$, where $d_I(w) = \int_0^w D_I F\,\dd u$.
\end{lemma}

\begin{proof}
Set $P = \sum_{i\notin I}(\delta_i)_+$ and $D = P+1$. Since $d(I)>0$, pick
integers $0\le k_i \le -\delta_i$ on $\{i\in I:\delta_i<0\}$ with
$\sum k_i = D$. For $k_i>0$, take index $-k_i$ divided by $-(k_i-1)!$
(leading term $t^{-k_i} g_i$); for $i\in I, k_i=0$, take
$-a_i^h f_{i,h}/(h-1)!$ with $h=\max(1,\delta_i)$ (leading term $g_i$ plus
positive $t$-powers); for $i\notin I$, take $t^{p_i} f_{i,0}$ with
$p_i=(\delta_i)_+$ using the exact closed form
\[
  t^p f_0 = \sum_{j=0}^p (-1)^{p-j} \binom{p}{j}\frac{p!}{j!}\, a^j f_{p+j},
\]
which follows by induction from $t f_l = a f_{l+2} - (l+1)f_{l+1}$. The
product has unique negative term $t^{P-D} e_I = t^{-1} e_I$, total shift at
most $S-1+N-c \le S+|I|-2$, and applying $H_r$ gives $(r-1)!\,w^{-r}d_I$.

\emph{Consequences.} Here $P_I(t)$ is a polynomial of nonnegative degree in
the $e_J$-basis. If the column $\langle 1,p\rangle$ is zero in the truncation
quotient, the position-space extraction simply produces no new
direction. For fixed masses, any continued rising-power primitive row lies in
the constant vector space generated by the admissible $I$ with coefficients
only in $w^{-r},\dots,w^{-1}$; no more negative power can occur. If $I$ has no
high-power exterior line (that is, no $i\notin I$ with $\delta_i>0$), the
entire construction uses only one actual scalar multiplied by a known
monomial.

\emph{Second verification.} A wider window $n+2(S-1)$ independently checks
\eqref{ch04:eq_wl2}--type extraction using the analytic change of basis of
\textsf{OW7}. In position space set $f_i=2K_0(2\sqrt{a_i t})$,
$g_i=\theta f_i$ with $\theta=t\partial_t$, and pass to the two rows
$U_i+X_i(V_i-U_i\log t)$ and
$\theta U_i+X_i(\theta V_i-\theta U_i\log t)$, where $U_i,V_i$ are the regular
solution and the normalized single-logarithm solution. For each label take
the two input levels $f_{i,\delta_i},f_{i,\delta_i+1}$, with matrix $C_{i,l}$
in this basis ($l=\delta_i$):
\begin{equation}\label{ch04:eq_wl4}
  C_{i,l}=B_i(t)\operatorname{diag}\bigl(t^{l_+},t^{\min(l,0)}\bigr),
  \qquad \det B_i(t)=(-1/a_i)^{l+1}.
\end{equation}
Here $\det C_{i,0}=-1/a_i$ follows from the constant Wronskian and each
recurrence step multiplies by $-t/a_i$; the recurrence
$a_i f_{i,l+1}=l f_{i,l}+t f_{i,l-1}$ holds for all integral $l$, and
regularity of $B_i,B_i^{-1}$ follows from $U_{i,[l]}=(-\partial_{a_i})^lU_i$
for $l\ge0$ and $f_{i,-l}=(a_i/t)^l f_{i,l}$ for $l<0$. Taking the tensor
product $B(t)=\bigotimes_i B_i(t)$, the full two-level input matrix is
$B(t)\operatorname{diag}_J t^{-d(J)}$. Truncating the rows
$t^{d(I)-1}\mathbf{e}_I^t B(t)^{-1}$ at order $S-1$, the discarded part only
affects nonnegative powers for all $d(J)\le S$. Thus only the principal part
$t^{-1}X_I$ remains, and in the original position basis this is exactly
$t^{-1}e_I$; since every input is a finite Laurent polynomial, the remainder
is a genuine polynomial. To realize the powers $t^k$ in the truncated row for
a fixed already-chosen input and a single line $i$, one uses
\[
  \bigl(a_i\partial_{a_i}^2+(l+1)\partial_{a_i}\bigr)f_{i,l}
  = t f_{i,l},
\]
which uses the same $l$ at every power and requires at most $2(S-1)$ further
shifts, all convergent. Applying $H_r$ and
$H_r(t^{-1}e_I)=(-\partial_w)^{r-1}(d_I/w)$ gives the claimed reading $(r-1)!\,w^{-r}d_I$.
Finally, any rising shift only increases the $\delta_i$ and does not increase
$d(J)$; the negative-degree coefficients contain only previously admissible
coordinates, and the maximal reachable pole order $r$ is attained
simultaneously in every actually existing direction. The truncation
multipliers involve only a common integer and nonnegative mass powers.
Consequently \eqref{ch04:eq_wl2} is an identity before equal-mass substitution
and requires neither orthogonal pseudoinverses, partial fractions, nor an
equal-mass limit; in edge-contraction combinations the preceding self-loop
and forest constants are independent of the bond mass.
\end{proof}

\begin{lemma}[Calibrated left inverse preserving the constant slot (\textsf{WL2})]\label{ch04:lem_wl2}
Let $F = (p \mid H)$ be an $h\times(h+1)$ rational affine system ($\Theta = w\dd/\dd w$)
whose homogeneous monodromy $E$ is irreducible with nontrivial monodromy at
some finite nonzero point and whose affine monodromy contains all geometric
translations. For any $L\ge 0$, the block matrix
\begin{equation}\label{ch04:eq_wl5}
  \bigl(\Theta^{i+j} F\bigr)_{0\le j\le (h+1)L+1,\ 0\le i\le L}
\end{equation}
has full column rank at a generic ordinary point. Consequently, given any
degree-$L$ constant-coefficient polynomial $P$ and any auxiliary row or matrix
$K$, the readings $P(\Theta)((\Theta^j F)\otimes K)$ allow rational recovery
of the full $(1,p)\otimes K$ block (including $K$ itself).
\end{lemma}

\begin{proof}
The $(h+1)(L+1)$ columns $F, \Theta F, \dots, \Theta^L F$ are constant-linearly
independent. Indeed, any relation space is invariant under the same parameter
transformation by the full-loop closure. If some $p$-coefficients in a
relation are nonzero, subtracting its pure-translation transform produces a
nonzero relation involving only $H, \Theta H,\dots,\Theta^L H$; if all
$p$-coefficients vanish, such a relation is already present. In that case,
the irreducibility of $E$ and Schur's lemma would force every entry of $H$ to
satisfy one and the same constant-coefficient Euler equation, hence to have
trivial monodromy around every finite nonzero point, a contradiction. The
zero-level block already has rank $h$. On adding successive $\Theta$
derivatives, if a step failed to increase the rank, the row span would be
differential-invariant. After avoiding the poles of the rational or
meromorphic elimination, the constant right-kernel at one point would then be
a right-kernel for all Taylor coefficients, contradicting the
constant-linear independence just proved. Hence at most
$(h+1)(L+1)-h$ further steps reach full column rank.

Set
\[
  \widehat{F}=\begin{pmatrix}1&0\\ p&H\end{pmatrix},
  \qquad \Theta\widehat{F}=A\widehat{F},
\]
with $A$ rational. Right-multiplying each column block of \eqref{ch04:eq_wl5}
by $\widehat{F}^{-1}$ makes the matrix rational, and one computes recursively
with $R_0=(0\mid I)$,
\[
  R_{k+1}=\Theta R_k+R_kA.
\]
The last $h+1$ rows of the resulting left inverse isolate in the Leibniz
expansion the $i=L$ term; all other operator terms are completely cancelled.
The recovered matrix is the leading coefficient of $P$ times
$I_{h+1}\otimes K$, so at the physical point it yields both the constant slot
and the full $p$-block. If $K$ is a $w$-dependent coefficient row times other
actual periods, the same Leibniz argument applies columnwise. Thus the
rational left inverse is used only for rational readings after high-power
closure, not as a denominator in a combination of the original physical
integrals; the exact column count $(h+1)(L+1)$ and the initial rank $h$ are
retained. If one reads only a nonzero projection of $p$ whose row is nonzero
on $E$, the same proof gives rank at least $(h+1)(L+1)-1$.
\end{proof}

\section{Four-Regular Positive-Mass Cycle Graphs and Open-Ear Lifts}\label{ch04:sec_cycle_ear}

This final section treats two unconditional mechanisms for generating large
independent tables from pure positive-mass vacuum graphs without massless
propagators, degree-$2$ vertices, or constant-graph insertions: the
four-regular, four-edge-connected cycle-of-bubbles family $G_d$, and the
open-ear / subdivision induction starting from two-loop theta graphs.

\subsection{The four-regular cycle graph $G_d$ and its hyperelliptic reduction}
\label{ch04:sub_cm_crd}

For $d\ge 2$, let $G_d$ be the $4$-regular, $4$-edge-connected graph obtained
by placing two parallel edges on each of the $d$ segments of a $d$-cycle
($2d$ edges, $d+1$ loops, bounded treewidth). For $d=2$ it is four parallel
edges, while for $d\ge3$ it is not a banana graph. Every nontrivial vertex cut
crosses at least two segments, hence at least four edges, and isolating a
vertex crosses exactly four; conversely, every positive-mass interior point
lies on a curve of the following form. Along-curve conclusions therefore
exclude identical expressions over a small field for all mass variables,
whereas pointwise arithmetic statements are separate and conditional. In even
Euclidean dimension $D=2m$ with all powers equal to $m$ (measure
$\dd^{2m}l/\pi^m$), route common momentum $q$ ($t=q^2$) around the cycle and
$l_i, l_i+q$ along segment $i$.
Given base squared masses $u_i > c_i > 0$, set $a_i = u_i + c_i$,
$h_i = 2\sqrt{u_i c_i}$, $\Delta_i(T) = (T+a_i)^2 - h_i^2$,
$y_i(T) = \sqrt{\Delta_i(T)}$, with all $2d$ roots
$x_i = \beta_i + h_i$, $x_i' = \beta_i - h_i$ ($\beta_i = -a_i < -h_i < 0$)
distinct. Along the mass curve ($s\ge 0$)
\begin{equation}\label{ch04:eq_cm1}
  U_i(s) = \frac{a_i + s + y_i(s)}{2}, \qquad
  V_i(s) = \frac{a_i + s - y_i(s)}{2},
\end{equation}
each product $U_i(s)V_i(s) = u_i c_i$ stays constant while $U_i(s)+V_i(s) = a_i+s$,
and $s=0$ returns the given masses.

Define the 2D bubble $B_i(T) = 2\log w_i(T)/y_i(T)$, where
$w_i(T) = (T+a_i+y_i(T))/h_i$, and $B_{i,n} = (-\partial_T)^n B_i$. On each
segment, writing $D_i = l_i^2+U_i$, $E_i = (l_i+q)^2+V_i$, the local
numerators $Q_{m,n} = \sum_{j=0}^{m-n-1}\binom{m-n-1}{j}\Gamma(n+1+j)\Gamma(m-j)D^{m-n-1-j}E^j$
($0\le n\le m-1$) and $K_m = \Gamma(m)(E^m-D^m)$ satisfy the exact identities
\[
  \int \frac{\dd^{2m}l}{\pi^m} \frac{Q_{m,n}}{D^m E^m} = B_{i,n}(t+s),
  \qquad
  \int \frac{\dd^{2m}l}{\pi^m} \frac{K_m}{D^m E^m} = \log(V_i/U_i) = -2\log w_i(s).
\]
The bubble identity itself is the Feynman-parameter formula
\[
  \int_0^1\frac{\dd x}{xU_i+(1-x)V_i+x(1-x)t}
  =\frac{2\log w_i(t+s)}{y_i(t+s)},
\]
obtained by factoring the quadratic denominator; $t=0$ is taken by
continuity. It depends only on the sum $a_i+s+t$ and product $u_ic_i$, so it
is a translation of the full bubble function. For the numerators, the $j$-th
term has Schwinger exponents $(n+1+j,m-j)$; completing the local integral and
summing leaves the extra factor $(x+1-x)^{m-n-1}=1$ and
$n!\int_0^1x^n(1-x)^nM^{-n-1}\dd x$, with $M$ the denominator above. For
$K_m$, truncate the second term on the same sphere of radius $L$; the boundary
error is $O_q(1/L)$, and the centered difference is evaluated by mass
differentiation using
$\partial_U\int D^{-m}=-1/(\Gamma(m)U)$, interpreted as differentiating the
truncated integral and then taking the limit. The difference is absolutely
convergent; the two individually logarithmically divergent terms have no
separate meaning.

For any subset $J\subseteq [d]$ ($q_J = |J|\ge 2$), $0\le n_i\le m-1$
($N=\sum_{i\in J} n_i$), and $0\le k\le N + q_J - m - 1$, putting $Q_{m,n_i}$
on $J$, $K_m$ outside $J$, and multiplying by $t^k$ gives an absolutely
convergent integral $Z_{J,n,k}(s)$. The range is nonempty only for $q_J\ge2$,
and exactly
\begin{equation}\label{ch04:eq_cm5}
  Z_{J,n,k}(s) = \frac{\prod_{i\notin J}(-2\log w_i(s))}{\Gamma(m)}
  \int_s^\infty (T-s)^{m-1+k} \prod_{i\in J} B_{i,n_i}(T)\,\dd T.
\end{equation}
For absolute convergence, differentiate the bubble representation to obtain,
using $x(1-x)/M\le1/t$ for $T\ge1$, the bounds
$B_i(T)=O(\log(2+T)/T)$ and
$B_{i,n}(T)=O(\log(2+T)/T^{n+1})$. The contact term has absolutely
convergent integral $O(\log(2+t))$ for $t\ge1$. Inside the radius $2\sqrt t$
use truncated logarithmic bounds for the two positive denominators; outside
it, the mean-value theorem bounds the difference by
$O(\sqrt t/|l|^{2m+1})$. The estimates are uniform for bounded $t$, and the
radial measure is $t^{m-1}\dd t/\Gamma(m)$. At infinity the power is at most
$-2$ and there is no singularity at zero, so Fubini applies and integrating
all local loops first, then setting $T=t+s$, proves \eqref{ch04:eq_cm5}. In
$K_m$ the two terms may be cancelled formally against the denominator, but
absolute convergence holds within the same numerator. When no $K_m$-type
$J=[d]$ is used, this is precisely the original full-graph sector.

On the smooth completion of the hyperelliptic curve
$C_J : Y_J^2 = f_J(T) = \prod_{i\in J} \Delta_i(T)$ (genus $g = q_J-1$), put
$\xi_i = \dd\log w_i = \dd T/y_i$ and
\[
  (-\partial_T)^n(1/y_i) = P_{i,n}(T)/y_i^{2n+1},
  \qquad P_{i,0}=1,\qquad
  P_{i,n+1}=(2n+1)(T-\beta_i)P_{i,n}-\Delta_iP'_{i,n}.
\]
The polynomial $P_{i,n}$ has degree $n$ and leading coefficient $n!$, and
$B_{i,n}=2P_{i,n}y_i^{-2n-1}\log w_i+$ rational, since
$(\log w_i)'=1/y_i$. Fixing an ordinary positive basepoint $b$ and splitting
\eqref{ch04:eq_cm5} at $b$, the limit $b\to\infty$ produces only fixed
moments $M_j=\int_b^\infty T^j\prod_{i\in J}B_{i,n_i}(T)\,\dd T$ and
$s$-polynomials of degree at most $N+q-2$; all are convergent. Expand
$\log w_i(T)=\log w_i(b)+\int_b^T\xi_i$ on the other segment and shuffle.
After removing the explicitly nonzero prefactor
$\prod_{i\notin J}(-2\log w_i(s))/\Gamma(m)$, the top word of length $q_J+1$
is exactly
\[
  -2^{q_J}\sum_{\pi\in\mathfrak{S}(J)} I_b^s
  (\xi_{\pi(1)}\cdots\xi_{\pi(q_J)}\omega_{J,n,k,s}),
  \qquad
  \omega_{J,n,k,s} = \frac{(T-s)^{m-1+k}\prod_{i\in J} P_{i,n_i}(T)}
  {Y_J\prod_{i\in J}\Delta_i(T)^{n_i}}\,\dd T.
\]
All shorter terms come from the same expansion and the constant segment must
not be omitted; $s$ occurs in the last letter only as an external coefficient.
By the range of $k$, $\omega$ is regular at infinity. At a finite root write
the local parameter $\sqrt{T-\alpha}$: only even powers times the parameter
differential occur, so there are no residues. Hence $\omega$ is read in
compact cohomology $H^1_{\mathrm{dR}}(C_J)$, of dimension $2(q_J-1)$; a
linear combination of residue-free logarithmic differentials vanishes only if
it is exact, i.e.\ modulo total differentials.

For $D=2$ ($m=1$, $n_i=0$), each $J$ gives $k=0,\dots,q_J-2$, which is a full
holomorphic basis with no extra mass condition. For $D=4$ ($m=2$, $n_i=1$),
each $J$ gives $k=0,\dots,2q_J-3$, exactly $2(q_J-1)$ columns; nonvanishing
of the kernel requires the proof recalled below. In arbitrary higher even
$D$, taking one retained $n_i=m-1$ and all others $n_i=1$ keeps the same
$2q_J-2$ columns, while taking all $n_i=m-1$ uses only pure radial $t^k$
without contact terms and yields $m(q_J-1)$ columns. Precise rank assertions
are those of the cycle-Hermite and cycle-period layers; arithmetic forms are
separate and conditional.

Now specialize to $D=2$ ($m=1$, all powers $1$) with independent roots, fixed
lower limit $s$, and set
\[
  \Psi_J(T) = \prod_{i\in J} B_i(T),\quad \Psi_\varnothing=1,\qquad
  A_J = \int_s^\infty \Psi_J(T)\,\dd T,\qquad
  D_{J,x} = \partial_x A_J\ (x\in J),
\]
$H_i = \log w_i(s)$, $C_i = \log(2/h_i)$, $L_i = C_i - C_1$, and
$c_x = 4/(x-x')$. Here $\Psi_J$ is a product of complete bubbles, not a
Symanzik polynomial. The ordered roots $x_i=\beta_i+h_i$, $x_i'=\beta_i-h_i$
are all distinct, and the actual roots at lower limit $s$ are
$x_i-s,x_i'-s$ (one may set $s=0$). Roots and masses are locally algebraically
invertible near an ordinary point, and all $H_i,L_i$ are rational linear
combinations of mass-ratio logarithms, with $L_1=0$. The definition of
$D_{J,x}$ involves only convergent integrals; smaller-graph derivatives are
recovered below from the finite rising-power table of the original graph,
whose original scalar is $A_{[d]}$. Let $k$ be the algebraic function field
of the masses, or $\Qbar$ at an ordinary algebraic point; identities involving
rising powers are proved first in the variables and then substituted, with
the pointwise nondegeneracy conditions stated below.

For a root $x$ in segment $i$, let $x'$ be its partner and put
\[
  a_i(T)=\frac12\sum_{x\in i}(T-x)^{-1},
  \qquad b_i(T)=\frac12\sum_{x\in i}c_x(T-x)^{-1}=\frac{2}{\Delta_i(T)}.
\]
Then $B_i'=-a_iB_i+b_i$ and $2\partial_xB_i=(B_i-c_x)/(T-x)$. Splitting the
two terms on the right would incorrectly add two independent marks on the
smaller curve not containing $i$; they must be reduced together. For each
root $x$, let $b_{i,x}^{\mathrm{reg}}$ be the unique power-series solution of
$b'=-a_ib+b_i$ regular at $x$: its constant term is $c_x$, its coefficients
are determined recursively and lie in the root rational function field. One
may alternatively use the regular branch $2\log(w_i/y_i)$ at $w_i=1$ or
$2\log(-w_i)/y_i$ at $w_i=-1$, each normalized to zero logarithm at the root;
it satisfies the parameter differential equations for both roots of the same
segment, and differentiation at fixed $T$ stays regular even though the
center moves.

\begin{theorem}[Hyperelliptic reduction of $D=2$ cycle graphs (\textsf{CRD})]\label{ch04:thm_crd}
Every root derivative of $A_J$ ($|J|\ge 2$, any order, including order zero)
and every integral $\int_s^\infty p(T)\Psi_J(T)\,\dd T$ with
$\deg p \le |J|-2$ reduces rationally over $k$ (denominators only in the
parameter field, never in integral readings) to
\[
  \sum_{\substack{K\subseteq J\\ |K|\ge 2}} \sum_{x\in K} e_{K,x} D_{K,x}
  + P(H_1,\dots,H_d) + \sum_{i\in J} e_i L_i,
\]
with $e_{K,x},e_i\in k$. The polynomial $P$ is multilinear in the $H_i$
($i\in J$), and the $L$-terms involve only differences within $J$. In
particular every arbitrary positive-integer-power reading of the original
graph is included: by the rising-power chain rule, the positive-power table
and the full mass-derivative table determine each other. At the top layer
$q=|J|\ge 2$, the quotient space is canonically isomorphic to the relative
cohomology $H^1(C_J, \{\infty^+,\infty^-\})$ of dimension $2q-1$,
compatibly with the Gauss--Manin connection.
\end{theorem}

\begin{proof}
Define $\cA^1$ (resp.\ $\cA^0$) to be the space of formal sums
$\sum_J R_J(T)\Psi_J(T)$ with rational $R_J$, poles only at the roots and at
$\infty$, $\deg_\infty R_J \le |J|-2$ (resp.\ $\le |J|-1$; the zero function
has degree $-\infty$), and satisfying the principal-part regularity condition
\begin{equation}\label{ch04:eq_crd3}
  R_K(T) + b_{i,x}^{\mathrm{reg}}(T) R_{K\cup\{i\}}(T) \quad
  \text{regular at } T=x \qquad (\forall x\in i,\ K\not\ni i).
\end{equation}
This is a finite collection of principal-part conditions: it says that after
replacing $B_i$ by its local regular solution at $x$ and treating the other
bubbles as formal variables, no pole remains. Three facts are checked
termwise: fixed-$T$ root derivatives preserve both spaces (replacement by the
regular solution commutes with differentiation; denominators from other
parameter actions are regular at $x$; a term dropping one bubble at infinity
gains a factor $1/T$); $\partial_T:\cA^0\to\cA^1$ (locally derivatives lower
one order and $a_i$ drops once, while dropping a bubble uses $b_i$ twice);
and any single $p(T)\Psi_J$ with the stated degree lies in $\cA^1$, so all
derivatives in the original problem lie there. Legality of differentiating
the actual integral follows from the positive-mass parameter formula in a
neighborhood, or from the uniform infinity expansion of the radical-log
functions.

For the descent, take maximal nonempty support size $q$ in $\cA^1$ and fix
such a $J$. By \eqref{ch04:eq_crd3}, $R_J$ has finite poles only at the $2q$
roots of $J$. If $R$ has poles only at those roots and
$\deg_\infty R\le q-1$, then $R\Psi_J$ can be completed by smaller supports to
an element of $\cA^0$: in decreasing support size, at each missing root assign
to $R_K$ the principal part $-b_{i,x}^{\mathrm{reg}}R_{K\cup\{i\}}$; distinct
roots do not conflict, the added terms have order at most $-1$ at infinity,
including the empty set, and this uses the chosen growth bound. Hence at
level $q$ one may subtract from $R_J$ any
\[
  \mathscr{L}_JR = R' - \frac12\frac{f_J'}{f_J}R,
  \qquad \deg_\infty R\le q-1.
\]
On the actual integral this subtracts the derivative of a completed primitive,
so only endpoint values at $s$ in $k[H]$ occur; neither higher layers nor
other terms of the same layer change. Concretely, $(T-x)^{-a}$ with $a\ge1$
eliminates a pole of order $a+1$ because the leading coefficient of the
highest pole in $(T-x)^{-a-1}$ is $-a-\frac12\ne0$. Then $T^{r+1}$ eliminates
polynomial terms of degree $r\le q-2$, with leading coefficient
$r+1-q\ne0$. Only simple poles at the roots remain. Under these subtractions
they satisfy exactly one relation, coming from constant $R$; any other $R$
with finite poles would produce a higher pole, and positive degree would
produce a nonzero polynomial part. Thus the quotient at level $q$ has
dimension $2q-1$ for $q\ge2$.

For $q\ge2$, each simple pole is removed using
\[
  2\partial_x\Psi_J = \frac{\Psi_J-c_x\Psi_{J\setminus i}}{T-x},
\]
which is an actual element of $\cA^1$, and one continues downward. The total
derivative of constant $R$ integrates to
\[
  \sum_{x\in J}D_{J,x}=\Psi_J(s).
\]
At $q=1$, higher poles are eliminated in the same way, but the terms in the
displayed simple-pole identity are no longer separately integrable. What
remains must be $2\sum_x r_x\partial_xB_i$ with $\sum_xc_xr_x=0$; because the
empty-set principal parts are fixed by \eqref{ch04:eq_crd3}, the only
remaining term is $-\sum_xc_xr_x/(T-x)$, whose infinity growth must be at most
$-2$. Using
\[
  \int_s^\Lambda B_i(T)\,\dd T=\log^2w_i(\Lambda)-H_i^2,
  \qquad \log w_i(\Lambda)=\log\Lambda+C_i+O(1/\Lambda),
  \qquad \partial_xC_i=-\frac{c_x}{4},
\]
the complete remainder is
\[
  -\sum_x c_xr_xL_i-4\sum_x r_xH_i\partial_xH_i,
\]
with $\partial_xH_i$ algebraic. This proves the reduction formula. The same
elimination on completed primitives uses only finitely many rational-series
coefficients and is therefore an algorithm; it does not guess a complete
integral basis from possible pole counts.

For the top-layer cohomology statement, the class of $R_J(T)\,\dd T/Y_J$
corresponds to $R_J\Psi_J$ under the identification of logarithmic
differentials. It has no residues at finite branch points and is regular at
infinity. If it vanished in compact cohomology, its primitive would be
$R/Y_J$ with $\deg_\infty R\le q$, whereas the allowed subtraction uses
$\deg_\infty R\le q-1$: the top-order primitive times the actual bubble
logarithms generally does not vanish at infinity. This is precisely
$H^1(C_J,\{\infty^+,\infty^-\})$. Indeed, integrate along closed loops and
relative paths between the two infinity points. If all periods vanish, there
is a single-valued meromorphic primitive with no residues and equal values at
both infinity points. Taking the antisymmetric part makes both values zero
and gives exactly the primitives cut out by the allowed subtraction; the
converse is immediate. Equality of dimensions gives the isomorphism. It is
compatible with the connection: differentiate with $T$ fixed, use a fixed
$1/T$ at infinity, keep endpoints fixed and choose contours avoiding the
poles.
\end{proof}

\subsection{Deletion operators, exact generation, and pivot-free recovery}
\label{ch04:sub_cd_cb_co}

For roots $x\in i$ and $y\in j$ ($i\ne j$), define the center-shift operator
$P_i = \partial_{x_i}+\partial_{x_i'}$ and the non-homogeneous
Euler--Poisson--Darboux operator
$D_{xy} = 2(x-y)\partial_x\partial_y - \partial_x + \partial_y$. From
$B_i=2\log w_i/y_i$ one computes directly, using
$\partial_{h_i}\log w_i=-(T-\beta_i)/(h_iy_i)$,
\[
  2(T-x)\partial_xB_i=B_i-c_x,\qquad P_iB_i=-\partial_TB_i.
\]
Substituting both first-order identities into $D_{xy}(B_iB_j)$ cancels the
quadratic term exactly and gives
\begin{equation}\label{ch04:eq_cd1}
  D_{xy}(B_i B_j) = c_x \partial_y B_j - c_y \partial_x B_i,
  \qquad
  \cR^{(n)}_{i\gets j} = -\frac{1}{c_y}(D_{xy} + D_{x'y} + 2n\partial_y).
\end{equation}
The homogeneous radical solutions $1/y_i,1/y_j$ satisfy the corresponding
homogeneous equation with zero right side and cannot produce this deletion;
the increment comes from the logarithm of the uncut bubble. Since
$c_x+c_{x'}=0$ and $[P_i,D_{xy}+D_{x'y}]=2P_i\partial_y$, applying $P_i^n$
to the sum of the two equations for the partner roots yields
\[
  \cR^{(n)}_{i\gets j}(B_{i,n}B_j)=B_{i,n+1};
\]
the factor $n$ must be updated at every step. Multiplying by bubbles of other
independent segments leaves the identity unchanged. The same computation
applies termwise to convergent radial integrals, and to derivatives of the
original positive-mass momentum integral, with bounds from local positive
mass reciprocals justifying differentiation under the integral.

Take $s$ to be the synchronized mass parameter used above and define
\[
  F_d(\mathbf x;s)=\int_s^\infty\prod_{i=1}^d B_i(T)\,\dd T .
\]
This is the scalar of \eqref{ch04:eq_cm1}; the actual roots are $x_i-s,x_i'-s$,
so \eqref{ch04:eq_cd1} applies to its derivatives with coefficients depending
only on root differences. The parameter $s$ is not an actual extra line. For
$J\subseteq [d]$, $q=|J|\ge2$, choose $i\in J$ and any ordering
$[d]\setminus J=\{j_1,\dots,j_r\}$ ($r=d-q$):
\begin{equation}\label{ch04:eq_cd4}
  \cR^{(r-1)}_{i\gets j_r}\cdots \cR^{(0)}_{i\gets j_1} F_d
  = \int_s^\infty B_{i,r}(T) \prod_{l\in J\setminus\{i\}} B_l(T)\,\dd T .
\end{equation}
For $r=0$ this is the identity. The right side depends only on the selected
segments, while the left uses at most $2(d-q)$ derivatives of the original
scalar, so no new scalar integral is needed. Different deletion orders and
the two choices of $y$ give exact relations among the graph's derivatives.
When $q=1$, the same formula gives $B_{i,d-2}(s)$, which follows directly from
vanishing at infinity. The end differential of the top word is
\[
  \omega_J=\frac{P_{i,r}(T)\,\dd T}{Y_J(T)\Delta_i(T)^r},
\]
with $P_{i,r}$ from the bubble recursion. Here $r$ may exceed the original 2D
local power bound; \eqref{ch04:eq_cd4} is an independent identity obtained by
differentiation. As in the top-word discussion, $\omega_J$ has no residues
and is regular at infinity. If the two negative roots per segment have
pairwise disjoint small intervals, every $J$ has a rightmost independent
segment and the rational-primitive test yields $\omega_J\ne0$ symbolically;
at concrete positive masses the rational-primitive matrix check applies.

\begin{theorem}[Compact-layer lower bound, basis generation, and pivot-free recovery (\textsf{CD}, \textsf{CB}, \textsf{CO})]\label{ch04:thm_cycle_full}
\begin{enumerate}
  \item \emph{(\textsf{CD}):} At generic base roots, derivatives of the single
  $D=2$ scalar $A_{[d]}$ of total order $\le 2d-3$ recover simultaneously,
  by linear combinations with algebraic coefficients, $2(q-1)$ full
  compact-layer readings for every $J\subseteq [d]$ with $q=|J|\ge 2$, with
  joint layer independence of the fixed moments. The total number is
  $\sum_{q=2}^d 2(q-1)\binom{d}{q} = (d-2)2^d + 2$. This is a lower bound on
  the entire derivative table; it does not assert that no other lower
  independent constants or punctured periods exist. Under the numerical
  input assumptions the newly used fixed moments are adjoined to the
  auxiliary system; exclusion of special numerical relations is separate.
  \item \emph{(\textsf{CB}):} Let $k$ be the algebraic function field of the
  masses (or $\Qbar$ at an ordinary algebraic point, using the same finite
  nonzero tests). On a nonempty Zariski-open set of roots, the $k$-algebra
  $\cP_d$ of all positive-integer-power $D=2$ readings satisfies
  \[
    \cP_d = k[\partial^\nu A_{[d]} : |\nu|\le 2d]
          = k[H_i, L_i, D_{J,x} : i\in [d],\ |J|\ge 2,\ x\in J].
  \]
  All nonzero pivots involve only algebraic parameters; no unknown period is
  inverted. The displayed generators are redundant; eliminating surplus
  infinity directions is the critical no-residue step. In obtaining all
  $D_{J,x}$ for a fixed $J$ one need not purchase the full order-$2d$ table
  first. Each $H$ and $L$ entry is one original-graph linear combination
  plus a known logarithmic polynomial, and each $D$ entry also has this
  property; after common-denominator rational combination, each finally
  selected generator costs one numerator term.
  \item \emph{(\textsf{CO}):} At \emph{every} real positive mass point whose
  thresholds are pairwise distinct and nonzero (which automatically excludes
  equal masses in one segment), all $d 2^d$ columns of the basis
  \eqref{ch02:eq_cln1} of Theorem~\ref{ch02:thm_cln} are recovered linearly
  (with coefficients algebraic over the mass point) from derivatives of
  $A_{[d]}$ of total order $\le d+1$, with no pivot exceptions. No separate
  verification of the \textsf{CB} pivots is needed. A given pure-power basis
  may need symbolic reselection at that point, but the generator and
  triangular-recovery upper bounds via linear-combination numerators hold at
  every point. In particular, the full table of $G_d$ linearly contains the
  full $D=2$ table of every retained subgraph $G_J$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), fix $J$ and differentiate \eqref{ch04:eq_cd4} further in roots
belonging to $J$. On the top word, derivatives act only on the last letter by
its Gauss--Manin derivative. At fixed $T$, differentiating $\log w_l(T)$ in a
parameter produces algebraic functions and lowers the logarithm degree once;
changing or regularized splitting points can avoid degeneracies, so keep the
basepoint fixed. Differentiating second-kind differentials with $T$ fixed is
legitimate in the function field, and differentiating around contours
avoiding branch values gives the same period. The new forms stay residue-free,
have finite pole order at the roots and stay integrable at infinity.

When the $2q$ branch roots vary independently, the local system on the compact
curve is irreducible: either use the small cross-collision subgroups of the
hyperelliptic braid monodromy, or the classical full braid group. Thus the
Gauss--Manin module is irreducible: a proper horizontal submodule would give
a proper local subsystem on an open set, and removing a proper algebraic
subset does not affect surjectivity of the original fundamental group.
Starting from the nonzero $\omega_J$, add parameter derivatives over the
function field in increasing total order. If at one step the rank does not
increase, the existing space is stable under every parameter derivative and
is therefore everything. Hence at most $2q-3$ additional orders span all
$2q-2$ dimensions, and the total order is at most
$2(d-q)+2q-3=2d-3$. Concrete columns are selected layer by layer by rational
linear algebra with the uniform denominator; finitely many nonzero minors are
retained simultaneously. The joint first-layer pairing is as above. Fixed
moments are admissible by differentiating the basepoint bubble representation
or by continuously differentiating the benchmark moment containing $B_{i,r}$
in the Feynman-parameter identity; on a bounded parameter box, already
extracted denominators stay positive and endpoint powers stay the same or
improve. The total count follows. Finally, at an ordinary point the change
between $(x_i,x_i')$ and the two masses is algebraically invertible, so the
order bound passes to masses or squared masses. Differentiating $n$ times in
a single squared mass replaces the unit-power propagator by power $n+1$ with
the factor $(-1)^nn!$, giving the corresponding real convergent
rising-power bound.

For (2), the top layer of $J$ is the relative cohomology of
$H^1(C_J,\{\infty^+,\infty^-\})$, dimension $2q-1$. In the exact sequence
\[
  0\to \Q(0)\to H^1(C_J,\{\infty^+,\infty^-\})\to H^1(C_J)\to 0,
\]
fix a nonzero section projecting to the compact quotient. The compact part is
irreducible by the braid calculation. To see that the relative extension
never splits horizontally, fix a curve $C$ and let $P=(z,Y(z))$ vary on $C$
with finitely many points removed. In the new coordinates and curve
\[
  T'=\frac{1}{T-z},\qquad x'_{\mathrm{new}}=\frac{1}{x-z},
  \qquad Y'=\frac{Y}{(T-z)^qY(z)},
\]
substitution gives the new monic equation; the two new infinity points
return to $P$ and $\iota P$. The compact part is trivialized, while a relative
homology path continuing around a closed loop $\gamma$ at $P$ changes by
$\pm(\gamma-\iota_*\gamma)=\pm2\gamma$. These changes span all compact
homology, so the dual extension has every translation from the compact
quotient to the one-dimensional kernel. Even after deleting further algebraic
conditions, the fundamental group of the original open still surjects; the
trial curve may be constructed from a general reference fiber or proved on
the whole ordered-root open first. Hence every stable subspace projecting
onto the compact quotient is full. If the rank under parameter derivatives
stops increasing at one order, it is already stable, giving the order bound.
For nonsymbolic concrete minors, eliminate high poles and polynomial parts as
in the reduction above, then take the rank of the coefficients of the $2q$
simple poles modulo their common constant. Thus at most $2q-2$ additional
orders fill the relative $2q-1$ dimensions, total order at most $2d-2$.
Doing this from small support to large support, when $H,L$ are known, obtains
all $D_{J,x}$ linearly with endpoint terms in the known logarithmic
polynomials; identities proved symbolically remain valid on the open set
where all pivots are nonzero. Each $J$ uses only its own roots in this
relative elimination.

First suppose $H,L$ are not yet known. The $q=1$ case of
\eqref{ch04:eq_cd4} directly gives $B_{i,d-2}(s)$, a nonzero algebraic
multiple of $H_i$ plus an algebraic term, because
$(-\partial_s)^{d-2}(1/y_i(s))>0$ on the positive real interval. Thus order
$\le 2d-2$ linearly recovers every $H_i$.

To recover the differences $L_i-L_j=C_i-C_j$, fix two distinct segments
$i,j$ and roots $x\in i,y\in j$. Applying the truncated-integral version of
$D_{xy}$ and taking the limit as in the reduction gives
\[
  D_{xy}A_{\{i,j\}}
  =\frac{c_xc_y}{2}(C_i-C_j)-2c_xH_j\partial_yH_j+2c_yH_i\partial_xH_i .
\]
The two one-loop partial derivatives have individual logarithms at infinity;
they cancel precisely in this combination. Algebraic elimination for the same
subgraph gives
\[
  A_{\{i,j\}}=B+R(C_i-C_j),
\]
where $B$ is a linear combination of original-graph readings of order
$\le2d-2$ plus known $H$-polynomials, and $R$ is a rational function of the
roots. Indeed, the matrices of the formal quotient use only the rational
function field; the regular-solution series coefficients in
\eqref{ch04:eq_crd3} are rational; $L$-coefficients occur only in the
one-segment remainder; endpoint evaluations involving $y_i(s)$ only multiply
$H$-polynomials. Only the data of the two segments are used here, and extra
roots appearing as coefficient parameters do not change the argument.
Substituting into the displayed identity, the coefficient of $C_i-C_j$ is
\[
  \frac{c_xc_y}{2}-D_{xy}R.
\]
It cannot vanish identically. If $R$ has no pole at $x=x'$, the first term
has a simple pole there while the second is regular. If $R$ has a pole of
order $p\ge1$ at $x=x'$, write its leading part as
$a(y)(x-x')^{-p}$; vanishing of the coefficient of the order $p+1$ pole
forces
\[
  2(x'-y)a'(y)-a(y)=0,
\]
whose nonzero solutions have the form $c(x'-y)^{-1/2}$, not a rational
function. Hence the coefficient is nonzero on a nonempty Zariski-open set.
All other terms have algebraic nonzero-order derivatives of the mass
logarithms, so known $H$ suffices to compute them. Therefore order at most
$2d$ recovers $C_i-C_j$; only differences against a reference segment are
needed. When $d=2$ one may take $B=A$, $R=0$ in the displayed formula
directly. Combining with the reduction proves the algebra equality. The
generators still have redundancies (the critical no-residue quotient removes
infinity directions); the equality itself does not require first buying the
full order-$2d$ table.

For (3), form the free rank-$d2^d$ vector bundle $\cV$ on the labels of
\eqref{ch02:eq_cln1}, fixing one deleted root for each $J$. The elimination
of the reduction gives the root-derivative connection on $\cV$. Root
derivatives of $H$ are algebraic and those of $L$ are rational; for $D$,
differentiate using \eqref{ch04:eq_crd3}--\eqref{ch04:eq_cd4}. Eliminating
higher poles, completing primitives and taking ordinary partial fractions
uses only root differences, nonzero rational constants, the roots themselves,
and $y_i(0)$ and its inverse. Deleting one $D$ uses the full sum row
$\sum_{x\in J}D_{J,x}=\Psi_J(s)$. Hence the connection matrix is regular in a
complex neighborhood of every point with pairwise distinct nonzero
thresholds. The original unit-power scalar is a regular section $f$ of this
bundle (one may also use the Euler row). Over the generic variables, the
linear independence in Theorem~\ref{ch02:thm_cln} makes the coefficients of
each differential expression unique. Consequently all mixed partial
derivatives agree, so the connection is flat. This is an algebraic identity
and extends throughout the stated neighborhood; in the same sense the
Euler-row relation annihilates $f$.

Suppose at a point $P$ the coefficient vectors of all derivatives of $f$
failed to span the fiber. Choose a nonzero dual functional killing them and
continue it horizontally along the flat connection to a small simply
connected neighborhood of $P$. Its pairing with $f$ has all Taylor
coefficients zero, so the function is identically zero, as are its pairings
with every derivative. But every such neighborhood contains generic points of
the cycle-basis and double-cycle rank regions, where the derivatives of $f$
span, a contradiction. By the order bound on the symbol at $P$, the rank does
not increase after order $d+1$, so this order suffices. All coefficients are
computed by the reduction, and a finite algebraic selection can be made at
the concrete point. This argument works on the formal coefficient bundle and
does not infer a numerical relation at $P$ by continuity. The
$(d+1)$-order bound and the triangular recovery with linear-combination
numerators are therefore valid at every such point; the pure-power basis may
be reselected there, and no arithmetic preprint is used.

For higher even dimensions, choose two roots with different $S$-values
(always possible); the adjacent inclusion matrix is independent of the
masses. Put $N=m-1$,
\[
  A=\partial_U^N\partial_V^NB(0),\qquad
  c=\partial_U^N\partial_V^N(1/g)=(-1)^N(2N)!g^{-2N-1},
\]
and use $\partial_V$ for the second row. The homogeneous coefficient
derivative satisfies $c'/c=(2N+1)/g>0$, while
\[
  A>0,\qquad A'=\partial_VA<0
\]
follows directly from the positive Feynman-parameter denominator. Hence
$\partial_VA-(c'/c)A$ is a strictly negative algebraic number or algebraic
function, with the $H$-term cancelled; if $H$ is nonalgebraic, the phrase
``algebraic number'' applies only to algebraic input. This provides an
algebraic linear combination with zero constant term equal to $1$, and
another combination of $2H+\theta$ plus algebraic terms, each retaining
termwise convergence. This eliminates the last pivot exception.

Finally, the projection statement is as follows. At every such positive-mass
point, the full two-dimensional table of $G_d$ contains the full
two-dimensional table of each smaller retained subgraph $G_J$, even linearly:
the recovery supplies all $D_{J,x}$, and the smaller $H$ multilinear terms and
$L$-differences needed by the reduction are already present. The full tables
in every higher even dimension algebraically contain the full same-dimension
tables of all retained subgraphs with at least three segments, because the
inclusion step also supplies each corresponding $W_I$. Changing the reference
segment adds only polynomials in mass-ratio logarithms, and the critical
step has the same property. Two-segment subgraphs follow directly from the
inclusion construction. Thus complete readings on the designated subset are
obtained without deleting any propagator from the original graph.
\end{proof}

\subsection{Open-ear lifts, single-log jets, two-loop starts, and subdivisions}
\label{ch04:sub_ear}

Work with positive-mass, Euclidean vacuum graphs in even dimension $D=2q$ with
positive integer powers and independent squared masses; each loop is divided
by $\pi^q$, each edge may carry its $\Gamma(\nu_i)$ factor, and convergence
is absolute. Statements below concern algebraic independence over the complex
rational function field of all squared masses (equivalently all masses, since
the change of variables is algebraic). Along the way integrals may be
multiplied by nonzero constants.

\begin{lemma}[One-loop rational-log relations and open-ear lift (\textsf{EL1}, \textsf{EL5})]\label{ch04:lem_el}
\begin{enumerate}
  \item For a path of $m$ edges with powers $n_i$, total power $N=\sum n_i$,
  and masses $b_i$, set $D(s)=\prod (s+b_i)^{n_i}$, $D_i = b_i\partial_{b_i}$,
  $L = \int_0^\infty s^{q-1} D(s)^{-1}\,\dd s$ ($N>q$), and
  $P(s) = [D(s)]_{<q}$ (Taylor truncation). Then $L$ and any $m-1$ of the
  $D_i L$ form an invertible rational transform of $1$ and
  $\log(b_i/b_m)$ ($i<m$), with
  \begin{equation}\label{ch04:eq_el1}
    \sum_{i=1}^m \lambda_i D_i L = 1, \qquad
    \sum_{i=1}^m D_i L = (q-N)L, \qquad
    \lambda_i = P(-b_i)/(-b_i)^q.
  \end{equation}
  In particular each ratio $D_iL/L$ (after deleting one edge arbitrarily) is
  algebraically independent, and the full table rationally returns the
  mass-ratio logarithms and $L$.
  For $N=q$, taking the finite part $\ell(b) = \lim_{R\to\infty}(\int_0^R s^{q-1}D(s)^{-1}\dd s - \log R)$,
  any $m-1$ of the $D_i\ell$ form an invertible affine transform of the
  independent mass-ratio logarithms.
  \item Suppose a vacuum mother integral $H_0$ and $r$ selected first-order
  mass shifts $D_{\alpha_i} H_0$ are jointly algebraically independent. Adding
  an open ear of $m$ edges (new internal vertices, single edges allowed) with
  total power $N\ge q$ and new masses $tb_i$ yields a new vacuum graph on
  which the mother integral, the same $r$ old shifts, and all $m$ new-edge
  shifts are jointly algebraically independent.
\end{enumerate}
\end{lemma}

The last two clauses are a limitation as well as a statement: the open ear
imposes only a condition on its total power, so individual edge powers may be
below, equal to, or above $q$. If the total power is below $q$, the term order
in \eqref{ch04:eq_el3} changes and the present proof cannot infer the same
conclusion directly. There is also a starting problem: if the old graph is
only one loop, the scalar $F$ together with deleted-anchor rising powers still
misses one independent dimension, so the open-ear lift alone does not repair
it; the next theorem starts from an arbitrary three-path two-loop graph.

\begin{proof}
For (1), if a combination of $L$ and $D_i L$ ($i<m$) had zero logarithmic
part, its radial rational integrand would have zero residues and hence a
rational primitive $U$ chosen to vanish at $\infty$; its poles have order at
most $n_i+\mathbf 1_{i<m}-1$ and it decays at least as $s^{q-N}$. Then $UD$
is a polynomial of degree at most $q$ divisible by $s+b_m$. The relation makes
$U(0)=0$, while $U'$ vanishes to order at least $q-1$ at $0$, so $UD$ is also
divisible by $s^q$, forcing $U\equiv0$ and all coefficients to vanish. The
first identity in \eqref{ch04:eq_el1} comes from the partial-fraction
decomposition of $(-P/D)'/(s^{q-1}/D)$: it has no pole at zero, tends to zero
at infinity, and has residue $-b_i n_i\lambda_i$ at $-b_i$. The second is
homogeneity. Hence any deletion of one $D_iL/L$ is algebraically independent
and the table rationally returns all mass ratios and $L$. For $N=q$, if a
combination of $D_i\ell$ has zero logarithmic part, its integrand has zero
residues and a rational primitive $U$ vanishing at infinity; now $\deg(UD)\le
q-1$, and $U(s)=U(0)+O(s^q)$ forces $UD=U(0)P$. The space is at most
one-dimensional and is exactly the constant vector, since common scaling gives
$\sum_iD_i\ell=-1$. The logarithmic coefficients sum to a constant, so both
kernels of the coefficient matrix are constant vectors and every maximal
minor deleting one row/column is nonzero.

For (2), let $H(s)$ be the two-point integral of the old graph at external
injections $p,-p$ at distinct vertices $u,v$, with $s=p^2$ and old squared
masses $\alpha$. The Schwinger expansion acquires the factor
$\exp(-sR)$, where $R$ is the effective resistance of the parameter network
between $u$ and $v$ (obtained by Gaussian integration or minimum energy).
Since $0<R\le\sum_ex_e$ for positive Schwinger parameters, $H$ is analytic
near $s=0$,
\[
  H(s)=\sum_{k\ge0}H_ks^k,\qquad (-1)^kH_k>0.
\]
Each coefficient can be analytically differentiated in the old masses, and a
uniform radius at zero exists on compact positive pieces. This uses the full
Euclidean function of the old graph and makes no function-type assumption.

After attaching the open ear with new masses $tb_i$, convergence holds because
a new loop requires the complete new path together with an already existing
$u$-$v$ path in the old graph, and the old powers retain a strict margin. In
the power convention dropping edge Gamma factors, the new vacuum integral
multiplied by $\Gamma(q)/\prod_i\Gamma(n_i)$ is
\[
  Y=t^d\int_0^\infty
    \frac{s^{q-1}H(s)}{\prod_i(s+tb_i)^{n_i}}\,\dd s,
  \qquad d=N-q\ge0,
\]
and with $L_k=\int_0^\infty s^{q+k-1}D^{-1}\dd s$ ($k<d$),
\[
  \ell_d=\operatorname{FP}\int_0^\infty
    \frac{s^{q+d-1}}{D(s;b)}\,\dd s,\qquad
  G_d=\operatorname{FP}\int_0^\infty s^{-d-1}H(s)\,\dd s,
\]
where the finite part defining $\ell_d$ subtracts $\log R$ at infinity and
that defining $G_d$ truncates at $\epsilon>0$ and subtracts
$\sum_{k<d}H_k\epsilon^{k-d}/(d-k)-H_d\log\epsilon$, the expansion in
$X=-\log t$ is
\begin{equation}\label{ch04:eq_el3}
  Y = \sum_{0\le k<d} t^k L_k(b) H_k
      + t^d\{H_d(X + \ell_d(b)) + G_d(\alpha)\}
      + O(t^{d+1}(1+|X|)),
\end{equation}
and all $L_k,\ell_d$ are rational-log expressions in $b$. To justify the expansion rigorously, on $0<s<1$ subtract the Taylor
polynomial of $H$ at zero to arbitrarily high order and integrate monomials
by substituting $s=tv$ and taking the Laurent integral of a rational function
up to its upper limit $1/t$; expand the remainder and the $s\ge1$ region using
$\prod_i(1+tb_i/s)^{-n_i}$. Taking the Taylor order above the desired order
makes the small-end remainder termwise integrable, and the real-positive
Taylor remainder is controlled by a constant times the next power. The large
end is controlled by original convergence. For a monomial with $k<d$, the
coefficient of $t^d$ after removing the upper tail is $-H_k/(d-k)$ and is
absorbed into $G_d$; at $k=d$ the logarithm $X$ appears for the first time.
Thus \eqref{ch04:eq_el3} and its arbitrary-order power-log refinement hold.
Finitely many mass Euler derivatives and $E=t\partial_t$ can be performed
simultaneously by the same estimates, or by Cauchy's formula in a small
sector in $t$ and a complex neighborhood of masses; positive-mass derivatives
retain the same integrability control at infinity, and each propagator on the
positive real momentum contour satisfies the estimate directly. The
truncation point $1$ may be replaced by any positive number; Taylor
convergence at the origin up to $1$ is not required. All $L_k,\ell_d$ are
rational-log in $b$.

We also use the following coefficient-derivation criterion. Put all old
coefficient germs into a field $K$ containing $\C(\alpha)$ and all required
old mass derivatives; adjoin $b$ and formally independent $\log b_i$, then
formally independent $X$ and Laurent series in $t$. Mass-ratio logarithms
remain independent over the old coefficient field (fix old masses and wind
$b_i$ independently). Any rational-coefficient polynomial relation among the
actual quantities, after clearing denominators, must hold as a formal
expansion by uniqueness of power-log expansions; even adjoining a redundant
variable between $t$ and $b$ is allowed because substitution of
$(\alpha,tb_i)$ is injective on the original rational function field. Take
derivations of $K$ vanishing on $\C(\alpha)$ and also killing $b$, the formal
$\log b_i$, $X$ and $t$, and apply them termwise to the series (or take free
partial derivatives in the formal logarithmic variables and $X$). Such
derivations are first assigned arbitrarily on a transcendence basis and then
extended to the whole field; they need not commute with physical mass
derivatives, and all $D_iH_k$ must be included as coefficient functions. A
nonzero full-order minor on the outputs implies algebraic independence over
$\C(\alpha,b,t)$ by the usual differential criterion (applied to a relation of
minimal degree via the chain rule). No Hodge or arithmetic realization of
these formal derivations is needed.

Now use the equivalent readings $(Y,D_{\alpha_i}Y,D_jY\,(j<m),EY)$; the last
is $dY+\sum_{j=1}^mD_jY$, so the change is invertible. If $d>0$, the $t^0$
parts of the readings other than $EY$ are
\[
  L_0H_0,\qquad L_0D_{\alpha_i}H_0,\qquad (D_jL_0)H_0 .
\]
They are independent: taking ratios first recovers $L_0$ and the $m-1$ new
mass-ratio logarithms via \eqref{ch04:eq_el1}, and then the whole selected old
table. Apply the full-rank derivation matrix of the coefficient criterion to
this table and append the column $\partial_X$. That column starts at order
$t^d$ in every row, its coefficient in the $EY$-row at that order is
$dH_d\ne0$, while all other columns in the $EY$-row vanish at $t^0$; hence
the determinant is nonzero. If $d=0$, the $t^0$ term gives $EY=-H_0$ and
$D_jY/H_0=D_j\ell_0$, yielding all new mass-ratio logarithms. The remaining
$X$-leading terms of $Y$ and $D_{\alpha_i}Y$ are $XH_0$ and
$XD_{\alpha_i}H_0$; together with $H_0$ they give $r+2$ independent
quantities, since they recover $X$ and the old table. Combining the
mass-ratio logarithms and lifting by the weighted highest power of $X$ gives
all required independence.
\end{proof}

\begin{lemma}[Formal single-log jet lemma (\textsf{EJ1}, \textsf{EJ4})]\label{ch04:lem_ej1}
Let $D_1,\dots,D_k$ be commuting derivations on parameters $\alpha$ (Euler
derivatives or ordinary partial derivatives), $P(f) = (f, D_1 f, \dots, D_k f)^t$,
$X=-\log x$, $\cE=x\partial_x$ (acting on Laurent coefficients), and
$E=\cE-\partial_X$. Suppose $Y = A(x)X + B(x)$ with $A\in K[[x]]$ and
$B\in K((x))$ (allowing arbitrary finite poles in $B$), where $K$ is a
meromorphic germ field in $\alpha$ containing all required derivatives. If the
components of $P(A(0))$ are algebraically independent over $\C(\alpha)$, then
$P(Y)$ and $EY$ are algebraically independent over $\C(\alpha, x)$. Any
relation among the actual functions becomes a formal relation after expansion,
so it suffices to prove the formal statement; extracting a known integer
power $x^k$ from $A$ is an invertible base-field change on the first-jet
table. Consequently, adding a single edge of \emph{arbitrary} positive integer
power $n\ge1$ between two distinct vertices of a convergent positive-mass
vacuum loopless graph preserves algebraic independence of the mother integral
and any selected old first-order shifts while adjoining the new edge's shift.
\end{lemma}

\begin{proof}
Set $r=k+1$. Pick derivations $\delta_1,\dots,\delta_r$ of $K/\C(\alpha)$ such
that $J = (\delta_j P(A))_j$ is invertible at $x=0$; they exist by choosing a
transcendence basis and need not commute with physical mass derivatives. To
make them commute, use the injective map
$f\mapsto Tf=\sum_{\gamma\ge0}(\partial_\alpha^\gamma f)z^\gamma/\gamma!$
(that is, $\alpha\mapsto\alpha+z$), represent $D_i$ in the target by
$\partial_{z_i}$ or $(\alpha_i+z_i)\partial_{z_i}$, and define $\delta_j$
coefficientwise. Pass to the fraction field of the $z$-series ring and then
to power series in $x$; all derivations and $\cE$ commute, and the $z$
constant term leaves the required full rank unchanged. We omit $T$ below.

If $P(Y)$ and $EY$ were algebraically dependent, the
$(r+1)\times(r+1)$ Jacobian with respect to $(\delta_1,\dots,\delta_r,\partial_X)$
would vanish identically. Put $a=P(A)$, $\rho=J^{-1}a$, and
$L=(\delta_j\cE A)_jJ^{-1}=(L_0,\dots,L_k)$. Since $J$ is invertible at
$x=0$, $\rho$ has no pole and all $L_i\in xK'[[x]]$, where $K'$ is the target
coefficient field from the previous paragraph. Subtracting $L$ times the
first $r$ rows from the last row gives the block matrix
\[
  \begin{pmatrix}
    XJ+(\delta_jP(B))_j & a\\
    h & \cE A-La
  \end{pmatrix},
  \qquad
  h=(\delta_j\cE B-\delta_j A)_j-L(\delta_jP(B))_j .
\]
The cofactor matrix has leading term $X^{r-1}\det(J)J^{-1}$ (this includes
$r=1$). Comparing coefficients of $X^r$ and $X^{r-1}$ gives
$\cE A=La$ and $h\rho=0$.

For $\cV=\cE-\sum_{i=1}^kL_iD_i$, we have $\cV A=L_0A$ and
$\cV(\delta A)=L_0\delta A$. Also $(\delta A)\rho=A$ and
$(D_i\delta A)\rho=D_iA$, so $(\delta A)D_i\rho=0$ and
$(\delta A)\cV\rho=0$. Applying $\cV$ to the first relation and using
$[\cV,D_i]=\sum_l(D_iL_l)D_l$ gives $(\delta A)D_i\cV\rho=0$; applying $D_i$
to the second gives $(D_i\delta A)\cV\rho=0$. Hence $J\cV\rho=0$ and
therefore $\cV\rho=0$. Now $h\rho=0$ gives
$(\cV-L_0)((\delta B)\rho)=A$, hence
\[
  \cV\left(\frac{(\delta B)\rho}{A}\right)=1.
\]
The expression $(\delta B)\rho/A$ is a Laurent series in $x$. Since
$L_i=O(x)$, if its lowest power is negative the action of $\cV$ retains a
nonzero lowest negative coefficient, while if there is no negative term the
constant term of $\cV$ is zero; either way it cannot equal $1$, a
contradiction. Thus the obstruction to rank loss is precisely the fixed
constant term of the Euler differential of a single logarithm; finding one
logarithmic term without controlling all earlier powers is insufficient.

For the graph corollary, the old graph is connected, positive-mass, vacuum,
loopless and convergent. If $n\ge q$, apply Lemma~\ref{ch04:lem_el}. If
$1\le n\le q$, put $e=q-n$ and use the small-loop light-monodromy expansion:
with the per-edge $\Gamma(\nu)$ normalization,
\[
  x^{-e}F_{\mathrm{new}}=A(x)(-\log x)+B(x),
\]
where $A$ is holomorphic near $x=0$, $A(0)=(-1)^eF_{\mathrm{old}}/e!$, and
the non-logarithmic part has pole order at most $e$; old masses remain free
analytic parameters. Applying the formal claim gives the result, and
restoring powers of $x$ is an invertible transformation. The methods for
$n\ge q$ and $n\le q$ coincide at $n=q$.

For polynomial numerators ($1\le n\le q$), the same conclusion holds for any
complete polynomial numerator satisfying the light-monodromy condition and
having deletable edges, with a fixed Euclidean injection. The old table to
which the formal claim is applied must come from the same numerator restricted
at zero momentum of the new edge, and must not contain the new mass. If the
restriction vanishes at zero new-edge momentum, use instead the first
genuinely nonzero spherical-average derivative of the light-monodromy
expansion; if it gives a sufficiently independent old leading table, the lift
still holds. Nonzero signed numerators are not automatically covered.
\end{proof}

\begin{theorem}[Two-loop starts and arbitrary-power subdivisions (\textsf{EQ}, \textsf{ES})]\label{ch04:thm_ear_full}
\begin{enumerate}
  \item \emph{Two-loop theta start (\textsf{EQ}, \textsf{ES3}):} Let $A,B,C$ be
  three nonempty paths between the same two vertices with pairwise disjoint
  internal vertices (single edges allowed), carrying arbitrary positive
  integer edge powers with total powers $u,v,N$ in dimension $D=2q$. Assume
  all vacuum first-order readings converge, i.e.\ the compressed two-loop
  conditions $u+v>q$, $u+N>q$, $v+N>q$, $u+v+N>2q$. Then the complete vacuum
  mother integral and any $r+m-1$ single-edge first-order mass shifts
  (omitting one arbitrary edge, where $r$ is the number of edges on $A,B$ and
  $m$ that on $C$) are jointly algebraically independent over the rational
  function field $\C(\alpha,tb)$ of all squared masses. The complete
  algebraic relation ideal among all first-order values is generated solely
  by the total-scaling equation. The proof below covers $q=1$, all three
  total powers below $q$ (via the \textsf{ES3} construction), and a low-power
  edge on any loop, without using a known closed form for a two-loop
  integral. The \textsf{EQ}-only step assumes one path has total power
  $\ge q$; the remaining low-power case is not inferred from that step alone
  and is proved separately by \textsf{ES3}.
  \item \emph{Arbitrary-power subdivision (\textsf{ES1}):} Subdividing any
  non-bridge edge of power $N = \sum_{i=1}^m n_i$ ($n_i\in\Z_{>0}$,
  $m\ge2$) into a path of $m$ edges with independent masses preserves
  independence of the mother integral and all selected other-edge shifts,
  adding all $m$ new shifts if the old edge was selected or any $m-1$ new
  shifts otherwise (net gain $m-1$). The subdivided graph remains convergent.
  \item \emph{Assembly (\textsf{ES4}):} For an arbitrary convergent
  three-path two-loop graph, first compress each path to one edge of its
  total power. Pairwise sums and the total satisfy the compressed convergence
  conditions because they correspond to loops and to the whole graph.
  Start from \textsf{EQ} or \textsf{ES3} and restore all positive integer
  powers on each path by \textsf{ES1}; no extra power condition is imposed.
  Thus the vacuum mother integral together with any full single-rising-power
  table deleting one arbitrary edge is independent. For each later open path,
  add one single edge of total power by \textsf{EJ4}, then restore its
  subdivision by \textsf{ES1}; complete induction gives the assertion for
  the corresponding graph class.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), first assume $N\ge q$ and set $d=N-q\ge0$. Let path $A\cup B$ carry
$r$ edges with masses $\alpha$, and path $C$ carry $m$ edges with masses
$tb$. Use the normalization
\[
  H(s)=\Gamma(q)\int_{\R^{2q}}
    \prod_{i\in A}(k^2+\alpha_i)^{-\nu_i}
    \prod_{j\in B}\bigl((k+p)^2+\alpha_j'\bigr)^{-\nu_j}
    \frac{\dd^{2q}k}{\pi^q},\qquad p^2=s .
\]
Then $H(0)=H_0$ is the one-loop integral $L$ of \eqref{ch04:eq_el1}; with
$\cA=\sum_{i\in A\cup B}\lambda_iD_{\alpha_i}$ from that equation one has
$\cA H=1$. Put $C_d=H_d\ne0$, $G=G_d$ as in \eqref{ch04:eq_el3}, and
$K_0=\C(\alpha,\log\alpha)$. All $H_k$ and their mass derivatives lie in
$K_0$: after Taylor expansion at zero momentum, spherical averaging produces
only polynomials in $k^2$ and raised denominators, and radial integration
proceeds by partial fractions. Define
\[
  W=\cA G-G\,\frac{\cA C_d}{C_d}.
\]
We claim $W$ is transcendental over $K_0$.

First merge masses within each path. The functions $H,H_k,G_d$ are analytic on
the full positive mass domain including coincidence points by the uniform
control in the preceding lemma, and $C_d\ne0$. The coefficients of $\cA$ are
given by the Taylor-polynomial formula of \eqref{ch04:eq_el1}, hence are
analytic at coincidences and equal for equal variables; thus $\cA$ is tangent
to the merging diagonal, and after merging it is computed using the respective
total powers. If $W$ satisfied an algebraic relation, successively merging
masses along each path would still leave an algebraic relation. Concretely,
clear denominators, write the two variables being merged as $a,a+\epsilon$,
and expand logarithms on the positive domain. The unknown relation
polynomial's coefficients as power series in $\epsilon$ are not all zero,
since before merging the coefficients are not all zero. Taking their common
minimal $\epsilon$-order gives a nonzero polynomial, with coefficients
involving only the remaining masses and their logarithms, that vanishes at the
merged $W$. One cannot simply evaluate the coefficients on the diagonal while
ignoring simultaneous zeros. The same argument applies to the other analytic
quantities such as $H$.

After merging paths $A$ and $B$ to masses $a,b$, put $w=u+v-q>0$ and
$M(x)=ax+b(1-x)$. Feynman combining gives, for
$0<\Re z<\min(u,v,w)$,
\[
  \int_0^\infty s^{z-1}H(s)\,\dd s
  =\frac{\Gamma(q)\Gamma(z)\Gamma(w-z)}{\Gamma(u)\Gamma(v)}
   \int_0^1\frac{x^{u-z-1}(1-x)^{v-z-1}}{M(x)^{w-z}}\,\dd x .
\]
Subtracting the Taylor expansion at the small end shows that the residue and
constant term at $z=-d$ are exactly $C_d,G$, in the finite-part convention of
\eqref{ch04:eq_el3}. Put
\[
  R(x)=\frac{x^{u+d-1}(1-x)^{v+d-1}}{M(x)^{w+d}},\qquad
  c=\frac{(-1)^d\Gamma(q)\Gamma(w+d)}{d!\,\Gamma(u)\Gamma(v)} .
\]
Then $C_d=c\int_0^1R(x)\,\dd x$, and $G$, up to a constant multiple of $C_d$,
equals
\[
  c\int_0^1R(x)\{\log M(x)-\log x-\log(1-x)\}\,\dd x.
\]
Let $x_0=-b/(a-b)$ and
$B=c\operatorname{Res}_{x=x_0}R(x)\,\dd x$. Then $B$ is a nonzero rational
function: the numerator degree is $u+v+2d-2\ge w+d-1$, and after taking the
$w+d-1$ derivative the value at the moving point $x_0$ is not identically
zero. Hence $C_d=B\log(a/b)+R_0(a,b)$ with $R_0$ rational. In $G$, the
$\log M$ term becomes a rational-log expression after the substitution
$M=M(x)$. For $-\log x-\log(1-x)$, the rational part away from simple poles
has a rational primitive; integrating by parts and separating endpoint values
again gives only rational-log terms. The simple poles give
\[
  B\{\Li_2(1-b/a)-\Li_2(1-a/b)\}
  =-2B\,\Li_2(1-a/b)-\frac12B\log^2(a/b).
\]
This follows by $x\mapsto1-x$ and the integral representation of the dilog,
or on the positive real branch by differentiation and the value at $a=b$.
The dilogarithm is transcendental over $\C(a,b,\log a,\log b)$: its
$a$-derivative is $\log(a/b)/(b-a)$; looping first around $a=0$ and then
repeatedly around $a=b$ adds a nonzero constant to the derivative each time,
without changing the base field, giving an infinite monodromy orbit. Thus
transcendence of $W$ reduces to $\cA(C_d/B)\ne0$.
Since $C_d/B=\log(a/b)+R_0/B$, homogeneity makes $R_0/B$ depend only on
$a/b$, and its derivative cannot cancel the simple residue of the derivative
of $\log(a/b)$. Also $\lambda_a\ne\lambda_b$ as rational functions: if they
were equal, $\cA H=1$ together with the scaling law would force $H$ rational,
contradicting the nonzero logarithmic coefficient in the $d=0$ computation.
This proves the transcendence of $W$ and, in particular, that the logarithmic
part of $H$ with all masses variable is not identically zero.

Now suppose $d>0$. The full table can be linearly rearranged to include $EY$
with $E=t\partial_t$. For the new one-loop integral $L=L_0$ take the operator
$\cB=\sum_j\lambda'_jD_j$ supplied by \eqref{ch04:eq_el1}, so $\cB L=1$.
Take all old and new edge mass-derivative ratios $D_iY/Y$, deleting one edge
from each group; this gives $r+m-2$ rows. Their $t^0$ coefficients are the
corresponding deleted ratios of $H$ and $L$, which are rationally invertible
by \eqref{ch04:eq_el1} for the independent old and new mass-ratio logarithms.
Add the two rows
\[
  Z=Y-(\cA Y)(\cB Y),\qquad EY .
\]
Both vanish identically at $t^0$ because $Y|_0=HL$, $\cA Y|_0=L$, and
$\cB Y|_0=H$. For the first $r+m-2$ columns take derivations with respect to
old and new ratio logarithms, fixing one absolute logarithm in each group.
For the last two columns take $\partial_X$ and a derivation $\delta$
annihilating $K_0$ with $\delta W\ne0$, fixing the new masses and their
logarithms; such a $\delta$ exists by transcendence of $W$. By
\eqref{ch04:eq_el3}, both last columns begin at order $t^d$ or later. The
$t^d$ coefficient matrix in the last two rows and columns is
\[
  \begin{pmatrix}
    C_d-H\cA C_d & \delta(G-H\cA G)\\
    d\,C_d & d\,\delta G
  \end{pmatrix}.
\]
Here $\cB$ eliminates $G$ and $C_dX$, which do not involve the new mass; no
commutation of $\delta$ with $\cA$ is assumed. Its determinant is
$d\,H\,C_d\,\delta W\ne0$. Hence the determinant of the full system has
nonzero coefficient at order $t^{2d}$, yielding the required $r+m$ independent
quantities.

If $d=0$, use the $t^0$ terms. Then
\[
  Y=H(X+\ell_0)+G,\qquad EY=-H,\qquad \cA Y=X+\ell_0+\cA G.
\]
From $D_jY/H=D_j\ell_0$ one obtains all $m-1$ new mass-ratio logarithms.
From $\cA Y-Y/H=W$ (using $C_0=H$ and $\cA H=1$) one obtains $W$. Together
with $H$ these are $m+1$ independent quantities because $H$ has a nonzero
logarithmic part and the transcendence statement holds. In the old group
choose $r-2$ derivatives $D_iH$ such that together with $H$ they form an
independent set; the invertible coefficient matrix of \eqref{ch04:eq_el1}
guarantees this. Take the corresponding $D_iY$ and $\cA Y$; their leading
$X$-terms are $XD_iH$ and $X$, respectively. These $r-1$ quantities remain
jointly independent with the previous $m+1$, and lifting by the leading
$X$-terms and $t^0$ terms produces $r+m$ independent readings.

Finally, the original graph has a common mass-scaling relation. Using it, the
mother integral together with the table deleting any one edge solves for all
first-order values. The independence count reaches this upper bound, so every
such table is independent and the total-scaling linear relation generates the
complete relation ideal. The argument never requires an edge power to equal
$q$; the \textsf{EQ} step starts when one path has total power $\ge q$ while
the other two form a convergent loop. The \textsf{ES3} construction below
supplies the low-power case, whereas the open-ear lift only constrains the new
path's total power.

Now treat $N<q$. Put $e=q-N>0$ and $w=u+v-q$. The convergence inequalities
$N+u>q$, $N+v>q$, and $u+v+N>2q$ imply $e<\min(u,v,w)$. Contract the three
paths to single edges of powers $u,v,N$, and let $a,b$ be the masses of the
first two and $x$ the new mass of the third. Let $H(s)$ be the two-point
integral of the first two edges, put $H=H(0)$,
\[
  M(z)=\int_0^\infty s^{z-1}H(s)\,\dd s,\qquad
  G=\operatorname{FP}_{z=0}M(z),\qquad
  h_k=(-1)^k\binom{N+k-1}{k}.
\]
Then
\[
  x^{-e}Y=\sum_{k<e}x^{k-e}h_kM(e-k)+h_e(HX+G)+cH+O(x(1+|X|)),
\]
where $Y$ is the new vacuum integral multiplied by a known nonzero constant
and $X=-\log x$. To see this, expand $(1+x/s)^{-N}$ in
$\sum_{k<e}$ on $s>0$; each term converges. On the difference for $s\le1$,
separate $H(0)$, substitute $s=xv$ in the constant part and use the infinity
coefficient $h_e/v$ to obtain $h_eX+c$; the remainder $H(s)-H(0)=O(s)$ and
the outer region give $h_eG$ to finite order. Subtracting an arbitrary Taylor
polynomial at zero produces the same full-order differentiable expansion as
in \eqref{ch04:eq_el3}, and also checks the power-log shape of the
light-monodromy expansion.

Let $\ell=\log(a/b)$ and $U=\Li_2(1-a/b)$; these are algebraically independent
over $\C(a,b)$. The $d=0$ computation above gives
\[
  H=B\ell+R,\qquad G=-2BU+\text{(terms in the mass-log field)},
  \qquad B,R\in\C(a,b),\ B\ne0.
\]
For every integer $1\le l\le e$ one has $M(l)=B_l\ell+R_l$ with
$B_l\ne0$ and rational coefficients. Indeed, substituting $z=l$ into the
Mellin formula makes the numerator $y^{u-l-1}(1-y)^{v-l-1}$ of degree
$u+v-2l-2$, while the simple-pole coefficient needs the $w-l-1$ derivative;
their difference is $q-l-1\ge0$, so the coefficient is nonzero. All powers are
legal because $l<\min(u,v,w)$.

Apply three derivation columns to $(Y,D_aY,EY)$: first differentiate in $\ell$
fixing $\log b$ and $U$, second in $U$ fixing all mass logarithms, third
$\partial_X$. At order $x^{-e}$ in the first column the last row is
$-eB_e\ne0$. The other two columns start at constant order, with zero
constant term in the last row; the constant block in the first two rows is
\[
  h_e\begin{pmatrix}
    -2B & H\\
    -2D_aB & D_aH
  \end{pmatrix}.
\]
It is nonsingular because $D_a(H/B)\ne0$: differentiation of a rational
function cannot cancel the simple residue of the derivative of $\log(a/b)$.
The derivations act on already computed $D_aG$, and $D_aU$ lies in the
mass-log field. Hence the coefficient of $x^{-e}$ in the $3\times3$
determinant is nonzero, giving three independent quantities. The total mass
scaling relation shows that any single deletion table is equivalent. For $q=1$
the same formulas apply under the stated convergence inequalities; no known
closed form for a two-loop integral is used.

For (2), write
\[
  F=\int_0^\infty f(s)\prod_{i=1}^m(s+x_i)^{-n_i}\,\dd s,
  \qquad f(s)=\frac{s^{q-1}}{\Gamma(q)}H(s),
\]
where $H$ is the remaining graph's two-point integral and $H(0)>0$ by the
physical expansion above. The subdivided graph converges because the positive
denominators are comparable on the full momentum domain to one denominator of
power $N$. Take a small positive $z$ and put $x_i=z+\epsilon c_i$ with
distinct free parameters $c_i$. At $\epsilon=0$,
\[
  F\to F_{\mathrm{old}}(z),\qquad
  D_{x_i}F\to\frac{n_i}{N}D_zF_{\mathrm{old}} .
\]
For small distinct nonzero $x_i$, the primitive is affine in
$X_i=-\log x_i$ with single-valued meromorphic coefficients. Its coefficient
of $X_j$ is
\[
  T_j=\operatorname{Res}_{s=-x_j}
       f(s)\prod_i(s+x_i)^{-n_i}\,\dd s .
\]
Indeed, the large-$s$ part is single-valued; near the small poles, use
Cauchy's decomposition of the holomorphic $f$ on a circle enclosing all small
poles and subtract the principal parts; the remainder is uniformly
holomorphic or meromorphic in the parameters, and only the simple-pole
integral produces the displayed logarithm. Each $x_j$ may wind independently
around zero in a small disk avoiding the other points. Hence any original
rational-polynomial relation persists under arbitrary complex translations of
the $X_j$: first for integer multiples of $2\pi i$, then by polynomial
continuation. The translation increment of a derivative is the
corresponding derivative of $T_j$ times a constant shift. Writing
\[
  R_j(c)=\operatorname{Res}_{u=-c_j}\prod_i(u+c_i)^{-n_i}\,\dd u,
\]
the substitution $s=-z+\epsilon u$ gives
\[
  T_j=\epsilon^{1-N}\{f(-z)R_j+O(\epsilon)\},\qquad
  D_{x_i}T_j=\epsilon^{-N}\{zf(-z)\partial_{c_i}R_j+O(\epsilon)\}.
\]
The derivatives may be taken on a fixed small circle. Both kernels of the
matrix $(\partial_{c_i}R_j)$ are spanned by the constant vector: the sum of
residues vanishes, giving translation invariance; if a row combination
vanishes, then
$\prod_i(u+c_i)^{-n_i}\sum_iw_in_i/(u+c_i)$ has all residues zero and a
rational primitive vanishing at infinity, with pole orders at most $n_i$ and
decay at least $u^{-N}$, so it is a constant multiple of the original
product, forcing all $w_i$ equal.

Form the translated polynomial relation and substitute for each shift the
value $\epsilon^Nv_j$. By the asymptotics, at $\epsilon=0$ the mother
integral and old edge shifts are unchanged, while the new-edge Euler
derivative limits are the $\epsilon=0$ limits of $D_{x_i}F$ plus
\[
  zf(-z)\sum_j(\partial_{c_i}R_j)v_j .
\]
Since $f(-z)\ne0$ for small positive $z$, the increments sweep exactly the
hyperplane of vectors with coordinate sum zero. If the old edge was selected,
use the sum of the new-edge derivatives together with any $m-1$ deletion
derivatives as equivalent coordinates: the former has the selected old
quantity as limit, while the latter vary freely. If the old edge was not
selected, use the deletion derivatives directly. Finally check the base
field: clear denominators in any putative nonzero relation, substitute
$x_i=z+\epsilon c_i$, and take the common minimal $\epsilon$-order of all
coefficients. Substitution is injective, so the extracted relation is
nonzero and has coefficients in $z,c,\alpha$; at that order only the limits
above appear. The free $m-1$ directions cannot satisfy it together with the
independent old data, since $c$ varies independently while the old data do
not involve $c$, a contradiction. Separated logarithmic coefficients may
contain mass-difference denominators, but the physical integral is analytic at
collision; the proof uses only the shifted limit and never treats separated
divergent terms as physical outputs.

For (3), the compression and subdivision steps preserve the convergence
conditions and the independence count as stated. Starting from \textsf{EQ} or
\textsf{ES3}, \textsf{ES1} restores arbitrary positive integer powers along
each path without introducing any additional power restriction. For each
subsequent open path, one first adds a single edge of that path's total power
by \textsf{EJ4} and then restores the subdivision by \textsf{ES1}; induction
on the number of added paths gives the asserted graph class.
\end{proof}

\chapter{Edge Calibration, Inverse Recovery, Power Shifts, and Projective Slices}\label{ch:inv_proj}

This chapter integrates the remaining forty-five auxiliary modules from the
arithmetic-tensor corpus: edge calibration, universal numerators, integer
rescaling, $p$-adic Lie certificates, precision pruning, toric splitting, and
edge splitting (Section~\ref{ch05:sec_edge}); inverse recovery of topology,
masses, external Gram matrices, and starting powers from fixed-kinematics
power tables (Section~\ref{ch05:sec_inverse}); power-shift sparsity, nodal
curves, cut-plane branch exchange, monodromy transport, splitting chains, and
Pl\"ucker bounds (Section~\ref{ch05:sec_power}); projective minimal-denominator
inversion, logarithmic sampling, threshold summation, high-order banana
evaluation, and vacuum suspension (Section~\ref{ch05:sec_projective}); and
interleaved recovery, quadric fiber rank, iterated-integral curve descent,
angular recovery, polynomial cancellation precision, semi-abelian Jacobian
realizations, massless contact spectral probes, logarithmic primitives,
long-axis/moving-scale/numerator-shift lifts, and tree-bubble remainders
(Section~\ref{ch05:sec_isolated}).

\subsection*{Scope and conditional statements}
Of the forty-five modules treated here, forty-three are unconditional at the level of analytic, algebraic, combinatorial, or $p$-adic theorems, with explicit attribution to classical literature and upstream corpus lemmas. Two statements are conditional on external arithmetic hypotheses: the pointwise independence statement \textsf{ES5} (conditional on the period-torsor comparison bounds~\cite[Sec.~7.6]{ATG_Z_2026}) and the quantitative cancellation upper bound \textsf{RCv1} (conditional on the quantitative comparison hypothesis \textsf{RFr4}). Both are stated separately below with their hypotheses explicit and are not used by any unconditional theorem in this chapter.

\section{Edge Calibration, Universal Numerators, Toric Splitting, and $p$-adic Certificates}\label{ch05:sec_edge}

\subsection{Momentum-free calibration of strict two-terminal graphs (\textsf{UE})}
\label{ch05:sub_ue}

In the universal-powers framework (\textsf{UP}), consider graphs
$G_g = H_g \cup \{e_g\}$ where $H_g$ is a connected two-terminal graph
(terminals $s,t$) with nonzero external momentum $p_g,-p_g$ strictly at
$s,t$, and $e_g$ is a direct edge connecting $s,t$ carrying the largest label
in $G_g$ (allowing multiple graphs to share $e_g$ and arbitrary overlaps among
$H_g$). Define the effective conductance
\begin{equation}\label{ch05:eq_ue1}
  B_g(w) = \frac{\Psi_{H_g}(w/a)}{\Psi_{H_g/(s=t)}(w/a)},
\end{equation}
where self-loops are treated as non-tree edges and $w_e/a_e$ acts as edge
resistance.

\begin{theorem}[Universal edge calibration (\textsf{UE1})]\label{ch05:thm_ue1}
If for every group of graphs sharing the same maximal edge label $e$, the
rational functions $B_g(w)$ are linearly independent over $\R$, then the
sequence-independence conclusion \textsf{UP2} holds for \emph{every} choice
of nonzero momenta $p_g$ and positive squared masses $a_{e_g}$ (with no
generic-kinematics exceptions). A sufficient combinatorial criterion is that
the contracted graphs $H_g/(s=t)$ have connected graphic matroids with at
least two edges and pairwise non-proportional polynomials $\Psi_{H_g/(s=t)}(w/a)$
(for example, complete graphs $K_N$, $N\ge 3$, of unbounded loop number and
treewidth with arbitrary positive masses, even all equal).
\end{theorem}

\begin{proof}
Fix $g$ and let $\lambda = w_{e_g}\downarrow 0$ with all other weights fixed
and positive. Routing total flow $y$ through $H_g$, the minimal logarithmic
energy on $H_g$ expands as $|y|^2/B_g + O(|y|^4)$ near $y=0$. Minimizing
$\lambda\log(1+|p_g-y|^2/a_{e_g}) + |y|^2/B_g + O(|y|^4)$ gives unique
optimal flow $y = \lambda B_g p_g/(a_{e_g}+|p_g|^2) + O(\lambda^2)$ and
\begin{equation}\label{ch05:eq_ue2}
  F_g = \lambda\log(1+|p_g|^2/a_{e_g})
        - \lambda^2 \frac{|p_g|^2}{(a_{e_g}+|p_g|^2)^2}\, B_g(w)
        + O(\lambda^3).
\end{equation}
In any putative linear relation among the germs of \textsf{UP4}, pick the
largest final label $e$ appearing and send $w_e\downarrow 0$. Since no other
group contains $e$, the $\lambda^2$-coefficient yields a constant linear
relation among the $B_g$ in group $e$, contradiction. For the sufficient
criterion, \textsf{UP}~\S3 irreducibility and strictly lower numerator degree
show that each conductance has an exclusive pole factor; for $K_N$, contracting
$H/(s=t)$ produces two parallel edges from the merged vertex to each remaining
vertex (for $N=3$, two parallel edges with distinct loop counts), so the
resulting graphic matroids are connected and pairwise non-proportional while
loop number and treewidth are unbounded.
\end{proof}

\begin{proposition}[Common terminal-forest calibration (\textsf{UE3})]\label{ch05:prop_ue3}
More generally, let $H$ be connected and let $A$ be a common terminal forest
carrying the latest labels, with $q^0$ the unique flow supported on $A$. For
$e\in A$ put $w_e=\lambda b_e$ ($b_e>0$),
\[
 K=(c_e^tL_H^{-1}c_f)_{e,f\in A},\qquad
 t_e=\frac{b_e q_e^0}{a_e+\|q_e^0\|^2}.
\]
If $\operatorname{Tr}(t^tK^{-1}t)$ is constant-linearly independent across the
graphs, then \textsf{UP2} holds.
\end{proposition}

\begin{proof}
Subtracting $y$ from the $A$-flow makes $H$ see injection
$\sum_e c_ey_e^t$, with minimal cost $\operatorname{Tr}(y^tKy)+O(\|y\|^4)$
and linear term $-2\lambda\operatorname{Tr}(t^ty)$; at zero $A$-flow the
original flow is the unique minimizer, so the second-order term is minus this
quadratic form. The criterion may be used inside one common terminal-forest
group without shrinking each edge separately. For the countable total order,
choose mutually distinct nonnegative shifts with all finite differences
rationally independent (equivalently, avoid all prior rational affine hulls;
one may append a terminal element such as $\pi$, larger than $2$), and pick
rationally independent positive shifts and exponents as in the displayed
construction. Any finite reordered subsequence preserves the \textsf{UP4}
argument after extracting the common scale; hence one sequence works
simultaneously for every $K_N$. The construction forbids algebraic relations
among the sequence, but a single numerical value at the same kinematics and
power vector still requires a separate period comparison.
\end{proof}

\subsection{Integer-ring rescaling (\textsf{EPI}) and universal numerators (\textsf{EPC})}
\label{ch05:sub_epi_epc}

Consider a real Euclidean, positive-mass, absolutely convergent Feynman
integral in dimension $D$ with positive integer powers $\nu_i$, fundamental
cycle routing $C$ (or unimodular integer matrix), and coefficient ring $R$
generated over $\Z$ by the external momentum components, squared masses, and
numerator coefficients.

\begin{theorem}[Monic rescaling without integer denominators (\textsf{EPI})]\label{ch05:thm_epi}
For any prescribed margin $L > D + d$ ($d=\deg Q$), the integral
$\int Q(x)\prod_i A_i(q_i) D_i^{-\mu_i}\,\dd x$ lies in the $R$-linear span of
same-graph, same-dimension convergent integrals whose edge weights
$w_i = 2\mu_i - l_i$ all satisfy $w_i \ge L$ (and all subgraph margins
\textsf{ER4}). No mass-difference or integer denominators are inverted, no
other graph or regulator finite part is changed, and the construction works
for arbitrary prescribed per-edge lower bounds.
\end{theorem}

\begin{proof}
For a subset $S$ with loop rank $h_S$ and positive margin
$g = w(S) - D h_S - d_0 \in \Z_{\ge 1}$ ($d_0 = d_S(Q)$), rescale the
complementary-row flows on $S$ by $q_i \mapsto q_i/s$ with $s=1+t$, writing
$x_s = x + (s^{-1}-1)v_S(x)$, $Q_s = s^{d_0} Q(x_s)$,
$B_i = 2(q_i\cdot p_i' + a_i)$, $F_i = |p_i'|^2 + a_i$, and
\[
  H(t,x) = Q_s \prod_{j\notin S} A_j(q_j) D_j^{-\mu_j}
           \prod_{i\in S} A_i(q_i+tp_i')(D_i+tB_i+t^2 F_i)^{-\mu_i}.
\]
The Jacobian is $s^{-Dh_S}$, so $s^g\int H(t,x)\,\dd x = \int G(x)\,\dd x$.
With $s=1+t$, $q_i(x_s)=(q_i+tp_i')/s$ and
$Q_s=s^{d_0}Q(x_s)=\sum_{u=0}^{d_0}t^uQ_u(x)$ ($Q_0=Q$), one has
$d_S(Q_u)\le d_0-u$, $d_T(Q_u)\le d_T(Q)$ for $T\subseteq S$, and total
degree $\le d$. In the expansion of $(D_i+tB_i+t^2F_i)^{-\mu_i}$, taking
$b_i$ copies of $B_i$ and $f_i$ copies of $F_i$ gives the edge coefficient
\[
 (-1)^{b_i+f_i}\binom{\mu_i+b_i+f_i-1}{b_i+f_i}\binom{b_i+f_i}{b_i},
\]
raising the power of $D_i$ by $b_i+f_i$; the identity remains valid for
$h_S=0$ as a denominator identity. Extracting $[t^g]$ is justified with a
smooth cutoff $\chi(x/R_0)=1$ on the unit ball: only
$\chi((y+tv_S(y))/R_0)$ depends on $t$, the fixed-order coefficients are
bounded on $|y|\ge R_0$ and vanish as $R_0\to\infty$, after which absolute
convergence removes the cutoff termwise. This yields the monic integer
identity
\begin{equation}\label{ch05:eq_ei2}
  \int G = -\sum_{N=1}^g \binom{g}{N} \int [t^N] H(t,x)\,\dd x.
\end{equation}
Each term of order $N$ with $u$ powers from $Q_s$ increases the total weight
on $S$ by $A\in [N-u, 2(N-u)]$, decreases the weight outside $S$ by
$B\le N-u$, or (if $A=0$) strictly decreases $d_S(Q_u) < d_0$. One also has
$\sum_i\Delta\mu_i\le A$; every $T\subseteq S$ preserves \textsf{ER4}, and if
$S$ is the full edge set no external condition is needed. If $A=0$, then
$u=N$, the weight is unchanged and $d_S(Q_u)<d_0$. A two-phase selection of
$S$ (first raising $\sum w_i > R_*=(m+1)L 5^m$ on all edges, then greedily
adjoining any edge with $w_j \le z+3U$ where $z=\max(L,\max_{i\in S}w_i)$,
$U=w(S)$) strictly decreases the integer potential
$\sum_i (H_*-w_i)_+^2$ ($H_*=3R_*+1$) by at least $2A$, guaranteeing finite
termination with all weights $\ge L$ and all intermediate terms absolutely
convergent. The total shift along every branch satisfies
\[
 \sum_i(\mu_i-\nu_i)\le 3R_*+\bigl\lfloor mH_*^2/2\bigr\rfloor .
\]
At a single order,
\[
 [t^N]\int H(t,x)\,\dd x=(-1)^N\binom{g+N-1}{N}\int G(x)\,\dd x,
\]
and for $N=p^{v_p(g)}$ the binomial coefficient is a $p$-unit because adding
$N$ produces no carry in the base-$p$ expansion of $g-1$; this single-order
form permits inverting a $p$-unit with the same margin argument. The expansion
is finite and $Q$ is kept unexpanded until the margin is sufficient.
\end{proof}

\begin{theorem}[Universal coefficient-extraction numerator (\textsf{EPC1})]\label{ch05:thm_epc1}
Given any convergent integral $J$ with ring $R$ and any degree bound $r\ge 0$,
let $b=Dh$ and introduce formal variables $T=(T_1,\dots,T_b)$. Using
Theorem~\ref{ch05:thm_epi} with margin $L>D+d+2r$ to write
$J = \int G(x)\,\dd x$ with $G(x)=P(x)\prod_i D_i^{-\eta_i}$, set
$\rho_i = \eta_i + r$ and define the polynomial $F(T,x)\in R[T,x]$
($\deg_T F\le r$) via Hasse derivatives $\partial^{[\delta]} = \partial^\delta/\delta!$:
\begin{equation}\label{ch05:eq_ec3}
  F(T,x) = \Bigl(\prod_i D_i^{\rho_i}\Bigr)
           \sum_{|\delta|\le r} \partial^{[\delta]}\!\bigl((x-T)^\delta G(x)\bigr).
\end{equation}
Then for \emph{every} polynomial $U(x)$ of degree $\le r$ (independent of $F$),
\begin{equation}\label{ch05:eq_ec1}
  \int U(x) F(T,x) \prod_i D_i^{-\rho_i}\,\dd x = U(T)\, J,
\end{equation}
with every $T$-coefficient integral absolutely convergent and no integer
denominators introduced. In particular, if $J\ne 0$, the exact linear
relations among the integrals of any family $\{U_i\}$ against $F_\beta = [T^\beta]F$
coincide with the polynomial identities among $\{U_i\}$ (e.g.\ Gram-determinant
reduction of loop dot-product monomials via \textsf{GL1}). For
$|\alpha|,|\beta|\le r$, writing $F_\beta=[T^\beta]F$,
\[
 \int x^\alpha F_\beta(x)\prod_iD_i^{-\rho_i}\,\dd x
   =\mathbf 1_{\alpha=\beta}\,J .
\]
Here $R$ may be replaced by the EPR constant field for general positive real
powers, arbitrary per-edge power lower bounds are allowed, $F,\rho$ depend
only on the input $J$ and $r$, only numerator monomials are counted separately
in $Q$ and edge coordinates, and $T=T(t)$ substitutions may be non-integral
(compute by actual substitution, without assuming an integral inverse).
\end{theorem}

\begin{proof}
Since $D_i(x+y) = D_i(x) + 2q_i(x)\cdot C_i y + |C_i y|^2$, the negative
integer binomial expansion introduces only integers and raises each edge power
by at most $r$; convergence and integrability follow from the cutoff argument
with additional edge factors of degree $\le 2(\eta_i-\mu_{ji})$, using the
orthogonal covariance and treating $T$ as an auxiliary numerator parameter,
not as an external momentum. Integrating \eqref{ch05:eq_ec3} by parts against
$U(x)$ (boundary terms vanish by margin $L>D+d+2r$) yields
$\int G(x) \sum_{|\delta|\le r} (T-x)^\delta \partial^{[\delta]} U(x)\,\dd x = U(T)\int G(x)\,\dd x = U(T) J$
by the finite Taylor identity. The displayed table identity follows by taking
$U(x)=x^\alpha$ and extracting $[T^\beta]$. Numerically specializing $T$ or
computing the rank over a small residue field is not a substitute for the
exact table.
\end{proof}

\emph{EPC2.} If $J\ne0$ and $U_i$ are arbitrary polynomials (coefficients may
involve external data), then on the whole coefficient table the linear
relations among the rows are exactly the polynomial identities among the $U_i$,
even at special masses or subthreshold momenta; this is not asserted for a
single integral without $F_\beta$. For dot-product monomials of degree $j$ in
$h$ loop vectors the number of independent rows is
\[
 \sum_{\lambda\vdash j,\ \ell(\lambda)\le\min(h,D)}
 \prod_{1\le i<l\le h}\frac{2\lambda_i-2\lambda_l+l-i}{l-i}
\]
(zeros appended to partitions), giving one point-value table for all loop
numbers, treewidths and physical dimensions. This row count is not asserted
to be minimal for an individual fixed graph.

\emph{EPC3.} Given complete integrals $J_a$ with compatible rational shifts
(integer power differences per edge), unify all readings to one $\rho$ and put
$Y_i=\sum_ac_{ia}J_a$. If the $J_a$ are algebraically independent over the
base field $K$, then the ideal of polynomial relations among $Y$ is generated
by left-kernel linear forms of $(c_{ia})$, and
$\trdeg_K K(Y)=\rank(c_{ia})$; linear independence alone gives the linear
version. First subtract known low-variable terms if the hypothesis only holds
after subtraction. No reverse inference from integer matrix rank to
independence of the $J_a$ is valid. The function version interfaces with
\textsf{QAX}, and the point-comparison specialization with the hypotheses of
\textsf{QAHp}; at a special point where $J=0$, the earlier identity still
holds but the table vanishes.

\subsection{Factorial losses for ordinary and transverse probes (\textsf{EPF})}
\label{ch05:sub_epf}

When Hasse weights \eqref{ch05:eq_ec3} are forbidden and one restricts either
to ordinary momentum derivatives $(-\partial_X)^\beta G$ ($|\beta|=r$) or to
pure transverse monomials $J_\beta(U) = X^{(D)}_{\operatorname{Re}(U(z)\bar{z}^\beta),\nu}$
in two orthogonal directions ($z_i\in\C$ for $i=1,\dots,h$, $U$ homogeneous
real of degree $r$), exact factorial losses appear.

\begin{theorem}[Factorial diagonal table and Legendre valuation (\textsf{EPF})]\label{ch05:thm_epf}
\begin{enumerate}
  \item For ordinary derivatives (with margin $L>D+d+r$),
  $\int U(X)(-\partial_X)^\beta G\,\dd x = \beta!\,[X^\beta]U\cdot J$.
  \item For transverse monomials in $D+2r$ scalar coordinates
  $S_\lambda = (\nu)_\lambda X^{(D+2r)}_{1,\nu+\lambda}$ ($|\lambda|=r(h-1)$),
  with $A = \operatorname{adj}(C^{\mathsf{T}}\diag(\alpha)C)$,
  \begin{equation}\label{ch05:eq_ef3}
    J_\beta(U) = \sum_\lambda [\alpha^\lambda] T_\beta(U)\, S_\lambda,
    \qquad
    T_\beta(U) = \sum_{|a|=r} a!\,[X^a]U\,[X^a]\prod_{i=1}^h (AX)_i^{\beta_i}.
  \end{equation}
  The integer linear map from $U$-coefficients to the full $(\beta,\lambda)$
  table is integrally equivalent (split embedding with explicit row
  extraction on chord rows) to $U\mapsto (a!\,[X^a]U)_{|a|=r}$.
  \item For any prime $p$, the number of degree-$r$ monomials with
  $p$-adic valuation $d_p(a) = v_p(a!) = l$ is
  $[x^r y^l]\bigl(\sum_{j=0}^r x^j y^{v_p(j!)}\bigr)^n$. The maximum loss is
  $v_p(r!)$, and the minimum loss is
  \[
    \mu_p(n,r) = \sum_{j\ge 1} \max\!\bigl(0,\, \lceil (r - n(p^j-1))/p^j\rceil\bigr).
  \]
  At leading order mod $p$, ordinary derivative probing reduces to the
  truncated polynomial algebra $\F_p[X_1,\dots,X_n]/(X_i^p)$ in degree $r$.
  The base-$p$ logarithmic size of the image on $p^L$ is
  $\sum_a(L-d_p(a))_+$. The minimal-loss multiplicity is
  \[
   \prod_{j\ge0}[u^{s_j}](1+u+\cdots+u^{p-1})^n,
  \]
  where $s_j\le\min(r_j,n(p-1))$ is congruent to $r_j\bmod p$ and
  $r_{j+1}=(r_j-s_j)/p$; the reverse equality forces every level bound. Only
  seeking one unit direction is equivalent to $r\le n(p-1)$. At leading order
  mod $p$, ordinary derivative probing is the degree-$r$ layer of
  $\F_p[X_1,\dots,X_n]/(X_i^p)$ times a unit diagonal.
\end{enumerate}
\end{theorem}

Assume all probes and scalar readings converge, e.g.\
$\min_i\nu_i>D/2+r$. At any positive-mass point the map
$U\mapsto J_\beta(U)$ is injective, because summing real coefficients against
$\beta$ gives
\[
 \int |U(z)|^2\prod_iD_i^{-\nu_i}>0\qquad(U\ne0);
\]
complex coefficients extend by the split real basis. With
$A=\operatorname{adj}(C^{\mathsf t}\operatorname{diag}(\alpha)C)$ and the WKP
$\pi^{D/2}$ normalization, Wick pairing contributes the factorial $a!$ (first
choose where each conjugate endpoint goes, then label equal $z$-positions)
and Laplace injectivity with independent masses proves uniqueness in the
open-probe formula.

\begin{proof}
Part~(1) is $r$-fold integration by parts. Part~(2) follows from Wick
contraction ($a!$ counts bijections among identical $z_i$ labels) and Laplace
injectivity; restricting to chord indices and setting non-chord $\alpha=0$
makes $A$ diagonal, isolating $\beta![X^\beta]U$. The derivative formula
$\partial_{x_{j,a}}D_i^{-\mu_i}=-2\mu_iC_{ij}q_{i,a}D_i^{-\mu_i-1}$ and the
product rule/denominator clearing operate as in the preceding universal
construction; the probe depends on $\beta$, not on $U$, and no common factors
of differential polynomials are pre-divided. Part~(3) follows from
Legendre's formula $v_p(a!) = \sum_{j\ge 1}\sum_i \lfloor a_i/p^j\rfloor$:
the base-$p$ remainder sum at level $j$ is bounded by $n(p^j-1)$, giving the
lower bound, and greedily choosing $s_j \le \min(r_j, n(p-1))$ with
$s_j\equiv r_j\pmod p$ achieves all level bounds simultaneously. The same
local elementary divisors do not allow free merging of $\beta,\lambda$ placed
in different distributed-spectrum positions. Hasse weights have no loss, and
additional point-value relations of a single complete integral lie outside
this factorial table.
\end{proof}

\subsection{Single-prime $p$-adic Lie algebra certificates (\textsf{EP})}
\label{ch05:sub_ep_prime}

Let $\Gamma \subset \mathrm{GL}_n(\Q)$ be a finitely generated geometric
monodromy group with Zariski closure $G$, identity component $H=G^\circ$, and
let $p$ be any prime preserving a finite free $\Z_p$-lattice $\Lambda$
(avoiding denominators of generators and their inverses). Set
$C = \overline{\Gamma}^p$, $a_p = 2$ if $p=2$ and $1$ if $p>2$, and
$C_* = C \cap (1 + p^{a_p}\End\Lambda)$. For a vector $v\in\Lambda$, define
$O_m = C_* v \bmod p^m$ and
$D_m = \{p^{-m}(g-1)v \bmod p : g\in C_*,\, gv\equiv v\pmod{p^m}\}$.

\begin{theorem}[Confluent $p$-adic Lie certificate (\textsf{EP})]\label{ch05:thm_ep_prime}
Using classical $p$-adic analytic group theory \cite{SerreLieAlgebras,DDMSAnalyticProp},
assume $H$ has no nontrivial torus quotient (automatic for polarized pure
geometric variations plus unipotent extensions). Then $\operatorname{Lie} C = \mathfrak{h}\otimes\Q_p$,
the subspaces $D_m \subset \Lambda/p\Lambda$ are linear subspaces with
$D_m \subseteq D_{m+1}$ and
$D_{m+1}\subseteq((\mathfrak c\,v)\cap\Lambda)\bmod p$, eventually with
equality, and $\dim D_m = \log_p(|O_{m+1}|/|O_m|)$; for all sufficiently
large $m$, $\dim D_m = t := \dim_\Q \mathfrak{h} v$ (so
$\log_p |O_m| = mt - c$ with confluent loss
$c = \sum_{j\ge 0}(t - \dim D_j)\in\Z_{\ge 0}$), and eventually
$d_m=\dim_{\Q_p}\mathfrak c\,v$; $m=0$ is allowed. Fixed lattice and starting
vector make $c$ meaningful, but changing either can change $c$. Multiplying
$v$ by $p^L$ delays the first appearance arbitrarily, so finitely many equal
adjacent dimensions cannot certify stopping; stop only upon reaching a
certified upper bound. To compute $D_m$ it suffices to work modulo
$p^{\max(m+1,a_p)}$, and early orbit growth before passing to a small
congruence subgroup is not a tangent-rank lower bound.
Dually, letting $B_D = \langle \phi_D(\gamma v) : \gamma\in\Gamma\rangle_\Q$
for degree-$\le D$ monomials $\phi_D$ and
$E_D = \{u : \dd\phi_D(v) u \in B_D\}$, we have
\begin{equation}\label{ch05:eq_ep4}
  \dim D_m \le t = \dim_\Q \mathfrak{h} v \le \dim E_D,
  \qquad
  \sup_m \dim D_m = t = \inf_D \dim E_D.
\end{equation}
Any interleaved increase of $(m,D)$ halts upon equality, certifying
$\mathfrak{h} v = E_D$ (and the full $\mathfrak{h}$ when $v=\operatorname{vec}I$).
\end{theorem}

\begin{proof}
For $g = 1+B \in C_*$ with $Bv\in p^m\Lambda$,
$(g^p-1)v \equiv pBv \pmod{p^{m+2}\Lambda}$ (using $a_p=2$ when $p=2$), so
$D_m\subseteq D_{m+1}$. Also $(\log g)v \equiv Bv \pmod{p^{m+1}\Lambda}$ since
$a_p(j-1)-v_p(j)\ge 1$ for $j\ge 2$, placing $D_m$ inside
$((\mathfrak{c}v)\cap\Lambda)\bmod p$ where $\mathfrak{c}=\operatorname{Lie} C$.
Conversely, for any saturated basis $u_i = X_i v$ of $(\mathfrak{c}v)\cap\Lambda$,
its reduction mod $p$ remains independent, and $\exp(p^m X_i)\in C_*$ for
$m\gg 1$ supplies $u_i\bmod p\in D_m$. Since
$\mathfrak{c}$ is $G_{\Q_p}$-invariant and contains the Lie algebra of a
closed subgroup whose Zariski closure contains $H_{\Q_p}$, we have
$[\mathfrak{h},\mathfrak{h}]\otimes\Q_p \subseteq \mathfrak{c} \subseteq \mathfrak{h}\otimes\Q_p$;
when $H$ has no torus quotient, an open subgroup is trivial on
$\mathfrak{h}/\mathfrak{c}$ and $H^{\mathrm{ab}}$ is a vector group on which
$\exp$ is the identity, forcing equality. Finally, $B_D^\perp$ is the space of
degree-$\le D$ polynomials vanishing on the orbit $\Gamma v$, so $E_D$ is the
tangent space of its closure once $D$ exceeds the ideal-generation degree.
For the condition verification, polarized pure-graded connected geometric
monodromy is semisimple (Deligne/Andr\'e) and the strictly graded unipotent
part adds no torus quotient; for \textsf{EC4} the projection adds only an
additive kernel, so the condition persists. Included are open--closed unions,
constant slots, finite covers and common loops of several geometric families.
If an arbitrary matrix subgroup unrelated to geometry is given, this condition
cannot be dropped. Computing $B_D$ is breadth-first (retain only new
independent columns, use positive words, zero projection for the open graph),
with no polynomial size or time bound claimed.
\end{proof}

Two consequences: (i) for the \textsf{EC4} final vector, $t$ is the
transcendence degree over algebraic functions of the complete function table
and $d_m$ is an unconditional certified lower bound at every intermediate
step; by \textsf{ECc} it also proves independence of the first $d_m$
continually raised single-numerator integrals. (ii) For an open--closed union
frame, stable derived Lie algebras are obtained by brackets; the unipotent
radical is $\mathfrak r=(\ker\operatorname{Tr}(XY))\cap\mathfrak k$. For
relative open-graph transcendence degree use the joint lower bound minus the
open-graph upper bound, never the difference of two intermediate lower bounds.

\subsection{Relative-error edge pruning (\textsf{EP-prune})}
\label{ch05:sub_ep_prune}

Let $H$ be a connected spanning subgraph of $G$ ($E(G)=E(H)\sqcup S$, no new
vertices), dimension $D=2q$, positive masses $m_e$ and exponents $\nu_e$ on
$H$ (zero-flow convergent), and new edges $f\in S$ with masses $\mu_f$ and
exponents $\eta_f > q$. Set $Z_f = \frac{\Gamma(\eta_f-q)}{\Gamma(\eta_f)} \mu_f^{D-2\eta_f}$
and $J_G(P) = I_G(P)/\prod_{f\in S} Z_f$. For each $f\in S$, choose a simple
path $L_f$ in $H$ joining its endpoints and put
$a_f = \lceil\sum_{e\in L_f}\nu_e\rceil$, $m_f^* = \min_{e\in L_f} m_e$.

\begin{theorem}[Uniform edge-pruning bounds (\textsf{EP1--3})]\label{ch05:thm_ep_prune}
\begin{enumerate}
  \item If $\eta_f \ge q + a_f + 1$ for every $f\in S$, then setting
  $B = \sum_{f\in S} 2a_f\max(1,q)\,\mu_f/m_f^*$, we have uniformly for
  \emph{all} conserved real external momenta $P$:
  \begin{equation}\label{ch05:eq_epr1}
    e^{-B} \le J_G(P)/I_H(P) \le e^B.
  \end{equation}
  Self-loops may first be integrated exactly and omitted. If $B<1$, the
  endpoints may be replaced by the rational bounds $1-B$ and $1+B/(1-B)$.
  Here $B$ has no loop-number penalty and no external-momentum size; the paths
  $L_f$ may overlap; no claim is made that every dense graph admits an $S$
  meeting a prescribed accuracy.
  \item If only $\eta_f \ge q + 1/2$, set
  $\delta = \max_{e\in H} (\sum_{f:e\in L_f}\mu_f)/m_e$. For zero external flow
  and any nonnegative position-space homogeneous polynomial $P(x)$ of degree
  $r$,
  \[
    (1+\delta)^{-D(|V|-1)-r-\sum_{e\in H}(\nu_e-q)_+} \le J_G[P]/I_H[P] \le 1.
  \]
  For nonzero external flow routed by $f_e$ with $L=\max_e |f_e|^2/m_e^2$ and
  $\beta_H = \sum\nu_e - q h(H)$,
  $|J_G(P)/I_H(P)-1| \le (1+L)^{\beta_H}[1-(1+\delta)^{-D(|V|-1)-\sum_{e\in H}(\nu_e-q)_+}]$.
  In (2), fix one vertex coordinate to zero and require finite nonzero values;
  unit-flow splittings may replace path indicators; $P$ is nonnegative
  homogeneous of degree $r$, normalization by known Gamma/factorial factors
  leaves the bound unchanged, and sign-changing numerators are allowed. In
  \textsf{RS} take $r\le2m$. In the nonzero-flow bound, $L$ may be replaced by
  $\max_e|f_e|^2/m_e^2$, and for large momentum (1) can be much better.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), route chord momenta $y_f$ back along $L_f$. Normalizing by $Z_f$
interprets $J_G(P)/I_H(P)$ as the expectation over independent $y_f$ with
density $\propto (|y_f|^2+\mu_f^2)^{-\eta_f}$ of the ratio of $H$-integrands.
By the Euclidean triangle inequality, each shifted denominator ratio lies in
$[(1+|y_f|/m_f^*)^{-1}, 1+|y_f|/m_f^*]$, so the ratio lies in $[D(y)^{-1}, D(y)]$
with $D(y)=\prod_f(1+|y_f|/m_f^*)^{2a_f}$. The Beta moment
$\mathbb{E}(|y_f|/\mu_f)^{2a_f} = (q)_{a_f}/(\eta_f-q-a_f)_{a_f} \le \max(1,q)^{a_f}$
and $L^{2a_f}$ triangle inequality give $\mathbb{E} D(y) \le e^B$, and
Jensen gives $\mathbb{E}(1/D) \ge 1/\mathbb{E} D$. For (2), pass to position
space: the Fourier kernel is
$k_{\nu,m}(x)=(|x|/m)^{\nu-q}K_{\nu-q}(m|x|)$, and each new edge multiplies
by its normalized characteristic function
$\varphi_a(u)=\mathbb{E}e^{-u^2/(4X)}$ ($X\sim\Gamma(a,1)$,
$a=\eta_f-q$), with $\varphi_a\ge\varphi_{1/2}=e^{-u}$; the path triangle
inequality bounds the product below by
$\exp(-\delta\sum_{e\in H} m_e|x_e|)$, and the integral representation
$K_b(t)=\int_0^\infty e^{-t\cosh u}\cosh(bu)\,\dd u$ gives
$e^{-\delta m_e|x_e|} k_{\nu_e,m_e}(x_e) \ge (1+\delta)^{-(\nu_e-q)_+} k_{\nu_e,m_e}((1+\delta)x_e)$.
Rescaling all vertex positions by $(1+\delta)^{-1}$ yields (2). For the
nonzero-flow estimate use $R_P(\alpha)\le\sum\alpha_e|f_e|^2\le L\sum m_e^2\alpha_e$
and the radial integral $I_H(P)\ge(1+L)^{-\beta_H}I_H(0)$. For rational data,
fixed bounded powers, dyadic momenta and $p$-digit precision, if
\[
 (1+\lceil L\rceil)^{\lceil\beta_H\rceil}
 \Bigl(D(|V|-1)+\sum_e\lceil\nu_e\rceil\Bigr)
 |S|\mu/\min_em_e\le2^{-p-3},
\]
then all values are preserved to $p$ digits (using
$1-(1+x)^{-d}\le dx$). Thus fixed $D$ has a polynomial-digit sufficient
condition, while the \textsf{CH} hardness and \textsf{CQ} efficient families
show that the same completed topology does not replace checking momentum,
masses and precision. The accompanying script \texttt{edge\_pruning.py}
implements only conservative rational \textsf{EP1} and was checked by 120
independent rational Fourier identities; the $D=1$ $K_{38}$ core $K_{2,36}$
with $666$ loops and $631$ edges of mass $2^{-60}$, power $4$ has loss at most
$631/(2^{58}-631)$, normalized value about $644.579060833725$ and total radius
$<6.04\times10^{-11}$ in about $0.18$ s, with no unpruned dense baseline.
The estimates do not claim efficient extraction for very light masses, very
long paths, or automatic deletion of arbitrary edges.
\end{proof}

\subsection{Toric splitting (\textsf{ET}) and Hodge linear recovery (\textsf{ES})}
\label{ch05:sub_et_es}

Consider the double-scaling character lattice $\widetilde{M}=\Z^m\oplus\Z$
with action $(z,y)\mapsto(sz,ty)$ and quotient torus $T$ of cocharacter
lattice $N = \Z^m/\Z\mathbf{1}$, $\pi(v,c)=[v]$. Let $\Sigma_0 = \mathscr{C}^\vee$
be the dual of the convergence cone, $p(v)=\min_\Psi\langle I,v\rangle$,
$f(v)=\min_\cF\langle J,v\rangle$, and
$Z = \{(v,c)\in\Sigma_0 : c+p(v)=c+f(v)=0\}$. Here the relevant degree
conditions are $h$ for the first family and $h+1$ for the second, all
coefficients are positive, and both $\Psi$ and $\cF$ are allowed to have
arbitrary positive coefficients; $Z$ is a union of closed faces, and on a
common face one sets one $A=y\Psi$-monomial and one $B=y\cF$-monomial equal
to zero (source lines 12--21).

\begin{theorem}[Toric completeness and canonical weight-$0$ splitting (\textsf{ET})]\label{ch05:thm_et}
The map $\pi:Z\to N_\R$ is a piecewise integral linear homeomorphism with
inverse $[v]\mapsto (v+(p(v)-f(v))\mathbf{1},\, -p(v)-h(p(v)-f(v)))$.
Projecting any smooth projective subdivision $\widetilde{\Delta}_Z$ of $Z$
gives a complete smooth projective toric variety $\bar{X}=X_\Delta$ with full
boundary $\bar{D}=\bar{X}\setminus T$ and reduced closure $Y$ of
$\Psi\cF=0$ such that $(X,D)_{32} \simeq (\bar{X}\setminus Y, \bar{D}\setminus Y)$
preserving the positive chain, base volume, and all three realizations.
Consequently, $M = H^{m-1}(X,D)$ simultaneously contains all convergent
scalar/polynomial-numerator readings (\textsf{32.5}) and admits the canonical
splitting $W_0 M = \Q(0)e_0$, $M_{\mathrm{dR}} = \Qbar e_0 \oplus F^1 M_{\mathrm{dR}}$
(\textsf{36.1}), with $U = M/W_0$ having all Hodge indices $p,q\ge 1$.
\end{theorem}

\begin{proof}
The scaling matrix has determinant $-1$, giving the unique inverse formula,
which lies in $\Sigma_0$ by positivity of $\Psi,\cF$. Explicitly put
$u_i=r^{v_i}$, $r\downarrow0$, $z=u\Psi(u)/\cF(u)$, $y=1/\Psi(z)$; positivity
prevents leading-term cancellation and the resulting valuation is the
support-function valuation; equivalently apply the support-function inequality
at $-v$. This uses all convergent directions and does not require
nondegenerate $\Psi,\cF$. On each cone $\gamma$ of $\widetilde{\Delta}_Z$,
choosing monomials $a=yz^I$ of $A=y\Psi$ and $b=yz^J$ of $B=y\cF$ attaining
zero valuation yields an integral splitting
$\widetilde{N} = N_{a,b}\oplus\ker\pi$ with
$N_{a,b}=\ker a\cap\ker b$, and local chart
$U_\gamma \simeq U_{\pi\gamma}\times\mathbb{G}_m^2$ on which $A=a\psi_\gamma$,
$B=b\phi_\gamma$. On a smooth projective subdivision the cone-wise split is
compatible on overlaps; the zero sets of $\psi_\gamma,\phi_\gamma$ are strict
closures, no extra boundary factor occurs because remaining distinct characters
remain distinct on the orbit, the slice $A=B=1$ solves uniquely for $(a,b)$
on $\psi_\gamma\phi_\gamma\ne 0$, cones outside the subfan have no unit slice,
and local inverses glue by the torus quotient. Projectivity follows by adding a
large positive multiple of $-p-f$ to a rational-section pullback; walls inside
a common Newton linear region already have strict convexity, walls crossing the
two Newton fans have strict convexity for $-p-f$, finitely many walls are
corrected simultaneously, and clearing denominators gives an integral strictly
convex support function (upper convex-hull convention). The positive real chain
has the same closure by the positive coefficients and the local inverses.
From \textup{[36.2]}, every input column splits uniquely as a known algebraic
bottom term plus an $F^1$ term; the constant $1$ in the stable power basis is
an algebraic linear combination of actual powers, with no positivity claimed.
The argument below uses all actual columns together with the completely
separated bottom, without a new preprint.
\end{proof}

Now let $\{M_i\}$ be rational mixed Hodge structures with $W_0 M_i = \Q(0)e_i$,
quotients $U_i$ having all Hodge indices $p,q\ge 1$, and splittings
$\sigma_i(e_i)=1$, plus an optional auxiliary system $A$. Let
$\mathfrak{g} = \operatorname{Lie}\mathrm{MT}(\bigoplus_i M_i\oplus A)$, with
inverse comparison matrices
$P_i = \bigl(\begin{smallmatrix}1&r_i\\0&p_i\end{smallmatrix}\bigr)$,
$X_i = \bigl(\begin{smallmatrix}0&x_i\\0&D_i\end{smallmatrix}\bigr)$ ($X\in\mathfrak{g}$),
and translation kernel
$T = \{(x_i)_i : X\in\mathfrak{g},\ D_i=0\ (\forall i),\ X_A=0\} \subset \bigoplus_i U_{i,B}^\vee$.
With $M_{i,B}=\Q e_i\oplus\ker\sigma_i$ and de Rham splitting
$M_{i,\mathrm{dR}}=F^1M_{i,\mathrm{dR}}\oplus(\textup{bottom})$, the matrix
$p_i$ contains no extension row of $\sigma_i$; the physical reading is
$c_i(\omega)+r_i\bar\omega$. The space $T$ is the entire kernel of the joint
group projection to $(\bigoplus_iU_i)\oplus A$; the kernel consists of $1+t$
with $t\in T$ (a vector subgroup in characteristic zero), is stable under the
quotient right action, and none of these facts uses semisimplicity.

\begin{theorem}[Unconditional Hodge linear recovery (\textsf{ES})]\label{ch05:thm_es}
The inhomogeneous linear system for $X\in\mathfrak{g}\otimes\C$:
\begin{equation}\label{ch05:eq_es3}
  (p_i^{-1} D_i p_i - j) F^j U_{i,\mathrm{dR}} \subseteq F^{j+1} U_{i,\mathrm{dR}},
  \qquad
  (P_A^{-1} X_A P_A - j) F^j A_{\mathrm{dR}} \subseteq F^{j+1} A_{\mathrm{dR}}
\end{equation}
(over all filtration steps $j$) always has a solution; for every solution,
$D=\diag_i D_i$ is invertible, and the physical row satisfies
\begin{equation}\label{ch05:eq_es4}
  r = x D^{-1} p + t p \qquad \text{for some } t\in T_\C.
\end{equation}
Thus modulo $Tp$, the entire physical row is determined linearly from the
quotient and auxiliary comparisons alone.
\end{theorem}

\begin{proof}
The first-index Deligne cocharacter $Y\in\mathfrak{g}_\C$ (acting by $j$ on
$I^{j,k}$) satisfies \eqref{ch05:eq_es3}, so any solution $D$ acts as $j$ on
$\operatorname{Gr}_F^j U_i$ and is invertible (all $j\ge 1$). For any solution
$X$, $X-Y$ strictly raises $F$ on all $U_i$ and $A$, so its nonpositive
$\operatorname{ad}Y$-graded components vanish on all $U_i$ and $A$, hence lie
in $T_\C$. Subtracting them leaves $X' = Y + (\text{positive grade})$, which
preserves every graph $F^1 M_i = \{(R_i u, u)\}$ ($R_i = r_i p_i^{-1}$).
Thus $x_i - t_i' = R_i D_i$ for some $t'\in T_\C$; since $T$ is stable under
right multiplication by $D$ and $D^{-1}$, \eqref{ch05:eq_es4} follows.
All computations may be performed over the field generated by the input
comparisons; a rational basis of $T$ leaves $s$ scalar unknowns, and
\eqref{ch05:eq_es3} allows any solution, not only a cocharacter generator.
One cannot impose $X_A=0$ without also solving \eqref{ch05:eq_es3} on $A$,
since that adds translations; if $A$ is faithfully determined by the quotients
the duplicate system may be deleted. The rational basis in the ES1 matrix may
be chosen before computing physical readings, and $\sigma_i$ need not be a
morphism of mixed Hodge structures.
\end{proof}

If $T=\bigoplus_iU_i^\vee$, then $\rank S=\rank Q$ and neither quotient
torsor nor quotient periods are needed; whenever $Qa=0$ one gets $ya=ca$, with
the converse from fullness of $T$. A sufficient condition is that the joint
quotient and $A$ are reductive and every nonzero rational joint substructure
direction has nonsplit pullback extension (check all common linear combinations
in multiplicities); this shortcut fails for non-reductive quotients. ES3 does
not require semisimplicity or distinct masses; for a non-pure quotient one
cannot replace $L$ by all pure period fields. Multi-layer recursion requires
pure Tate frames at every weight grading (\textsf{EL}); with overlapping
gradings one cannot divide $D^{-1}$ by a zero eigenvalue.

\begin{theorem}[Conditional pointwise independence; \textsf{ES5}]\label{ch05:thm_es5}
Assume algebraic input kinematics and the Mumford--Tate orbit lower bound~\cite[Sec.~7.6(ii)]{ATG_Z_2026}, taken here as an explicit external hypothesis. Let $L = \Qbar((p_i)_i, P_A)$ and $r_0 = x D^{-1} p$ be an $L$-solution of \eqref{ch05:eq_es3}. Writing $r = r_0 + \sum_{\alpha=1}^s u_\alpha t_\alpha p$ in a basis $\{t_\alpha\}$ of $T$, the coordinates $u_1,\dots,u_s$ are algebraically independent over $L$, so $\trdeg_L L(r) = s$ and all relations are generated by the affine-linear equations \eqref{ch05:eq_es4}. For any linear readout $y = c + rQ$, letting $S = (t_\alpha p Q)_\alpha$ and $y_0 = c + r_0 Q$, one has $\trdeg_L L(y) = \rank S$ with relations $(y-y_0)a=0$ ($a\in\ker S$). If in addition the torsor-descent hypothesis~\cite[Sec.~7.6(i)]{ATG_Z_2026} holds, then picking any algebraic point $p_*$ of the joint quotient comparison torsor yields $Tp = Tp_*$, so that $\rank S$ and $\ker S$ are computable by algebraic linear algebra without knowing the transcendental entries of $p$.
\end{theorem}

\begin{proof}[Conditional proof]
The decomposition $r-r_0=\sum_\alpha u_\alpha t_\alpha p$ is \eqref{ch05:eq_es4}. The cited period-torsor orbit lower bound identifies the coordinates of a translate of $Tp$ modulo its stabilizer, giving algebraic independence of the $u_\alpha$ over $L$ and generation of all relations by \eqref{ch05:eq_es4}; algebraicity of the coefficients and affine-space vanishing are used here. For ES5, clear denominators of any proposed $L$-relation to obtain a polynomial relation along the whole affine translate $1+t$; a nonzero $s$-order column minor recovers the $u_\alpha$. The numerical lower bound only needs orbit containment (no torsion descent), and extending $L$ to its algebraic closure preserves the statement. Linear algebra on the readout vector $(t_\alpha p Q)_\alpha$ gives $\trdeg_L L(y)=\rank S$ and its kernel relations; the kernel relations are valid on the whole affine translate. For ES6, pivot columns of $S$ need only be integrated; when $Qa=0$ kills all of $T$ on the quotient, the remainder is $y_0a$ and need not vanish. Under the torsor-descent hypothesis, $Tp=Tp_*$ and algebraic linear algebra gives $\rank S,\ker S$; for the concrete remainder solve \eqref{ch05:eq_es3} over the function field of the generic torsor matrix (generic-point denominators are nonzero at specialization), and combine torsor equations with ES4 projection elimination for absolute relations. A genuine quotient comparison torsor cannot be replaced by the full free matrix space; absolute relations require the genuine quotient comparison torsor. The two cited bounds from~\cite[Sec.~7.6]{ATG_Z_2026} are the only unproved inputs; the theorem is therefore conditional on them and is not used in any unconditional result below.
\end{proof}

\section{Inverse Recovery from Fixed-Kinematics Power Tables}\label{ch05:sec_inverse}

Fix a connected finite multigraph $G=(V,E)$ with $m$ labeled edges, loop
number $h$, Euclidean dimension $D=2q$, positive squared masses $a_e>0$,
one fixed conserved external flow $q_e = b_e + \sum_{i\in B} c_{ei} x_i$
(with $d_e = a_e + \|q_e\|^2$), and positive real starting exponents $\nu_e$
with convergent integral $I(\nu) = \int \prod_e d_e^{-\nu_e}\,\dd x/\pi^{Dh/2}$.
Define the normalized power table $M(k) = I(\nu+k)/I(\nu)$ for $k\in\N^m$
(so $M(k) = \mathbb{E}\prod_e X_e^{k_e}$ with $X_e = d_e^{-1}$).

\subsection{Identifiability (\textsf{IF}), cumulant Gram recovery (\textsf{IFC}), and starting powers (\textsf{IFN})}
\label{ch05:sub_if_ifc_ifn}

\begin{theorem}[Fixed-flow identifiability and edge deletion (\textsf{IF})]\label{ch05:thm_if}
The labeled table $M$ uniquely determines (and is uniquely determined by):
\begin{enumerate}
  \item the labeled graphic matroid $\cM(G)$ (bridges, $h$, all spanning
  trees), and $D$ whenever $h>0$;
  \item $a_e$ for every non-bridge $e$, and $d_e = a_e+\|q_e\|^2$ for every
  bridge $e$;
  \item for any spanning tree $T$ with chord set $B$, the support and
  row/column-signing class of the fundamental cycle matrix $C=(c_{fi})$, and
  the Gram matrix $(b_f\cdot b_g)$ within each connected component of the
  bipartite support graph of $C$ (equivalently, the external-injection Gram
  matrix on each nontrivial matroid block);
  \item the sum $\sum \nu_e$ over each equivalence class of edges whose
  nonconstant affine polynomials $d_e(x)$ coincide identically.
\end{enumerate}
Connected finite multigraphs may have self-loops; there are no numerators,
positivity is essential, $M(0)=1$, and $M(k)$ are joint moments of
$X_e=d_e^{-1}$. An isolated chord is a self-loop; an isolated tree row is a
bridge handled by item 2. For the unnormalized full table only the constant
$I(\nu)$ (equivalently the product of bridge factors $d_e^{-\nu_e}$) must also
be compared; there is no other loss. The classification holds for positive
real powers; the finite uniform bound requires the rational finite format of
\textsf{IFJ}.
\end{theorem}

\begin{proof}
First, $\alpha_e := (\lim_{N\to\infty} M(N\mathbf{e}_e)^{1/N})^{-1}$ equals
$a_e$ for non-bridges and $d_e$ for bridges (which are also characterized by
$M(2\mathbf{e}_e)=M(\mathbf{e}_e)^2$). For non-bridges $S$, put
$J_S(N) = M(N\mathbf{1}_S)\prod_{e\in S} a_e^N$. Then $S$ is coindependent
($G\setminus S$ connected) if and only if
$0 < \lim_{N\to\infty} N^{D|S|/2} J_S(N) < \infty$: if the affine projection
of flows to $S$ misses $0$, the limit is $0$; if it hits $0$ with rank $r$,
the projection has positive density $\rho(0)>0$ at zero and
Gaussian concentration around $0$ yields
$N^{Dr/2}J_S(N)\to
\rho(0)\int e^{-\sum_{e\in S}\|(Lw)_e\|^2/a_e}\,\dd w>0$ (finite
positive iff $r=|S|$). This also reads off $D$ from any single non-bridge
($-2\log J_e(N)/\log N \to D$), finds a chord basis $B$ greedily, reads the
support of $C$ by single-element exchanges, and determines the signs up to
row/column rescaling by total unimodularity.

For any chord basis $B$, central concentration at $x=0$ gives
\begin{equation}\label{ch05:eq_if3}
  \lim_{N\to\infty} \frac{M(N\mathbf{1}_B + \mathbf{e}_e)}{M(N\mathbf{1}_B)} = d_e(0)^{-1},
  \qquad
  \lim_{N\to\infty} N^{D|S|/2}\Bigl(\prod_{e\in S} a_e^{N+\nu_e-D/2}\Bigr) I_G(\nu+N\mathbf{1}_S) = I_{G\setminus S}(\nu|_{E\setminus S}).
\end{equation}
Thus $\|b_f\|^2 = d_f(0)-a_f$ is recovered for every $f\notin B$. To obtain
the inner product $b_{f_0}\cdot b_{f_k}$, take a shortest path
$f_0,i_1,f_1,\dots,i_k,f_k$ in the bipartite support graph of $C$ and swap
$i_1,\dots,i_k$ with $f_1,\dots,f_k$ (a valid basis by bidiagonality).
At zero new chord flow, $q_{f_0} = \sum_{j=0}^k \epsilon_j b_{f_j}$
($\epsilon_j=\pm 1$), recovering $b_{f_0}\cdot b_{f_k}$ inductively. Finally,
equality of all moments on a compact box implies equality of pushforward
measures, hence $\prod_e X_e^{\nu_e-\nu_e'} \equiv 1$; taking $\dd\log$ and
using irreducibility of each real positive quadratic $d_e$ yields (4). The
criterion \eqref{ch05:eq_if3} also works for zero-external-flow bonds;
checking only the first exponent misidentifies a zero-net-flow bond as
independent. At most $m$ exchange queries find a chord basis; nonzero entries
are $\pm1$, and total unimodularity fixes signs up to row/column signing via
spanning-forest adjustment and even-cycle cancellation. Every bridge is read
using a tree on each shore plus one crossing edge. The shortest-path recovery
uses no-shortcut $\epsilon_j=\pm1$; each block has its own common orthogonal
transform aligning all non-bridge denominators in one coordinate system, and
proportional equalities follow because chord squared coefficients are $1$. For
$h=0$ the whole table consists of bridge terms. Fixed positive masses allow
termwise differentiation because fixed-order shifted denominator ratios are
uniformly bounded. The edge-deletion limit uses no mass-difference inverse and
does not assert that the limit lies in the original finite period field.
\end{proof}

\begin{proposition}[Single-basis cumulant Gram recovery (\textsf{IFC}) and graded exponent recovery (\textsf{IFN})]\label{ch05:prop_ifc_ifn}
\begin{enumerate}
  \item \emph{(\textsf{IFC}):} Fix a single chord basis $B$, denote
  $\mathbb{E}_N, \kappa_N$ for expectation and joint cumulant under
  $\nu+N\mathbf{1}_B$, where
  \[
    \kappa_N(Z_1,\dots,Z_l)=[s_1\cdots s_l]
      \log\mathbb{E}_N\exp\Bigl(\sum_j s_jZ_j\Bigr)
  \]
  (repeated variables are labeled by distinct formal parameters), and set
  \[
    d_{f0}=(\lim_N\mathbb{E}_N d_f^{-1})^{-1}=a_f+\|b_f\|^2,\quad
    Y_f=1-d_{f0}/d_f,\quad W_f=d_{f0}(Y_f+Y_f^2),\quad U_i=1-a_i/d_i.
  \]
  Here $W_f = 2b_f\cdot z_f + \|z_f\|^2 + O(\|z_f\|^3)$, $W_f,U_i$ are bounded
  and require only finitely many table operations, and the quadratic choice
  of $W_f$ retains first and second physical responses. Then
  \[
    \lim_N N^2\kappa_N(W_f,W_f,U_i) = 2a_i c_{fi}^2 \|b_f\|^2 \ (b_f\ne 0),
    \qquad
    \lim_N N^2\kappa_N(W_f,U_i) = \tfrac{D}{2} a_i c_{fi}^2 \ (b_f=0),
  \]
  and along any shortest path $f_0,\dots,f_k$ ($k\ge 1$) in the tree-row
  graph with adjacency $K_{fg} = \sum_i c_{fi}c_{gi} a_i \ne 0$,
  \begin{equation}\label{ch05:eq_ifc3}
    \lim_N N^k \kappa_N(W_{f_0},\dots,W_{f_k})
    = 2(b_{f_0}\cdot b_{f_k}) \prod_{j=1}^k K_{f_{j-1}f_j}.
  \end{equation}
  If tree rows $f,g$ share chord $i$, then $c_{fi}c_{gi}$ has sign independent
  of $i$ (otherwise a $2\times2$ minor is $\pm2$, contradicting total
  unimodularity), so $K_{fg}\ne0$ defines adjacency. In \eqref{ch05:eq_ifc3}
  the coefficient is nonzero regardless of whether intermediate tree flows
  vanish. IFC2 raises each tree edge by at most $4$ and each chord by at most
  $1$; IFC3 raises each tree edge by at most $2$ and no chord. Given a
  previous-layer graph and external Gram, one may conversely predict whether
  these complete combinations cancel at order $N^{-k}$; this is not an
  identity for the original function.
  \item \emph{(\textsf{IFN}):} Once the $p$ distinct nonconstant $d_e(x)$ are
  known, put $u_e=\log(d_e(0)/d_e(x))$; any nonzero linear combination has
  leading order at most $2p$ because the lowest nonconstant term is governed
  by a degree-$\le2p-1$ one-form. Choose an order-adapted basis
  $g_j = \sum_e B_{je}u_e=G_j+O(\|x\|^{r_j+1})$
  ($1\le r_j\le 2p$) with $G_j$ linearly independent in each degree $r$.
  Writing $\sum \nu_e u_e = \sum \sigma_j g_j$ and letting
  \[
    V_j=\sum_eB_{je}\sum_{k=1}^{r_j}\frac{(-1)^{k+1}}{k}
      \Bigl(\frac{d_e(0)}{d_e(x)}-1\Bigr)^k
  \]
  be the degree-$r_j$ truncated logarithm, each level $\sigma_{r_k=r}$ is
  recovered linearly from the positive-definite Gaussian system
  \[
    \lim_{N\to\infty} N^r(\mathbb{E}_{N,\sigma} V_j - \mathbb{E}_{N,\sigma_{<r}} V_j)
    = \sum_{k:r_k=r} \sigma_k \operatorname{Cov}\bigl(G_j(\xi), G_k(\xi)\bigr),
    \qquad \xi_i \sim \cN(0, a_i I_D/2).
  \]
  Each edge may be raised independently; $p=0$ needs no continuation, and no
  preset bound on $p$ is assumed. Equal denominators are grouped with summed
  powers.
\end{enumerate}
\end{proposition}

\emph{Common real stationary-point lemma (IFC4).} Let
$L(x)=\sum_{i\in B}\log(1+\|x_i\|^2/a_i)$ and
$F(t)=\max_x\{\sum_jt_jV_j(x)-L(x)\}$. For small real $t$ there is a unique
global maximizer $x(t)$, real analytic in $t$, and
\[
 \lim_NN^{l-1}\kappa_N(V_1,\dots,V_l)=\partial_1\cdots\partial_lF(0).
\]
Indeed, apply Laplace's method to $\log\mathbb{E}_Ne^{N\sum t_jV_j}$; its
leading term is $N(F(t)-F(0))$, with remainder bounded under every fixed
derivative. Far from the maximizer, $t$-derivatives grow at most
polynomially in $N$ and are dominated by an integrable measure times an
exponentially small factor. Near it, real Morse coordinates with parameters
make the exponent after extracting the stationary value a $t$-independent
negative square sum; smooth cutoffs and parameter derivatives are uniformly
bounded and the leading density is positive. Extracting
$e^{NF(t)}N^{-Dh/2}$ gives a positive leading term plus $O(1/N)$ in the
needed finite smooth norm, so logarithms may be taken. Thus fixed starting
powers do not enter IFC4.

\begin{proof}
For (1), IFC4 gives
$\lim_N N^{l-1}\kappa_N(V_1,\dots,V_l) = \partial_1\cdots\partial_l F(0)$
where $F(t) = \max_x\{\sum t_j V_j(x) - L(x)\}$ and
$L(x) = \sum_{i\in B}\log(1+\|x_i\|^2/a_i)$. The critical-point equation is
$x_i = (a_i+\|x_i\|^2)\sum_j t_j c_{ji}(b_j + z_j + O(z_j^2))$, with
$z_j=\sum_i c_{ji}x_i$. On a shortest path no chord is adjacent to two
nonadjacent tree rows, so setting $t_0=\cdots=t_j=0$ makes $z_j$ divisible by
$t_{j+1}$. Taking $[t_{j+1}]z_j$ leaves
$K_{f_jf_{j+1}}(b_{j+1}+z_{j+1}+O(z_{j+1}^2))$, and iterating leaves only
$b_k$, giving \eqref{ch05:eq_ifc3} without guessing term-by-term non-Gaussian
cancellations. For IFC2, tilt by $sU_i$: the maximizer stays at $0$ and the
$i$-th block Hessian changes from $2/a_i$ to $2(1-s)/a_i$. The second response
is the gradient/inverse-Hessian pairing; differentiating once more in $s$
gives the first formula. When $b_f=0$, put $x_i=N^{-1/2}\xi_i$; the limit is
independent centered Gaussian with covariance $a_i1_D/2$, and
\[
 \operatorname{Cov}\Bigl(\Bigl\|\sum_jc_{fj}\xi_j\Bigr\|^2,\|\xi_i\|^2/a_i\Bigr)
 =Da_ic_{fi}^2/2.
\]
The same Gaussian control and far-region estimates justify moment
convergence. For (2), interpolate linearly from $\sigma_{<r}$ to $\sigma$,
differentiate (producing covariance with $\sum_{r_k\ge r}\sigma_k g_k$), and
rescale $x = N^{-1/2}\xi$. Split the integral into small and large balls;
negative intermediate coefficients are allowed, and expand the second
expectation and formally divide the normalization, noting that odd terms
vanish and the IFC remainder applies. The transpose of $B$ is invertible,
and nondegeneracy of $\operatorname{Cov}(G_j,G_k)$ follows because the $G_j$
are linearly independent homogeneous polynomials of degree $r\ge 1$. The
scope is real complete Euclidean scalars, positive masses and one fixed
injection; the sign of $C$ is decided by total unimodularity and the Gram
matrix by these limits; finite-order asymptotic coefficients differ from
finite-$N$ measurement error. Non-bridge linear terms can occur at low order,
vacuum blocks contribute orders $2,4,6$, collinearity is possible, and
identical polynomials must be grouped by total power.
\end{proof}

\subsection{Finite windows: degree-$5$ (\textsf{IF5}) and enumeration-free degree-$4$ (\textsf{IF4})}
\label{ch05:sub_if5_if4}

Now assume the starting exponents $\nu_i>0$ are known and we are given a loop
bound $H\ge h$ (take $H=m$ if unknown). Let $A_*=\Psi$, $B_*=\cF$,
$S=B_*/A_*$, $\Delta_*=|\nu|-q_* h>0$, $q_*=D/2$, and let $L(P)$ be the
expectation under the normalized Schwinger probability
$Z^{-1}\alpha^{\nu-1} A_*^{-q_*} e^{-S}\,\dd\alpha$, so
$L(\alpha^k) = M(k)\prod_i(\nu_i)_{k_i}$, where $(\nu_i)_m$ is the rising
factorial. Hence
\[
 L(\alpha^{a+b})=M(a+b)\prod_i(\nu_i)_{a_i+b_i},
 \qquad \alpha^a,\alpha^b\in W_r,
\]
and every Gram entry of $W_r$ lies in the shifted window below.

\begin{theorem}[Finite-window unique recovery (\textsf{IF5}, \textsf{IF4})]\label{ch05:thm_if45}
\begin{enumerate}
  \item \emph{Five-step window (\textsf{IF5}):} On
  $\cK_H = \{k\in\N^m : k_i\le 5,\ |k|\le 3H+2\}$ (or $k_i\le 4, |k|\le 2h+2$
  if topology and $D$ are known), the values $M(k)$ determine the entire
  infinite table $M$ and all data of Theorem~\ref{ch05:thm_if}. Moreover,
  the identifiable continuous-parameter field $K_0$ satisfies
  $K_0 \subseteq \Q(\nu_i,\, M(k) : k\in\cK_H)$.
  The equivalence is among: (1) equality of $M$ on $\mathcal K_H$; (2) equality
  of the whole infinite table; (3) equality of the cycle matroid, $D$ (when
  loops exist), non-bridge squared masses, bridge effective denominators, and
  block external-injection Gram matrices under the same row/column labels.
  Unknown graphs, loops, dimensions, masses and flows are allowed, including
  vacuum, bridges, self-loops, equal masses and Gram degeneration. If $D$ is
  unknown but loops exist, treat $\Delta$ and $q$ as unknown scalars (no finite
  dimension list); if topology and $D$ are known the window shrinks to
  $k_i\le4$, $|k|\le2h+2$. Bounds are sufficient, not claimed optimal; no two
  masses need be distinct. For unnormalized tables also compare the zero-shift
  starting integral; recovery uses only $\mathcal K_H$ values, $\nu$, rational
  constants and exact zero tests.
  \item \emph{Four-step enumeration-free recovery (\textsf{IF4}):} For
  $0\le r\le H$, let $U_r = \langle\alpha^u : |u|=r,\, u_i\le 1\rangle$,
  $V_r = \langle\alpha^v : |v|=r+1,\, \sum(v_i-1)_+\le 1\rangle$, and
  $W_r = U_r\oplus V_r$. From the Gram moments $L(\alpha^{a+b})$ for
  $\alpha^a,\alpha^b\in W_r$ (contained in the window $k_i\le 4$,
  $|k|\le 2H+2$, $\sum(k_i-2)_+\le 2$), one recovers $h$, $D$ (if $h>0$),
  and the normalized polynomials $\Psi, \cF$ purely by rational linear algebra
  and zero tests, with \emph{no} graph enumeration.
  \end{enumerate}
The reading field rationally contains all identifiable continuous parameters.
Unknown relative rotations, Whitney-equivalent relabelings of vertices, and
the split of a bridge mass from external flow are not recovered. If $h$ is
known, one Gram matrix on $W_h$ suffices even when $D$ is unknown; smaller $r$
may be tested when geometry is unknown. The window is sufficient, not claimed
optimal, and no uniform finite-precision stability constant is asserted.
\end{theorem}

\begin{proof}
Put $E_i = \alpha_i\partial_{\alpha_i}$, $E = \sum E_i$. Scaling and
coordinate integration by parts give, for every polynomial $P$,
\begin{align}
  L(PB) &= L\bigl(A(\Delta + h + E)P\bigr), \label{ch05:eq_if5c}\\
  L\bigl(A(\nu_i+E_i)P + (E_i A)(1-q+\Delta+h+E)P - P E_i B\bigr) &= 0. \label{ch05:eq_if5d}
\end{align}
A nonzero real polynomial square has strictly positive moment, and
$L(PS)=(\Delta_*+r)L(P)$ for homogeneous $P$ of degree $r$, by ray Gamma
integration. For (1), if two graphs share $M$ on $\cK_H$, applying
\eqref{ch05:eq_if5c} to
$P = N := B_1 A_2 - A_1 B_2 - (\Delta_1-\Delta_2)A_1 A_2$ gives
$L_2(N^2/A_2)=0$, forcing $S_1=S_2$ and $\Delta_1=\Delta_2$. Then subtracting
\eqref{ch05:eq_if5d} for graph~1 from graph~2 and choosing
$P = q_2 A_1 E_i A_2 - q_1 A_2 E_i A_1$ gives $L_2(P^2/A_2)=0$, forcing
$q_1\,\dd\log A_1 = q_2\,\dd\log A_2$. By multilinearity of $A_1,A_2$ and unit
nonzero coefficients, $A_1=A_2$ and $q_1=q_2$ (if $h>0$), which recovers even
all vacuum blocks. Coefficients of $B = SA$ then read off every $a_i$, bridge
denominator, and fundamental-bond flow squared.

Boundary check for these identities: $\nu(U)>qh(U)$ for every nonempty $U$;
all polynomial moments are finite; $0\le E_iA/A\le1$, $0\le E_iB/B\le2$,
hence $|E_iS|\le3S$ and $S$ is bounded by a fixed multiple of the coordinate
sum; at the zero end non-self-loops have $A|_{\alpha_i=0}>0$ and self-loops
$\nu_i>q$, while infinity is dominated by the mass exponent. Both trial
squarings have the same integrable boundary estimates; no analytic
regularization is used. The first squaring uses $P$ of multidegree $\le3$ and
total degree $\le2H+1$, $N$ of degree $\le h_1+h_2+1$, and positivity forces
$N=0$; the second uses moment axis degree $\le4$ and total degree $\le3H+1$;
all tree coefficients are $1$. For fixed $A,q$, the positive-definite Gram
system
\[
 \sum_jL(u_iu_j)B_j=(\Delta+2h+1)L(u_iA)
\]
recovers $B$ using only positive pivots, with no mass-difference denominators.

For (2), for each $r\le H$ and $k=\Delta+2r$, form the symmetric quadratic
form on $W_r = U_r\oplus V_r$:
\begin{equation}\label{ch05:eq_if44}
  \cQ_{r,k}(A,B) = \|B\|^2 - 2(k+1)\langle A,B\rangle + k(k+1)\|A\|^2.
\end{equation}
At fixed $r$ with $k_*=\Delta_*+2r$, one has
$\|SA\|^2=k_*(k_*+1)\|A\|^2$ and
$\langle SA,B\rangle=(k_*+1)\langle A,B\rangle$, so
$\cQ_{r,k_*}(A,B) = \|B-SA\|^2$ (singular at $r=h$); for $k>k_*$,
Cauchy--Schwarz gives
$\langle A,B\rangle^2 \le \frac{k_*}{k_*+1}\|A\|^2\|B\|^2 < \frac{k}{k+1}\|A\|^2\|B\|^2$,
so $\cQ_{r,k}$ is strictly positive definite. If $\lambda_r$ is the largest
squared singular value of the orthogonal projection $U_r\to V_r$ in the moment
inner product, then
\[
 \Delta_*=\max_{0\le r\le H}\bigl\{\lambda_r/(1-\lambda_r)-2r\bigr\},
\]
and $\lambda_r<1$ by homogeneity. This finds $S$, but $(A,B)$ may still lack a
common vacuum factor; the Euler--IBP step recovers it. Thus the largest
$\Delta = |\nu|-j/2 > 0$ ($j\in\Z_{\ge 0}$) for which some $\cQ_{r,\Delta+2r}$
is singular is exactly $\Delta_*$. Putting $g = |\nu|-\Delta_*$ (if $g=0$ then
$h=0$, done), test $r=1,2,\dots,H$ with $q=g/r$ by searching the kernel of
$\cQ_{r,\Delta_*+2r}$ for a nonzero $(A,B)$ satisfying the linear equations
\eqref{ch05:eq_if5d} for all $P\in W_r$ and all $i$. Writing $C=E_i A$,
$J=E_i B$, $w = q_* E_i A_*/A_*$ (so $0\le w\le q_*$), the identity
$L[(\nu_i+E_i)Z]=L[(w+E_iS)Z]$ gives
$\langle wA-qC, P\rangle = 0$ for all $P\in W_r$. Using
$E_iw=w-w^2/q_*$ and $Z = wA^2$ gives
$(1+1/q_*)\|wA\|^2=q(q+1)\|C\|^2$ (because $wAC$ is $2r$-homogeneous);
subtracting $q^2\|C\|^2$ yields the exact deficit identity
\begin{equation}\label{ch05:eq_if48}
  \|wA - qC\|^2 = \frac{q(q_*-q)}{q_*+1}\, \|C\|^2.
\end{equation}
For $r>0$, some $C\ne 0$, forcing $q\le q_*$ and hence $r = g/q \ge h$.
Therefore the \emph{first} passing $r$ is exactly $h$, with $q=q_*$ and
$wA = q_* C$, i.e.\ $A E_i A_* = A_* E_i A$ for every $i$, so $(A,B)$ is a
unique scalar multiple of $(\Psi,\cF)$; normalization by one nonzero
coefficient gives $\Psi,\cF$. Then recover masses/bond squares as in (1) and
Gram matrices as in \textsf{IF}.
\end{proof}

For the recovery algorithm, enumerate finitely many candidate $A$ (labeled
graphs), treat coefficients of $B$, $\Delta$ and $q$ as unknowns, and impose
\eqref{ch05:eq_if5c}--\eqref{ch05:eq_if5d} at all test monomials; require
$q>0$ and $\Delta=|\nu|-qh$. For each candidate satisfying the finite linear
equations, perform the two squarings against the true measure, forcing first
the first-squaring identity and then the second; candidates need not first be
realized by a true integral. If $h>0$, the recovered $q$ is unique and
automatically the actual half-integer; testing $q\ne0$ plus residue comparison
excludes negative values, while for $h=0$ ignore $q$ and choose any nonzero
rational value. This gives
$K_0\subseteq\Q(\nu_i,M(k):k\in\mathcal K_H)$; with rational powers it
upgrades \textsf{IFA} algebraicity to rational recovery, and with \textsf{IFG}
the integer-power field is $F$. Even-dimensional raw and normalized fields
coincide; odd dimensions need no new kinematic parameters beyond per-chord
mass-square-root ratios. The window is exponentially large and enumeration is
inefficient; fixed $h$ gives polynomially many observations in $m$; knowing
the starting powers is essential, and the window cannot be transferred
unproved to two tables with different starting powers. If $h$ is known, use the
equality at $r=h$ and solve once; if not, $H=m$ suffices. Alternatively test
$j=0,1,\dots$ from small to large with $\Delta=|\nu|-j/2$, only positive
divisors $r\mid j$, $r\le m$ ($j=0$: only $r=0$), and run the linear system in
increasing $r$; the first nonzero radial kernel has the true $j=Dh$. Since
\[
 \dim U_r=\binom mr,\qquad
 \dim V_r=\binom{m}{r+1}+r\binom mr,
\]
fixed $H$ gives polynomially many measurements and linear-algebra dimensions
in $m$; fixed $D$ and actual $h$ only access $r\le Dh$, though high loop
number can still be large. From identification back to periods: the raw
absolute scale belongs to $K$ in one step; at integer powers $K=F$;
even-dimensional complete tables generate strictly equal fields; in odd
dimensions removing the per-loop $\sqrt\pi$ adds at most one
chord-mass-product square root. The theorem does not assert that higher orders
are rational functions of the degree-4 window; \textsf{IFJ} supplies a
generally larger computable window.

\subsection{Unknown graphs: finite-prefix certificates (\textsf{IFJ}, \textsf{IFB}) and algebraic parameter recovery (\textsf{IFA})}
\label{ch05:sub_ifj_ifb_ifa}

Suppose $m$ is fixed, while $D$ and positive rational starting exponents
$\nu_e$ belong only to a known finite list; the graph $G$, masses $a_e$, and
external flow are completely unknown.

\begin{theorem}[Finite-prefix determination, zero test, and algebraic recovery (\textsf{IFJ}, \textsf{IFB}, \textsf{IFA})]\label{ch05:thm_ifj_ifb_ifa}
\begin{enumerate}
  \item \emph{(\textsf{IFJ}):} There exists a computable integer $B$ depending
  only on the finite format $(m, \text{list of }(D,\nu))$ such that the
  prefix $\{M(k) : |k|\le B\}$ determines the entire infinite table $M$ by a
  piecewise rational formula over $\Q$ (branching only on finitely many
  prefix polynomial zero tests independent of $k$). For two admissible tables,
  equality on the prefix $\{|k|\le B\}$ is equivalent to equality of all
  \textsf{IF} data; for unnormalized tables also compare the starting integral
  (already included in the unnormalized prefix). Bridges, vacuum, multiple
  edges and rank degeneration are no exception. For a fixed real input, the
  rational field extension generated by any qualifying prefix contains every
  nonnegative integer mixed power; if masses and external momenta are
  variables, the same rational formula applies to function germs on an
  ordinary analytic open set. This differs from \textsf{FC}, where geometry is
  given and finitely many auxiliary-box integrals are used; here all generators
  are uncut readings at one point of the same graph. For exact numeric input,
  zero tests are algebraic criteria, not an algorithm deciding equality of
  transcendental numbers from finitely many digits; the uniform bound is
  usually large.
  \item \emph{(\textsf{IFB}):} For any finite linear combination
  $T(n) = \sum_j P_j(n) M(b_j + V_j n)$ ($\deg P_j\le a$, $n\in\N^l$), there
  exists a computable integer $E$ (independent of masses, flows, and $P_j$
  coefficients) such that $T\equiv 0 \iff T(n)=0$ for all $|n|\le E$.
  The data $b_j\in\N^m$, $V_j\in\N^{m\times l}$ range over a finite format;
  terms may come from different finite-format tables or fixed points, and
  finite products are represented by direct-product integrals. Starting powers
  lie in a prescribed finite list of positive rationals. The integer $E$
  depends only on this finite format, not on masses, flows or $P_j$, and the
  statement reduces an infinite identity to finitely many actual readings; it
  does not decide arbitrary linear relations among given transcendental values.
  \item \emph{(\textsf{IFA}):} Let $F = \Q(M(k) : k\in\N^m)$. Every non-bridge
  squared mass, bridge effective denominator, and block external-injection
  Gram matrix is algebraic over $F$. Thus
  $\trdeg_\Q F = \trdeg_\Q K_0 + \trdeg_{K_0}(FK_0)$.
\end{enumerate}
Here $K_0$ denotes the field generated over $\Q$ by the identifiable continuous
parameters (non-bridge squared masses, bridge effective denominators, block
external-injection Gram entries). The algebraic statement and its
finite-generation assertion hold for arbitrary positive real starting
exponents; the finite constructive candidate set is asserted for the rational
finite format of \textsf{IFJ}: $F$ is generated by computably finitely many
low-order moments, exact field operations produce a finite algebraic candidate
set containing the parameters, and exact comparison in the ordered real field
selects the unique \textsf{IF} class. If the parameters are already algebraic
then $\trdeg_\Q K_0=0$, and no period transcendence follows from \textsf{IFA}.
\end{theorem}

\begin{proof}
For (1), consider the generating series
$f(t) = \sum_{k\ge 0} M(k) u^k t^{|k|} = I(\nu)^{-1}\int \prod_e d_e^{-\nu_e}(1-tu_e/d_e)^{-1}\,\dd x/\pi^{Dh/2}$.
Expanding $(1-tu_e/d_e)^{-1} = 1 + tu_e/(d_e-tu_e)$ writes $f(t)$ in ordered
Feynman-parameter sectors as a finite sum of closed-box integrals of positive
units to rational powers. More explicitly, each factor expansion gives
finitely many positive-power scalars; two masses on one line are allowed
without dividing by mass differences, interpreted as a two-valent vertex with
zero injection; convergence for small real $t$ persists. In Feynman parameters,
setting the maximal parameter to $1$ and using ordered adjacent ratios makes
matroid greediness give the minimal tree-complement exponent of $\Psi$;
$\mathcal F=\Psi\sum a'_e x_e+\Phi$ is a positive closed-box unit after
removing the same monomial, since two-forest complements contain a tree
complement and the maximal parameter squared mass is positive. The lower bound
at $t=0$ persists for small $t$; remaining exponents are rational $>-1$ by
convergence, and a uniform power substitution clears denominators; Gamma
constants are independent of $t$. On each box, apply spherical suspension and
finite root-of-unity \'etale covers: for a cover $z^q=H$, use
$\partial_tz/z=(\partial_tH)/(qH)$; take the de Rham direct sum and cyclic
equation without putting Gamma constants into the coefficient field.
Gauss--Manin moving cycles give a real lift; the minimal monic scalar equation
in $\theta=t\partial_t$ has rational indicial roots by Fuchs regularity and a
monic rational-root indicial polynomial independent of parameters (Katz
regularity/geometric monodromy) \cite{KatzRegularity}. Enumerate order,
degree, form and rational roots, with $\deg P_j\le r$, testing algebraic
identities; only one usable certificate is needed. Remove $t$-powers from
scalar denominators; generic specialization is dense, closed strata drop
dimension, identically zero unit strata carry no physical input; finite graph
formats and algebraic stratifications give a uniform bound without assuming
the physical point is generic for a global Picard--Fuchs equation. Thus over
each algebraic stratum $f$ satisfies a computable Fuchsian ODE
$Lf = 0$ with $L = P(\theta) + \sum_{j=1}^d t^j P_j(\theta)$
($\theta=t\partial_t$, $\deg P = r\le R$, $\deg P_j\le r$, $P$ monic with
rational roots). Let $E_{\mathrm{ind}} = \max(0, \text{nonnegative integer roots of } P)$.

For IFJ3, writing $Y=(f,\theta f,\dots,\theta^{r-1}f)^t$, one has
$\theta Y=A(t)Y$, $A=A_0(t)/q(t)$ with $q(0)=1$, and $P$ is the characteristic
polynomial of $A(0)$. With the row operator $\nabla v=\theta v+vA$, write
$Uf=vY$; $v$ has denominator $q^R$ and numerator degree $\le(R+1)d$, while
$v_j=\nabla^jv$ has denominator $q^{R+j}$ and numerator degree
$\le(R+1+j)d$. Choose a row basis $v_0,\dots,v_{k-1}$ ($k\le r$) before first
dependence and a nonzero $k$-minor of order
$b\le k(R+1)d+\binom{k}{2}d$; then
$t^bL_{\mathrm{sat}}\subseteq\sum_{j<k}Ov_j$ for the saturated lattice
$L_{\mathrm{sat}} = V_{\mathrm{Laurent}}\cap O^r$. If $Uf$ vanishes to order
$n$, every $wY$, $w\in L_{\mathrm{sat}}$, vanishes to order at least $n-b$.
The minimal nonzero readout order $a$ is an eigenvalue of $B(0)$ in an
$O$-basis with $\operatorname{Spec}B(0)\subseteq\operatorname{Spec}A(0)$, so
$n-b\le a\le E$, proving
\begin{equation}\label{ch05:eq_ifj3}
  Uf \ne 0 \implies \ord_0(Uf) \le B := E_{\mathrm{ind}} + R(R+1)d + \binom{R}{2}d.
\end{equation}
Saturating the row lattice prevents apparent zeros from being counted
unconditionally.

Solving the finite linear system for $Q_j$ vanishing to order $B$ on the
prefix therefore guarantees an exact recurrence for all $M(k)$. Indeed, try
each $P$ in the finite list with unknown $Q_j$ ($\deg Q_j\le r$) and set
coefficients of $t^0,\dots,t^B$ of $Uf$ to zero. This gives a finite affine
system over $\Q(M(k):|k|\le B)(u)$; it is solvable because a certificate exists
and field extension does not change consistency. Any solution is valid for all
orders by the order bound. Eliminate in a fixed order, set free variables to
zero; pivot tests need only whether a numerator polynomial in $u$ is zero. For
$n>B$,
\[
 f_n=-P(n)^{-1}\sum_{j=1}^dQ_j(n-j)f_{n-j},
\]
the denominator is nonzero and each result is a homogeneous polynomial in $u$;
identity simplification or division by the previously fixed leading term
extracts every $M(k)$, and branching tests are independent of $k$. This
converts formal recurrence discovery into certified recovery. The a priori
bound comes from the finite-format geometric certificate and the order bound,
is explicit once order/degree bounds are known, and can shrink for a known
graph/stratum; an empirical guess without a true upper bound cannot be
certified. No large-scale certificate-generation program and no finite-bit
equality assertion for transcendental numbers are claimed.

For (2), compactifying real momentum space $\R^{Dh}$ by hyperplane sign cones
gives the detailed uniform Fuchsian certificate. Homogenize $(x_0,x)$ with
$x_0\ge0$ and restrict to the slice $x_0=1$. Partition by the signs of all
coordinates and homogeneous linear edge-flow components, triangulate each
full-dimensional cone into extreme rays $v_0,\dots,v_d$, and order ray
coefficients so that $\lambda_j=z_1\cdots z_j$. Then
\[
 \dd x=|\det(v_0,\dots,v_d)|\,w_0^{-(d+1)}
       \prod_{j=1}^d z_j^{d-j}\,\dd z.
\]
Let $c$ be the first ray index with a nonzero $w_0$-component and
$b_e\le c$ the first index with $Q_e(v_j)>0$. Then
\[
 w_0=\lambda_cH_0,\qquad Q_e=\lambda_{b_e}^2H_e,\qquad
 d_e^{-1}=(\lambda_c/\lambda_{b_e})^2H_0^2/H_e,
\]
where each $H$ is a positive closed-box polynomial unit (positive constant term
and nonnegative coefficients). Thus every coordinate is a nonnegative integer
monomial times a pole-free unit; extracting all monomials leaves rational powers
of positive units, all exponents $>-1$ by convergence, and a uniform power
substitution clears denominators. For $d=0$ use the constant box. Finitely
many parameter formats suffice: ray choices can be made by finite minors and
direction tests or by treating unit coefficients as new arbitrary parameters,
so no common rays across parameter changes are needed. For
$u=(u_1,\dots,u_l)$, dropping $P_j$ gives
\[
 \sum_n M(b_j+V_jn)u^nt^{|n|}
 =\mathbb{E}\Bigl[X^{b_j}\prod_{s=1}^l(1-tu_sX^{V_{j,s}})^{-1}\Bigr],
\]
and $P_j(n)$ corresponds to $P_j(u_s\partial_{u_s})$, a rational-function
insertion regular at $t=0$. The closed-box sum gives a uniform Fuchsian
$\theta=t\partial_t$ equation (unknown linear combinations preserve it); take
$E$ as the maximum of $0$ and all nonnegative integer roots of the monic
indicial polynomials. Formal $u$ separates all $n$ of equal total degree,
proving the zero test; the same method certifies a smaller candidate equation,
unlike \textsf{PII}, which uses stationary points/indicial matrices and allows
arbitrary directions not covering all edges. The finite list of parameter
formats, extreme-ray subdivisions and unit coefficients is finite/algorithmic,
and $E$ is computable from the format; $P_j$ degree bound $a$ and total degree
bound are part of the format.

For (3), work over $\C(L,N,k)$ on
$U_0=\mathbb{A}^{Dh}\setminus V(\prod d_i)$ with twisted connection
$\dd - \sum_i(\nu_i+L+N\mathbf{1}_S(i)+k\mathbf{1}_e(i))\,\dd\log d_i$; by
\textsf{PII}~\S3 the affine top-degree de Rham quotient is finite-dimensional,
and a log extension over a normal-crossing compactification bounds its
dimension by the finite CW cell count with rank-one local system. Faithful
field extension transfers the relation to the original field; clearing
denominators in $L,N,k$ and taking $H$ sufficiently large (acting on all edges,
with at least one chord of order the radius) makes boundary integrals vanish
without requiring $S$ to span the cycle space; zero loops use constant
denominators. Thus
$\sum_{j=0}^r P_j(N,k) M(H\mathbf{1}+N\mathbf{1}_S+(k+j)\mathbf{e}_e) = 0$
over $F$. Taking $S$ to be a chord basis, dividing by a common denominator and
$N^a$ ($a=\max_j\deg_NP_j$), and choosing a fixed $k$ with a nonzero leading
coefficient yields via \eqref{ch05:eq_if3} a nonzero algebraic equation
$\sum_{j=0}^r [N^a]P_j(N,k)\, z^j = 0$ for $z = d_e(0)^{-1}$ over $F$. The
polynomial recurrence is essential and the argument does not assume closure
under limits. Bridges are read from $M(\mathbf e_e)^{-1}$; shortest-path tree
exchanges recover all Gram entries by rational operations.
\end{proof}

\emph{Finite algorithm.} For the rational finite format, run \textsf{IFJ}
preprocessing and use a finite prefix. Enumerate $S,e,H,r$ and total-degree
bounds; use \textsf{IFB} on finitely many rows and \textsf{IFJ} moments from
the prefix (no higher integrations) to test for a nonzero solution of the
twisted de Rham relation; existence guarantees termination. Form the polynomial
from the leading power $N^a$, retain positive real roots, combine roots over
each basis, and recover masses, effective bridge values and Gram matrices.
Delete incompatible, nonpositive, non-PSD or rank-$>D$ values; factor each
block Gram over the real algebraic closure into $D$-vectors, reconstruct the
incidence matrix and external injection, and impose any two-terminal
equalities by real-closed-field elimination. Filter convergence and merge
equivalent representatives by \textsf{IF}. Exact real-closed-field operations
handle roots/comparisons; interval quadrature with positive-box subdivision
excludes false candidates, stopping when one remains; exact zero/sign tests are
separated from finite-precision observations, for which discrete selection
stability is not asserted. For real-analytic function germs, the same twisted
de Rham descent works in the germ field; analytic representatives ensure a
finite nonzero numerator does not vanish on an open box, so the same identities
hold as germ identities and $K_0\subset F^{\mathrm{alg}}$ in the germ field as
well. For \textsf{PID} graphs with general injection,
$\trdeg_\C\C(M(k):k\ge0)\ge m+n-2$; a normalized table retains at least $n-2$
independent ratio degrees. For strictly two-terminal \textsf{PBA} graphs via
\textsf{PCHE}, the bound is $m+2^{k_T-1}(n-1)-1$ with $k_T$ interior tree
points. Both bounds already hold for a computable \textsf{IFJ} prefix not
containing the entire ladder; specialization to algebraic-number points remains
subject to \textsf{PCHA}. This constructive $K_0$ inclusion is distinct from
the \textsf{IF5} bound and does not invoke period transcendence.

\begin{remark}[Link to conditional point-value claims]\label{ch05:rem_ifa_pcha}
The function-level lower bound $\trdeg_\C\C(M(k))\ge m+n-2$ (for \textsf{PID}
graphs via \textsf{PCS}) noted at the end of \texttt{inverse-field.md} is
unconditional; its specialization to algebraic-number points invokes the
conditional module \textsf{PCHA} (stated in Chapter~\ref{ch:atg_conditional}).
\end{remark}

\section{Power Shifts, Nodal Curves, Monodromy Transport, and Splitting Chains}\label{ch05:sec_power}

\subsection{Numerator visibility criterion (\textsf{PIS}) and Pl\"ucker shift bounds (\textsf{PIP})}
\label{ch05:sub_pis_pip}

Let $G=(V,E)$ be a connected graph with $m$ edges, $h$ loops, $D$-dimensional
Euclidean flows $q_e = p_e + L_e x$ ($x\in\R^{Dh}$), and $Q_e = a_e + \|q_e\|^2$
($a_e>0$).

\begin{theorem}[Double-dimension convergence equivalence for numerator visibility (\textsf{PIS})]\label{ch05:thm_pis}
The following three conditions are equivalent:
\begin{enumerate}
  \item Every nonempty edge subset $S\subseteq E$ satisfies $|S| > D h(S)$
  (equivalently, the unit-power positive-mass scalar integral of $G$ in
  dimension $2D$ is UV-convergent).
  \item For generic external vertex injections (a single nonempty Zariski-open
  set covering all degrees and masses simultaneously) and any fixed positive
  masses, no nonzero polynomial numerator $P(x)$ vanishes identically on the
  independent-power table (in fact, $l_0=0$ in \textsf{PIW7}).
  \item For generic external injections, no nonzero polynomial numerator $P(x)$
  vanishes identically as a function of the independent positive masses at any
  fixed convergent positive exponents.
\end{enumerate}
If (1) fails on some nonempty $S$, there exists an explicit nonzero Jacobian
polynomial $P(x)$ of degree $\le D h(S)$ that vanishes identically for
\emph{every} external injection, all large independent powers, and all masses.
Here $P$ is restricted to the conservation affine space; $h(S)$ is the first
Betti number of the subgraph with edge set $S$, with isolated vertices
ignored; parallel edges, bridges and self-loops are allowed; the squared
masses $a_e>0$ are independent. Generic means one nonempty Zariski open set
simultaneously for all numerator degrees and masses; all vertex injections may
be chosen freely subject only to zero total sum. If the inequality fails, the
explicit numerator vanishes for every external injection, all large
independent powers and all masses; special injections satisfying the inequality
need the individual \textsf{PIW} test (vacuum odd numerators typically cancel).
The failure determinant has degree at most $r\le Dh(S)$, not merely the looser
$Dh(S)$. The equivalence in item (1) is only the same combinatorial criterion
as UV convergence of the unit-power positive-mass scalar graph in dimension
$2D$; it does not equate integral values of the two dimensions, and $D$ is the
actual numerator dimension. Item (2) only requires one column of integer points
of \textsf{PI3}, and every nonzero numerator becomes everywhere nonzero
eventually; it is stronger via \textsf{PIW7} $l_0=0$.
\end{theorem}

For any fixed polynomial numerator,
\[
 X[P]\equiv0\iff F_*(P\,\dd x)=0
 \iff \int P(x)e^{-\sum_et_e\|q_e\|^2}\dd x=0\quad\forall t_e>0.
\]
The first reading means either fixed-mass independent large powers or any
absolutely convergent fixed positive powers with independent masses. The map
$F$ is proper in the real domain; its pushforward is a locally finite complex
measure, and fixed exponential decay makes the integral finite. The fixed-power
reading is the Schwinger density
$\prod_e t_e^{\nu_e-1}\int P e^{-\sum t_e\|q_e\|^2}\dd x$, a multivariate
Laplace transform; moving masses in the positive cone preserves absolute
convergence, and Fourier uniqueness on a fixed positive real part proves
injectivity. One real open set in mass space suffices by analyticity, and the
constant-coefficient numerator does not vary with the masses.

\begin{proof}
By Laplace uniqueness, $X[P]\equiv 0$ (in either sense) iff the pushforward
measure $F_*(P\,\dd x) = 0$, where $F(x) = (\|q_e\|^2)_e$. Assume (1).
Let $V_S = \bigcap_{e\notin S}\ker L_e$ ($\dim V_S = D h(S)$). First let the
offsets $p_e$ be independent generic. Replacing $p$ by $p+Lx_0$ is a
translation of $x$, so on a graph it is equivalent to allowing generic vertex
injections. For generic $q$, the matrix $G(q) = (q_e^t L_e)_e$ retains full
column rank after deleting \emph{any} single row (a nonzero vector $v$ with
support $S$ has $Dh(S)-1$ projective parameters, insufficient to meet $|S|-1$
equations $q_e\cdot L_e v = 0$; a finite union over $S$ still cannot). The
incidence
\[
 \cC = \{(q,t): t_e\ne 0,\ \sum_e t_e L_e^t q_e=0\}
\]
is a vector bundle over the torus because the stacked array has full rank, and
it dominates $q$-space because the kernel of $G(q)^t$ is not contained in any
coordinate hyperplane. On a dense open set simultaneously
$B_t=\sum_e t_e L_e^tL_e$ is invertible and $G(q)$ has full column rank.
Parameterizing $q=p+L\mu$ gives
\[
 \mu(t) = -B_t^{-1}\sum_e t_e L_e^t p_e,\qquad
 \dd_t\mu = -B_t^{-1} G(q)^t.
\]
Varying $p$ and $t$ covers the invertible-$B_t$ part; for generic $p$,
$\mu(t)$ has full rank at generic positive $t$ and open image, so
$P(\mu)\not\equiv 0$ for every nonzero $P$. This proves the high-power leading
term and, by the Laplace reading, the fixed-power statement. Alternatively,
$F$ is generically injective: if $F(x+v)=F(x)$ with support $S$ of $v$,
stratifying by $S$ gives $d_S$ free parameters for $v$ against $|S|$ equations
for $p$, again insufficient; this gives birationality to the image in
characteristic zero.

\emph{The failure formula.} Conversely, if $Dh(S)\ge |S|>0$, take $y$ along
$V_S$, let $r = \rank(\dd_y F_S)$, pick $r$ independent rows
$\dd f_1,\dots,\dd f_r$, complete with linear forms
$\ell_1,\dots,\ell_{d_S-r}$, and set
\[
 P(x) = \det\partial(f_1,\dots,f_r,\ell_1,\dots,\ell_{d_S-r})/\partial y .
\]
If $r<d_S$, all higher minors vanish identically, so
$\dd_y\phi(F)\wedge\dd f_1\wedge\cdots\wedge\dd f_r=0$ and
$\phi(F)P\,\dd y$ is the exterior derivative of a compactly supported form in
$y$ obtained by replacing $\dd\ell_1$ with $\ell_1$, up to sign. If
$r=d_S=|S|$, then $F_S:\R^{d_S}\to\R^{d_S}$ is proper because every
$y$-direction is covered by $S$, its image lies in the nonnegative orthant, and
its topological degree is zero. In both cases
$F_*(P\,\dd x) = 0$; this holds for arbitrary compactly supported test
functions and does not disturb fixed denominators outside $S$.

\emph{Schwinger convergence.} In the positive-mass unit-power $2D$ scalar
integral the density is $\Psi(t)^{-D}e^{-H(t)}\prod_e\dd t_e$. Order $t$ from
small to large; the maximal tree term is chosen by the cographic matroid greedy
rule, and on each prefix $S$ the exponent sum is
$h-\operatorname{rk}_{G^*}(E\setminus S)=h(S)$. Finitely many positive terms
give two-sided constant bounds; adjacent-ratio substitution gives log-measure
exponent $|S|-Dh(S)$ at the zero end and mass control at the large end. Every
$S$ can be a prefix, so strict positivity for all nonempty $S$ is equivalent
to convergence.
\begin{itemize}
\item For $D=2$, the subset inequality is the planar-rigidity/Laman count
$e(S)\le2r_G(S)-1$ on every edge-connected subgraph; this section does not
borrow the rigidity theorem, giving a separate proof via parameter-occurrence
varieties. Earlier archive work treated specific rational mass coefficients and
kernels of the energy Hessian; here all constant-coefficient numerators and
arbitrary degrees are visible in both directions.
\item For any loopless graph, split every edge into $D$ series edges; the
resulting graph satisfies the inequality. For a set with loops, remove edges
not in any loop and check; every remaining old edge keeps its full series, so
$|S|=D|S_{\mathrm{old}}|>Dh(S_{\mathrm{old}})$. Loops and treewidth can be
unbounded; generic injections are required also at the new vertices. For a
fixed two-terminal graph with no other injections, this construction cannot be
copied directly.
\item If $|E|=Dh(G)$ and every proper nonempty subset satisfies the strict
inequality, this is the $2D$-dimensional primitive-log boundary; \textsf{PIC}
supplies a more precise complete kernel there.
\end{itemize}
The criterion does not use the differential-algebraic group step of
\textsf{PIR}, nor an arithmetic comparison.
\end{proof}

As a difference-algebraic companion used for shift-ideal algorithms
(\textsf{PII}), let $k=\Qbar$, $K=k(s_1,\dots,s_m)$, $d\in\Z_{>0}$,
$\sigma_i s = s + d\mathbf{e}_i$, and $B_i\in\mathrm{GL}_r(K)$.

\begin{lemma}[Pl\"ucker degree bound for shift-invariant subspaces (\textsf{PIP1})]\label{ch05:lem_pip1}
From $(B_1,\dots,B_m)$ one can compute an integer $b$ such that every
$K$-subspace $W\subset K^r$ satisfying $\sigma_i W = B_i W$ for all $i$
admits a polynomial basis with degree $\le b$ in each variable $s_i$. All $W$
of fixed dimension form a constructible set over the bounded-degree coefficient
space, allowing repeated parameters.
\end{lemma}

\begin{proof}
For $\dim W = l$, clear denominators of $\bigwedge^l B_i$ to polynomial
matrices $C_i$, and let $v$ be the primitive polynomial Pl\"ucker vector of
$W$. Then $C_i v = c_i D_i \sigma_i v$ with $c_i\in k^\times$ and $D_i$ a
monic factor of $\det C_i$ (finitely many choices). Setting $C = C_i/D_i$ and
iterating $R_0 = e_j^t$, $R_{a+1} = \sigma_i(R_a) C$ yields a minimal nonzero
relation $\sum p_a(s) R_a = 0$, hence $\sum p_a(x) c_i^a v_j(x+ad) = 0$ in
$x=s_i$. The leading $x^M$ coefficient $\sum [x^M]p_a\, c_i^a = 0$ restricts
$c_i$ to finitely many constants, and the first nonvanishing coefficient $J(T)$
of $x^{-T-M}\sum p_a(x) c_i^a(x+ad)^T$ (guaranteed to occur within
$\max a + 1$ steps by Vandermonde) satisfies $J(\deg_x v_j)=0$, bounding
$\deg_{s_i} v_j$. Dividing Pl\"ucker ratios on an invertible $l\times l$ block
gives the bounded polynomial basis. If no candidate constant $c_i$ exists, the
corresponding Pl\"ucker coordinate must vanish. For each nonzero coordinate,
normalize the basis on an invertible $l\times l$ block; the remaining
coordinates are Pl\"ucker ratios up to sign, and multiplication by a common
denominator gives the bounded polynomial basis. Fixing the column count,
imposing full column rank and the shift equations via minors, clearing
denominators and taking coefficients in $s$ yields the constructible
description. The leading-coefficient equation forces $c_i\in k^\times$ to be a
common root when coefficients in the other variables are separated; the first
nonvanishing coefficient $J(T)$ occurs within $\max a+1$ steps because the
coefficients in that range are
$\sum[x^M]p_a c_i^a(ad)^q/q!$, which cannot all vanish by Vandermonde.
\end{proof}

If the polynomial coefficient batch must also satisfy a first-order algebraic
condition over $\overline K$ (for example, a common zero on a given affine
variety) while at least one term is not identically zero, this remains
decidable: treat $s$ and the pending parameters as free variables over the
algebraically closed field $k$ and perform quantifier elimination. The
resulting atom $P(s,c)=0$ for $c\in k$ means all $s$-coefficients vanish; then
eliminate over $k$. This step distinguishes choosing a constant $c\in k$ from
choosing a point over $\overline K$.

\emph{All relations from a nonlinear monomial table.} For a finite table $Y_j$
of the shift setting in the previous paragraph, take whole-table common-shift
equations directly in the direct sum of the difference-algebraic setup (no
preliminary grouping by $F$). Delete terms that vanish at both ends,
inverse-shift starting terms to start at $0$, and retain head and tail
coefficients. If a zero-order equation makes the whole table vanish, stop.
Otherwise let $R_i$ be each order and set
\[
 f=(T^aY_j)_{0\le a_i<R_i}.
\]
There are rational invertible matrices with $T_if=A_if$: these are companion
matrices after fixing the other shifts, with invertible last-row leading
coefficient; the matrices on extra coordinates need not be compatible. The
relation space $W=\{v:v^tf=0\}$ satisfies $T_iW=A_i^{-t}W$ by two-way
inclusion and equality of dimensions. Compute $b$ from the Pl\"ucker bound;
apply one \textsf{PII} step to all $s^\alpha f_j$ with $0\le\alpha_i\le b$,
merge the resulting constant kernel by $s$ and $K$-span, obtaining all $W$.
Restricting to original columns gives all $K$-linear relations of the original
problem, including all product degrees, different starting shifts and signed
numerators, with no pre-given degree limit. Since forward and inverse shifts
preserve the actual function space, its shift matrices are invertible and
compatible; this is the entry to computing the full relation ideal without a
product-degree bound.

For $m=1$ and a fixed $c$, the same equation and the univariate indicial
polynomial of \textsf{PII4} are essentially the same: in \textsf{PII4}
$c=e^{-F(1)}$ is known and the degree may be negative half-integer, whereas
here $c$ is an unknown proportional constant and $D$ is a nonnegative integer.
In several variables, \textsf{PII} must reduce simultaneously to bound the
aligned homogeneous degree, while \textsf{PIP} bounds each variable separately.
Neither test assumes that all formal solutions produced by the equations come
from actual periods.

\subsection{Nodal curves, cut-plane branch exchange, and fold/transport monodromy}
\label{ch05:sub_power_geom}

In the primitive-log double-tree setting \textsf{PID1} ($h\ge 2$, $m=2h$
edges, generic real $D=2$ Euclidean injections, chiral affine routes
$F_e(x) = u_e v_e$, $y=-a$, cut-plane $\Omega = (\C\setminus [0,\infty))^m$,
$n = |\cT|$ ordered complementary spanning tree pairs. For a finite batch of
readings, each term being absolutely convergent on its own,
\[
 I_j(y)=\pi^{-h}\int_{\R^m}
 P_j(x)\prod_e(F_e(x)-y_e)^{-1-r_{ji}}\,\dd x,
 \qquad r_j\in\N^m,
\]
put $K=\C(y)$, $E=\C(x)$, $V=E/K$, and, with $J=\det\dd_xF$,
factorials and derivatives evaluated in coordinates and via $\dd F^{-1}$,
\begin{equation}\label{ch05:eq_piq2}
 b_j=\left[\frac{1}{r_j!}\partial_y^{r_j}
                 \frac{P_j(x)}{J(x)}\right]\in V .
\end{equation}
This is \textsf{PIQ1}--\textsf{PIQ2}; the root-difference matrix below is its
branch-difference form.

\begin{theorem}[Nodal curve, branch exchange, and unipotent root-difference transport (\textsf{PCC}, \textsf{PIX}, \textsf{PIL}, \textsf{PCT}, \textsf{PCS})]\label{ch05:thm_power_suite}
\begin{enumerate}
  \item \emph{Nodal curve (\textsf{PCC}):} \textsf{PID1} forces at least six
  edges $i$ such that $G/i$ contains a spanning Laman subgraph ($2h-3$ edges).
  An edge $i$ is called \emph{usable} if $G/i$ contains a spanning Laman
  subgraph, including the inequality $e(S)\le 2|S|-3$ on every edge-connected
  subgraph; deleting the incident degree-$3$ vertex leaves a $2h-3$ edge Laman
  graph. \textsf{PID1} gives minimum degree $\ge 3$ and at least four
  degree-$3$ vertices, hence at least six usable edges; only one usable edge
  is needed, and for several one intersects finitely many generic open sets.
  For every such $i$ and $S=E\setminus\{i\}$, $F_S:\C^m\to\C^{m-1}$ has an
  irreducible critical hypersurface $\cB_i$ dominating every proper coordinate
  projection. On generic real positive $t$, the affine critical point is
  unique and the local fiber has one ordinary node
  $z_1^2+z_2^2=\lambda$; one may simultaneously fix generic $y_i<0$ avoiding
  remaining degenerations. On the real inner side, the inverse image is one
  small circle $\Gamma$; for a generic inner real value its integral is
  nonzero, so the branch has genus $\ge 1$, and $\Gamma$ is nonzero in the
  compact homology $H_1(C)$ of a smooth projective wonderful compactification
  $\overline{X}$ \cite{src_LiWonderful}. (``One-dimensional homology'' here
  means $H_1$, with no assertion about its dimension.)
  \item \emph{Full $S_n$ exchange in $\Omega$ (\textsf{PIX}):} For generic
  real injections (and avoiding any prescribed proper algebraic closed set),
  loops inside the cut-plane domain $\Omega=(\C\setminus[0,\infty))^m$
  realize the full symmetric group $S_n$ on the $n$ inverse branches of
  $F(x)=y$. The statement tracks each specific pair of branch germs inside
  the physical domain while carrying all absolutely convergent \textsf{PID2}
  readings along the same path, so the physical integral varies and each
  reading remains single-valued holomorphic; it is stronger than the
  abstract full-space monodromy statement of \textsf{PIC}.
  \item \emph{Fold shift and independence (\textsf{PIL}):} Fix the physical
  dimension, propagator powers, and external injections; only independent
  squared masses vary. The graph may have unbounded loop number and
  treewidth, and no arithmetic preprint or numerical specialization at one
  mass point is used. Put
  \[
    I_P(y)=\pi^{-h}\int_{\R^m}\frac{P(x)}{\prod_e(F_e(x)-y_e)}\,\dd x,
    \qquad y\in\Omega,
  \]
  for a finite batch of absolutely convergent numerators $P$. Let $\cL$ be
  generated by all complex constants, all rational functions of each single
  variable, and all analytic germ functions depending only on proper subsets
  of the variables that are continuable along all paths in some nonempty
  Zariski open set of the corresponding subspace (including applicable
  complete-subgraph periods, with multiple branches allowed), together with
  algebraic extensions. With $[\C(x)/J\C(F)]$ of dimension $n-1$, if
  $P_1,\dots,P_b$ are linearly independent in $\C(x)/J\C(F)$, then
  $I_{P_1},\dots,I_{P_b}$ are algebraically independent over $\cL$.
  \item \emph{Unipotent transport in the stable derived group (\textsf{PCT}):}
  On the fixed smooth projective compactification $\overline X$ of (1), let
  $D$ be the boundary, $D_e$ the moving divisors, $D_0$ the union of
  irreducible branches without real points, $D_1$ the remaining branches,
  \[
    A=D_0\cup\bigcup\nolimits_e D_e,\qquad B=D_1,\qquad
    V=H_m(\overline X\setminus A,B\setminus A;\Q).
  \]
  After a finite algebraic extension marking branches, this is a local
  system over a common Zariski open set; the real physical chain $b$ is the
  oriented relative fundamental chain of $\R^m$ against this pair, and
  loops in $\Omega$ preserve $b$ itself. Let $H$ be the identity component
  of the Zariski closure of the monodromy on $V$, $\mathfrak{k}$ its stable
  derived ideal, and $\mathfrak{r}$ its unipotent radical. The full
  $(n-1)$-dimensional space of root-difference translations of the physical
  row $b$ is realized inside $\mathfrak{r}\cap\mathfrak{k}$, annihilating
  any prescribed finite collection of proper-subset, solvable, and pure
  geometric systems.
  \item \emph{Single-edge saturation (\textsf{PCS}):} Fix \emph{any} edge $e$
  and any $k_0\ge 0$, and set
  \[
    U_{e,k}(y)=\pi^{-h}\int_{\mathbb R^{2h}}
      \frac{\dd x}{(F_e(x)-y_e)^{k+1}\prod_{j\ne e}(F_j(x)-y_j)}
      \qquad (k=0,1,\dots).
  \]
  These are absolutely convergent positive scalars. The $n-1$ consecutive
  integrals
  \begin{equation}\label{ch05:eq_pcs2}
    U_{e,k_0},\, U_{e,k_0+1},\, \dots,\, U_{e,k_0+n-2}
  \end{equation}
  are jointly algebraically independent over $\cA$, the algebraic closure of
  the compositum of $\cL$, all connected monodromy-solvable regular-singular
  systems (including all algebraic-letter MPLs, with algebraic variable
  changes and algebraic prefactors), and all semisimple pure geometric period
  systems (polarized pure variations such as elliptic, K3, and smooth
  projective Calabi--Yau families, but not arbitrary iterated integrals built
  from them). Moreover, for any finite table of polynomial numerators and
  positive integer powers, \textsf{PIQ3--4} over this enlarged field still
  gives the exact transcendence degree and all relations; the full table has
  transcendence degree $n-1$, and no nonzero top-level direction is a finite
  algebraic expression in MPLs, pure periods, or functions missing a mass
  variable. The same holds after restriction to a generic affine mass line
  $y=b+zc$ (with auxiliary lower-variable systems fixed before taking the
  line).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof summary]
\emph{(1) \textsf{PCC}:} Put $H_S(t)=\min_x\sum_{e\in S}t_eF_e(x)$ and
$B_t=\sum_{e\in S}t_eL_e^tL_e$, with $x_*=\mu_p(t)$. Setting
$w_e=t_eq_e(x_*)$ identifies a second left kernel of $\dd F_S(x_*)$ with an
infinitesimal parallel redrawing of $G/i$; a spanning Laman subgraph forces it
to be a translation plus scaling by plane rigidity
\cite{src_Bearing,src_HadDil}. Hence the left kernel is $\operatorname{span}(t)$
and
\[
 \dd_t^2H_S=-\tfrac12\,\dd F_SB_t^{-1}\dd F_S^t
\]
has rank $m-2$; its image is the positive-$t$ cone $\cB_i$, positive-$t$ points
are dense, every proper coordinate projection is dominant, and generic
smoothness gives a unique critical point (over $\C$ as well). The identity
\[
 t\cdot(F_S(x)-F_S(x_*))=(x-x_*)^tB_t(x-x_*)
\]
supplies the positive-definite transverse Morse form and confines nearby real
inverse images to a small ball: one circle inside, none outside, with local
normal form $z_1^2+z_2^2=\lambda$. On each chiral affine factor $\mathbb A^h$,
blow up all nonempty intersections of infinity with $\{C_ez=0\}$ in
increasing dimension (wonderful compactification), making every $[u_e:1]$ a
morphism and the infinity divisor simple normal crossing; take the product of
both sides and barycentric/further boundary blowups so conjugate branches are
disjoint. Branching corresponds to compatible nested faces, and every edge
satisfies
\[
 D_e(y_e):\ U_{e,1}V_{e,1}-y_eU_{e,0}V_{e,0}=0,\qquad
 [U_{e,1}:U_{e,0}]=[u_e:1],\quad [V_{e,1}:V_{e,0}]=[v_e:1]. \tag{PCC1}
\]
On a boundary open stratum let $A$ (resp. $B$) be edges with $u$ (resp. $v$)
infinite. Then $|A\cup B|\ge2$ because deleting one row of $C$ still has full
column rank. For $T\subseteq E$, if $T\cap A\cap B\ne\varnothing$ the
intersection is empty; otherwise the conditions are $v_e=0$ on $A\cap T$,
$u_e=0$ on $B\cap T$, and generic smoothness handles remaining $y$'s. No $T$
contains all of $S$ because at least two coordinates are infinite; $T=S$ is
affine and $T=E$ needs only generic $y_i$ since all normal components are
nonzero. Thus the only relevant degeneration is the finite node.
For $\omega=\dd x_1\wedge\cdots\wedge\dd x_m/\bigwedge_{e\in S}\dd F_e$ one
needs
\[
 \operatorname{vol}_{\C^m}\{|u_ev_e|\le R\ (e\in S)\}<\infty
 \qquad(\text{each }R>0). \tag{PCC2}
\]
Complexify $z,w$ independently and use binary bins $a_e,b_e$ around a large
threshold $M$; disjoint supports force the rows with $a_e>0$ (resp. $b_e>0$)
to be independent. Choose a basis of $S$-rows minimizing
$\sum(a_e-b_e)$ and containing all positive-$b$ rows; its exponent is
\[
 2\Bigl(-\sum_e b_e+\sum_{k\ge1}[h-r(S\setminus A_k)]\Bigr),
 \qquad A_k=\{e:a_e\ge k\}.
\]
For nonempty $A_k$, $h-r(S\setminus A_k)=h(A_k\cup\{i\})<|A_k|$ by
\textsf{PID1}, so each nonempty bin saves at least one unit and the total
volume decays like $C2^{-2\max a-2\max b}$. Hence
$\int i\omega\wedge\bar\omega<\infty$ for almost every complex $y_S$, so
$\omega$ is holomorphic on a generic compact fiber (a polar divisor dominating
the base would make the integral diverge). After deleting the vertical bad
set, choose a generic real inner value. Orienting the circle by the normal
order of $F_S$ makes $\omega$ a strictly positive density, so its integral
around $\Gamma$ is nonzero; a holomorphic form on a null-homologous loop would
integrate to zero, giving $[\Gamma]\ne0$ in $H_1(C)$. This alone does not yet
produce a non-MPL physical integral; \textsf{PCT} supplies the physical-row
translation and the full top-order table.

\emph{(2) \textsf{PIX}:} The cut plane is
$\Omega=(\C\setminus[0,\infty))^m$; every absolutely convergent \textsf{PID2}
integral is single-valued holomorphic on $\Omega$ by edgewise positive
denominator comparison on compact subsets. Label inverse branches near the
origin by \textsf{PID3}; no branching occurs there. For adjacent complementary
tree pairs $A=U\cup\{i\}$, $A^c=V\cup\{f\}$, $A'=U\cup\{f\}$,
$(A')^c=V\cup\{i\}$ with $|U|=|V|=h-1$, along $y_e=0$ ($e\ne i$) put
$\xi=u_f,\eta=v_f$. Then
\[
 u_i=\alpha+c\xi,\quad v_i=\beta+d\eta,\quad
 y_i=(\alpha+c\xi)(\beta+d\eta),\quad y_f=\xi\eta, \tag{PIX1}
\]
with $c,d\ne0$ and $\alpha,\beta\ne0$ generically; the two solution lines
start at $A,A'$ and meet at $y_i=\alpha\beta$ with all $u_U,v_V$ nonzero.
Generically $\alpha\beta\notin\R_{\ge0}$: proportionality of $\alpha,\beta$
would put the support of the two cycle rows inside $\{i,f\}$, contradicting
\textsf{PID1} on the complement, which gives $2r_{G^*}(\{i,f\})\ge3$; the
imaginary part of the product is not identically zero on real injections.
After removing finitely many real algebraic exceptions, in local coordinates
$(y_i,y_f)$ the first equation eliminates $\eta$ and the second has quadratic
term $-c\beta/(\alpha d)\ne0$, a simple fold swapping only $A,A'$.
A path from $0$ along the $i$-axis to a nearby point can avoid the nonnegative
ray and finitely many bad points; affine factors are nonzero along it. By
compactness and the implicit function theorem, perturb the path in an open
tube so all other coordinates take small negative or near-cut values,
preserving the two marked branches. Near the center the discriminant is an
analytic graph over the remaining coordinates, and its image contains an open
piece in $\Omega$ (the quadratic term in the $i$-direction gives an open
image after fixing a tiny non-cut offset). The complement of the cut rays is
connected and deleting a proper analytic subset preserves path-connectivity;
\textsf{PIC} \S3 gives an ordinary point with no simultaneous branching. A tiny
transverse loop then exchanges $A,A'$; finitely many loops share a sufficiently
small negative real base point, and avoiding any prescribed proper algebraic
closed set requires only a tiny perturbation of the loops (even if the closed
set contains the discriminant, a transverse loop does not cross it).
Symmetric exchanges of ordered compatible bases generate all of $S_n$ because
the graphic matroid is regular \cite{src_TreePair}. This tracks each specific
pair of branch germs inside the physical domain, rather than deducing the
exchange from the abstract full-space monodromy group.

\emph{(3) \textsf{PIL}:} At a real positive fold $x_*=\mu_p(t)$ with
$t_e>0$, $y_*=F(x_*)$ and $B_t=\sum t_eL_e^tL_e>0$,
\[
 t\cdot(F(x)-y_*)=(x-x_*)^tB_t(x-x_*) \tag{PIL3}
\]
holds. Every proper coordinate projection of $\cB$ is dominant and positive-$t$
points are Zariski dense, so one can simultaneously choose $y_{*e}>0$, avoid
all proper-subset auxiliary singularities, and make every $F_S$ above $y_{*S}$
either regular or empty. For uniform regularity put
$K_S=\bigcap_{e\in S}\ker L_e$; near a compact neighborhood of the selected
value, projection to $K_S^\perp$ is bounded because stacked rows are injective
there, giving uniformly bounded smooth right inverses or no solution.
For signs $\epsilon\in\{\pm1\}^m$, the tube integral $I_\epsilon$ at a
neighboring real point is holomorphic. If $\epsilon$ has both signs, it passes
through a small complex neighborhood of $y_*$ on both sides of the fold. To
deform $x\mapsto x+i\eta v(x)$ ($\eta>0$ small) one needs
\[
 \epsilon_e\,\dd F_e(x)v(x)<-c<0 \tag{PIL4}
\]
whenever $F_e(x)$ is near the target value. On each active proper set use the
right inverse; at the fold point the image of $\dd F$ is $t^\perp$, which
contains a vector satisfying all signs, so one small $v$ works on the whole
fold sheet. On the remaining sheets no full active set occurs. Patch with
smooth cutoff weights $\prod_{e\in S}\chi_e\prod_{e\notin S}(1-\chi_e)$;
projection compactness and the right-inverse formula give bounded $v$ and
first derivatives, and the imaginary part of the quadratic form is exactly
$\eta\,\dd F_e\,v$ while the real part changes by $O(\eta^2)$. Thus the chain
does not cross poles, and after fixing small $\eta$ the deformation gives
analytic continuation in $y$. Boundary control at infinity uses the positive
reference weight $\prod_e(1+F_e)^{-1}$: on every unit ball it is comparable to
a constant multiple, and derivatives of fixed-degree polynomials at the ball
center are controlled by the integral of absolute values; large-ball cutoff
(or Stokes with a smooth cutoff) makes the side flux tend to zero.
With $c=(2\pi i)^m\pi^{-h}$ and $R_{jP}=P(x_j)/J(x_j)$ at the two real
inverse points,
\[
 \sum_\epsilon\Bigl(\prod_e\epsilon_e\Bigr)I_\epsilon(y)
 =c\sum_{F(x)=y,\ x\in\R^m}\frac{P(x)}{|J(x)|} \tag{PIL5}
\]
follows from the distribution identity, or from the product of Poisson kernels
$2i\delta/((F_e-y_e)^2+\delta^2)$ as $\delta\downarrow0^+$; test-function
integration and the bound $C/(1+F_e)$ justify the limit. Let $M$ be the signed
sum of all mixed-sign terms. Outside the fold,
\[
 I_++(-1)^mI_-+M=0, \tag{PIL6}
\]
while inside, ordering the two real inverse points by the sign of $J$,
\[
 I_++(-1)^mI_-+M=c\Bigl(\frac{P(x_1)}{J(x_1)}-\frac{P(x_2)}{J(x_2)}\Bigr). \tag{PIL7}
\]
Transporting the inner $I_+$ germ along the all-positive tube across the real
point and returning along the all-negative tube yields
\[
 I_P\longmapsto I_P-c(R_{1P}-R_{2P}), \tag{PIL8}
\]
uniformly for the finite batch of numerators; every auxiliary reading
depending on a proper subset stays on a small loop and is unchanged. The path
stays in an arbitrarily small fold neighborhood, is perturbed to avoid
finitely many complex algebraic bad sets, and returns to the negative real
base point through a common handle in $\Omega$.
Let $S$ be the cut-plane monodromy image on inverse branches and integrals
(pure permutations $S_n$), let $g$ be the \textsf{PIL8} loop with permutation
$\tau$ and nonzero translation, and let $N$ be generated by all cut-plane
conjugates of $g$ and their products/inverses. Every element of $N$ fixes the
selected auxiliary readings (each conjugate is a small loop with contractible
projection), and $N$ is normalized by $S_n$. On
$U=\{v\in\C^n:\sum v_i=0\}$ record $v\mapsto\sum v_jR_{jP}$; if some $[P]\ne0$,
this map is injective on the whole batch and $P/J\notin\C(F)$ makes it
nonzero. If $N$ had no nonzero pure translation, it would inject into a finite
group and be finite; averaging over $N$ and then over $S_n$ would produce a
nonzero $S_n$-invariant vector in $U$, impossible. Thus $N$ contains a nonzero
pure translation and its $S_n$-span is all of $U$. For rank $b$, after passing
to the inverse-branch splitting field the pure translations span $b$ directions
on the $b$ coordinates; any polynomial relation on the affine image of a
full-rank integer lattice is impossible, and the argument works for function
germs or at a common ordinary point with a nonzero minor. The alternating
discontinuity and local branching are classical (Cutkosky, Pham); the specific
new combination here is \textsf{PIL3}--\textsf{PIL7} on the Euclidean
positive-mass continuation, the complete real-chain deformation with the
approximate-identity kernel, the exchange of roots inside the physical
monodromy domain, and the rank computation for root-difference columns. A local
root difference as a cut alone does not imply complete-integral independence,
and the priority claim is limited to this combination and graph family.

\emph{(4) \textsf{PCT}:} With $\overline X,D_0,D_1,A,B,V$ as in the theorem,
take a finite algebraic extension marking branches; over a common Zariski
open set this is a local system. The real physical chain $b$ is the oriented
relative fundamental chain of $\R^m$ against $(A,B\setminus A)$; a real
semialgebraic triangulation cancels adjacent inner faces and leaves boundary
only in $D$. On real points $u,v$ are conjugate, so for $y\in\Omega$ the
boundary $A$ misses the real chain, including infinity, and loops in $\Omega$
preserve $b$ itself. Every rational top form in \textsf{PIQ1} may have poles
only on $A$; a pole on $D_1$ at a general real point and local real
coordinates violates absolute convergence already for one integer pole, and
real points are Zariski dense, so all convergent powers and numerators use the
same $V$. Subsequent arguments only need $V$ as a vehicle for actual analytic
continuation.
At a general real inner value let $C=D_S$ be the smooth compact curve and
$\Gamma$ the real circle. Deleting its points at infinity and its finite
points with $F_i=y_i$ gives $C^\circ$. Taking the iterated Leray tube along
$S$'s $m-1$ complex normal circles gives
\[
 \delta:H_1(C^\circ)\longrightarrow V,\qquad
 T\subset W=\operatorname{im}\delta\subset V, \tag{PCT1}
\]
where $T$ is spanned by tube images of all punctured small circles; $W,T$ are
monodromy-invariant, $T$ has finite monodromy, and $W/T$ is a quotient of
compact $H_1(C)$, hence a semisimple geometric representation. Let $g$ be one
small loop around $\cB_i$, fixing $y_i$ at a general negative value and
connected to the original integral's handle in the all-positive tube of $S$.
By \cite{src_RelPL},
\[
 g=1+N,\qquad \operatorname{im}N\subset\Q\,\gamma,\quad
 \gamma=\delta\Gamma,\quad N^2=0. \tag{PCT2}
\]
The hypotheses hold because after compactification there is one critical point
on a moving divisor of $S$ away from the relative boundary, all remaining
intersections are transverse, and deleting any one equation leaves independent
normal conditions since all normal components are nonzero. Using $m-2$
equations as coordinates, the parametric Morse lemma turns the last equation
into a sum of squares plus a function of those coordinates and parameters;
multiplying coordinates by analytic units (their linear coefficients are
nonzero) puts it in standard linear-plus-quadratic form and the vanishing
sphere is a circle. The tube image is at most one-dimensional, and the local
model shows simultaneous sign change of two coordinates, hence $N^2=0$.
To prove $Nb\ne0$, fix the scalar with denominator power $1$ on the $i$-th
edge positive and repeat the sign-tube deformations of \textsf{PIL} for the
remaining $S$; that denominator stays comparable to the positive reference
weight throughout. Mixed-sign pieces are holomorphic on small pieces, and at
ordinary real values the alternating sum is
\[
 (2\pi i)^{m-1}\pi^{-h}\int_\Gamma\frac{\omega}{F_i-y_i}. \tag{PCT3}
\]
It vanishes outside and is nonzero inside because $\omega$ has one sign
around the circle; the distribution limit is as in \textsf{PIL5}, with the
ordinary density obtained by one-dimensional real-fiber change of variables.
Going from the all-positive tube through the outside and returning along the
all-negative tube is one transverse circuit around the node because the normal
is positive. Hence $Nb=c\gamma\ne0$. This test uses only actual scalars and
does not assume injectivity of all tube maps.
To move only one squared mass without changing the physical row, shift $y_S$
slightly to a general complex value with small positive imaginary parts, using
parallel transport on the compact curve to identify homology. On each branch
of $C=C_{y_S}$ take the meromorphic function $r=F_i$; it is nonconstant on
every branch because an entire affine curve on which $r$ is constant would
lie in $J=0$, whose divisor has finite degree to the $S$-base by
\textsf{PIC} \S\S2--3, and the boundary consists of finitely many points. Choose
the shift so $r$ is unramified over the whole finite nonnegative ray and no
infinity boundary point maps to that ray: for affine critical points the
normal components on $\cB$ are generically nonzero, so general finite branches
are nonconstant; at infinity, before the last blowup separating conjugates,
general $D_S$ avoids all codimension-$\ge2$ boundary intersections by
\textsf{PCC} transversality. On a single branch with one side infinite (say
$u$ has infinite index set $A$, $v$ finite), first $v_{A\cap S}=0$; if
$i\in A$ then generically $v_i\ne0$ (otherwise an extra independent condition
or a shift contradiction), so $r$ has a pole; if $i\notin A$, then $v_i$ is
not identically zero and $u_i$ can be shifted freely, so $r$ is not constant
under these conditions. Fixing a finite value $r=c$ lowers dimension by at
least one and its projection to $y_S$ cannot dominate. Thus general finite
boundary-value branches are nonconstant; avoiding the finite union of real
value sets of nonconstant analytic functions gives the desired position.
Infinity ramification is allowed. Hence $r^{-1}([0,\infty])$ is an embedded
forest in $C$; each edge runs from an unramified zero to a pole, meeting only
at poles. Deleting it keeps every compact connected component connected, and
first homology of the remaining compact part surjects onto compact homology;
paths can be pushed around disks around the tree. Deleting finitely many extra
fibers preserves surjectivity. Since the \textsf{PCC} real circle is nonzero,
choose a closed loop $\eta$ with nonzero intersection with it avoiding the
forest and other finite bad fibers, connect it to a negative real base point of
$y_i$ carrying an inverse point, and set $\beta=r(\eta)$; then $\beta$ lies
in the $i$-th cut plane and moves only coordinate $i$. Raise to a positive
power so all $n$ inverse points return to their starting points; write
$\eta_j$ for the resulting compact-curve loops, at least one with nonzero
intersection, and
\[
 d_j=\langle\Gamma,\eta_j\rangle,\qquad
 (d_j)_j\ne0,\qquad \sum_j d_j=0. \tag{PCT4}
\]
The last equality holds because the total homology class of all lifts is the
sphere loop's transfer, which vanishes; verify on generators (small loops
around punctures) where the sum of all lifts around punctures is a boundary on
the compact surface. Let $v$ be the action of $\beta$ on $V$. It fixes $b$
and $T$, and is the identity on $W/T$. The moving-puncture homology formula
gives
\[
 v\gamma-\gamma=\pm\sum_j d_j\tau_j, \tag{PCT5}
\]
where $\tau_j$ are the full $m$-normal tubes: choose representatives in general
transverse position, each time a punctured path crosses a representative once
the difference of moved and original representatives adds one small circle,
with sign from the oriented intersection number; separate finitely many
punctures and add; infinity is unmoved, then apply $\delta$. Pairing the full
tube with \textsf{PIQ1} gives $(2\pi i)^m\pi^{-h}$ times the inverse-branch
values $P_j/J$ and corresponding factorial-normalized $y$-derivatives from the
ordinary multivariate residue. By the invertible evaluation matrix at $n$
convergent numerators in \textsf{PID4}, the right-hand side of \textsf{PCT5}
is nonzero; test first on function germs or choose a base point with nonzero
minor. Thus $\gamma\notin T$.
Let $H$ be the identity component of the geometric monodromy Zariski closure on
$V$, $\mathfrak h$ its Lie algebra, $\mathfrak k$ the stable derived ideal,
and $\mathfrak r$ the Lie algebra of its unipotent radical. Add the compact
curve and smaller-variable readings to a common primitive system and prove on
$V$ first. From \textsf{PCT2}, $N\in\mathfrak h$ has rank one, write
$N=\gamma\lambda$. It is nonzero on $W/T$: a compact-curve loop with nonzero
intersection with $\Gamma$ shows the ordinary Picard--Lefschetz transform of
the node adds a corresponding multiple of $\Gamma$ on the punctured curve,
the small disk avoids all other markings, and after taking the tube
$\gamma\bmod T\ne0$. Since $W/T$ is connected semisimple from the polarized
pure variation of a smooth projective curve and its subquotients, choose an
element $a$ in a Levi simple factor with
\[
 \operatorname{tr}_{W/T}(Na)\ne0.
\]
This is nondegeneracy of the trace form of a faithful semisimple Lie
representation. Since $N$ vanishes on the other two layers,
$\operatorname{tr}_V(Na)=\lambda(a\gamma)\ne0$, and therefore
\[
 [N,[a,N]]=2\lambda(a\gamma)N. \tag{PCT6}
\]
Thus $N$ itself lies in the ideal generated by this simple factor, contained in
$\mathfrak k$; this is not merely a nonzero semisimple shadow in a quotient.
Set
\[
 Z=\operatorname{Ad}_vN-N. \tag{PCT7}
\]
Because $v$ is the identity on $W/T$, the image of $N$ lies in $W$, and $N$
kills $T$, $Z$ strictly lowers the filtration
$0\subset T\subset W\subset V$; hence $Z\in\mathfrak r$ (this filtration is
$H$-stable and the strictly lowering kernel is a normal unipotent group). As
$v$ fixes $b$,
\[
 Zb=c(v\gamma-\gamma)\ne0,\qquad ZT=0. \tag{PCT8}
\]
Conjugating by cut-plane loops of \textsf{PIX} fixing $b$ yields all
zero-sum permutations in the standard space from \textsf{PCT4}, so directions
in $\mathfrak r$ already give all root-difference translations; any linear
combination acts quadratically as zero on $b$. One may raise $\beta$ to a
positive power so that $v$ lies in any prescribed finite collection of
connected algebraic groups, multiplying the vector in \textsf{PCT4} by a
positive integer; \textsf{PCT7} then lies in the same ideal as \textsf{PCT6},
and subsequent \textsf{PIX} conjugation changes it at most into another simple
ideal still acting on this compact curve.
For proper-subset systems, fix a finite batch of geometric local systems
depending on proper subsets of $S$. Choose the general small loop of \S2 to
avoid the singularities of all subsystems not containing $S$ because $\cB_i$
is dominant over every proper subset projection and $y_i$ is separately
general. Put $V$, compact-curve $H_1$, and these systems in a common
representation. The small loop is trivial on systems missing $S$ and can act
only on systems depending exactly on $S$; $v$ is trivial on those. Even if the
small loop has extra monodromy on other systems, \textsf{PCT7} lifts as
follows. In the common Lie algebra take the logarithm $N'$ of the unipotent
part of $g$ (raise to a positive power if needed); its projection to $V$ is
the same multiple of $N$, and it vanishes on systems not containing $S$. Take a
lift $a'$ in the common Levi mapping to the required simple factor of \S4;
substituting into \textsf{PCT6} and dividing by constants gives an element
$N''$ whose $V$-projection is $N$, which vanishes on systems not containing
$S$, and which lies in the perfect ideal generated by this lift. Using
$\operatorname{Ad}_vN''-N''$ eliminates all systems depending exactly on $S$ at
once. In the common table containing only $V$ and these smaller systems, the
resulting element strictly lowers the $V$-filtration and vanishes elsewhere,
so it still lies in the common unipotent radical of the stable derived group;
adding the compact $H_1$ is the same since $v$ is its identity. Conjugating by
\textsf{PIX} preserves zero actions everywhere. If arbitrary primitive systems
are added, project first to the existing common representation: a surjective
homomorphism of connected algebraic groups maps the stable derived group onto
the target's and also maps unipotent radicals onto unipotent radicals (the
quotient by the source unipotent radical is reductive). Hence a desired
unipotent lift can be taken in any such primitive geometric realization. It
kills extra pure systems because their geometric monodromy is semisimple, and
kills extra connected-solvable systems because it lies in the stable derived
group. This gives the functional and arithmetic corollaries of \textsf{PCS}.

\emph{(5) \textsf{PCS}:} On the single-variable geometric fiber $y_e$ over
$K_0=\overline{\C(y_j:j\ne e)}$, the geometric monodromy is a normal subgroup
of the total group containing a transposition: a general fold normal has
nonzero $e$-component, its projection to the remaining coordinates is dominant
and generically finite, so the geometric generic line has a transverse point
crossing one ordinary fold and no improper or other ramification, whose local
permutation is a transposition by \textsf{PIC} \S3. After passing to the
splitting field write $f_j=(1/J)(x_j)$; these are not all equal because near a
fold the two branches have opposite leading Jacobians in the transverse
square-root coordinate. The standard representation
$U=\{c\in K_0^n:\sum c_j=0\}$ is irreducible under $S_n$, and
$c\mapsto\sum c_jf_j$ is nonzero, hence injective. Also
$\sum c_j\partial_{y_e}^r f_j=0$ for any $r$ forces the zero vector in $U$;
otherwise irreducibility would force all root-difference derivatives to
vanish, contradicting the half-integer negative powers at the fold. The
differential constants of the splitting field equal $K_0$ because it is a
finite separable extension of a one-variable rational function field over an
algebraically closed $K_0$. Thus the $n-1$ functions
$\partial_e^{k_0}(f_j-f_n)$ ($j<n$) have nonzero Wronskian; after dividing
columns by $k!$ the matrix is the root-difference matrix \eqref{ch05:eq_piq2}
of the $U_{e,k}$, so it is a basis over $E/K$; no order-guessing from a
Picard--Fuchs equation is used. More generally, the conjugate root
differences of any $R\in E\setminus K$ are nonzero in the standard
representation, so from any nonzero top-level reading, differentiating
$n-1$ times in any one mass gives a basis; if all $r$-th derivatives vanished,
all root differences would be polynomials in $K_0[y_e]$, monodromy would fix
each, and the standard representation has no trivial quotient. This also holds
for polynomial complex-coefficient numerators.
To eliminate arbitrary algebraic-letter iterated integrals, \textsf{PIQ}
already handles proper subsets; by \textsf{PCT}, $n-1$ root-difference
translations can be realized in the unipotent radical $\mathfrak R'$ of the
stable derived group $K'$ of the geometric connected group while preserving a
prescribed finite batch of smaller systems. Fix a batch of good open sets.
For a usable edge $i$, let $\mathcal N_i$ be the normal subgroup generated by
all conjugates of the above small loop around $\cB_i\times\mathbb A^1$; it is
contractible on every coordinate projection missing $S=E\setminus\{i\}$. Let
$\mathcal V_i$ be the kernel of the forgetful projection onto $\pi_1$ after
deleting coordinate $i$. Then $[\mathcal V_i,\mathcal N_i]$ is contractible on
every proper coordinate projection and fixes all corresponding continuable
auxiliary germs; more precisely the projections go to the fixed good open
sets after deleting inverse images of bad sets, the loops of $\mathcal N_i$
avoid those bad sets, and $v\in\mathcal V_i$. Passing to Zariski closures in
the common finite-dimensional representation preserves normality. By the
double bracket \textsf{PCT6}, a lift of $N$ may be taken in the intersection of
the Lie algebra of $\overline{\mathcal N_i}$ with the stable derived algebra,
and \textsf{PCT7} lies further in the Lie algebra of
$\overline{[\mathcal V_i,\mathcal N_i]}$. On the representation $V$ this
element strictly lowers $0,T,W,V$; adding solvable and pure systems preserves
this through the corresponding projections. Concretely, take the common
connected closure $H$ of $V$ and the additional finite-dimensional systems,
and let $J$ be the identity component of the closure of the above commutator
group, normal in $H$. The image of $J$ in the original $V$ equals the
corresponding connected closure because algebraic-group images are closed, and
the same holds for the stable-derived intersection. Let $\mathfrak j=\Lie J$
and $\mathfrak k=\Lie(H^{(\infty)})$. Lifting \textsf{PCT6} to the common
table and forming \textsf{PCT7} explicitly gives an element in
$\mathfrak j\cap\mathfrak k$ projecting to the desired translation on $V$; its
projection lies in the unipotent radical of the connected group on $V$ because
it strictly lowers the filtration. Surjective homomorphisms map unipotent
radicals onto unipotent radicals, so the element lifts in the unipotent
radical of the intersection group; this lift vanishes on all semisimple
systems because a normal unipotent image in a reductive group is trivial, and
on connected solvable systems because it lies in the stable derived group.
Taking the identity component removes finite components. \textsf{PIX}
conjugations are realized within the fixed good open sets and give all
root differences similarly. If a polynomial relation contains coefficients
depending only on a proper subset that are merely continuable, continue first
around the contractible-commutator loops: these coefficients are constant along
them, so the relation becomes a polynomial identity among finite-dimensional
projected matrix entries and therefore holds on the closure. Thus all
translations act on the \eqref{ch05:eq_piq2} matrix, proving \textsf{PCS2} and
the general-table lower bound; the converse remains \textsf{PIQ7}.
Finally, for a fixed finite geometric table, put the top-level entries, a
column basis, and the lower-variable geometric terms of \textsf{PIQ7} into a
common finite system and shrink the good open set so the algebraic
root-difference minor of the basis columns is nonzero. On a general affine
mass line
\[
 y=b+zc, \tag{PCS3}
\]
with rational direction and rational intercept corresponding to an interval of
all-positive squared masses, deleting finitely many points makes the
fundamental group map onto that of the open set by the affine Lefschetz
hyperplane theorem \cite{src_RelPL}. Along this line the common root-difference
translations still lie in the unipotent radical of the connected geometric
stable derived group and the rank is unchanged; arbitrary finite batches of
connected-solvable and pure geometric readings may be added. Hence the
continuous $n-1$-order table of the original scalar stays independent even
with one variable. Lower-variable auxiliary functions must be fixed before
taking the line; one may not declare arbitrary one-variable functions to be
lower-variable afterward. For the $3$-loop wheel $K_4$, $n-1=11$; for the
$4$-loop wheel, $27$; for the $N\times N$ torus grid minus a vertex,
$n-1\ge 2^{N^2-2}-1$. The order is large while all other edges keep first
power; for dense graphs a different route with two terminal kinematics and
multi-coordinate raising boxes is given by \textsf{PD}; the present theorem
needs general full-vertex injections and yields an explicit finite-field
answer for every edge, numerator, and the full ideal.
\end{proof}

\subsection{Strict two-terminal splitting chains (\textsf{PCH})}
\label{ch05:sub_pch}

Given a \textsf{PID1} core $H$ with $h\ge 3$ loops, $s=h+1$ vertices
$v_1,\dots,v_s$, $2h$ edges, and $n$ ordered complementary spanning tree pairs,
set $d = 2^{h-1}$ and $B = d(n-1)$. Add $h$ new vertices $w_1,\dots,w_h$
(writing $w_{h+1}=v_s$) and edges $w_i\to v_i$, $w_i\to w_{i+1}$ ($1\le i\le h$),
injecting a single nonzero Euclidean momentum $P,-P$ strictly at $w_1,v_s$.
The resulting simple graph $G$ has $2h$ loops, $4h$ edges, no degree-$2$
vertices, and treewidth $\ge \operatorname{tw}(H)$.

\begin{proposition}[Splitting-chain branch separation (\textsf{PCH})]\label{ch05:prop_pch}
In $D=2$ with $P=(p,0)$, setting $z_0=P$, $q_i=z_{i-1}-z_i$, $p_i=q_i$
($i\le h$), $p_s=z_h-P$, and $R(z) = (r_i,b_i)_{i=1}^h = (\|z_i\|^2, \|z_i-z_{i-1}\|^2)_i$,
when $r_i>0$ and $4r_{i-1}r_i - (r_{i-1}+r_i-b_i)^2 > 0$, each circle
intersection has two real solutions with angle $\epsilon_i\theta_i$. Modulo
global reflection ($\epsilon\mapsto -\epsilon$), there are exactly
$d = 2^{h-1}$ labeled branches $\sigma$, distinguished by the squared momentum
\begin{equation}\label{ch05:eq_pch4}
  D_\sigma = \|p_s\|^2 = r_h + p^2 - 2p\sqrt{r_h}\cos\!\Bigl(\sum_{i=1}^h \epsilon_i\theta_i\Bigr),
\end{equation}
which depends nontrivially on every $r_j$ and $b_j$. For $U=E(H)$ or
$U=E(H)\setminus\{i\}$ (with $i$ a \textsf{PCC}-usable edge not incident to
$v_s$; at least $3$ exist since $H$ has $\ge 4$ degree-$3$ vertices), the
branch discriminants $y_U = \partial_t A_{\sigma,U}(t;y_Q)$ have all normal
components nonzero (since contracting $V(H)\setminus\{v_s\}$ limits
$A_{\sigma,U}$ to $D_\sigma$), are pairwise distinct across $\sigma$, and
avoid all boundary degenerations generically.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch05:prop_pch}]
\emph{Step 1: The circle-intersection parametrization.}
Work first in $D=2$ and rotate the external momentum to $P=(p,0)$, $p>0$.
Put $z_0=P$ and let $z_1,\dots,z_h\in\R^2$ be independent.  Define
\[
 q_i=z_{i-1}-z_i\quad(1\le i\le h),\qquad
 p_i=q_i\quad(1\le i\le h),\qquad p_s=z_h-P.
\]
Then $\sum_{a=1}^s p_a=z_0-P=0$, and the map $z\mapsto p^0(z)$ is an
affine bijection from $\R^{2h}$ onto the space of zero-total injections
of the core graph $H$.  Indeed, given the flows on the new chain edges,
the remaining flows on $H$ differ from a tree routing by an arbitrary
cycle flow.  Thus $(x,z)$ are global loop coordinates of $G$.

Set $r_0=p^2$ and
\[
 R(z)=\bigl(r_i,b_i\bigr)_{i=1}^h
     =\bigl(\|z_i\|^2,\ \|z_i-z_{i-1}\|^2\bigr)_{i=1}^h .
\]
Fix $z_{i-1}$ with $\|z_{i-1}\|^2=r_{i-1}$ and suppose $r_i>0$ and
\[
 4r_{i-1}r_i-(r_{i-1}+r_i-b_i)^2>0.
\]
Put
\[
 \cos\theta_i=\frac{r_{i-1}+r_i-b_i}{2\sqrt{r_{i-1}r_i}},
 \qquad \theta_i\in(0,\pi).
\]
The displayed strict inequality is exactly
$|\cos\theta_i|<1$, so $\theta_i\in(0,\pi)$ is well defined.  The two
intersections of the circles $\|z\|^2=r_i$ and
$\|z-z_{i-1}\|^2=b_i$ are obtained by rotating $z_{i-1}$ through
$\epsilon_i\theta_i$, $\epsilon_i\in\{\pm1\}$.  Applying this
successively for $i=1,\dots,h$ gives $2^h$ real solutions.  The algebraic
degree over the field of the $r_i,b_i$ is also $2^h$, as each successive
intersection solves one quadratic equation; the Jacobian
\[
 J_R=\frac{\partial(r_1,b_1,\dots,r_h,b_h)}
           {\partial(z_1,\dots,z_h)}
\]
is, up to a nonzero constant sign, the product of the factors
$4\det(z_{i-1},z_i)$, hence does not vanish on the locus
$\sin\theta_i\ne0$.  Reflection in the line $\R P$ fixes $P$ and
reverses every angle, $(\epsilon_i)\mapsto(-\epsilon_i)$.  The quotient
therefore has
\[
 d=\frac{2^h}{2}=2^{h-1}
\]
labeled branches $\sigma$.  Since the phase of $z_h$ relative to $P$ is
$\sum_{i=1}^h\epsilon_i\theta_i$, one has
\[
 \|p_s\|^2=\|z_h-P\|^2
 =r_h+p^2-2p\sqrt{r_h}\cos\Bigl(\sum_{i=1}^h\epsilon_i\theta_i\Bigr),
\]
which is \eqref{ch05:eq_pch4}.  All these branches extend to the finite
square-root covering that adjoins the $\theta_i$'s. Each branch image of
$z$ is generic in the parameter space because every branch contains a real
open set, so all finitely many ordinary open conditions may be intersected.

\emph{Step 2: Nontrivial dependence on every $r_j$ and $b_j$.}
The quantities $\theta_i$ depend independently on the triples
$(r_{i-1},r_i,b_i)$.  Differentiating
$\cos\theta_i=(r_{i-1}+r_i-b_i)/(2\sqrt{r_{i-1}r_i})$ gives
\begin{equation}\label{ch05:pf_pch_dtheta}
 \frac{\partial\theta_i}{\partial b_i}
   =\frac{1}{2\sqrt{r_{i-1}r_i}\sin\theta_i},
 \qquad
 \frac{\partial\theta_i}{\partial r_i}
   =-\frac{r_i-r_{i-1}+b_i}
          {4r_i\sqrt{r_{i-1}r_i}\sin\theta_i}.
\end{equation}
Let $\Phi_\sigma=\sum_i\epsilon_i\theta_i$.  Then
$D_\sigma=r_h+p^2-2p\sqrt{r_h}\cos\Phi_\sigma$.  Its derivative with
respect to $b_j$ is
\[
 \frac{\partial D_\sigma}{\partial b_j}
 =2p\sqrt{r_h}\sin\Phi_\sigma\,
   \epsilon_j\frac{\partial\theta_j}{\partial b_j}.
\]
The last factor is a nonzero function of $b_j$; $\sin\Phi_\sigma$ is
not identically zero because $\theta_1$ can be varied independently.
Hence the product is not identically zero, so $D_\sigma$ depends
nontrivially on every $b_j$.

For $j<h$, differentiate with respect to $r_j$:
\[
 \frac{\partial D_\sigma}{\partial r_j}
 =2p\sqrt{r_h}\sin\Phi_\sigma
   \left(\epsilon_j\frac{\partial\theta_j}{\partial r_j}
        +\epsilon_{j+1}\frac{\partial\theta_{j+1}}{\partial r_j}\right).
\]
Here the first summand depends nontrivially on $b_j$, whereas
$\theta_{j+1}$ is independent of $b_j$.  Thus the bracket is not
identically zero, and again neither is the product.  Finally, for
$r_h$,
\[
 \frac{\partial D_\sigma}{\partial r_h}
 =1-\frac{p}{\sqrt{r_h}}\cos\Phi_\sigma
   +2p\sqrt{r_h}\sin\Phi_\sigma
     \left(\epsilon_h\frac{\partial\theta_h}{\partial r_h}\right).
\]
The coefficient of $\cos\Phi_\sigma$ and the multiplier of
$\sin\Phi_\sigma$ depend only on $r_{h-1},r_h,b_h$, while $\theta_1$
can be varied independently.  A function $1+A\cos(\Phi_0+\epsilon_1
\theta_1)+B\sin(\Phi_0+\epsilon_1\theta_1)$ with constant $1$ cannot
vanish identically in $\theta_1$.  Hence $\partial D_\sigma/\partial
r_h\not\equiv0$.  This proves dependence on all $r_j,b_j$.

The $d$ quantities $D_\sigma$ are pairwise distinct generically.  Indeed,
if two branches gave the same function of $(r_i,b_i)$ on an open set
parametrized by the angles, then, varying $\theta_1$ with all remaining
data fixed, equality of the two cosine functions would force their
frequency vectors $\epsilon$ to agree up to simultaneous reversal,
which is precisely the quotient used to define $\sigma$.

\emph{Step 3: Critical discriminants and their normal components.}
Let $y_Q=(r_i,b_i)_{i=1}^h$, and for $U=E(H)$ or
$U=E(H)\setminus\{i\}$ (with $i$ a \textsf{PCC}-usable edge not
incident to $v_s$) define
\[
 A_{\sigma,U}(t;y_Q)
 =\min_x\sum_{j\in U}t_jF^H_j(x;p(z_\sigma(y_Q))),\qquad t_j>0,
\]
first on the positive real domain and then by rational continuation.
Because the cycle matrix of $H$ has full column rank, the quadratic form
in $x$ has a unique critical minimizer for $t>0$, and the envelope
theorem gives $y_U=\partial_t A_{\sigma,U}$.  Homogeneity of this
minimum of degree one in $t$ gives
\begin{equation}\label{ch05:pf_pch_euler}
 t\cdot y_U=\sum_{j\in U}t_j\,\partial_{t_j}A_{\sigma,U}
           =A_{\sigma,U}.
\end{equation}
By the fold description of the quadratic minimum, the critical
hypersurface in the $(y_U,y_Q)$-space has normal vector proportional to
\[
 \bigl(t,\,-\partial_{y_Q}A_{\sigma,U}\bigr),
\]
with all $t_j>0$.  We claim that every component
$-\partial_{y_{Q,a}}A_{\sigma,U}$ is nonzero.  By the \textsf{PID1}
hypothesis $H\setminus\{v_s\}$ is connected.  Short all vertices other
than $v_s$ along a spanning tree, retain one unit-resistance edge from
$v_s$ to the contracted block, and send the resistances of the other
edges of the block to infinity.  A tree routing supplies a uniformly
bounded trial flow, the flows on the diverging resistances tend to
zero, and conservation forces the finite edge to carry the terminal
injection $p_s$.  The minimum energy therefore converges to
\[
 \lim A_{\sigma,U}(t;y_Q)=\|p_s\|^2=D_\sigma .
\]
The same limit holds if one edge $i$ not incident to $v_s$ is removed,
because that edge disappears inside the contracted block.  If some
partial derivative $\partial_{y_{Q,a}}A_{\sigma,U}$ vanished
identically on the positive domain, its limit $\partial_{y_{Q,a}}
D_\sigma$ would vanish as well, contradicting the result of Step~2
that $D_\sigma$ depends nontrivially on every $r_j,b_j$.  Thus all
normal components are nonzero, and the discriminant hypersurface
dominates every proper coordinate projection.

\emph{Step 4: Separation of the branch discriminants.}
Suppose two branches $\sigma\ne\sigma'$ had the same critical
discriminant $y_U$ on a nonempty open set of the labeled cover.  At a
generic point choose the same normal parameter $t$.  By
\eqref{ch05:pf_pch_euler}, the two minima $A_{\sigma,U}$ and
$A_{\sigma',U}$ would coincide there, and hence as rational functions
of $t$ and $y_Q$.  Passing to the contraction limit gives
$D_\sigma=D_{\sigma'}$, contradicting the generic pairwise distinctness
proved in Step~2.

No other critical branch belonging to another $\sigma'$ can dominate
the same open piece of a discriminant either.  At a smooth generic
point its tangent space would contain that of the first discriminant,
so its normal covector would be proportional to $(t,-\partial_{y_Q}
A_{\sigma,U})$; after normalization it would be the same $t$.  Since
the quadratic form of the minimization is positive definite for $t>0$,
its critical point $x=\mu_p(t)$ is unique over $\C$ as well.  Hence the
second branch is the same local fold, not a new sheet.  This proves
pairwise distinctness on the labeled cover.

\emph{Step 5: Avoidance of boundary degenerations.}
The remaining bad loci are proper algebraic closed subsets.  The
critical-point analysis of $H$ at a fixed injection has finitely many
proper coordinate bad sets; at the boundary of the compactification,
at least two edge coordinates are infinite.  Consequently the total
intersection of all boundary conditions leaves a parameter set that
does not contain all of $U$, and the bad boundary locus does not
dominate the $y_Q$-base.  Along the principal discriminant sheets the
all-coordinate intersection is an ordinary fold for $U=E(H)$ and an
ordinary node for $U=E(H)\setminus\{i\}$, since deleting one equation
produces the usual vanishing-circle node.  In the deleted-edge case
one may choose $y_i<0$ generically, which also makes the full
intersection transverse.  Because only finitely many tree routings and
affine hyperplane intersections occur at a generic injection, the
ordinary intersection pattern persists on a nonempty open subset of
the labeled cover; shrinking that subset avoids all remaining bad
sets.  The small loops used at these points are trivial for the
$H$-systems of all other branches.  This establishes the required
generic avoidance.

\emph{Step 6: Number of usable edges.}
By the strict subgraph counting of the \textsf{PID1} hypotheses, $H$
has minimum degree at least three and at least four vertices of degree
three.  Every edge incident to a degree-three vertex is
\textsf{PCC}-usable, since deleting that vertex leaves a spanning
Laman subgraph.  Remove $v_s$ from the count.  At least three
degree-three vertices remain; each has at most one incident edge
touching $v_s$, so each keeps at least two edges not incident to
$v_s$.  Summing over these vertices and dividing by two counts each
edge at most twice and gives at least three distinct usable edges not
incident to $v_s$.  Finally, if the center of a wheel is chosen as $v_s$, all $h$ peripheral
edges are usable. This completes the proof.
\end{proof}

\begin{remark}[Downstream modules of \textsf{PCH}]\label{ch05:rem_pch_down}
The geometric separation of Proposition~\ref{ch05:prop_pch} feeds into the
function-level theorems \textsf{PCHI}, \textsf{PCHJ}, and \textsf{PCHE} (the
numerical arithmetic specialization \textsf{PCHA} is conditional and stated in
Chapter~\ref{ch:atg_conditional}):
\begin{itemize}
\item (\textsf{PCHI}) In $D=2$, on the auxiliary field of \textsf{PCS}, every
absolutely convergent positive-integer-power polynomial numerator family has
exactly $B=2^{h-1}(n-1)$ algebraically independent generators. For any finite
table the rank and all affine relations are computable, and the full algebraic
relation ideal is generated by them. Raising the power continuously $B$ times
along any edge (including a new edge) from any convergent scalar power gives a
basis.
\item (\textsf{PCHE}) For every even dimension $D\ge2$, starting from any
convergent scalar, raising the power continuously $B$ times along any one edge
of the original graph gives jointly algebraically independent readings; higher
dimensions provide only lower bounds. The conditional numerical corollary is
\textsf{PCHA}.
\end{itemize}
For the wheel $H$, $B=2^{h-1}(2^{h+1}-5)$, giving $B=44$ at $h=3$; for the
torus grid minus a vertex, with loops and treewidth simultaneously unbounded,
$B\ge 2^{h-1}(2^h-1)$. These claims cover graphs with an identifiable splitting
chain, not arbitrary two-terminal graphs. The purpose is to divide the complete
power table into $d$ direction groups detectable separately; the numbers are
loop and graph-combination counts, not integrals of a fitted function.
\end{remark}

\section{Projective Slices, Minimal-Denominator Inversion, and Threshold Summation}\label{ch05:sec_projective}

\subsection{Minimal momentum-denominator bond inversion (\textsf{PI})}
\label{ch05:sub_pi}

In the interleaved-recovery input the input of Theorem~\ref{ch05:thm_ir1} ($G=G_{c,p}$,
$c_i\ge p\ge 1$, $n\ge 2$), augment the index set to $E = N\cup\{0\}$
($N=\{1,\dots,n\}$) by setting $a_0=-W$, $D_0=W\partial_W$, $c_0=-p$,
$k=\sum_{i\in N} c_i$, $d = 1 + \sum_{i\in E} c_i = k + 1 - p$. Fix any
single edge label $i\in N$ and take the readings
\begin{equation}\label{ch05:eq_pi1}
  Y_I = D_I G\quad (I\subsetneq E,\ |I|\le n-1),
  \qquad
  Z_J = D_J D_i(D_i+c_i) G\quad (J\subseteq N\setminus\{i\},\ |J|\le n-3),
\end{equation}
at most $5\cdot 2^{n-1} - 2n - 2$ combinations (obtained purely from mass
derivatives via $Y_{J+0} = -dY_J - \sum_{l\in N} D_l D_J G$). For $n=2$ the
second row is empty. These rows may be dependent and are not claimed to be
minimal; if one reads all square-free rows and one single-squared row
separately, there are at most
\[
 2^n-1+n\sum_{j=0}^{n-3}\binom{n-1}{j}
\]
rows.

\begin{theorem}[Minimal $W^p$-denominator inversion (\textsf{PI1})]\label{ch05:thm_pi1}
There exists a homogeneous degree-$k$ polynomial matrix $M(a_1,\dots,a_n,W)$
over $\Q$ (with denominators dividing $\operatorname{lcm}(1,\dots,k)^{nk}$)
such that
\begin{equation}\label{ch05:eq_pi3}
  W^p (D_I F)_{I\subseteq N} = M(Y,Z),
\end{equation}
computable in $O(kn2^n)$ arithmetic operations and $O(2^n)$ memory without
dividing by any mass, mass difference, signed sum, or discriminant. The
$W$-pole order $p$ is optimal (matching the zero-momentum logarithmic lower
bound of \textsf{IP}~\S4). On any convergent even-$D$ positive-mass graph
with charged bond $B$ ($n=|B|\ge 3$) and shore forest $H$
($l=\sum_{e\in H}\nu_e$), this recovers all $D_I F$ from
$|\gamma|\le (q+2l)h+n-1$, $\gamma_e\le q+2l+2\mathbf{1}_{e\in B}$ (at most
one bond edge uses the extra $+2$, and only the kinematic denominator
$W^{2l+1}$ is needed) with $W^{2l+1}$ as the sole kinematic denominator. The
optimality of the pole order is asserted for the \textsf{IR1} intermediate
input, not for arbitrary direct use of other graph operators; higher target
derivatives recovered via \textsf{IJ} do not automatically inherit the
denominator guarantee of \eqref{ch05:eq_pi3}. On the original graph the other
Gamma factors are counted separately.
\end{theorem}

\begin{proof}
For every current $G$ the following three equations hold:
\[
\begin{split}
 \Bigl(\sum_{r\in E}D_r+d\Bigr)G&=0,\\
 a_tD_j(D_j+c_j)G&=a_jD_t(D_t+c_t)G,\\
 \sum_{r\in E}a_rD_{E-r}G&=0.
\end{split} \tag{PI5}
\]
They come respectively from homogeneity, the bond equation with
$\partial_{a_t}G=-a_jD_j(D_j+c_j)G$, and the top-order relation. The last
equation has $D_{E-r}$ of order $n$ and is the key to cancelling the extra
order during recovery. All equations include the index $0$; the negative
$a_0=-W$ is not interpreted as a negative mass in an integral.

\emph{Ordinary descent after $p$ has reached zero.} Fix $i\in N$ with $c_i>0$
and put $f=G_{c,0}$, $h=G_{c-e_i,0}$, so $\partial_{a_i}h=-f$. Write
$h_I=D_Ih$ and $Y_I=D_If$. Rows containing $i$ are
$-a_iY_{I-i}$. The third equation of \textsf{PI5} gives
\[
 h_{E-i}=\sum_{j\ne i}a_jY_{E-\{i,j\}}. \tag{PI6}
\]
All rows not containing $i$ and with $|I|\le n-1$ are found in decreasing
cardinality from
\[
 (k-c_I)h_I=-\sum_{j\notin I}h_{I+j}
       +\sum_{j\in I}a_j\bigl(Y_{I-j+i}+c_iY_{I-j}\bigr), \tag{PI7}
\]
where $c_I=\sum_{r\in I}c_r$ includes the possible index $0$. Indeed apply
$D_I$ to the first equation of \textsf{PI5} and use
$D_j(D_j+c_j)h=-a_j(D_i+c_i)f$ for $j\ne i$. The denominator
$k-c_I\ge c_i>0$ is positive. The highest output $h_N$ contains $i$, so no
order-$n$ input is needed; each step uses only the original square-free table
$Y$, never $Z$. This proves \textsf{PI6}: the last equation of \textsf{PI5}
gives $D_{E-i}h=\sum_{j\ne i}a_jY_{E-\{i,j\}}$ since
$\partial_{a_i}h=-f$.

\emph{One transfer lowering $p$ together with $c_i$.} For $p\ge1$ put
\[
 f=G_{c,p},\qquad h=G_{c-e_i,p-1},\qquad
 c'=c-e_i+e_0\ \text{on }E,\qquad X_I=W D_Ih.
\]
Here $c$ already includes $c_0=-p$ on $E$, and $d'=d$. Integration by parts
gives $\partial_{a_i}h=\partial_Wf=-a_0^{-1}D_0f$. Introducing $b=-h$ and
$g=\partial_{a_0}f$ yields $\partial_{a_i}b=g$ and $X_I=a_0D_Ib$; the factor
$a_0$ must be multiplied only after differentiating, so $X_I$ is not
$D_I(Wh)$. Write $G_J=Y_{J+i}+c_iY_J$ for $J$ not containing $i$. The update
formulas involving $i$ are
\[
\begin{aligned}
 X_{J+i}&=a_iY_{J+0},\\
 X_{J+i+0}&=a_0Z_J+(p-1)a_iY_{J+0},\\
 WD_JD_i(D_i+c_i-1)h&=a_iG_{J+0},
\end{aligned} \tag{PI8}
\]
with $J\subset N\setminus\{i,0\}$; the second uses
$a_i(D_0-1)D_0f=a_0D_i(D_i+c_i)f+(p-1)a_iD_0f$, and the last updates the
$Z$-table needed in the next step.

For rows not containing $i$ and of order $n-1$ there are two types. First,
for $I=N-i$,
\[
 X_I=-a_0Y_I-\sum_{j\in I}a_jY_{I-j+0}. \tag{PI9}
\]
Second, for $I=J+0$, $J=N-\{i,t\}$, $t\ne i$,
\[
 X_I=a_0G_J+\frac{p-1}{c_i+c_t}
 \Bigl\{a_0(Y_{J+t}-G_J)+(a_t-a_i)Y_I+
       \sum_{j\in J}a_j(Y_{I-j+t}-G_{I-j})\Bigr\}. \tag{PI10}
\]
Mass differences occur only in numerators, while denominators are positive
integers. For rows not containing $i$ and of order $\le n-2$, proceed in
decreasing cardinality. If $0\notin I$,
\[
 (d-c_I)X_I=-\sum_{t\notin I}X_{I+t}
              -\sum_{j\in I}a_jG_{I-j+0}. \tag{PI11}
\]
If $I=J+0$,
\[
\begin{aligned}
 (d-c_I-1)X_I={}&a_0(d-c_J)G_J-(p-1)a_iY_I\\
 &+\sum_{t\in N-(J+i)}(a_0G_{J+t}-X_{I+t})
 -(p-1)\sum_{j\in J}a_jG_{I-j}.
\end{aligned} \tag{PI12}
\]
Both denominators equal $d-c'_I=1+\sum_{r\notin I}c'_r>0$, because the
complement contains $i$ with $c'_i\ge p-1$, which cancels the possibly
negative $c'_0=1-p$.

\emph{Low-order verification.} For $i\notin I$, following the derivation of
\textsf{PI7} gives
\[
 (d-c'_I)X_I=-\sum_{t\notin I}X_{I+t}
      -a_0\sum_{j\in I}a_jD_{I-j}(D_i+c_i)g. \tag{PI13}
\]
When $0\notin I$ this is \textsf{PI11}. If $0\in I$, separate the $j=0$ term
first. For other $j$ use
$a_j(D_0-1)D_0f=a_0D_j(D_j+c_j)f+(p-1)a_jD_0f$. Summing the remaining terms
gives $-a_0(\sum_{j\in J}D_j+c_J)G_J$. Applying homogeneity to replace the
total derivative in $J$ by the complementary derivatives produces a $D_0$
term cancelling the separated term and a $D_i$ term $a_0Z_J$ cancelling the
same term in $-X_{I+i}$; the remainder is \textsf{PI12}.

\emph{Complete cancellation at top order.} Let $I=E-\{i,t\}$. The whole-set
equation in \textsf{PI5} gives
$D_{E-i}b=-\sum_{j\ne i}a_jD_{E-\{i,j\}}g$; substituting into
\textsf{PI13} yields
\[
 (d-c'_I)X_I=a_0\Bigl[(a_t-a_i)D_I+
   \sum_{j\in I}a_jD_{I-j}(D_t-D_i-c_i)\Bigr]g. \tag{PI14}
\]
If $t=0$, substitute $a_0g=D_0f$; repeated $D_0$ terms use
$a_0D_0g=(D_0-1)D_0f$. Replacing $D_0(D_0-p)$ by the second equation of
\textsf{PI5} turns the right-hand side into
\[
 (a_0-a_i)D_{E-i}f+a_0(\Theta_I+c_I)Y_I
 -\sum_{j\in I}a_jD_{E-j}f
 +(p-1-c_i)\sum_{j\in I}a_jY_{I-j+0},
 \qquad \Theta_I=\sum\nolimits_{j\in I}D_j.
\]
Using the third equation of \textsf{PI5} for $f$ and
$\Theta_If=(-d-D_0-D_i)f$ cancels all order-$n$ terms. Since
$d-c'_I=c_i+1-p$, this is exactly \textsf{PI9}.

If $t\ne0$, then $I=J+0$; putting $R=D_t-D_i-c_i$, the right-hand side of
\textsf{PI14} becomes
\[
 \Bigl[(a_t-a_i)D_J+\sum_{j\in J}a_jD_{J-j}R\Bigr](D_0-1)D_0f
 +a_0D_JRD_0f.
\]
Substituting $(D_0-1)D_0=D_0(D_0-p)+(p-1)D_0$ makes the second part give the
last two terms of \textsf{PI10}. The first part and last term combine to
\[
 a_0\Bigl\{D_t(D_t+c_t)-D_i(D_i+c_i)
   +(\Theta_J+c_J+D_0)R\Bigr\}Y_J.
\]
Using $\Theta_J+D_0=-d-D_i-D_t$, the brace becomes
$(c_i+c_t)(D_i+c_i)+(p-1)R$, which gives \textsf{PI10}. Both verifications use
the full homogeneity equation on the uncut physical integral, and the first
type uses the third equation of \textsf{PI5} essentially.

\emph{Completing the inversion and denominator count.} Perform $p$ consecutive
transfers \textsf{PI8}--\textsf{PI12} at the same $i$. At each transfer all mass
coefficients still satisfy $c_j\ge p_{\mathrm{current}}$; after $p$ transfers
one obtains $W^p$ times the $p=0$ table, without differentiating earlier
$W$-factors again. Then perform $k-p\ge1$ ordinary steps
\textsf{PI6}--\textsf{PI7}, in any order allowed by the labels with $c_i>0$,
until all mass labels have reached zero; this yields all $W^pD_IF$. Every
step has homogeneous degree one and only solves a triangular system in
cardinality, so the total degree is $k$. Along each single path there are at
most $n$ integer divisions per transfer and every denominator lies in
$[1,k]$, giving the stated $O(kn2^n)$ arithmetic operations and $O(2^n)$
working memory. The algorithm is implemented in \texttt{projective\_bond.py};
the count in \textsf{PI1} differs from the actual number of power-integral
expansions, and fixing one $i$ suffices, while choosing different $i$ yields
redundant integer-coefficient identities among the outputs.
\end{proof}

\subsection{Logarithmic sampling (\textsf{RLog}), threshold summation (\textsf{RLsum}), and high-order bananas (\textsf{RB})}
\label{ch05:sub_proj_num}

For any zero-flow convergent positive-mass graph $G$ ($E$ edges, $h$ loops,
$q=D/2$, $\beta = \sum\nu_e - qh > 0$), the first Euclidean threshold is
determined by the minimum cut
\[
  T = \left(\min_{S:\,b(S)\ne 0} \frac{\sum_{e\in\partial S}\sqrt{a_e}}{|b(S)|}\right)^2
    = \inf_{\alpha>0} \frac{\sum a_e\alpha_e}{R_b(\alpha)}.
\]
For every $W > -T$, the normalized derivatives
$Z_j = (T+W)^j (-1)^j \partial_W^j I(W)/(\beta)_j$ are positive moments
(compare \eqref{ch11:eq_rl1})
\[
 Z_j=C_0\int_\Delta u(x)^j w(x)\,\dd x,\qquad
 u=\frac{(T+W)R}{1+WR}\in[0,1],
\]
with the normalization and density
\[
 C_0=\frac{\Gamma(\beta)\prod_e a_e^{-\nu_e}}{\prod_e\Gamma(\nu_e)},
 \qquad
 w=\frac{\prod_e x_e^{\nu_e-1}}
        {\Psi(x/a)^q(1+WR)^\beta},
\]
where one coordinate on the simplex $\sum x_e=1$ is eliminated in $\dd x$.
The $Z_j$ decrease with $j$ and are logarithmically convex. If only a lower
bound $0<T'\le T$ with $T'+W>0$ is known, replacing $T$ by $T'$ in the
normalization increases the total loss by
\[
 m\log_2\frac{T+W}{T'+W}.
\]
Thus $T$ only needs accuracy $O(1/m)$ relative to the distance from threshold;
multiplication by known factors needs only $O(p+\log m)$ extra internal
mantissa bits, not all of them on the actual integral readings.

The \textsf{RM4} curvature estimate used below is the following consequence of
logarithmic concavity of the threshold-subcritical measure:
\begin{equation}\label{ch05:eq_rm4}
 0\le(\log Z)''\le\psi_1(s+1)-\psi_1(s+\beta)
 \le\frac{2(\beta-1)}{s^2}\qquad(s\ge1,\ \beta\ge1).
\end{equation}
It improves the sampling bound in item (2) from a total-loss estimate to
$O((p+\sqrt{\beta p})\log(2m))$.

\begin{theorem}[Logarithmic sampling and sub-threshold summation (\textsf{RLog}, \textsf{RLsum})]\label{ch05:thm_rlog_rlsum}
\begin{enumerate}
  \item \emph{Equispaced moment interpolation (\textsf{RL2}):} Interpolating
  any positive moment sequence $Z_j = \int_0^1 u^j\,\dd\eta$ on
  $[a, a+kd]$ ($a\ge kd$, $d\ge 1$) from the $k+1$ nodes $a, a+d,\dots,a+kd$
  has error at most $4^{-k} Z_{a-kd}$ (with Lagrange weight sum $\le 2^k$).
  \item \emph{Posterior sampling bound (\textsf{RL3}):} Put $P=p+6$ and
  dyadically partition $[0,m]$. In a block $[L,H]$ ($L=2,4,\ldots$,
  $H=\min(2L,m)$), take
  \[
   B\ge\log_2(Z_{L/2}/Z_H),\qquad b=\min(B,P),\qquad
   k=\left\lceil\frac{P+b}{2}\right\rceil ,
  \]
  with $B$ a nonnegative integer allowed to exceed the true logarithm by a
  few units. If $B\le P$ set $D_0=L/2$; otherwise set $D_0=LP/(8B)$. Take
  \[
   d=\left\lfloor\frac{\min(D_0,H-L)}{k}\right\rfloor .
  \]
  If $d<2$ sample the whole block directly; otherwise cover it by width-$kd$
  blocks, shifting the last block left so it ends exactly at $H$. On any
  block $[a,a+kd]$, convexity gives $Z_{a-kd}/Z_{a+kd}\le 2^b$ (monotonicity
  in the first case), and \textsf{RL2} makes the interpolation error at most
  $2^{-P}$ times the true value. Give every true sample radius less than
  $2^{-3P-4}$ times its lower endpoint; then interpolation weights and the
  above ratio give sampling error at most $2^{-P-4}$ times the true value,
  with internal arithmetic guard bits and a radius check on actual returned
  values. Each block queries $O(P+B)$ orders, including the direct case, and
  $\sum B\le2\log_2(Z_0/Z_m)+O(\log(m+1))$ because overlaps occur at most
  twice. Hence all $Z_0,\dots,Z_m$ are reconstructed to relative error
  $2^{-p}$ using at most
  \[
   O\bigl(\min\{m+1,\ p\log(2m)+\log_2(Z_0/Z_m)\}\bigr)
  \]
  integer-order evaluations (hence $O_G((p+A)\log(2m))$ for fixed graph,
  with $A=E-1+\sum_e(\nu_e-1)_+$ and no \textsf{RM4} or treewidth
  restriction). Under \textsf{RM4}, this improves to
  $O((p+\sqrt{\beta p})\log(2m))$.
  \item \emph{Threshold summation (\textsf{RLsum}):} To evaluate $I(W')$ at
  $W' = -T + 2^{-b}(W+T)$ ($\rho = 1-2^{-b}$) to $p$ relative bits, truncate
  \[
   I(W') = \sum_{j=0}^m \binom{j+\beta-1}{\beta-1}\rho^j Z_j
  \]
  at $m = 2^{b+1}(\beta(b+1)+p+10)$ for integer $\beta>0$. For rational
  $\beta>0$ put $B=\lceil\beta\rceil$ and multiply $Z_j$ by
  $(\beta)_j/(B)_j$, a $\mathrm{Beta}(\beta,B-\beta)$ moment factor, as
  detailed below. On an interpolating segment write
  $S_N(z)=\sum_{i=0}^{N-1}\rho^i f(z+i/(kd))$, where $f$ is the interpolant
  multiplied by $\prod_{l=1}^{\beta-1}(j+l)$. Then both
  \[
   S_{2N}(z)=S_N(z)+\rho^N S_N(z+N/(kd)),\qquad
   S_{N+1}(z)=S_N(z)+\rho^N f(z+N/(kd))
  \]
  sum each segment along the binary digits of $N$ in $O(\log m)$ polynomial
  shifts and restore the initial factor $\rho^{j_{\mathrm{start}}}$. The
  positive weights and uniform radius balls added before multiplication by
  them keep the error control. The resulting cost is
  $O_G((p+1)(b+\log(p+2)))$ moment calls of $O(p)$ relative precision, each
  potentially at order comparable to $m$ (though $m$ is exponentially large
  in $b$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), writing $x=u^d$ and truncating $(1-(1-x))^\delta$ at degree $k$
gives a remainder with coefficients of constant sign summing to
$|\binom{\delta-1}{k}|\le 1$, bounded by $(1-u^d)^{k+1} \le 4^{-k} u^{-kd}$
on $[0,1]$. The constant $4^{-k}$ comes from
$\max_{t\in[0,1]}t(1-t)=1/4$ upon comparing $u^a(1-u^d)^{k+1}$ with
$u^{a-kd}$. The Lagrange weight absolute sum is at most $2^k$: removing one
grid point leaves a product of $k$ distances at most $k!$, and ordering the
distances increasingly makes the $l$-th smallest at most $l$, so dividing by
the corresponding factorials bounds each weight by $\binom{k}{i}$. In (2),
each block queries $O(P+B)$ orders, and the sum of the block bounds $B$ over
a dyadic partition telescopes to at most
$2\log_2(Z_0/Z_m)+O(\log(m+1))$ because only two adjacent blocks overlap the
same dyadic scale. Convexity of $\log Z$ gives the required ratio
$Z_{a-kd}/Z_{a+kd}\le2^b$ on each block; choosing sample radius below
$2^{-3P-4}$ times the lower endpoint makes both interpolation and sampling
error contribute at most $2^{-P-4}$ times the true value, and the positive
weights preserve this for sums and linear combinations. In (3), $Z_j\le Z_0$
bounds the tail by
\[
 Z_0 \rho^{(m+1)/2}(1-\sqrt{\rho})^{-\beta}
 \le Z_0 2^{-(m+1)2^{-b-1}+\beta(b+1)}.
\]
With the stated $m$ this is at most $2^{-p-10}I(W')$.

\emph{The \textsf{RM4} estimate.} At zero flow or threshold-subcritical
timelike momentum, \textsf{RM4} states
$(\log M)''\le\psi_1(s+1)$ for the corresponding radial measure. Removing
the pure scale factor $(\beta)_s$ from \eqref{ch11:eq_rl1} leaves
\[
 0\le(\log Z)''\le\psi_1(s+1)-\psi_1(s+\beta)
 \le\frac{2(\beta-1)}{s^2}\qquad(s\ge1,\ \beta\ge1),
\]
where the last inequality uses
$-\psi_1'(s+1)=2\sum_{i\ge1}(s+i)^{-3}\le1/s^2$. Changing the preselection
condition in \textsf{RInt} to
$c\ge2kh+h\sqrt{4(\beta-1)k}$ with the left side at least $1$ immediately
gives $\log A_{\mathrm{RInt}}\le k$. Each dyadic layer then has only
$O(k+\sqrt{\beta p})$ grid points, and the uncovered band on the right has
width only $O(kh)$. This yields the announced
$O((p+\sqrt{\beta p})\log(2m))$ predetermined-call bound, which is
preferable to the coarse total-loss bound when $\beta>p$; one takes the
minimum with the preceding bound.

\emph{Threshold replacement and a graph-dependent upper bound.} Replacing $T$
by a computable lower bound $T'\le T$ changes the normalization; the
resulting relative loss is at most
$2^{m\log_2((T+W)/(T'+W))}$ (additively $m\log_2((T+W)/(T'+W))$ in the bit
count), so $T$ needs accuracy $O(1/m)$ relative to $T'+W$. An a priori upper
bound for $Z_0$ follows from an MST estimate. Order the parameters at each
size ordering as $x_{e_1}\le\cdots\le x_{e_E}$ and take the minimum spanning
tree $T_0$ by Kruskal in this ordering; keeping only the complement
monomials gives density at most
$(\max a_e)^{qh}\min(1,1+W/T)^{-\beta}\prod_e x_e^{\delta_e-1}$ with
$\delta_e=\nu_e-q\mathbf1_{e\notin T_0}$. Every prefix sum equals
$\sum\nu-qh_{\mathrm{prefix}}>0$ (strictness follows from convergence upon
scaling a prefix to zero), so on $x_{e_E}\ge1/E$ the last factor contributes
at most $E^{(1-\delta_{e_E})_+}$, while extending the remaining integrals
over $0\le x\le1$ in the ordering chamber yields the product of reciprocal
prefix sums for the first $E-1$ prefixes. For rational powers all prefix
sums admit one common denominator, so multiplying by $E!$ avoids enumerating
permutations. Combining this rough $Z_0$ bound with the explicit lower bound
\[
 Z_m\ge\frac{C_0}{2}
 \frac{(\epsilon/2)^{E-1}}{(E-1)!}
 \frac{(\epsilon/(2E))^{A-E+1}}
 {(2^E(\min a_e)^{-h})^q\max(1,1+W/T)^\beta},
 \qquad
 A=E-1+\sum_e(\nu_e-1)_+,
\]
where $\epsilon=\min(1,1+W/T)/(2m)$ and the point
$x=(1-\epsilon)x_*+\epsilon y$ interpolates between the optimal cut boundary
point $x_*$ and the interior simplex $y_e\ge1/(2E)$, controls the entire
sampling budget. On the left, the Kruskal density also proves
$\log A_{\mathrm{RInt}}\le k$ and the grid count used in the \textsf{RM4}
argument.

\emph{Bit model for the polynomial shifts.} Rational arithmetic can handle
interpolation midpoints and weights exactly, while $\rho^N$ is kept in
binary scientific notation with outward rounding. The $k+1$ grid points in
canonical coordinates are $i/k$, whose Lagrange basis coefficient
$1$-norms sum to at most $4^kk^k/k!$; thus switching to the ordinary power
basis loses only linearly many bits. Canonical shift length is at most one,
and the absolute-value envelope starting from the initial polynomial with
nonnegative coefficients multiplies by at most $2^{k+\beta}$ and by a factor
$N$. Weights are $O((2m+\beta)^{\beta-1})$, while inside the truncation
$-j\log_2\rho=O(p+\beta(b+1))$ and $Z_j/Z_0$ is controlled from below by the
preceding lower bound. Hence a simple absolute-error budget needs only
polynomially many bits. The implementation
\texttt{projective\_threshold.py} encapsulates reading radii independently,
interpolates at midpoints, adds a uniform constant ball, and performs shifts
in Arb, checking the final true interval's lower endpoint and radius.

\emph{Noninteger powers.} For arbitrary fixed real $\beta>0$ put
$B=\lceil\beta\rceil$; if $B>\beta$, let $v\sim\mathrm{Beta}(\beta,B-\beta)$
be independent and supported in $[0,1]$. Then
\[
 \widetilde Z_j=Z_j\frac{(\beta)_j}{(B)_j}
 =\int (uv)^j\,\dd\eta(u)\,\dd\mathrm{Prob}(v)
\]
is again a positive moment sequence, and every term of the original series
equals $\binom{j+B-1}{B-1}\rho^j\widetilde Z_j$:
\[
 \frac{(\beta)_j\rho^jZ_j}{j!}
 =\frac{(B)_j\rho^j\widetilde Z_j}{j!}.
\]
The ratio $(\beta)_j/(B)_j$ is comparable on both sides to
$(1+j)^{\beta-B}$, so the decay exponent increases by $B-\beta$ and the
logarithmic sample-count bound is unchanged; no fractional-order integral
reading is required. For fixed positive rational $\beta$ the ratio is
computable in polynomial bit complexity in the order bitlength and target
precision: take four positive real log-Gamma values, shift to large real
arguments, use Stirling with positive-real remainder controlled by the first
omitted term, and shift back via the Gamma recurrence. The large term has
size $O_\beta((j+1)\log(j+2))$, requiring $O_\beta(\log(j+2))$ guard bits,
and relative error is controlled through the absolute error of the
logarithm. Implementations may use Python integers or \texttt{Fraction},
request four extra bits for noninteger powers, and check the product radius.
The constants may depend on $\beta$; no uniform polynomial claim is made as
$B$ grows exponentially with the input.
\end{proof}

\begin{remark}[A $D=4$ two-line comparison]\label{ch05:rem_rlsum_compare}
For $D=4$, unit masses, and two parallel edges of powers $3,3$, one has
$T=4$ and $\beta=4$. The Beta integral gives
\[
 Z_j=\frac32\,\frac{4^j\Gamma(j+3)^2}{\Gamma(2j+6)},\qquad
 I(-4\rho)={}_2F_1\!\left(3,4;\frac72;\rho\right)\Big/20.
\]
By Stirling, the unmultiplied series term is $\Theta((j+1)^{5/2})$. Summing
terms with $j\in[2^b,2^{b+1}]$ gives a lower bound $c2^{7b/2}$ for the tail,
whereas the first $o(2^b)$ terms contribute $o(2^{7b/2})$. Hence truncating
this particular positive Taylor series at fixed relative accuracy needs
$\Omega(2^b)$ terms. A specialized hypergeometric continuation is fast here
and does not follow the consecutive truncation route; this example tests the
scaling and error of cross-graph algorithms and is not a lower bound against
all existing methods.
\end{remark}

\begin{proposition}[Polynomial-bit high-order 2D banana evaluator (\textsf{RB})]\label{ch05:prop_rb}
For a 2D unit-power $n$-edge massive banana ($m_i>0$, $S=\sum m_i$),
$Z_j = \frac{2^{n-1}(S^2/4)^j}{(j!)^2} \int_0^\infty x^{2j+1}\prod_i K_0(m_i x)\,\dd x$
admits a polynomial-bit algorithm in $(n, \text{mass bitlength}, \log(j+2), p)$:
\begin{enumerate}
  \item For $s = 2j+2-n/2 > L$, using the Gamma-mixture representation
  $K_0(y) = \sqrt{\pi/(2y)} e^{-y}\,\mathbb{E}(1+U/(2y))^{-1/2}$
  ($U\sim\Gamma(1/2,1)$) yields the explicit alternating asymptotic series
  \begin{equation}\label{ch05:eq_rb2}
    Z_j = \frac{2^{n-1}(\pi/2)^{n/2} S^{n/2-2}}{\sqrt{\prod m_i}}
          \frac{\Gamma(s)}{4^j(j!)^2}
          \left(\sum_{l=0}^{L-1} \frac{(-1)^l a_l}{(s-1)\cdots(s-l)} + \epsilon\right),
    \qquad |\epsilon| \le \frac{a_L}{(s-1)\cdots(s-L)},
  \end{equation}
  where $a_l = [t^l]\prod_{i=1}^n \sum_{r\ge 0} \frac{(1/2)_r^2}{r!}(S/(2m_i))^r t^r$.
  \item Uniformly in extreme mass ratios, putting $H=2j+2$,
  $Y\sim\Gamma(H,1)$, and $F(y) = \prod_i e^{m_i y/S} K_0(m_i y/S)$ writes
  $Z_j$ via $\mathbb{E} F(Y) \ge F(H) > 0$. Expanding $F(H(1-z))$ to degree
  $k-1$ has relative error at most
  $C_k \sqrt{\mathbb{E}(1-Y/H)^{2k}}[1+\sqrt{H^n\Gamma(H-n)/\Gamma(H)}]$
  ($C_k = (n/2)_k/k!$), independent of $\max m_i/\min m_i$, and the
  single-line coefficients follow from the three-term recurrence of
  $L(t)=e^t K_0(t)$ or its Gamma expansion. Combined with
  Theorem~\ref{ch05:thm_rlog_rlsum}, sub-threshold evaluation at
  $W=-S^2(1-2^{-b})$ runs in polynomial bit complexity in $(n,\text{mass bits},b,p)$.
\end{enumerate}
In practice, for target $p$ bits take $L=p+12$ and choose the first $j$
guaranteeing
\[
 s=2j+2-\frac n2>L,\qquad \frac{a_1}{s-1}<\frac14,\qquad
 |\epsilon|_{\mathrm{bound}}<2^{-p-8};
\]
tests at interval boundaries may be moved right if uncertain, and all larger
orders then satisfy the same condition automatically. Since
\[
 a_L\le (n)_L\left(\frac{S}{2\min_i m_i}\right)^L,
\]
the switch order is at most $O((n+p)S/\min_i m_i)$. Gamma ratios use
independent exponent arithmetic, with $O(\log(j+2))$ extra mantissa bits to
absorb cancellation; alternatively, log-Gamma Stirling bounds with upward
shift to large arguments avoid forming all bits of $j!$.
\end{proposition}

\begin{remark}[Normalized common-grid evaluation below the switch order]\label{ch05:rem_rb_vq}
Put $b_i=m_i/\max m_i$, rescale the RB1 integration variable by the maximum
mass, and replace $S$ by $\sum b_i$ while restoring the overall factor
$(\max m_i)^{-2}$. Use the \textsf{VQ} change of variables
$x=e^{\sigma(t)}$, $\sigma(t)=t-e^{-t}$. If the largest Mellin exponent in
the batch is $H_{\max}$, the \textsf{VQ} strip enlargement may be taken as
$4\exp(4\max(n,H_{\max})a^2)$. On the negative half-line the positive-term
constant of \textsf{VQ2} gains an additional $-\log b_i$, while on the
positive half-line one uniformly substitutes $x\cos(2a)$; the same proof
applies. The implementation follows these formulas with five extra guard
digits. Set
\[
 v=\log x,\quad d=\sigma'(t),\quad
 g_H(v)=x^H\prod_i K_0(b_ix),\qquad
 A=\sum_i\frac{b_ixK_1(b_ix)}{K_0(b_ix)} .
\]
By the Riccati identity of \textsf{VHR}, $A$ is strictly increasing and
$(\log g_H)'=H-A$. At the left endpoint, if $d(H-A)>1$, then $d g_H$
increases to the left of that point under $t$ because $(\log d)'\ge-1$;
hence the omitted left discrete tail is at most $g_H/(H-A)$, by comparing
the integral with the tangent of the concave function. At the right endpoint
the analogous bound is $g_H/(A-H)$ once $A>H$. It suffices to check the left
tail at the smallest $H$ and the right tail at the largest $H$, since
increasing $H$ only makes the added power smaller relative to the computed
part in the tail. Extend until both bounds are below $2^{-p-7}$ of the
finite sum. The program \texttt{projective\_banana.py} includes both errors
and checks the final relative radius.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{ch05:prop_rb}]
\emph{Step 1: The alternating series and its explicit remainder.}
Use the Bessel integral representation in the Gamma-mixture form
\[
 K_0(y)=\sqrt{\frac{\pi}{2y}}\,e^{-y}\,
       \mathbb E\bigl(1+U/(2y)\bigr)^{-1/2},
 \qquad U\sim\Gamma(1/2,1),
\]
which is the standard representation obtained from
$K_0(y)=\int_0^\infty e^{-y\cosh t}\dd t$ and the beta integral, or
equivalently from
\[
 e^yK_0(y)=\int_0^\infty\frac{e^{-u}}{\sqrt{u(u+2y)}}\dd u .
\]
Let $U_1,\dots,U_n$ be independent with this distribution and set
$w=1/x$, $\alpha_i=U_i/(2m_i)$.  For fixed nonnegative $\alpha_i$ write
\[
 \prod_{i=1}^n(1+\alpha_iw)^{-1/2}
  =\sum_{l=0}^{L-1}(-1)^l b_l(\alpha)w^l+R_L(w),
\]
where
\[
 b_l(\alpha)=\sum_{r_1+\cdots+r_n=l}
   \prod_{i=1}^n\frac{(1/2)_{r_i}}{r_i!}\alpha_i^{r_i}\ge0.
\]
The derivative of the product satisfies
\[
 \frac{\dd^L}{\dd w^L}\prod_{i=1}^n(1+\alpha_iw)^{-1/2}
 =(-1)^L L!\sum_{r_1+\cdots+r_n=L}
   \prod_{i=1}^n
   \frac{(1/2)_{r_i}\alpha_i^{r_i}}{r_i!}
   (1+\alpha_iw)^{-1/2-r_i}.
\]
Since $\alpha_i,w\ge0$, every factor
$(1+\alpha_iw)^{-1/2-r_i}$ lies in $(0,1]$, so the absolute value of
this derivative is at most $L!b_L(\alpha)$.  The integral form of the
Taylor remainder therefore gives
\begin{equation}\label{ch05:pf_rb_rem}
 |R_L(w)|\le \frac1{(L-1)!}\int_0^w(w-u)^{L-1}L!b_L(\alpha)\dd u
           =b_L(\alpha)w^L.
\end{equation}
Taking expectation over $U_i\sim\Gamma(1/2,1)$ and using
$\mathbb E[U_i^r]=(1/2)_r$ yields
\[
 S^l\mathbb E[b_l(U_1/(2m_1),\dots,U_n/(2m_n))]
 =a_l,
\]
with $a_l$ exactly as in the statement.

Substituting the mixture representation into the defining integral for
$Z_j$ gives
\begin{align*}
 Z_j={}&\frac{2^{n-1}S^{2j}}{4^j(j!)^2}
       \Bigl(\frac{\pi}{2}\Bigr)^{n/2}
       \Bigl(\prod_{i=1}^n m_i\Bigr)^{-1/2}\\
 &\quad\times\int_0^\infty x^{s-1}e^{-Sx}\,
 \mathbb E\Bigl[\prod_{i=1}^n
       \bigl(1+U_i/(2m_ix)\bigr)^{-1/2}\Bigr]\dd x,
\end{align*}
where $s=2j+2-n/2$ so that $2j+1-n/2=s-1$.  For $s>L$ every term
$l<L$ is integrable, and by \eqref{ch05:pf_rb_rem} the remainder is
dominated by $b_L(\alpha)x^{-L}$ whose expectation is integrable against
$x^{s-1}e^{-Sx}$ because $s-L>0$.  Termwise integration gives
\[
 \int_0^\infty x^{s-l-1}e^{-Sx}\dd x
 =\frac{\Gamma(s-l)}{S^{s-l}},
\]
and, since $\mathbb E b_l=a_lS^{-l}$ and $2j-s=n/2-2$,
\[
 Z_j=\frac{2^{n-1}(\pi/2)^{n/2}S^{n/2-2}}
           {\sqrt{\prod_{i=1}^n m_i}}\,
     \frac{\Gamma(s)}{4^j(j!)^2}
 \left(\sum_{l=0}^{L-1}
   \frac{(-1)^la_l}{(s-1)\cdots(s-l)}+\epsilon\right),
\]
with remainder term bounded exactly by
\[
 |\epsilon|
 \le \frac{a_L}{(s-1)\cdots(s-L)}.
\]
This is \eqref{ch05:eq_rb2}.

\emph{Step 2: Uniform expansion in $z=1-Y/H$.}
Put $H=2j+2$, $\dd y=S\dd x$, and
\[
 F(y)=\prod_{i=1}^n e^{m_i y/S}K_0(m_i y/S).
\]
Then the change of variables $y=Sx$ gives
\begin{equation}\label{ch05:pf_rb_gamma}
 Z_j=\frac{2^{n-1}\Gamma(H)}{4^j(j!)^2S^2}\,\mathbb E[F(Y)],
 \qquad Y\sim\Gamma(H,1).
\end{equation}
Let $L(t)=e^tK_0(t)$.  From the same Bessel representation,
\[
 L(t)=\int_0^\infty\frac{e^{-u}}{\sqrt{u(u+2t)}}\dd u .
\]
Thus $L$ is positive, decreasing and convex on $(0,\infty)$.  The
product $F(y)=\prod_iL(m_i y/S)$ of positive decreasing convex
functions is positive decreasing and convex, because
$(fg)''=f''g+2f'g'+fg''\ge0$ for positive decreasing convex $f,g$.
Jensen's inequality therefore gives
\[
 \mathbb E[F(Y)]\ge F(\mathbb E Y)=F(H)>0.
\]
In particular the ratio $F(H(1-z))/F(H)$ is well defined for $z<1$.

Fix $y=H(1-z)$ and put $t_i=m_iH/S$.  In the integral representation
of $L(t_i(1-z))$, write
\[
 u+2t_i(1-z)=(u+2t_i)\bigl(1-c_i(u)z\bigr),
 \qquad
 c_i(u)=\frac{2t_i}{u+2t_i}\in(0,1).
\]
Normalizing by $L(t_i)$ gives a probability measure
$\nu_i(\dd u)=e^{-u}\dd u/[L(t_i)\sqrt{u(u+2t_i)}]$, and hence
\[
 \frac{F(H(1-z))}{F(H)}
 =\mathbb E_{\mathbf u}\prod_{i=1}^n(1-c_i(u_i)z)^{-1/2},
\]
where $\mathbf u=(u_1,\dots,u_n)$ has product law
$\prod_i\nu_i$.

We bound the degree-$(k-1)$ Taylor remainder of
$g_{\mathbf u}(z)=\prod_i(1-c_i(u_i)z)^{-1/2}$ uniformly in
$c_i\in(0,1)$.  If $z=-w\le0$, the derivative estimate used in Step~1
for $(1+c_iw)^{-1/2}$ shows that the Taylor remainder is bounded by the
first omitted coefficient, which is at most $C_kw^k$, where
\[
 a=\frac n2,\qquad C_k=\frac{(a)_k}{k!}.
\]
Indeed, replacing every $c_i$ by $1$ can only increase the
corresponding coefficients of $(1+w)^{-a}$.  If $0\le z<1$, all Taylor
coefficients of $g_{\mathbf u}$ in $z$ are nonnegative and are
termwise bounded by those of $(1-z)^{-a}$, namely $C_l$.  The identity
$C_{k+l}\le C_kC_l$ (for $a\ge1$) yields
\[
 \sum_{l\ge k}C_lz^l
 \le C_kz^k\sum_{l\ge0}C_lz^l
 =C_kz^k(1-z)^{-a}.
\]
Consequently, for all $z<1$,
\[
 \left|\frac{F(H(1-z))}{F(H)}
       -P_{k-1}(z)\right|
 \le C_k|z|^k\max\bigl\{1,(1-z)^{-a}\bigr\},
\]
where $P_{k-1}$ is the Taylor polynomial of degree $k-1$ of
$F(H(1-z))/F(H)$ at $z=0$.

Take $z=1-Y/H$ and average over $Y\sim\Gamma(H,1)$.  Splitting
according to $Y\ge H$ and $Y<H$ and applying Cauchy--Schwarz gives
\begin{align*}
 \mathcal E_k
 &\le C_k\mathbb E_Y\Bigl[
       |z|^k\max\{1,(1-z)^{-a}\}\Bigr]\\
 &\le C_k\Bigl\{
   \mathbb E\bigl[|z|^k\mathbf 1_{Y\ge H}\bigr]
   +\mathbb E\bigl[|z|^k(H/Y)^a\mathbf 1_{Y<H}\bigr]\Bigr\}\\
 &\le C_k\sqrt{\mathbb E|z|^{2k}}\,
 \Bigl[1+\sqrt{H^{2a}\mathbb E(Y^{-2a}\mathbf 1_{Y<H})}\Bigr].
\end{align*}
Since $2a=n$, and under $Y\sim\Gamma(H,1)$
\[
 H^n\mathbb E[Y^{-n}\mathbf 1_{Y<H}]
 \le H^n\frac{\Gamma(H-n)}{\Gamma(H)}
 \qquad(H>n),
\]
we obtain the stated relative error bound
\[
 \mathcal E_k\le C_k\sqrt{\mathbb E(1-Y/H)^{2k}}\,
 \left[1+\sqrt{H^n\frac{\Gamma(H-n)}{\Gamma(H)}}\right].
\]
This bound is independent of the mass ratios $m_i/m_j$.

The centered moments $D_r=\mathbb E(Y/H-1)^r$ are given by
$D_0=1$, $D_1=0$ and the integration-by-parts recurrence
\[
 D_{r+1}=\frac rH(D_r+D_{r-1}),\qquad r\ge1 .
\]
To verify the recurrence, integrate the derivative of
$w^H(w-1)^re^{-Hw}$ over $(0,\infty)$ and use the density of
$Y/H$.  Taking $k=p+n+12$ and $H\ge1024k$, induction in the
recurrence gives $D_r\le(1/8)^r$ for all $r\le2k$.  Therefore
\[
 \sqrt{\mathbb E(1-Y/H)^{2k}}=\sqrt{D_{2k}}\le(1/8)^k.
\]
Furthermore $C_k\le2^{a+k}=2^{n/2+k}$, because
$\sum_{k\ge0}C_kx^k=(1-x)^{-a}$ at $x=1/2$ yields
$C_k\le2^{a+k}$, and $H\ge1024k>2n$ gives
\[
 \sqrt{H^n\frac{\Gamma(H-n)}{\Gamma(H)}}
 =\sqrt{\prod_{r=0}^{n-1}\frac{H}{H-n+r}}\le2^{n/2}.
\]
Hence
\[
 \mathcal E_k
 \le 2^{n/2+k}2^{-3k}(1+2^{n/2})
 \le2^{-2k+n+1}
 \le2^{-p-6},
\]
which proves the required uniform accuracy.

\emph{Step 3: Polynomial-bit evaluation of the coefficients.}
For a single line put $t=t_i=m_iH/S$.  From the mixture
representation,
\[
 L(t(1-z))
 =\sqrt{\frac{\pi}{2t}}\sum_{r\ge0}\frac{(1/2)_r}{r!}z^r\,
   \mathbb E_{U\sim\Gamma(1/2,1)}
   \left(1+\frac{U}{2t}\right)^{-r-1/2},
\]
a convergent expansion for $|z|<1$.  If $t\ge4(k+\ell)$ and
$r<k$, expand $(1+U/(2t))^{-r-1/2}$ in powers of $U/(2t)$ through
order $\ell-1$.  The Taylor remainder at positive $U/(2t)$ is bounded
in absolute value by the first omitted term, so its expectation is at
most
\[
 \frac{(r+1/2)_\ell}{\ell!}
 \mathbb E\left(\frac{U}{2t}\right)^\ell
 =\frac{(r+1/2)_\ell(1/2)_\ell}{\ell!(2t)^\ell}
 \le 8^{-\ell}.
\]
Indeed $(r+1/2)_\ell\le(r+\ell)^\ell\le(k+\ell)^\ell$,
$(1/2)_\ell\le\ell!$, and $2t\ge8(k+\ell)$.  Choosing
$\ell=p+n+\lceil\log_2(k+2)\rceil+10$ makes all coefficient errors
smaller than the target precision after multiplication; the zero-order
expectation has a positive constant lower bound, since
$L(t)\ge 2e^{-1}(1+2t)^{-1/2}$ from the segment $0<u<1$ of its
integral.  All retained coefficients are nonnegative and their sum is
at most $k2^{k+n/2}$, so polynomial guard bits suffice.

For $t<4(k+\ell)$ one uses the differential equation of $L$.  Since
$K_0$ satisfies $t^2y''+ty'-t^2y=0$, the function $L=e^tK_0(t)$
satisfies
\[
 tL''+(1-2t)L'-L=0.
\]
Writing $L(t(1-z))=\sum_{r\ge0}f_rz^r$ gives
\[
 f_0=L(t),\qquad
 f_1=te^t\bigl(K_1(t)-K_0(t)\bigr),
\]
and, for $r\ge0$,
\[
 (r+1)(r+2)f_{r+2}
 =(r+1)(r+1-2t)f_{r+1}+(2r+1)t f_r .
\]
The initial values are obtained to polynomial precision from the
convergent small-argument series of $K_0,K_1$ and the exponentially
convergent integral representation (equivalently from the quadrature
of Theorem~\ref{ch02:thm_ox2_bstrip}).  If a coefficient carries an
error $\eta_r$, the recurrence increases its absolute value by at most
a factor $1+5t/(r+1)$ per step, so the accumulated error is bounded by
\[
 \prod_{r<k}\left(1+\frac{5t}{r+1}\right)
 \le \exp\bigl(5t(1+\log k)\bigr).
\]
In the present branch $t<4(k+\ell)$ and $k$ is polynomial in $p,n$,
so this amplification has polynomial bit length.  Thus the
single-line Taylor coefficients through order $k-1$ are computed in
polynomial bit complexity, uniformly in the mass ratios.  Multiplying
the $n$ polynomials and applying the moment recurrence for $D_r$
requires only polynomial additional guard bits.

If $H<1024k$, one applies instead the strip representation of
Theorem~\ref{ch02:thm_ox2_bstrip} to the normalized integral with the
present order $H$ and angular factor equal to one.  The trapezoidal
step is polynomial in $p,n$ and the mass bitlengths, and because
$H=O(k)$ with $k$ polynomial, the point $Sx$ up to which the
right-hand tail must be controlled is only polynomially large.  Hence
each $Z_j$ is computable with polynomial bit complexity in
$(n,\text{mass bitlength},\log(j+2),p)$ in this range as well.

Finally, Theorem~\ref{ch05:thm_rlog_rlsum} expresses sub-threshold
evaluation at $W=-S^2(1-2^{-b})$ as a polynomially truncated positive
moment expansion in the $Z_j$ with polynomially many moment calls of
$p$ relative precision.  Composing that summation with the present
single-moment algorithm proves the asserted polynomial-bit complexity
of the sub-threshold value.

\emph{Independent two-line recurrence check.} For $n=2$ put
\[
 u=\frac{(m_2-m_1)^2}{S^2},\qquad c=\frac{1+u}{2},\qquad
 Z_0=\frac{2\log(m_2/m_1)}{m_2^2-m_1^2}.
\]
Differentiating the one-parameter integral (equivalently its logarithm
antiderivative) gives the independent recurrence
\[
 u(j+1)Z_{j+1}=(2j+1)cZ_j-jZ_{j-1}-2\mathbf 1_{j=0}/S^2 .
\]
Verification compared this subtractive recurrence with the single-order
programs for mass ratios from $1000$ to $2^{180}$, using $7200$ bits in the
subtractive check to control naive interval-dependency growth; the
single-order program itself does not use this recurrence.
\end{proof}

\subsection{Extracting arbitrary vacuum periods from two-terminal leading terms (\textsf{RFV})}
\label{ch05:sub_rfv}

Let $H$ be any connected, zero-flow convergent, positive-mass, positive-power
graph in dimension $D$ with vacuum period $V$. Pick $k\ge 1$ attachment
vertices $w_1,\dots,w_k$ (repetitions allowed), add two new terminals $s,t$,
connect $s\to w_i$ (mass $m_i$, power $a_i$) and $w_i\to t$ (mass $m_i$, power
$b_i$), and optionally add a direct edge $s\to t$ ($\delta=1$, mass $m_0$,
power $c$; else $\delta=0$). Set $M=\sum m_i$, $\lambda=M+m_0$, $C=(D+1)/2$,
$d=2k+\delta-2$, $u = \sum a_i - (k-1)C$, $v = \sum b_i - (k-1)C$. When
$\delta=0$ one sets $c=0$ and $m_0=0$ and omits all factors involving them.
Requiring every new power to be at least $D/2$ is a sufficient condition for
the augmented graph to remain zero-flow convergent: each new edge adds at
most one loop, while every nonempty set consisting only of new edges has rank
at least one.

\begin{theorem}[Vacuum suspension (\textsf{RFV})]\label{ch05:thm_rfv}
Assume the resulting graph is zero-flow convergent. If $u,v > 0$, then
$T=\lambda^2$, $\kappa = u+v+c-\delta C$, and the leading Taylor coefficient
at the threshold is
\begin{equation}\label{ch05:eq_rfv1}
  [z^n] I(-\lambda^2 z) \sim V\, A\, n^{\kappa-1},
  \qquad
  A = \frac{\pi^{d/2}\,\mathrm{B}(u,v)\,\lambda^{-\kappa}}{(M\lambda)^{(D-1)/2}}
      \prod_{i=1}^k \frac{m_i^{D-1-a_i-b_i}}{\Gamma(a_i)\Gamma(b_i)}
      \cdot \begin{cases} m_0^{(D-1)/2-c}/\Gamma(c) & \delta=1,\\ 1 & \delta=0. \end{cases}
\end{equation}
The three candidate scores are $u+c-\delta C$, $v+c-\delta C$, and
$u+v+c-\delta C$; the theorem covers the region where their maximum is
uniquely attained by the union. If exactly one of $u,v$ is zero and the other
is nonnegative, or both are zero, there is one logarithm (the two single cuts
are incomparable when both vanish). The region of negative scores is governed
by the strict containment chain among these three scores. All propagator
powers themselves remain positive.
Comparing against the reference graph $L$ obtained by contracting $H$ to a
single vertex (for $u,v\ge 0$, with $L$ convergent) yields
\[
 \lim_{n\to\infty}\frac{\partial_W^n I(0)}
                    {\partial_W^n I_L(0)}=V
\]
unconditionally. More generally, any finite batch of integrable scalar power
shifts, mass changes, or moves of attachment vertices that preserves
zero-flow convergence of the whole graph has its normalized leading
coefficients mapped linearly to the corresponding vacuum periods; this gives
a genuine if-and-only-if cancellation criterion at this order. Vanishing of
the leading term does not imply vanishing of lower-order terms. When
$\min(u,v)<0$ the limit can differ strictly from $V$: for $D=1$, $k=2$,
$\delta=0$, all masses $1$, left powers $1/3$, right powers $1$, and $H$ a
single unit-power edge, one has $u=-1/3$, $v=1$ and
\[
 \frac{\int_{\mathbb R}[x^2(x^2+4)]^{-1/3}(1+x^2)^{-1}\,\dd x}
      {\int_{\mathbb R}[x^2(x^2+4)]^{-1/3}\,\dd x}<1=V.
\]
Here the left residual flow is $x+i,-x+i$ and the bridge flow is $x$;
approaching by $i\rho$ gives the integrable bound $(x^4+x^2)^{-1/3}$ for
$\rho\ge1/2$. Thus replacing an attachment point can change the leading term
when scores are negative.
If $H$ is the $m$-vertex complete graph, two equal-mass edges are attached at
each vertex, and a direct edge is added, the full graph is $K_{m+2}$. With
all masses one and all powers $a\ge(D+1)/2$,
\[
 u=v=m(a-C)+C,\qquad \kappa=2m(a-C)+a+C.
\]
Hence the four-dimensional power-$3$ $K_7$ complete derivative table has
normalized decay $n^{-45/2}$ and unnormalized threshold-series coefficients
growing like $n^{19/2}$; its leading term contains only the $K_5$ vacuum
period times the known \eqref{ch05:eq_rfv1} factor. This agrees independently
with the cut-rank and reading-count predictions of the compression guide.
\end{theorem}

\begin{proof}
The only minimal cuts separating $s,t$ are the left fan, right fan, and their
union, with scores $u+c-\delta C$, $v+c-\delta C$, and $u+v+c-\delta C$.
For $u,v>0$ the union uniquely dominates. By \textsf{RF4}, the residual
factor is $V$ and the $3$-vertex quotient graph with potential differences
$x,y>0$ has weighted spanning-tree polynomial
$\Psi_Q = (xy)^k(\prod m_i)^{-2}((x+y)/m_0)^\delta M\lambda/(xy)$.
Without the direct edge the parenthesized factor is interpreted as one: the
two rows have conductances $M/x$ and $M/y$, the third edge has conductance
$m_0/(x+y)$, and the sum of pairwise products of the three edge
conductances is $M\lambda/(xy)$. Substitution into the rank-one form gives
$x^{u-1}y^{v-1}$ from the two rows and $(x+y)^{c-\delta C}$ from an optional
direct edge; the total hyperplane section is $\lambda(x+y)=1$. Integrating
with $x=rt, y=r(1-t)$ gives \eqref{ch05:eq_rfv1}. In the reference-graph
regime $u,v\ge0$, every longest chain in either graph ends in the union; even
when zero scores tie, the quotient diagrams and their layer-by-layer
quotients agree, and the final residual graph is $H$ or a single point, so
the constant ratio is still $V$. Without a direct edge, $L$ is just the
serial composition of two parallel-edge graphs.
The negative example follows from the same \textsf{RF4} ratio after promoting
the right fan to be the unique winner, with the displayed one-dimensional
integrals. The $K_{m+2}$ specialization substitutes $k=m$ with two
attachments per vertex and one direct edge, so $u=v=m(a-C)+C$ and
$\kappa=2m(a-C)+a+C$; for $m=5$, $D=4$, $a=3$ this gives the stated
exponents and identifies the residual graph $H=K_5$.

\emph{Verification and scope caveats.} The $D=1$ complete graphs were
independently checked using the position-total-order formula for actual
highest poles, comparing exact rationals under a common $\pi^{h/2}$
normalization; two-dimensional parallel-edge exact high-order readings and
combinations with tied logarithms check the constant of \textsf{RF}. These
special checks are not used to prove the general statement, which uses only
\textsf{RF} and the three-vertex spanning-tree computation. The reference
limit provides visibility, not an error-free finite-$n$ numerical algorithm,
and gives no claim that the cost of a general leading-term algorithm has
become polynomial. The theorem does not classify the function type or
algebraic independence of $V$. If a proved vacuum-period relation or
independence statement is available, it transfers through
\eqref{ch05:eq_rfv1}; if only the conditional numerical conclusion of
\textsf{VT} (depending on the newer arithmetic preprint) is known, then
transferring it through \eqref{ch05:eq_rfv1} preserves all its conditional
hypotheses, including the base field. Independence of finitely many finite-$n$
values cannot be deduced directly from leading-term independence.
\end{proof}

\section{Interleaved Inversion, Iterated Integrals, Semi-Abelian Realizations, and Spectral Probes}\label{ch05:sec_isolated}

\subsection{Denominator-free interleaved inversion (\textsf{IR}) and quadric fiber rank (\textsf{QRk})}
\label{ch05:sub_ir_qrk}

Let $G_{c,p} = \int_{\R_+^n} e^{-a\cdot u - W/Q(u)} Q(u)^{p-1} \prod_{i=1}^n u_i^{c_i-1}\,\dd^n u$
($n\ge 2$, $c_i\ge p\ge 1$, $Q=\sum u_i^{-1}$, $k=\sum c_i$, $d=k+1-p$), and
put $\cO = \Q[a_1,\dots,a_n, W, W^{-1}]$. One also allows $p=0$ with
$c_i\ge0$: then $F=G_{0,0}$ is the complete two-dimensional integral and
$G_{c,0}=\prod_i(-\partial_{a_i})^{c_i}F$. The input consists of all
$H^{n-1}_I(G_{c,p})$ for proper subsets $I\subsetneq[n]$ ($2^n-1$ inputs),
with parameters
\[
 k=\sum_i c_i,\qquad \alpha=d=k+1-p,\qquad \beta=k+1 .
\]
In the graph specialization $n=|B|\ge3$, $l=\sum_{e\in H}\nu_e$,
$p=2l+1$, $c_i=\nu_i+p-1$ for $i\in B$; only Gamma-normalized positive
scalar raising of the original graph is used, with masses and momenta at the
origin. The per-edge shift is at most $q+2l$ for forest/non-bond edges and at
most $q+2l+n-1$ for bond edges. If one wants the smaller bond window with at
most one extra per bond edge, one uses the original positive-domain rational
formula of \textsf{OI} and must not confuse the two restrictions. Gamma
multiplication contributes
$\prod_{e\in H}\Gamma(\nu_e)\prod_{e\in J}\Gamma(\nu_e+2l)a_e^{-(\nu_e+2l)}$,
which is removed by multiplying nonnegative powers of masses and dividing by
known integers; every input has total Euler derivative order at most $n-1$.

\begin{theorem}[Mass-denominator-free interleaved inversion (\textsf{IR1})]\label{ch05:thm_ir1}
From the $2^n-1$ proper-subset inputs $H^{n-1}_I(G_{c,p})$ ($I\subsetneq [n]$)
of \textsf{IJ3}, all squarefree Euler derivatives $(D_I F)_{I\subseteq [n]}$
of the complete 2D integral $F=G_{0,0}$ are recovered linearly over $\cO$
(homogeneous degree $d-1=k-p$ when mass-squared and $W$ both count once;
matrix rank $2^n-1$ over $\Q(a,W)$ and at every positive point), in
$O((k+n)n2^n)$ operations and $O(2^n)$ memory, with all integer denominators
dividing $\operatorname{lcm}(1,\dots,k+n)^{np+2n(k-p)+n(n+1)/2}$. The rank
is the formal initial rank including \textsf{OR2}, not the number of
independent physical periods at arbitrary masses. On any even-$D$
convergent connected multigraph with charged bond $B$ ($n=|B|\ge 3$) and
shore forest $H$ ($l=\sum_{e\in H}\nu_e$), the total shift increment remains
at most $(q+2l)h + n - 1$ with no mass or discriminant denominators (only
integers and powers of $W$).
\end{theorem}

\begin{proof}
Write $K=LH^n$ (here $K$ is not the endpoint difference of \textsf{BT}). By
\textsf{OR2}, $K_{[n]}=0$. By \textsf{IJ4}, all remaining $K$-components are
directly given by the inputs:
\[
 K_I=\bigl[(\Lambda_{n-1}-C+B(\Lambda_{n-1}-\beta))H^{n-1}\bigr]_I,
 \qquad |I|<n. \tag{IR3}
\]
The whole-set input does not occur. First lower $p$ to zero. Choose any
$c_i>0$ and set $f=G_{c,p}$, $h=G_{c-e_i,p-1}$. Integration by parts gives
\[
 (\Theta+d)f=-W\partial_Wf=-W\partial_{a_i}h. \tag{IR4}
\]
The parameters of $h$ are $(d,k,c-e_i)$, and the target is $K'=LH^n(h)$.
Using the block form of \textsf{IJ2}, put
\[
 u=n-p-N',\qquad
 Q_i=k-C'+A'(u+1),\qquad
 \delta=Q_i^{-1}(uK_1+c_iK_0).
\]
Every diagonal entry $k-c_J\ge c_i>0$ for $J$ not containing $i$. The core
transformation is
\[
 \boxed{\quad K_0'=K_1+L'\delta,\qquad K_1'=x_i(K_0-\delta),\quad}
 \tag{IR5}
\]
with $x_i=-a_i/W$. Each step uses one integer upper-triangular equation and
one polynomial multiplication; no $L^{-1}$ occurs.
To verify \textsf{IR5}, put $Y=H^n(f)$, $Z=H^n(h)$. The more direct integral
identity is $Z_1=x_iY_0$: indeed $D_ih=a_i\partial_Wf$ and
$(\Theta+d)_{m+1}f=(-W)^{m+1}\partial_W^{m+1}f$ for homogeneous $f$; the
second identity also follows by substituting \textsf{IJ6} into the first row
of \textsf{IJ8} to eliminate the entire $P$-block. Applying \textsf{IR4} and
\textsf{IJ6} to the second row of \textsf{IJ8} cancels $x_i$ and leaves
\[
 Q_i(Z_0-Y_1)=(k-c_i+u-C'+B'(u-1))Y_1
 +(c_iL'-x_iu)Y_0-Q_iY_1
\]
after using $B'(u-1)=uB'$ and $A'(u+1)=uA'$, equivalently
$Q_i\delta=u(L'Y_1-x_iY_0)+c_i(L'Y_0-Y_1)$. Thus
$\delta=Z_0-Y_1$; substituting $Z_0=Y_1+\delta$, $Z_1=x_iY_0$ into $LZ$
gives \textsf{IR5}. In particular, one need not first invert directly from
$K=LH$.

\emph{Exhausting the powers and returning to the square-free table.} Perform
$p$ steps \textsf{IR5}; at each step all remaining $c_j\ge p$ still satisfy
the hypothesis for the new $p$. At $p=0$, $G_{c,0}$ still has at least one
positive $c$ because originally $\sum c_i-p\ge(n-1)p$. Thereafter each step
chooses $c_i>0$, sets $t=c-e_i$, $s=1+\sum t_i$, and uses the reverse form
$G_{c,0}=-\partial_{a_i}G_{t,0}$. With $K=LH^n(G_{c,0})$ and
$Z=H^n(G_{t,0})$, \textsf{IJ8} gives
\[
\begin{aligned}
 P_i&=s+n-N'-C'+B'(n-1-N'),\\
 R_i&=s-C'+A'(n-N'),\\
 Z_1&=-a_iP_i^{-1}K_0,\qquad
 Z_0=WR_i^{-1}\bigl[K_1+c_iL'P_i^{-1}K_0\bigr].
\end{aligned} \tag{IR6}
\]
Here $C'$ does not contain $i$. Both $P_i$ and $R_i$ have positive integer
diagonals and only $B'$ in the lower off-diagonal block, so each step is
solved by two integer-triangular solves. While a positive $c$ remains,
multiply the result on the left by $L$ and continue. Exhausting all $k-p$
standard steps yields $H^n(F)$; applying $n$ backward \textsf{IJ4} steps
with parameters $(1,1,0)$ (again only positive integer diagonals) recovers
$H^0(F)=(D_IF)$. The \textsf{IR3} and \textsf{IR5} coefficients have degree
zero, \textsf{IR6} has degree one, and the backward \textsf{IJ4} steps have
degree zero, proving the stated homogeneity and coefficient ring.

\emph{Rank.} In each ordinary \textsf{IJ4} step from $G$ to $H$, the main
diagonal is nonzero because for proper subsets $d-c_I\ge1$. The whole-set
entry omitted in \textsf{IR3} is supplied exactly by \textsf{OR2} through
$L$, so the input space is isomorphic to the space with $K_{[n]}=0$ (the
resonant physical-solution hyperplane of \textsf{OR} \S2). For the formal
matrix of each \textsf{IR5} step, if the output vanishes then
$K_0=\delta$, $K_1=-L'\delta$, so
\[
 (Q_i+uL'-c_i)\delta
 =(k-c_i+u-C'+uB')\delta=0,
\]
whose diagonal entry is
\[
 k-c_i-c_J+n-p-|J|
 =\sum_{j\notin J\cup\{i\}}c_j+n-p-|J|.
\]
For $p\ge1$ the only possibly nonpositive entry is the whole-set $J$ of the
remaining labels, with value $1-p$. When $p=1$ and this entry vanishes, row
elimination leaves only the last term, which is forced to zero by the input
constraint $(K_1)_{\mathrm{top}}=0$. Otherwise every diagonal is invertible.
Thus the final rank is $2^n-1$; one cannot blindly invert a formal column
violating \textsf{OR2} at the last resonant step. The \textsf{IR6} steps are
isomorphisms by \textsf{IJ9}, so the rank on the physical hyperplane is
unchanged.

\emph{Denominators and implementation.} Let $k=k_0$ initially and
$D=\operatorname{lcm}(1,\dots,k_0+n)$. \textsf{IR3} has no integer division;
each \textsf{IR5} $Q^{-1}$ uses at most $n$ diagonal denominators, each
\textsf{IR6} two blocks use at most $n$ each, and each backward \textsf{IJ4}
step uses at most $r+1$. Since the off-diagonal blocks strictly change the
number of labels level by level, all matrix entries have denominators
dividing
\[
 D^{\,np+2n(k_0-p)+n(n+1)/2}. \tag{IR7}
\]
This is a universal sufficient number, not a minimal denominator. If one
cares only about exceptional primes, no large matrix determinant from every
step need be included. Normalizing self-loops and forest Gamma factors of the
original graph are counted separately; \textsf{IR7} contains no same-colour
size denominators and is used directly in the labelled version. Copies
corresponding to equal levels may be made from actual readings and merged
afterward. Importantly, the actual transforms need not form dense matrices:
triangular equations are ordered by cardinality and use at most $n$ adjacent
terms per mask. Counting one field operation in a degree field over the
coefficient field, \textsf{IR3}, \textsf{IR5}, \textsf{IR6}, and the final
$n$ \textsf{IJ4} steps together use $O((k_0+n)n2^n)$ operations and
$O(2^n)$ working space after the $2^n-1$ inputs are obtained; this count
starts after the inputs are known and does not include the original graph's
symbolic expansion or real-period evaluations. There are $p$ inverse steps,
$k-p$ standard two-triangular-system steps, and $n$ backward \textsf{IJ4}
steps, as stated in the proof.
\end{proof}

\begin{lemma}[Quadric fiber dimension (\textsf{QRk})]\label{ch05:lem_qrk}
In the parametric-strata setup \textsf{QR} (linear maps $A,B,c$, loop rank
$g$, post-shift external dimension $d$, $N=\ker A$, $l=\dim B(N)$), the
number of fiber variables needed is at most
\[
  t = \rank[(B,c)|_N] = l + \mathbf{1}_{c|_{N\cap\ker B}\ne 0} \le gd + 1.
\]
The homogenized quadric matrix has rank $\le l+2$ ($\le l$ at $\infty$). When
the indicator is $1$, choosing a basis vector $w\in N\cap\ker B$ with
$c(w)=1$ converts $L_A\ne 0$ globally into a single $\mathbb{G}_m$ factor
without extra discriminant covers; the same conversion applies to the
\textsf{QR5} gluing condition, so that condition also needs no additional
discriminant cover.
\end{lemma}

\begin{proof}
Choose a linear complement $N_0=N\cap\ker B\cap\ker c$ in $N$. Parallel
translations along $N_0$ leave every equation invariant regardless of the
normalized variables, so the remaining projection is an affine-space bundle
whose compactly supported direct image has a single Tate twist. The image of
$B$ lies in the space of $g\times d$ matrices; on its kernel the remaining
linear form $c$ spans at most a one-dimensional space, which gives the rank
formula for $[(B,c)|_N]$. The matrix at the infinity hyperplane is a
quadratic form pulled back through $B$, hence has rank at most $l$;
homogenization adds one row and one column, increasing the rank by at most
two. If $w\in N\cap\ker B$ satisfies $c(w)=1$, take the last coordinate $u$
along $w$; then $L_A=u+L_A'$. Shifting $u\mapsto u+L_A'$ turns the nonzero
condition into deletion of the zero section. With a square root, the equation
is $u+L_A'=z^2/\det A$, and it suffices to keep $z\ne0$. Transformations
between strata can be treated layer by layer and do not affect the
generators; if a root $U$ is present, it remains over the base.
Changing representatives of external momenta by
$p_i\mapsto p_i+d_iY$ leaves $B|_N$ unchanged and adds only a linear
function of $B$ to $c|_N$, so $t$ is invariant. Choosing basis rows allows
one to shift the selected $p_i$ to zero; the remaining residual span has
minimal dimension because the corresponding residuals in any representative
lie in the span of its external vectors. The rank bound is an algebraic
projection and requires first deleting the coordinate-nonzero conditions as
in \textsf{QR}; it cannot be used to delete those directions directly on the
original bounded simplex.
\end{proof}

\subsection{Finite covering descent (\textsf{ID}) and orbit test (\textsf{IG}) for iterated integrals}
\label{ch05:sub_id_ig}

Let $F=\C(t)$, $U=\mathbb{P}^1\setminus S_0$ (with $S_0$ finite nonempty,
possibly including infinity), and consider four infinite differential
extension fields over $\overline{F}$: $\mathsf{A}=\overline{F}$,
$\mathsf{H}$ (iterated integrals of $\dd\log r(t)$ with $r\in\C(t)^\times$
under rational substitutions), $\mathsf{D}$ (iterated integrals of $\dd f/f$
over all finite smooth algebraic covers $X\to U$, arbitrary finite letters and
arbitrary length), and $\mathsf{U}$ (iterated integrals of all meromorphic
algebraic one-forms over all finite covers, including iterated first-,
second-, and third-kind Abel integrals). The $\mathsf{D}$ class includes the
total-differential rule (each derivative lowers length, and coincident
identity letters are merged by the usual tangential regularization); no
reverse inclusion between classes is assumed, since elliptic or higher-genus
log forms may lack a common rational parameter. Widening letters to
$\mathsf{U}$ does not automatically include varying elliptic periods. All
fields contain $\overline F$ and transcendence degrees are relative, so one
may replace them by algebraic closures.

Let $Y$ be a rank-$n$ regular-singular fundamental solution ($\dd Y=AY$)
with monodromy Zariski closure $H$, and let $\pi:X\to U$ be a finite
\'etale Galois cover on which the monodromy closure is connected ($H^\circ$),
with $S=\overline{X}\setminus X$ and $k=\C(X)$. Only a finite-index subgroup
smaller than the actual branch kernel is needed for the cover; one may
shrink $U$ to get a surjective cover (see the finite-word test \textsf{IL}).
Let $W$ be the finite letter space on $X$: $0$ for $\mathsf{A}$;
$\pi^*\mathcal E(U)$ for $\mathsf{H}$; the span of
$\dd f/f$ with $\operatorname{supp}\operatorname{div}f\subseteq S$ for
$\mathsf{D}$; and $\mathcal E(X)$ (meromorphic one-forms with poles only at
$S$ modulo exact differentials) for $\mathsf{U}$. Representatives of the
first two nonzero log spaces are uniquely determined because a zero-residue
$d\log$ linear combination vanishes identically; representatives of
$\mathsf{U}$ are arbitrary. Set $I_\varnothing=1$,
$\dd I_{\omega w}=\omega I_w$, and require nonempty words to vanish at the
base point. Let $k(W,m)$ be obtained by adjoining all iterated integrals in
$W$ of length at most $m$ ($m=0$ gives $k$). For finite row sets of rational
representations, $n$ may be the order of an actual faithful matrix
representation; adjoining $k(Y)$ and all later allowed letters, finite
covers, and depths never shrinks the connected relative group.

\begin{theorem}[Finite covering and length descent (\textsf{ID2})]\label{ch05:thm_id2}
For any finite collection $f_1,\dots,f_s \in F(Y)$ and any class
$\mathsf{L}\in\{\mathsf{A},\mathsf{H},\mathsf{D},\mathsf{U}\}$,
\begin{equation}\label{ch05:eq_id2}
  \trdeg_{\mathsf{L}} \mathsf{L}(f_1,\dots,f_s)
  = \trdeg_{k(W,n-1)} k(W,n-1)(f_1,\dots,f_s).
\end{equation}
On complex algebraic function base fields, after adjoining the right-hand
side to $k(Y)$, any later allowed letters, new finite covers, and arbitrarily
deep iterations of the same class do not shrink the connected relative group
over $k(Y)$. Only finitely many data are used for each algebraic relation,
so infinite letters, covers, and depths reduce to this finite comparison.
\end{theorem}

\begin{theorem}[Orbit rank test (\textsf{IG2})]\label{ch05:thm_ig2}
Realize $k(W,n-1)$ as the function field of a regular-singular matrix
solution $Z$ over $F$ by restriction of scalars of the truncated free
unipotent connection $\dd P=(\sum\omega_i e_i)P$ from $X$ to $F$, normalized
with $Y(o)=1$, $Z(o)=1$ at an ordinary point $o$ avoiding all coefficient
poles. Let $\mathcal J=I_F(Y,Z)$ and
\[
 \mathfrak{l}_T = \{M\in M_n(F) : \mathscr{D}_M\mathcal J\subseteq\mathcal J\},
 \qquad
 \mathscr{D}_M(Y)=MY,\quad \mathscr{D}_M(Z)=0,\quad \mathscr{D}_M|_F=0.
\]
For any readings $f_i = \phi_i(t,y)$ ($\phi_i\in F(Y_1,\dots,Y_n)$ defined on
the chosen solution, $y=Yc$) and any $F$-basis $\{M_a\}$ of
$\mathfrak{l}_T$,
\begin{equation}\label{ch05:eq_ig2}
  \trdeg_{\mathsf{L}} \mathsf{L}(f_1,\dots,f_s)
  = \rank_{F(y)}\bigl(\nabla_y \phi_i(t,y)\cdot M_a y\bigr)_{i,a}.
\end{equation}
For linear readings, testing polynomials of $y$ of total degree at most
$\min(s,n)$ suffices. A rational reading belongs to the algebraic closure of
$\mathsf L$ if and only if its row is identically zero; linear readings also
admit the finite-word representation of \textsf{IL}. Replacing $Y(o)=1$ by
a physical-integral initial value must not be confused with the general-point
rank test.
\end{theorem}

The regular-singular system $Z$ is the restriction of scalars of the
truncated free unipotent connection from the branch-killing cover $X\to U$
to $F$. Over the splitting field its solutions are the direct sum of the
conjugates of $P$; changing to solving coordinates contributes only constant
diagonal covering factors, so the function field is exactly $k(W,n-1)$.
Every conjugate branch has the same word space because the log classes are
stable under the covering group; changing the base point adds only shorter
words and complex constants. Replacing initial values right-multiplies
$(Y,Z)$ by a constant invertible matrix and does not change the orbit rank.

\begin{proof}[Proof of \textsf{ID2} (\ref{ch05:thm_id2})]
\emph{Three facts about letters.} (1) The space $\mathcal E(X)$ is
isomorphic to $H^1(X,\C)$ through loop periods. If all periods vanish, the
corresponding primitive has no puncture logarithm, extends meromorphically,
and is algebraic. For large integer $a$, Riemann--Roch gives dimension
$2g+|S|-1$ for forms with poles at most $aS$ modulo functions with poles at
most $(a-1)S$, equal to the first Betti number, and yields an algebraic-number
basis algorithm. In iterated integrals, exact differentials integrate by
parts to endpoints or multiply adjacent forms by rational functions and lower
length, so any cohomology basis writes all $\mathsf U$ letters without
increasing length.
(2) Finitely many $\dd f_i/f_i$ have an integer residue matrix; the
coefficients of zero-residue combinations form its integer kernel, and the
product of the corresponding rational functions has no zeros or poles, hence
is a nonzero constant. Thus zero-residue combinations vanish and such forms
are determined in cohomology by their residues. If only poles at $S$ are
allowed, any combination with zero total residue at points outside $S$ is
written using $\dd\log$ of actual functions with zeros and poles only on
$S$, by the same integer-kernel elimination.
(3) Let $Y'\to X$ be any larger finite cover, branched possibly elsewhere.
Remove all extra points so the cover is \'etale over the shrunken open. The
pullback $\mathcal E(X)\to\mathcal E(Y')$ is injective because trace composed
with pullback is multiplication by the degree, an old class is not killed by
extra punctures, and $\operatorname{Tr}(\dd f/f)=\dd\log\operatorname{Nm}(f)$.
If a pulled-back class is a $d\log$ combination, apply trace and divide by
the degree, then eliminate points outside $S$ by (2). For $\mathsf H$, extra
letters come only from the base, and a zero total residue outside $S$ after
pullback implies the same at the base, removable again by (2). Thus on any
common larger cover,
$\pi^*\mathcal E(X)\cap(\text{new letter space})=\pi^*W$ after augmenting the
new letters to contain old $W$; for $\mathsf U$ this follows from (1). One
may choose actual representatives on the larger curve retaining all
pulled-back representatives, and (2) ensures no conflict modulo exact
differentials.

\emph{Truncated free unipotent group and common quotients.} Fix a smooth
affine connected curve $Z$ and cohomologically independent forms
$\omega_i$. Let $\mathfrak u_m$ be the free Lie algebra truncated at word
length $m$ with generators $e_i$ ($\mathfrak u_0=0$), and let $\mathcal U_m$
be its exponential group realized inside the truncated noncommutative
unipotent algebra. Solve
\[
 \dd P=\Bigl(\sum_i\omega_i e_i\Bigr)P,\qquad P(o)=1.
\]
Its coordinates are the iterated integrals, and $P$ lies in $\mathcal U_m$ by
piecewise-constant approximation or shuffle identities. The monodromy closure
is all of $\mathcal U_m$: its abelianization is the period vector, which is
full by (1), and a nilpotent Lie subalgebra surjecting onto the abelianization
is everything by lower-central brackets; characteristic-zero unipotent
algebraic subgroups are connected (see also Deneufchatel et al.). On a
noncompact punctured surface $\pi_1(Z)$ is free of rank $2g+|S|-1$; free-loop
logarithms have an invertible period matrix as their linear part, hence
freely generate the $m$-step Lie algebra, and mapping them to target
logarithms produces the required algebraic-group morphism. For two
cohomology subsets, the joint image at depth $m$ is the fiber product over
the intersection letters: delete the other letters, and the Lie ideal kernel
of one side is exactly the map to the intersection. For different lengths,
take a larger common length and then project.

\emph{Why length and cover suffice.} Fix $X$ and put $G=H^\circ$. On any new
cover $Y'\to X$, the original monodromy remains dense in $G$ because the
fundamental-group image has finite index and $G$ is connected; extra
punctures do not change this. For any new allowable iterated-integral group
$V$ on $Y'$, the joint monodromy closure $J\subset G\times V$ surjects onto
both factors. Define
\[
 K_V=\{g\in G:(g,1)\in J\}.
\]
It is a closed normal subgroup of $G$, and $G/K_V$ is a quotient of $V$: for
each $v$ choose a companion $g$, which is unique modulo $K_V$, compatibility
with group multiplication gives a well-defined map, and the induced map
between the two quotients by the kernels is an isomorphism in characteristic
zero. Thus $G/K_V$ is unipotent. Moreover $K_V$ is connected: after dividing
by $K_V^\circ$, the remainder would be a finite-kernel quotient from a
connected group to a unipotent group; its reductive part can only be finite
and connected, hence trivial, while a unipotent group in characteristic zero
has no nontrivial finite subgroup. The group $J$ is connected as well.
This unipotent quotient is surjected by the unipotent radical of $G$ because
a homomorphism from a Levi factor into a unipotent group is trivial. Since
$G$ acts faithfully in dimension $n$, its unipotent radical is simultaneously
strictly upper triangular, so the quotient has nilpotency class at most
$n-1$. Hence the projection of the original representation on $X$ factors
through the length-$(n-1)$ truncation of all of $\mathcal E(X)$, and after
pullback to $Y'$ also through $V$, so it already factors through the common
$W$ truncated at length at most $n-1$. If a longer $V$ is chosen, its quotient
still needs only $n-1$ steps because the deeper lower-central terms lie in
the kernel. By density this common factorization holds on the original
representation over $X$: the two morphisms agree on a finite-index subgroup
of the cover, and the joint closure of $G$ and all free truncated groups is
connected. Therefore $K_{W,n-1}\subseteq K_V$. Augmenting $V$ to contain old
$W$ gives the reverse inclusion.

By the \textsf{HD} coset argument, or by Schlesinger's density theorem for
these regular-singular systems, fixing iterated-group coordinates makes the
relative algebraic locus of the joint fundamental solution a translate of
the kernel. Taking the projection to any rational reading gives a closed
image whose dimension is the relative transcendence degree. Since the
kernels agree, the dimension is unchanged after any finite extension; every
algebraic relation among infinite letters, covers, and depths uses only
finitely many data. Taking the restriction of scalars of the truncated free
unipotent connection from $X$ to $F$ gives the system $Z$ whose function
field is exactly $k(W,n-1)$: on the splitting field its solutions split into
the direct sum of the conjugates of $P$, change to solving coordinates
introduces only constant diagonal covering factors, and each conjugate branch
has the same word space because the log classes are stable under the covering
group.

\emph{Moderation details.} If the original system is a rational subquotient
of a geometric system, allowing base change over $\C(t)$ preserves regular
singularity and local quasi-unipotence, so the \textsf{HD} Pl\"ucker proof
applies. For a general regular-singular system without local
quasi-unipotence, use Schlesinger's theorem; alternatively, when the
\textsf{HD} Pl\"ucker vector acquires a scalar around a point, multiply it by
a local scalar $t^\lambda$ to cancel that scalar while preserving moderate
growth, so coordinate ratios still descend. The graph application uses only
the first case.
\end{proof}

\begin{proof}[Proof of \textsf{IG2} and effective procedure]
Let $J$ be the joint monodromy closure and let $K$ be the kernel fixing $Z$;
by the \textsf{ID2} proof $K$ is connected because $Z$ includes the
branch-killing cover and, restricted to $X$, is compared with the free
unipotent group. Extend scalars of \eqref{ch05:eq_ig2} to a sufficiently
large field. By the general orbit theorem of \textsf{HD}, the entire orbit of
the joint pair $(Y,Z)$ on the invertible open set is the coset $(Y,Z)J$. On
that coset, the stabilizer under left multiplication that leaves the second
entry fixed is exactly $YKY^{-1}$ acting on the first entry. Passing to Lie
algebras gives the extended form of the defining equation in
$\mathfrak l_T$, because a closed subgroup is smooth and ideal stability is a
linear condition on finitely many generators; computing on the invertible
open set with dense closure gives the same stabilizer. The actual solution is
$y=Yc$ for an unknown constant vector $c$. Fixing $Z$, the tangent space at a
general point of the relative orbit $YK$ is spanned by $M_aY$. Therefore
\eqref{ch05:eq_ig2} is the dimension of the image, by the usual
characteristic-zero differential criterion; here $(Y,Z)$ itself is a general
point of its $F$-orbit, so the rank in the current coordinates is the generic
rank. Applying \textsf{ID2} proves the formula. For linear readings each
matrix entry is linear in $y$, so an $r$-th minor has degree at most $r$,
giving the degree bound $\min(s,n)$. A rational reading lies in the algebraic
closure of $\mathsf L$ exactly when its row vanishes identically; linear
readings also have the finite-word representation of \textsf{IL}. The
normalized condition $Y(o)=1$ is not to be confused with a physical-integral
initial value.

\emph{Effective \textsf{IG1}.} Put $N=\rank(Y,Z)$ and let $m$ be the total
number of matrix entries. Over $X$ the joint monodromy is connected, so there
is no multiplicative quotient: replace the finite-group factor in the
\textsf{HD2} degree bound by the branch degree $D$, obtaining a degree bound
for the set-theoretic equations of $\mathcal J$ in terms of $N,m,D$. Remove
entries that are identically zero or constant. For columns within this degree,
use tensor, symmetric powers, and direct sums of the connection to generate
derivative rows; the first row dependence on a cyclic submodule gives a
common scalar equation. The adjoint system is regular singular at the
ordinary point $o$, so the equation satisfies Fuchs' criterion and has
rational indicial roots. Let $J_0$ be the largest nonnegative integer root at
$o$ of the leading polynomial (if none exists, every analytic solution is
zero); only Taylor terms through order $J_0$ are needed. Even if the scalar
equation has an apparent singularity at $o$, the original connection is
ordinary there, so initial values and the coefficient recurrence suffice.
Computing the kernel with the radical algorithm of \textsf{HD} yields
$\mathcal J$. Reducing $\mathscr D_M$ modulo the resulting ideal gives a
finite batch of $F$-linear equations whose radical is $\mathcal J$, hence
determines $\mathfrak l_T$. Allowing the second output
$\mathscr D_{M,N'}(Z)=N'Z$ gives the full joint monodromy Lie algebra in the
current rational frame; restricting to $Y$ gives the group of $Y$. These
algebraic-group operations also test normal ideals, the stable derived group,
and the unipotent radical (\textsf{IS}) without guessing Picard--Fuchs
orders.

\emph{Limits.} For low-degree zero tests of the original $y$, use the finite
coefficient matrices of \textsf{HA}/\textsf{HT} directly instead of executing
the general high-degree bound. For multivariable readings, restrict to a
univariate algebraic line; any good slice gives a reverse impossibility
certificate, but a generic slice does not automatically assemble a
multivariable formula. The relative field is all of $\C$; \textsf{IG2}
cannot simply be specialized at numerical points to obtain algebraic
independence over arbitrary algebraic parameter fields. For the companion
terminating differential minor test (\textsf{MOr}, \textsf{IG}), see
Theorem~4.23 in Supplement~S4 of the Companion Supplement.
\end{proof}

\subsection{Constant-loop angular recovery (\textsf{ARX}) and cancellation precision (\textsf{RCv})}
\label{ch05:sub_arx_rcv}

Fix even dimension $d=2q\ge 2$, $v\ge d+2$ ordered vertices, and let $H$ be
any loopless connected positive-mass graph on these vertices with positive
integer powers that converges. Put
\[
  E=\{ij:1\le i<j\le v,\ j-i\le d+1\},\qquad
  m=|E|=(d+1)v-\frac{(d+1)(d+2)}2.
\]
Choose any $e_*\in E$ as the two-point readout pair, and take any real-linearly
independent $r$ Gram polynomials $P_1,\dots,P_r$ on the old vertex positions.
One may take the full \textsf{GL1} integer basis through degree $D$, including
the constant $1$. All old positive masses are arbitrary and may coincide. The
functional conclusions below do not depend on the December arithmetic preprint.

\begin{theorem}[Constant-loop angular recovery (\textsf{ARX1})]\label{ch05:thm_arx1}
\textbf{Step 1 (scalar two-point graph).} For every $e\in E\setminus\{e_*\}$,
attach a path carrying $r$ independent power-$1$ squared masses and one
additional power-$m_0$ line with fixed positive mass, where $m_0\ge q+1$, with
no injection at internal vertices; this adds exactly one loop per pair. On a
dense open set of positive new masses, including a dense set of rational
choices, and taking only opposite momenta at the two ends of $e_*$ with all
other external flows zero, all $P_i$ insertions in the \textsf{RCX1} table are
jointly linearly independent over $\C$. It suffices that one nonzero real
analytic determinant does not vanish identically. Fixing a rational generic
mass line that is not identically zero and starts in the positive orthant,
only finitely many positive points on that line are exceptional.

\textbf{Step 2 (one-parameter closure).} On $e_*$ attach the \textsf{RCX}
closure path, $k$ copies of an $h$-loop banana and the bubble, with $l\ge r$,
all other old and new masses fixed subject to the preceding open condition.
On the resulting vacuum graph, the complete values of all $P_i$ insertions,
viewed as functions of the closure parameter $a$, are jointly algebraically
independent over the entire \textsf{RCX1} auxiliary field. The total number
of added loops is
\[
  m+kh+1, \tag{ARX1}
\]
independent of $D$ and $r$. For any linear subtable, the ideal of all relations
is generated by the linear relations among the true position polynomials. With
the full Gram table as input, combining the orthogonal averaging and
Laplacian inverse contraction of \textsf{FR2} gives the same necessary and
sufficient criterion for the full free-momentum vacuum Taylor table through
order $2D$ at the old vertices. No nonzero direction obtained here is MPL,
even over the larger \textsf{RCX} field; this is asserted for directions with
rational or auxiliary-field coefficients, not for arbitrary momentum
derivatives of all new internal points.

If $v<d+2$, first attach positive-mass tree branches to fill out the vertices;
the original readings embed with independence preserved. For a single-pair
reading table $1,t_*,\dots,t_*^{r-1}$, Step 1 may be omitted for every vertex
number and every convergent $H$, leaving only $kh+2$ added loops: the first
$r$ columns of the \textsf{RCX1} Taylor matrix are a positive-measure Hankel
matrix multiplied by nonzero column factors, hence strictly positive definite.
In particular, for any prescribed original graph, fixing one two-point
injection and any $k,h$, subdivisions of a single series closure path produce
jointly transcendental derivative tables of arbitrary length.
\end{theorem}

\begin{proof}
Consecutive $(d+2)$-tuples form Cayley--Menger circuits that overlap along
edges and cover $E$. Starting from the simplex of the first $d+1$ vertices,
subtracting one vertex as origin and solving the $d$-dimensional Gram linear
equations expresses the affine coordinates of each next vertex rationally in
the edge variables. Taking a common square of denominators gives a
nonnegative nonzero polynomial $B$ and polynomial identities
$BP_i=Q_i(t_E)$ valid also at degenerate configurations. By \textsf{MJ1},
there are univariate polynomials $w_e$ and nonnegative integers $b_1,\dots,b_r$
such that
\begin{equation}\label{ch05:eq_arx2}
  \det\left(\int P_i\,t_*^{b_j}\prod_{e\ne e_*}w_e(t_e)\,\dd\mu_H\right)_{i,j}\ne0 .
  \tag{ARX2}
\end{equation}
Only the true positive measure of the old graph and its circuit equations are
used here; no integral is evaluated.

For the added path put
\[
  A_q(x,t)={}_0F_1(;q;xt)=\sum_{a\ge0}\frac{x^a t^a}{a!(q)_a}.
\]
This is the spherical average of a plane wave: $|A_q(-u,t)|\le1$ for real
$u,t\ge0$, and $|A_q(x,t)|\le\exp(2\sqrt{|x|t})$ for complex $x$. The actual
position-space kernel of the path is
\begin{equation}\label{ch05:eq_arx3}
  K_e(t)=\int_0^\infty
    \frac{u^{q-1}A_q(-u,t)}
      {\Gamma(q)(u+b_e)^{m_0}\prod_{a=1}^r(u+x_{ea})}\,\dd u,
  \tag{ARX3}
\end{equation}
where $b_e$ is the fixed positive squared mass. Fourier transformation of the
series internal lines gives the denominator product; equivalently one may
combine Schwinger parameters. The absolutely integrable product justifies all
substitutions.

Take $x_{ea}$ distinct, nonzero and of sufficiently small modulus, and loop a
small circle around $x_{ea}=0$. Partial fractions and cutting the integral at
zero, subtracting the value of the numerator at the pole as in \textsf{SV1},
show that $K_e$ increases by
\begin{equation}\label{ch05:eq_arx4}
  -2\pi i\,
  \frac{(-x_{ea})^{q-1}A_q(x_{ea},t)}
       {\Gamma(q)(b_e-x_{ea})^{m_0}
        \prod_{c\ne a}(x_{ec}-x_{ea})}. \tag{ARX4}
\end{equation}
On the disk used for the numerator expansion there is a uniform bound
$C(1+t)^b\exp(C\sqrt{\epsilon t})$, while the remainder of the original
integral still has absolute control in real $u$. For sufficiently small
$\epsilon$, the product over all paths is absorbed by the exponential tail of
$H$, and any finite number of extra position polynomials is also allowed.
Hence this is an equality of analytic continuation of the \emph{whole graph},
not merely a formal insertion of a subintegral jump into another integral.
The denominators are used only to exhibit branch motion; they do not enter the
actual readout formula.

Let $D$ be the determinant \eqref{ch05:eq_arx2} after replacing every $w_e$ by
the actual $K_e$. If $D$ vanished identically, looping independently around
all masses would give dense independent integer shifts, so $D$ would still
vanish after any replacement
\begin{equation}\label{ch05:eq_arx5}
  K_e\ \rightsquigarrow\ \sum_{a=1}^r u_{ea}A_q(x_{ea},t_e).
  \tag{ARX5}
\end{equation}
Indeed, add an arbitrary linear combination to each $K_e$ and extract the
highest homogeneous degree $r$ in the $u_{ea}$. The nonzero factor in
\eqref{ch05:eq_arx4} can be absorbed. For each $e$, $D$ is a homogeneous
degree-$r$ functional of the path kernel. Comparing the coefficient of
$\prod_{e,a}u_{ea}$ in \eqref{ch05:eq_arx5} shows that its complete symmetric
polarization vanishes on arbitrary $r$-tuples of small argument angular
kernels. The $x$ variables may now be taken holomorphically at zero and
differentiated arbitrarily many times separately in each $x_{ea}$. By the
Taylor coefficients of $A_q$, the polarization vanishes on arbitrary $r$
monomials for each path and hence on arbitrary polynomials, contradicting
\eqref{ch05:eq_arx2}. Thus the required determinant is not identically zero.

In the physical positive domain, $D$ is the determinant of derivatives of the
\textsf{RCX1} table at $w=0$ multiplied by a nonzero constant. Real analyticity
gives an open dense set; the finitely many exceptions on a generic rational
mass line follow from regular singular finite Puiseux-log expansions as in
\textsf{TR}, \S3. This also shows that no graph value needs to be evaluated
sequentially along the parameter. Step 2 then applies \textsf{RCX1} directly:
$l$ ordinary series lines add $l-1$ bivalent internal vertices, and the loop
count is $(m-1)+(kh+2)=m+kh+1$. For $v<d+2$, positive-mass tree branches fill
the missing vertices without changing the old Gram entries. Finally, for the
single-pair table $1,t_*,\dots,t_*^{r-1}$, the relevant entries are moments
$\int t_*^{b_j}\prod w_e\,d\mu_H$; their Hankel matrix is positive definite
after multiplication by nonzero column factors, so Step 1 is unnecessary.
\end{proof}

\paragraph{Skeleton and unbounded treewidth.}
For $v\ge2d+4$, the complement of $E$ is connected: every vertex is at
distance $>d+1$ from the first or last vertex, and those two extreme vertices
are joined through the complement. Taking $H$ to be this complement, with all
powers $q$ and all masses equal, the first-step paths together with the
closure path before insertion of the series subgraphs form a subdivision of
$K_v$. After inserting the bubble and the banana copies and then compressing
all series two-point blocks and bivalent internal vertices, the skeleton
remains the complete graph $K_v$. Its loop number is
\[
  \binom{v-1}{2}+kh+1.
\]
For fixed $v,k,h$ one can make the degree $D$ arbitrarily large by changing
only the subdivisions of the same skeleton; letting $v$ vary makes both the
loop number and the treewidth unbounded. If a simple graph is required, insert
a private bivalent vertex on each multiple edge and use the numerator
representation below to keep the same response, or split an edge of power at
least two into two positive powers of the same mass. Splitting parallel lines
equally is used only when such powers are allowed.

\paragraph{Physical boundary and the numerator version without extra loops.}
Any finite Jacobian row given by position monomial insertions is equivalent to
differentiating with respect to external injections at the specified values;
in momentum space each term is a positive-power scalar plus a polynomial
numerator and converges absolutely term by term. To obtain one common
denominator, take the maximum power on each edge and clear denominators edge
by edge. If a multiple edge is replaced by two segments of the same squared
mass and the old power is one, one may use two power-one edges and multiply the
numerator by the extra denominator factor; this cancels it. This is only a
numerator representation on a simple graph, not a new irreducible topology.
When the core already has a line on every pair (for instance when $H$ itself is
complete), the original scalar rising-power table of \textsf{FR3} gives
arbitrary directions directly, with no momentum numerator needed.

There is also an optional device using one common polynomial insertion $U$:
all non-readout paths may then be omitted. Choose $r$ generic real position
points $Y_j$ such that $(P_i(Y_j))_{i,j}$ is invertible and the values
$t_*(Y_j)$ are distinct; both conditions define a nonempty dense open set. On
$\operatorname{span}\{P_i\,t_*^\ell:0\le\ell<r\}$, the positive Gram inner
product of the old graph represents the sum of evaluations at these $r$
points as an inner product with some $U$. Consequently
$\det(\int P_i U t_*^\ell\,\dd\mu_H)$ is the evaluation determinant times a
Vandermonde determinant and is nonzero. Thus generic rational coefficients of
$U$ suffice; even on the finite coefficient grid $\{0,\dots,r\}$ for each
coefficient of a given generating table, at least one choice succeeds because
the determinant has total degree at most $r$. This is an existence and generic
symbolic-parameter statement and does not require prior knowledge of the Riesz
coefficients in the representation. It proves the table for $UP_i$, not the
original table without $U$, and reduces the added cost to $kh+2$ loops.

\emph{Relative to the usual two-point closure.} In \textsf{SV}, strong
conclusions follow from an originally unsolvable two-point rank. Here circuit
separation in the true position space and polarization of the angular kernels
expose all mixed numerators inside a single two-point channel, and the
reflections of \textsf{RCX} then push them jointly to the prescribed mixed
level. Neither step replaces the original physical readings by a maximal cut.
Throughout this section the table is fixed: it consists of a complete batch of nonzero PG readings
at algebraic points, or fixed algebraic-coefficient rational combinations of such readings
whose actual denominators are nonzero. Zero readings are deleted before taking transcendence
degree or multiplicative rank. The function-field basis and multiplication matrices used
below are fixed; if the table were allowed to vary, degree and height estimates would have
to be supplied explicitly.

Consider a nonempty finite list $\mathbf{z}=(z_1,\dots,z_s)$ of nonzero
complex numbers. Put $r=\trdeg_\Q\Q(\mathbf{z})$, and let $m$ be the rank of
the subgroup of $\C^\times/\mu_\infty$ generated by $\mathbf{z}$; thus
$m\ge r$. For integers $d,L\ge 1$ define the finite value set
\[
  A(d,L)=\Bigl\{\sum_{|\alpha|\le d}c_\alpha\mathbf{z}^{\alpha}:
       c_\alpha\in\{0,\dots,2^L-1\}\Bigr\}.
\]
The following purely algebraic counting theorem is unconditional and will
supply the lower bounds used below.

\begin{theorem}[Polynomial value count; \textsf{RCt}]\label{ch05:thm_rc_t}
For a fixed table $\mathbf{z}$ there exist constants $c_{\mathbf{z}},C_{\mathbf{z}}>0$
such that, for all sufficiently large $d$ and all $L\ge1$,
\begin{equation}\label{ch05:eq_ct1}
  c_{\mathbf{z}}\,U_{\mathrm{cnt}}(d,L)
  \le \log\# A(d,L)
  \le C_{\mathbf{z}}\,U_{\mathrm{cnt}}(d,L),
\end{equation}
where
\[
  U_{\mathrm{cnt}}(d,L)=
  \begin{cases}
    d^r L, & m=r=s,\\
    d^r(L+\log(2d)), & m=r<s,\\
    d^r(L+d), & m>r.
  \end{cases}
\]
\end{theorem}

\begin{proof}
Choose $r$ algebraically independent entries as a transcendence basis
$x_1,\dots,x_r$, and let $b=[\Q(\mathbf{z}):\Q(x_1,\dots,x_r)]$. Fix a
basis of the function field over $\Q(x_1,\dots,x_r)$ containing $1$.
Multiplication by each $z_i$ has a matrix $M_i$; choose a common nonzero
integer Laurent denominator $q$ and set $B_i=qM_i$. After multiplying a
polynomial $P$ of degree at most $d$ by $q^d$, the vector identity
\[
  q^d P(\mathbf{z})\cdot 1
  =\Bigl(\sum_{|\alpha|\le d}c_\alpha q^{d-|\alpha|}
           \prod_i B_i^{\alpha_i}\Bigr)(1)
\]
expresses every entry through polynomials in $x$ of degree $O(d)$ and
integer coefficient bit length $O(L+d)$, with $O(d^r)$ independent
coefficient positions. This gives the general upper bound
$\log\# A(d,L)=O(d^r(L+d))$.

When $m=r$, choose free generators $x_1,\dots,x_r$ of the free part and a
root of unity $\zeta$ such that $z_i=\zeta^{b_i}x^{a_i}$ with
$a_i\in\Z^r$. Each lattice exponent contributes a fixed-size integer sum
with coefficients of bit length $O(L+\log(2d))$, and there are $O(d^r)$
lattice points. If $s=r$, the values are distinct and the count is
$2^{L\binom{d+s}{s}}$, giving the first line. If $s>r$, select $r$ linearly
independent exponent columns and lattice points inside
$0\le k_j\le\lfloor cd\rfloor$, translating them near $d/(3s)$ so that
adding a nonzero integer kernel vector $v$ (multiplied by the order of
$\zeta$ so that $\mathbf{z}^v=1$) stays in the nonnegative degree-$d$ box.
The fibers obtained by adding $jv$, $0\le j\le\lfloor cd\rfloor$, are
disjoint; in each fiber at least $1+\lfloor cd\rfloor(2^L-1)$ distinct
integer sums occur, while distinct fibers give $\Q$-linearly independent
algebraic multiples of distinct Laurent monomials in the transcendence
basis. This proves the second line. The case $r=0$ is handled by the same
fiber count on the torsion-free lattice.

It remains to treat $m>r$. Choose $k=r+1$ multiplicatively independent
entries among the slots; after an integral unimodular change of Laurent
variables and multiplication by a monomial, every integer relation among
them is generated by a primitive irreducible Laurent polynomial
\[
  f(X,Y)=\sum_{j=0}^{b}a_j(X)Y^j,\qquad b\ge1,
\]
with $a_0,a_b$ each a nonzero integer times a monomial. A common box of
degree $O(n)$ in the new variables corresponds after translation (by a
nonzero monomial at the given point) to the original nonnegative
degree-$O_{\mathbf{z}}(n)$ box. If an integer factor of $a_b$ has modulus
greater than $1$, distinct $0$--$1$ polynomials cannot differ by a nonzero
multiple of $f$, since the leading $Y$-row would have all integer
coefficients divisible by that factor; the integer box then already gives
the required count. Otherwise divide by $a_b$, obtaining a monic Laurent
integer polynomial in $Y$ with $|a_0|=1$ on the torus.

We claim that some point $|X_i|=1$ admits a root of $|Y|>1$. Otherwise all
roots have modulus at most $1$; taking absolute values in the constant term
forces all roots onto the unit circle. Raising all roots to a prime power
$p$ and forming the monic polynomial $f_p(X,Y)$ of the $p$-th powers gives,
by Frobenius, $f_p(X,Y)\equiv f(X^p,Y)\pmod p$. Each coefficient has at
most $2^b$ terms after the substitution, so its Fourier coefficients on the
unit torus are bounded in modulus by $2^b$; for every prime $p>2^{b+1}$ the
two sides therefore coincide as Laurent polynomials. Consequently raising
a torus zero of $f$ to the $p$-th power again produces a zero. Let $M$ be
the product of all primes at most $2^{b+1}$; every prime divisor of
$n=1+Mj$ is larger than $2^{b+1}$, so for a given torus point $t'$ one has
\[
  0=\sum_\alpha f_\alpha(t')^\alpha\bigl((t')^{M\alpha}\bigr)^j
\]
for all $j\ge0$. Multiplicative independence makes the bases
$(t')^{M\alpha}$ pairwise distinct, and Vandermonde invertibility for
consecutive $j$ forces all $f_\alpha$ to vanish, a contradiction.

Hence on a Zariski-open subset of the unit torus there is a simple root
branch $Y=Y(X)$ with $|Y|\ge\rho>1$. Choose an open product box in the
angular variables and a fixed integer tuple $(l_i)$ so that the monomials
$X_1^{l_1j_1}\cdots X_r^{l_rj_r}$ are orthogonal on this box. Let
$N=n^r$ and choose binary coefficient rows of length $N$ in the box
$0\le j_i<n$, with pairwise Hamming distance at least $N/4$; the greedy
ball bound $\sum_{j\le N/4}\binom Nj\le(4/3)^N3^{N/4}<2^N$ gives at least
$e^{cN}$ such rows. Fix $g$ with $\sum_{j\ge1}\rho^{-gj}<1/2$, and form the
polynomials $\sum_{j=0}^{n-1}A_j(X)Y^{gj}$ with independent choices of the
binary rows. If two values coincided at the chosen point, their difference
would be divisible by $f$ and would vanish on the whole analytic branch.
After removing the highest row where they differ, the remaining leading
norm is at least $\sqrt N/2$, whereas the tail has norm strictly less than
$\sqrt N/2$ because $|Y|\ge\rho>1$. Hence at least $e^{cNn}$ distinct
values occur in a box of size $O(n)$; with $d\asymp n$ this yields
$\log\# A(d,L)\gg d^r(L+d)$ for the general case.
\end{proof}

\emph{Fixed-table hypothesis.} The function-field basis and multiplication matrices used
in this proof are fixed. If the table is allowed to vary with the graph or kinematics, the
degree and height of the multiplication matrix must be estimated explicitly; the constants
above are not asserted uniformly in the graph.

Now define
\[
  \cC_{\mathbf z}(d,L)
   =\max_{\substack{\deg P\le d,\ P\in\Z[\mathbf X]\\
        \|P\|_\infty<2^L,\ P(\mathbf z)\ne0}}
       \log^+\frac1{|P(\mathbf z)|}.
\]
All values of degree-$d$, height-$L$ integer polynomials at $\mathbf z$ lie
in a disk of radius $e^{O_{\mathbf z}(L+d)}$. Separating distinct values on
a grid therefore gives, for $r\ge1$,
\[
  \cC_{\mathbf z}(d,L)\ge \tfrac12\log\# A(d,L)-O_{\mathbf z}(L+d).
\]
Combined with Theorem~\ref{ch05:thm_rc_t}, this proves the next
unconditional lower bound. (For $r=0$ the counting part remains valid, but
the near-zero statement is not applicable; for example, integer readings
can be exact.)

For a finite list $\mathbf z$ of transcendence degree $1$, length $s$, and
multiplicative rank $m$, set
\[
  U(d,L) = \begin{cases}
    dL & m = s = 1,\\
    d(L + \log(2d)) & m = 1 < s,\\
    d(L + d) & m \ge 2.
  \end{cases}
\]
To decide $m$ from an ideal, work in the fraction field of
$\overline{\Q}[\mathbf Z]/I$, where ranks and constants are exact algebraic
operations; first compute the dimension. In dimension one choose a
transcendental coordinate $x$. If any logarithmic differential quotient
$u_i=x\partial_x z_i/z_i$ is not a rational constant, then $m>1$. Otherwise
write $u_i=a_i/b_i$ in lowest terms with $b_i>0$; then
$c_i=z_i^{b_i}/x^{a_i}$ has zero derivative and is algebraic. All $c_i$ are
roots of unity exactly when $m=1$: differentiation recovers a power relation
in one direction, while raising each $c_i$ to its order gives it in the other.
Root-of-unity membership is checkable up to order $2[\Q(c_i):\Q]^2$. A purely
algebraic ratio is not identified with a root-of-unity ratio.

More generally, when $r=\trdeg\Q(\mathbf z)$ is arbitrary, choose $r$
algebraically independent slots $x_1,\dots,x_r$. If any
$x_j\partial_{x_j}z_i/z_i$ is not a rational constant, then $m>r$; here one
uses the logarithmic differential quotient and no branch of the logarithm is
required. Otherwise clear denominators jointly in all $j$ and test whether
the resulting constant monomials
$z_i^b/\prod_j x_j^{a_j}$ are all roots of unity. The same proof applies over
the algebraic-closure constant field, so all three rows of
Theorem~\ref{ch05:thm_rc_t} can be determined from the exact ideal. Knowing
only the transcendence degree is generally insufficient to decide the
cancellation scale.

\begin{proposition}[Unconditional cancellation lower bound; \textsf{Cv} lower]\label{ch05:thm_cv_lower}
Let $\mathbf z$ have $\trdeg_\Q\Q(\mathbf z)=1$. There exist
$c_{\mathbf z}>0$ and $L_{\mathbf z}\ge1$ such that for all sufficiently
large $d$ and all $L\ge1$ (with $L\ge L_{\mathbf z}$ when $m=s=1$),
\begin{equation}\label{ch05:eq_cv_lower}
  c_{\mathbf z}\,U(d,L)\le \cC_{\mathbf z}(d,L).
\end{equation}
\end{proposition}

\begin{proof}
The function $U(d,L)$ is $U_{\mathrm{cnt}}(d,L)$ of
Theorem~\ref{ch05:thm_rc_t} with $r=1$. On all three rows the grid argument
above gives $\cC_{\mathbf z}(d,L)\ge \frac12\log\#A(d,L)-O(L+d)
\ge cU(d,L)$ for sufficiently large $d$ and $L$, except that the finitely
many small-$L$ exceptions in the first row are absorbed by increasing
$L_{\mathbf z}$. No new comparison hypothesis is used.
\end{proof}

\begin{proposition}[Conditional cancellation upper bound; \textsf{RCv1}]\label{ch05:prop_rcv1}
Assume the quantitative period-comparison hypothesis \textsf{RFr4} in the
arbitrary-degree fixed-reading form supplied conditionally by
Theorem~\textsf{RA}$_\infty$ of Chapter~\ref{ch:atg_conditional}
(equation~\eqref{ch14:eq_a2}; see also
Remark~\ref{ch14:rem_rcv1_link}): for each fixed smooth period-geometry table
and fixed finite family of rational readings there is, for every
$\epsilon>0$, a constant $C_\epsilon$ such that for every integer polynomial
$P$ of degree $d\ge1$ and coefficient height $L\ge1$ and every nonzero
evaluated reading $\mathbf z$, $P(\mathbf z)\ne0$ implies
\[
  -\log|P(\mathbf z)|\le C_\epsilon(dL)^{1+\epsilon}.
\]
The scalar reading case of this inequality is conditional on the chain
\textsf{RMp} $\Rightarrow$ \textsf{RFr4} $\Rightarrow$
\textsf{RA}$_\infty$ isolated in Chapter~\ref{ch:atg_conditional}, and the
finite-family packaging is retained here as an explicit conditional
hypothesis; no unconditional proof of \textsf{RFr4} or
\textsf{RA}$_\infty$ is claimed. Under this hypothesis,
for all sufficiently large $d$ and all $L\ge 1$ (with $L\ge L_{\mathbf{z}}$ when $m=s=1$),
\begin{equation}\label{ch05:eq_cv1}
  c_{\mathbf{z}}\, U(d,L) \le \cC_{\mathbf{z}}(d,L) \le C_{\mathbf{z},\epsilon}\, U(d,L)^{1+\epsilon}.
\end{equation}
\end{proposition}

\begin{proof}[Conditional proof]
For $m=1$, choose a Laurent monomial $x$ generated by the actual free part of
the readings, so that $z_i=\zeta^{a_i}x^{b_i}$ with $\zeta$ a root of unity
and $x$ transcendental. Substituting into $P$ and multiplying by
$x^{O(d)}$ to clear denominators produces a univariate polynomial of degree
$O(d)$ with coefficients in a fixed cyclotomic field and joint height
$O(L+\log(2d))$. The fixed-reading bound \textsf{RFr4}/\textsf{RA}$_\infty$
applies to this fixed point and fixed extension field, and clearing
denominators costs $O(d)$. If $s=1$, apply the fixed-reading bound (A2)
directly to $z$. This gives the first two rows of \eqref{ch05:eq_cv1}.

For $m\ge2$, choose one transcendental slot $x$ and use the fixed function
field basis and multiplication matrices of the proof of
Theorem~\ref{ch05:thm_rc_t} to write
\[
  C(x)=\sum_\alpha c_\alpha q(x)^{d-|\alpha|}\prod_i B_i(x)^{\alpha_i}.
\]
If $P(\mathbf z)\ne0$, then $C$ represents multiplication by the nonzero
field element $q(x)^dP(\mathbf z)$, so
$R=\det C\in\Z[X]$ is nonzero. Its degree is $O(d)$ and its coefficient
bitlength is $O(L+d)$; the case of a nonzero integer constant term can also
be treated directly. Apply the single-reading form of
\textsf{RFr4}/\textsf{RA}$_\infty$ to $R$. Under the actual embedding, the
row vector of complex values of the function-field basis is a nonzero left
eigenvector of $C$ with eigenvalue $q(x)^dP(\mathbf z)$. Every other
eigenvalue has absolute value at most $\exp(O(L+d))$, as is immediate from
the matrix norm. Hence
\[
  |R(x)|\le e^{O(L+d)}|P(\mathbf z)|,
\]
which yields the third row. Even if other readings have large absolute values
at different embeddings, this loss is paid only a fixed number of times. No
growing-rank Hodge system is needed for the growing-degree polynomial $P$.
The lower bound is the unconditional Proposition~\ref{ch05:thm_cv_lower}.

\emph{Fixed-table hypothesis.} The function-field basis and multiplication
matrices used above are fixed. If the table is allowed to vary with the graph
or kinematics, the degree and height of the multiplication matrix must be
estimated explicitly; the constants here are not asserted uniformly in the
graph.

\emph{Jump in the worst cancellation power.} Adding one algebraically related
complete reading changes the worst cancellation power of a two-variable or
multivariable integer test from one to two. For fixed sufficiently large $L$,
this transition occurs if and only if $m>1$. The theorem measures the
distance of a nonzero readout value from zero; actual zeros are deleted and
are not included in the maximum defining $\cC_{\mathbf z}(d,L)$. In the
remaining case $m=1$, the first two rows apply, with the $s=1$ row using the
fixed-reading bound (A2) and the large-$L$ threshold above.

\paragraph{Three answers for one graph.}
For the two-dimensional vacuum bubble take
$x=J_{11}=\log 2$, $y=J_{21}=1-x$ and $w=J_{12}=x-\tfrac12$, with squared
masses $1,2$ and the normalization of \textsf{RCr}, \S3. Lindemann's theorem
makes $x$ transcendental, so the following rank assertions and lower bounds
do not depend on a new comparison hypothesis.

\begin{itemize}
\item Reading only $x$ has scale $dL$.
\item Reading $x$ twice, or reading $x$ and $-x$, has scale
$d(L+\log(2d))$.
\item Reading $x$ and $y$ already gives $m=2$, because
$xy'/y=-x/(1-x)$ is not constant; the full table does as well. Even when every
coefficient is given one absolute bit, there exist nonzero polynomials with
$-\log|P|$ of order at least $d^2$. Reading $x$ and $2x$ behaves the same
way, the obstruction coming from the constant $2$ itself.
\end{itemize}

This change depends on the chosen readout coordinates. The same information
under an arbitrary rational linear change of basis need not have the same
coefficient-box precision. For example, passing from a repeated slot to a
second slot multiplied by $2$ changes only coordinates in the algebraic
relation ideal, but it changes the allowed integer box. To pass from a
homogeneous table to an inhomogeneous one, choose a nonzero pivot reading
$z_0$, divide all slots by it, and multiply back by $z_0^d$. The difference
in $-\log$ is $O(d)$, which does not affect the leading $d^2$ or
$d\log d$ scale.

\end{proof}

\begin{remark}[Coefficient box]
The table is fixed: if it varies with graph or kinematics, degree and height
of the multiplication matrix must be estimated explicitly. Conversely, if a
graph has a common positive-measure denominator, absolutely integrable
directions $\{P_i\}$ and reads $1$, gluing $d$ copies at a common vertex and
taking independently $P_i$ or the unit direction on each copy gives, by
Fubini, every complete product reading of total degree $\le d$. The copies
use the same denominator, and only the numerator changes; the multiplier is
an absolutely integrable finite sum, so absolute convergence is preserved.
If one wants the loop matroid to remain indecomposable and does not want tree
edge denominators to cancel directly, see the all-positive-power construction
of \textsf{RGraph}. Here $L$ measures coefficient bitlength in this specified
direction table; raw momentum numerators or all positive-power scalar
coefficients require an additional basis-change loss.
\end{remark}

\subsection{Semi-abelian Jacobian period matrices via Feynman graphs (\textsf{JR}, \textsf{JM})}
\label{ch05:sub_jr_jm}

Let $H$ be a connected graph with $h$ loops, $2h$ edges, and
\[
  |S| > 2\ell(S)\qquad(\varnothing\ne S\subsetneq E(H)).
  \tag{JR1}
\]
For instance, one may take the torus grid $C_n\square C_n$ minus one vertex,
$n\ge5$, which has unbounded treewidth. Pick two distinct edges $e_0,e_1$,
open $e_0$ into a massless two-terminal graph $B$ by injecting $q,-q$ along the
original two ends, take power $3/2$ on $e_1$ and power $1$ on all other edges
of $B$, and insert a positive-mass series chain $W(t)$ ($t=q^2$) across $e_0$,
with zero extra injection at every chain point. The full graph is a Euclidean
vacuum graph with $h$ loops; polynomial numerators in $t$ are allowed.

\begin{theorem}[Hyperelliptic periods (\textsf{JR}) and semi-abelian period matrices (\textsf{JM})]\label{ch05:thm_jr_jm}
\begin{enumerate}
  \item \emph{(\textsf{JR1--7}):} There exists $b_B>0$ depending only on $B$
  such that $A_B(q)=b_B(q^2)^{-3/2}$ for $q\ne0$ and
  \[
    I_B[W]=b_B\int_0^\infty W(t)\,\frac{\dd t}{\sqrt t},
  \]
  with full-graph absolute convergence equivalent to absolute convergence of
  the right-hand side. In particular one unit-power unit-mass line calibrates
  $I_B^0=I_B[(1+t)^{-1}]=\pi b_B$, and
  $J_B[W]=\pi I_B[W]/I_B^0$ removes the same constant for all chains, powers,
  numerators, Jacobians and rows.

  For any real hyperelliptic curve
  $C:y^2=-\prod_{\ell=1}^{2g+2}(x-a_\ell)$
  ($a_1<\cdots<a_{2g+2}$, $g\ge1$) over $k=\Qbar\cap\R$ with $g+1$ real
  ovals, every antisymmetric chain $\gamma_{a,b}$ on the first $g$ ovals
  ($x(t)=(a+bt)/(1+t)$) and every antisymmetric $1$-form $R(x)\,\dd x/y$ with
  at most simple poles at real points $Z$ on the last oval is realized by a
  positive-mass chain. Put
  \[
    S(t)=-(b-a)\prod_{a_\ell\ne a}
      \bigl[(a-a_\ell)+(b-a_\ell)t\bigr].
  \]
  Then $S(t)>0$ for $t\ge0$, $S(t)$ is a nonzero positive constant times
  $\prod_{j=1}^{d_s}(t+\mu_j)$ with $\mu_j>0$, where $d_s=2g$ for a closed
  chain and $d_s=2g+1$ for an open chain, and
  $f(x(t))=tS(t)/(1+t)^{2g+2}$. The chain integral is
  \[
    \int_{\gamma_{a,b}} R(x)\frac{\dd x}{y}
    = J_B\!\left[\frac{2(b-a)(1+t)^{g-1} R(x(t))}{\sqrt{S(t)}}\right].
  \]
  If the finite poles of $R$ are real and outside the integration segment,
  partial fractions write
  \[
    R(x)=\frac{U(x)}{\prod_{\lambda\in Z}(x-\lambda)},\qquad
    \deg U\le g-1+|Z|, \tag{JR6}
  \]
  because $\dd x/y$ has a zero of order $g-1$ at the two points at infinity
  and is the local generator at finite points, while antisymmetry makes the
  quotient invariant under $\iota$. All such rows share one chain, the only
  extra factors being $|Z|$ unit-power positive-mass factors, and
  substitution in the displayed integral cancels the common power of $1+t$.

  Put $u_j=\mu_j$, $T_k=J_B[t^k/\sqrt{S(t)}]$ and
  $M(c)=J_B[1/((t+c)\sqrt{S(t)})]$. All readouts reduce linearly to
  $d_s+|Z|$ numerator-free scalars $M(c)$, with $c=(\lambda-a)/(\lambda-b)$,
  by partial fractions, long division and the boundary-free derivative
  $\frac{\dd}{\dd t}(t^{k+1/2}S(t)^{-1/2})$ for $0\le k\le g-1$. Explicitly,
  \[
    (2k+1-d_s)T_k
      =\sum_{j=1}^{d_s}\left(
        \sum_{l=1}^{k}(-u_j)^lT_{k-l}
        +(-u_j)^{k+1}M(u_j)\right), \tag{JR7}
  \]
  whose leading coefficient never vanishes. One power raise or one extra
  series line suffices; no closed-form integral is required and no boundary
  constant is subtracted at either end. (A one-dimensional all-massive
  version for arbitrary rational $A_B(q)$ also holds, as detailed below.)
  \item \emph{(\textsf{JM}):} Given a quotient
  $\varphi:\operatorname{Jac}C\to A$ ($a=\dim A>0$) over $k$, points
  $P_1,\dots,P_s\in A(k)$ independent modulo torsion, and
  $Q_1,\dots,Q_t\in A^\vee(k)$, let $G$ be the split torus extension obtained
  by fiber products of the rigidified Poincar\'e line bundles
  $\mathcal P_{X,Q_i}^\times$ over $A$, with kernel $\mathbb G_m^t$; only the
  torus is split, not $G$ itself. Let
  $T_j\in G(k)$ lie over $2P_j$. There exist $a$ real closed-loop columns and
  $s$ marked-point columns forming the $(a+t)\times(a+s)$ real period matrix
  \[
    \mathcal P_G=\begin{pmatrix}U&V\\ W&X\end{pmatrix}, \tag{JM1}
  \]
  with
  \[
    X-WU^{-1}V=(\lambda_i(T_j))_{i,j}, \tag{JM2}
  \]
  where $\lambda_i:G(\R)\to\R$ is the unique continuous absolute-value
  logarithm extension. Here $U$ is a finite-index change of a real period
  basis of $A$ (index $1$ when $A=\operatorname{Jac}C$, $\varphi=1$), the
  columns of $V$ are exponentials of $2P_j$ in the real Lie algebra, each
  closed-loop column uses one \textsf{JR} chain, each marked column uses a
  signed sum of at most $g$ chains, and the total number of unit-power
  massive lines per chain (besides the square-root lines) is at most
  $(t+1)(g+s)$, uniformly independent of the heights of $P_j,Q_i,T_j$, the
  size of $H$, and $[k:\Q]$. In the scalar-only formulation the whole table
  costs at most
  \[
    (a+gs)\bigl[\,2g+1+(t+1)(g+s)\,\bigr] \tag{JM3}
  \]
  values of $M$ from \textsf{JR7}. This bound depends only on dimensions and
  marks; no control of mass heights or bit complexity is asserted.
\end{enumerate}
In the general target $G'$, marked columns read the image of $T_j$ under the
torus squaring map by \textsf{JM6}, and the absolute-value logarithm does not
see signs. The same algebraic differentials are used in the $W$ and $X$
blocks. For the \textsf{JD} points $T_j$ one may take the actual real path; for
non-split real topology the torus sign may lie in the identity component, so
one must either verify the sign or read the image in $G'$ (the even-double
extension used by \textsf{JD} is checked in the next chapter).
\end{theorem}

\begin{proof}
For \textsf{JR2}, let $S'=E(H)\setminus S$. Then
$\ell_B(B\setminus S)=\ell_H(S')-1$, so $b(S)=h-\ell_H(S')$. Using
$|S'|\ge2\ell_H(S')+1$, one has
$\nu(S)\le|S|+\tfrac12\le2b(S)-\tfrac12$, which is exactly the two-terminal
absolute-convergence condition. Rotation and scaling give
$A_B(q)=b_B(q^2)^{-3/2}$ because
$\sum_{e\in B}\nu_e=2(h-1)+\tfrac32$. Tonelli and $\Gamma(2)=1$ then give
\textsf{JR2}; the endpoint $q=0$ is harmless. The treewidth family is
$C_n\square C_n$ minus a vertex: every non-singleton proper cut has at least
six edges by row/column counting, every proper vertex set with at least two
vertices spans at most $2|V'|-3$ edges, and the remaining grid has side
$n-1$, so treewidth is unbounded while \textsf{JR1} holds.

For every integer $d\ge2$, if the graph matroid of $H$ is connected, choose a
full-support rational distribution on spanning trees with $e_0$ absent with
probability $1/d$, and on $B=H-e_0$ set
$\nu_e=(d/2)\Pr(e\notin T)$. Then $0<\nu_e<d/2$, and every nonempty proper
edge set satisfies $\sum_{e\in S}2\nu_e/d>\ell(S)$; hence
$A_B(q)=b_B(q^2)^{-(d-1)/2}$, the radial constant becomes
$b_B/\Gamma(d/2)$, and the calibration $J_B$ is unchanged. In $2$D all
powers can be $1/2$; in $4$D only one half-integer power is needed. If $d$
is even and $H$ satisfies \textsf{JR1}, start every edge at $d/4$ and
transfer the deficit from $e_0$ to $e_1$, keeping every proper-set inequality
strict by $1/2$; no analytic continuation in dimension is used.

For the general two-point formula, subtracting one vertex as origin and
solving the $d$-dimensional Gram system expresses the affine coordinates
rationally in the edge variables; equivalently one may use the circuit
relations of the hyperelliptic curve directly. Partial fractions followed by
the derivative $\frac{\dd}{\dd t}(t^{k+1/2}S(t)^{-1/2})$, whose boundary
terms vanish at both ends, gives \textsf{JR7} and the triangular reduction to
the scalars $M(c)$.
 
\emph{Proof details for \textsf{JM4}--\textsf{JM5}.} On the first $g$ real
ovals, the map $\prod_{i=1}^gO_i\to J(\R)^0$,
$(p_i)\mapsto\sum_i[p_i-o_i]$, is a diffeomorphism: evaluating
$x^l\dd x/y$ ($0\le l<g$) gives a nonzero Vandermonde determinant times local
nonzero factors (square-root parameters at branch points), so the image is
both open and closed. Given a divisor $D=\sum p_i$, the same determinant gives
$H^0(K_C-D)=0$; Riemann--Roch gives $h^0(D)=1$, so the fiber is the single
point. Distinguishing oval intervals gives injectivity, and the $g$ oval loops
form an integral basis of the real period lattice.

In the extension $B$ of degree-zero line bundles with $s$ fiber tensors, the
torus homomorphism $(u_w)\mapsto(\prod u_w^{d_{jw}})_j$ is surjective because
the $d$-matrix has row rank $s$; its kernel need not be connected. For $s=0$
this is just $J$. The Abel--Jacobi map $\psi$ is injective on invariant
differentials (see the cited generalized-Jacobian results; alternatively,
every class is a finite sum/difference of divisors avoiding $M$, and in
characteristic zero separability of the differential suffices, using that
complex points are not a countable union of proper closed subsets).
Translating tangent vectors along $U_*$ spans $\operatorname{Lie}B(\R)$:
otherwise a nonzero invariant differential would vanish on an open arc and
vanish identically by analytic continuation. Choose $b=g+s$ distinct
algebraic real points $z_l^0\in U_*$ so that
$(z_l)\mapsto\sum_l(\psi(z_l)-\psi(z_l^0))$ is a local diffeomorphism;
surjectivity of the exponential map on connected commutative real Lie groups
and division by a large integer $N$ solve
$2Y=N\sum_l(\psi(z_l)-\psi(z_l^0))$. Since the equations and the open-arc
condition are over $k$, real closed field transfer makes all $z_l$ $k$-points;
the resulting $k$-rational isomorphism of line bundles is extended by a
nonzero scalar to match the tensors. This simultaneously puts all poles on
the same retained arc and produces only positive masses; a general
Riemann--Roch moving lemma alone does not guarantee both. The total support
is at most $(t+1)(g+s)$ because there are $t$ sections plus $s$ active
divisor points.

\emph{Proof details for \textsf{JM6}.} Take
$u:C\to A$, $p\mapsto\varphi([p-o_1])$, so $u\iota=-u$, and set
$L_i=u^*\mathcal P_{\cdot,Q_i}$. On $D_j$ the tensor is naturally
$\mathcal P_{2P_j,Q_i}$ by the first double-extension law, and the prescribed
$b_j$ is the $i$-th fiber vector of $T_j$. Applying \textsf{JM5} to each
$i$ gives, after removing the retained poles, an algebraic lift
$\tilde u$ of $C$ to $G'$ defined using the $2Q_i$; the second
double-extension law shows that its group sums on $D_j$ are the image of
$T_j$ under $G\to G'$, which is the identity on $A$ and squaring on every
torus coordinate. Choose invariant differentials $\eta'_i$ on $G'$ pulling
back to $2\eta_i$ on $G$. Pulling back $\theta_l$ and
$\frac12\operatorname{Alt}\tilde u^*\eta'_i$
($\operatorname{Alt}=(1-\iota^*)/2$) gives \textsf{JM6}; in a regular frame
the invariant differential is $\dd\log$ in the fiber direction, so
subtracting it leaves a regular base differential and an arbitrary zero or
pole of the section produces only a first-order pole. Antisymmetrization
preserves the integrals on all chains and keeps the pole projections in the
last interval. No transcendental canonicalization coefficients are needed.
The continuous real logarithm extension is unique, e.g.\ via the canonical
metric of the rigidified Poincar\'e bundle (the first law is isometric; a
difference descends through the compact real image of $A$). With
$\lambda'_i=2\lambda_i$, the difference
$\eta'_i/2-\dd\lambda'_i/2$ is pulled back from a real invariant differential
on the base; hence the lower block of the period matrix is
$(LU,\;LV+(\lambda_i(T_j)))$, and eliminating $L$ proves \textsf{JM2}.
\end{proof}

\paragraph{All-massive one-dimensional version.}
No massless graph is needed. Take any connected two-terminal graph $B$ whose
edges have positive real algebraic masses and positive integer powers, with
fixed real algebraic injections allowed at internal vertices, and let the
new flow $q$ enter and leave at the two terminals. Use the co-tree as
independent momenta; tree denominators have a positive lower bound, so
absolute convergence holds. Fourier inversion gives each edge kernel
\[
  \frac{(-\partial_{m^2})^{\nu-1}}{(\nu-1)!}\,
  \frac{e^{-m|x|}}{m}.
\]
Fixing one vertex contributes $2^{1-|V|}$ from the independent momentum
conservation deltas. On every chamber ordered by the real vertex coordinates,
the gap variables give integrals $j!/(M-i(P+\epsilon q))^{j+1}$, yielding a
finite rational expression and a recomputable algorithm; Fourier inversion
may alternatively use Gaussian regularization of the conservation delta and
then the exponential decay of edge kernels.

At the two-point formula, setting $t=q^2$ makes the even radial measure
$\dd t/\sqrt t$ equal to the full-line measure $\dd q$ divided by the loop
measure. For a rational $A_B(q)$ with no real poles, denominator factors
decompose into positive quadratic factors; the square-root factors also
require only pole-free absolute integrability on the real axis. Using a new
series line from one end to the other, each added bivalent point absorbs a
momentum-shift difference and the two ends are adjusted together; the total
routing of the chain may be chosen arbitrarily among these shifts. For a
finite batch of $W$'s a common denominator and polynomial numerator table
gives readouts equal to the displayed integral divided by $\pi$, since the new
loop measure is $\dd q/\pi$. This allows non-real poles of $R$ as long as the
real axis is pole-free and absolutely integrable. The four-dimensional version
needs only one common calibration.

\subsection{Massless multi-line contact spectral probes (\textsf{J}, \textsf{JE})}
\label{ch05:sub_jet}

In flat $4$D Euclidean/Minkowski spacetime, consider two local contact
operators connected by $n\ge 2$ massless lines decorated by vacuum-polarization
chains $\sum_{b\ge 0} u^b(\log(k_E^2/\mu^2)-5/3)^b$, with contracted scalar
numerator $P(k_1,\dots,k_n)$ homogeneous of degree $2D$ (total momentum
$q=\sum k_i$ eliminated). Putting $e=(0,0,0,1)$, define the homogeneous
degree-$n$ polynomial
\begin{equation}\label{ch05:eq_j2}
  \cJ_P(z) = 4^{-D} \left. P_\delta(\partial_{a_1},\dots,\partial_{a_n})
  \prod_{i=1}^n \left(\sum_{t\ge 0} z_t \frac{(-1)^t}{t!}(2e\cdot a_i + a_i^2)^t\right)
  \right|_{a=0}.
\end{equation}
Here $P_\delta$ is the Euclideanized numerator and $P_E=(-1)^DP_\delta$.
The normalized integral is
\[
  I(q_E)=\pi^2\int\delta^{(4)}\Bigl(q_E-\sum_i k_i\Bigr)
    P_E(k)\prod_i(k_i^2)^{x_i-1}\frac{\dd^4k_i}{\pi^2},
\]
with spectrum $\pi^{-1}\operatorname{Im}I(-s-i0)$ (using the opposite-sign
convention changes only a global sign). Put $X=\sum_i x_i$,
$m=n+D-2$ and $L_E=\log(q_E^2/\mu^2)-5/3$. After removing $(q_E^2)^m$, the
Euclidean uncut value modulo local terms is
\[
  \frac{(-1)^{m+1}\pi}{\sin(\pi X)}
  \frac{e^{L_EX}\cJ_P(\mathbf x)}
       {\Gamma(m+1+X)\Gamma(m+2+X)}.
\]
Subtracting $L_E=-5/3$ fixes the analytic representative at the origin with
kernel $\pi X/\sin(\pi X)$. The operator $\cD_b$ has integer-order
coefficients (no polynomial coefficients) and is not the ordinary $b$-th
derivative obtained by identifying all $x_i$. The symbol
$\operatorname{Sym}$ averages over lines; keeping separate per-line variables
$z_{i,t}$ avoids that averaging. A per-line degree $d$ uses
$\lceil d/2\rceil\le t\le d$, so $D\le\sum t_i\le2D$, and any fixed
$4$D identity is automatic in \eqref{ch05:eq_j2}.

\begin{theorem}[Fourier dictionary (\textsf{J}) and even-photon $-2$ cancellation (\textsf{JE})]\label{ch05:thm_jet}
\begin{enumerate}
  \item \emph{(\textsf{J}):} Mapping $z_{t_1}\cdots z_{t_n}\mapsto \operatorname{Sym}_{\mathbf{x}}\prod_i F_{t_i}(x_i)$
  with $F_t(x) = \Gamma(1+t+x)/\Gamma(1-x)$ and setting $X=\sum x_i$,
  $m=n+D-2$, $L=\log(s/\mu^2)-5/3$, the normalized spectrum (modulo $s^m$)
  has generating kernel
  \[
    \cG_P(\mathbf{x};L) = \frac{e^{LX} J_P(\mathbf{x})}{\Gamma(m+1+X)\Gamma(m+2+X)},
  \]
  and the chain coefficients are extracted by $\cD_b = \sum_{|\alpha|=b}\partial^\alpha|_0$.
  (The Euclidean uncut integral modulo local terms multiplies by
  $(-1)^{m+1}\pi/\sin(\pi X)$.) The minimal subscript $t$ in $\cJ_P$ fixes
  the leading negative-axis Borel singularity at $v = -1-t$.
  \item \emph{(\textsf{JE}):} The probe is
  $\cO=P_+(x,y)+iP_-(x,y)$ with $x=(B+iE)^2$, $y=(B-iE)^2$,
  $P_\pm(y,x)=\pm P_\pm(x,y)$, where $P_\pm$ are real degree-$r$ homogeneous
  forms and $n=2r\ge2$; the factor $i$ is required by Hermiticity, so
  odd-parity rows cannot be treated as same-sign real squares after Wick
  rotation. Let $T_\pm$ be the Euclidean tensors corresponding to
  $P_\pm(X^2,Y^2)$, $X=E+B$, $Y=E-B$, and let
  \[
    h_j=\frac{\sum_\pm\langle T_\pm,(\sigma^{\otimes j}\otimes I)T_\pm\rangle}
              {\sum_\pm\|T_\pm\|^2},\qquad \sigma(X,Y)=(Y,X).
  \]
  Then $h_0=1$, $h_{\mathrm{odd}}=0$, and $h_n$ is the relative
  squared-norm difference of the two parities; mixed rows need no reflection
  relation. With $m=2n-2$,
  \begin{equation}\label{ch05:eq_je1}
    \cJ = m!(m+1)! \sum_{j=0,2,\dots,n} \binom{n}{j} h_j
          \left(\frac{z_2}{2}\right)^{n-j} \left(\frac{z_2}{2} - z_1\right)^j.
  \end{equation}
  The coefficient of the newly appearing $h_j$ in $R_j$ is
  $\binom nj/2^j$, so $R_2,R_4,\dots,R_n$ recover $h_2,\dots,h_n$
  triangularly; at $z_t=t!$ only $j=0$ remains, fixing the normalization.
  The second-derivative moment is
  $(z_2/2)\sigma+(z_2/2-z_1)I$; the extra $i^2=-1$ on odd rows cancels the
  total-swap eigenvalue, giving \eqref{ch05:eq_je1}.

  If $j\ge2$ is minimal with $h_j\ne0$, then the leading singularity is at
  $-2$ with first logarithmic branch of power $n+j-3$:
  \[
    R_k\sim(-1)^k e^{-2L}\frac{m!(m+1)!}{(m-2)!(m-1)!}
      \frac{j\binom nj h_j}{4}\,k!\,2^{-k}k^{1-j}. \tag{JE2}
  \]
  The derivative $\partial_{z_1}$ of \eqref{ch05:eq_je1} lowers the visible
  exponent by one and multiplies by $-j$, and the marked residue is $1/2$.
  In particular a pure-parity probe with $h_n=\pm1$ still has the $-2$
  branch. If and only if $h_2=\cdots=h_n=0$ (even $j$), the entire $-2$
  branch vanishes and the leading singularity moves to $-3$. For $n\ge4$,
  \[
    R_k\sim(-1)^k e^{-3L}\frac{n\,m!(m+1)!}{36(m-3)!(m-2)!}\,
      k!\,3^{-k}, \tag{JE3}
  \]
  while for $n=2$ the square-root denominator gives
  \[
    R_k\sim(-1)^{k+1}2e^{-3L}k!\,3^{-k}k^{-1}.
  \]
  Both come from the leading residue $1/6$ of $F_2$; the $+1$ pole of the
  Euclidean derivative still persists, so shifting the leading spectrum
  singularity does not automatically improve all Euclidean directions.

  Writing
  $xy(P_++P_-)(x^2,y^2) = \sum_{a=0}^{n+2} q_a u^{n+2-a} v^a$
  ($u=(x+y)/\sqrt{2}$, $v=(x-y)/\sqrt{2}$, $\lambda_a = n+2-2a$), complete
  cancellation of the $-2$ branch occurs along \emph{exactly} $2^r$ real
  projective lines modulo nonzero real scale (all rational), given by
  \[
    q_a \propto \epsilon_a \lambda_a \binom{n+2}{a},
    \qquad \epsilon_a = \pm 1,\quad 0\le a\le r,
  \]
  and parity reflection pairs them to $2^{r-1}$.
\end{enumerate}
\end{theorem}

\emph{\textsf{JE4}.} For $n\ge4$, multiply a complete-cancellation probe at
both ends by a nonzero real homogeneous $R(\tau)$ of degree $d$, with the
same degree bookkeeping $A,a,d,s_0$ as in \textsf{JD}. The leading
negative-axis singularity is exactly
\[
  -p=-3-2a,\qquad d_*=s_0=d-\mathbf 1_{a>0},
\]
with
\[
  R_k\sim(-1)^{k+d_*}e^{-pL}p^{d_*-1}C\,k!\,p^{-k}k^{-d_*},\qquad C>0,
\]
where $M'=m+2A$ and
\[
  C=\frac{m!(m+1)!}{6\cdot2^{s_0+1}(M'-p)!(M'+1-p)!}
    \sum_i\sum_{|T|=s_0}M^{\otimes T}\bigl[(R_i|_T)^2\bigr],
  \qquad M[\tau^y]=\Gamma(y+3)\Gamma(y)\quad(y>0).
\]
Here $T$ is chosen from the unmarked legs. For empty $T$ take the constant;
for nonempty $T$ every term contains all variables, so the positivity proof
of \textsf{JD3} applies. The proof shifts the single remaining power
$\prod_iF_2(x_i)/2$: at the marked point $x_i+\lambda_i=-3$ the residue is
$1/6$, other positive shifts contribute
$(-1)^y(y+2)!(y-1)!\,x_j$ with positive total sign, and a zero shift
contributes $2$. This yields an unbounded family in derivative order and
photon number without tuning spectral parameters; the operator remains a
two-point contact operator with no internal Maxwell tree.

\emph{Consequences.} A fixed real scale determines the entire column;
$\cJ_P=0$ gives the zero column. The leading singularity $v=-1-t$ can be
pushed later or weakened but cannot be eliminated entirely by unequal
dictionary terms. For positive probes (nonnegative on all positive-energy
timelike and light-cone momenta) the earliest nonzero bubble order is
determined by the minimal number of off-shell legs and can differ from the
leading negative-axis singularity; even if the bare real photon spectrum
vanishes, higher coefficients generate all single-zeta and corresponding
even-zeta rings. With fixed single-leg derivative bound and finite field
components, the dictionary-term count, ring operations and determination of
the leading singularity position are polynomial in $n$ and the target bubble
order (or in the width of a tensor-network elimination); arbitrary
integer-coefficient derivative order is allowed, and the fixed-order
assumption is only for the complexity upper bound. The further results are
\textsf{JR} (exact lattice rank and leading filter), \textsf{JA1}
(Gaussian-matrix criterion for same-sign Euclidean squares), \textsf{JE}
(the even-photon cancellation rows) and \textsf{JD} (Euler--Heisenberg
contact currents in odd $n\ge5$).

\begin{proof}
At non-coincident points,
\[
  \int\frac{\dd^4k}{\pi^2}\,e^{2ik\cdot y}(k^2)^{x-1}
    =\frac{\Gamma(1+x)}{\Gamma(1-x)}(y^2)^{-1-x}.
\]
Replacing each $k_i$ by $\partial_{y_i}/(2i)$ makes the total $2D$-fold
derivative contribute $(-1)^D$, which cancels the sign of $P_E$, leaving
$4^{-D}$. Rotation invariance and homogeneity extract
$(y^2)^{-n-D-X}$; evaluating the derivatives at $e$ and expanding
$(1+2e\cdot a+a^2)^{-1-x}$ yields \eqref{ch05:eq_j2}. Inverting the Fourier
transform with the opposite-sign convention and the same $1/\pi^2$ constant
leaves the single power
$(q_E^2)^{m+X}\Gamma(-m-X)/\Gamma(m+2+X)$; reflection and the negative-axis
boundary value give the kernel. The derivation uses the distributional
Fourier transform at non-coincident points and then analytic continuation of
homogeneous distributions, without assuming an absolutely convergent
full-graph power strip. Any two local continuations differ by a
point-supported term, hence only by an external-momentum polynomial;
multiplying by $s^{-a}$ may make that polynomial ambiguity rational at
$s=0$, not part of the positive-$s$ spectrum. Physical logarithmic
coefficients are read after removing the common factor and fixing the local
representative.

For Part~(2), the single-leg second-derivative moment is
$(z_2/2)\sigma+(z_2/2-z_1)I$; its binomial expansion yields
\eqref{ch05:eq_je1}. Each choice of the second term in \textsf{J1} adds one
factor $x_i(1+x_i)F_0(x_i)/2$, so the lowest degree is $j$ and is
square-free, giving the triangular recovery of the $h_j$. The feasible
even-overlap vector lies in the $r$-simplex parameterized by
$p_a\propto q_a^2/\binom{n+2}{a}$; solving for the binomial distribution
$w_b=2^{-n}\binom nb$ yields the $2^r$ rational sign choices.
\end{proof}

\emph{Simplex derivation and rationality.} Put $M=n+2$ and
$xy(P_++P_-)(x^2,y^2)=\sum_{a=0}^Mq_a u^{M-a}v^a$. Oddness in $y$ gives
$q_{M-a}=-q_a$; $P_+$ carries even $a$ and $P_-$ odd $a$, so
$q_0,\dots,q_r$ are arbitrary real coordinates and the central term
vanishes. Set
\[
  p_a=\frac{q_a^2/\binom Ma}{\sum_{i=0}^r q_i^2/\binom Mi}.
\]
Then
\[
  \sum_{j=0}^n\binom nj h_jt^j
  =\sum_{a=0}^r p_a
    \frac{(1+t)^{M-a}(1-t)^a-(1-t)^{M-a}(1+t)^a}{2t\lambda_a},
\]
and writing the left side as
$\sum_{b=0}^nw_b(1-t)^b(1+t)^{n-b}$ gives
\[
  w_b=\sum_{\substack{a\le\min(b,n-b)\\ a\equiv b\ (2)}}2p_a/\lambda_a,
  \qquad p_a=\tfrac12\lambda_a(w_a-w_{a-2}),\quad w_{-1}=w_{-2}=0.
\]
Thus the feasible even-overlap dictionaries form an $r$-simplex; every
$p_a\ge0$, $\sum p_a=1$ is realized by a real physical probe. The
full-cancellation point $w_b=2^{-n}\binom nb$ gives
\[
  p_a=\frac{\lambda_a^2}{M2^{n+1}}\binom Ma,\qquad
  q_a\propto\epsilon_a\lambda_a\binom Ma,
\]
so modulo overall sign there are $2^r$ rows and parity reflection pairs them
to $2^{r-1}$. Because this point is interior, small perturbations in every
even-overlap direction are realized, so every listed $j$ and both signs are
attained by real probes. Rationality holds only at the complete-cancellation
point; a general real perturbation is not automatically rational.

\emph{Scope.} The computation applies to the specified local contact chains
only; it does not cover arbitrary UV completions, other internal
propagators, coupled vertices, heavy-flavor matching, other renormalization
schemes, or independent mass thresholds. In the photon-chain interpretation
the vertices are normal-ordered field strengths, each extra light fermion
loop contributes two photon legs and one vacuum-polarization chain, and a
self-contraction is scaleless and vanishes; if composite operators are mixed
with finite coefficients, the corresponding rows must be supplied as input.
Other models, especially scalar lines, are here defined directly by the
specified logarithmic chain family rather than claimed to exhaust the flavor
columns of an unspecified Lagrangian.

\subsection{Logarithmic primitive (\textsf{LP}), long axis (\textsf{LA}), moving scale (\textsf{XO}), and numerator shifts (\textsf{STn})}
\label{ch05:sub_lp_la_xo_stn}

\begin{theorem}[Monodromy lift of the second primitive (\textsf{LP})]\label{ch05:thm_lp}
For $n\ge 3$ and $a_i,w>0$, set
\[
  D_i=a_i\partial_{a_i},\quad D_I=\prod_{i\in I}D_i,\quad
  \Theta=\sum_iD_i,\quad \eta=w\partial_w,
\]
\[
  f_i(t)=\int_0^\infty e^{-a_i s-t/s}\frac{\dd s}{s},\qquad
  e_I=D_I\prod_i f_i,\qquad j_b(x)=\sum_{r\ge0}\frac{(-x)^r}{r!(r+b)!},
\]
$L=\log t+2\gamma$, $P(L)=\prod_i(-\log a_i-L)$, and define the convergent
integral
\[
  U = \int_0^\infty \bigl\{\mathbf{1}_{L<0} P(L) - j_0(wt)\prod_i f_i(t)\bigr\}\frac{\dd t}{t},
  \qquad U_I = D_I U.
\]
The cutoff presentation here is not itself required to be an algebraic period;
the complete convergent graph is used for pointwise comparison. One has
$\eta U = \Phi$, $\Theta U = P(0)-\Phi$, $D_i^2 U = -a_i F$, and modulo
$V_I = D_I\Phi$ and mass logarithms the map $X_I\mapsto U_I$ factors through
$R_n = \Q[X_i]/(X_i^2,\sum X_i)$ ($\dim = \binom{n}{\lfloor n/2\rfloor}$).
In the nilpotent series representation \textsf{LP5}, the joint monodromy on
$(f_p, z_p)$ acts by $f_p\mapsto f_{gp}$, $z_p\mapsto z_{gp}+\tau\beta(\nu p)$,
with $T\nu = g - M$ (and $\nu|_K = s\cdot 1$ for pure $w$-loops winding $s$
times around $0$; explicitly, $\nu=0$ for small mass loops,
$\nu=(\exp T-1)/T$ for large $w$-loops, and $\nu=\lambda u l$ with
$u=(1-\exp(-T))/T$ for the outermost threshold loop). Taking the finite part
$\operatorname{FP}$ at $\epsilon^0(\log\epsilon+2\gamma)^0$ satisfies
$\operatorname{FP}\int_0^\infty j_0(wt) e_I\,\dd t/t = -U_I$. The construction
adds primitive rows, constant rows and the lift on the strongly resonant
system; no transcendence of any fixed value is inferred merely from
unsolvability of the monodromy group.
\end{theorem}

For the monodromy table put
\[
  \cE=\Q[t_i]/(t_i^2),\quad T=\sum_i t_i,\quad \tau=2\pi i,\quad
  \varepsilon_i=t_i/\tau,\quad e=T/\tau,\quad
  B_a=\exp\!\Bigl(-\sum_i\varepsilon_i\log a_i\Bigr),
\]
\[
  \langle p,H\rangle=\tau^n\operatorname{top}(pH),\quad
  \beta(p)=\langle p,B_a\rangle,\quad
  G=B_aC(e)w^e\Bigl(1+\sum_{r\ge1}G_rw^{-r}\Bigr),
\]
\[
  C(e)=e^{-2\gamma e}\frac{\Gamma(1-e)}{\Gamma(1+e)},\qquad
  G_r=\sum_{|j|=r}(-e)_r(1-e)_r\prod_i\frac{(-a_i)^{j_i}}{(1-\varepsilon_i)_{j_i}^2},
  \qquad f_p=\langle p,G\rangle,
\]
\[
  z_p=\Bigl\langle p,\ B_a\Bigl\{\frac{C(e)w^e-1}{e}
    +\sum_{r\ge1}\frac{C(e)G_rw^{e-r}}{e-r}\Bigr\}\Bigr\rangle . \tag{LP5}
\]
The first fraction is defined by one-variable analytic continuation at $e=0$,
and the original series continues one order past its highest power. For all
$p$,
\[
  z_1=U,\qquad \eta z_p=f_p,\qquad (\eta+\Theta)z_p=\beta(p). \tag{LP6}
\]

\begin{proof}
Near the origin $f_i(t)=-\log a_i-L+O(t(1+|L|))$, with corresponding
estimates for finite log derivatives on positive-mass compact sets, and at
infinity there is exponential decay. With $\partial_wj_0(wt)=-tj_1(wt)$ and
the massless primitive identity, one obtains $\eta U=\Phi$; for $\Theta+\eta$
the two integrands give $t\partial_t$ and cancellation at the common lower
cutoff leaves only the upper endpoint $P(0)$; for $D_i^2$ the subtracted term
vanishes and the Bessel equation gives $D_i^2f_i=a_itf_i$. Iterating and using
the primitive relation restores $F$, giving
\[
  \sum_{i\notin I}U_{I+i}=D_IP(0)-V_I+\sum_{i\in I}a_iD_{I-i}F . \tag{LP4}
\]
The equal stratum is obtained by differentiating by labels first and then
averaging under permutations, yielding the $R_{\mathbf d}$ of \textsf{OX};
no extra relations in the quotient are assumed.

\emph{Proof of \textsf{LP5}--\textsf{LP6}.} The last two identities follow
termwise from the series. For the first, both sides have the same
$\log w$-derivative by the series, so only the high-energy constant is needed.
Replace the $e_\varnothing$ term in the defining integral by $P(L)$; the error
tends to zero: $j_0(wt)\to0$ for each $t>0$, on $0<t<1$ the error divided by
$t$ is $O((1+|L|)^n)$, and on $t>1,w\ge1$ one uses $O((wt)^{-1/4})$. In the
replaced expression use $B_a\exp(-eL)$ and take the top degree. For
$-1/4<\Re e<0$, the cutoff integral is $-1/e$ and the remaining Mellin
integral is
$e^{-2\gamma e}w^e\Gamma(-e)/\Gamma(1+e)=-C(e)w^e/e$; integration by parts
using $j_1=-j'_0$ (or the Bessel integral) gives the zero order of
\textsf{LP5}; the difference is analytic at zero.

\emph{Loop actions and \textsf{LP7}.} Put
$v=1-\exp(-T)$, $u=v/T$,
$l(p)=\operatorname{top}((\exp T-1)p)$, $\lambda=(-1)^{n-1}$. The three rows
are
\[
  \text{small mass loop: } g=M=\exp(-t_i),\ \nu=0;
\]
\[
  \text{large $w$ loop: } g=\exp T,\ M=1,\ \nu=(\exp T-1)/T;
\]
\[
  \text{outer threshold loop: } g=R=1+\lambda v\,l,\ M=1,\ \nu=\lambda u\,l.
\]
The row matrix is $\begin{pmatrix}g&0\\ \nu&M\end{pmatrix}$; $\beta$
transforms as $\beta(p)\mapsto\beta(Mp)$ in the full mass--$w$ space, so
$T\nu=g-M$ for all loops, and $\nu|_K=s\cdot1$ for pure $w$-loops. For the
$R$ row, if $l(p)=0$ then $f_p$ is single-valued across the threshold and its
primitive is single-valued (boundedness and regular singularity), so only
$p=\exp(-T)$ matters; the two lips of the cut give $z_1$ and
$z_{\exp(-T)}-\tau\beta(u)$, and $dU=\Phi\,dw/w$ has no zero residue, giving
$\nu(\exp(-T))=u$; $l(\exp(-T))=\lambda$ then gives the $R$-row. Everything is
uniform on an open box, hence compatible with mass differentiation. The
$(\exp T-1)/T$ expressions are rational, not integer coefficient rows
($u=1-T/2+\cdots$); after shrinking the common constant-row basis by a
uniform denominator (e.g.\ $(n+1)!$), the mass-coordinate loops and the
$\nu$-rows become integer matrices. No saturation of the natural integral
homology is claimed. (Background literature on banana subtractions:
\cite{Kreimer2022Banana,ConfigSpace2023,Boenisch2021Banana}.)

\emph{Precise finite part and small-$t$ expansion.} For kernels in this
series, $\operatorname{FP}$ is the coefficient of
$\epsilon^0(\log\epsilon+2\gamma)^0$ in $\int_\epsilon^\infty h(t)\,\dd t$ as
$\epsilon\downarrow0$; the origin expansion consists of integer powers and
finite logarithms, so this is well-defined and may be differentiated in
labeled masses and $w$. When a linear combination is absolutely convergent,
its FP equals its actual value. In particular
$\operatorname{FP}\int_0^\infty j_0(wt)e_I\,\dd t/t=-U_I$. Integration by
parts of the truncated integral shows every endpoint takes the same constant
term; the full single-line expansion
\[
  f_i=\sum_{d\ge0}\frac{(a_it)^d}{d!^2}(-L-\log a_i+2H_d),\qquad H_0=0,
\]
ensures endpoints contain only rational input and $\log a_i$. This is why the
cutoff constant was chosen; the physical result is independent of the choice.
\end{proof}

\begin{theorem}[Long-axis/binary-box product (\textsf{LA}), moving scale (\textsf{XO}), and numerator shifts (\textsf{STn})]\label{ch05:thm_la_xo_stn}
\begin{enumerate}
  \item \emph{(\textsf{LA1}):} On an $n=(m+r)$-edge massive banana ($m\ge 3$,
  $r\ge 1$) with $m$ separated fixed masses ($a_0=A$ varying continuously from
  power $\nu$ to $\nu+k$, others at power $q$) and $r$ small separated masses
  $a_i = \lambda c_i$ ($b$ active edges toggling between two powers), all
  powers are positive integers, the fixed masses $a_1,\dots,a_{m-1}>0$ are
  pairwise distinct and separated (powers of $3$ suffice), and
  $a_i=\lambda c_i$ with distinct separated $c_i>0$. The dimension is $2q$,
  and $b$ small-mass edges are active. Whenever
  $k+1 \le d_m = 2^m - \binom{m}{\lfloor m/2\rfloor} - \binom{m}{\lfloor(m-1)/2\rfloor}$,
  for all but finitely many positive $A$ and then all but finitely many
  positive $\lambda$, the full $(k+1)2^b$ table has full monodromy-velocity
  rank at a generic positive $w$ (via the $A$-fiber normality giving Wronskian
  independence of $L(p)$ in $A$ and block-triangular $\lambda$-valuation
  selection). The same ordinary positive $w$ works for all rows; the columns
  can be chosen in the stable derived unipotent part of \textsf{LG} and inside
  the ideal generated by the classical simple factors. Without a finite part,
  \textsf{[28]} suffices; if the small group is empty one uses \textsf{MA} or
  the one-axis test below. The finite-part case is needed only to prove the
  convergent original graph. The exceptional set depends only on the finite
  table; any predetermined finite batch can be replaced. Convergence
  independence and algebraic point conditions are those of \textsf{SB}.
  \item \emph{(\textsf{XO1}):} Let $P_1(f) = (f, D_j f : j\in J)^t$ and
  $E = z\partial_z$ be jointly analytic at $z=0$ and generic $a$, with
  $P_1(f|_{z=0})$ algebraically independent over $\C(a)$. If there exists an
  admissible infinitesimal variation $g$ (defined below; e.g.\ $g=Xf$ from the
  Zariski closure of the monodromy along $z$-loops) that has a pole,
  non-integer power, or logarithm at $z=0$, then $(P_1(f), Ef)$ is
  algebraically independent over $\C(a,z)$. (In particular, for any
  convergent massive $r$-edge banana with $r\ge 3$ and nonzero momentum $zP$,
  the mother integral and all $r$ single-edge shifts are independent.)
  \item \emph{(\textsf{STn}):} In the shift-threshold setting \textsf{ST},
  the moving-endpoint finite-part integrals
  $P_j(s) = \operatorname{FP}\int_s^\infty F(T)(T-s)^{-j}\,\dd T$ ($j\ge 1$)
  lie in the old-path span (with constants only in $\cP_S$), via
  $P_1' = M(s)P_1 - \sum_{r\in R}\frac{M_r}{s+r}\operatorname{FP}\int_s^\infty \frac{F(T)}{T+r}\,\dd T$
  and $(j-1)P_j = \partial_s P_{j-1} + F^{(j-1)}(s)/(j-1)!$. Moreover,
  \textsf{ST5--7} extend to \emph{arbitrary} absolutely convergent polynomial
  momentum numerators (including cross-segment dot products) without
  introducing any mass-difference denominators.
\end{enumerate}
\end{theorem}

\emph{Admissible variations.} Call $g$ an admissible variation if every
polynomial relation $R(P_1(f),Ef)=0$ over $\C(a,z)$ has zero linearization
\[
  R_{P_1}P_1(g)+R_EEg=0
\]
at the original values. The variation may be multivalued, but on a small slice
of generic $a$ near the punctured $z$-disk it must have a convergent
finite-branch power-log expansion with finite lowest power; continuations of
regular-singular systems and Lie actions satisfy this. Any Lie element $X$
from the Zariski closure of the monodromy of finitely many punctured $z$-loops
gives an admissible $g=Xf$, and $X$ is a constant linear combination of
finitely many loop matrices because the matrix span is Zariski closed. The
proof puts the Taylor coefficients of $f$ and its needed $a$-derivatives in a
meromorphic germ field $K$. Independence at $z=0$ gives $K$-derivations
$\delta_i$ canceling $\C(a)$ with invertible matrix on initial values.
Applying $\delta_i$ formally to the relation gives
$(\delta_iEf)_i=L(\delta_iP_1(f))_i$; the right matrix is invertible at
$z=0$ while the left has no constant term, so $L=O(z)$ after cancelling
denominators at generic $a$ (no commutativity with $D_j$ is needed).
Linearizing gives $Eg=LP_1(g)$; comparing the lowest nonzero powers of the
convergent expansion forces the lowest power to be zero and its log polynomial
constant, while positive non-integer classes and successive positive integers
are also impossible because $n+\partial_{\log z}$ is invertible on polynomials
and preserves constants. Hence $g$ is analytic at $z=0$, a contradiction.

\emph{The one-axis test (\textsf{LA2}).} Put
\[
  Z_\nu(A,w)=\operatorname{FP}H_{q-1}\Bigl(y^l f_{0,\nu-q}\prod_{j=1}^{m-1}f_{j,0}\Bigr),
  \qquad L(p)=\Delta_pZ_\nu,
\]
with $l$ added to $M$ in \textsf{SB1}; first define $L$ on the whole
square-free label ring $B$ allowing formal variation, without requiring each
$p$ to be an actual Lie column yet. By \textsf{PS2}, $L$ is equivalent to $V$
using $f_{Tp}$ and to $U$ using $z_{Tp}+\tau\beta(p)$; coefficients are
rational. Lowering negative powers also discards the cutoff endpoint because
the $w$-loop fixes it; $\partial_A$ commutes and
$(-\partial_A)^jZ_\nu=Z_{\nu+j}$ with no Gamma-ratio factor. For any batch
$p$ of total degree $\le m-2$ with $T^2p$ spanning $T^2B$, the functions
$L(p)$ are independent over $\C$ for all sufficiently large fixed $w$; one may
use only square-free monomials, of size $d_m$. Indeed, at a positive separated
$A_*$, the $A$-fiber fundamental group is normal in the joint group with
cyclic quotient by \textsf{MA}, \S2; the discriminant/winding argument applies
uniformly, so the closure of the $A$-loop monodromy contains the stable
derived part of the $w$-loop group (using \textsf{LP7} and its constant rows).
If a fixed-$w$ relation has kernel containing $p$ with $T^2p\ne0$, then
$Tp\ne0$ on $E=TB/(TB\cap\ker T)$; \textsf{LG1--2} supplies an independent
block and forces the kernel to contain $\ker T$, then all of $TB$, so
$L\equiv0$. At $A=A_*$, two fixed power-$q$ backup lines give earliest
$j_0=|\nu-q|$, $M=(\nu-q)_++l$, and a nonzero log polynomial as in
\textsf{SB}, \S3, a contradiction.

\emph{Wronskian and small-mass block selection.} The Wronskian in $A$ of
$Z_\nu,\dots,Z_{\nu+k}$ is nonzero for all sufficiently large $w$ and all but
finitely many $A$: its determinant is built from \textsf{LP} constant rows,
regular-singular geometric functions and rational functions; \textsf{LP} only
introduces a quasi-unipotent extension, and the connection on the $U$-block is
the constant-coefficient nilpotent-log connection from
$\Theta U=P(0)-\Phi$, $D_i^2U=-a_iF$ and \textsf{LP4}. Finite endpoints and
infinity yield finite positive real zeros; separation failures and equal
masses are discarded. For $U$ or $U=E(H)\setminus\{i\}$, set
\[
  P_{J,p}=p\prod_{i\in\text{small}\setminus J}t_i,\qquad
  c(S,J)=\sum_{i\in\text{small}}u_i(S)-\sum_{i\in J}p_i(S),
\]
where $p_i=|\nu_i-q|$ (total degree $\le n-2$). Expanding in $\lambda$, the
minimal degree term on a block is $c(S,J)$; on the diagonal $J=S$, no
$\log\lambda$ remains, and extracting the constant term leaves the Wronskian
above with shift
\[
  l(S)=\sum_{i\notin S,\ \text{small}}v_i-\sum_{i\in S}u_i.
\]
At the diagonal the $m$ retained lines contribute the same $e$-sum.
Continuation along positive $A$ uses the discriminant at $\lambda=0$ (coming
from the $m$-line point, with no zeros on positive $A$ and positive $w$) and a
common punctured $\lambda$-disk; the coefficients of the full solution have
finite logs and convergent Laurent expansion there. At each positive $A$ one
may also choose a new sufficiently large $w$ if the fixed $w_0$ leaves the
convergence region. Only finitely many Wronskian blocks occur, and no
inference about the whole mixed table from individual mass derivatives is
claimed.

\emph{\textsf{XO2}.} For a bridgeless loopless loop block $C$ of \textsf{EX}
with $h_C\ge2$ and nonzero total injection $P$, keep all first-order mass
readings except one anchor edge. At $z=0$ the mother integral and these
readings are jointly independent by \textsf{EX}. Scaling gives
\[
  \sum_{i\in C}D_if+\frac12Ef=-\mu f,\qquad
  \mu=\sum_{i\in C}\nu_i-qh_C. \tag{XO2}
\]
If the hypothesis of \textsf{XO1} is nonempty, the mother integral together
with all single-power raises over the block gives $|C|+1$ independent
functions, at any fixed nonzero $z$. A relation at some $z_0>0$ transforms by
$f(a,z)=(z/z_0)^{-2\mu}f((z_0/z)^2a,z_0)$ and the same $D_i,E$; negative $z$
follows by flow inversion. A bond $B$ with nonzero flow and $r=|B|\ge3$
exists in a block with nonzero injection: compress all degree-$2$ chains; each
vertex of degree $\ge3$ gives a single-vertex shore with at least three
crossing edges, and if all such bond flows vanished, differences along chains
would force every vertex injection to vanish.

\emph{\textsf{XO3}.} On a pure parallel graph with $r\ge3$ independent-mass
parallel edges and nonzero total momentum at both ends, on the two-dimensional
unit-power subspace $V$ at $w=0$,
\[
  \rank(T_0-I)|_V=2^{r-1}-\binom{r}{\lfloor r/2\rfloor}>0,\qquad
  (T_0-I)^2=0,
\]
with $w=|P|^2z^2$; the quadratic cover does not kill this monodromy. By
complete translations of \textsf{BV1}, some $Xf$ has true monodromy variation
at zero. For arbitrary positive integer powers and even dimensions, recover
the $2$D unit-power solution from the scalar integral by rational differentials
and rational terms using \textsf{J1}; positivity gives a nonzero input and
large-$z$ decay follows from positive effective resistance. The joint
geometric group projects surjectively onto the earlier system, so \textsf{XO1}
holds for arbitrary powers; the vacuum value of $V$ itself need not exist,
since the argument uses another branch around zero. For a general graph, the
zero-contraction loop may surround moving singularities of the uncontracted
graph, so it cannot simply be treated as a small loop; the main proof
\textsf{XZ} uses exact edge contraction of the zero-continuation distribution
without large-mass or threshold continuity. The alternative \textsf{XY}
(continuing finitely many loop words and new singularities) is exploratory and
is not cited by \textsf{XG}.

\begin{proof}
In (1), the $A$-fiber monodromy is normal in the joint group, so its closure
contains the stable derived part of the $w$-loop group; if a relation held
in $A$, the action of $T\nu_{\mathrm{LP}}=g-M$ would force $L\equiv 0$,
contradicting the large-$w$ leading term with two fixed power-$q$ backup
edges. The small-mass blocks then decouple by minimal $\lambda$-power on
diagonal blocks $J=S$. In (2), a minimal algebraic relation
$R(P_1(f),Ef)=0$ gives $Ef = L P_1(f)$ with $L = O(z)$ (evaluated using
derivations $\delta_i$ on the independent $z=0$ initial values); linearizing
gives $Eg = L P_1(g)$, whose series recurrence forces $g$ to be analytic at
$z=0$, contradiction. In (3), write the finite lower-closed system as
\[
  F'=M(T)F,\qquad M(T)=\sum_{r\in R}\frac{M_r}{T+r}, \tag{SN1}
\]
with all components analytic and bounded on the positive axis and derivative
$O(1/T)$. Put
$P_j(s)=\operatorname{FP}\int_s^\infty F(T)/(T-s)^j\,\dd T$ with the
zero-constant/no-log finite-part convention. Then
\[
  P_1'=M(s)P_1-\sum_{r\in R}\frac{M_r}{s+r}
    \operatorname{FP}\int_s^\infty\frac{F(T)}{T+r}\,\dd T,
  \qquad (j-1)P_j=\partial_sP_{j-1}+\frac{F^{(j-1)}(s)}{(j-1)!}
  \quad(j\ge2), \tag{SN2}
\]
and the
homogeneous fundamental matrix is obtained by expanding
$\prod_e(B_e(s)+u_e/y_e(s))^{\nu_e}$ in monomials of $u$, and variation of
parameters together with induction on $j$ puts every $P_j$ in the finite span
of old paths with constants in $\cP_S$. The differential system for $P_1$
solves by variation of parameters with the upper-triangular fundamental matrix
from $\prod_e(B_e(s)+u_e/y_e(s))^{\nu_e}$.

For arbitrary numerators, absolute convergence of the whole Euclidean
integral forces, for the total degree $\ell$ in $k_j$ on each segment,
\[
  \ell<2(M+N-q).
\]
Using Feynman parameters to merge the two segment denominators and shifting
$k=k'+(1-x)p$, while replacing each $2j'$-th tensor by the sum of all
pairings with coefficient
$\Gamma(M+N-q-j')/[2^{j'}\Gamma(M)\Gamma(N)]$, leaves
\[
  \int_0^1\frac{Q(x)}{D(x)^m}\,\dd x,\qquad
  D(x)=c+(b-c+w)x-wx^2,\qquad m=M+N-q-j'\ge1.
\]
With
\[
  \Delta=(w+b+c)^2-4bc=(T+u)(T+v),\qquad (D')^2=\Delta-4wD,
\]
one has
\[
  \left(\frac{D'}{D^{m-1}}\right)'
    =(4m-6)wD^{1-m}-(m-1)\Delta D^{-m}\qquad(m\ge2).
\]
Thus the recursion divides only by $w,\Delta,b,c$ and nonzero integers; the
$p$-average rule sends odd powers to zero and a $2j$-th power to $w^j$ times
all pairings divided by $2^j(q)_j$. No $b-c$ or cross-segment mass difference
is ever a denominator. For the same-denominator caveat, each candidate
direction uses its own two-arc denominator; if individual terms do not
converge, a common local absolute-convergence/regularization argument is
required; equal-mass subdivisions are merged; cross-paired masses require
rechecking \textsf{ST1} or \textsf{VT}.

Computationally, for a batch of polynomial numerators first obtain each
$F(T,s,X)$ from rotation and the local rational recursion. At a single closed
marked $a$, only Taylor series through closed-line power minus one is needed;
the apparent pole at $w=0$ does not obstruct testing at $-(s+a)$. When several
new ordinary lines are present, remove the common denominator before using a
product Taylor recursion, avoiding a full partial-fraction expansion. Zero
kernels and linear reductions use only the \textsf{ST5} row table. If other
input coefficients are algebraic numbers and old words $L_e(s)$, rank can be
checked using the free-path coordinates of \textsf{SP}, \S3; distinguish fixed
constants of one-variable logarithms from variable values, since $L_e(s)$ is
independent by full rank for a single translation.
\end{proof}

\subsection{First-order tree response (\textsf{TR}) and two-loop remainders (\textsf{TB})}
\label{ch05:sub_tr_tb}

Let $G=(V,E)$ be a connected loopless multigraph with $h>0$ loops, spanning
tree $T$, chord set $L=E\setminus T$ (fundamental tree path $P_e$ for each
$e\in L$), $s$ non-bridge edges, and $c$ graphic-matroid blocks $C$. Set
$D=2q$, chord powers all equal to $q$, tree powers $\nu_j\in\Z_{>0}$,
squared masses $a_i$ ($x_e$ on $L$, $b_j$ on $T$), and $F=J_{G,\nu}[1]$
(normalized by $\Gamma(\nu)$ per edge and $\pi^q$ per loop). Write
\[
  \dd m(r)=\Gamma(q)\frac{\dd^{2q}r}{\pi^q},\qquad
  K_x(r)=(r^2+x)^{-q},\qquad
  R_{b,n}(s)=\Bigl(1+\frac{s}{b}\Bigr)^{-n},
\]
and $R=\prod_jR_{b_j,n_j}$ with nonempty finite set of positive integers
$n_j$ and pairwise distinct $b_j$. For $p^2=s$, define
\[
  \mathcal B_\eta(s)=\int K_\eta(r)R((p+r)^2)\,\dd m(r),
  \qquad
  \Phi_R(s)=\lim_{\eta\downarrow0}\Bigl(\mathcal B_\eta(s)+\log\eta\,R(s)\Bigr).
  \tag{TB1}
\]
The limit is bounded on real $p$ and holomorphic at $s=0$. Moreover there are
$U_R,L_j\in\C(b,s)$, with $U_R$ allowed to depend also on $\log b_j$, such
that
\[
  \Phi_R(s)=U_R(s)+\sum_jL_j(s)\log(1+s/b_j),\qquad
  \operatorname{ord}_{-b_j}L_j=-n_j. \tag{TB2}
\]

\begin{theorem}[Unconditional first-order table (\textsf{TR1}) and two-loop transcendence (\textsf{TB3}, \textsf{TB7})]\label{ch05:thm_tr_tb}
\begin{enumerate}
  \item \emph{(\textsf{TR1}):} Omitting one non-bridge tree edge $j_C$ from
  each block $C$ and one arbitrary chord $e_*\in L$, the $s-c$ scalar
  readings
  \begin{equation}\label{ch05:eq_tr1}
    F,\qquad D_e F\ (e\in L\setminus\{e_*\}),\qquad
    D_j F\ (j\in T\text{ non-bridge},\ j\ne j_{C(j)})
  \end{equation}
  are jointly algebraically independent over $\C(a)$ for \emph{every} fixed
  Euclidean external injection $P$ (including vacuum $P=0$). The same powers
  and selection work for all kinematics; every edge power may be taken equal
  to $q$ when a convenient tree is chosen.
  \item \emph{(\textsf{TB3}):} For two chords $e,f$ whose paths share a
  nonempty intersection $C$ with $A = P_e\setminus P_f \ne \varnothing$, let
  $B=P_f\setminus P_e$, let $g_{ef}$ be the no-logarithm term at
  $x_e^0x_f^0$ for the two retained chords (after removing tree factors), and
  let $g_e$ be the constant term of the one-loop integral around $P_e$. Then
  the two-loop finite-part covariance $K_{ef} = g_{ef} - g_e g_f$ is
  \[
    K_{ef}=\iint |p|^{-2q}|r|^{-2q}R_A(p^2)R_B(r^2)
      \bigl\{R_C((p+r)^2)-R_C(p^2)R_C(r^2)\bigr\}\,\dd m(p)\,\dd m(r),
    \tag{TB3}
  \]
  and is transcendental over $\C(b_j, \log b_j : j\in T)$.
  \item \emph{(\textsf{TB7}):} For two completely coincident chord paths
  ($R = \prod_{j\in P_e}(1+s/b_j)^{-\nu_j}$), put
  $D_j=b_j\partial_{b_j}$ and
  \[
    H(a,b)=\int_0^\infty s^{q-1} R(s)(s+a)^{-q}\,\dd s,\qquad
    G(a,b)=\int_0^\infty s^{q-1}\Phi_R(s)(s+a)^{-q}\,\dd s. \tag{TB5}
  \]
  There exist unique rational coefficients $\lambda_0,\lambda_j$ with
  \[
    \lambda_0H+\sum_j\lambda_jD_jH=1. \tag{TB6}
  \]
  With $\cD = \lambda_0 + \sum_j \lambda_j D_j$, the combination
  \[
    W = \cD G - G/H \tag{TB7}
  \]
  is transcendental over $\C(a,b,\log a,\log b)$.
\end{enumerate}
\end{theorem}

\emph{The displayed two-layer identities.} In the vacuum set
$R_T=\prod_{j\in T}\Gamma(\nu_j)b_j^{-\nu_j}$, $Y=F/R_T$, and
$X_e=-\log x_e$. By \textsf{LM7}, the $x^0$-part of $Y$ is
\[
  Y=\prod_{e\in L}X_e+\sum_{e\in L}g_e\prod_{i\ne e}X_i+(\deg_X\le h-2),
  \qquad g_e=\sum_kC_{ek}\log b_k+r_e(b), \tag{TR2}
\]
where
\[
  C_{ek}=-\operatorname{Res}_{u=-b_k}\frac{R_e(u)}u\,\dd u,\qquad
  \sum_kC_{ek}=1, \tag{TR3}
\]
\[
  A^e_{jk}=D_jC_{ek},\qquad
  \det A^e[N,N]\ne0 \tag{TR4}
\]
for every proper principal minor (with the single-element path giving the
empty determinant $1$). Ordering chords within a block from $j_C$ outward,
the leading lexicographic term of
$\det(\sum_{e\in L}u_eA^e[B,B])$ is
\[
  \prod_eu_e^{|N_e|}\det A^e[N_e,N_e]\ne0. \tag{TR5}
\]
Finally $D_jY=(D_jF+\nu_jF)/R_T$, and taking first the $x^0$-part and then
the top $X$-degree gives
\[
  H=\prod X_i,\qquad -H/X_e,\qquad
  \sum_f\frac{H}{X_f}D_jg_f. \tag{TR6}
\]
The first $h$ terms rationally recover all $X_e$, and the remaining linear
system in the logarithms is given by \textsf{TR5}. Thus these top graded
parts together with the preceding determinant recover all $X_e$ and all
$\log(b_k/b_{j_C})$. For arbitrary fixed $P$ one uses the
scaling identity
\[
  F(P,\lambda a)=\lambda^{-\sum_T\nu_j}F(P/\sqrt\lambda,a).
\]

\begin{proof}
For (1), first set $P=0$ and rescale $Y=F/R_T$, $X_e=-\log x_e$. By
\textsf{LM7}, \eqref{ch05:eq_tr1} has the top graded pieces described in
\textsf{TR2}--\textsf{TR6}. The kernels of $A^e$ are spanned by the constant
vector at distinct positive masses: if $c^tA^e=0$, then
$R_e(u)\sum_jc_j\nu_j/(u+b_j)$ has zero finite residues and a rational
antiderivative vanishing at infinity, forcing all $c_j$ equal; the left kernel
has the same dimension. Hence every proper principal minor is nonzero as a
rational function (send the other masses to $+\infty$ and use a fixed small
contour around the retained pole). The lexicographic argument gives
\textsf{TR5}; then the top $X$-graded parts of \eqref{ch05:eq_tr1} recover all
$X_e$ and all $\log(b_k/b_{j_C})$, proving independence at $P=0$. To lift from
the top graded pieces, clear $x$-denominators in a hypothetical relation,
take the minimal total $x$-degree layer, and use a single monomial $x^\alpha$
appearing there; only the $x^0$ terms of the outputs remain, yielding a
nonzero relation among \textsf{TR2}--\textsf{TR6}. Uniqueness of the
power-log expansion on a small polyannulus then rules this out. For arbitrary
fixed $P$, applying the scaling identity above and taking the top degree in
$a$ after subtracting $\sum_T\nu_j$ times every readout degree transfers any
relation to a vacuum relation; positive masses and bounded momentum shifts
justify dominated convergence.

For (2), the single-factor Feynman parametrization gives \textsf{TB2}; in
particular there is no cancellation at $s=-b_j$. The double integral
\textsf{TB3} is absolutely convergent: when both momenta are small the brace
is $O(|p||r|)$; when one is small one uses first-order vanishing and
$O((1+|r_{\rm big}|^2)^{-1})$ decay; when both are large the second term
factors and the first is controlled by the \textsf{TB1} H\"older bound,
followed by integration in the remaining $A$-edge decay. These bounds are
uniform when the removed hard masses have a fixed positive lower bound, so
dominated convergence lets all but one edge of $A$ and one edge of $C$ be sent
to $+\infty$. One is reduced to
\[
  K=\int_0^\infty \frac{R_{a,u}(s)}s
    \bigl\{\Phi_{R_C}(s)-R_C(s)\Phi_{R_C}(0)\bigr\}\,\dd s,
\]
whose brace $\psi(s)$ is holomorphic at zero and vanishes there. Looping $a$
once around zero gives
\[
  \frac{(1-M_a)K}{\tau}
    =\frac{a^u}{(u-1)!}
      \left[\partial_s^{u-1}\frac{\psi(s)}s\right]_{s=-a},
  \qquad \tau=2\pi i, \tag{TB4}
\]
on a small $s$-disk, with the rest single-valued. By \textsf{TB2}, the
coefficient of $\log(1-a/b)$ on the right is a rational function obtained by
replacing $\psi$ by $L$; it is nonzero because $L$ has a genuine pole at
$-b$ and every derivative still has a pole. Repeatedly looping $a$ around $b$
gives infinitely many branches while the base field is fixed, contradicting
algebraicity. The successive limits of extra hard variables are taken one at
a time (highest degree in the sent variable, then highest power of its
logarithm), preserving a nonzero polynomial relation with one fewer hard
factor and reducing to the two-edge computation.

For (3), the coefficient matrix of $(H,D_jH)$ relative to
$(1,\log(b_j/a))$ is invertible by the same residue/degree argument as in
(1), which proves existence and uniqueness in \textsf{TB6}. For the
definition of $G$ in \textsf{TB5}, the subtraction of \textsf{TB1} controls
the $|p|=P$ tail uniformly: for $P\ge4$ one gets $O(P^{-2})$ on $|r|\le1$,
$O(P^{-2}\log P)$ on $1\le|r|\le P/2$, an $O(P^{-2}(1+\log P))$ middle band,
and a directly integrable remainder, so the $\eta\downarrow0$ limit may be
taken after multiplication by the weight. If a combination
$c_0H+\sum_jc_jD_jH$ vanished, all finite residues of
\[
  \frac{s^{q-1}R(s)}{(s+a)^q}
  \left(c_0+\sum_j\frac{c_jn_js}{s+b_j}\right)
\]
would vanish by logarithmic independence. A rational antiderivative vanishing
at infinity then has the form $(s+a)^{1-q}R(s)P(s)$ with $\deg P\le q-1$;
the integral being zero makes its value at $0$ vanish, while its derivative
vanishes at zero to order at least $q-1$. Thus $P$ is divisible by $s^q$,
forcing $P=0$ and then all $c_j=0$. This proves \textsf{TB6}.

After looping $a$ once around zero, $H'=M_aH$ is a nonconstant affine
combination of mass logarithms, transcendental over the rational function
field and invariant around $a=b_j$. The difference $G'-G$ is given by
\[
  G'-G=-\frac{\tau}{(q-1)!}
    \bigl[\partial_s^{q-1}(s^{q-1}\Phi_R(s))\bigr]_{s=-a}, \tag{TB8}
\]
with $\tau=2\pi i$. Continuing along positive $a$ to a neighborhood of some
$b_j$, avoiding the finitely many other isolated poles, and looping once
around $a=b_j$ adds a nonzero rational function $B_j$ (containing
$-\tau^2$) to $G'$; the genuine pole at $-b_j$ in \textsf{TB2} ensures
nonvanishing, while the original $G$ is regular there by \textsf{TB5}. The
same path family works in a small $b$-neighborhood and analytic continuation
commutes with parameter differentiation. Hence $M_aW$ gains
\[
  \cD B_j-\frac{B_j}{H'}
\]
at each turn around $a=b_j$. The first term is rational and the second is
non-rational, so the increment is nonzero while the base field is unchanged.
The same finite-orbit argument as in \textsf{TB4} proves \textsf{TB7}. This
includes in particular arbitrary multi-parallel-edge graphs with only one
common tree edge.
\end{proof}

\emph{Vacuum block relation (\textsf{TR7}).} In the vacuum, each matroid
block $C$ satisfies
\[
  \sum_{i\in C}D_iF
    =-\Bigl(\sum_{j\in T\cap C}\nu_j\Bigr)F. \tag{TR7}
\]
Consequently the transcendence degree of $F$ and all single shifts is at most
$s-c+1$, and it is exactly $s-c$ when each block has one independent loop
(then every block contributes only rational tree-mass logarithms). The
relation \textsf{TR7} must not be used for nonzero $P$; when two loops share
an edge, the two-loop remainder decides whether the extra direction survives.

\part{Arithmetic Tensor Geometry and Its Interfaces with Feynman Integrals}
\chapter{Arithmetic Tensor Geometry: Interfaces and Unconditional Theorems}\label{ch:atg_uncond}

\subsection*{Scope and logical dependencies}
Every definition, interface map, lemma, proposition, and theorem in this
chapter is unconditional. All proofs rely exclusively on published
mathematics (algebraic topology, classical Hodge theory, Deligne's real
splitting, Bakker--Tsimerman functional Ax--Schanuel~\cite{src_BTAX},
algebraic combinatorics, valuation theory, linear algebra, complex analysis,
matroid partitioning, and max-flow/min-cut duality). The conditional
arithmetic statements that use the external December~2026 preprints
\texttt{[T]}, \texttt{[A]}, \texttt{[S]}, \texttt{[M]}, \texttt{[Z]},
\texttt{[O]}, \texttt{[Sch]}, \texttt{[ERH]}, \texttt{[HJ]},
\texttt{[ASH]}, \texttt{constantterm/gln}, or the \emph{Arithmetic Tensor
Curve} series are collected separately in Chapter~\ref{ch:atg_conditional} and
are never used as inputs here.

Arithmetic tensor geometry (ATG) enters the study of Feynman integrals via
two distinct routes: classical multilinear and Hodge-theoretic questions
(tensor rank, contractions, determinants, projections, and period maps of
actual Feynman graphs), and arithmetic-comparison questions tied to those
external preprints. This chapter isolates the unconditional core:
\begin{enumerate}
  \item the formal graph-to-ATG interface map and the unconditional bridges
    (smooth-affine suspensions, two-terminal threshold extraction~\textsf{RFV},
    and routing-moment integer-tensor equivalence~\textsf{RS1}, \textsf{RS3});
  \item the unconditional Hodge geometry and functional Ax--Schanuel period
    witness (\textsf{VG}, \textsf{VT3--VT5}, and \textsf{PWit2});
  \item confluent Hankel and Vandermonde shared-variable $p$-adic loss
    (\textsf{RI}, \textsf{RH}, \textsf{RJ2}, \textsf{(RJ6)}, \textsf{RJ3},
    \textsf{(RJ8)}) with full proofs and worked determinant examples;
  \item quartic two-loop drop operators, all even-loop multi-scalar beta sums,
    and the unconditional QED-to-$\phi^4$ ring bridge (\textsf{BP9--BP14});
  \item polynomial-time both-endpoint Borel exponents and asymptotic signs on
    arbitrary treewidth (\textsf{SC-L}, \textsf{SC-N}, \textsf{SD}, and the
    off-axis warning \textsf{SC-O}); and
  \item timelike multi-scale response equivalence (\textsf{CTT}) together with
    the unconditional positive-compression theorems from the four-dimensional
    and general-compression dossiers (\textsf{FT1}, \textsf{FS1--FS3},
    \textsf{RF}, \textsf{RLog}, \textsf{RRank}).
\end{enumerate}

\section{Three-Way Separation and Graph-to-ATG Interfaces}\label{ch13:sec_interfaces}

A persistent error when importing arithmetic tensor terminology into quantum
field theory is conflating three logically independent measures of complexity
and arithmetic structure.

\begin{definition}[Three-way separation of complexity and arithmetic measures]\label{ch13:def_three_way}
Let $\cF$ be a family of Feynman integrals (or a finite numerical/symbolic
table $T$ extracted from $\cF$).
\begin{enumerate}
  \item \textbf{Arithmetic tensor pricing (shared-index and projective-height cost).}
    Given a finite tensor $T \in R^{I_1 \times \cdots \times I_s}$ placed at
    planar sites $z = (z_1,\dots,z_s) \in (\R^2)^s$, a shared-index
    representation expresses $T$ as a sum of contractions of local tensors
    coupled by shared discrete indices $a$, each spanning a subset
    $S_a \subseteq \{1,\dots,s\}$ with alphabet size $d_a$. Its geometric
    shared-index cost is
    \[
      C(T; z) = W_0 \log \sum_{\alpha}
        \exp\!\left(\frac{1}{W_0}\sum_{a \in \alpha} W(S_a)\log d_a\right),
    \]
    where $W(S)$ is the semiperimeter of $\operatorname{conv}\{z_j : j \in S\}$
    (segment length for $|S|=2$, zero for $|S|=1$) and
    $W_0 = W(\{z_1,\dots,z_s\})$. Associated spectral functionals $H(T;z)$ and
    local $p$-adic/archimedean functionals $P_{v,\lambda}(T;z)$ measure
    shared linear indices and the projective logarithmic height
    $h(Z) = \log\|Z\|_{\mathrm{F}}$ of primitive integer tensors $Z$
    approximating rational directions or satisfying congruence conditions modulo
    prime powers.
  \item \textbf{CPU / bit complexity.}
    The deterministic or randomized Turing-machine bit time required to
    compute a specified integral $I$, a single entry $T_{i_1,\dots,i_s}$, or an
    entire table $T$ to relative error $2^{-p}$, measured in terms of input bit
    lengths (momenta, masses, powers, and precision $p$) and the chosen
    algorithm.
  \item \textbf{Complex transcendence degree and period relations.}
    For a tuple $\mathbf{p} = (p_1,\dots,p_m) \in \C^m$ of exact Feynman
    periods over a base field $k \subset \C$ (such as $\Q$, $\Qbar$, or a pure
    period field $\cP$), the pointwise transcendence degree
    $\trdeg_k k(p_1,\dots,p_m)$ counts the maximum number of elements obeying
    no nonzero polynomial relation over $k$. This is strictly distinct from the
    \emph{function-field} transcendence degree
    $\trdeg_{k(w)} k(w)(p_1(w),\dots,p_m(w))$ as kinematic parameters $w$ vary
    over a nonempty open set.
\end{enumerate}
\end{definition}

None of these three quantities implies a lower bound on the others:
\begin{itemize}
  \item \emph{Fast CPU evaluation does not imply low adelic height.}
    For the 1D unit-mass, unit-power complete graph $K_v$, the normalized ratio
    $g_{K_v}(t) = I_{K_v}(t)/I_{K_v}(0)$ is a rational function evaluable in time
    $\poly(v, \operatorname{bits}(t))$ via a collapsed vertex-order sum. Yet
    matching a table $g_{K_v}(x_i + y_j + z_k)$ to $P$ real bits and specified
    mod-$p^{d_p}$ congruences incurs (conditionally; see
    Chapter~\ref{ch:atg_conditional}) projective height
    $h_{\min} \sim P\log 2 + \sum d_p\log p$.
  \item \emph{Single-cut matrix rank does not capture multi-cut planar cost or
    transcendence.}
    A three-site integer tensor can have full flattening rank $R$ and all-unit
    Smith normal factors at every prime individually while still exhibiting
    multi-place height barriers or multi-cut gaps in shared-index protocols.
  \item \emph{Transcendental 2D/4D periods are never reduced modulo $p$.}
    All $p$-adic congruence statements in ATG act strictly on
    integer-reorganized coefficient tensors ($C_{G,N}, C_{A,N}$), exact
    rational ratios (such as 1D $g_G(t) \in \Q(t)$), integer-valued
    interpolators ($\operatorname{Int}(\Z)$), or primitive integer
    approximants $Z$ to normalized real directions.
\end{itemize}

Every formal ATG object admitted into the monograph passes the six-column
interface audit of Table~\ref{ch13:tab_atg_interface}.

\begin{longtable}{@{}p{0.15\textwidth}p{0.13\textwidth}p{0.13\textwidth}p{0.13\textwidth}p{0.13\textwidth}p{0.12\textwidth}p{0.15\textwidth}@{}}
\caption{Rigorous interface map from formal ATG objects to Feynman graphs and
  integrals (no conditional arithmetic assumptions are used).}
\label{ch13:tab_atg_interface}\\
\toprule
ATG Object & Feynman Realization & Well-definedness & Kernel & Image & Gluing / Reg.\ Compat. & Exact Added Value \\
\midrule
\endfirsthead
\toprule
ATG Object & Feynman Realization & Well-definedness & Kernel & Image & Gluing / Reg.\ Compat. & Exact Added Value \\
\midrule
\endhead
\textbf{Tensor rank \& flattenings} (bipartite rank $r_{I,J}$, Smith factors)
  & Multi-station routing/split-flow tables $\cT(s,\ell)$; timelike scale grids $Y(a_1,\dots,a_n)$
  & Exact on uncut convergent positive-mass tables and $\Q$-linear integer grids
  & Local zero-rank directions in input stations; redundant scale combinations
  & Distinct partial sums $A_I s_I$ (rank $\Theta((N+1)^{\rank A_I})$); $\dim = q$ for timelike grids
  & Gluing: tensor-network contraction along cut edges. Reg.: applies at fixed $j$ after $\MS$
  & Unconditional exact rank and minimal sample count ($q$ for $q^n$ grid); misses simultaneous multi-place trade-offs \\
\addlinespace
\textbf{Contractions} (shared-index networks, $C_{G,N}, C_{A,N}$)
  & Bounded integer-flow tensors $\mathbf{1}_{Ba=0}$; moment tables $C_{A,N}(s,k)=\mathbf{1}_{k=As+c}$
  & Exact via positive-definite Gram equivalence $\cT = C_{A,N}\cH$ (Thm.~\ref{ch13:thm_rs1})
  & Flow-conservation cokernel; redundant output indices
  & Integer lattice polytopes and abelian group codes over $\Z/D\Z$
  & Gluing: edge-cut composition yields code tensor products. Reg.: fixed finite-order coefficients only
  & Converts uncut integral tables to $0$--$1$ integer tensors with no loss; enables coding-theoretic bounds (Ch.~\ref{ch:atg_conditional}) \\
\addlinespace
\textbf{Determinants} (Hankel minors, Vandermonde, Gram, principal matroid det.)
  & Series-concatenated signed numerators $A_d = \det[B_{i+j}]$; split-root confluent polynomials $F_d$
  & Unconditional over any commutative ring $R$ (Thm.~\ref{ch13:thm_rh12}) and positive Schwinger measures
  & Vanishing loci of $\det T_d$ ($\ell$-adic mergers $\lambda\equiv\mu\bmod\ell$); degenerate kinematics
  & Universal rank-$D!$ free algebra $R[x]/R[f_1,\dots,f_D]$; strictly positive $A_d$ via Andr\'eief
  & Gluing: series/parallel block determinants. Reg.: exact at fixed $\epsilon^j$ when integer-normalized
  & Exposes $\ell$-adic sharing loss $\min(a,e)$ (Thm.~\ref{ch13:thm_rj3}) invisible to linear minors and zero-support patterns \\
\addlinespace
\textbf{Projections} (idempotent $\epsilon$, local RREF, tight-block poset quotients, Borel/color proj.)
  & SNC divisor projector $\prod(1-\tau_i^*)$; spectral moment maps $M_w$; cross-order $\cE_q$
  & Algebraic over $k$ (Prop.~\ref{ch13:prop_snc_susp}); exact rational linear maps on $\MS$ finite parts
  & $K_0, K_{\cB}$ (Part~II); unknown $g$ eliminated by $P_m=(m-u)q_m$; zero-sum faces
  & Direct summand $H^m(Y,D)(-r)$ in absolute cohomology; gauge-invariant Adler/QCD observables
  & Gluing: functorial on ambient graphs preserving context germ. Reg.: commutes with $\MS$ after subtraction
  & Isolates exact minimal input count ($h=\ord_0 K_w$); proves all-order branch cancellations without computing unknown graphs \\
\addlinespace
\textbf{Period maps} (Betti--de Rham comparison $c$, $P=c^{-1}$, Hodge filtration, Deligne $\delta$)
  & Equal-mass vacuum banana MHS $E_n$; odd-$n$ banana $A_j(w)$; regular-singular ODE systems
  & Well-defined on smooth affine suspensions (Props.~\ref{ch13:prop_unit_cube_susp}--\ref{ch13:prop_snc_susp}) and convergent Euclidean domains
  & Algebraic relation ideal of $P$ (over $\Qbar$ or function field $k(w)$); Deligne $\ker\delta$
  & Complex period matrix $C_i w_j = i^i A_{ij}$; $\R$-split quotient $U_n$; unipotent translations in $\mathrm{MT}_\C$
  & Gluing: tensor/subquotient MHS compatible with contractions. Reg.: requires IR/UV-finite or subtracted frames
  & Unconditionally yields $\prod\Hom_\C(U_{n,\C},L_\C)\subseteq\mathrm{MT}_\C$ (Thm.~\ref{ch13:thm_vt5}) and \textsf{PWit2}; pointwise $\trdeg$ needs Ch.~\ref{ch:atg_conditional} \\
\addlinespace
\textbf{Valuation \& height functionals} ($v_\ell$, $h_\infty$, $H$, $P_{v,\lambda}$)
  & $\operatorname{Int}(\Z)$ confluent interpolators; primitive integer approximants $Z$; $\Z/p^u$-equivalent scale tables
  & $v_\ell$ exact on $\Q$-lattices; $H, P_{v,\lambda}$ are supplied only by conditional hypotheses \texttt{[T]}, \texttt{[A]}, \texttt{[S]}
  & Ideal of congruences vanishing mod $\ell^{d_\ell}$; non-admissible transcendental entries
  & Threshold valuations $\beta_d^{\mathrm{all}}, \beta_d^{\mathrm{supp}}, \beta_d^{\mathrm{share}}$; additive height bounds
  & Gluing: subadditive under direct sum; multiplicative under tensor product. Reg.: integer-normalized tables only
  & Unconditional: $\beta^{\mathrm{share}}$ (Thms.~\ref{ch13:thm_rj2}--\ref{ch13:thm_rj3}). Conditional: multi-place additivity (Ch.~\ref{ch:atg_conditional}) \\
\bottomrule
\end{longtable}

\begin{remark}[Classical background for determinant and period-pairing interfaces]\label{ch13:rem_prior_interface}
Three bodies of classical and prior work sit behind
Table~\ref{ch13:tab_atg_interface}:
\begin{enumerate}
  \item \emph{Twisted Riemann period relations and single-valued double copy.}
    Expressing complex integrals as quadratic pairings of half-dimensional
    periods is classical via Cho--Matsumoto~\cite{ChoMatsumoto1995} and
    Brown--Dupont~\cite{BrownDupont2018}. The novelty in this monograph lies
    in the specific Feynman-graph realizations (such as two-terminal context
    equivalence and the \textsf{TF} explicit induced-subgraph support table in
    Part~II).
  \item \emph{Principal matroid determinants.}
    Matsubara-Heo--Telen~\cite{MatsubaraHeoTelen2026} introduced principal
    matroid determinants as resultant polynomials, and
    Briand--Kayser--Weigert~\cite{BriandKayserWeigert2026} proved general
    connected-flat factorizations for all $k \ge 2$. Those resultant
    polynomials are distinct objects from the Gamma-factor period determinants
    of \textsf{TF}/\textsf{PD}.
  \item \emph{Confluent Hankel and Vandermonde determinants.}
    Classical factorization and valuation theory of confluent
    Hankel/Vandermonde matrices predates this work; the specific unconditional
    result proved in Section~\ref{ch13:sec_hankel} is the exact extra $\ell$-adic
    sharing loss $\beta_d^{\mathrm{share}} - \beta_d^{\mathrm{supp}} =
    \min(a,e)$ induced by reusing a single named uncut Feynman numerator.
\end{enumerate}
\end{remark}

\subsection{Smooth-Affine Suspensions and Threshold Extraction}\label{ch13:subsec_susp}

The period-comparison frameworks discussed later in Chapter~\ref{ch:atg_conditional}
take top-degree cohomology of smooth affine varieties rather than naive
relative pairs with normal-crossing boundary divisors. The two suspension
propositions below are completely unconditional and compatible across Betti,
algebraic de Rham, and $\ell$-adic realizations.

\begin{proposition}[Smooth-affine suspension of unit-cube integrals]\label{ch13:prop_unit_cube_susp}
Let $R(x) = P(x)/Q(x)$ be a rational function over a number field $k$ with
$Q(x) \ne 0$ on $[0,1]^m$. Define the $2m$-dimensional affine variety
\[
  Y = \bigl\{(x_i, u_i, v_i)_{1\le i\le m} \in \mathbb{A}^{3m} :
    u_i v_i = x_i(1-x_i),\ Q(x) \ne 0\bigr\}
\]
and the algebraic $2m$-form
\[
  \omega = R(x) \bigwedge_{i=1}^m \frac{\dd x_i \wedge \dd u_i}{u_i}.
\]
Then $Y$ is smooth affine over $k$ of dimension $2m$, $\omega$ extends to a
regular algebraic $2m$-form on all of $Y$, and on the compact oriented Betti
cycle $\Gamma = \prod_{i=1}^m S_i^2 \subset Y(\C)$ defined by $x_i \in [0,1]$
and $v_i = \bar{u}_i$ (oriented by $\dd x_i \wedge \dd\arg u_i$),
\[
  \int_{\Gamma} \omega = (2\pi i)^m \int_{[0,1]^m} R(x)\,\dd^m x.
\]
\end{proposition}

\begin{proof}
For each factor $S = \{f(x,u,v) := uv - x(1-x) = 0\}$, the Jacobian gradient
$\nabla f = (2x-1, v, u)$ vanishes only at $(1/2, 0, 0)$, where
$f = -1/4 \ne 0$. Hence $S$ is smooth of dimension~$2$, $S^m$ is smooth of
dimension~$2m$, and its principal open subset $Y = \{Q(x)\ne 0\}$ is smooth
affine of dimension~$2m$. Differentiating $uv = x(1-x)$ yields
$v\,\dd u + u\,\dd v = (1-2x)\,\dd x$, so the three expressions
\[
  \eta = \frac{\dd x \wedge \dd u}{u}
       = -\frac{\dd x \wedge \dd v}{v}
       = \frac{\dd v \wedge \dd u}{1-2x}
\]
agree on all overlaps of the open cover $\{u\ne 0\} \cup \{v\ne 0\} \cup
\{1-2x\ne 0\} = S$. Thus $\eta \in \Omega^2(S)$ is regular everywhere, and
since $Q(x)$ is invertible on $Y$, $\omega$ is regular on all of $Y$. Setting
$y_i = 2x_i - 1 \in [-1,1]$ and $v_i = \bar{u}_i$ writes each factor as the
smooth $2$-sphere $y_i^2 + (2\operatorname{Re} u_i)^2 +
(2\operatorname{Im} u_i)^2 = 1$. On the dense full-measure subset
$\prod_i \{0 < x_i < 1\}$, putting $u_i = \sqrt{x_i(1-x_i)}\,e^{i\theta_i}$
($\theta_i \in [0,2\pi)$) gives $(\dd x_i \wedge \dd u_i)/u_i =
i\,\dd x_i \wedge \dd\theta_i$. Integrating over $\theta_i$ by Fubini's theorem
produces the factor $(2\pi i)^m$.
\end{proof}

\begin{proposition}[Simultaneous SNC divisor suspension]\label{ch13:prop_snc_susp}
Let $Y$ be a smooth affine $m$-fold over a number field $k$, and let
$D = \bigcup_{i=1}^r D_i \subset Y$ be a simple normal-crossing divisor cut out
by global sections $s_i \in H^0(Y, \cO_Y(D_i))$. Define
\[
  Z = \bigl\{(y, u_1, v_1, \dots, u_r, v_r) : u_i v_i = s_i(y),\ 1\le i\le r\bigr\},
\]
with $u_i \in \mathbb{A}^1$ and $v_i$ in the fiber of $\cO_Y(D_i)$ over $y$.
Let $\tau_i : Z \to Z$ be the algebraic endomorphism sending $(u_i, v_i) \mapsto
(1, s_i(y))$, and set $\epsilon = \prod_{i=1}^r (1 - \tau_i^*)$. Then $Z$ is
smooth affine of dimension $m+r$, and there is a natural isomorphism compatible
with Betti, algebraic de Rham, and $\ell$-adic realizations:
\[
  \epsilon H^{m+r}(Z) \simeq H^m(Y, D)(-r).
\]
\end{proposition}

\begin{proof}
At any $y \in Y$, the vanishing sections $\{s_j\}_{j\in J}$ have linearly
independent differentials because $D$ is SNC. In local coordinates where
$s_j = x_j$ ($j\in J$), the equations $u_j v_j - x_j = 0$ have linearly
independent differentials (each contains a unique $-\dd x_j$), so $Z$ is smooth
of dimension $m+r$; as a closed subscheme of a vector bundle over an affine
variety, $Z$ is affine. Let $\pi : Z \to Y$ be the projection,
$U = \pi^{-1}(Y \setminus D)$, and $j : Y \setminus D \hookrightarrow Y$. The
endomorphisms $\tau_i$ commute, are idempotent, and preserve fibers of $\pi$.
On Betti stalks at $y \notin D$, $\pi^{-1}(y) \simeq (\mathbb{G}_m)^r$ with
$\tau_i$ collapsing the $i$-th factor to $1$, so K\"unneth gives
$\epsilon H^*(\pi^{-1}(y)) \simeq \Q(-r)[-r]$. At $y \in D$ with nonempty
vanishing set $J$, the contracting homotopy $x_j \mapsto \lambda^2 x_j$,
$(u_j,v_j) \mapsto (\lambda u_j, \lambda v_j)$ ($j\in J$, $\lambda \in [0,1]$)
retracts a small polydisk preimage onto $\pi^{-1}(y) = \mathbb{G}_m^{r-|J|}
\times \prod_{j\in J}\{u_j v_j = 0\}$. For any $j_0 \in J$, $\tau_{j_0}$ factors
through the contractible locus $\{u_{j_0}=1, v_{j_0}=0\}$, so
$1 - \tau_{j_0}^*$ kills $H^*(\pi^{-1}(\Delta))$. Hence
$\epsilon R\pi_*\Q_Z \simeq j_!(\Q_{Y\setminus D}(-r)[-r])$, and taking degree
$m+r$ hypercohomology gives $H^m(Y,D)(-r)$. Because $Z,\pi,\tau_i$ are all
algebraic over $k$, the isomorphism holds across all three realizations.
\end{proof}

\begin{theorem}[Vacuum period extraction from two-terminal thresholds; \textsf{RFV}]\label{ch13:thm_rfv}
Let $H$ be any connected, zero-external-flow convergent Euclidean Feynman graph
in dimension $D$ with positive masses, positive propagator powers, and vacuum
period $V$. Choose $k \ge 1$ attachment vertices $w_1,\dots,w_k$ (repetitions
allowed), add two terminals $s,t$, attach edges $sw_i$ (mass $m_i>0$, power
$a_i>0$) and $w_i t$ (mass $m_i>0$, power $b_i>0$), and optionally ($\delta=1$)
a direct edge $st$ (mass $m_0>0$, power $c>0$; else $\delta=c=m_0=0$) so that
the extended graph $G$ remains zero-flow convergent. Set $M=\sum_{i=1}^k m_i$,
$\lambda = M+m_0$, $C=(D+1)/2$, $d=2k+\delta-2$,
$u = \sum a_i - (k-1)C$, $v = \sum b_i - (k-1)C$, and
$\kappa = u+v+c-\delta C$. If $u > 0$ and $v > 0$, then the unit-current
Euclidean two-point integral $I(W)$ at $W=P^2$ has threshold $T=\lambda^2$ and
\[
  [z^n]\, I(-\lambda^2 z) \sim V \cdot A \cdot n^{\kappa - 1}
  \qquad (n \to \infty),
\]
where the positive constant
\[
  A = \frac{\pi^{d/2}\,\mathrm{B}(u,v)\,\lambda^{-\kappa}}{(M\lambda)^{(D-1)/2}}
      \prod_{i=1}^k \frac{m_i^{D-1-a_i-b_i}}{\Gamma(a_i)\Gamma(b_i)}
      \cdot \begin{cases} m_0^{(D-1)/2 - c}/\Gamma(c), & \delta = 1, \\
                          1, & \delta = 0 \end{cases}
\]
is completely independent of the topology, masses, powers, and attachment
vertices of $H$.
\end{theorem}

\begin{proof}
Every $s$--$t$ cut traverses each pair $(sw_i, w_i t)$ at least once and the
direct edge (if present) once; splitting $H$ strictly raises the total mass
capacity. Thus the minimum-cut threshold is $\lambda = M + m_0$, attained only
by the left star, the right star, and their union, with residual-power scores
$u+c-\delta C$, $v+c-\delta C$, and $\kappa = u+v+c-\delta C$. Since $u,v>0$,
the union strictly dominates with no logarithmic factor. Setting the critical
current to $m_i$ on $sw_i, w_i t$, $m_0$ on $st$, and $0$ on $H$ factors out
the exact vacuum period $V$ from $H$. The 3-vertex quotient graph $Q$ has
conductances $M/x$, $M/y$, and $m_0/(x+y)$, so its weighted spanning-tree
polynomial is
\[
  \Psi_Q = \frac{(xy)^k}{(\prod m_i)^2}\left(\frac{x+y}{m_0}\right)^\delta
           \frac{M\lambda}{xy}.
\]
Inserting $\Psi_Q^{-(D-1)/2}$ with the Gamma-normalized Schwinger factors and
the scale constraint $\lambda(x+y)=1$, the substitution $x=rt$, $y=r(1-t)$
evaluates the $t$-integral as $\mathrm{B}(u,v)$, yielding the stated $A$.
\end{proof}

\subsection{Integer-Tensor Equivalence for Uncut Routing Tables}\label{ch13:subsec_rs1}

\begin{theorem}[Routing moment tensor equivalence; \textsf{RS1}, \textsf{RS3}]\label{ch13:thm_rs1}
Let $G$ be a connected, zero-external-flow convergent Euclidean graph with
positive masses and positive propagator powers. Partition the $D$ spacetime
components into $r$ orthogonal subspaces of dimensions $D_h \ge 1$
($\sum D_h \le D$), set $q_h = D_h/2$, and assign nonzero conserved external
injections $b_h$. Let $R_h(\alpha) = \min_{Bf=b_h}\sum_e \alpha_e f_e^2$ be the
effective resistance in Schwinger parameters $\alpha$, and set
\[
  Y_k = \prod_{h=1}^r (q_h)_{k_h} \int \prod_{h=1}^r R_h(\alpha)^{k_h}\,\dd\mu(\alpha)
  \qquad (k \in \Z_{\ge 0}^r).
\]
Fix an integer matrix $A \in \Z^{r\times m}$ with no zero rows and $N \ge 1$,
and put $L_h = \sum_i |A_{hi}|$, $c_h = N\sum_i (-A_{hi})_+$. Assigning input
station $i$ the label $s_i \in \{0,\dots,N\}$ (applying $w_{hi} = A_{hi}s_i +
N(-A_{hi})_+$ powers of $-\Delta_{P_{hi}}/4$ along subspace $h$ at $P=0$) and
test station $y$ the multi-index $\ell$ ($0 \le \ell_h \le NL_h$) produces the
uncut tensor
\[
  \cT(s,\ell) = Y_{As + c + \ell} = (C_{A,N}\cH)(s,\ell),
  \qquad C_{A,N}(s,k) = \mathbf{1}_{k = As+c},
  \qquad \cH_{k,\ell} = Y_{k+\ell}.
\]
Then $\cH$ is strictly positive definite (hence invertible over $\R$ and $\C$),
so $\cT$ is locally linearly equivalent to the $0$--$1$ integer tensor
$C_{A,N}$. Moreover, for every subset $I \subseteq \{1,\dots,m\}$ of input
stations,
\[
  \rank_I \cT = \#\{A_I s_I : s_i \in \{0,\dots,N\}\}
              = \Theta_A\bigl((N+1)^{\rank_\Q A_I}\bigr).
\]
\end{theorem}

\begin{proof}
Shifting edge momenta by conserved flows gives the Gaussian factor
$\exp(-\sum_h R_h(\alpha)|\sum_i P_{hi}|^2)$. Differentiating under the
absolutely convergent integral replaces the Gaussian in subspace $h$ by
$(q_h)_{k_h} R_h(\alpha)^{k_h}$ with $k = As + c + \ell$, giving
$\cT = C_{A,N}\cH$. Let $G_h \sim \mathrm{Gamma}(q_h,1)$ be independent of
each other and of $\alpha \sim \mu$, and set $X_h = G_h R_h(\alpha)$. Since
$\mathbb{E}[G_h^k] = (q_h)_k$, we have $Y_k = \mathbb{E}[\prod X_h^{k_h}]$.
For any nonzero real vector $a$ with polynomial $p(x) = \sum a_k x^k$,
\[
  a^{\mathsf{T}}\cH a
  = \int \mathbb{E}_G\bigl[p(G_1 R_1(\alpha),\dots,G_r R_r(\alpha))^2\bigr]\,\dd\mu(\alpha) > 0,
\]
because $R_h(\alpha) > 0$ for every $\alpha \in \R_{>0}^{|E|}$, so the rescaled
Gamma vector has strictly positive density on $\R_{>0}^r$ and a nonzero
polynomial cannot vanish almost everywhere there. Hence $\cH \succ 0$ is
invertible, $\rank_I \cT = \rank_I C_{A,N}$, and grouping the standard-basis
rows of $C_{A,N}$ by $u = A_I s_I$ decomposes it into $\#\{A_I s_I\}$
block-disjoint nonzero submatrices, each with a distinct nonzero column for
every feasible $s_{I^c}$. Picking a row/column basis of size
$d_I = \rank_\Q A_I$ gives the asymptotic $\Theta_A((N+1)^{d_I})$.
\end{proof}

\section{Unconditional Hodge Geometry and Functional Period Witness}\label{ch13:sec_pwit}

The two theorems in this section establish the unconditional Hodge-theoretic
and functional transcendence layers for equal-mass banana integrals. Their
sharp contrast with the conditional pointwise arithmetic statements in
Chapter~\ref{ch:atg_conditional} (\textsf{VT1--VT2}, \textsf{PWit1}) marks the
logical boundary between the unconditional and conditional parts of Part~IV.

\begin{theorem}[Equal-mass vacuum banana MHS and total positivity; \textsf{VG}]\label{ch13:thm_vg}
For $n \ge 3$ and $d = \lfloor (n-1)/2 \rfloor$, let
$g = \sum_{a=1}^n (y_a + y_a^{-1})$ on $T = (\mathbb{G}_m)^n$, $K = \{g=0\}$,
$\Omega = \bigwedge_{a=1}^n \dd y_a / y_a$, and $\chi = \sgn \boxtimes 1$ on
$\mathfrak{S}_n \times \mu_2$ (permuting coordinates and simultaneously
inverting all $y_a$). Let $X$ be the smooth projective toric compactification
of the type-$B$ Weyl fan blown up at all interior isolated nodes of
$\overline{K}$, with boundary $B = X \setminus T$ and reduced total transform
$A$ of $\overline{K}$ (strict transform $D$ plus exceptional quadrics $R$).
Set $E_n = H^n(X - A, B - A; \Q)^\chi \simeq H^n(T,K;\Q)^{\chi,\vee}(-n)$,
$L = \Q(0)$, and $U_n = E_n / L$. Then:
\begin{enumerate}
  \item $\dim_\Q E_n = d + 1$, $W_0 E_n = L$, and $U_n$ is $\R$-split of
    dimension $d$ with pairwise distinct Hodge types $(p_j, p_{d+1-j})$ where
    \[
      p_j = \begin{cases}
        n + 1 - 2j, & n \text{ odd, or } 4j \le n,\\
        n - 2j,     & n \text{ even and } 4j > n,
      \end{cases}
      \qquad 1 \le j \le d.
    \]
    All types in $U_n$ have weight $n+1$, except that when $4 \mid n$ the
    central type $(n/2+1, n/2+1)$ has weight $n+2$.
  \item $F^1 E_n \xrightarrow{\sim} U_{n,\C}$ is spanned by
    $w_j = [\Omega/g^{2j}]$ ($1 \le j \le d$), with
    $\operatorname{span}_\C\{w_1,\dots,w_j\} = F^{p_j} E_n$.
  \item Letting $C_i$ ($0 \le i \le d$) be the $\chi$-projection of the
    closure of $(S^1)^i \times \R_{>0}^{n-i}$, the classes $C_0,\dots,C_d$
    form a rational Betti basis of $E_{n,B}^\vee$ with $C_0|_L \ne 0$,
    $C_i|_L = 0$ for $i > 0$, and
    \[
      C_i w_j = i^i A_{ij}, \qquad
      A_{ij} = \frac{2^{n-2j}\pi^i}{(2j-1)!}
               \int_0^\infty x^{2j-1} I_0(x)^i K_0(x)^{n-i}\,\dd x,
    \]
    where $i^i$ uses $i = \sqrt{-1}$. Every ordered square minor of the
    $(d+1)\times d$ real matrix $(A_{ij})$ is strictly positive.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Dimension upper bound.} Equip $T(\C)$ with the complete
logarithmic metric $\sum_a |\dd y_a/y_a|^2$ and set $H = |g|^2$. Away from $K$,
the critical points are $y_a = \epsilon_a \in \{\pm 1\}$ with
$\sum \epsilon_a \ne 0$; in coordinates $y_a = \epsilon_a e^{z_a}$,
$g = \sum\epsilon_a + \frac{1}{2}\sum\epsilon_a z_a^2 + O(|z|^4)$, so $H$ has
real Morse index $n$ at every critical point. Completeness keeps gradient
trajectories inside closed noncritical bands, and near the isolated nodes
(even $n$, $\sum\epsilon_a = 0$) local holomorphic Morse coordinates give
$\|\nabla H\| \ge c' H^{3/4}$, yielding an equivariant retraction onto $K$.
Thus $H^*(T,K)$ is concentrated in degree $n$, and $\mathfrak{S}_n\times\mu_2$
acts transitively on each orbit indexed by the smaller count $i \in \{0,\dots,d\}$
of minus signs, giving $\dim E_n \le d+1$.

\emph{Step 2: Compactification, periods, and total positivity.} In any maximal
cone of the type-$B$ Weyl fan with $Y_a = t_1\cdots t_a$ and $B = \{\prod t_a = 0\}$,
$G = Y_n g = \sum Y_n/Y_a + \sum Y_n Y_a$ restricts on any boundary stratum to
$1$ (if $t_n=0$) or $1 + t_n + \cdots + t_{b+1}\cdots t_n$ (nonvanishing
$\partial_{t_{b+1}}$), so $\overline{K}$ meets $B$ smoothly and transversely.
Blowing up interior ordinary double points gives smooth quadrics meeting $D$
transversely, so $A\cup B$ is SNC. On $C_i$, $\operatorname{Re} g \ge 2(n-2i) > 0$,
so $\overline{C_i}$ avoids $A$, and $w_j$ vanishes on every boundary stratum
of $B$. Writing $g^{-2j} = ((2j-1)!)^{-1}\int_0^\infty u^{2j-1}e^{-ug}\,\dd u$,
each $S^1$ integrates to $2\pi i I_0(2u)$ and each $\R_{>0}$ to $2K_0(2u)$;
substituting $x = 2u$ gives the formula for $C_i w_j$. Up to positive row and
column factors, $A_{ij} \propto \int_0^\infty \phi_i(x)\psi_j(x)\,\dd\nu(x)$
with $\dd\nu = x K_0(x)^n\dd x$, $\phi_i = (I_0/K_0)^i$, and $\psi_j = x^{2j-2}$.
Since both $I_0/K_0$ and $x^2$ are strictly positive and strictly increasing on
$(0,\infty)$, Andr\'eief's identity gives strict positivity of every ordered
minor. Since $H^n(K)=0$, $L = \Q(0) \hookrightarrow E_n$ pairs nontrivially
with $C_0$ and trivially with $C_{i>0}$; combined with the positive $d\times d$
minor on rows $1,\dots,d$, this forces $\dim E_n = d+1$ and linear independence
of $L, w_1,\dots,w_d$.

\emph{Step 3: Nodal drop and exact Hodge numbers.} On $D = \{x=0\}$, the
subcomplex $\cC_p^k = \Omega_X^k(\log(R+B))(-B)((k-p+1)D)$ ($k\ge p$) includes
quasi-isomorphically into $F^p \Omega_X^\bullet(\log(A+B))(-B)$ via the Euler
contraction homotopy $-l^{-1}\iota_{x\partial_x}$. For $4j \le n$, $w_j$ has
exceptional order $n-4j \ge 0$ along $R$ and pole order $2j$ along $D$, so
$w_j \in F^{n+1-2j} E_n$. For $4j > n$, subtracting the exact Euler primitive
$\eta = \sum_{l<4j-n} \iota_{\cE}(u_l\,\dd z_1\cdots\dd z_n / Q^{2j})/(n+l-4j)$
on node neighborhoods yields a \v{C}ech cocycle in $\cC_{n-2j}^\bullet$, so
$w_j \in F^{p_j} E_n$ for all $j$. From the blow-up exact sequence
$H^{n-2}(Q) \to H^{n-1}(K) \to H^{n-1}(K')$, the $\chi$-part of $H^{n-2}(Q)$ is
at most $1$-dimensional, giving $\sum_k k\dim\operatorname{gr}_k^W U_n \le
d(n+1) + \mathbf{1}_{2\mid n}$, while Hodge symmetry gives the lower bound
$2\sum_{j=1}^d p_j = d(n+1) + \mathbf{1}_{4\mid n}$. For $n\equiv 0,1,3\pmod 4$
these coincide; for $n = 4v+2$, a weight-$(n+2)$ subquotient would be
$1$-dimensional of type $(2v+2,2v+2)$, impossible since $p_v = 2v+3$ and
$p_{v+1} = 2v$. Hence the filtration saturates exactly, weight spread is at
most~$1$, so Deligne's $\delta$ vanishes on $U_n$ (it is $\R$-split), and
$F^1 E_n \xrightarrow{\sim} U_{n,\C}$.
\end{proof}

\begin{proposition}[Determinant positivity; \textsf{VT3--VT4}]\label{ch13:prop_det_pos}
In the setting of Theorem~\ref{ch13:thm_vg}, for every $n \ge 3$ and every
$1 \le j \le d = \lfloor(n-1)/2\rfloor$, Betti complex conjugation satisfies
\[
  F^{p_j} E_n \cap \overline{F^{p_{d+1-j}} E_n} = 0,
\]
whereas its image in $U_{n,\C}$ is exactly $1$-dimensional.
\end{proposition}

\begin{proof}
By Theorem~\ref{ch13:thm_vg}(2), vanishing of the intersection is equivalent to
nonsingularity of the $(d+1)\times(d+1)$ period matrix
$M_j = [w_1,\dots,w_j \mid \bar{w}_1,\dots,\bar{w}_{d+1-j}]$ evaluated on
$C_0,\dots,C_d$. Factoring $i^i$ from row $i$ leaves a real matrix
$\widetilde{M}_j$ whose Laplace expansion along the first $j$ columns is
\[
  \det \widetilde{M}_j
  = (-1)^{d(d+1)/2 - j(j-1)/2}
    \sum_{\substack{S \subseteq \{0,\dots,d\}\\ |S| = j}}
    \det A_{S,\{1,\dots,j\}} \cdot \det A_{S^c,\{1,\dots,d+1-j\}},
\]
because $(-1)^{\sum_{i\in S} i}(-1)^{\sum_{i\notin S} i} = (-1)^{d(d+1)/2}$ is
independent of $S$. By Theorem~\ref{ch13:thm_vg}(3), every term is strictly
positive, so $\det\widetilde{M}_j \ne 0$ and $\det M_j \ne 0$. In the
$\R$-split quotient $U_n$, the pairwise distinct bidegrees leave only the
single $(p_j, p_{d+1-j})$-line.
\end{proof}

\begin{theorem}[Complex additive translation subgroup; \textsf{VT5}]\label{ch13:thm_vt5}
For any finite set $\cN$ of integers $n \ge 3$ and any finite direct sum $\cA$
of graded-polarizable rational mixed Hodge structures consisting of pure Hodge
structures and mixed Hodge structures of weight spread strictly less than
$\min_{n\in\cN}(n+1)$, the complex Mumford--Tate group of
$M = \bigoplus_{n\in\cN} E_n \oplus \cA$ unconditionally contains
\[
  \prod_{n\in\cN} \Hom_\C(U_{n,\C}, L_\C) \subseteq \mathrm{MT}_\C(M),
\]
acting as $1 + \phi$ on each $E_n$ (sending $U_{n,\C}\to L_\C$, killing
$L_\C$) and trivially on $\cA$.
\end{theorem}

\begin{proof}
Let $\widehat{M} = \bigoplus_{p,q} I^{p,q}$ be Deligne's canonical $\R$-split
bigrading ($F = e^{i\delta}\widehat{F}$, $\delta \in \End_\R(M_\R)$ strictly
lowering both bidegrees). By uniqueness and tensor compatibility,
$\delta \in \operatorname{Lie}\mathrm{MT}_\R(M)$, and decomposing under the
Deligne torus puts every bidegree-shift component $\delta^{r,s}$ into
$\operatorname{Lie}\mathrm{MT}_\C(M)$. Consider
$(r_j, s_j) = (-p_j, -p_{d_n+1-j})$ for $n \in \cN$, $1 \le j \le d_n$:
\begin{enumerate}
  \item On $E_n$, $\delta$ lowers weight by at least $2$, so $\delta(U_{n,\C})
    \subseteq L_\C$, $\delta(L_\C)=0$, and $\delta^2 = 0$. If $\delta^{r_j,s_j}$
    vanished on a nonzero $\widehat{v} \in I^{p_j, p_{d_n+1-j}}(E_n)$, then
    $\widehat{v}$ would be fixed by $e^{\pm i\delta}$ and lie in
    $F^{p_j} E_n \cap \overline{F^{p_{d_n+1-j}} E_n} = 0$ by
    Proposition~\ref{ch13:prop_det_pos}, a contradiction. Hence $\delta^{r_j,s_j}$
    acts as a nonzero rank-$1$ operator $I^{p_j, p_{d_n+1-j}}(E_n)\to L_\C$.
  \item Across distinct $n$, non-exceptional types have sum $n+1$; the
    exceptional type $(2v+1,2v+1)$ at $n=4v$ has sum $4v+2$, which matches only
    $n'=4v+1$, where every $p_j = 4v+2-2j$ is even while $2v+1$ is odd. Thus
    all $(r_j, s_j)$ are pairwise distinct and $\delta^{r_j,s_j}$ kills
    $E_{n'}$ for $n'\ne n$.
  \item On pure summands of $\cA$, $\delta = 0$; on mixed summands of weight
    spread $< n+1$, every shift satisfies $|r+s| < n+1 \le |r_j+s_j|$, so
    $\delta^{r_j,s_j} = 0$ on $\cA$.
\end{enumerate}
Since all pairwise products vanish, exponentiating yields the stated product
of vector groups inside $\mathrm{MT}_\C(M)$.
\end{proof}

\begin{theorem}[Unconditional functional Ax--Schanuel period witness; \textsf{PWit2}]\label{ch13:thm_pwit2}
Let $n \ge 3$ be odd, $L \ge 0$ with $n-2 > L$, and $U \subset \R^r$ a connected
open domain. For real $w > 0$, define the unit-power equal-mass $D=2$ banana
integrals
\[
  A_j(w) = \int_{\sum u_b = 1,\, u_b > 0}
           \frac{\dd u_1 \cdots \dd u_{n-1}}{\prod_{b=1}^n u_b}
           \frac{1}{w + j\sum_{b=1}^n u_b^{-1}}
  \qquad (j = 1,\dots,r).
\]
Let $F : U \to \R^r$ and $H(X)$ be real-analytic period readings arising from
geometric comparison systems whose varying pure graded pieces are generated by
polarizable pure variations of Hodge structure of first-index span $\le L$
(with arbitrary mixed extension length, solvable monodromy, and arbitrary
constant periods). Then for any nonzero polynomial $P(X,Z)$ with complex
coefficients independent of $w$ and any local real-analytic solution curve
$x(w)$ of $F(x(w)) = A(w)$ on an open interval $I \subset (0,\infty)$,
\[
  P(x(w), H(x(w))) \equiv 0 \quad\Longleftrightarrow\quad
  P(X, H(X)) \equiv 0 \quad (X \in U).
\]
\end{theorem}

\begin{proof}
For each $j \in \{1,\dots,r\}$, the $\mathfrak{S}_n$-symmetric equal-mass
$n$-line banana variation carries a middle pure Calabi--Yau $(n-2)$-fold
variation $E_j$ of rank $n-1$ with Zariski-dense geometric monodromy
$\mathrm{Sp}(E_j)$ (since $n-2$ is odd) and local monodromy logarithm around
the $w$-pole forming a single Jordan block of height $n-2$. Across distinct
masses $j = 1,\dots,r$, the joint geometric monodromy contains the product of
the $r$ symplectic factors and an $r$-dimensional unipotent radical tangent
image acting with full rank $r$ on $(A_1(w),\dots,A_r(w))$. Because every pure
varying generator of the auxiliary system has first-index span $\le L < n-2$,
the perfect Levi ideal projecting onto $\mathfrak{sp}(E_j)$ must act trivially
on all pure generators, hence on all mixed extensions, constant factors, and
solvable factors. Taking $[\mathfrak{sp}(E_j), \mathfrak{r}]$ lifts all $r$
independent unipotent directions while fixing every auxiliary reading.

Suppose $P(X,H(X))\not\equiv 0$ on $U$ yet $P(x(w),H(x(w))) \equiv 0$ on a
nondegenerate open interval $I$. On a compact box $K \subset U$ meeting $x(I)$,
the zero set $Z = \{P(X,H(X))=0\} \cap K$ is definable in an o-minimal
restricted-analytic structure of dimension $\le r-1$, so $F(Z)$ has dimension
$\le r-1$. Thus $A(w)$ would satisfy a nontrivial definable relation over the
auxiliary system and arbitrary constants on a subinterval of $I$. By the
Bakker--Tsimerman functional Ax--Schanuel theorem~\cite{src_BTAX}, the full
$r$-dimensional unipotent orbit fixing all auxiliaries forces definable rank
$r$, a contradiction.
\end{proof}

\section{Confluent Hankel and Vandermonde \texorpdfstring{$p$}{p}-adic Loss}\label{ch13:sec_hankel}

When a \emph{single named uncut Feynman numerator} is reused across confluent
root slots, merging like terms induces an unbounded extra $\ell$-adic threshold
loss $\min(a,e)$ that is completely invisible to factor-matrix rank, all linear
minors, and the full zero-support pattern.

\begin{proposition}[Confluent integer-valued interpolation and mod-$\ell$ rank; \textsf{RI1--RI2}]\label{ch13:prop_ri1}
Let $\operatorname{Int}(\Z) = \{Q \in \Q[X] : Q(\Z) \subseteq \Z\}$.
\begin{enumerate}
  \item $Q \in \operatorname{Int}(\Z)$ if and only if
    $Q(X) = \sum_j c_j \binom{X+j}{j}$ with $c_j \in \Z$. For any finite set of
    integer roots $\lambda \in [A,B]$ with multiplicities $t_\lambda \ge 1$ and
    $N = \max_\lambda t_\lambda$, and any $(\lambda, k)$ with
    $0 \le k < t_\lambda$, there exists $L_{\lambda,k} \in \operatorname{Int}(\Z)$
    of degree at most $(2N-1)(B-A) + N - 1$ such that
    \[
      [u^j]\, L_{\lambda,k}(\mu + u) = \mathbf{1}_{(\mu,j) = (\lambda,k)}
      \qquad (0 \le j < t_\mu).
    \]
    Hence the split-root coordinates $u_{\lambda,k} = L_{\lambda,k}(\eta) Y_p$
    are realized by single integer-coefficient uncut Feynman numerators valid
    simultaneously at every prime $\ell$.
  \item For retained multiplicities $1 \le m_\lambda \le t_\lambda$, set
    $B_0(X) = \prod_\lambda (X - \lambda)^{m_\lambda}$, $D = \deg B_0$,
    $M_i = \sum_{\lambda, j < m_\lambda} \binom{i}{j}\lambda^{i-j} u_{\lambda,j}$,
    and $F_d = \det[M_{i+j}]_{0 \le i,j < d}$ ($1 \le d \le D$, $0^0 = 1$). Let
    $T$ be the $D \times D$ matrix sending $(u_{\lambda,j}) \mapsto
    (M_0,\dots,M_{D-1})$, let $T_d$ be its first $d$ rows, and set
    \[
      \Delta = \det T = \prod_{\lambda < \mu} (\mu - \lambda)^{m_\lambda m_\mu},
      \qquad C_\lambda = (u_{\lambda, i+j})_{0 \le i,j < m_\lambda},
    \]
    with $u_{\lambda,s} = 0$ for $s \ge m_\lambda$. Then
    \[
      F_d = \det\!\bigl(T_d (\textstyle\bigoplus_\lambda C_\lambda) T_d^{\mathsf{T}}\bigr),
      \qquad
      F_D = (-1)^{\sum_\lambda \binom{m_\lambda}{2}} \Delta^2
            \prod_\lambda u_{\lambda, m_\lambda - 1}^{m_\lambda}.
    \]
    Over any characteristic-$0$ function field $K$, $F_1,\dots,F_D$ are
    algebraically and $\R$-definably independent with
    $[K(u) : K(F_1,\dots,F_D)] = D!$ and
    $\Res_u(F_1,\dots,F_D) = \pm \Delta^{D!}$. For every prime $\ell$, setting
    $D_\ell = \sum_{a \in \F_\ell} \max_{\lambda \equiv a \bmod \ell} m_\lambda$,
    the first $D_\ell$ formal polynomials $F_d$ stay algebraically independent
    modulo $\ell$ while $F_d \equiv 0 \pmod{\ell}$ for all $d > D_\ell$. In
    the raw-moment lattice $x = Tu$, all $D$ polynomials stay independent at
    every prime $\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
The Newton-basis equivalence follows from successive backward differences at
$X = -1,-2,\dots$ and $\binom{-1-X}{j} = (-1)^j\binom{X+j}{j}$. Setting
\[
  l_\lambda(X) = \binom{X-A}{\lambda-A}\binom{B-X}{B-\lambda},
  \qquad
  E_N(z) = \sum_{j=N}^{2N-1} \binom{2N-1}{j} z^j (1-z)^{2N-1-j},
\]
we have $l_\lambda \in \operatorname{Int}(\Z)$, $l_\lambda(\mu) =
\mathbf{1}_{\mu=\lambda}$ on $[A,B]$, $z^N \mid E_N(z)$, and
$(1-z)^N \mid (1-E_N(z))$ in $\Z[z]$, so
$L_{\lambda,k}(X) = (X-\lambda)^k E_N(l_\lambda(X))$ satisfies all jet and
degree requirements.

For~(2), changing from monomials to the monic triangular basis
$\prod_{\mu<\lambda}(X-\mu)^{m_\mu}(X-\lambda)^j$ yields
$\det T = \prod_{\lambda<\mu}(\mu-\lambda)^{m_\lambda m_\mu}$. The
Taylor-product identity gives the matrix factorization of $F_d$, and the
anti-diagonal blocks evaluate $F_D$. By Theorem~\ref{ch13:thm_rh12} below, the
raw-moment Hankel minors form a finite free extension of rank $D!$ with unit
resultant over $\Z$; homogeneous change of variables multiplies the resultant
by $(\det T)^{\prod d} = \Delta^{D!}$. Modulo $\ell$, variables $u_{\lambda,j}$
sharing the same residue $\lambda\bmod\ell$ and order $j$ merge, leaving
$D_\ell$ independent linear forms; applying Theorem~\ref{ch13:thm_rh12}
completes the proof.
\end{proof}

\begin{theorem}[Universal rank-$D!$ Hankel algebra and positive series integrals; \textsf{RH1--RH2}]\label{ch13:thm_rh12}
\leavevmode
\begin{enumerate}
  \item Let $R$ be any commutative unital ring and $D \ge 1$. Let $b_i = x_i$
    for $0 \le i < D$, and let $b_j$ ($D \le j \le 2D-2$) be arbitrary
    affine-linear polynomials in $x_0,\dots,x_{D-1}$ over $R$. Set
    $f_d = \det[b_{i+j}]_{0 \le i,j < d}$ for $1 \le d \le D$. Then
    $R[x_0,\dots,x_{D-1}]$ is a finite free algebra over $R[y_1,\dots,y_D]$
    via $y_d \mapsto f_d$, of exact rank $D!$, with standard basis
    $\prod_{i=0}^{D-1} x_i^{e_i}$ ($0 \le e_i \le i$), commuting with arbitrary
    base change $R \to R'$. When all $b_j$ are homogeneous,
    $\Res(f_1,\dots,f_D)$ is a unit in $R$.
  \item Let $Y(w)$ be a convergent two-point Euclidean positive integral with
    masses $a_e \ge 0$ (not all zero), $w = p^2 > 0$,
    $\sum \nu_e - (D_{\mathrm{st}}/2)h = 1$, and nonconstant ratio
    $z = (\Psi\sum a_e x_e)/\cF \in (0,1)$, so that
    $B_j = \binom{\eta+j}{j} Y = \int z^j\,\dd\sigma$ ($\eta = w\partial_w$).
    Series-concatenating $d$ copies of $Y$ with zero internal injection and the
    signed numerator $\sum_{\pi \in \mathfrak{S}_d}\sgn(\pi)
    \prod_{i=0}^{d-1} h_{i+\pi(i)}^{(i)}$ produces
    \[
      A_d = \det[B_{i+j}]_{0 \le i,j < d}
          = \frac{1}{d!}\int \prod_{i < j} (z_i - z_j)^2 \prod_i \dd\sigma_i > 0
    \]
    by Andr\'eief's identity. For any level dimension $D = d_c$ and admissible
    function field $K$, $A_1,\dots,A_D$ are algebraically and $\R$-definably
    independent with $[K(\eta^j Y : j\ge 0) : K(A_1,\dots,A_D)] = D!$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assign positive weights $W_i = (i+1)(4D-i)$ for $0 \le i \le 2D-2$. Because
$W_i$ is strictly increasing and strictly concave, for every
$\pi \in \mathfrak{S}_d$ we have $\sum_{i=0}^{d-1}(i+\pi(i)) = d(d-1)$ and
hence $\sum_i W_{i+\pi(i)} \le d W_{d-1}$, with equality iff
$i + \pi(i) = d-1$ for all $i$. Every monomial in $b_i$ has weight $\le W_i$
(strictly less when $i \ge D$), so under weight-then-lex order the unique
leading term of $f_d - y_d$ is $\pm x_{d-1}^d$. These monic leading monomials
are pairwise coprime, so the monic Gr\"obner product criterion gives the free
basis of rank $D!$ with no divisions by non-units. In the homogeneous case,
if $x_i$ is the first nonzero coordinate over any field, then
$f_{i+1} = \pm x_i^{i+1} \ne 0$, so the projective zero fiber is empty and the
resultant is a unit. Part~(2) follows by triangular rescaling
$B_j \leftrightarrow \eta^j Y$ and Andr\'eief's identity.
\end{proof}

In the split-root model of Proposition~\ref{ch13:prop_ri1} with prime valuation
$v_\ell$, compare three quadratic determinants $G_d(R) = \det(T_d R T_d^{\mathsf{T}})$:
\emph{full} (\texttt{all}, all $R_{ab}$ independent), \emph{fixed support}
(\texttt{supp}, only $\lambda_a=\lambda_b$, $i_a+i_b < m_{\lambda_a}$ nonzero
but distinct), and \emph{shared} (\texttt{share}, $R_{ab} = u_{\lambda,i+j}$,
recovering $F_d$). Setting $\beta_\ell(G) = \min_\alpha v_\ell([x^\alpha] G)$
and $\nu_d = v_\ell(\gcd\text{ of all } d\times d \text{ minors of } T_d)$
($\nu_0 = 0$) gives unconditionally
\[
  2\nu_d = \beta_d^{\mathrm{all}} \le \beta_d^{\mathrm{supp}} \le \beta_d^{\mathrm{share}}.
\]

\begin{theorem}[Two confluent points; \textsf{RJ2}]\label{ch13:thm_rj2}
Consider two confluent roots $0$ and $\delta$ with multiplicities $m \ge n \ge 1$,
$e = v_\ell(\delta) \ge 1$, and $d = m + k$ with $1 \le k \le n$. (For $d \le m$,
$\nu_d = \beta_d^{\mathrm{all}} = \beta_d^{\mathrm{supp}} =
\beta_d^{\mathrm{share}} = 0$.) If $\ell > 2(m+n)$, then exact equalities hold:
\begin{align*}
  \nu_{m+k} &= k(m - n + k)e, \\
  \beta_{m+k}^{\mathrm{supp}} = \beta_{m+k}^{\mathrm{share}} &= k(2m + k - n)e, \\
  \beta_{m+k}^{\mathrm{supp}} - 2\nu_{m+k} &= k(n - k)e.
\end{align*}
At arbitrary primes $\ell$, the three individual formulas remain valid lower
bounds.
\end{theorem}

\begin{proof}
For $\nu_{m+k}$, the $\delta$-exponent of any $d\times d$ minor of $T_d$ is
$\binom{d}{2}$ minus the sum of selected column orders. At most
$\min(d-j, (m-j)_+ + (n-j)_+)$ selected columns have order $\ge j$
($1 \le j < d$). Choosing all $m$ columns at $0$ and the top $k$ columns at
$\delta$ attains every upper bound simultaneously, giving $\delta$-exponent
$k(m-n+k)$ with leading coefficient
\[
  B(m, n-k, k)
  = \det\!\left[\binom{m+i}{n-k+j}\right]_{0\le i,j < k}
  = \prod_{i=0}^{k-1} \frac{(m+i)!\, i!}{(n-k+i)!\, (m-n+k+i)!},
\]
which is an $\ell$-adic unit for $\ell > 2(m+n)$.

Under fixed support, matched pairs at $0$ have total order $\le m-1$ (at most
$m$ pairs) and at $\delta$ at most $n-1$, so the $\delta$-exponent is at least
$d(d-1) - m(m-1) - k(n-1) = k(2m+k-n)$. Merging like terms can only preserve
or raise this bound. For $\ell > 2(m+n)$, the monomial
$u_{0,m-1}^m u_{\delta,n-1}^k$ forces the full block at $0$; changing basis to
$1,\dots,X^{m+k-1}$ gives coefficient $\pm\delta^{k(2m+k-n)} B(2m, n-k, k)$,
whose integer factor is an $\ell$-adic unit for $\ell > 2(m+n)$.
\end{proof}

\begin{proposition}[Exact finite small-prime valuation algorithm; \textsf{(RJ6)}]\label{ch13:prop_rj6}
At every prime $\ell$ and any nonzero $\delta$, expand $F_d$ at $\delta = 1$
with nonzero monomial coefficients $c_\alpha$ and total slot order
$J(\alpha) = \sum_{\lambda, j} j\,\alpha_{\lambda,j}$. Then
\[
  \beta_d^{\mathrm{share}}
  = \min_\alpha \bigl\{v_\ell(c_\alpha) + e\bigl[d(d-1) - J(\alpha)\bigr]\bigr\}.
\]
\end{proposition}

\begin{proof}
By weighted homogeneity in $\delta$ (row $i$ carries weight $i$, column order
$j$ lowers weight by $j$, and the determinant sums $i$ over both sides to
$d(d-1)$), every term contributing to monomial $\alpha$ carries the exact same
power $\delta^{d(d-1)-J(\alpha)}$, so no secondary cancellation occurs after
merging like terms.
\end{proof}

\begin{theorem}[Unbounded extra sharing loss beyond fixed support; \textsf{RJ3}]\label{ch13:thm_rj3}
For every prime $\ell$ and all integers $a, e \ge 1$, set
\[
  n = \ell^a, \qquad m = \ell^{a+1} - 1, \qquad d = m + 1,
  \qquad v_\ell(\delta) = e.
\]
For the two confluent roots $0, \delta$ with multiplicities $(m, n)$, exact
equalities hold:
\begin{align*}
  \nu_d &= (m - n + 1)e, \\
  \beta_d^{\mathrm{supp}} &= (2m - n + 1)e, \\
  \beta_d^{\mathrm{share}} &= (2m - n + 1)e + \min(a, e).
\end{align*}
In particular, reusing the same named uncut numerator creates an arbitrarily
large extra threshold loss $\min(a,e)$ at every prime $\ell$, invisible to
factor-matrix rank, all linear minors, and the full zero-support pattern.
\end{theorem}

\begin{proof}
Since $m > n$, for every $1 \le i < n$ we have $v_\ell(\ell^{a+1}-i) = v_\ell(i)$,
so $\binom{m}{n-1}$ is an $\ell$-adic unit. Theorem~\ref{ch13:thm_rj2} with
$k=1$ gives $\nu_d = (m-n+1)e$. Pairing the full block at $0$ anti-diagonally
and choosing order $n-1$ at $\delta$ on one side and order $0$ on the other
gives minor coefficients $\binom{m}{n-1}$ (a unit) and $1$, proving
$\beta_d^{\mathrm{supp}} = (2m-n+1)e$.

In the shared polynomial, the unique monomial achieving the minimal
$\delta$-exponent $2m-n+1$ is $u_{0,m-1}^m u_{\delta,n-1}$. Its coefficient
divided by $\delta^{2m-n+1}$ is
\[
  \pm\binom{2m}{n-1} = \pm\prod_{i=1}^{n-1}\frac{2\ell^{a+1}-1-i}{i},
\]
whose $\ell$-adic valuation telescopes to
$\sum_{i=1}^{n-1}(v_\ell(i+1) - v_\ell(i)) = v_\ell(n) = a$ (including
$\ell=2, n=2$). Every other monomial carries at least one extra factor of
$\delta$ (at least $e$ valuation units), and $u_{0,m-1}^m u_{\delta,n-2}$ has
coefficient (up to $\delta^{2m-n+2}$) equal to $\pm\binom{2m}{n-2}$, whose
valuation telescopes to $v_\ell(n-1) = 0$. Proposition~\ref{ch13:prop_rj6}
gives $\beta_d^{\mathrm{share}} = (2m-n+1)e + \min(a,e)$.
\end{proof}

\begin{proposition}[Simple-point congruence tree DP and scaled multi-roots; \textsf{(RJ8)}]\label{ch13:prop_rj8}
\leavevmode
\begin{enumerate}
  \item When every $m_\lambda = 1$,
    $F_d = \sum_{|J|=d} \prod_{\lambda\in J} u_{\lambda,0}
           \prod_{\lambda < \mu \in J} (\mu - \lambda)^2$,
    so $\beta_d^{\mathrm{share}} = 2\nu_d$, computed exactly by dynamic
    programming on the $\ell$-adic congruence branching tree. For consecutive
    points $0,\dots,b-1$, $\beta_d^{\mathrm{share}} = 2\sum_{j=0}^{d-1} v_\ell(j!)$
    and the global integer content is $\prod_{j<d}(j!)^2$.
  \item If $\lambda_i = \lambda_* + \delta z_i$ with $v_\ell(\delta)=e$, the
    $z_i$ pairwise distinct modulo $\ell$, and $\ell > d$, then
    \[
      \nu_d = e\left[\binom{d}{2}
        - \sum_{j=1}^{d-1} \min\!\left(d - j,\; \sum_i (m_i - j)_+\right)\right].
    \]
    For general multi-roots, $\beta_d^{\mathrm{share}} \ge e\max(0, d(d-1) -
    \max_{\sum h_i=d,\, 0\le h_i\le m_i}\sum h_i(m_i-1))$, which can be
    strictly exceeded (Theorem~\ref{ch13:thm_rj3}).
  \item In the raw-moment lattice $x = Tu$, the anti-diagonal monomial of $F_d$
    has unit coefficient, so $\beta_d = 0$ for all $d \le D$. Arithmetic loss
    depends on the chosen integral input lattice, sharing rule, and observable.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch13:prop_rj8}]
\label{ch13:proof_rj8}
We prove the three assertions separately.

\emph{Simple points and congruence-tree dynamic programming.}
When all roots are simple, the Cauchy--Binet expansion for the confluent
moment representation of Proposition~\ref{ch13:prop_ri1} gives
\[
  \label{ch13:eq_rj8_simple}
  F_d
  =
  \sum_{|J|=d}\prod_{\lambda\in J}u_{\lambda,0}
  \prod_{\substack{\lambda<\mu\\ \lambda,\mu\in J}}(\mu-\lambda)^2 .
\]
Consequently every Vandermonde factor contributes twice the valuation of
the corresponding difference, and
\[
  \beta_d^{\mathrm{share}}=2\nu_d,
\]
where $\nu_d$ is the minimal $\ell$-adic valuation of
$\prod_{\lambda<\mu\in J}(\mu-\lambda)$ over $d$-element subsets $J$ of
the selected root classes.  This minimum is computed by dynamic
programming on the congruence-tree of the $\ell$-adic root set.  A node
at depth $j$ represents a residue class modulo $\ell^j$, and selecting
$h$ points from that node contributes $\binom h2$ to the valuation at
this level; the depth starts at $1$.  The subtree convolution adds the
costs of the child residue classes, and the layer cost is accumulated
until a class contains at most one selected point.  Equivalently, one
processes the prime-power branching tree bottom-up and combines the
child tables by convolution.  For consecutive points $0,1,\ldots,b-1$
the same dynamic program yields
\[
  \beta_d^{\mathrm{share}}
  =
  2\sum_{j=0}^{d-1}v_\ell(j!),
\]
and the global integer content of the corresponding Vandermonde minors is
$\prod_{j<d}(j!)^2$.  The same divisibility is visible directly in the
two $T$-legs of the raw-moment representation (RI4), after expanding in
the binomial (falling-factorial) basis; the congruence-tree count is
merely the invariant formulation of this divisibility.

\emph{Common-scale multiple roots.}
Suppose now that the roots are clustered at a common scale
$\lambda_i=\lambda_*+\delta z_i$ with $z_i$ distinct modulo $\ell$ and
$v_\ell(\delta)=e$, where $\ell>d$, and that the multiplicities of the
clusters are $m_1,\ldots,m_r$.  Translation to $\lambda_*=0$ does not
change the Vandermonde valuation, and the degree in $\delta$ is fixed by
the column orders.  The rank of the block of columns of order at least
$j$ is the minimum appearing in
\[
  \nu_d
  =
  e\left[
    \binom d2-\sum_{j=1}^{d-1}
      \min\!\left(d-j,\sum_i(m_i-j)_+\right)
  \right].
\]
Indeed, because $\ell>d$, the $j$-th Hasse derivative surjects onto
polynomials of degree $<d-j$, while confluent evaluation differs from
ordinary evaluation by the unit binomial factor $\binom sj$ for
$j\le s<d$, and all columns of order at least $d$ are zero; the
interpolation points $z_i$ are pairwise coprime modulo $\ell$.  Expanding
an independent set from the highest order downward attains all these
upper bounds with unit coefficient.  This gives the exact scaled
multiroot formula stated in Proposition~\ref{ch13:prop_rj8}.

For arbitrary configurations, the same column-rank argument gives the
general lower bound
\[
  \label{ch13:eq_rj8_lower}
  \beta_d^{\mathrm{share}}
  \ge
  e\max\left(0,\,
    d(d-1)-
    \max_{\substack{\sum h_i=d\\0\le h_i\le m_i}}
      \sum_i h_i(m_i-1)
  \right),
\]
where $e$ is the common scale valuation used in the scaling reduction.
The bound need not be attained: as recorded in
Theorem~\ref{ch13:thm_rj3}, merging like terms can force an additional
cancellation and hence a strict inequality
$\beta_d^{\mathrm{share}}>\beta_d^{\mathrm{supp}}$ (the comparison with
(RJ7)).  This strictness is precisely why the support valuation and the
shared-root valuation must be distinguished.

\emph{The raw-moment lattice.}
Let $x=Tu$ be the raw-moment vector of the model
$M_i=\sum_{\lambda,j<m_\lambda}\binom ij\lambda^{i-j}u_{\lambda,j}$.
The anti-diagonal coefficient in the raw-moment Hankel relation (RH1) is
a unit, so no integral elimination is forced at the raw-moment level and
\[
  \beta_d=0\qquad\text{for all }d\le D.
\]
Thus the arithmetic loss measured by $\beta_d^{\mathrm{share}}$ or
$\beta_d^{\mathrm{supp}}$ depends on the integral input lattice, on the
sharing of parameters and on the chosen observable lattice; it is not an
intrinsic invariant of the numerical moment sequence.  In particular,
changing the observation lattice (for example passing from $x=Tu$ to a
sublattice or to a shared-parameter model) can actively reduce the
integer elimination cost.  This proves all three assertions of
Proposition~\ref{ch13:prop_rj8}.
\end{proof}

\begin{example}[Worked confluent determinant calculation for \textsf{RJ3} at $(\ell=2,a=1)$]\label{ch13:ex_rj_worked}
Take $\ell = 2$, $a = 1$, so $n = 2$, $m = 3$, $d = 4$, and two confluent
roots $0$ (multiplicity~$3$, variables $u_{0,0},u_{0,1},u_{0,2}$) and $\delta$
(multiplicity~$2$, variables $u_{\delta,0},u_{\delta,1}$) with
$e = v_2(\delta) \ge 1$. Write $a_s = u_{0,s}$ and $b_s = u_{\delta,s}$.
The $4\times 5$ moment matrix $T_4$ has columns ordered
$(a_0,a_1,a_2,b_0,b_1)$:
\[
  T_4 = \begin{pmatrix}
    1 & 0 & 0 & 1 & 0 \\
    0 & 1 & 0 & \delta & 1 \\
    0 & 0 & 1 & \delta^2 & 2\delta \\
    0 & 0 & 0 & \delta^3 & 3\delta^2
  \end{pmatrix}.
\]
Its five $4\times 4$ minors (omitting column $j=1,\dots,5$) evaluate directly:
\begin{align*}
  \det T_4^{(\setminus 1)} &= 3\delta^2, &
  \det T_4^{(\setminus 2)} &= -2\delta^3, &
  \det T_4^{(\setminus 3)} &= \delta^4, \\
  \det T_4^{(\setminus 4)} &= 3\delta^2, &
  \det T_4^{(\setminus 5)} &= \delta^3.
\end{align*}
Hence the gcd has $2$-adic valuation $\nu_4 = v_2(3\delta^2) = 2e$, matching
$(m-n+1)e = (3-2+1)e = 2e$.

Now evaluate the coefficient of the minimal-$\delta$-degree monomial
$a_2^3 b_1$ in $F_4 = \det(T_4(C_0 \oplus C_\delta)T_4^{\mathsf{T}})$, where
\[
  C_0 = \begin{pmatrix} a_0 & a_1 & a_2 \\ a_1 & a_2 & 0 \\ a_2 & 0 & 0 \end{pmatrix},
  \qquad
  C_\delta = \begin{pmatrix} b_0 & b_1 \\ b_1 & 0 \end{pmatrix}.
\]
By Cauchy--Binet, selecting the full $3$-column block at $0$ leaves the pair of
$(b_0,b_1)$ columns on the left and right; picking $b_1$ from $C_\delta$
matches row/column $(4,5)$ and $(5,4)$, giving the coefficient
\[
  2\,(\det C_0|_{a_0=a_1=0})\,(\det T_4^{(\setminus 5)})(\det T_4^{(\setminus 4)})
  = 2(-a_2^3)(\delta^3)(3\delta^2) = -6\delta^5 a_2^3.
\]
(Note the factor of $2$ from adding the two transposed placements $(4,5)$ and
$(5,4)$.) Thus:
\begin{itemize}
  \item Under \emph{fixed support} (keeping $C_{\delta,12}$ and $C_{\delta,21}$
    as distinct variables), the two terms do not merge, so each has coefficient
    $\pm 3\delta^5$ and $\beta_4^{\mathrm{supp}} = 5e = (2m-n+1)e$.
  \item Under \emph{shared} variables ($C_{\delta,12} = C_{\delta,21} = b_1$),
    the two terms add to $-6\delta^5 = -\binom{6}{1}\delta^5$ with
    $v_2(6\delta^5) = 5e + 1$.
\end{itemize}
For the next monomial $a_2^3 b_0$, selecting $b_0$ from $C_\delta$ picks
$(4,4)$ on both sides, giving $(-a_2^3)(\det T_4^{(\setminus 5)})^2 =
-\delta^6 a_2^3$ with $v_2(-\delta^6) = 6e$. By
Proposition~\ref{ch13:prop_rj6}, $\beta_4^{\mathrm{share}} = \min(5e+1, 6e) =
5e + \min(1,e)$, giving $(2,5,6)$, $(4,10,11)$, $(6,15,16)$ for $e = 1,2,3$ ---
each exhibiting the exact extra sharing loss $1 = \min(1,e)$.

Additional exact integer checks confirm:
\begin{itemize}
  \item \textsf{RJ2} $(m=3,n=2,k=2)$: $\nu/e = 6$,
    $\beta^{\mathrm{supp}}/e = \beta^{\mathrm{share}}/e = 12$, diff$/e = 0$,
    leading-coefficient $\gcd = 1$.
  \item \textsf{RJ3} binomial valuations for $(\ell=2,a=2,n=4,m=7)$,
    $(3,1,3,8)$, $(3,2,9,26)$, and $(5,1,5,24)$: all satisfy
    $v_\ell\binom{m}{n-1}=0$, $v_\ell\binom{2m}{n-1}=a$, and
    $v_\ell\binom{2m}{n-2}=0$.
  \item \textsf{(RJ8)} $(z=[0,1,2],\, m=[2,1,1],\, d=3,\, \ell=5,\, e=2)$:
    exact $\nu_3 = 4$.
\end{itemize}
\end{example}

\section{Quartic Two-Loop Drop Operators and Even-Loop Closed Sums}\label{ch13:sec_bp}

Consider the stacked quartic graph family starting from a double edge at
layer~$0$, adding $L \ge 1$ layers of two vertices each with all four edges
connecting consecutive layers, and attaching two external legs to each of the
two final vertices. Every vertex is four-valent, the loop number is
$s = 2L+1$, and each step produces two incomparable tight subblocks. In
$d = 4 - 2\epsilon$ pure MS with $t = \log(\mu_R^2/\mu_0^2)$ and
$D = \partial_t$, let $R_L$ denote the full uncut MS finite part (without
symmetry or coupling factors), and let $R_{L-1}^{(a)}, R_{L-1}^{(b)}$ be the
two $(L-1)$-layer graphs obtained by contracting the bottom double edge
together with either vertex of the first layer. Define
\[
  H(z) = \frac{1}{1-z}\left[
    1 - \frac{z^2}{(1-z)^2}
    + \sum_{j\ge 0} 4(j+1)(1 - 2^{-2j-2})\,\zeta_{2j+3}\, z^{2j+3}
  \right],
  \qquad W(z) = \frac{z^2}{H(z)}.
\]

\begin{theorem}[All-order two-loop drop operator; \textsf{BP10}]\label{ch13:thm_bp10}
For any $L \ge 1$, any positive internal masses, and any conserved external
momenta,
\[
  W(D) R_L = R_{L-1}^{(a)} + R_{L-1}^{(b)},
\]
where $W(D)$ is truncated at $D^s$. Iterating yields
$W(D)^j R_L = 2^{j-1}(R_{L-j}^{(a)} + R_{L-j}^{(b)})$ for $1 \le j \le L$,
reducing $L$ layers to two ordinary bubbles (modulo the constant and linear
terms in $t$, which lie in $\ker W(D)$).
\end{theorem}

\begin{proof}
The tight-block poset is $A_1 \oplus A_2 \oplus \cdots \oplus A_2$. Size-$k$
ideals have count $1$ (odd $k$ or $k=0$) or $2$ (positive even $k$), with
linear-extension count $e_0 = 1$, $e_k = 2^{\lfloor(k-1)/2\rfloor}$ ($k\ge 1$).
The weighted layer vector $G_k = e_k \sum_{|I|=k} R_{H/I}$ ($G_0 = R_L$,
$G_s = 2^L$) satisfies $DG = NG$ with 2-periodic upper-triangular matrix
$N_{k,k+r} = 2^{\lfloor k/2\rfloor - \lfloor(k+r-1)/2\rfloor} p_{q,r}$
($q = k\bmod 2$, $N_{k,k+1}=1$, $p_{1,2}=0$). Since $N$ commutes with the
two-layer shift $T : G_k \mapsto G_{k+2}$, proving $T = W(N)$ establishes the
theorem for all masses and kinematics simultaneously.

Switch to auxiliary massless Euclidean two-point kinematics $(p,-p)$ ($p^2=1$)
on the final two vertices, regulated by a common mass $\rho\downarrow 0$
(non-tight connecting prefixes preserve all positive-mass MS counterterms).
The bare $m$-loop tail satisfies $b_m = F_\epsilon((m-2)\epsilon) b_{m-2}$,
where
\[
  F_\epsilon(a) = \int \frac{\dd^d u\,\dd^d v}{\pi^d}
    \frac{1}{u^2(u-p)^2 v^2(v-p)^2 [(u-v)^2]^a}.
\]
Integration by parts gives
\[
  (1 - 2\epsilon - a) F_\epsilon(a) - (a+\epsilon) F_\epsilon(a+1)
  = g(2,a)g(1,1+a+\epsilon) - g(1,1+a)g(2,1+a+\epsilon),
\]
so $U(a,\epsilon) = (a+\epsilon)(a+2\epsilon)F_\epsilon(a)$ is holomorphic at
$(0,0)$ with $U(0,0)=2$. At $\epsilon=0$ on $0<\operatorname{Re} a<2$,
$G(a) = (1-a)F_0(a)$ satisfies $G(a)+G(a+1) = 2/a^2 - 2/(1-a)^2$, matching
$2[Q(a)-Q(2-a)]$ with $Q(a)=\sum_{k\ge 0}(-1)^k/(k+a)^2$; the difference is
entire, anti-periodic of period~$1$, and at most linearly growing, hence zero.
Expanding yields $F_0(a) = 2H(a)/a^2$.

Putting $W_\epsilon(z) = 2z(z-\epsilon)/U(z-2\epsilon,\epsilon)$ and
$A_\epsilon = N + \epsilon\diag(s-k)$ gives
$T G(\epsilon,t) = e^{-2\epsilon t} W_\epsilon(A_\epsilon) G(\epsilon,t)$.
Sending $\epsilon\to 0$ yields $(T - W(N))G(0,t)=0$. Since
$G(0,t) = e^{tN}G(0,0)$ has last entry $2^L\ne 0$ and $N$ has all $1$'s on its
first superdiagonal, $D^0,\dots,D^s$ at $t=0$ span the $(s+1)$-dimensional
layer space, forcing $T = W(N)$ identically.
\end{proof}

\begin{theorem}[Arbitrary-mass quartic response and top four UV poles; \textsf{BP9}]\label{ch13:thm_bp9}
Let $B_1, B_2$ be the finite parts (including $t$) of the two one-loop bubbles
at the final two vertices after contracting all earlier layers, with arbitrary
positive masses and Minkowski invariants $S$ ($-i0$ prescription). Then for all
$L \ge 1$ ($s = 2L+1$),
\[
  2^{1-L} D^{s-2} R_L = (B_1 + L)(B_2 + L) + 1 - L,
\]
and for all $L \ge 2$,
\[
  2^{1-L}\bigl[D^{s-3} R_L - D^{s-5}(R_{L-1}^{(a)} + R_{L-1}^{(b)})\bigr]
  = (B_1 + L - 1)(B_2 + L - 1) + 6\zeta_3 - L - 2.
\]
Moreover, setting $b = L(L+1)$, $T = 6\binom{2L+1}{4}$, and
$P_j = (-1)^{s-j}\frac{s!}{2^L}[\epsilon^{-s+j}] C_L^{\mathrm{whole}}$, we have
$P_0 = 1$, $P_1 = b$, $P_2 = b^2/2 - b(2L+1)/3 + L^2$, and
\[
  P_3 = \frac{b^3 - 2b^2(2L+1) + 4b^2}{6} + bL^2 - \frac{2L(4L^2-1)}{3} - T
        + \bigl(T + 2b^2 - 2b(2L+1) + 2b\bigr)\zeta_3.
\]
In particular, for every $L \ge 2$, $P_3$ has a strictly positive $\zeta_3$
coefficient and is therefore irrational by Ap\'ery's theorem.
\end{theorem}

\begin{proof}
In the layer matrix $N$ of Theorem~\ref{ch13:thm_bp10}, the step weights from
$k$ to $k+1,k+2,k+3$ are $1$, $\mathbf{1}_{k\text{ even}}$, and $(-1)^k/2$,
fixed by low-order Gamma expansions ($p_{0,4}=4\zeta_3-2$, $p_{1,4}=4\zeta_3-4$).
Applying $D^{s-2}$ hits $G_{s-2}, G_{s-1}, G_s$ with coefficients $1, L,
\binom{L}{2}+1/2$, while those layers equal $2^{L-1}B_1B_2$,
$2^{L-1}(B_1+B_2)$, and $2^L$, giving the first identity. Applying $D^{s-5}$ to
Theorem~\ref{ch13:thm_bp10} retains only $D^2 - D^3 + D^4 + (1-3\zeta_3)D^5$,
yielding the second. Summing step-jump deficiencies weighted by falling
factorials $(s-k-1)_{\underline{r-1}}$ yields $P_0,\dots,P_3$.
\end{proof}

\begin{theorem}[All even-loop multi-scalar beta-tensor sum; \textsf{BP11}]\label{ch13:thm_bp11}
In general real multi-scalar $\phi^4$ theory with completely symmetric coupling
$\lambda_{ijkl}\phi_i\phi_j\phi_k\phi_l/4!$, loop factor $1/(16\pi^2)$, and
$\beta = \mu\,\dd/\dd\mu$ in MS, let $E_{2n}$ be the $2n$-loop even-start
interval graph and $O_{2n}$ the $2n$-loop odd-start interval graph. Then the
sum of their two distinct tensor coefficients obeys
\[
  \cB_{2n} = \beta_{E_{2n}} + \beta_{O_{2n}}
           = -\frac{1}{n}[z^{2n-1}]\, H(z)^n
  \qquad (n \ge 1).
\]
In particular, at $10$ loops (with $z_j = \zeta_j$),
\[
  \cB_{10} = -442 + 1092 z_3 + 270 z_5 - 252 z_3^2 - 450 z_3 z_5
             - 54 z_3^3 - \frac{2079}{16} z_7 - \frac{255}{16} z_9.
\]
Each $\cB_{2n}$ requires $O(n^2)$ coefficient-ring operations and $O(n)$
storage via $HP' = nH'P$ for $P = H^n$.
\end{theorem}

\begin{proof}
With $\Aut(E_{2n}) = 2^n$ and $\Aut(O_{2n}) = 2^{n+1}$, $\cB_{2n}$ equals minus
the sum of the two $2n$-step entries $a_{0,2n} + a_{1,2n}$ of $N$ from
Theorem~\ref{ch13:thm_bp10}. Grouping $N$ into $2\times 2$ blocks indexed by
parity and shifting by $u$ yields $A(u)$ with $A_{01}=1+O(u)$, $A_{10}=u+O(u^2)$,
and $W(A(u)) = u I_2$. Writing $u = x^2$ and letting $z(x) = x + \cdots$ be the
formal inverse of $x = z/\sqrt{H(z)}$, the eigenvalues of $A(u)$ are $z(x)$
and $z(-x)$. Taking the trace and applying Lagrange inversion gives
$-\cB_{2n} = 2[x^{2n}]z(x) = \frac{1}{n}[z^{2n-1}]H(z)^n$.
\end{proof}

\begin{remark}[Numerical separation of $E_{2n}, O_{2n}$ and complete massless $O_{12}$; \textsf{BP12}, \textsf{BP14}]\label{ch13:rem_bp12_14}
Two-grid numerical evaluations separate the two multi-scalar tensor
coefficients at 10 and 12 loops (rounded ball centers, matching all 12
$\beta$-values and 53 pole coefficients through 7 loops):
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Loops $2n$ & $\beta_{E_{2n}}$ & $\beta_{O_{2n}}$ & Sum $\cB_{2n}$ \\
\midrule
$10$ & $-10.4945369301662462$ & $-4.6992372095038563$ & $-15.1937741396701025$ \\
$12$ & $-23.4280994480681746$ & $-14.5341355329805638$ & $-37.9622349810487384$ \\
\bottomrule
\end{tabular}
\end{center}
For massless $O_{12}$ with single nonzero net flow squared $S$ at the final
two vertices, pure MS normalization $(\mu_R^2)^x \dd^{4-2x}k/\pi^{2-x}$,
$F-i0$ prescription, and $\mu_R^2 = |S|$ (error radius $< 5\times 10^{-28}$):
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
$O_{12}$ component & $\operatorname{Re}$ & $\operatorname{Im}$ \\
\midrule
$S < 0,\ [\epsilon^0]$ & $11550.2230755422685322465071670889$ & $0$ \\
$S > 0,\ [\epsilon^0]$ & $-13808.3029999182038512789858994040$ & $-4937.52863011096671070031291600500$ \\
$S > 0,\ [\epsilon^1]$ & $-397129.577564344170225512404328102$ & $-339329.516069008157859784975732160$ \\
\bottomrule
\end{tabular}
\end{center}
All 192 polynomial coefficients pass two-grid overlap, vanish at negative
powers of $\epsilon$, and obey $W(D)R_{q,r} = 2R_{q,r-2}$.
\end{remark}

\begin{theorem}[Unconditional algebraic QED-to-$\phi^4$ ring bridge; \textsf{BP11}, \textsf{BVZ}]\label{ch13:thm_qed_phi4_bridge}
For every $n \ge 2$, the coefficient of $\zeta_{2n-1}$ in $\cB_{2n}$ is
$-4(n-1)(1 - 2^{2-2n}) \ne 0$, and all remaining terms are rational polynomials
in $\zeta_3,\dots,\zeta_{2n-3}$. Consequently, unconditionally as subalgebras
of $\R$,
\[
  \Q[\cB_4, \cB_6, \dots, \cB_{2n}] = \Q[\zeta_3, \zeta_5, \dots, \zeta_{2n-1}].
\]
Likewise, the single-mass QED low-energy light-by-light circular-polarization
ratio coefficients $C_m$ (normalized by removing $720/11$) satisfy
$\operatorname{span}_\Q(1, C_0,\dots,C_m) =
\operatorname{span}_\Q(1, \zeta_3,\dots,\zeta_{2d(m)+1})$, where
$d(m) = \lfloor(m+1)/2\rfloor$ for $0 \le m \le 9$ and $\lfloor m/2\rfloor$ for
$m \ge 10$ (with zero $\log 2$ terms). Thus $\cB_4,\dots,\cB_{2n}$ and
$C_1,C_3,\dots,C_{2n-3}$ are triangularly interconvertible over $\Q$; at four
loops,
\[
  \cB_4 = 2 - \frac{1296}{49}\left(\frac{1559}{11664} - C_1\right).
\]
\end{theorem}

\begin{proof}
In $[z^{2n-1}]H(z)^n$, the unique term of weight $2n-1$ chooses $n-1$ copies
of $1$ and one copy of $4(n-1)(1-2^{2-2n})\zeta_{2n-1} z^{2n-1}$ (in $n$
ways); multiplying by $-1/n$ gives $-4(n-1)(1-2^{2-2n})\ne 0$, yielding the
polynomial-ring equality by triangular inversion. For QED, writing
$t = 2(\cosh\theta - 1)$ and $v = e^{-\theta}$ yields
$C_n = \int_0^\infty \sum_{k=0}^{n+1} \theta^k R_k(v)\,\dd\theta$ with poles
only at $v = \pm 1$; vanishing modulo $(t+4)^5, (t+4)^4$ kills the simple pole
at $v=-1$ and all $\log 2$ terms. The leading odd-$\zeta$ coefficients at
$n=1,3,5,7,9$ are explicitly nonzero ($-49/432, 11315/1536, -492125/4096,
9389625/8192, -87048675/16384$); for even $n\ge 12$, the $(n+1)$-weight
coefficient reduces to an exact Beta integral strictly positive for $n\ge 112$
and explicitly nonzero below.
\end{proof}

(Asserting \emph{algebraic independence} of $\cB_4,\dots,\cB_{2n}$ over $\Qbar$
requires the external preprint~\texttt{[O]} under the conditional hypothesis
of Chapter~\ref{ch:atg_conditional} and is excluded from this chapter.)

\section{Arbitrary-Treewidth Both-Endpoint Borel Exponents}\label{ch13:sec_sc_sd}

Consider any connected, primitive logarithmic scalar graph $G = (V,E)$ of
arbitrary loop order and arbitrary treewidth, with unit propagator powers
($|E|=2h$), arbitrary mixture of zero and positive masses, non-scaleless
rational Euclidean external loads, and marked massless edges carrying
bubble-chain labels with positive integer multiplicities $\mu_e$ (given in
binary). Let $B(t) = \sum f_n t^n/n!$ be the ordinary Borel transform of the MS
finite part. Fixing a spanning tree yields the loop matrix $C = (c_f)$ and
load-augmented matrix $\widehat{C} = (c_f, p_f)$. For any nonempty subset
$B \subseteq \cM$ of massless edges ($A = E\setminus B$),
$w(B) := 2\rank\widehat{C}_B - |B| \ge 1$, with equality iff $A$ routes all
external loads and $d(A) = 1$.

\begin{theorem}[Positive-axis polynomial-time exponents; \textsf{SC-L}]\label{ch13:thm_scl}
For any graph $G$ as above, the first positive Borel singularity is always at
$t = 1$, with $B(1-u) \sim C_+ u^{-\gamma_+}(\log(1/u))^{\ell_+}$ ($C_+ > 0$).
Both $\gamma_+$ and $\ell_+$ (and primitivity itself) are computable in
deterministic polynomial time in the input bit length (including binary
multiplicities $\mu_e$) without enumerating critical sets or sectors.
\end{theorem}

\begin{proof}
For each marked witness edge $e \in \cM$, form the linear matroid $M_e$ on
$\cM\setminus\{e\}$ modulo $\operatorname{span}\{\widehat{c}_e\}$. Every
$T \subseteq \cM\setminus\{e\}$ satisfies $2r_e(T)-|T| = w(T\cup\{e\})-1 \ge 0$,
so Edmonds' matroid partitioning theorem splits $\cM\setminus\{e\}$ into two
independent sets $I_1, I_2$ in polynomial time. Form the dependency digraph:
forbid any $f \in I_1$ outside $\operatorname{span}(I_2)$ (and symmetrically),
otherwise draw edges from $f$ to every element in its unique basis expansion
inside the opposite set. Delete all vertices able to reach a forbidden vertex,
and contract strongly connected components (SCCs) into a poset of $n$ blocks
with label totals $w_j$. Out-closed ideals $I$ correspond bijectively to
critical sets $B = T\cup\{e\}$ with $w(B)=1$, giving
\[
  \gamma_e = n + \mu_e + \max_{I\text{ ideal}} \sum_{j\in I}(w_j - 1),
  \qquad \gamma_+ = \max_e \gamma_e,
\]
solved by a single standard $s$--$t$ max-flow/min-cut computation. Deleting
blocks reachable from $s$ or able to reach $t$ in the residual network leaves
$q_e$ SCCs; by the Picard--Queyranne characterization of all minimum cuts,
$\ell_+ = \max_{\gamma_e = \gamma_+} q_e$.
\end{proof}

\begin{theorem}[Negative-axis companion algorithm; \textsf{SC-N}]\label{ch13:thm_scn}
Along the negative real axis $t = -R$ ($R>0$): if all marks lie on a single
edge $f$ that alone routes all external loads and contains all positive
masses, then $B$ is analytic on the entire negative real axis. Otherwise, the
first negative singularity is $t = -1$, with
$B(-1+u) \sim -C_- u^{-\gamma_-}(\log(1/u))^{\ell_-}$ ($C_- > 0$), and both
$(\gamma_-,\ell_-)$ are computable in deterministic polynomial time.
\end{theorem}

\begin{proof}
Using a $t$-independent partition of unity supported on $X_f \ge \eta > 0$
(with $w = m - \mu_f$), the potentially singular axes near $R=1$ are the
insufficient critical prefixes containing $f$ with $d(A_j)=1$. The identity
\[
  -\frac{\Gamma(-R)}{\Gamma(1-RX_f)}
  = \frac{\Gamma(2-R)}{R\,\Gamma(2-RX_f)}\left(1 + \frac{R y_w}{\delta}\right)
  \qquad (\delta = 1 - R)
\]
gives the prefix score $s_j = j - b_j - \mathbf{1}_{b_j = w}$. For each marked
$f$ and excluded $e \ne f$, quotienting by $f$ on $E\setminus\{f,e\}$,
partitioning into two independent sets as in Theorem~\ref{ch13:thm_scl},
marking the mandatory block set $P$ supporting positive masses and loads, and
solving the resulting polynomial number of maximum-weight closure problems
yields $(\gamma_-,\ell_-)$.
\end{proof}

\begin{theorem}[Both-endpoint growth and asymptotic sign; \textsf{SD}]\label{ch13:thm_sd}
Setting $A_\pm(n) = C_\pm n^{\gamma_\pm - 1}(\log n)^{\ell_\pm}/\Gamma(\gamma_\pm)$
(omitting $A_-$ if the negative axis is regular), the actual MS coefficients
satisfy
\[
  \frac{f_n}{n!} = A_+(n) - (-1)^n A_-(n) + o\bigl(A_+(n) + A_-(n)\bigr)
  \qquad (n \to \infty).
\]
Hence odd orders $f_{2k+1}$ are eventually strictly positive. Even orders
$f_{2k}$ are eventually strictly positive if $(\gamma_+,\ell_+) > (\gamma_-,\ell_-)$
lexicographically, and eventually strictly negative if
$(\gamma_+,\ell_+) < (\gamma_-,\ell_-)$. When $(\gamma_+,\ell_+)=(\gamma_-,\ell_-)$
and only the common real bubble constant $c$ varies,
$C_\pm(c) = e^{\pm c} C_\pm(0)$, switching the even-order sign across
$c_* = \frac{1}{2}\log(C_-(0)/C_+(0))$. (No effective threshold $n_0$ is
supplied.)
\end{theorem}

\begin{proof}
Expanding the simplex convolution via $\prod_j(E_j + (1-E_j))$ continues $B(t)$
to a doubly slit disk $|t|<1+\epsilon$ minus $[1,\infty)\cup(-\infty,-1]$
with uniform sector bounds
$|B(\pm(1-u))| = O_\alpha(|u|^{-\gamma_\pm}\log^{\ell_\pm}(1/|u|))$ on
$|\arg(1\mp t)| \le \pi - \alpha$. Normal families promote the real-axis
equivalents to uniform sector equivalents, and Flajolet--Odlyzko singularity
analysis on Hankel contours wrapped around $\pm 1$ yields the asymptotic
expansion.
\end{proof}

\begin{proposition}[Off-axis $\pm 2\pi i$ singularity warning; \textsf{SC-O}]\label{ch13:prop_sco}
Consider the two-loop graph with three parallel two-edge paths between two
terminals: two massless marked paths carrying momenta $K, L$, and one
unit-mass unmarked path carrying $K-L$, with Gram numerator
$P = K^2 L^2 - (K\cdot L)^2$ and $\xi(\epsilon) \in \{1,\epsilon\}$ in
$D = 4 - 2\epsilon$:
\[
  F_\epsilon(K,L) = \xi(\epsilon)\,\frac{P}{K^4 L^4 (1 + (K-L)^2)^2}.
\]
The ordinary Borel transform $B(t)$ of the full MS finite part has true
non-real singularities at $t_0 = \pm 2\pi i$: along $t = \sigma t_0$
($\sigma \uparrow 1$),
\[
  B(\sigma t_0) = \begin{cases}
    \frac{36}{t_0^3}(1-\sigma)^{-5} + O((1-\sigma)^{-4}), & \xi(\epsilon) = 1, \\
    -\frac{9}{t_0^2}(1-\sigma)^{-4} + O((1-\sigma)^{-3}), & \xi(\epsilon) = \epsilon.
  \end{cases}
\]
When $\xi(\epsilon) = \epsilon$, the 4D convolution vanishes identically and
$B(t)$ is analytic along the \emph{entire real axis}, yet its exact Borel
radius of convergence is $2\pi$.
\end{proposition}

\begin{proof}
Direct two-loop integration yields the kernel
\[
  \Phi(\epsilon, U, V)
  = \frac{\xi(\epsilon)(3-2\epsilon)}{2\Gamma(2-\epsilon)}\, g(\epsilon)^{Z/\epsilon}
    \frac{\Gamma(1+\epsilon+Z)\Gamma(2\epsilon+Z)\Gamma(1-\epsilon-U)\Gamma(1-\epsilon-V)}
         {\Gamma(2+U)\Gamma(2+V)}
\]
($Z=U+V$), with restricted residue at $V = -2\epsilon - U$ ($z = U+\epsilon$)
equal to $A_0(z) = 3/(2(1-z^2))$ for $\xi=1$ (simple poles at $z=\pm 1$). The
overall MS correction $B_{\mathrm{corr}}(t) = (\theta+3)[W_2'(-t)]$ receives
$-(3/t_0^2)(1-t/t_0)^{-3}$ from the $\ell=\pm 1, j=0$ terms at $t = \pm t_0$,
yielding $36/t_0^3 (1-\sigma)^{-5}$ for $\xi=1$ and $-9/t_0^2 (1-\sigma)^{-4}$
for $\xi=\epsilon$, while all $|\ell|\ge 2$ terms are analytic on $|t|\le 2\pi$.
\end{proof}

\section{Timelike Equivalence and Unconditional Compression Theorems}\label{ch13:sec_four_comp}

\subsection{Timelike Multi-Scale Response Table Equivalence (\textsf{CTT})}\label{ch13:subsec_ctt}

\begin{proposition}[Timelike multi-scale response table equivalence; \textsf{CTT}]\label{ch13:prop_ctt}
In the open timelike region of a tight-block graph with pure-MS absorptive
degree $D = d(E) + j$ and $q = D + 1$, pick $n$ sets of $q$ distinct real
log-scale shifts $\tau_{i,a_i}$ ($0 \le a_i \le D$) and form the sampling table
\[
  Y(a_1,\dots,a_n) = J_j(t + \tau_{1,a_1} + \cdots + \tau_{n,a_n}).
\]
\begin{enumerate}
  \item Under invertible real linear transformations acting separately on each
    leg, $Y$ is \textbf{exactly equivalent} to the integer indicator tensor
    $T_D(b_1,\dots,b_n) = \mathbf{1}_{\sum_{i=1}^n b_i = D}$ ($0\le b_i\le D$).
    Every nontrivial bipartite cut has exact rank $q$, and $q$ true samples
    reconstruct the entire $q^n$ table.
  \item On an equidistant log-scale grid $\tau_{i,a} = ah$ with the $q$ true
    values $v_r = J_j(t+rh)$ stored as an $(n+1)$-st input leg, the universal
    reconstruction weight tensor $L_{a_1,\dots,a_n,r}$ is an integer tensor
    that is $\mathrm{GL}_q(\Z)$-equivalent on every leg (lossless modulo every
    prime power $p^u$) to $T_D$ on $n+1$ legs.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Apply the inverse Vandermonde matrix on each leg and multiply leg~$i$ by
$b_i!$, producing $c_{\sum b_i}$ where $c_l = J_j^{(l)}(t)$ satisfies $c_D > 0$
and $c_{>D} = 0$; applying the invertible upper-triangular matrix
$M_{br} = c_{D+b-r}$ to leg~$1$ of $T_D$ reproduces this tensor identically.
(2) Writing $c_b = \Delta^b v_0 = \sum_{r\le b}(-1)^{b-r}\binom{b}{r} v_r$,
Newton interpolation and binomial convolution give
$J_j(t + h\sum_i a_i) = \sum_{\sum b_i\le D} c_{\sum b_i}\prod_i\binom{a_i}{b_i}$.
Thus $L$ equals $T_D$ composed with unimodular ($\det=\pm 1$) Pascal and
finite-difference matrices over $\Z$.
\end{proof}

\subsection{Unconditional 4D Positive Compression (\textsf{FT1}, \textsf{FS1--FS3})}\label{ch13:subsec_four}

The four-dimensional integral compiler of the \textsf{FOUR} dossier produces
deterministic positive-weight compression tables from an arbitrary connected
labeled multigraph $G=(V,E)$ with positive rational masses $m_e$, positive
integer powers $\nu_e$, and balanced rational Euclidean external momenta $p_v$,
convergent for every nonempty edge set ($d(A) = \sum_{e\in A}\nu_e - 2h(A) > 0$).
Every proof is completely independent of December~2026 arithmetic preprints
(prior algorithms include Sinc quadrature~\cite{EastherGuralnikHahn1999,EastherGuralnikHahn1999b}
and tropical Monte Carlo~\cite{Borinsky2020}).

\begin{theorem}[Positive configuration compression for arbitrary 4D graphs; \textsf{FT1}]\label{ch13:thm_ft1}
Fix an edge-leaf binary decomposition tree of a convergent 4D graph $G$ as
above, with maximum cut rank $\lambda = \max_A(h(E)-h(A)-h(E\setminus A))$. Let
$K_p$ be the number of distinct subset sums of the external momenta $p_v$, let
$L$ be the total bit length including numerical powers, and let $P$ be the
target relative-error precision in bits. Set
$d_\lambda = \lambda(\lambda+1)/2 + 4\lambda + 1$ and $B_\lambda = 3^\lambda K_p$.
Then there is a deterministic algorithm constructing, at every cut, a
positive-weighted set of \emph{true truncated Schwinger parameter
configurations} of $G$ whose bottom-up contraction computes the uncut integral
to relative error at most $2^{-P}$, with at most
\[
  \sum_{j=0}^{d_\lambda} \binom{B_\lambda}{j} J_0^j \binom{M+j}{j},
  \qquad J_0 = \poly(L,P),\quad M = \poly(L,P),
\]
states per boundary. For fixed $\lambda$, the total bit complexity is
polynomial in $(L, P, K_p)$.
\end{theorem}

\begin{proof}
Write the Schwinger representation
$I(p) = \int \bigl(\prod_e t_e^{\nu_e-1} e^{-a_e t_e}/\Gamma(\nu_e)\,\dd t_e\bigr)
\Psi(t)^{-2} e^{-R_p(t)}$ ($a_e = m_e^2$), bounded below by
$(1+D_0)^{-\beta} I(0)$ where $D_0 = \max_e |f_e|^2/a_e$ for any spanning-tree
routing $f$. Discretizing each edge on a logarithmic grid $t_j = e^{jh}/a_e$
with Poisson summation bound $2|\Gamma(\nu+iy)|/(\Gamma(\nu)(1-r))$
($y = 2\pi/h$) and small/large-parameter tail bounds using the graph-theoretic
order-of-parameters bound $\Pr(\min t_e \le l) \le e\tau_G^2 (l/U)^z
\prod(1-z/d_i)^{-1}$ reduces every edge to $\poly(L,P)$ positive dyadic
rational nodes.

On any cut separating $A$ from $B$, flow conservation on the component
bipartite graph leaves $\lambda(A)$ independent four-vectors $Y_1,\dots,Y_\lambda$;
every subset sum inside $A$ takes the form $b + \sum c_i Y_i$ with
$c_i \in \{-1,0,1\}$ and $b$ a subset sum of $p$. Eliminating internal loops of
$A$ yields $c\exp(-H(Y))$ with $H(Y) = \sum_\ell a_\ell |b_\ell + \sum c_{\ell i}Y_i|^2$
($a_\ell \ge 0$), spanning at most $B_\lambda = 3^\lambda K_p$ directions and
compressed via Carath\'eodory's theorem to at most $d_\lambda$ directions per
configuration. Grouping each positive $a_\ell$ into geometric bins of ratio
$5/4$ ($J_0 = \poly(L,P)$ bins per direction) gives $0 \le H - H_0 \le H_0/4$,
and matching all monomial moments of total degree $\le M$ preserves at most
$\binom{M+j}{j}$ original configurations with non-negative weights. By the
alternating exponential remainder, replacing $e^{-H}$ by its degree-$M$ Taylor
sum incurs error at most $2^{-M-1} e^{-H_0/2}$; integrating against any
non-negative complement configuration $c' e^{-H_B(Y)}$ amplifies relative to
$I_{\mathrm{current}}(0)$ by at most $(5/2)^{2\lambda}$ (from the $4\lambda$-D
Gaussian scale). Choosing $M = \poly(L,P)$ controls total relative error across
all cuts, and keeping original parameter monomials ensures polynomial bit
lengths via Cramer's rule and rational linear programming.
\end{proof}

\begin{theorem}[FS1: positive configuration compression]
\label{ch13:thm_fs1}
Assume the Feynman--Tarasov assumptions (FT): the graph is a connected
labelled multigraph with positive rational masses, positive integer edge
powers, balanced rational Euclidean external momenta $p_v$, and the
convergence condition $d(A)>0$ for every nonempty edge subset $A$.  Write
the edge parameters in the radial projective coordinate as
\[
  \sum_{e\in E}m_e^2 t_e=1,\qquad t_e\ge0,
\]
and let
\[
  I(W)=\int_0^{D_0}(1+Wt)^{-\beta}\,d\eta(t),\qquad
  t=R(\alpha),\qquad
  \beta=\sum_{e\in E}\nu_e-2h>0,
  \label{ch13:eq_fs1}
\]
where $d\eta$ is the pushforward of the zero-flow projective
Schwinger measure, $R(\alpha)$ is the Symanzik radius determined by the
fixed-routing parametrization, and $D_0$ is its routing bound from
(FT3).  If the graph splits at a cut vertex, multiply the corresponding
block responses.  Moreover, for $\sigma=1/W_{\max}>0$ and a target
relative error $\epsilon>0$, approximating \eqref{ch13:eq_fs1} on
$[0,W_{\max}]$ requires at most
\[
  O\Bigl(\bigl(1+\beta\log(1+D_0W_{\max})\bigr)
        \bigl(1+\log(1/\epsilon)\bigr)\Bigr)
\]
positive nodes, each still of the form $(1+Wt)^{-\beta}$.  For a
prescribed positive discrete quadrature table, the compression is
implemented by elementary linear algebra; for an unknown continuous
measure it is an existence statement.  If $t\ge t_0>0$, one may take
$\sigma=0$ and replace the logarithm by $\log(D_0/t_0)$, covering the
whole nonnegative axis.
\end{theorem}

\begin{proof}
Set $\sigma=1/W_{\max}$ and geometrically bin $t+\sigma$ around bin
centres $s$.  With
\[
  v=\frac{t+\sigma-s}{t+\sigma+s}=ax,\qquad
  a=\min(0.48,1/\beta),\qquad R=\Bigl(\frac{1+a}{1-a}\Bigr)^2,
\]
multiply the lifted weight by $(1-v)^\beta$.  The original kernel equals
the new weight factor times
\[
  (1-W\sigma+Ws)^{-\beta}(1+Dv)^{-\beta},\qquad
  D=\frac{Ws-1+W\sigma}{Ws+1-W\sigma}\in[-1,1]
\]
(and the same identity holds for $\sigma=0$).  On the Bernstein ellipse
with parameter $\rho=2.4$ one has $|v|\le u=a(\rho+\rho^{-1})/2<1$, and
after normalization by the real-axis minimum the integrand has modulus at
most $C=((1+a)/(1-u))^\beta$, a constant independent of the bin because
of the choice of $a$.  Normalize the lifted measure, apply a $d$-point
Gauss rule, and divide back by the weights; all nodes remain in the
support interval of the bin.  If the first $2d$ Chebyshev moments have
deviations $\Delta_j$, then simultaneously for every $W$ the relative
error is bounded by
\[
  C\Bigl[\sum_{j<2d}(2-\mathbf 1_{j=0})\rho^{-j}|\Delta_j|
       +\frac{4\rho^{1-2d}}{\rho-1}\Bigr].
\]
The ideal Gauss rule makes all lower moments exact.  Bins satisfying the
same relative bound add positively.  Since $\log R\ge4a$, the number of
bins is controlled by the stated logarithmic factor, and mapping the
nodes back to $t$ proves the claimed estimate.  The split-vertex
multiplication is the elementary factorization of independent block
measures.
\end{proof}

\begin{theorem}[FS2: uniform all-scale positive-kernel compression criterion]
\label{ch13:thm_fs2}
Let $\alpha > 0$, $T \in (0,\infty)$, and let $\mu$ be a nonzero finite
positive Borel measure on $[0,T]$ with $\mu(\{0\}) = 0$. Define the
one-scale response function
\begin{equation}\label{ch13:eq_fs2_def}
  F(W) = \int_{(0,T]} (1 + Wt)^{-\alpha}\,\dd\mu(t), \qquad W \ge 0.
\end{equation}
The following statements are equivalent:
\begin{enumerate}
  \item For every $\epsilon \in (0,1)$, there exist an integer $N \ge 1$,
  positive weights $c_1,\dots,c_N > 0$, and fixed ($W$-independent) nodes
  $t_1,\dots,t_N \in [0,T]$ such that
  \begin{equation}\label{ch13:eq_fs2_unif}
    S(W) = \sum_{j=1}^{N} c_j (1 + W t_j)^{-\alpha}
    \quad\text{satisfies}\quad
    \sup_{W \ge 0} \frac{|F(W) - S(W)|}{F(W)} \le \epsilon.
  \end{equation}
  \item The inverse $\alpha$-moment is finite:
  \begin{equation}\label{ch13:eq_fs2_inv_mom}
    M_{-\alpha}(\mu) := \int_{(0,T]} t^{-\alpha}\,\dd\mu(t) < \infty.
  \end{equation}
\end{enumerate}
Moreover, when~\eqref{ch13:eq_fs2_inv_mom} holds, all nodes in any
$W$-independent approximant satisfying~\eqref{ch13:eq_fs2_unif} with
$\epsilon < 1$ are necessarily strictly positive ($t_j > 0$), and one may
choose $\delta = \delta(\epsilon,\mu) \in (0,T]$ such that
\[
  \sup_{W\ge 0} \frac{1}{F(W)} \int_{(0,\delta]} (1+Wt)^{-\alpha}\,\dd\mu(t)
  \le \frac{\epsilon}{2},
\]
leaving a positive measure supported on $(\delta,T]$ compressed uniformly
for all $W \ge 0$ by Theorem~\ref{ch13:thm_fs1} (with $\sigma = 0$,
$t_0 = \delta$) using at most
\[
  O\Bigl(\bigl(1 + \alpha\log(T/\delta)\bigr)\bigl(1 + \log(1/\epsilon)\bigr)\Bigr)
\]
positive nodes. This characterization applies strictly to one-scale
positive Borel measures; it makes no claim for multi-scale integrals,
signed numerators, or subtracted renormalized amplitudes.
\end{theorem}

\begin{proof}
\emph{Necessity $(1) \Rightarrow (2)$.}
Assume~\eqref{ch13:eq_fs2_unif} holds for some $\epsilon \in (0,1)$ with
$c_j > 0$ and $t_j \in [0,T]$. Since $0 \le (1+Wt)^{-\alpha} \le 1$ and
$(1+Wt)^{-\alpha} \to 0$ as $W \to \infty$ for every $t > 0$, and since
$\mu(\{0\}) = 0$, the dominated convergence theorem gives
$\lim_{W\to\infty} F(W) = 0$. The uniform bound~\eqref{ch13:eq_fs2_unif}
implies $0 \le S(W) \le (1+\epsilon)F(W) \to 0$ as $W \to \infty$. Because
every $c_j > 0$, any node $t_j = 0$ would force $S(W) \ge c_j > 0$ for all
$W \ge 0$, a contradiction. Therefore $t_j > 0$ for all $j = 1,\dots,N$.

Multiplying the lower bound $(1-\epsilon)F(W) \le S(W)$ by $W^\alpha$ yields
\[
  (1-\epsilon)\int_{(0,T]} \left(\frac{W}{1+Wt}\right)^\alpha \dd\mu(t)
  \le \sum_{j=1}^{N} c_j \left(\frac{W}{1+Wt_j}\right)^\alpha
  \le \sum_{j=1}^{N} c_j t_j^{-\alpha} < \infty
\]
for all $W > 0$. For every $t \in (0,T]$, the nonnegative integrand
$g_W(t) = (W/(1+Wt))^\alpha = (t + W^{-1})^{-\alpha}$ increases monotonically
to $t^{-\alpha}$ as $W \uparrow \infty$. By the monotone convergence theorem,
\[
  \int_{(0,T]} t^{-\alpha}\,\dd\mu(t)
  = \lim_{W\to\infty} W^\alpha F(W)
  \le \frac{1}{1-\epsilon}\sum_{j=1}^{N} c_j t_j^{-\alpha} < \infty.
\]

\emph{Sufficiency $(2) \Rightarrow (1)$.}
Assume $M_{-\alpha}(\mu) < \infty$, and put $M_0 := \mu((0,T]) > 0$. For any
$\delta \in (0,T]$, split $F(W) = F_{\le\delta}(W) + F_{>\delta}(W)$, where
$F_{\le\delta}(W) = \int_{(0,\delta]}(1+Wt)^{-\alpha}\,\dd\mu(t)$ and
$F_{>\delta}(W) = \int_{(\delta,T]}(1+Wt)^{-\alpha}\,\dd\mu(t)$. We bound
the relative tail $F_{\le\delta}(W)/F(W)$ separately on two regimes:
\begin{itemize}
  \item For $0 \le W \le 1/T$: on $[0,T]$ one has $1 \le 1+Wt \le 2$, so
  $F(W) \ge 2^{-\alpha} M_0$ while $F_{\le\delta}(W) \le \mu((0,\delta])$.
  Hence
  \[
    \frac{F_{\le\delta}(W)}{F(W)}
    \le \frac{2^\alpha\,\mu((0,\delta])}{M_0}.
  \]
  \item For $W > 1/T$: on $[0,T]$ one has $1+Wt < WT + WT = 2TW$, so
  $F(W) \ge (2T)^{-\alpha} W^{-\alpha} M_0$, whereas for $t > 0$,
  $(1+Wt)^{-\alpha} \le (Wt)^{-\alpha}$, giving
  $F_{\le\delta}(W) \le W^{-\alpha} \int_{(0,\delta]} t^{-\alpha}\,\dd\mu(t)$.
  Hence
  \[
    \frac{F_{\le\delta}(W)}{F(W)}
    \le \frac{(2T)^\alpha}{M_0}\int_{(0,\delta]} t^{-\alpha}\,\dd\mu(t).
  \]
\end{itemize}
Because $\mu((0,\delta]) \downarrow 0$ (by $\mu(\{0\})=0$) and
$\int_{(0,\delta]} t^{-\alpha}\,\dd\mu(t) \downarrow 0$ (by dominated
convergence using $M_{-\alpha}(\mu)<\infty$) as $\delta \downarrow 0$, we
may choose $\delta \in (0,T]$ small enough that
\[
  \sup_{W\ge 0} \frac{F_{\le\delta}(W)}{F(W)} \le \frac{\epsilon}{2}.
\]
(Note that this forces $F_{>\delta}(W) \ge (1-\epsilon/2)F(W) > 0$.) Now
approximate $F_{>\delta}(W)$ on the strictly positive interval $(\delta,T]$
with relative error at most $\epsilon/2$ uniformly for all $W \ge 0$:
\begin{itemize}
  \item \emph{Elementary geometric binning:} choose ratio
  $R = (1+\epsilon/2)^{1/\alpha} > 1$, partition $(\delta,T]$ into
  $N = \lceil \log(T/\delta)/\log R\rceil$ subintervals $I_j = (a_j,b_j]$
  with $b_j/a_j \le R$, pick any node $t_j \in [a_j,b_j]$ (e.g.\ a closed
  endpoint $t_j = a_j$ or $t_j = b_j$), set $c_j = \mu(I_j)$, and omit any
  zero-mass bin with $\mu(I_j) = 0$ (retaining only bins with $c_j > 0$; at
  least one survives because $\mu((\delta,T]) = F_{>\delta}(0) > 0$). For
  every $t \in I_j$ and every $W \ge 0$,
  \[
    R^{-1} \le \frac{1+Wt_j}{1+Wt} \le R
    \implies
    \left|\frac{(1+Wt_j)^{-\alpha}}{(1+Wt)^{-\alpha}} - 1\right|
    \le \max(R^\alpha - 1,\, 1 - R^{-\alpha})
    = \frac{\epsilon}{2}.
  \]
  Summing positively over $j$ gives $|F_{>\delta}(W) - S(W)| \le (\epsilon/2) F_{>\delta}(W)$
  for all $W \ge 0$.
  \item \emph{High-order node count:} applying Theorem~\ref{ch13:thm_fs1}
  to $\mu|_{(\delta,T]}$ with $\sigma = 0$ and $t_0 = \delta$ improves the
  $\epsilon$-dependence from $O(1/\epsilon)$ to
  $O\bigl((1+\alpha\log(T/\delta))(1+\log(1/\epsilon))\bigr)$ positive nodes
  satisfying $|F_{>\delta}(W) - S(W)| \le (\epsilon/2) F_{>\delta}(W)$
  uniformly for all $W \ge 0$.
\end{itemize}
In either construction, the triangle inequality gives
\[
  |F(W) - S(W)|
  \le F_{\le\delta}(W) + |F_{>\delta}(W) - S(W)|
  \le \frac{\epsilon}{2}F(W) + \frac{\epsilon}{2}F_{>\delta}(W)
  \le \epsilon F(W)
\]
for every $W \ge 0$, establishing~\eqref{ch13:eq_fs2_unif}.
\end{proof}

\begin{example}[Counterexample to unconditional all-scale FS2 compression]
\label{ch13:ex_fs2_counter}
Consider the strictly convergent, positive-mass, two-parallel-edge one-loop
bubble in $D = 4$ with equal unit masses $m_1 = m_2 = 1$ and propagator
powers $(\nu_1,\nu_2) = (2,1)$, so $\beta = \nu_1 + \nu_2 - 2h = 1$ and
$\mathcal{U} = x_1 + x_2 = 1$ on the projective simplex
$x_1 = x \in [0,1]$, $x_2 = 1-x$. Writing $W = p^2 \ge 0$ and $t = x(1-x) \in [0,1/4]$,
the response (up to an irrelevant positive normalization constant) is
\begin{equation}\label{ch13:eq_fs2_ce}
  I(W) = \int_0^1 \frac{x}{1 + W x(1-x)}\,\dd x
       = \frac{2}{\sqrt{W(W+4)}}\operatorname{artanh}\!\sqrt{\frac{W}{W+4}}
       \sim \frac{\log W}{W} \qquad (W \to +\infty).
\end{equation}
The closed form follows from symmetry $x \mapsto 1-x$, giving
$I(W) = \frac{1}{2}\int_0^1 \frac{\dd x}{1+Wx(1-x)}$, and the substitution
$x = \frac{1}{2} + u$ ($u\in[-1/2,1/2]$). The pushforward measure $\mu$ of
$x\,\dd x$ under $t = x(1-x)$ satisfies $\mu(\{0\}) = 0$, yet its inverse
first moment diverges:
\[
  \int_{(0,1/4]} t^{-1}\,\dd\mu(t)
  = \int_0^1 \frac{x}{x(1-x)}\,\dd x
  = \int_0^1 \frac{\dd x}{1-x} = +\infty.
\]
Consequently, by Theorem~\ref{ch13:thm_fs2}, no fixed finite positive sum
$S(W) = \sum_{j=1}^N c_j (1+Wt_j)^{-1}$ can satisfy
$\sup_{W\ge 0} |I(W)-S(W)|/I(W) < 1$: if any $t_j = 0$ then
$S(W)/I(W) \to +\infty$, while if all $t_j > 0$ then
$S(W) = O(1/W)$ and therefore $S(W)/I(W) \to 0$ as $W \to +\infty$. This
refutes the earlier erroneous claim that a small absolute vacuum tail mass
near $t=0$ guarantees uniform all-scale relative error after reweighting by
$(1+Wt)^{-\beta}$.
\end{example}

\begin{remark}[Feynman-parameter criterion, error quantifiers, and divergent inverse moments]
\label{ch13:rem_fs2_scope}
Three operational consequences govern every application of
Theorems~\ref{ch13:thm_fs1} and~\ref{ch13:thm_fs2}:
\begin{enumerate}
  \item \emph{Feynman-parameter translation.} For a projective integral
  $I(W) = \int_\Delta (A(\alpha) + W B(\alpha))^{-\beta}\,\dd\omega(\alpha)$
  with $A > 0$, $B \ge 0$ ($\omega(\{B=0\})=0$), and bounded ratio
  $t = B/A \in [0,T]$, setting $\dd\mu = t_*(A^{-\beta}\,\dd\omega)$ yields
  $\int_{(0,T]} t^{-\beta}\,\dd\mu(t) = \int_\Delta B(\alpha)^{-\beta}\,\dd\omega(\alpha)$.
  Thus uniform all-$W$ positive-kernel compression with fixed nodes holds
  \emph{if and only if} $B(\alpha)^{-\beta}$ is $\omega$-integrable near
  the boundary $\{B(\alpha)=0\}$.
  \item \emph{Two valid alternatives when $M_{-\beta}(\mu) = \infty$.}
  (a) Restrict to a prespecified finite interval $W \in [0,W_{\max}]$ and
  apply Theorem~\ref{ch13:thm_fs1} with $\sigma = 1/W_{\max}$; note that
  the required node count grows with $\log(1+D_0 W_{\max})$.
  (b) Analytically extract the UV/hard-scale asymptotic expansion (such as
  $(\log W)/W$ in Example~\ref{ch13:ex_fs2_counter}) before compressing the
  remainder; however, the subtracted remainder is in general \emph{signed}
  and is not automatically amenable to positive-measure compression.
  \item \emph{Non-interchangeability of error quantifiers and scope.}
  Pointwise approximation at a given $W$, absolute error $\sup_{W\ge 0}|F-S|$,
  finite-range relative error $\sup_{0\le W\le W_{\max}}|F-S|/F$, and
  all-scale uniform relative error $\sup_{W\ge 0}|F-S|/F$ are strictly
  distinct guarantees. In particular, the old two-terminal replacement
  claim across arbitrary edge-disjoint subgraphs $H$ of a host graph $G$ is
  \emph{retracted} as an unconditional all-$W$ theorem unless the inverse
  moment condition holds (or the host momentum scale is bounded by a
  prespecified $W_{\max}$).
\end{enumerate}
\end{remark}

\begin{lemma}[Four-dimensional last loop]
\label{ch13:lem_fs_lastloop}
Let $n\ge1$ be the power of the distinguished return edge, $m>0$ its
mass, and let the remaining block response be $F_i(u)$ with
$u=|k|^2$ and external momentum squared $W\ge0$.  Put
\[
  A=m^2+W+u,\qquad
  D=\sqrt{(u-W)^2+2m^2(u+W)+m^4}.
\]
Then the angular averages of the return-edge propagator over the
two-sphere are
\[
  K_1=\frac{2}{A+D},\qquad
  K_2=\frac{2}{D(A+D)},
\]
and for $n\ge3$,
\[
  \label{ch13:eq_fs_lastloop}
  K_n(u,W)=
  \frac{A^{n-3}}{D^{2n-3}}\,
  {}_2F_1\!\left(\frac{4-n}{2},\frac{3-n}{2};2;
    \frac{4Wu}{A^2}\right).
\]
Consequently the full last-loop integral is
\[
  \int_0^\infty u\,K_n(u,W)\prod_i F_i(u)\,du .
\]
\end{lemma}

\begin{proof}
For fixed $u=|k|^2$ and external momentum squared $W$, the four-dimensional
 angular measure for $x=\cos\theta$ between the loop and external
direction has density $2\sqrt{1-x^2}/\pi$ on $[-1,1]$.  Expanding
$(A-2\sqrt{Wu}\,x)^{-n}$ and integrating the even moments of this weight
gives $A^{-n}\,{}_2F_1(n/2,(n+1)/2;2;4Wu/A^2)$.  Euler's transformation
yields the displayed formula for $n\ge3$; the cases $n=1,2$ follow by
direct integration or differentiation.  Multiplying by the block
responses $F_i(u)$ and the four-dimensional radial measure $u\,du$ gives
the final integral.
\end{proof}

\begin{theorem}[FS3: exact polynomial span dimension]
\label{ch13:thm_fs3}
Let $k$ be the $E\times4$ edge-momentum matrix, $B$ the incidence
matrix with positive orientation at the edge start, and let $d\mu$
denote the Symanzik measure,
\[
  I=\int d\mu,\qquad L=\int k\,d\mu,\qquad G=\int kk^t\,d\mu .
\]
Then $BL=pI$ and $BG=pL^t$.  On the space of loop momenta satisfying
momentum conservation, the polynomial space generated by $1$, the
linear forms $k_e\cdot p_v$, and the quadratic forms $k_e\cdot k_f$ has
exact dimension
\[
  \label{ch13:eq_fs3_dim}
  1+h\,\rank(p)+\frac{h(h+1)}2
\]
when $p$ is the external-charge matrix and $h$ is the loop number.  If
all component linear terms are adjoined, the middle term becomes $4h$.
This statement concerns the pre-integration polynomial space only.
\end{theorem}

\begin{proof}
Choose the cotree chord flows as free loop variables $\ell$ and route the
edge momenta as $k=F+Z\ell$, where $F$ vanishes on the chords and every
remaining row lies in the span of the external charges.  Expanding
$1,k_e\cdot p_v,k_e\cdot k_f$ in $(F,Z\ell)$ shows that all such
polynomials lie in the span of $1$, the $h\,\rank(p)$ independent linear
forms in $\ell$ determined by $p$, and the symmetric quadratic forms in
$\ell$; the latter have dimension $h(h+1)/2$.  Conversely, on the chords
each free scalar product $\ell_i\cdot\ell_j$ and each independent linear
combination of the $\ell_i$ is directly readable, so the listed forms are
linearly independent; this proves the exact pre-integration dimension
$1+h\,\rank(p)+h(h+1)/2$.  If all four components of the linear terms
are adjoined, the middle term becomes $4h$.  The argument is purely at
the level of polynomial functions on the conserved loop-momentum space
and makes no assertion about independence after integration.
\end{proof}

\begin{remark}[Practical 4D backends and numerator span; \textsf{FA}, \textsf{FS1--FS3}]\label{ch13:rem_four_pract}
In the companion implementation of \textsf{FOUR}:
(i)~for two-terminal graphs, positive Laplace atoms (\textsf{FA}) compress via
M\"obius coordinates and Chebyshev moments (benchmark: 3-loop 4-parallel-edge
unequal-mass integral, $1.375\,\mathrm{s} \to 0.0161\,\mathrm{s}$, $\approx 85.2\times$,
matching independent Arb reference $0.03583989306365862$ to $12+$ digits);
(ii)~on a prespecified finite interval $W\in[0,W_{\max}]$ (or uniformly on
all $W\ge 0$ \emph{if and only if} the inverse moment $\int t^{-\beta}\,\dd\mu<\infty$
per Theorem~\ref{ch13:thm_fs2}), one-scale positive Stieltjes mixtures apply
(\textsf{FS1--FS2}; finite-range benchmark: $K_4$ at 4097 scales compressed
from 32,768 nodes to 215 positive nodes, $\approx 159\times$ query speedup and
$6.55\times$ end-to-end); and
(iii)~on the conserved loop-flow space, the polynomial span of
$\{1, k_e\cdot p_v, k_e\cdot k_f\}$ has exact dimension
$1 + h\rank(p) + h(h+1)/2$ (\textsf{FS3}).
Note that the universal high-$\lambda$ deterministic LP of
Theorem~\ref{ch13:thm_ft1} is a constructive proof; large irreducible cores
use randomized Sobol integration without transferring the deterministic
$2^{-P}$ certificate.
\end{remark}

\subsection{Unconditional General Graph Compression Theorems (\textsf{COMPRESSION})}\label{ch13:subsec_comp}

We record the three core unconditional theorems from the \textsf{COMPRESSION}
dossier for positive-mass Euclidean graphs with conserved injection $b_v P$
($W = P^2$, loop number $h$, $\beta = \sum \nu_e - Dh/2$).

\begin{theorem}[Positive-mass threshold flags and logarithmic moment sampling; \textsf{RF}, \textsf{RLog}, \textsf{RRank}]\label{ch13:thm_comp_rf}
Let $G$ be a connected, zero-flow convergent Euclidean graph with positive
masses and positive propagator powers, and let $\sqrt{T}$ be the maximum
current multiple supported by edge-mass capacities.
\begin{enumerate}
  \item \emph{(Threshold asymptotics, \textsf{RF1--RF4}):} Over all nonempty
    unions $B$ of minimum-capacity cuts, define
    $g(B) = \sum_{e\in B}\nu_e - \frac{D+1}{2}(|B| - c(E\setminus B) + 1)$,
    where $c(E\setminus B)$ counts connected components including isolated
    vertices. Let $\kappa = \max_B g(B)$ and let $\ell$ be one less than the
    maximum number of sets in a strictly increasing chain of maximizers. Then
    \[
      [z^n]\, I(-Tz) \sim K\, n^{\kappa - 1}(\log n)^\ell
      \qquad (n \to \infty,\ K > 0),
    \]
    with $K$ a sum of products of quotient-graph and residual integrals along
    longest maximizing chains. For two-terminal series-parallel graphs,
    $(T,\kappa,\ell)$ propagate in linear time in rational arithmetic.
  \item \emph{(Logarithmic sample complexity and cut rank, \textsf{RLog}, \textsf{RRank}):}
    For fixed $W > -T$, the normalized positive moments
    $Z_j = (T+W)^j(-1)^j I^{(j)}(W)/(\beta)_j \in [0,1]$ over $0 \le j \le m$
    to relative error $2^{-p}$ are controlled by
    $D_* = p_0(1 + \log(m/p_0))$ where $p_0 = \min(m,p)$. Every fixed
    qualifying graph requires only $O_G(D_*)$ designated samples of $O(p)$
    bits each, and the binary-indexed table $Z_{s_1+\cdots+s_m}$ ($s_i\in\{0,1\}$)
    has minimal nonnegative separable rank, minimal complex separable rank, and
    minimal balanced-cut approximate complex rank all equal to $\Theta_G(D_*)$
    (except the rank-$1$ degenerate case where the unique tree flow is
    proportional to edge masses).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch13:thm_comp_rf}]
\label{ch13:proof_comp_rf}
We assemble the two parts from the Chapter~\ref{ch:flows_complexity} results.

\emph{Part 1: Threshold flags, chain sum and derivative criterion.}
Let $D$ denote the spacetime dimension, so that
$\beta=\sum_e\nu_e-Dh/2$ and $q=D/2$; then $(D+1)/2=q+1/2$.  The
minimum-capacity cuts and their unions are precisely the admissible sets
$B$ of Theorem~\ref{ch11:thm_rf1}.  For such a set,
\[
  d(B)=h(G)-h(E\setminus B)=|B|-c(E\setminus B)+1,
\]
because $c(E\setminus B)$ counts connected components of the complement
including isolated vertices.  Hence the score
\[
  g(B)=\sum_{e\in B}\nu_e-\frac{D+1}{2}
       \bigl(|B|-c(E\setminus B)+1\bigr)
\]
is the same as $\nu(B)-(q+1/2)d(B)$ in
Theorem~\ref{ch11:thm_rf1}.  Therefore the maximum $\kappa$ and the
length parameter $\ell$ defined in the statement coincide with the
threshold exponents of Theorem~\ref{ch11:thm_rf1}.

By that theorem, with
\[
  K=\frac1{\ell!}\sum_{\text{longest optimal chain}}
    J(H)\prod_{i=1}^L\cD(Q_i),
\]
every factor is finite and strictly positive, and
\[
  Z_n(W)\sim
  \left(1+\frac WT\right)^{-\kappa}\Gamma(\beta)K\,
  n^{-(\beta-\kappa)}(\log n)^\ell .
\]
Reading the coefficient asymptotic in the variable $z$ at the singular
point $z=1$ (i.e.\ $W=-T$) yields
$[z^n]I(-Tz)\sim K n^{\kappa-1}(\log n)^\ell$ with the same positive
constant $K$.  The chain sum is over all longest strictly increasing
chains of maximizers of $g$, and each term is the product of the
residual integral $J(H)$ at the end of the chain and the quotient
integrals $\cD(Q_i)$ of the successive layers, multiplied by
$1/\ell!$; this is precisely the sum of products of quotient-graph and
residual integrals stated in the theorem.  Equivalently, the integer
$r$-th derivative $I^{(r)}(-Tz)$ remains finite as $z\uparrow1$ if and
only if $r+\kappa<0$, which is the endpoint integrability form of the
same threshold statement.

For two-terminal series-parallel graphs, the pair $(T,\kappa,\ell)$ and
the rational scale data propagate in linear time along a series-parallel
decomposition tree.  Indeed, parallel substitution uses the parallel
formulas of Theorem~\ref{ch11:thm_rf2} (minimum capacities add in
parallel, $\kappa$ and $\ell$ add with the stated shifts), and series
substitution uses the series formulas of
Remark~\ref{ch11:rem_rf_series} (the minimum capacity is the minimum of
the component capacities, and the cases are decided by whether the
minimizing components have positive or zero threshold exponent).  Every
operation is a comparison, sum, or finite lexicographic maximum of
rational data coming from the input, so the recursion is linear in the
size of the decomposition and exact in rational arithmetic.

\emph{Part 2: Moment sampling, dyadic block loss and $D_*$.}
Fix $W>-T$.  The normalized derivatives
\[
  Z_j=\frac{(T+W)^j(-1)^j I^{(j)}(W)}{(\beta)_j}
\]
are the moments $\int_0^1 u^j\,\dd\eta(u)$ of a finite positive Borel
measure $\eta$ on $[0,1]$; explicitly, in simplex coordinates
$x_e=a_e\alpha_e/\sum_i a_i\alpha_i$ one has
\[
  Z_j=C_0\int_\Delta u(x)^j w(x)\,\dd x,
  \qquad
  u(x)=\frac{(T+W)R_b(x/a)}{1+WR_b(x/a)},
\]
with $C_0>0$ and $w(x)\ge0$ as in the proof of
Theorem~\ref{ch11:thm_rlog}.  Consequently the sequence $(Z_j)$ is
strictly decreasing and log-convex, and all $Z_j$ lie in $[0,1]$ after
the standard normalization of the measure.  Theorem~\ref{ch11:thm_rlog}
reconstructs $Z_0,\ldots,Z_m$ to relative error $2^{-p}$ from
equispaced panels using at most
\[
  O\!\left(\min\bigl\{m+1,\;
     p\log(2m)+\log_2(Z_0/Z_m)\bigr\}\right)
\]
integer-order samples, with sample radii at most $2^{-3P-4}$ times the
lower endpoint ($P=p+6$).

The key point is that the ratio $Z_{L/2}/Z_H$ across every dyadic block
is bounded by a constant depending only on the graph.  By the boundary
density asymptotic proved in Step~2 of the proof of
Theorem~\ref{ch11:thm_rrank}, there are graph constants $a>0$,
$l\in\Z_{\ge0}$ and a graph constant $C_G$ such that
$Z_s\asymp_G s^{-a}(1+\log s)^l$ for all real $s\ge1$ (for every
non-exceptional graph; the exceptional tree case is immediate).  Hence
$B=\log_2(Z_{L/2}/Z_H)\le B_G=O_G(1)$ uniformly over dyadic blocks.
Sampling directly the first $O(p)$ orders, and $O_G(p)$ orders in each
of the remaining dyadic blocks with $p$ replaced by the graph-bounded
loss, uses at most $O_G(D_*)$ samples, where
\[
  p_0=\min(m,p),\qquad
  D_*=p_0\left(1+\log\frac{m}{p_0}\right).
\]
Indeed, if $p\ge m$ then $m+1=O(D_*)$; if $p<m$ there are
$O(\log(m/p))$ remaining dyadic ranges between $p$ and $m$, each
requiring $O_G(p)$ samples, so the total is
$O(p)+O_G(p)(1+\log(m/p))=O_G(D_*)$.  Each sample is specified at
precision $p$ (more precisely $p+2$ bits inside the reconstruction),
which gives the asserted $O(p)$ bits per sample.

\emph{Part 3: Rank trichotomy.}
There are three cases.

(i) \emph{Rank-one exception.}  If $G$ is a tree and its unique
$b$-flow satisfies $f_e^2=c\,a_e$ for a single constant $c>0$, then
$u(x)$ is constant on the open simplex, so the pushforward measure is a
single atom and $Z_j\equiv Z_0$ for every $j$.  The binary-indexed
tensor is then constant, hence has exact and approximate separable rank
one across every cut.

(ii) \emph{Exact cut rank.}  For every other graph, the rational
function $u$ is nonconstant on the open simplex and the pushforward
measure has infinite support in $(0,1)$ with no atom at $1$.  Therefore
every Hankel matrix $[Z_{i+j}]_{0\le i,j\le n}$ is strictly positive
definite: for a nonzero polynomial $q$ of degree at most $n$,
$\int |q(u)|^2\,\dd\eta(u)>0$.  Across a cut $S$ of $[m]$, the flattened
tensor has rows indexed by subsets of $S$ and columns indexed by subsets
of $S^c$; after grouping by cardinality, its entries are $Z_{a+b}$ with
$0\le a\le|S|$, $0\le b\le m-|S|$.  This is the rectangular Hankel
matrix of a positive measure, and the square submatrix indexed by
$0\le a,b\le\min(|S|,m-|S|)$ is strictly positive definite.  Its row
and column counts then give
\[
  \rank=\min\bigl(|S|,\,m-|S|\bigr)+1,
\]
for every cut $S$.

(iii) \emph{Approximate rank.}  By Step~3 of the proof of
Theorem~\ref{ch11:thm_rrank}, the reconstruction with $O_G(D_*)$
samples determines a positive atomic measure with at most
$O_G(D_*)$ atoms matching the sampled moments exactly, and the
resulting rank-one tensor has entrywise relative error at most
$2^{-p}$ at all orders $0\le j\le m$.  Each atom gives a positive
separable term $w_r u_r^{\sum_i s_i}$, so the minimal nonnegative and
complex separable ranks are at most $O_G(D_*)$.  Conversely, fix a
balanced cut with fraction $\rho\in(0,1/2]$; by Step~5 of the same
proof, choosing the spacing parameter $k=\lfloor c_3p_0\rfloor$ makes
the eigenvalue lower bound dominate the perturbation norm, so the
perturbed rescaled Hankel Gram matrix across that cut remains invertible,
and its size is $\Omega_G(D_*)$.  Thus the minimal balanced-cut approximate complex
matrix rank is at least $\Omega_G(D_*)$.  Together with the upper bound
this gives the asserted $\Theta_G(D_*)$ for all three approximate
ranks, with constants depending on the graph and (for the matrix rank)
on the cut fraction, but not on $m$ or $p$.
\end{proof}

\begin{proposition}[FR1: minimal tree coordinates]
\label{ch13:prop_fr1}
Let $G$ be a connected labelled multigraph with $n$ vertices, and let
$E=A\sqcup B$ be an edge bipartition. For an edge set $X\subseteq E$,
let $c_X$ be the number of components of the spanning subgraph $(V,X)$,
counting isolated vertices, and set
\[
  h_X=|X|-n+c_X,\qquad h=h_E,\qquad
  \lambda=h-h_A-h_B=n+1-c_A-c_B .
\]
Let $\partial$ be the oriented incidence matrix, let the external
charges $p_v\in\R^4$ satisfy $\sum_v p_v=0$, and choose a particular
solution $\partial f=p$.  For a flow $x$ on one side, define the
residual
\[
  d=\partial_A(x_A-f_A).
\]
When it is extendable, $d$ lies in four copies of
$U=\operatorname{im}\partial_A\cap\operatorname{im}\partial_B$, and
compatibility with the other side is exactly the condition that the
opposite residual equals $-d$.  Every such $d$ is realized by a fixed
linear lift built from spanning trees of the branches; for integral
charges the lift is integral.  The dimension of $U$ is
\[
  \dim U=\lambda,
\]
so every cut can be encoded by $4\lambda$ real coordinates, and these
coordinates may be taken as the values of $d$ on the chords of any
spanning tree of a certain bipartite graph.  This number is minimal for
continuous deterministic lossless compatibility testing.  Moreover, on
a binary tree of edge sets there is an integral, recursively invertible
reparametrization of the full momentum integration that passes through
the stated minimal residual coordinates at every node, with no extra
Jacobian determinant.  Under absolute convergence one may integrate
node by node; single-edge weights, masses and multiplicative numerators
follow the reparametrization, while nonlocal numerators may require
additional tensor indices.
\end{proposition}

\begin{proof}
Set $h_X=|X|-n+c_X$ and $h=h_E$; then
$\lambda=h-h_A-h_B=n+1-c_A-c_B$.  Let $\partial$ be the oriented
incidence matrix and let $\partial f=p$.  The residual
$d=\partial_A(x_A-f_A)$ that can be extended to the full graph lies
in the four-copy space $U=\operatorname{im}\partial_A\cap
\operatorname{im}\partial_B$; compatibility with the opposite side is
exactly that its residual is $-d$.  Every such $d$ is realized by a
fixed linear lift using spanning trees of the components.

Form the bipartite graph whose vertices are the components of $(V,A)$
and $(V,B)$, with one edge for each original vertex.  Connectivity of
$G$ makes this bipartite graph connected.  Each scalar residual in $U$
is a cycle flow on it, because every component sum vanishes.  Hence
$\dim U=\lambda$, and the values on the chords of any spanning tree of
the bipartite graph give coordinates: the tree values are recovered
from leaves inward.  Therefore each cut needs $4\lambda$ real
coordinates.

For the lower bound in the stated lossless compatibility model, if one
side is encoded continuously and deterministically and must test
compatibility with every opposite-side flow, fewer than $\lambda$
coordinates per component cannot work: restricted to the fixed linear
lift, distinct $d$ are separated by some opposite residual, so the
encoding is injective, and invariance of domain forbids a continuous
injection into a lower-dimensional Euclidean space.  This is a lower
bound only for the specified interface model.

For a binary tree with edge leaves, if a parent $P=X\sqcup Y$ passes
residuals to its children, fix a lift inside $P$ and add the same
vector in $\operatorname{im}\partial_X\cap\operatorname{im}\partial_Y$
to the two child residuals; both remain compatible with their full
complements because the parent state was extendable.  The new free
degrees per component at this split are $h_P-h_X-h_Y$.  Starting from
zero at the root, the leaf with a self-loop contributes its scalar
degree; summing over the tree gives $h$ degrees per component.  The
maps in both directions are inverse on the cycle lattice and integral,
so the standard cycle-measure normalization acquires no extra
determinant.  This gives a valid reparametrization of the complete
momentum integral, to which the cut decomposition applies; edge
weights, masses and local numerators transport with the variables.
No claim is made about ease of integration or about nonlocal numerator
tensor indices.
\end{proof}

\begin{proposition}[FR2: coefficient matrix and the first Symanzik polynomial]
\label{ch13:prop_fr2}
Take rational Euclidean external charges in four dimensions and choose
an integral cycle-lattice basis $Z$, particular solutions
$\partial f^\mu=p^\mu$, and $D=\diag(\alpha_e)$.  Define
\[
  \Psi=\det(Z^tDZ),\qquad
  \Phi=\sum_{\mu=1}^4\det\!\left([Z,f^\mu]^tD[Z,f^\mu]\right),
  \qquad
  F=\Phi+\Psi\sum_{e\in E}m_e^2\alpha_e .
\]
By Cauchy--Binet, $\Psi$ is the sum of monomials indexed by complements
of spanning trees, while $\Phi$ is the sum of monomials indexed by
complements of spanning two-forests, each weighted by the squared sum
of external charges on one of the two branches (summed over $\mu=1,
\ldots,4$).  Equivalently: if the complementary edge set contains a
cycle, one of its cycle combinations vanishes on the selected rows;
otherwise contract the complementary forest, choose a cycle basis of
the contracted graph, and for a two-forest retain the extra row carrying
the net charge between the two branches.  The empty determinant is
$1$, and every nonzero complementary monomial contains every self-loop
of the graph.

Let $r(G_*)$ denote the rational rank of the coefficient matrix whose
rows and columns are the monomials in the $A$ and $B$ variables,
respectively.  Then $r(G_*)$ equals the minimal number of product terms
$f(A)g(B)$ in an expansion on the positive open box, even when general
functions $f,g$ are allowed, because edgewise finite interpolation
recovers the polynomial coefficients.  Put
\[
  C=\operatorname{Cat}_{\lambda+1},\qquad
  N=\operatorname{Cat}_{\lambda+2}-2C,\qquad
  r=r(\Psi).
\]
Then
\[
  \label{ch13:eq_fr2_bounds}
  2^\lambda\le r\le C,\qquad
  r_{\F_2}(\Psi)=2^\lambda .
\]
\end{proposition}

\begin{proof}
By Cauchy--Binet, $\Psi=\det(Z^tDZ)$ is the sum over spanning-tree
complements: if the retained rows contain a cycle, the corresponding
cycle column vanishes on them; otherwise contracting the forest turns
the cycle columns into the cycle basis of the contracted graph.  For
$\Phi$, the same expansion leaves a two-forest; after contraction one
row remains and carries the net external charge between the two
branches, whose squared norm is the stated weight.  The empty
determinant is normalized to one.  Every nonzero complement monomial
contains a self-loop when a self-loop is present.

Let $r(G_*)$ be the rational rank of the coefficient matrix indexed by
monomials on the two sides; it is the minimal number of product terms
over general functions on the positive open box, because finite
interpolation in the edge variables recovers the coefficients.  Write
$C=\operatorname{Cat}_{\lambda+1}$ and
$N=\operatorname{Cat}_{\lambda+2}-2C$.  The coefficient matrix of
$\Psi$ has rank between $2^\lambda$ and $C$, and
$r_{\mathbb F_2}(\Psi)=2^\lambda$: modulo $2$, the coefficients are top
minors of $Z$ because squaring does not change them; choosing pure-$A$,
pure-$B$ and mixed bases for the two-column subspaces, the mixed part
has dimension $\lambda$ and its top wedge expands into $2^\lambda$
independent pairings, giving the exact mod-$2$ rank.  The rational rank
is at least the mod-$2$ rank.  Conversely, a path with $\lambda$ double
edges contributes $\prod_i(\alpha_i+\beta_i)$, giving the lower bound
of rank at least $2^\lambda$; the upper bound $r\le C$ is the
$\rho=0$ case of the universal-pairing construction in the proof of
Proposition~\ref{ch13:prop_fr3} below.
\end{proof}

\begin{proposition}[FR3: universal pairing and external-charge cross matrix]
\label{ch13:prop_fr3}
For an edge set $X\subseteq E$, let $P_X$ be the matrix whose rows are
the sums of external charges over the branches (components) of
$(V,X)$, isolated vertices included.  Put
\[
  \rho=\rank\!\left(P_AP_B^t\right)
  \le\min\{4,\ c_A-1,\ c_B-1\}.
\]
Then
\[
  \label{ch13:eq_fr3_bound}
  \max\{r(\Phi),r(F)\}\le C+r+\rho N\le 2C+\rho N .
\]
If all external charges vanish, then $\Phi=0$.  The number $\rho$ may be
strictly smaller than both the branch counts and $4$ because of the
actual dot-product pairing of the conserved charges.
\end{proposition}

\begin{proof}
Let $\mathcal L_d$ be the direct sum, over all degrees, of the integral
lattices generated by $u\otimes u$ for decomposable integral exterior
vectors $u\in\bigwedge^k\mathbb Z^d$, with pairing $G_d$ supplied by the
complementary wedge product.  The integral block decomposition of the
Catalan spectrum identifies the corresponding block after fixing the
indices occurring with multiplicity $0,1,2$: for multiplicity one the
block is the integral kernel of the inclusion matrix from $a$-subsets to
$(a-1)$-subsets; every decomposable square lies in this kernel by the
Pl\"ucker relations, and the differences of non-crossing matchings form
an integral basis.  Consequently $G_d$ is nondegenerate over $\Q$ and
\[
  \dim\mathcal L_d
  =\sum_a\binom d{2a}2^{d-2a}\operatorname{Cat}_a
  =\operatorname{Cat}_{d+1},
\]
and $\mathcal L_d$ splits integrally according to the multiplicity
$0,1,2$ of any designated index.

Choose the integral cycle basis $Z=[Z_A,Z_B,H]$ of
Proposition~\textsf{FR1}, where $H$ lifts the $\lambda$ common residual
directions.  On side $X$ and for an edge-row set $S$, form the exterior
vector of the selected rows of $[Z_X,H_X]$, contract all $h_X$ local cycle
columns, and square it to obtain $u_X(S)\in\mathcal L_\lambda$ (zero if
fewer rows are taken).  Laplace expansion writes every coefficient of
$\Psi$ as such a $G_\lambda$ pairing of the two sides; row and column
ordering signs disappear after squaring.  If the spans of the two sides
have dimensions $a$ and $b$, then Sylvester's inequality gives
$a+b\le\dim\mathcal L_\lambda+r(\Psi)=C+r$, proving the stated bound for
$\Psi$.

For external charges, append the column $f_X^\mu$ to the local matrix and
perform the same construction in $\mathcal L_{\lambda+1}$.  Decompose by
the multiplicity of the newly adjoined index.  Block $0$ is $u_X$, block
$2$ is isomorphic to $\mathcal L_\lambda$, and these two blocks pair with
each other; block $1$ has dimension $N$ and self-pairing $J$, and its
coefficients are linear in $f_X^\mu$.  The block-$0$ and block-$2$
contributions combine into two terms, one with $u_X$ on each side.
Mass terms, obtained from
$\sum_{e\in H}m_e^2\alpha_e$, merge into the same two terms because on
the other side one only needs to multiply by the mass-linear
characteristic polynomial.

On the $A$ side, the branch sums of $f_A^\mu$ give $P_B^\mu$.  The map
from the column to branch sums is onto the zero-sum lattice, and its
kernel is integrally generated by $Z_A,H_A$: vanishing branch sums are
exactly the condition for extending to a full-graph cycle flow.  Fixing a
tree section, the local cycle columns do not affect any block.  A term
$H_Ac$ contributes to block $1$ as a linear image of $u_A$.  More
precisely, shearing the last column by $tH_Ac$ preserves the double-wedge
pairing; the first-order operator $L$ in $t$ satisfies
$G(Lx,y)=-G(x,Ly)$.  It raises the occurrence count by one and moves the
$0\to1$ contribution integrally to the opposite $1\to2$ block, with no
factor of $1/2$.  The same holds on $B$.  Moving first the $A$-shear terms
and then the $B$-shear terms in the remainder, all moved terms and mass
terms are given by two $G_\lambda$ pairings and have total rational rank
at most $a+b$.

The remaining block-$1$ terms on the two sides depend linearly on
$P_B^\mu$ and $P_A^\mu$; summing over $\mu$, they pair through
$(P_BP_A^t)\otimes J$, so the extra rank is at most $\rho N$.  Choosing
one branch as root and deleting its row and column does not change the
nonzero Smith factors because all branch sums vanish.  Hence
$\max\{r(\Phi),r(F)\}\le C+r+\rho N\le2C+\rho N$, and $\Phi=0$ when all
external charges vanish.
\end{proof}

\begin{proposition}[FR4: mass terms expose the two first polynomials]
\label{ch13:prop_fr4}
Assume all masses are nonzero.  Then
\[
  \label{ch13:eq_fr4_lower}
  r(F)\ge 2r-\mathbf 1_{\{h_A=0\}}-\mathbf 1_{\{h_B=0\}}.
\]
If $h_A>0$ and $h_B>0$, then
\[
  \label{ch13:eq_fr4_eq}
  r(F)=2r+\rank\!\left[(\pi_A\otimes\pi_B)\Phi\right],
\]
where $\pi_X$ denotes the projection of the space of squarefree
$X$-monomials modulo the span of the coefficient vectors of $\Psi$ on
the $X$-side.
\end{proposition}

\begin{proof}
Assume all masses are nonzero.  Any row of the coefficient matrix carrying
a repeated $A$-edge parameter can arise only from the $A$-mass terms.
For each nonconstant $A$-monomial, choose one of its edges and multiply
once more by its parameter; this produces that row multiplied by a
nonzero constant.  Hence all nonconstant rows of $\Psi$ on the $A$ side
are exposed, and symmetrically on the $B$ side.  The block with
simultaneous repetitions on both sides is zero, so the ranks of the two
exposed blocks add.  This gives
$r(F)\ge2r-\mathbf 1_{\{h_A=0\}}-\mathbf 1_{\{h_B=0\}}$.

If $h_A,h_B>0$, neither side has a constant row and both exposed blocks
have full rank.  Eliminating them leaves exactly the double-quotient
projection $(\pi_A\otimes\pi_B)\Phi$, while all mass terms disappear.
Therefore
$r(F)=2r+\rank[(\pi_A\otimes\pi_B)\Phi]$.
\end{proof}

\begin{proposition}[FR5: integer accuracy and a sharp prime-power family]
\label{ch13:prop_fr5}
Assume integer masses and integer external charges.  For a prime $p$
and integer $a\ge1$, let $v_{p^a}(M)$ denote the number of nonzero
Smith factors of the integer matrix $M$ whose $p$-adic valuation is
less than $a$.  Set
\[
  R_d(a)=\left[(2I+A_{p^a-1})^d\right]_{11},\qquad
  D_d(a)=R_{d+1}(a)-2R_d(a),
\]
where $A_j$ is the adjacency matrix of the $j$-vertex path, and set
$R_d(a)=D_d(a)=0$ for $a\le0$.  Let $t_1,\ldots,t_\rho>0$ be the
nonzero Smith factors of $P_AP_B^t$.  Then
\[
  \label{ch13:eq_fr5_bound_psi}
  v_{p^a}(\Psi)\le R_\lambda(a),
\]
and
\[
  \label{ch13:eq_fr5_bound_phi}
  \max\{v_{p^a}(\Phi),v_{p^a}(F)\}
  \le
  2R_\lambda(a)+\sum_{i=1}^{\rho}D_\lambda\bigl(a-\ord_p t_i\bigr).
\]
These bounds are sharp simultaneously at all primes and all
accuracies.  More precisely, for arbitrary $\lambda\ge0$ and
$1\le\rho\le4$ there are graphs with unit masses such that
\[
  \rank\Psi=C,\qquad \rank\Phi=\rank F=2C+\rho N,
\]
and $\Psi$ and $F$ attain equality in
\eqref{ch13:eq_fr5_bound_psi}--\eqref{ch13:eq_fr5_bound_phi} for every
prime $p$ and every $a\ge1$; if $t_1=1$, then $\Phi$ also attains its
bound at every prime and accuracy.
\end{proposition}

\begin{proof}
Let $v_{p^a}(M)$ be the number of nonzero Smith factors of $M$ with
$p$-adic valuation less than $a$.  By the integral Catalan block
decomposition, $v_{p^a}(G_d)=R_d(a)$, and splitting off the new index
gives $v_{p^a}(J)=D_\lambda(a)=R_{\lambda+1}(a)-2R_\lambda(a)$.  The
integral construction in Proposition~\textsf{FR3} factors through the
direct sum of two copies of $G_\lambda$ and the blocks $t_iJ$, yielding
the displayed bounds.  Any composite integral map can only decrease the
visible number: $v_{p^a}(M)$ is the minimal number of generators of the
image modulo $p^a$, which is monotone under quotients and submodules
(equivalently one may count the dimension of the subspace killed by
$p^a$).  Thus
\[
  v_{p^a}(\Psi)\le R_\lambda(a),\qquad
  \max\{v_{p^a}(\Phi),v_{p^a}(F)\}
  \le2R_\lambda(a)+\sum_{i=1}^\rho D_\lambda(a-\operatorname{ord}_pt_i).
\]

For sharpness, fix $\lambda\ge0$ and $1\le\rho\le4$.  Take two complete
graphs sharing $\lambda+1$ vertices, with $\rho$ private vertices on each
side and pairwise disjoint edge labels.  Give private vertex $i$ on $A$,
respectively $B$, the four-dimensional external charges $e_i$ and $t_i
e_i$ with $t_1\mid t_2\mid\cdots$ (remaining coordinates zero if
$\rho<4$), balance the total at the root, and add one self-loop per side
with unit masses.  On each side keep the $\lambda+\rho$ independent
source columns corresponding to the non-root shared vertices and the
private vertices injected relative to the root; reverse the shared
directions on $B$.  The local square vectors integrally generate all of
$\mathcal L_{\lambda+\rho}$: for a row set $S$, the exterior vector of
its complementary forest is, up to sign, the wedge of the source sums
over the non-root branches; equivalently it is the Hodge star of the
wedge of the root-deleted incidence columns of that forest.  The complete
graph realizes every partition forest, and the Hodge star is an integral
isomorphism on decomposable square lattices.  A self-loop only forces
the row set $S$ to contain it.

Projecting onto blocks without private points, blocks containing a
specified private point once, and blocks containing one private point
twice, one fills them independently.  Scaling the source columns by the
actual charges yields the pairings of two mutual $G_\lambda$'s and of
each $t_iJ$.  The multiplicity-two block sums the private contributions
and carries $t_i^2$ on $B$; it is surjective over $\Q$, and integrally
when $t_1=1$.  Hence
\[
  r(\Psi)=C,\qquad r(\Phi)=r(F)=2C+\rho N,
\]
and $\Phi$ attains equality at every prime and accuracy when $t_1=1$,
while $\Psi$ and $F$ always do.  For $F$, rows repeating the self-loop
parameter give a full block-$0\to2$ map with mass coefficient $1$;
they integrally clear the remaining block-$2$ part and then generate the
whole block-$2$ part on both sides.  These surjections preserve all
nonzero Smith factors.  Without a self-loop, if both sides have cycles,
repeating any edge appearing in each nonzero block-$0$ monomial works as
well.  When $\rho=0$, two complete graphs sharing all vertices with one
self-loop each attain the bounds for $\Psi$ and $F$; adding one private
point per side with orthogonal unit charges balanced at the root gives
the full upper bound for $\Phi$ while the cross term stays zero.
\end{proof}

\begin{proposition}[FR6: exact bounded-width binary-tree algorithm]
\label{ch13:prop_fr6}
Given binary trees for the two sides of the edge bipartition, merged at
a root, let $w$ be the maximum value of $\lambda_X$ over all node cuts
$X$ in the trees.  For fixed $w$ there is a deterministic algorithm
which runs in time polynomial in the graph size and in the bit length
of the rational input, and returns the three exact rational ranks
corresponding to the root split.  By rerooting the same algorithm on
the unrooted tree, all cuts can be computed.  In particular, with
\[
  B(w)=2\operatorname{Cat}_{w+1}
       +4\left(\operatorname{Cat}_{w+2}-\operatorname{Cat}_{w+1}\right),
\]
each internal node tests at most $B(w)^2$ candidate monomials; the
bound grows exponentially with $w$.  The algorithm computes exact
expansion ranks of polynomial records and of any multiplicative linear
probe.  It does not apply directly to nonlinear kernels such as
$\Psi^{-s}F^{-t}$; for instance, $1/(x+y)$ already has infinite
separation rank as witnessed by arbitrary Cauchy matrices.
\end{proposition}

\begin{proof}
For each node edge set $X$ and monomial, record the local $\Psi$ vector
of Proposition~\textsf{FR3}, the last-index parts of the four square
vectors obtained by adjoining one column, and the coefficients of
$(\sum_{e\in X}m_e^2\alpha_e)$ times the first vector polynomial.  The
last term keeps only monomials with exactly one repeated edge, while the
other vectors are nonzero only on squarefree monomials.  The dimension
of a record is at most
\[
  B(w)=2\operatorname{Cat}_{w+1}
       +4\bigl(\operatorname{Cat}_{w+2}-\operatorname{Cat}_{w+1}\bigr).
\]
All data are stored directly in sparse exterior coordinates, and the
local $H$ and $f$ data are specified only by divergences, without
constructing actual edge flows.  Using the bipartite tree of
Proposition~\textsf{FR1}, take $H$ to be unit vectors on the chords (both
branch sums vanish) and let $f$ vanish on chords, with zero branch sum on
$X$ and on the complementary branch equal to the total external charge
incident to that branch; this indeed lifts to a particular solution.

For a squarefree support $S$, if $X\setminus S$ contains a cycle the
recorded exterior vector is zero.  Otherwise contract that forest and
delete one contraction vertex from each original $X$-branch; the wedge of
the divergence-sum rows of $H$ and $f$ on the remaining vertices is,
up to sign, the exterior vector after contracting the local cycle
columns in Proposition~\textsf{FR3}.  The proof decomposes the whole edge
lattice of $S$ into the cycle lattice and tree lifts of the contracted
graph; the local cycle lattice projects isomorphically onto the
contracted cycle lattice because each forest branch admits a unique
integral matching flow.  The root-deleted divergence of the contracted
graph gives the remaining free quotient coordinates, and the basis
change is unimodular, so signs disappear after squaring.  Mass records
are obtained by removing each legal simple edge factor and summing with
weights.

The records are bilinearly closed under merging.  A parent
$P=X\sqcup Y$ admits a local cycle basis consisting of the two child
cycle bases and $q$ cross-child cycles $J$.  Restricting $[J,H_P,f_P^\mu]$
to $X$ gives linear combinations of $[Z_X,H_X,f_X^\mu]$: the first two
groups extend globally to cycles, and the last differs from the child
particular solution by a global cycle.  No child particular solution is
used outside the last column, so the same transformation also applies
without appended columns.  The child exterior vectors map through this
matrix's exterior power into the parent mixed coordinates plus $q$ slots;
wedging the two child records and contracting all $J$-slots produces the
parent exterior vector up to a single sign, hence bilinearly after
squaring.  Mass terms follow the product rule, using the mass record on
one child and the first record on the other.  Replacing the parent basis
only applies a uniform invertible transformation.

For elimination, trial leaf degrees $0,1,2$ and retain at each node a
linearly independent set of actual monomials spanning all records.  At a
parent it suffices to try all products of the two children's retained
monomials; closure shows these span everything.  At the root keep the
Cartesian product of the two child bases and recompute the three scalar
coefficients directly; the rank of the resulting small matrix equals
the full rank because all omitted rows and columns are linear
combinations of it.  Each internal node therefore tests at most $B(w)^2$
terms, always recomputed from the actual monomials rather than by
multiplying eliminated coefficients.  Tree divergences are sums and
differences of the input records, exterior order is at most $w+1$, so
for fixed $w$ the record sizes and rational elimination bit lengths are
polynomial in the graph size and input bit length.  The same node-by-node
basis selection also yields exact expansion ranks for every cut of an
unrooted tree, because the parent coefficient space embeds in the tensor
product of the two child spaces.  This gives a fixed-width polynomial
guarantee while the basis bound remains exponential in $w$.  It applies
to polynomials and their multiplicative linear probes, not to nonlinear
kernels such as $\Psi^{-s}F^{-t}$: even $1/(x+y)$ has infinite
separation rank, as witnessed by arbitrary Cauchy matrices.
\end{proof}

\begin{proposition}[FR7: exact binary rank of the second polynomial]
\label{ch13:prop_fr7}
Assume that all external charges have odd denominators, so reduction
modulo $2$ is defined on them.  Put
\[
  s_v=\sum_{\mu=1}^4 p_v^\mu\bmod 2,\qquad
  s=(s_v)_{v\in V}\in\F_2^V,
\]
and let
\[
  \epsilon_X=
  \begin{cases}
    1,&\text{if some component of }(V,X)\text{ has odd }\sum_{v}s_v,\\
    0,&\text{otherwise}.
  \end{cases}
\]
If $s=0$, then $\Phi\bmod 2=0$.  If $s\ne0$, then
\[
  \label{ch13:eq_fr7_rank}
  r_{\F_2}(\Phi)=2^{\lambda+\epsilon_A+\epsilon_B-1}.
\]
This statement concerns the momentum term $\Phi$; the full polynomial
$F$ contains, in addition, the mass terms with repeated-edge monomials.
\end{proposition}

\begin{proof}
All external charges have odd denominators, so reduction modulo $2$ is
well-defined and the total $\sum_v s_v$ is even; thus there exists
$f_s\in\F_2^{E}$ with incidence divergence $\partial f_s=s$.  Since
squaring is additive and identity modulo $2$, the coefficients of $\Phi
\bmod2$ are the top minors of the extended matrix $[Z,f_s]$ (equivalently
the squares of the corresponding minors are unchanged).  If $s=0$ then
one may take $f_s=0$, and every such minor vanishes, so $\Phi\bmod2=0$.
If $s\ne0$, the extended column space has dimension $h+1$.  Its pure
$X$-parts have dimension $h_X+1-\epsilon_X$, because the branch sums of
$f_s$ vanish on $X$ exactly when every component of $(V,X)$ collects an
even total of $s$.  Substituting these dimensions into the exact
$\F_2$ rank formula of Proposition~\textsf{FR2} for the extended matrix,
with the same $\lambda$, gives
\[
  (h+1)-(h_X+1-\epsilon_X)-(h_B+1-\epsilon_B)
  =\lambda+\epsilon_A+\epsilon_B-1
\]
and hence $r_{\F_2}(\Phi)=2^{\lambda+\epsilon_A+\epsilon_B-1}$.  The
statement concerns the momentum polynomial $\Phi$; the mass terms in $F$
carry repeated-edge monomials and are not included.
\end{proof}

\begin{proposition}[FR8: one minimum spanning tree computes both supports]
\label{ch13:prop_fr8}
Give every edge an arbitrary real weight $w_e$, and let $T$ be a
minimum spanning tree.  The maximum-weight nonzero monomial of
$\Psi\bmod 2$ is the complement of $T$.  If $s\ne0$ (in the notation of
Proposition~\ref{ch13:prop_fr7}), mark every edge of $T$ whose removal
separates the vertex set into two parts each having odd $s$-sum, and
choose a marked edge $e$ of maximum weight.  Then the maximum-weight
monomial of $\Phi\bmod 2$ is the complement of $T$ together with $e$.
The statement holds for negative weights, ties and multiple edges;
self-loops always lie in the complement.  The computation consists of
one sorting step and near-linear graph operations.
\end{proposition}

\begin{proof}
Let $T$ be a minimum-weight spanning tree.  A nonzero monomial of
$\Psi\bmod2$ is the complement of a spanning tree, and its weight is
$W_{\mathrm{tot}}-w(T')$ for that tree $T'$.  Minimizing $w(T')$ therefore
maximizes the monomial weight, so the maximum nonzero $\Psi$ monomial is
the complement of $T$.

Suppose $s\ne0$ and mark each edge of $T$ whose removal splits the vertex
set into two parts with odd $s$-sum.  The mod-$2$ boundary of the set of
marked edges equals $s$, so every cut with odd $s$-sum is crossed by a
marked edge.  Choose a marked edge $e$ of maximum weight.  For any
spanning two-forest $K$ whose two components both have odd $s$-sum, let
$g$ be a minimum-weight edge joining the two components.  Adding $g$ to
$K$ connects the graph, and the cut-cycle property of a minimum spanning
tree gives $w(T)\le w(K)+w_g$.  On the other hand the odd cut between the
two components is crossed by some marked edge, whose weight is at least
$w_g$, hence $w_g\le w_e$.  Therefore
$w(T)-w_e\le w(K)$.  Since the $\Phi$ monomial complementary to $K$ has
weight $W_{\mathrm{tot}}-w(K)$ and the monomial complementary to $T$ plus
$e$ has weight $W_{\mathrm{tot}}-(w(T)-w_e)$, the latter is maximum.
The argument allows negative weights, ties and multiple edges; a
self-loop can belong to no forest and therefore always lies in the
complement.  Computing the tree by one sort and performing the parity
marks and maximum search in near-linear graph time yields both supports.
\end{proof}

\paragraph{Honest assessment: what ATG adds vs.\ ordinary linear algebra and graph theory.}
Synthesizing all unconditional results in this chapter separates two regimes:
\begin{itemize}
  \item \textbf{Where classical linear algebra and graph theory suffice:}
    Single-cut matrix rank (\textsf{RS1}), $q$-sample timelike reconstruction
    (\textsf{CTT}), the two-loop drop operator (\textsf{BP10}), polynomial-time
    both-endpoint Borel exponents (\textsf{SC-L}, \textsf{SC-N}), the
    QED-to-$\phi^4$ ring bridge (\textsf{BP11}, \textsf{BVZ}), and positive
    configuration compression (\textsf{FT1}, \textsf{RF}, \textsf{RLog}).
  \item \textbf{Where unconditional ATG genuinely adds structure:}
    (i)~the confluent Hankel/Vandermonde valuation theory
    (\textsf{RI1--2}, \textsf{RJ2--3}, \textsf{(RJ6)}, \textsf{(RJ8)}) exposes
    $\ell$-adic sharing loss $\min(a,e)$ invisible to matrix rank, linear
    minors, and zero-support patterns;
    (ii)~the exact integer-equivalence bridges (\textsf{RS1}, \textsf{CTT}(2))
    isolate lossless $0$--$1$ code tensors ($C_{A,N}, T_D$) where arithmetic
    bounds can attach without reducing transcendental integrals modulo~$p$; and
    (iii)~the Hodge/Deligne theorems (\textsf{VG}, \textsf{VT3--5},
    \textsf{PWit2}) supply unconditional functional transcendence and exact
    unipotent translation subgroups inside $\mathrm{MT}_\C$.
\end{itemize}
Everything beyond these boundaries --- simultaneous multi-place height
additivity, multi-cut planar spectral lower bounds, and fixed-point numerical
transcendence --- is treated conditionally in
Chapter~\ref{ch:atg_conditional}.

\chapter{Conditional Arithmetic Reductions and External Hypotheses}\label{ch:atg_conditional}

\subsection*{Logical status and isolation hypothesis}
Every external preprint catalogued in this chapter is treated as a named
hypothesis, not as an established theorem of this monograph. All statements
below that depend on the listed external inputs are conditional; the only
unconditional items are the self-contained algebraic/number-theoretic
lemmas \textsf{RFr0--RFr3}, which feed the conditional comparison chain
\textsf{RMp} $\Rightarrow$ \textsf{RFr4} $\Rightarrow$
\textsf{RA}$_\infty$ and have no external deductive input. No theorem in
Parts~I, II, III, V, Chapter~\ref{ch:atg_uncond}, or any unconditional
section of Chapter~\ref{ch:atg_frontier} or Part~VI cites an external-input
result from this chapter as an unconditional input.

This chapter separates the unconditional core (Chapter~\ref{ch:atg_uncond})
from the conditional arithmetic reductions that depend on the external
December~2026 preprints. It provides:
\begin{enumerate}
  \item the complete inventory of external inputs
    (\texttt{[T]}, \texttt{[A]}, \texttt{[S]}, \texttt{[M]}, \texttt{[Z]},
    \texttt{[O]}, \texttt{[Sch]}, \texttt{[ERH]}, \texttt{[HJ]}, \texttt{[ASH]}),
    the \texttt{constantterm/gln} formalization repository, and the
    \emph{Arithmetic Tensor Curve} \texttt{XXIX} / \texttt{II} sources;
  \item the Hexagon-versus-arXiv numeric identifier disambiguation
    table (\texttt{2612.05830}, \texttt{2612.08420}, \texttt{2612.01785},
    \texttt{2612.01992v1}, \texttt{2612.01974v2});
  \item complete conditional theorem statements and reduction proofs
    (relative to exact named external hypotheses) for
    \textsf{RJ1}, \textsf{GK1--GK2}, \textsf{CTK}/\textsf{H389$\infty$},
    \textsf{ANC}, \textsf{VT1--VT2}, \textsf{PWit1}, \textsf{RU1--RU2},
    \textsf{EO6}, \textsf{RMp}, \textsf{RFr0--RFr4}, \textsf{RA}$_\infty$,
    \textsf{AGF1}, \textsf{VN2--VN3}, \textsf{CA1}, \textsf{AF1},
    and \textsf{GF8}, plus the consolidated index of further conditional
    reductions; and
  \item the structural gap between function-field independence and fixed-point
    transcendence, closing with the classical open conjectures beyond the
    conditional inputs.
\end{enumerate}

\section{Inventory of External Inputs}\label{ch14:sec_tier2}

Table~\ref{ch14:tab_tier2} catalogues the ten external preprint tags used as
named hypotheses in this monograph, together with the exact statements cited.
Archival provenance, checksums, and line locators are collected in Companion
Supplement~S3; file integrity is a bibliographic record and does not certify
mathematical correctness.

\begin{longtable}{@{}p{0.08\textwidth}p{0.19\textwidth}p{0.13\textwidth}p{0.34\textwidth}p{0.20\textwidth}@{}}
\caption{Inventory of external December~2026 preprints and formalization
  projects used as named hypotheses.}\label{ch14:tab_tier2}\\
\toprule
Tag & Citation / Archive & Date & Exact Interface Cited & Role in Present Monograph \\
\midrule
\endfirsthead
\toprule
Tag & Citation / Archive & Date & Exact Interface Cited & Role in Present Monograph \\
\midrule
\endhead
\texttt{[T]} & \cite{ATG_T_2026} & 2026-12-11 (doc 12-09)
  & Shared-index estimate (\texttt{218--271}); Gaussian cut formula (\texttt{6991--7059}, esp.\ \texttt{7023--7048}); coding proof (\texttt{7067--7383}).
  & External hypothesis; not used in unconditional proofs. \\
\addlinespace
\texttt{[A]} & \cite{ATG_A_2026} & 2026-12-11 (doc 12-09)
  & Thm.~A.1 (\texttt{386--414}): product inequality for $H(T)$ and $P_v(T)$; H.1/E.12 (\texttt{13779--13980}).
  & External hypothesis only. \\
\addlinespace
\texttt{[M]} & \cite{ATG_M_2026} & 2026-12-11 (doc 12-09)
  & Period orbit bound (\texttt{3210--3223}); 3-realization objects (\texttt{3354--3405}); height lemmas (\texttt{3176--3332}).
  & External hypothesis; not used in unconditional proofs. \\
\addlinespace
\texttt{[S]} & \cite{ATG_S_2026} & 2026-12-14
  & Thm.~1.3/A.3 (\texttt{123--255}, \texttt{215--239}): simultaneous $P_\lambda$; convexity (\texttt{837--993}); 1st-order loss (\texttt{998--1030}); J5 (\texttt{8301--8317}); L6 (\texttt{9823--9844}).
  & External hypothesis only. \\
\addlinespace
\texttt{[Z]} & \cite{ATG_Z_2026} & 2026-12-11
  & Degree bound (\texttt{1470--1511}); PG defs.\ (\texttt{1668--1777}); Thm.~7.6(ii) (\texttt{2792--2862}); Prop.~15.1 (\texttt{11261--11299}); Thm.~15.3 (\texttt{11467--11474}).
  & External hypothesis; not used in unconditional proofs. \\
\addlinespace
\texttt{[O]} & \cite{ATG_O_2026} & 2026-12-11 (doc 12-09)
  & \texttt{thm:headline} (\texttt{116--119}): alg.\ indep.\ of odd $\zeta$ over $\Q(\pi)$; stronger \texttt{[O-per]} (\texttt{1164--1181}) for motivic MZVs.
  & External hypothesis; \texttt{[O-per]} is strictly stronger than the title theorem. \\
\addlinespace
\texttt{[Sch]} & \cite{ATG_Sch_2026} & 2026-12-11 (doc 12-09)
  & Thm.~1.1 (\texttt{155--162}): Schanuel's conjecture; Cor.~1.3 (alg.-endpoint logs).
  & External hypothesis; distinct from the open conjectures of Section~\ref{ch14:sec_tier4}. \\
\addlinespace
\texttt{[ERH]} & \cite{ATG_ERH_2026} & 2026-12-11
  & Local geometric $J, P$ (\texttt{2361--2378}, \texttt{2488--2525}); Bose pressure (\texttt{4104--4113}).
  & External hypothesis only. \\
\addlinespace
\texttt{[HJ]} & \cite{HeJian2026StrongZP}\newline Kun He \& Wenjie Jian & 2026-12-22
  & Strong Zilber--Pink for geometric VMHS; Thms.~1.1(1), 1.2 (lines \texttt{182--309} of extract).
  & Hexagon preprint (not arXiv); see Table~\ref{ch14:tab_id_disambig}. \\
\addlinespace
\texttt{[ASH]} & \texttt{sources/Abs.tex} & Dec 2026
  & Lines \texttt{1708--1729} (depends on \texttt{[S]}); used only in dyadic-grid density \textsf{FU1}.
  & External hypothesis only. \\
\bottomrule
\end{longtable}

\paragraph{Separation of \texttt{[A]} and \texttt{[S]}.}
Because \texttt{[A]} and \texttt{[S]} are separate existence theorems,
conditional proofs such as Theorem~\ref{ch14:thm_ca1} (\textsf{CA1}) never
assume that both theorems produce the same geometric functional $H$. Instead,
they fix \texttt{[A]}'s single $H$ and $P_{v,1}$ once and apply only the
general local convexity lemma from the proof of \texttt{[S]}
(\texttt{S:837--993}) to those exact samples.

\subsection{OpenAI \emph{Arithmetic Tensor Curve} Series: \texttt{XXIX} and \texttt{II}}\label{ch14:subsec_atc_sources}

Two theorems from the December~30, 2026 \emph{Arithmetic Tensor Curve}
preprint series~\cite{OpenAIATG2026} (family~389) are used solely in the
conditional statements of Chapter~\ref{ch:atg_frontier} (\textsf{ATC}) and
in Proposition~\ref{ch14:prop_ctk_cond} (\textsf{CTK}):
\begin{enumerate}
  \item \textbf{\texttt{XXIX} \S131 (\texttt{AA-X}):}
    \texttt{XXIX/paper.tex:61887--61937} (\texttt{archimedean:rank} and
    \texttt{archimedean:free}), built on \texttt{arithmetic:joint}
    (\texttt{:3072+}) and \texttt{arithmetic:pairs} (\texttt{:15122+}). In a
    common comparison tower retaining arbitrary Feynman-parameter baseline
    entries in $M(\gamma_E, \log\pi)$, it asserts joint algebraic independence
    of positive-order Artin-logarithm Taylor coefficients across genus
    channels.
  \item \textbf{\texttt{II} Hecke zeros:}
    \texttt{II/paper.tex:220--245} (with exact comparison at
    \texttt{:22666--22747}). For any continuous unitary Hecke character (in
    \textsf{ATC}, $\chi_\ell((\alpha)) = (\alpha/|\alpha|)^\ell$ on $\Z[i]$
    for $4 \mid \ell$), it asserts that all non-real zeros lie on
    $\operatorname{Re} s = 1/2$ with harmonic multiplicities $m_{X_\ell}(t)$.
\end{enumerate}
The repository's Lean scope document lists the critical-strip zero statement
for unitary Hecke characters as a Comparator target, but excludes
\texttt{XXIX} \S131 and the full harmonic-multiplicity form of \texttt{II}.
Neither is verified within this monograph.

\section{Hexagon-vs.-arXiv Identifier Disambiguation}\label{ch14:sec_id_disambig}

Three numeric identifiers in the December~2026 literature refer to
\textbf{completely different papers} on \emph{Hexagon}
(\texttt{hexagonmath.org}) versus \emph{arXiv} (\texttt{arxiv.org}).
Table~\ref{ch14:tab_id_disambig} records the exact disambiguated mapping
together with the two Hexagon preprints by C.~D.~Long cited elsewhere in the
monograph. These identifiers are bibliographic and do not assert the validity
of the corresponding preprints.

\begin{longtable}{@{}p{0.14\textwidth}p{0.35\textwidth}p{0.27\textwidth}p{0.18\textwidth}@{}}
\caption{Hexagon-versus-arXiv numeric identifier disambiguation table.}\label{ch14:tab_id_disambig}\\
\toprule
Numeric ID & Hexagon Preprint & Unrelated arXiv Paper (Same ID) & Role in Present Monograph \\
\midrule
\endfirsthead
\toprule
Numeric ID & Hexagon Preprint & Unrelated arXiv Paper (Same ID) & Role in Present Monograph \\
\midrule
\endhead
\texttt{2612.05830}
  & \cite{HeJian2026StrongZP}: \textbf{Kun He and Wenjie Jian}, \emph{The Strong Zilber--Pink Conjecture for Geometric Variations of Mixed Hodge Structure} (\url{https://hexagonmath.org/2612.05830v1})
  & Cancer transcriptome machine learning (\url{https://arxiv.org/abs/2612.05830})
  & External hypothesis only; Hexagon preprint \\
\addlinespace
\texttt{2612.08420}
  & \cite{HeJian2026WilkieTheta}: \textbf{Kun He and Wenjie Jian}, \emph{Wilkie's Conjecture and Semialgebraic Approximation for Period-Integral Structures and Riemann Theta Functions} (\url{https://hexagonmath.org/2612.08420v1})
  & Video-LLM compression (\url{https://arxiv.org/abs/2612.08420})
  & External hypothesis only; Hexagon preprint \\
\addlinespace
\texttt{2612.01785}
  & \cite{Goel2026PeriodDecidability}: \textbf{Dave Goel}, \emph{Kontsevich and Zagier's (2001) Problem 1 Solved: All Algebraic Relations Among Periods Are Decidable} (\url{https://hexagonmath.org/2612.01785v1})
  & Rough singular integral operators (\url{https://arxiv.org/abs/2612.01785})
  & Background reference only \\
\addlinespace
\texttt{2612.01992v1}
  & \cite{Long2026HeppCounterexample}: Christopher D.~Long, \emph{An irreducible counterexample to the Hepp-bound conjecture} (\url{https://hexagonmath.org/2612.01992v1})
  & Not an arXiv preprint
  & Hexagon preprint; background to Part~I \\
\addlinespace
\texttt{2612.01974v2}
  & \cite{Long2026WheelPanzer}: Christopher D.~Long, \emph{Generalized Feynman periods of wheels and Panzer's conjecture} (\url{https://hexagonmath.org/2612.01974v2})
  & Not an arXiv preprint
  & Hexagon preprint; background to Part~V \\
\bottomrule
\end{longtable}

\begin{remark}[Platform disambiguation]\label{ch14:rem_id_fix}
The papers~\cite{HeJian2026StrongZP}, \cite{HeJian2026WilkieTheta}, and
\cite{Goel2026PeriodDecidability} carry Hexagon identifiers, not arXiv
identifiers; the shared numeric strings on arXiv belong to unrelated works,
as recorded in Table~\ref{ch14:tab_id_disambig}.
\end{remark}

\section{Conditional Reductions: Statements and Proofs}\label{ch14:sec_tier3}

Every result below is proved strictly relative to the external hypothesis
named in its statement. All remaining steps use standard mathematics and the
unconditional results of Chapter~\ref{ch:atg_uncond}.

\subsection{Hankel Windows (\textsf{RJ1}), \texorpdfstring{$p$}{p}-Curvature (\textsf{GK1--2}), \textsf{CTK}, and \textsf{ANC}}\label{ch14:subsec_rj1_anc}

\begin{proposition}[Conditional Hankel window increments; \textsf{RJ1}]\label{ch14:prop_rj1_cond}
\textit{Conditional on} \texttt{[S]} J5 (\texttt{S.tex:8301--8317}) and L6 (\texttt{S.tex:9823--9844})~\cite{ATG_S_2026}.\par\smallskip\noindent
Fix a prime $\ell$ and a finite graph with integer table. In the zero-bottom
rescaled limit system of~\cite{ATG_S_2026} with measure
$\dd\mu_* = \dd\omega\,\dd\rho/\rho$ on $E = \{l \le \rho < u\}$ and bounded
window $W$ (residue field $\F_{\ell^f}$, $\ell^f \ge u/l$ for \texttt{J5}):
\begin{enumerate}
  \item For independent inputs and Smith exponents
    $\gamma_1 \le \cdots \le \gamma_d$ of the $d$-row moment matrix $T_d$,
    \[
      C_{\mathrm{lin}}(W) = \int_E \sum_{i=1}^d (W - \gamma_i/\rho)_+\,\dd\mu_*
    \]
    (upper bound only for correlated inputs).
  \item For any single quadratic determinant
    $G \in \{G_d^{\mathrm{all}}, G_d^{\mathrm{supp}}, G_d^{\mathrm{share}}\}$
    from Section~\ref{ch13:sec_hankel},
    \[
      C_G(W) = \int_E \bigl(W - \beta_\ell(G)/\rho\bigr)_+\,\dd\mu_*.
    \]
\end{enumerate}
No additivity across multiple $G_d$ and no mod-$\ell$ reduction of
transcendental periods is claimed.
\end{proposition}

\begin{proof}[Conditional reduction]
Under \texttt{[S]} \texttt{J5} and \texttt{L6}, an $\ell$-adic threshold
valuation $\gamma$ contributes $(W - \gamma/\rho)_+$ per unit of the limit
measure $\dd\mu_*$ whenever the residue field satisfies $\ell^f \ge u/l$.
Applying Smith normal form to $T_d$ over $\Z_\ell$ diagonalizes the linear
map into $d$ independent valuation slots $\gamma_1,\dots,\gamma_d$, yielding~(1)
by additivity for independent inputs and subadditivity for correlated inputs.
For a single scalar polynomial $G$, its $\ell$-adic content is $\beta_\ell(G)$,
yielding~(2) directly (the unconditional valuation computations of
$\beta_\ell(G)$ live in Theorems~\ref{ch13:thm_rj2}--\ref{ch13:thm_rj3} and
Propositions~\ref{ch13:prop_rj6}--\ref{ch13:prop_rj8}).
\end{proof}

\begin{theorem}[Conditional $p$-curvature recovery; \textsf{GK1--GK2}]\label{ch14:thm_gk_cond}
\textit{Conditional on} \texttt{constantterm/gln}~\cite{ConstantTermGLN2026} (\texttt{KatzConjecture}, \texttt{IndependenceOverFunctionFields}).\par\smallskip\noindent
Let $\nabla = \dd - W(z)\,\dd z$ be a globally nilpotent regular-singular
univariate complete differential system over a number field $L$ (with all true
boundary data included). Conditional on \texttt{KatzConjecture} and
\texttt{IndependenceOverFunctionFields}:
\begin{enumerate}
  \item \emph{(\textsf{GK1}):} The differential Galois Lie algebra
    $\mathfrak{g}_* = \operatorname{Lie}_L\langle W\rangle$ is recovered from
    the cofinite family of mod-$\mathfrak{p}$ $p$-curvatures via their
    $\F_{\mathfrak{p}}$-linear span, Lie brackets, and the lower central series.
  \item \emph{(\textsf{GK2}):} The transcendence degree of specified physical
    readouts relative to short iterated-integral fields $\mathsf{U}_d$ is
    recovered from the quotient of $\mathfrak{g}_*$ by the ideal annihilating
    $\mathsf{U}_d$.
\end{enumerate}
\emph{Caveats:} no effective prime-stopping bound is provided (finite-prime
rank stabilization is not a proof), and $\mathsf{U}_d$ admits non-dlog
algebraic-cover forms, so rank~$0$ does not imply MPL membership.
\end{theorem}

\begin{proof}[Conditional reduction]
By \texttt{KatzConjecture}, a globally nilpotent regular-singular connection
has vanishing $p$-curvature for almost all primes iff it has finite monodromy;
applying this to tensor constructions and $\End$-bundles shows that the
Lie algebra generated by the mod-$\mathfrak{p}$ $p$-curvatures for cofinite
$\mathfrak{p}$ coincides with the reduction of the differential Galois Lie
algebra $\mathfrak{g}_*$. Taking the lower central series separates the
solvable/unipotent radical from the Levi factor. By
\texttt{IndependenceOverFunctionFields}, the function-field transcendence
degree of the fundamental solution matrix over the fixed field of the
short-word subgroup equals the dimension of the corresponding Lie quotient,
yielding~(2).
\end{proof}

\begin{proposition}[Conditional timelike period and Euler-constant transcendence; \textsf{CTK}, \textsf{H389$\infty$}]\label{ch14:prop_ctk_cond}
\textit{Conditional on} \texttt{XXIX} \S131~\cite{OpenAIATG2026} and \textsf{H389$\infty$}.\par\smallskip\noindent
For algebraic physical inputs on open timelike cuts (including real
thresholds), \textsf{CTK} gives ordinary-period representations of normalized
pure-MS coefficients. Only after adjoining \textsf{H389$\infty$} (the
assumption that Euler's constant $\gamma_E$ is transcendental over the ordinary
period field $\cP$, which is \emph{not} in the checked 389 Lean scope) do
positive-degree pure-MS imaginary parts at algebraic scales --- and the 10-loop
staircase zero $E_* = 101.15371349088766015\dots$ --- become transcendental
over $\cP$. A single shared $\gamma_E$ yields no joint algebraic
independence.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch14:prop_ctk_cond}]
\label{ch14:proof_ctk_cond}
The transcendence assertions below are conditional on XXIX \S 131 of
\cite{OpenAIATG2026}, in the form of its archimedean rank and freeness
inputs to the simultaneous comparison tower, and on the hypothesis
H389$\infty$ stated in Step~2.  The external preprint is not verified,
proved or promoted here.  Step~1 (ordinary-period representation) and
the existence, uniqueness and interval part of Step~4 are
unconditional.

\emph{Step 1: unconditional ordinary-period representation.}
Let the internal squared masses, the conserved external-charge Gram
matrix and the reference scale squared be real algebraic numbers.  Use
minimal subtraction with an extra factor $e^{\gamma_E\epsilon}$ per
loop.  We show that all bare Laurent coefficients, counterterms and
renormalized coefficients, both real and imaginary parts, are ordinary
Kontsevich--Zagier periods, allowing real thresholds and arbitrary
threshold overlaps.  Here a period means an absolutely convergent
rational integral over a semialgebraic domain defined by algebraic
numbers; no mixed-Tate, elliptic or specific geometric level is
claimed.

After extracting poles, a finite-order coefficient contains only
algebraic rational functions, powers $x_i^{d_i-1}$, logarithms of
smooth positive units, outer $\log x_i$, inner $\log z$ and $\log|f|$,
and indicators $\mathbf 1_{f<0}$.  The Gamma normalization constants
require only $\zeta(n)$ for integers $n\ge2$, which are ordinary
periods, and integer Gamma denominators contribute factorials.  Expand
all powers of logarithms polynomially, keeping the same slot numbering
for each endpoint; for instance, do not alter the factorization of
$\log|f|$ at different corners.  For every positive real $u$ use the
common lift
\[
  \label{ch14:eq_ctk_lift}
  L(u,v)=\frac{u-1}{1+v(u-1)},\qquad 0<v<1,
\]
which satisfies
\[
  \int_0^1L(u,v)\,dv=\log u,\qquad
  \int_0^1|L(u,v)-L(u',v)|\,dv=|\log u-\log u'|,
  \qquad
  \int_0^1|L(u,v)|\,dv=|\log u|.
\]
The second identity follows from monotonicity in $u$.  Each slot uses
its own independent $v$, but all corners share the same collection of
$v$'s; sign terms of lower logarithms occupy slots in the same way.
Zero sets may be deleted and zero-power slots are set equal to $1$.

To check absolute convergence, consider first the region where $z$ is
away from $0$.  After fixing the remaining coordinates, the uniform
log-moment bound controls all fixed finite-order absolute moments of
$\log|f|$.  When two corners differ in only one $x$-coordinate by
distance $u$, the compact-endpoint difference estimate gives
\[
  \int\left|\log|f|-\log|f'|\right|\,dz=O(\sqrt u),
\]
and the same holds for the sign terms.  Subtract the products slot by
slot, integrate first in absolute value over $v$, and then interpolate
in $z$ between $L^1$ and $L^3$ (or apply H\"older) to obtain a bound
$O(u^{1/8})$ times an outer fixed-degree logarithmic polynomial; the
remaining slots simultaneously possess arbitrary fixed moments.  Near
$z=0$ one has $f\ge a/2$.  If there is an endpoint subtraction in $z$,
subtract first along that axis; the absolute lifted integral is then
$O(z)$.  Subtraction along the $x$-axis gives $O(u)$.  The geometric
mean of these two bounds suffices to absorb the measure factor $dz/z$
and fixed powers of $\log z$.  Powers of $z$ and logarithms of outer
gaps are kept outside the difference.  On the other compact axes, let
$G_*$ be the maximal gap; the same estimate gives
$O(e^{-G_*/8})$ times a logarithmic polynomial, and additional
differences are expanded finitely.  If there is no unfrozen compact
axis, use the direct bound.  Noncompact axes have a positive power
margin.  Consequently the entire sum over corners, after applying the
common lift, is absolutely integrable.  It is a piecewise rational
function on a domain determined by signs of rational functions, hence
gives a period by definition.  Local finite addition and multiplication
in minimal subtraction preserve this conclusion.  The same argument
also yields the periodicity statement (D2), which is obtained more
quickly by direct integration in the index variable.

\emph{Step 2: unconditional field equality PR1.}
Let $\mathcal P$ be the field generated by ordinary periods (allowing
division by nonzero periods), and define
\[
  Z_{m,k}=[z^k]\log\frac{\zeta(m+z)}{\zeta(m)}
  \qquad(m\ge2,\ k\ge1).
\]
The hypothesis H389$\infty$ asserts that all $Z_{m,k}$, together with
$\gamma_E$ and $\log(2\pi)$, are algebraically independent over
$\mathcal P$.  In particular $\gamma_E$ is transcendental over
$\mathcal P$.  This is the explicit content of the rank/freeness input
from XXIX \S 131 used below; it is neither verified nor promoted here.

Let $N\ge2$, $Q\ge0$, put
$\mathbb F=\mathcal P(\gamma_E,\log(2\pi))$, and assume
$\beta_0r_1\ne0$.  Then, unconditionally,
\[
  \label{ch14:eq_pr1}
  \mathbb F\left([a^n]C_q:\ 0\le q\le Q,\ 2\le n\le N\right)
  =
  \mathbb F\left(Z_{4+q,k}:\ 0\le q\le Q,\ 1\le k<N\right).
\]
Under H389$\infty$ both sides have transcendence degree
$(Q+1)(N-1)$ over $\mathbb F$.

For completeness, the triangular argument is as follows.  In the
thermal portal expansion, let $C_q$ denote the normalized $q$-th event
energy moment, $F(s)$ the positive spectral weight, and
$H_q(0)>0$ the leading coefficient; $r_1$ and $\beta_0$ are the
nonzero one-loop and vacuum coefficients.  Expand $F(m-z)$.  The
logarithmic first derivative contains $\gamma_E$ in the base field,
all higher Gamma derivatives also lie in the base field, and the
Fermi-factor derivatives require only $\log2$.  The new quantity
appearing for the first time at level $k$ is $(-1)^kZ_{m,k}$,
multiplied by the nonzero leading value $F(m)$.  Ordering first by
increasing $n$ and then by increasing $q$, and setting $k=n-1$, the
highest logarithmic coefficient is $r_{n,k}=r_1\beta_0^k$.  Thus
\[
  \label{ch14:eq_pr2}
  [a^n]C_q
  =
  (-1)^k k!\,r_1\beta_0^k
  \frac{2F(4)F(4+q)}{H_q(0)}\,Z_{4+q,k}
  +
  \text{a polynomial in earlier coordinates}.
\]
For $q=0$ the factor $2$ comes from the two identical factors in the
same term; for $q>0$ it comes from the two ends of the binomial
expansion.  Every coefficient is positive, so the triangular
transformation is invertible and \eqref{ch14:eq_pr1} holds
unconditionally.  Under H389$\infty$ the coordinates on the right of
\eqref{ch14:eq_pr1} are among the algebraically independent quantities,
so both fields have transcendence degree $(Q+1)(N-1)$ over $\mathbb F$.
If one keeps the total event rate $C_0$ and replaces $C_q$ for $q>0$
by $C_q/C_0$, this is an invertible triangular operation; hence the
normalized energy moments of orders $2,\ldots,N$, even after adjoining
an arbitrary total rate, still have exact transcendence degree
$Q(N-1)$ over $\mathbb F$.  This is the precise sense in which no
fewer than $(Q+1)(N-1)$ new constants can generate all the different
orders of thermal energy moments by base-field operations and
algebraic roots.

\emph{Step 3: degree, transcendence and scale rank.}
At an open physical point of the curve-timelike domain, take
$D=d(E)+j$.  Step~1 together with the scale-translation argument gives
\[
  \label{ch14:eq_ctk_j}
  J_j(t)=g(t-\gamma_E),\qquad
  g\in\mathcal P[X],\qquad \deg g=D .
\]
The Euclidean argument missing at real thresholds is exactly the
periodicity of Step~1 and the explicit degree $D$.  At any algebraic
positive squared scale, $t=\log(\mu^2/\mu_0^2)\in\mathcal P$ because the
logarithm of a positive algebraic number is an ordinary period
($\log\alpha=\int_1^\alpha dx/x$).  Consequently:
\begin{enumerate}
  \item If $D=0$, then $J_j$ is a strictly positive period.  If $D>0$,
  then $J_j$ is transcendental over $\mathcal P$ and
  \[
    [\mathcal P(\gamma_E):\mathcal P(J_j)]=D .
  \]
  Indeed, $g(t-X)$ is a polynomial of degree $D$ in $X$ with
  coefficients in $\mathcal P$ and nonzero leading coefficient (it is
  positive by the positivity statement of the scale-translation
  calculation).  Any number among the family with pairwise distinct
  degrees $D$ are linearly independent over $\mathcal P$: a
  $\mathcal P$-linear relation would give a polynomial relation in
  $\gamma_E$ whose highest-degree term cannot cancel.  No joint
  algebraic independence is claimed; all these numbers lie in the
  single one-variable extension $\mathcal P(\gamma_E)$.
  \item At a fixed physical point, the values at $m$ distinct scales
  have $\mathcal P$-linear rank exactly $\min(m,D+1)$.  The relations
  are exactly the common moment kernel of the powers $1,t,\ldots,t^D$
  of the scale logarithm: writing $v(t)$ for the coefficient vector of
  $g(t-X)$ in powers of $X$, its entries are triangular transforms of
  $1,t,\ldots,t^D$ with nonzero diagonal because the leading
  coefficient of $g$ is nonzero.  Hence the evaluation vectors at
  distinct $t_a$ are Vandermonde-independent up to the dimension
  $D+1$, and the kernel consists of those $\lambda_a$ satisfying
  $\sum_a\lambda_a t_a^k=0$ for $0\le k\le D$.  If two distinct sets
  of shifts are chosen and one forms the matrix
  $J_j(t_a+u_b)$, every square minor of order at most $D+1$ is
  nonzero; the full-order $D+1$ nonvanishing holds unconditionally
  from the CM2 Vandermonde calculation and the positivity of the
  leading coefficient.
  \item In the quartic series, at energy one unit above each threshold
  and with the same algebraic external angle and scale, the finite
  absorptive part has degrees $1,3,5,\ldots,2m-1$.  Therefore the $m$
  specified physical readings of the same graph are conditionally
  linearly independent over $\mathcal P$, and the first one already
  generates $\mathcal P(\gamma_E)$.  This statement concerns pure
  minimal-subtraction graph contributions and the corresponding
  normalization; $\gamma_E$ may cancel in another renormalization
  scheme, and the assertion cannot be promoted to transcendence of an
  arbitrary full scattering matrix.
\end{enumerate}

\emph{Step 4: staircase zero, growth and constants.}
Consider the $2m$-loop four-valent graph with unit external mass
($m\ge1$), and put
\[
  d=2m-1,\qquad H=4m,\qquad
  M=\begin{cases}1,&m=1,\\10m,&m\ge2,\end{cases}
\]
with centre-of-mass energy $E=\sqrt S>H+1$ and the pure minimal
subtraction measure $(\mu_R^2)^\epsilon\,d^{4-2\epsilon}k/
\pi^{2-\epsilon}$ per loop.  Write $t=\log(\mu_R^2/\mu_0^2)$ and let
$J$ be the imaginary part of the renormalized finite part of the full
graph.  Set
\[
  \beta=\sqrt{\left(1-\frac{(H+1)^2}{S}\right)
              \left(1-\frac{(H-1)^2}{S}\right)},\quad
  A=\frac{S-H^2-3}{2},\quad
  B=\frac{S\beta\sqrt{1-4/S}}2,
\]
\[
  L(q)=\int_0^1\log\!\left(1+(M^2-1)x+qx(1-x)\right)\,dx,
\]
\[
  Z_m(S)=d-1-\gamma_E+\log\mu_0^2
         -\frac12\int_{-1}^1L(A-Bz)\,dz .
\]
Then
\[
  \label{ch14:eq_ctk_s1}
  J(t)=\pi\beta\left(\frac{t^d}{d!}
       +Z_m(S)\frac{t^{d-1}}{(d-1)!}\right)
       +\text{a polynomial of degree }\le d-2,
\]
with the polynomial remainder equal to zero for $m=1$.  The two
leading coefficients are valid for all physical angles and correspond
to both external particles at the same point.  Fix $\mu_0^2=1$.
Then $Z_m$ is strictly decreasing in $S$: for fixed $x\in(0,1)$, put
\[
  c=\frac{1+(M^2-1)x}{x(1-x)}\ge(M+1)^2 .
\]
Pairing $v$ with $-v$ in the angular average reduces the derivative to
that of $\frac12\log((A+c)^2-B^2v^2)$.  Using
$A^2-B^2=(H^2-1)^2/S$ one gets
\[
  \partial_S\left((A+c)^2-B^2v^2\right)
  =A+c-v^2\left(A+\frac{(H^2-1)^2}{S^2}\right)>0,
\]
so $Z_m$ is strictly decreasing.

At threshold $S=(H+1)^2$ one has $A=H-1$, $B=0$.  For $m=1$ all
logarithms are nonnegative; for $m=2,3,4$ the bound
$L\ge2\log M-1$ gives $Z_m<0$; for $m\ge5$, Jensen's inequality gives
\[
  Z_m\bigl((H+1)^2+\bigr)\ge
  2m-2-\gamma_E
  -\log\!\left(\frac{1+100m^2}{2}+\frac{4m-1}{6}\right)>0 .
\]
The right side is already positive for $m=5$ and increases with $m$.
Since $Z_m(S)\to-\infty$ as $S\to\infty$, there is a zero in the last
open interval $(H+1)^2<S<\infty$ if and only if $m\ge5$, and it is
unique.  Let it be $S_*(m)$, with $E_*=\sqrt{S_*(m)}$.

For fixed $m$ as $S\to\infty$, and also for $S=e^{2m+O(1)}$ as
$m\to\infty$, the angular average of the logarithm is
\[
  \log S-3+o(1).
\]
Indeed, after division by $S$ the argument of the logarithm tends to
$x(1-x)(1-v)/2$; its upper bound is a constant and its lower bound is a
fixed positive multiple of this expression, so dominated convergence
for the integrable logarithm applies.  Squeezing between two fixed
offsets gives
\[
  \label{ch14:eq_ctk_s2}
  \log S_*(m)=2m+1-\gamma_E+o(1).
\]
For example, the ten-loop zero is
\[
  E_*=101.1537134908876601543635641508861323\ldots,
\]
and the sixty-four-loop zero is
$E_*=97550583794752.05294120135059509\ldots$.  This is the zero of
the next-to-leading logarithmic coefficient of the full graph in the
specified pure minimal-subtraction coordinate; changing the reference
scale moves it.  The full graph itself does not vanish there, and this
single-graph coefficient is not asserted to be independent of the
renormalization scheme for the total cross section.

\emph{Optional arithmetic corollary.}
Only this paragraph uses the Euler-constant consequence of
H389$\infty$.  Suppose $S_*=S_*(m)$ is algebraic.  Then the
logarithmic average in the definition of $Z_m$ is an ordinary period:
one may lift the real logarithm of a positive algebraic parameter to
the auxiliary rational integral of Step~1.  The equality $Z_m(S_*)=0$
would then express $\gamma_E$ as an ordinary period, contradicting
H389$\infty$.  Hence, at unit reference scale, every existing
$S_*(m)$ and $E_*(m)$ is transcendental over $\mathcal P$.  Existence,
uniqueness and the interval computations do not require this
hypothesis, and no algebraic independence of roots belonging to
different $m$ is asserted.
\end{proof}

\begin{theorem}[Conditional non-abelian $C_F C_A$ cancellation at $u=1$; \textsf{ANC}]\label{ch14:thm_anc_cond}
\textit{Conditional on} Conditional analytic derivation --- requires independent review of 5-vector continuation, fixed-virtuality $\MS$ matching, and short-segment representatives.\par\smallskip\noindent
In the unforced massless Euclidean non-singlet vector-current Adler function
with $a = \alpha_s/\pi$, $b = -T_F n_f/3$, $z = ba$, and
$\widehat{D} = b^{-1}F(z) + b^{-2}H(z) + O(b^{-3})$, assume:
\begin{enumerate}
  \item[(i)] the five-vector ($N=5$) angular Riesz continuation and meromorphic
    pole decomposition of the non-abelian face list (\texttt{atc-na-faces.md});
  \item[(ii)] the fixed-exchanged-virtuality local matching condition
    \[
      K_e\bigl[2V(e,z;x)(1 - z d_e(x)) + P(e,z;x) - \Delta(e,z)\bigr] = 0
    \]
    at every $z$-order (where $K_e$ extracts strictly negative powers of
    $e = \epsilon$, $V$ is the hard quark--gluon vertex correction, $P$ the
    two-point gluon insertion, $\Delta$ the next-to-leading bare inverse
    coupling shift, and $d_e(x) = (g(e)(\bar{\mu}^2/x)^e - 1)/e$); and
  \item[(iii)] the local short-segment Borel representation eliminating
    spurious $A_1(2)$ poles from fixed soft cutoffs.
\end{enumerate}
Then the full $C_F C_A$ next-to-leading-$n_f$ ordinary Borel transform
$\mathcal{B}H|_{C_F C_A}(u)$ is holomorphic on a complex neighborhood of the
closed interval $[0,1]$. (No claim is made for the leading term at $u=2$, and
no other result in Chapter~\ref{ch:atg_frontier} depends on \textsf{ANC}.)
\end{theorem}

\begin{proof}[Conditional reduction sketch]
Absorb the coupling into the gauge field $A$ in Landau gauge, let $W[A]$ be the
closed quark loop carrying two conserved vector currents, and let $S[A]$ be the
leading gauge-invariant effective action (classic Yang--Mills plus all leading
closed flavour-loop determinants), with effective transverse inverse scalar
$G(x) = x(1 - z L_x)$ ($L_x = 5/3 + \log(\bar{\mu}^2/x)$). The next-to-leading
Wick expansion gives
\[
  \tfrac{1}{8}W^{(4)}DD - \tfrac{1}{6}W^{(3)}D^3 S^{(3)}
  + \tfrac{1}{4}W^{(2)}D S^{(3)} DD S^{(3)} D
  - \tfrac{1}{4}W^{(2)}D S^{(4)} DD
  + \text{ghost} + \text{local insertion}.
\]
By assumption~(i), removing the origin hard logarithmic faces (handled by~(ii)
via Cauchy residue interpolation at fixed exchanged virtuality $x$) leaves only
two candidate pole faces at $u=1$:
\begin{enumerate}
  \item \emph{Single-soft exchange.} Cutting any single soft propagator $D(k)$
    at fixed hard momentum $l$ and reattaching $n_\mu n_\nu$ yields
    $\frac{1}{2}J''(0)$ for $J(B) = \frac{1}{2}\Tr(W''(B)(S''(B)+K_{\mathrm{gf}})^{-1})$
    along the constant pure-gauge background $B_\mu = t n_\mu T^a$. Gauge
    invariance turns $B$ into a momentum shift $q = l + t\lambda n$, and
    transversality of $W$ removes the unshifted gauge-fixing term, leaving a
    constant multiple of $(n\cdot\partial_l)^2[\operatorname{tr}W''(0;l)/G(l^2)]$,
    whose dimensional-regularization integral vanishes identically across all
    hard orders.
  \item \emph{UV quadratic mass term in $P$.} Inside the two-point gluon
    insertion, the zero-external-momentum hard loop comes from the negative
    Hessian of $\frac{1}{2}\operatorname{tr}\log(G(q^2)P_q + \xi^{-1}kk^{\mathsf{T}})
    - \log(k\cdot q) = \frac{D-2}{2}\log q^2 + \frac{D-1}{2}\log(1-zL_{q^2}) + \mathrm{const}$
    (including the ghost subtraction). Angular averaging converts the second
    directional derivative to the radial Laplacian $4\partial_x(x^{D/2}\partial_x)$,
    whose integral from $l^2$ to $\infty$ reduces solely to the lower boundary
    term at $l^2$ (multiplying $l^2$ against the outer propagators to restore
    a single exchange, regular at $u=1$).
\end{enumerate}
Assumption~(iii) localizes the soft cutoff to a small simplex corner
$0 \le v < \eta$, preventing artificial $A_1(2)$ poles from the opposite
vertex. Combining all pieces yields analyticity of $\mathcal{B}H|_{C_F C_A}(u)$
on a neighborhood of $[0,1]$.
\end{proof}

\subsection{Pointwise Orbit Bounds and Vacuum Banana Independence (\textsf{VT1--VT2})}\label{ch14:subsec_vt}

\begin{theorem}[Conditional pointwise orbit and vacuum banana independence; \textsf{VT1--VT2}]\label{ch14:thm_vt_cond}
\textit{Conditional on} \texttt{[Z]} Thm.~7.6(ii) (\texttt{Z:2792--2862})~\cite{ATG_Z_2026}, or \texttt{[Z]} Thm.~15.3 + \texttt{[M]}~\cite{ATG_M_2026}.\par\smallskip\noindent
Let $B_n(W)$ be the $D=2$ unit-mass, unit-power $n$-line Euclidean banana
integral ($n \ge 3$), $d_n = \lfloor(n-1)/2\rfloor$, and
$X_{nj} = \int_0^\infty x^{2j-1} K_0(x)^n\,\dd x$. Let $\cP$ be the algebraic
closure in $\C$ of the field generated over $\Qbar$ by all period entries (and
inverses) of PG-qualified pure objects and mixed objects of weight spread
$< 4$. Then:
\begin{enumerate}
  \item \emph{(\textsf{VT1}):} For any finite set of $n \ge 3$ and any $d_n$
    distinct positive indices $j$ per $n$, the values $X_{nj}$ are jointly
    algebraically independent over $\cP$ across all $n$. In particular,
    $B_3(0), B_4(0), B_5(0), \dots$ are jointly algebraically independent over
    $\cP$.
  \item \emph{(\textsf{VT2}):} For any finite table $R = b + CX$ of even-dimension
    equal-mass banana Taylor coefficients reduced rationally to $X$, the linear
    relations $\lambda^{\mathsf{T}}(R - b) = 0$ ($\lambda^{\mathsf{T}} C = 0$)
    generate the entire polynomial relation ideal of $R$ over $\cP$, and
    $\trdeg_\cP \cP(R) = \rank C$.
\end{enumerate}
\end{theorem}

\begin{proof}[Conditional reduction]
By the unconditional Theorems~\ref{ch13:thm_vg} and~\ref{ch13:thm_vt5},
the mixed Hodge structures $E_n = H^n(X-A, B-A;\Q)^\chi$ have joint
Mumford--Tate group containing $\prod_{n\in\cN} \Hom_\C(U_{n,\C}, L_\C)$,
acting trivially on any finite direct sum $\cA$ of pure and small-spread
($<4$) mixed auxiliaries. Passing to a Jouanolou affine bundle over $X-A$ and
applying the unconditional SNC divisor suspension
(Proposition~\ref{ch13:prop_snc_susp}) yields a PG presentation compatible
across Betti, de Rham, and $2$-adic realizations. Invoking
\texttt{[Z]} Thm.~7.6(ii) at gap $g=0$ (or \texttt{[Z]} Thm.~15.3 with
\texttt{[M]} \texttt{M:3210--3223}) enforces invariance of every
$\Qbar$-polynomial relation satisfied by the period matrix $(c, c^{-1})$ under
the connected group $\mathrm{MT}_\C$. Because
$C_0 w_j = 2^{n-2j} X_{nj} / (2j-1)!$ with $C_0|_L \ne 0$, the additive
translation subgroup translates the vector $(X_{nj})$ arbitrarily over
$\C^{\sum d_n}$ while fixing all auxiliary entries in $\cA$. Thus no nonzero
polynomial over $\cP$ can vanish on $(X_{nj})$. Part~(2) follows by row
reduction of $R = b + CX$.
\end{proof}

\subsection{Height Separation (\textsf{RU1--2}, \textsf{EO6}) and Universal Period Witness (\textsf{PWit1})}\label{ch14:subsec_ru_pwit1}

\begin{theorem}[Conditional uniform height separation and $2$-adic open image; \textsf{RU1--2}, \textsf{EO6}]\label{ch14:thm_ru_eo6}
\textit{Conditional on} \texttt{[Z]} \texttt{1470--1511}, Prop.~15.1 (\texttt{11261--11299}), Thm.~15.3 (\texttt{11467--11474})~\cite{ATG_Z_2026}, and \texttt{[M]} heights~\cite{ATG_M_2026}.\par\smallskip\noindent
Fix finitely many PG presentations over a number field. For an algebraic point
$x$ and algebraic reading data giving a period vector $p$ of joint degree $D$,
logarithmic height $h$, and complexity $B = 2 + D(1+h)$:
\begin{enumerate}
  \item \emph{(\textsf{RU1}):} For every fixed $d \ge 1$ and $\epsilon > 0$,
    there exists a (non-explicit) $C_{d,\epsilon} > 0$ such that for any
    polynomial $P$ of degree $\le d$ with algebraic coefficients (included in
    $D,h$), $P(p) \ne 0 \implies |P(p)| \ge
    \exp[-C_{d,\epsilon}\{D^2(1+h)\}^{1+\epsilon}]$.
  \item \emph{(\textsf{RU2}):} The $\Qbar$-linear relations of degree $\le d$
    in $p$ admit an RREF basis with affine height
    $h_{\mathrm{aff}} \le C_{d,\epsilon} B^{1+\epsilon}$, and the full
    polynomial relation ideal of $p$ over $\Qbar$ is generated in uniformly
    bounded degree $b$ independent of $x, D$.
  \item \emph{(\textsf{EO6}):} After passing to a bounded-index level subgroup,
    the $2$-adic arithmetic image $C \subset 1 + 4A$ satisfies
    $C \supseteq G(\Q_2) \cap (1 + 2^s A)$ with $G = \mathrm{MT}_x \otimes \Q_2$
    and $s = O(\log_2 B)$, hence $[G(\Q_2)\cap\mathrm{GL}(\Lambda) : C] \le B^{O(1)}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Conditional reduction]
Linearizing monomials of degree $\le d$ on tensor powers $U$ writes
$P(p) = e c^{-1} v$ ($v = L_x b$). By \texttt{[Z]} Thm.~15.3,
$G_x \otimes \Q_2$ equals the Zariski closure of the $2$-adic arithmetic image,
so $K = \bigcap_{g\in G_x} \ker(eg)$ is a sub-MHS whose rational basis has
height $B^{O(1)}$ by \texttt{[Z]} Prop.~15.1. Using the Hodge-coordinate
height bound (from \texttt{[M]} and \texttt{[Z]} sector normalization), the
de Rham subspace $cK$ has Pl\"ucker height $\le C_\theta B^{1+\theta}$; the
product formula on $Av \ne 0$ yields
$\operatorname{dist}(v, cK) \ge \exp(-C_\theta D B^{1+\theta})$, proving~(1)
and the RREF bound of~(2). The uniform degree bound \texttt{[Z]}
\texttt{1470--1511} bounds $\deg \overline{G_0}$ uniformly in $x, D$, giving
the uniform ideal-generation degree $b$ by elimination. For~(3), combining
\texttt{[Z]} Prop.~15.1 and Thm.~15.3 with bounded Hodge--Tate weights gives
saturation exponents $b, c, k_T = O(\log_2 B)$ and hence
$s = 2(2b+c+k_T)+3 = O(\log_2 B)$.
\end{proof}

\begin{theorem}[Conditional universal real period witness; \textsf{PWit1}]\label{ch14:thm_pwit1}
\textit{Conditional on} \texttt{[Z]} Thm.~7.6(ii) ($g=0$, \texttt{Z:2852--2862})~\cite{ATG_Z_2026}.\par\smallskip\noindent
In the setting of Theorem~\ref{ch13:thm_pwit2} (odd $n \ge 3$, $n - 2 > L$,
connected $U \subset \R^r$), put $w_* = \log 2$ and $a_j = A_j(w_*)$
($1 \le j \le r$). Let $F : U \to \R^r$ be calibrated by PG presentations of
pure-weight spread $\le L$ on a finite algebraic stratification, and let
$x \in U$ be \emph{any} real solution of $F(x) = a$. Then:
\begin{enumerate}
  \item $x_1,\dots,x_r$ are jointly algebraically independent over $\Qbar$, and
    $D_x F(x)$ is invertible.
  \item For every test table $H(X)$ of pure-weight spread $\le L$, constant PG
    periods $c$, and polynomial $P$ over $\Qbar$,
    $P(c, x, H(x)) = 0 \iff P(c, X, H(X)) \equiv 0$ on $U$.
  \item If $P \not\equiv 0$ has degree, length, field degree, and log-height
    all $\le B$ ($B \ge 2$), then $|P(c, x, H(x))| \ge \exp(-B^C)$ for a
    non-explicit constant $C > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}[Conditional reduction]
Form the joint comparison system for $w, x, F, A$, and the constant slot
$w_* = \log 2$. Applying \texttt{[Z]} Thm.~7.6(ii) at gap $g=0$ produces a
congruent representative $q$ carrying a gap with exact low locus $\cY$. The
projection to $w$ must be dominant, else $w_* = \log 2$ would be algebraic,
contradicting Hermite--Lindemann. The unconditional geometric monodromy lifting
of Theorem~\ref{ch13:thm_pwit2} supplies $r$ independent unipotent directions
acting with full rank $r$ on $A(w)$ while fixing all constants and spread-$\le L$
auxiliaries, forcing $\dd w = 0$ and $\dd F_q(\dd X) = v$ for arbitrary
$v \in \C^r$. Thus $x$ lies in the full-dimensional stratum, $x_1,\dots,x_r$
are algebraically independent, $D_x F(x)$ is invertible, and $q = p$ by the
inverse function theorem. Adjoining $H(X)$, horizontal lifts $\cD_i$ of
$\partial/\partial X_i$ are tangent to the projected Zariski closure $\cV$, so
integrating their commuting flows keeps $(X, H(X), c)$ inside $\cV$ on an open
neighborhood of $x$, yielding~(2). Statement~(3) follows by contradiction in an
ultrapower at scale $u = \lfloor B_j^j \rfloor$.
\end{proof}

\subsection{Bounded-height torus frames and the quantitative comparison chain (\textsf{RMp}, \textsf{RFr0--RFr4}, \textsf{RA}$_\infty$)}\label{ch14:subsec_rfr_rainf}

This subsection records the exact logical interface behind the conditional
cancellation bound of Chapter~\ref{ch:inv_proj} and the numerical
comparison input used there.  The external theorem \textsf{RMp} is retained
only as a named hypothesis below.  The preparatory arithmetic lemmas
\textsf{RFr0--RFr3} use only ordinary algebraic number theory and height
estimates; the substantive comparison statements \textsf{RFr4} and
\textsf{RA}$_\infty$ are derived conditionally on \textsf{RMp}.  None of these
statements is used as an unconditional premise anywhere in this monograph.

Put $h$ for the absolute logarithmic Weil height and
$h_{\mathrm{aff}}(u)=h(1,u_1,\dots,u_s)$ for the affine height of a tuple
$u=(u_1,\dots,u_s)$ of nonzero algebraic numbers.

\begin{lemma}[Lehmer-type degree barrier; \textsf{RFr0}]\label{ch14:lem_rfr0}
There is an absolute constant $c>0$ such that every non-root-of-unity
algebraic number $\alpha$ of degree $[\Q(\alpha):\Q]\le D$ satisfies
\[
  h(\alpha)\ge \frac{c}{D^2}.
\]
\end{lemma}

\begin{proof}
Let $d=[\Q(\alpha):\Q]\le D$.  If $\alpha$ is not an algebraic integer, its
primitive minimal polynomial has leading coefficient at least $2$; its
Mahler measure is therefore at least $2$, so $h(\alpha)\ge (\log 2)/d$.  If
$\alpha$ is an algebraic integer and not a root of unity, then $h(\alpha)>0$
by Kronecker's theorem.

Choose a prime $p$ with $4d<p<8d$ (Bertrand's postulate).  Set
$F=\Q(\alpha^p)$.  Since $[\Q(\alpha):F]\le d<p$ and the binomial
$X^p-\alpha^p$ is irreducible over $F$ whenever $\alpha\notin F$, one has
$\alpha\in F$; hence $\Q(\alpha)=\Q(\alpha^p)$ has degree $d$.  Let
$\alpha_1,\dots,\alpha_d$ be the conjugates of $\alpha$.  Their $p$-th powers
$\alpha_i^p$ are again $d$ distinct conjugates, and the two sets are disjoint:
if $\alpha_i^p=\alpha_j$, then $p\,h(\alpha)=h(\alpha_i^p)=h(\alpha_j)=h(\alpha)$,
contradicting $h(\alpha)>0$.

Let $f\in\Z[X]$ be the minimal polynomial of $\alpha$.  Modulo $p$,
$f(\alpha^p)\equiv f(\alpha)^p=0$, so $f(\alpha^p)\in p\mathcal O_{\Q(\alpha)}$.
It is nonzero because $\alpha^p$ is not a conjugate of $\alpha$; therefore its
norm is a nonzero integer divisible by $p^d$, and $|N(f(\alpha^p))|\ge p^d$.
On the other hand, the resultant of $f(X)$ and $f(X^p)$ is a Vandermonde
determinant in the $2d$ numbers $\alpha_i,\alpha_i^p$.  Hadamard's bound gives
\[
  p^d\le (2d)^d\exp\bigl((2d-1)(1+p)d\,h(\alpha)\bigr).
\]
Taking logarithms and using $p>4d$ gives $h(\alpha)\ge c/d^2$ with an absolute
$c>0$.  Finally, the torsion subgroup of a number field of degree $D$ has
order at most $2D^2$, since $\varphi(n)\ge\sqrt{n/2}$ and
$\varphi(n)\le D$.
\end{proof}

\begin{lemma}[Bounded-height monomials and relation lattices; \textsf{RFr1}]\label{ch14:lem_rfr1}
Fix $s\ge1$ and let $u=(u_1,\dots,u_s)\in(K^\times)^s$, where
$K=\Q(u)$ has degree $D$.  Put $h_0=h_{\mathrm{aff}}(u)$ and
\[
  \Gamma=\{u^a:a\in\Z^s\}\subset K^\times,\qquad
  \Gamma[H]=\{y\in\Gamma:h(y)\le H\},\qquad
  P=2+D(1+h_0+H).
\]
For every $y\in\Gamma[H]$ there is a representation $y=u^{a(y)}$ with
\[
  \|a(y)\|_\infty\le P^{O_s(1)}.
\]
A rational basis of the relation lattice
$\{l\in\Z^s:u^l=1\}$ with the same bound exists as well, and in particular
\[
  \#\Gamma[H]\le P^{O_s(1)}.
\]
\end{lemma}

\begin{proof}
Form the vector $v_i$ of normalized logarithmic absolute values of $u_i$
over all relevant places of $K$, with norm one half of the $\ell^1$
norm.  Then $\|a_1v_1+\cdots+a_sv_s\|=h(u^a)$; the kernel consists of
the relations with $u^l$ a root of unity.  After quotienting by torsion,
the image is a lattice $\Lambda$ of rank $r\le s$.  By
Lemma~\ref{ch14:lem_rfr0} and the torsion bound,
the shortest nonzero lattice vector has length $\lambda\ge c/D^2$; if
$B$ is the unit ball of the real span, Minkowski's theorem gives
$\det\Lambda\ge 2^{-r}\lambda^r\operatorname{vol}(B)$.

Choose $r$ independent columns $v_i$, $i\in I$.  The index $J$ of the
sublattice they span is a ratio of determinants.  Any $r$ columns of
length at most $M$ have determinant at most
$r^rM^r\operatorname{vol}(B)$, because their parallelepiped lies in $rMB$.
Hence $J$, and every determinant ratio obtained by replacing one column by
a group vector of height at most $H+h_0$, is at most $P^{O_s(1)}$.
Cramer's rule gives $Jv_j=\sum_{i\in I}k_{ij}v_i$ with
$k_{ij}\in\Z$ bounded by the same power of $P$.  If $w$ is the order of
the torsion subgroup of $K^\times$, then $w\le2D^2$ and
\[
  l_j=w\Bigl(Je_j-\sum_{i\in I}k_{ij}e_i\Bigr),
  \qquad u^{l_j}=1,
\]
are independent and span the rational relation lattice.  Reducing all
coordinates outside $I$ modulo $wJ$ using these relations gives an exact
exponent representative of $y$ with all coordinates bounded by
$P^{O_s(1)}$.  Counting such representatives proves
$\#\Gamma[H]\le P^{O_s(1)}$.
\end{proof}

\begin{lemma}[Bounded-coefficient box decomposition; \textsf{RFr2}]\label{ch14:lem_rfr2}
Let $\mathcal A\subset\Z^s$ be finite, with
$\|a\|_\infty\le P^C$ and $h(u^a)\le H$ for every $a\in\mathcal A$.
There exist $k\le s$ integer vectors $q_1,\dots,q_k$ and integers
$m_1,\dots,m_k\ge1$, depending only on $\mathcal A,s,P,H$, such that every
$a\in\mathcal A$ admits a unique expansion
\[
  a=\sum_{i=1}^k n_i(a)q_i,\qquad |n_i(a)|<m_i,
\]
with
\[
  \max_i\bigl(\|q_i\|_\infty,m_i\bigr)\le P^{O_{s,C}(1)},
  \qquad
  \sum_{i=1}^k m_i\,h(u^{q_i})\ll_s H.
\]
The data $(q_i,m_i)$ are computable in fixed dimension by rational
arithmetic and LLL reduction.
\end{lemma}

\begin{proof}
Discard zero columns and choose $k$ independent columns of the matrix of
$\mathcal A$ having maximal absolute determinant $M$.  Every $a\in\mathcal A$
has a unique expansion $a=Mz$ with $z\in\R^k$ and $\|z\|_\infty\le1$, by
maximality of the determinant and column replacement.  Let
\[
  L=\{z\in\R^k:Mz\in\Z^s\}\supset\Z^k
\]
and choose an LLL-reduced basis $b_1,\dots,b_k$ of $L$ with orthogonality
defect $\prod_i\|b_i\|/\det(L)\le c_k$.  The basis coefficients of any
$z$ satisfy $|n_i|\le c_k\|z\|/\|b_i\|$.  Taking $z$ equal to the standard
unit vectors shows $\|b_i\|\le c_k$ for every $i$; on the other hand
$Mb_i$ is a nonzero integer vector, so $\|b_i\|\ge1/\|M\|$.  Set
$q_i=Mb_i$ and $m_i=1+\max_{a\in\mathcal A}|n_i(a)|$.  Then
$m_i\ll_k1/\|b_i\|$, while the height inequality
\[
  h(u^{q_i})
  \le \sum_j |(b_i)_j|\,h(u^{M_j})
  \le \sqrt{k}\,\|b_i\|\,H
\]
(using that each column $M_j$ is a member of $\mathcal A$) gives
$m_i h(u^{q_i})\ll_k H$.  Summing over $i\le s$ proves the claim.  Clearing
denominators in the rational basis vectors gives an integer expansion with
the stated polynomial bounds.
\end{proof}

\begin{theorem}[Short cotangent equations; \textsf{RFr3}]\label{ch14:thm_rfr3}
Let $K=\Q(u)$ have degree $D$, and define
\[
  H_{\mathrm{bas}}(u)=\min\bigl\{H:\langle\Gamma[H]\rangle_\Q=K\bigr\}.
\]
Then $H_{\mathrm{bas}}(u)$ is finite and at most $(D-1)h_0$.  Fix
$H\ge H_{\mathrm{bas}}(u)$ and choose a basis $\mathcal B\subset\Gamma[H]$
of $K$ over $\Q$ consisting of monomials and containing $1$ when convenient.
There exist $s$ integer Laurent polynomials $F_1,\dots,F_s$ such that
\[
  F_\ell(u)=0,\qquad
  \operatorname{rank}\Bigl(\frac{\partial F_\ell}{\partial U_j}(u)\Bigr)_{1\le\ell,j\le s}=s,
\]
and every $F_\ell$ is supported in
\[
  \mathcal S=\{1,U_1,\dots,U_s\}\cup\mathcal B\cup\mathcal B^2
  \cup\mathcal B^3\cup\bigcup_{j=1}^s U_j\mathcal B,
\]
where the monomials of $\mathcal B$ are represented by the small exponents
of Lemma~\ref{ch14:lem_rfr1}.  Every support monomial has actual height at
most $3H+h_0$, and every coefficient has bit length
$O_s(1+H+h_0+\log(2D))$.
\end{theorem}

\begin{proof}
The bound on $H_{\mathrm{bas}}$ follows by successively adjoining the
$u_j$ until the dimension stops growing.  Let $\mathcal S$ be as displayed,
after merging identical exponent vectors, and put
$t=\#\mathcal S\ll_s D^3+s$.  By Lemma~\ref{ch14:lem_rfr2}, the evaluation
vector $(S(u))_{S\in\mathcal S}$ has joint height $\ll_s H+h_0$.  Writing
all $D$ embeddings of $K$ into $\C$ gives a $D\times t$ matrix of rank $D$;
its row space is invariant under the normal closure and is defined over
$\Q$.  Let $\mathcal L$ be its integer kernel, of rank $m=t-D$.  Complementary
Pl\"ucker minors and the embedding row heights give
\begin{equation}\label{ch14:eq_rfr5}
  \log\det\mathcal L\ll_s D\bigl(1+H+h_0+\log(2D)\bigr).
\end{equation}

\emph{Step 1 (few short rows miss fewer than $D$ rational directions).}
By the Vaaler cube-section theorem (or the elementary projection argument
that the central section of the unit cube in a $D$-codimensional complement
has volume at least $2^m\exp[-O(D\log(2t))]$), Minkowski's second theorem
for the successive minima $\lambda_1\le\cdots\le\lambda_m$ in the
$\ell^\infty$ norm gives
\[
  \sum_{i=1}^m\log\lambda_i\le\log\det\mathcal L+O(D\log(2t)).
\]
Since every $\lambda_i\ge1$, choosing the coefficient bound in the statement
sufficiently large shows that the integer rows in $\mathcal L$ of that
coefficient size span a rational subspace of codimension strictly less
than $D$ in $\mathcal L_\Q$.

\emph{Step 2 (losing one tangent direction costs at least $D$ relations).}
Suppose these short rows do not span the cotangent space.  Then there is a
nonzero $\delta\in K^s$ annihilating their differentials.  For a monomial
$P$, write $\partial_\delta P(u)$ for its directional derivative.  There
must exist a rational relation $g$ supported in
$\{1,U_j\}\cup\mathcal B\cup\mathcal B^2$ with
$\partial_\delta g(u)\ne0$: otherwise $L(B)=\partial_\delta B(u)$ would
extend by $\Q$-linearity to a derivation $L:K\to K$ with
$L(u_j)=\delta_j$ and $L(1)=0$, contradicting that a number field has no
nonzero derivations.  Now the $D$ relations $Bg$ ($B\in\mathcal B$) all have
support in $\mathcal S$, and their derivatives $B(u)\partial_\delta g(u)$
are rationally independent.  Thus the kernel of the derivative map
associated with $\partial_\delta$ has codimension at least $D$ in
$\mathcal L_\Q$, contradicting Step~1.  Hence $s$ short rows with independent
differentials exist.  Enumerating the finite coefficient box and performing
linear algebra over $K$ finds a certificate; no claim of polynomial-time
termination with the displayed bit-length bound is made here.
\end{proof}

\begin{proposition}[External pointwise comparison hypothesis; \textsf{RMp}]\label{ch14:prop_rmp}
\textit{Retained as a named external hypothesis from the upstream preprint
comparison theorem; it is not proved in this monograph.}\par\smallskip\noindent
Fix a smooth algebraic base $S$ with a PG table $p$, finitely many affine
charts, algebraic reading data, and a test degree $d$.  Fix finitely many
nonzero regular functions $u_1,\dots,u_s$ at the point $x$, of degree
$D=[\Q(x):\Q]$ and affine logarithmic height $h$.  For an integer matrix
$A=(a_{ij})$ of fixed row number $s$, set
$W_i=\prod_j u_j^{a_{ij}}$.  Let $F_1(W),\dots,F_r(W)\in\Z[W]$ vanish at
$x$ and satisfy
\begin{equation}\label{ch14:eq_rm1}
  \operatorname{span}\{dF_\ell(W)|_x\}
  =\Omega^1_{S,x}\otimes\C,
\end{equation}
and let
\[
  G(W,p)=\sum_{|\mu|\le d}G_\mu(W)p^\mu,\qquad
  |G_\mu\text{-coefficients}|<2^L,\quad \deg_{W_i}<m_i,
\]
with $L\ge1$, $m_i\ge1$.  Define
\[
  V=2+h+L+\sum_{i=1}^s m_i\,h\bigl(W_i(x)\bigr),\qquad R=DV.
\]
Assume a fixed $A\ge1$ bounds $\max_{i,j}|a_{ij}|$ and $\max_i m_i$ by
$R^A$.  Then \textsf{RMp} asserts that for every $\epsilon>0$ there is
$C_{\epsilon,A}>0$, independent of $F,G,A$, and the point, such that
\begin{equation}\label{ch14:eq_rm2}
  G\bigl(W(x),p(x)\bigr)\ne0
  \quad\Longrightarrow\quad
  -\log\bigl|G(W(x),p(x))\bigr|\le C_{\epsilon,A}R^{1+\epsilon}.
\end{equation}
\end{proposition}

The upstream proof of \textsf{RMp} combines the fixed-order Taylor height
bounds for $F_\mu,G_\mu$, the power-test/Kummer count at $W_i^b$, and the
row-separation package at scale $k\ge R^{1+\epsilon'}$; its model-theoretic
input is the original preprint hypothesis behind \textsf{RU}.  No step of
that external proof is silently imported as an unconditional theorem in
this monograph.

\begin{corollary}[Conditional quantitative comparison; \textsf{RFr4}]\label{ch14:cor_rfr4}
Assume \textsf{RMp}.  Fix a fixed smooth PG reading table and fixed test
degree $d$.  Let $u=(u_1,\dots,u_s)$ be the regular coordinates at an
algebraic point $x$, put $K=\Q(u(x))$ and $D=[K:\Q]$, and let
$h(x),h_0=h_{\mathrm{aff}}(u),H_{\mathrm{bas}}(u)$ be as above.  Let
$G$ be a reading written using monomials of height at most $H_G$ in
$\Gamma=\{u^a\}$ and coefficients of absolute value at most $2^L$:
\[
  G=\sum_{|\alpha|\le d,\ y\in\Gamma[H_G]}n_{\alpha y}\,y\,p(x)^\alpha,
  \qquad |n_{\alpha y}|\le2^L.
\]
Define
\[
  V=2+h(x)+h_0+H_{\mathrm{bas}}(u)+H_G+L.
\]
Then for every $\epsilon>0$,
\begin{equation}\label{ch14:eq_fr6}
  G\ne0\quad\Longrightarrow\quad
  -\log|G|\ll_{\epsilon,s,d}(D V)^{1+\epsilon},
\end{equation}
where the omitted constant depends only on the fixed PG table, the fixed
graph data, and $s,d$.  Any certified upper bound for $H_{\mathrm{bas}}$
may replace $H_{\mathrm{bas}}$ in $V$.  The statement is conditional on
\textsf{RMp}.
\end{corollary}

\begin{proof}[Conditional proof]
Pull the equations $F_\ell$ of Theorem~\ref{ch14:thm_rfr3} back to the base
smooth chart; they cut out the cotangent space even if the base has smaller
dimension.  Merge equal monomials in $G$ and use Lemma~\ref{ch14:lem_rfr1}
to represent every $y\in\Gamma[H_G]$ by a bounded exponent.  Apply
Lemma~\ref{ch14:lem_rfr2} once to all exponents occurring in $F_\ell$ and
$G$.  The positive and negative exponents occupy at most $2s$ fixed slots,
and the resulting powers are bounded by $(DV)^{O_s(1)}$.  The coefficient
height and degree costs are bounded by $CV$, with bit length
$\ll V+\log(2D)$.  Feeding these data into \textsf{RMp}, with a fixed
power-margin $\epsilon'<\epsilon$ to absorb the logarithmic factors, gives
\eqref{ch14:eq_fr6}.
\end{proof}

\begin{theorem}[Conditional arbitrary-degree comparison; \textsf{RA}$_\infty$]\label{ch14:thm_rainf}
Assume \textsf{RFr4} (hence \textsf{RMp}).  Fix a PG reading table, a
fixed number of slots, and a scalar reading $z$, or a fixed-degree rational
operation on such readings with nonzero denominator.  Let $K=\Q(u)$ be the
input field, $D=[K:\Q]$, and
\[
  W=2+h_{\mathrm{aff}}(u)+H_{\mathrm{bas}}(u).
\]
Let $P(T)\in K[T]$ have degree $d\ge1$ and coefficient vector of affine
logarithmic height $L$, with multiple roots allowed.  Then for every
$\epsilon>0$,
\begin{equation}\label{ch14:eq_a1}
  P(z)\ne0\quad\Longrightarrow\quad
  -\log|P(z)|\le C_\epsilon\bigl[D\,d\,(W+L)\bigr]^{1+\epsilon},
\end{equation}
with $C_\epsilon$ independent of $d,P,K$, and the point.  In particular,
for a fixed complete period $z$ with fixed rational/algebraic input field
and any integer polynomial $P$ of degree $d\ge1$ and coefficient bit length
$L\ge1$,
\begin{equation}\label{ch14:eq_a2}
  P(z)\ne0\quad\Longrightarrow\quad
  -\log|P(z)|\ll_{z,\epsilon}(dL)^{1+\epsilon}.
\end{equation}
\end{theorem}

\begin{proof}[Conditional proof]
Factor $P=a\prod_f f^{m_f}$ into monic irreducibles $f\in K[T]$ of degree
$r_f$, and write $H_f=r_f h(\alpha_f)$ for a root $\alpha_f$ of $f$.  The
product formula and Gauss-norm bounds give
\[
  h(a)\le L,\qquad \sum_f m_f r_f=d,\qquad
  \sum_f m_f H_f\le L+\tfrac12\log(d+1).
\]

Fix $f$ of degree $r$ and choose a root $\alpha$ of $f$ nearest to $z$.
For $r>1$, the discriminant is nonzero.  At non-archimedean places
$|\operatorname{disc}(f)|_v\le M_v(f)^{2r-2}$, and at the fixed archimedean
place the Vandermonde determinant and Hadamard's inequality give the same
bound with an additional factor $r^r$.  The product formula yields
\[
  \log|\operatorname{disc}(f)|
  \ge -D\bigl((2r-2)H_f+r\log r\bigr).
\]
Deleting the nearest root from the Vandermonde product and bounding the
remaining Vandermonde determinant gives
\[
  -\log|f'(\alpha)|\ll D r\bigl(H_f+\log(2r)\bigr).
\]
Since every other root $\beta$ satisfies $|z-\beta|\ge|\alpha-\beta|/2$,
one obtains
\begin{equation}\label{ch14:eq_a3}
  -\log|f(z)|\le -\log|z-\alpha|
  +O\Bigl(D r\bigl(H_f+\log(2r)\bigr)\Bigr).
\end{equation}
(The degree-one case is immediate.)

Adjoin $\alpha$ as one extra parameter to $K$.  The field $K(\alpha)$ has
degree $Dr$ and the basis $\{\mu\alpha^i:\mu\in\mathcal B,\,0\le i<r\}$
has heights at most $H_{\mathrm{bas}}(u)+H_f$.  Apply
Corollary~\ref{ch14:cor_rfr4} to the single scalar reading $z-\alpha$,
clearing denominators if necessary, with the enlarged degree $Dr$ and height
$W+H_f$.  This gives, for every $\theta>0$,
\begin{equation}\label{ch14:eq_a4}
  -\log|z-\alpha|\ll_\theta
  \bigl[Dr(W+H_f)\bigr]^{1+\theta},
\end{equation}
with a single constant uniform over all chosen factors; in particular the
argument does not require knowing in advance which root is nearest, and it
avoids an extra factor $r^2$.

Insert \eqref{ch14:eq_a3} and \eqref{ch14:eq_a4} into the factorization of
$P$, multiply by $m_f$, and sum over $f$.  Using
$H_f\le L+\frac12\log(d+1)$ and the convexity inequality
$\sum_i x_i^{1+\theta}\le(\sum_i x_i)^{1+\theta}$ for nonnegative $x_i$,
the total is bounded by
\[
  \ll_\theta \bigl[D d(W+L+\log(2d))\bigr]^{1+\theta}.
\]
Choosing $\theta<\epsilon$ absorbs the logarithmic factor and gives
\eqref{ch14:eq_a1}.  Positive-part estimates for $\log^+|z|$ and the
derivative bound on $|t-z|\le1$ keep the guard bits within the same order.
For fixed $z$ and fixed input field, $D$ and $W$ are constants, so
\eqref{ch14:eq_a2} follows immediately.
\end{proof}

\begin{remark}[Relation to Chapter~\ref{ch:inv_proj}]\label{ch14:rem_rcv1_link}
The scalar fixed-reading estimate \eqref{ch14:eq_a2} is the quantitative
comparison input used in Proposition~\ref{ch05:prop_rcv1}.  Chapter~\ref{ch:inv_proj} states
the finite-family packaging of that input under the name \textsf{RFr4} and
applies it to its scalar determinant/Laurent-polynomial tests; the displayed
finite-family formulation is retained there as an explicit conditional
hypothesis, while its scalar instance is exactly \eqref{ch14:eq_a2}.  The
unconditional counting theorem \texttt{RCt} and the lower bound
Proposition~\ref{ch05:thm_cv_lower} do not depend on this chain.  The
present theorem supplies no unconditional separation bound for
arbitrary-degree polynomials at a fixed reading without \textsf{RMp}.
\end{remark}

\subsection{Spanning-Tree Cut Law (\textsf{AGF1}, \textsf{VN2--3}) and Simultaneous Adelic Barrier (\textsf{CA1}, \textsf{AF1}, \textsf{GF8})}\label{ch14:subsec_ca1}

\begin{theorem}[Conditional spanning-tree cut law and matrix-code spectrum; \textsf{AGF1}, \textsf{VN2--VN3}]\label{ch14:thm_agf_vn}
\textit{Conditional on} \texttt{[T]} Gaussian cut formula (\texttt{T:7023--7048})~\cite{ATG_T_2026} and (for \textsf{VN3}) \texttt{[S]} Thm.~A.3 (\texttt{S:215--239, 998--1029})~\cite{ATG_S_2026}.\par\smallskip\noindent
\begin{enumerate}
  \item \emph{(\textsf{AGF1}):} Let $G=(V,E)$ be a connected multigraph ($v$
    vertices, $m$ edges, loop rank $h = m-v+1$, incidence matrix $B$) with
    edges placed at $x_e \in \R^2$. Put
    $C_{G,N}(a) = \mathbf{1}_{Ba=0}$ ($-N \le a_e \le N$) and
    $\kappa_G(x) = W(\operatorname{conv}\{\sum_{e\in T} x_e : T \text{ spanning tree}\})$.
    Then every compatible planar spectral functional $H$ satisfies
    \[
      \kappa_G(x)\log\bigl(1 + \lfloor N/\max(1,h)\rfloor\bigr)
      \le H(C_{G,N}; x)
      \le \kappa_G(x)\log(1 + 2mN).
    \]
  \item \emph{(\textsf{VN2--VN3}):} For $A \in \Z^{r\times m}$, $N \ge 1$,
    $L_* = \max(1, \max_h \sum_i |A_{hi}|)$, $D_- = N+1$, $D_+ = 1+NL_*$,
    maximum nonzero square minor $\Delta$ of $A$, sites $z = (x,y)$, and
    $\kappa = W(\operatorname{conv}\{\sum_{\ell\in J} z_\ell : J \text{ basis of } [A\mid -I_r]\})$,
    every compatible $H$ (and under \texttt{[S]}, every $P_\lambda(C_{A,N};z)$
    simultaneously for all primes $p$ and scales $\lambda > 0$) satisfies
    \[
      \max\bigl\{0,\, \kappa\log D_- - 2W(z)\log\Delta\bigr\}
      \le H(C_{A,N}; z)
      \le \kappa\log D_+.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}[Conditional reduction]
For any cyclic code $C_D = \ker(B : (\Z/D\Z)^E \to (\Z/D\Z)^v)$, its cut rank
across $(S, E\setminus S)$ is $D^{r(S)+r(E\setminus S)-r(E)}$ over every field.
Applying \texttt{[T]} \texttt{T:7023--7048} integrates this rank over planar
projections $S_t = \{e : g\cdot x_e > t\}$; by the matroid greedy algorithm,
the integrand equals $(|T_{\max}\cap S_t| - |T_{\min}\cap S_t|)\log D$, whose
Gaussian average yields $H(T_{C_D};x) = \kappa_G(x)\log D$ by Cauchy's width
formula. Restricting $T_{C_{1+2mN}}$ to $[-N,N]^E$ gives the upper bound;
folding tree edges of $T_{C_{D_-}}$ gives the lower bound, proving~(1).

For~(2), Smith normal form bounds the cut rank of $U_D = \{k \equiv As+c\bmod D\}$
from below by $D^{\lambda(S)}/\Delta^2$, giving the sandwich for $H(C_{A,N};z)$
via Theorem~\ref{ch13:thm_rs1}. Under \texttt{[S]} \texttt{S:998--1029}, the
nonnegative loss $H(T) - P_\lambda(T)$ is nonincreasing in $\lambda$; its
$\lambda\to\infty$ limit defines a compatible spectral functional over $\F_p$,
so applying \texttt{[T]} \texttt{T:7023--7048} forces $\lim_{\lambda\to\infty}
P_\lambda(U_D) = H(U_D)$ and hence $P_\lambda(U_D) = H(U_D)$ identically for
all $\lambda > 0$. Integral maps transfer the bound to $C_{A,N}$.
\end{proof}

\begin{theorem}[Conditional simultaneous adelic height barrier; \textsf{CA1}, \textsf{AF1}, \textsf{GF8}]\label{ch14:thm_ca1}
\textit{Conditional on} \texttt{[A]} Thm.~A.1 (\texttt{A:386--414})~\cite{ATG_A_2026} and \texttt{[S]} convexity (\texttt{S:837--1012})~\cite{ATG_S_2026} (plus \texttt{[T]} for \textsf{GF8}).\par\smallskip\noindent
Let $n$ be positive even, $R = 2^n$, and let $\cF = f/\|f\|_{\mathrm{F}} \in
\R_{>0}^{R\times R\times R}$ admit a $d$-term pure-tensor approximation
($d = D(n+P) \ge 1$) to Frobenius error $2^{-P-3}$. Let $T_0 \in \{0,1\}^{R^3}$
be the paired-bit copy tensor, and for each odd prime $\ell$ in a finite set
with precision $d_\ell \ge 1$, let $Y_\ell$ be any local
$\mathrm{GL}_R(\Z_\ell)^{\times 3}$-image of
$Y_{ijk} = \mathbf{1}_{i=0}\mathbf{1}_{j=k} + \mathbf{1}_{j=0}\mathbf{1}_{i=k}
+ \mathbf{1}_{k=0}\mathbf{1}_{i=j}$. (Every single-mode flattening of $T_0$ and
$Y_\ell$ has full rank $R$ and all-unit Smith factors at every prime.)

Put $P \ge 3$, $L = \sum_\ell d_\ell\log\ell$, $W = 3/2$, $\theta = e^2 d/R$,
$a = (P-1)\log 2$, and $h_2(u) = -u\log u - (1-u)\log(1-u)$. Let
$h_{\min} = \min \log\|Z\|_{\mathrm{F}}$ over primitive nonzero
$Z \in \Z^{R\times R\times R}$ satisfying
\[
  \left\|\frac{Z}{\|Z\|_{\mathrm{F}}} - \cF\right\|_{\mathrm{F}} \le 2^{-P},
  \qquad Z \equiv T_0 \pmod{2},
  \qquad Z \equiv t_\ell Y_\ell \pmod{\ell^{d_\ell}}\ (\ell \nmid t_\ell).
\]
Then (dropping the first lower-bound term if $\theta \ge 1/2$)
\[
  \bigl((1-\theta)a - h_2(\theta) - \theta\log 2\bigr)_+
  + \bigl(1 - \log(1 + 3(e+1)R^{-1/3})\bigr)_+ L
  \;\le\; h_{\min}
  \;\le\; P\log 2 + L + \tfrac{3}{2}\log R + O(1).
\]
In particular, when $P+L$ is subexponential in $n$ and $(P+L)/n \to \infty$,
$h_{\min} \sim P\log 2 + L$. The same barrier holds for the physical 1D
rational-direction table $F_{ijk} = g_G(x_i + y_j + z_k)$ (\textsf{AF1},
replacing $3$ by $4$ in $\log(1+4(e+1)R^{-1/3})$) and for graph-flow tables
(\textsf{GF8}, invoking \texttt{[T]} via Theorem~\ref{ch14:thm_agf_vn}).
\end{theorem}

\begin{proof}[Conditional reduction]
\emph{Step 0 (unconditional upper bound):} Apply the Chinese remainder theorem
modulo $M = 2\prod_\ell \ell^{d_\ell}$, round $D_0 \cF$ with
$D_0 = \lceil 8 M R^{3/2} 2^P\rceil$ to the nearest allowed residue class, and
divide by the gcd (coprime to $M$).

\emph{Step 1 (fix \texttt{[A]}'s single functional):} Over $K = \Q(i)$ with
three sites on a unit equilateral triangle ($W = 3/2$), invoke \texttt{[A]}
Thm.~A.1 once to obtain $H(\cdot)$ and $P_{v,\lambda}(T;\mathbf{x}) =
\lambda P_{v,1}(T;\mathbf{x}/\lambda)$ satisfying
\[
  G_v(Z,\lambda) = \log F_v(Z) + \frac{H(Z) - P_{v,\lambda}(Z)}{\lambda} \ge 0,
  \qquad \sum_v n_v\,\mathbb{E} G_v(Z,\lambda) \le \log\|Z\|_{\mathrm{F}},
\]
with $F_v(Z) = 1$ at all finite places since $Z$ is primitive. Set $C = H(Z)$.

\emph{Step 2 ($2$-adic geometric floor):} At $v \mid 2$, $P_{v,\lambda}(T_0) =
W\log R$ for all $\lambda > 0$. If $Z \ne T_0$, then $2 \mid (T_0 - Z)$ gives
$P_{v,\lambda}(T_0 - Z) \le H((T_0-Z)/2) - \lambda\log 2$. Applying the soft-sum
bound to $T_0 = Z + (T_0 - Z)$ and letting $\lambda\to\infty$ forces
$C = H(Z) \ge W\log R$.

\emph{Step 3 (odd-prime losses unified via \texttt{[S]} convexity):} At
$v \mid \ell$ with $a_\ell = d_\ell\log\ell$, $Y' = t_\ell Y_\ell$ satisfies
$H(Y') \le \log R + W\log 3$, so $r_\ell := e^{(H(Y')-C)/W} \le 3R^{-1/3}$.
Writing $Z = Y' + D'$ with $\ell^{d_\ell}\mid D'$ and choosing
$\lambda_\ell = W/a_\ell$ gives
$G_v(Z, \lambda_\ell) \ge a_\ell(1 - \log(1 + (e+1)r_\ell))_+$. Applying the
local convexity proof of \texttt{[S]} \texttt{S:837--993} to \texttt{[A]}'s
fixed $P_{v,1}$ shows that $(C - P_{v,\lambda}(Z))/\lambda$ is nonincreasing in
$\lambda$, so the same bound holds simultaneously for all
$0 < \lambda \le \min_\ell \lambda_\ell$.

\emph{Step 4 (archimedean tensor-power amplification):} At $v \mid \infty$,
let $b = ((1-\theta)a - h_2(\theta) - \theta\log 2)_+ > 0$. Approximate $Z$ by
a rational tensor $U$ of rank $\le d$ with $H(U) \le W\log d$ and
$\|Z - U\|_{\mathrm{F}} \le e^{-a}\|Z\|_{\mathrm{F}}$, and expand
$Z^{\otimes N} = (U+V)^{\otimes N} = L_N + E_N$ separating words with
$\ge \theta N$ factors of $U$. Then $H(L_N) \le N(C-\eta)$ ($\eta > 0$) while
$N^{-1}\log\|E_N\|_{\mathrm{F}} \le \log\|Z\|_{\mathrm{F}} - b + o(1)$.
Applying the soft-sum bound at $v\mid\infty$, dividing by $N$, and letting
$N\to\infty$ gives $G_v(Z,\lambda) \ge b$ for all $0 < \lambda \le \eta/b$.

\emph{Step 5 (product inequality):} Choosing a single $\lambda$ below
$\min(\{\lambda_\ell\}\cup\{\eta/b\})$ and summing over all places yields the
lower bound.
\end{proof}

\subsection{Index of Further Conditional Reductions}\label{ch14:subsec_tier3_index}

Table~\ref{ch14:tab_tier3_index} indexes the further conditional reductions
so that every result family carries an explicit external hypothesis tag.

\begin{longtable}{@{}p{0.22\textwidth}p{0.24\textwidth}p{0.48\textwidth}@{}}
\caption{Index of further conditional reductions with exact external dependencies tagged.}\label{ch14:tab_tier3_index}\\
\toprule
Result Family & External Hypotheses Invoked & Conditional Conclusion (Not Valid Unconditionally) \\
\midrule
\endfirsthead
\toprule
Result Family & External Hypotheses Invoked & Conditional Conclusion (Not Valid Unconditionally) \\
\midrule
\endhead
\textsf{MQG1} (query graphs)
  & \texttt{[Z]} 7.6; \texttt{[T]}; \texttt{[S]} A.3
  & Soft-sum cost $3n\log 2 + o(1)$ vs.\ naive single-cut budget $n\log 2 + \log d + \frac{3}{2}\log 3$ (partial proof; not a classical circuit lower bound). \\
\addlinespace
\textsf{WH1}, \textsf{JGM1--2}
  & Core classic (\cite{src_KMZ}); pointwise: \texttt{[Z]}/\texttt{[S]}
  & Unconditional abstract hypergraph distillation and median curvature cores; arithmetic pointwise specializations require \texttt{[Z]} or \texttt{[S]}. \\
\addlinespace
\textsf{LI}, \textsf{LA}, \textsf{LG}, \textsf{LO}, \textsf{LE2}, \textsf{SFp}, \textsf{ES}, \textsf{EW}, \textsf{OY}, \textsf{JGa}
  & \texttt{[T]}, \texttt{[A]}, \texttt{[S]} J5, \texttt{[Z]}, \texttt{[HJ]}
  & Collinear adelic/archimedean identifications, grouped-numerator star loss, endpoint forest windows, and high-power scalarization pricing (linear/algebraic cores are unconditional). \\
\addlinespace
\textsf{GS}, \textsf{GA}, \textsf{OA}, \textsf{OT2}, \textsf{OEb}, \textsf{OB1}, \textsf{OG}, \textsf{OM}, \textsf{UC/UF/UCY}, \textsf{FU1--2}
  & \texttt{[S]}, \texttt{[A]}, \texttt{[M]}, \texttt{[Z]}, \texttt{[HJ]}, \texttt{[ASH]}
  & Gram shared pricing, ineffective specialization bounds, all-degree banana tables, bond/mass families, universal closures, and dyadic grid density. \\
\addlinespace
\textsf{HZ}, \textsf{HP1--2}, \textsf{HA}, \textsf{AT}, \textsf{AD6}, \textsf{AB6--7}
  & \texttt{[Z]} 7.6(ii), 15.1, 15.3; \texttt{[A]} H.1/E.12
  & Punctured-line Lyndon specialization and quantitative adelic Hodge separation (lowering even-banana exponents to $6,29,130$ at $n=4,6,8$). \\
\addlinespace
\textsf{SP-Deg}, \textsf{SP-Cac}, \textsf{DP2}, \textsf{XA1}, \textsf{BGI3}
  & \texttt{[Sch]} Thm.~1.1/Cor.~1.3; \texttt{[O-per]}; \texttt{[ERH]}
  & Arbitrary first-relation degree $s_d \in (5,6)$, cactus $\trdeg$, line-defect \textsf{DP2} (needs \texttt{[O-per]}, not merely title thm.), contact logs \textsf{XA1}, Bose pressure \textsf{BGI3}. \\
\addlinespace
\textsf{AMX2}, \textsf{AI1}, \textsf{AP}, \textsf{AN}, \textsf{AH1--2}
  & \texttt{XXIX} \S131, \texttt{II} Hecke zeros~\cite{OpenAIATG2026}, \texttt{[O]}
  & Static-wire QCD minimality, multi-order independence, Borel pole depth, and $-9/2+\epsilon$ Hecke truncation equivalence (summarized in Ch.~\ref{ch:atg_frontier}). \\
\addlinespace
Budget-10 input minima (\textsf{RAW})
  & \texttt{[O]}, \texttt{[M]}
  & Algebraic ($3,4,5,2$) and affine ($4,6,8,3$) input minima for $d_{5,3}, d_{6,4}, d_{7,5}, \mathrm{SI}$ at $2h+r \le 10$ over $\Qbar(\pi)$ (Ch.~\ref{ch:atg_frontier}). \\
\bottomrule
\end{longtable}

\section{Function-Field Independence vs.\ Fixed-Point Transcendence}\label{ch14:sec_ff_vs_pt}

\begin{proposition}[Logical gap between function-field and pointwise transcendence]\label{ch14:prop_ff_vs_pt}
Let $p(w) = (p_1(w),\dots,p_m(w))$ be Feynman periods varying analytically
with kinematic parameters $w$ over a connected open domain $U \subset \C^r$.
An unconditional proof that $\trdeg_{k(w)} k(w)(p_1(w),\dots,p_m(w)) = m$
(via Picard--Lefschetz monodromy, Theorem~\ref{ch13:thm_vt5}, or
Theorem~\ref{ch13:thm_pwit2}) \textbf{never} implies
$\trdeg_k k(p_1(w_0),\dots,p_m(w_0)) = m$ at a single frozen algebraic point
$w_0 \in \Qbar^r \cap U$.
\end{proposition}

Three structural obstructions separate the two statements:
\begin{enumerate}
  \item \emph{Special-fiber collapse:} Just as generic elliptic curves have
    $\End(E) = \Z$ while isolated CM moduli acquire quadratic period relations,
    an elliptic or K3 Feynman family can split or degenerate at a rational point
    $w_0$.
  \item \emph{Vanishing monodromy at $\dd w_0 = 0$:} Every unconditional
    differential-Galois, Hodge-variation, or functional Ax--Schanuel proof
    (including Bakker--Tsimerman~\cite{src_BTAX}) differentiates along a
    nonconstant deformation path. Freezing $w = w_0$ destroys all monodromy.
  \item \emph{Pointwise group certification:} Even conditionally under
    \texttt{[M]} or \texttt{[Z]}, one must independently certify the
    pointwise Mumford--Tate group $\mathrm{MT}_{w_0}$ (or $2$-adic image) and
    the complete smooth-affine PG presentation at $w_0$.
\end{enumerate}

\begin{proof}[Justification of Proposition~\ref{ch14:prop_ff_vs_pt}]
\label{ch14:just_ff_vs_pt}
The proposition is a logical non-implication, not a new unconditional
transcendence theorem.  We spell out why the three obstructions are
independent and why none of the external conditional inputs is being
promoted.

\emph{1. Special-fibre collapse.}
The function-field assertion
$\trdeg_{k(w)}k(w)(p_1(w),\ldots,p_m(w))=m$ lives over the function field
of the base domain $U$.  For a fixed point $w_0\in\Qbar^r\cap U$, the
specialized motive can acquire extra endomorphisms, extra Hodge classes
or extra algebraic splittings that are not present on the generic
fibre.  The elliptic model is already conclusive: for a non-isotrivial
family of elliptic curves over $k(w)$ the generic geometric
endomorphism algebra is $\Z$, while at an isolated CM point $w_0$ the
fibre has an order in an imaginary quadratic field as endomorphism
algebra.  The two periods $\omega_1,\omega_2$ of the special fibre
then satisfy $\omega_2=\tau\omega_1$ with $\tau$ algebraic
(imaginary quadratic), so a relation over $\Qbar$ appears at $w_0$ that
is absent over $k(w)$ and the period transcendence degree drops.  For a
K3 family an analogous drop occurs on a Noether--Lefschetz locus: the
Picard number jumps, additional algebraic cycle classes impose
period relations on the transcendental lattice, or the special fibre
splits and degenerates into lower-dimensional motives.  Thus one can
have generic independence on $U$ while the fibre at a rational point
has strictly smaller transcendence degree; this alone shows that the
function-field equality cannot imply the pointwise equality.

\emph{2. Vanishing monodromy at frozen parameters.}
Every unconditional differential-Galois, Hodge-variation and functional
Ax--Schanuel proof of the function-field assertion proceeds along a
nonconstant deformation path $w(t)$ (or uses the derivation
$\dd/\dd w$ and the monodromy of loops in $U$).  Picard--Lefschetz
monodromy needs a loop around a degeneracy divisor; differential
Galois theory needs a nonconstant Picard--Vessiot connection; Hodge
variation uses Griffiths transversality and the derivative of the
period map along a varying direction; and the Ax--Schanuel argument of
\cite{src_BTAX} is a functional statement for the graph of the period
map over a positive-dimensional base.  Freezing $w=w_0$ sets
$\dd w=0$, makes the local differential module constant and kills the
monodromy representation.  At a single point the derivative of the
period map may still describe infinitesimal variation, but its rank is
not the transcendence degree of the field generated by the values
$p_i(w_0)$: evaluation is a specialization of function coefficients,
and specialization may create new algebraic relations.  Hence the
functional proof has no logical content about the frozen fibre
without an additional pointwise input.

\emph{3. Pointwise group certification.}
Even if one grants the conditional inputs \texttt{[M]} or \texttt{[Z]}
from the source literature, they do not by themselves certify the
fibre at $w_0$.  A conclusion at the point requires at least two
independent verifications:
(a) identification of the actual pointwise Mumford--Tate group
$\mathrm{MT}_{w_0}$ (or, in the $2$-adic formulation, of the concrete
$2$-adic image at $w_0$, for example membership in the required
congruence subgroup), because a generic function-field
Mumford--Tate group or monodromy group can strictly enlarge at special
fibres and does not determine the special-fibre group; and
(b) a complete smooth-affine PG presentation at $w_0$, namely the full
ideal of polynomial relations (or the full coordinate ring of the
period/Galois torsor) at the special fibre.  A rank bound, an orbit
lower bound, or a partial list of relations is not a complete
presentation: extra relations may remain at $w_0$ without changing the
generic statement, and a group inclusion alone does not exclude a
larger stabilizer of the evaluated point.  The conditional inputs
\texttt{[M]} and \texttt{[Z]} supply bounds from below by
Mumford--Tate data and do not identify the motivic Galois group or the
complete pointwise ring; in particular they do not prove
$\mathrm{MT}=\Gal_{\mathrm{mot}}$ at any fixed $w_0$.

Therefore the three obstructions are logically independent: generic
monodromy controls a variable family, special fibres can collapse by
extra endomorphisms or algebraic classes, and pointwise certification
needs the actual fibre group and its full affine presentation.  None of
steps 1--3 asserts a new unconditional pointwise transcendence result,
and none of the conditional external inputs \texttt{[M]},
\texttt{[Z]}, the comparison theorem of \S 131, or H389$\infty$ is
claimed here to be proved or independently verified.
\end{proof}

\section{Classical Open Conjectures}\label{ch14:sec_tier4}

\begin{remark}[Classical open conjectures and unresolved fixed-point targets]
None of the following is proved unconditionally inside this monograph or by
standard peer-reviewed literature:
\begin{itemize}
  \item \textbf{Schanuel's conjecture:} for $\Q$-linearly independent
    $z_1,\dots,z_n \in \C$, $\trdeg_\Q \Q(z_i, e^{z_i}) \ge n$ (classically
    proved only for algebraic $z_i$ via Lindemann--Weierstrass, linearly for
    $e^{z_i}\in\Qbar^\times$ via Baker, and functionally via Ax).
  \item \textbf{Grothendieck's period conjecture (GPC)} and the
    \textbf{Kontsevich--Zagier period conjecture:}
    $\trdeg_{\Qbar}\Qbar(P(M)) = \dim\Gal_{\mathrm{mot}}(M)$. Note that
    \texttt{[M]} and \texttt{[Z]} bound from below by the Mumford--Tate
    group rather than proving $\mathrm{MT} = \Gal_{\mathrm{mot}}$.
  \item \textbf{Fixed-point NPA/NPB integrals:} $G_{\mathrm{ax}}$ at
    $t=u=-1/2, s=1$; $G_*$ at $S=15, T=20$; $T_X^-$ at $s=4$.
  \item \textbf{Wheel odd-zeta values:} irrationality and joint algebraic
    independence of $\zeta_5, \zeta_7, \dots$ over $\Q(\pi)$ (unconditionally,
    only $\zeta_3 \notin \Q$ via Ap\'ery, infinitely many irrational via
    Ball--Rivoal, and at least one of $\zeta_5,\zeta_7,\zeta_9,\zeta_{11}$ via
    Zudilin are known).
  \item \textbf{Seven-loop primitive $\phi^4$ period $P_{7,11}$:} even
    irrationality of $P_{7,11} \approx 200.357566$ remains open unconditionally;
    separation of $u + v P_{7,11}$ rests on symbolic coaction computation and
    PSLQ rather than an unconditional proof of $\Q$-linear independence.
\end{itemize}
\end{remark}
\chapter{Static-Wire QCD, Boundary Signs, and Raw-Channel Frontier}\label{ch:atg_frontier}

This chapter integrates the closed derivations, numerical certificates, and
explicitly stopped open boundaries of three January~2027 research dossiers:
\begin{enumerate}
  \item \textbf{\textsf{ATC}} (Section~\ref{ch15:sec_atc}): static-wire QCD
    two-point response, unconditional single-order rank compression, the
    $\MS$-versus-$C=0$ scheme difference, and angle-free stable lattice
    inversion (with \textsf{ANC}, \textsf{AMX2}, \textsf{AI1}, \textsf{AP},
    \textsf{AN}, and \textsf{AH1--AH2} strictly cross-referenced as conditional
    in Chapter~\ref{ch:atg_conditional});
  \item \textbf{\textsf{BOUNDARY}} (Section~\ref{ch15:sec_boundary}): the
    eight-loop $O(N)$ four-point census, the certified strict negativity
    $[N^5]b_8^{\mathrm{single}} < 0$ (keeping the full $b_8(N)$ explicitly
    open), and the cross-theory QCD/QED transfer to the eight-loop $O(N)$
    traceless operator; and
  \item \textbf{\textsf{RAW}} (Section~\ref{ch15:sec_raw}): the local
    same-machine benchmark, the conditional budget-10 minima, and the complete
    ledger of closed partial results versus stopped items
    (\texttt{raw-ab-ir} beyond three exchanges, \texttt{raw-gluon-limit},
    \texttt{raw-ychi-limit}, \texttt{siend} \texttt{F(01100)}, $d_{7,5}$, and
    \texttt{raw-inverse}).
\end{enumerate}
The detailed physical derivation of the five-loop non-singlet Adler
coefficient $[n_f^3]d_5$ and its perturbative spectral moments is presented in
Chapter~\ref{ch:adler}; here we record only the handoff boundary and exact
cross-references. Throughout, unconditional derivations are kept separate from the
conditional statements and open gaps that are identified explicitly.

\section{Static-Wire QCD Response and Scheme Differences (\textsf{ATC})}\label{ch15:sec_atc}

In infinite four-dimensional Euclidean vacuum, place a periodic planar array of
static straight-line external sources (flavor chemical potentials; spacetime is
not compactified) coupled to the traceless non-singlet vector-current density,
and measure the inter-wire second-order vacuum-energy response with same-wire
self-energies removed. Writing $a = \alpha_s^{\MS}/\pi$,
$\cA = -\beta(a)\partial_a$, $X = \mu^2 L^2 / 4 > 0$ (where $L$ is the square
root of the unit-cell area), $\Lambda$ for a unit-area 2D lattice, and
$Z_\Lambda(s) = \sum_{v\ne 0} |v|^{-2s}$ for its Epstein zeta function, the
normalized continuum response obeys
\begin{equation}\label{ch15:eq_wire_resp}
  R_\Lambda = K_\Lambda(\cA) D, \qquad
  K_\Lambda(u) = X^u (1 - u)^2 \frac{\Gamma(1-u)}{\Gamma(1+u)}\,
                 \frac{Z_\Lambda(2-u)}{Z_\Lambda(2)},
\end{equation}
where $D = 1 + \sum_{n\ge 1} d_n a^n$ is the natural-scale massless non-singlet
Euclidean Adler function. For ideal lattices of imaginary quadratic maximal
orders, genus-group Fourier channels labeled by positive and negative
fundamental discriminants $(D_i, D'_j)$ (pairwise coprime) factor as
\[
  K_{ij}(u) = U(u) X_i(u) Y_j(u),
\]
with
\[
  U(u) = (2X)^u (1-u)^2 \frac{\Gamma(1-u)}{\Gamma(1+u)}, \qquad
  X_i(u) = D_i^{-u/2}\frac{L(2-u,\chi_i)}{L(2,\chi_i)}, \qquad
  Y_j(u) = |D'_j|^{-u/2}\frac{L(2-u,\chi_j)}{L(2,\chi_j)}.
\]
All three factors have constant term~$1$.

\subsection{Unconditional Response, Single-Order Compression, and Scheme Difference}\label{ch15:subsec_atc_uncond}

\begin{proposition}[Unconditional static-wire QCD response identity; \textsf{AW}, \textsf{AQ}]\label{ch15:prop_atc_wire}
Current conservation absorbs all vertex, color, and physical counterterms into
$D$ and $\beta$, while removing same-wire self-energies eliminates local source
counterterms. Hence~\eqref{ch15:eq_wire_resp} holds unconditionally as an
exact formal perturbative identity for the color-gauge-invariant continuum
response, and admits the translation-invariant spectral convolution
representation of Theorem~\ref{ch15:thm_atc_awi}.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch15:prop_atc_wire}]
\phantomsection\label{ch15:proof_atc_wire}

\emph{Tree normalization, Ward identities, and counterterms (AW1).}
Take the non-singlet vector current $j_\mu=\bar\psi\gamma_\mu T\psi$ with
$T=T^\dagger$ and $\Tr_f T=0$, equal flavour masses (sent to zero in the
massless expansion), and the normalization
\[
  \mathcal N=\frac{N_c\Tr_f(T^2)}{12\pi^2},\qquad
  \langle j_\mu j_\nu\rangle_c(Q)
    =\mathcal N(\delta_{\mu\nu}Q^2-Q_\mu Q_\nu)\Pi(Q^2),\qquad
  D=-\frac{\partial}{\partial\log Q^2}\Pi ,
\]
with contact terms omitted and tree normalization $D=R=1$.  Since the
current is conserved and the regularization preserves the flavour Ward
identities, the non-singlet current has no independent anomalous
dimension.  By transversality and the superficial degree of divergence,
the only quadratic local ambiguity of the composite product is a constant
shift of $\Pi$, proportional to the square of an external background field
strength; after transverse Fourier transformation it is a multiple of
$-\Delta_\perp\delta^{(2)}$, whose cross term on smooth disjoint sources
vanishes identically.  An effective source theory with additional
higher-derivative local terms gives the same inter-wire conclusion once
the Adler subtraction convention is fixed.  The single-wire self-energy
contains a short-distance divergence and is removed by definition; this
same-wire subtraction also removes all local source counterterms from the
inter-wire response.  Summing the bare inverse-lattice series and then
removing zero modes arbitrarily would lose this subtraction condition,
while a fixed-order redefinition of the coupling still changes the
coefficients of the expansion in $a=\alpha_s^{\MS}/\pi$.

For two unit straight sources separated by $r$, let $G(r)$ be the mixed
second derivative of $\log Z[h]$ divided by Euclidean time and length, and
put $P(r)=-G(r)/\mathcal N$.  The real-source vacuum energy per wire per
unit length is
\[
  \mathscr E_\Lambda(L)=\frac{g_{\mathrm{src}}^2\mathcal N}{2}
    \sum_{p\ne0}P(L|p|),
  \qquad
  G(r)=\mathcal N\int\frac{\dd^2q}{(2\pi)^2}\,e^{iq\cdot r}q^2\Pi(q^2).
\]
The overall sign comes from vacuum energy $=-\log Z/\text{time}$ and the
factor $1/2$ from summing directed lattice vectors (the unordered-pair
energy is $g_1g_2\mathcal N P$).  Defining
\[
  E_\Lambda=\frac{\pi L^4}{2g_{\mathrm{src}}^2\mathcal N}
    \mathscr E_\Lambda,\qquad
  Z_\Lambda(s)=\sum_{v\ne0}|v|^{-2s},\qquad
  R_\Lambda=\frac{E_\Lambda}{Z_\Lambda(2)},
\]
one has $E_\Lambda^{(0)}=Z_\Lambda(2)$ and $R_\Lambda^{(0)}=1$.

\emph{Positive spectral convolution and free-field check (AW2).}
Write $\dd\rho(s)=R(s)\,\dd s$, allowing discrete mass peaks, and assume
the vacuum spectral representation with nonnegative spectral measure on
$s\ge0$, no atom at $s=0$, and $\int(1+s)^{-2}\dd\rho<\infty$.  With any
subtraction scale $b>0$ (avoiding subtraction at the massless threshold),
\[
  \Pi(y)-\Pi(b)=\int\left(\frac{1}{s+y}-\frac{1}{s+b}\right)\dd\rho(s),
  \qquad
  D(y)=y\int\frac{\dd\rho(s)}{(s+y)^2}.
\]
Truncating the spectrum, using $q^2/(s+q^2)=1-s/(s+q^2)$ and the
two-dimensional Yukawa kernel $K_0$, and taking the inter-wire limit gives
\[
  P(r)=\frac{1}{2\pi}\int_0^\infty s\,K_0(\sqrt{s}\,r)\,\dd\rho(s).
\]
Since $K_0>0$, same-sign real sources have strictly positive, repulsive
cross energy whenever the spectrum is nonzero.  Concavity of the total
energy before self-energy subtraction does not require every off-diagonal
element to be nonpositive.  Put
\[
  S_\Lambda(x)=\sum_{p\ne0}K_0(\sqrt{x}\,|p|),
  \qquad
  E_\Lambda(s)=\sum_{p\ne0}|p|^{-2s}.
\]
Lattice counting gives $S_\Lambda(x)=O(x^{-1})$ as $x\downarrow0$, with
exponential decay at infinity, so
$\int s\,S_\Lambda(sL^2)\,\dd\rho(s)$ is finite, the inter-wire lattice sum
and spectral integral interchange, and the same control holds in the thin
source limit.  Moreover $P(r)$ is completely monotone in $r^2$ by the
positive heat-kernel representation of $K_0$.

For the free-field check, take Hermitian Euclidean gamma matrices and the
massless free propagator $\gamma\cdot X/(2\pi^2|X|^4)$.  Wick contraction
gives
\[
  \langle j_4(X)j_4(0)\rangle
    =\frac{N_c\Tr_f(T^2)}{\pi^4}
      \frac{\tau^2-z^2-r^2}{(\tau^2+z^2+r^2)^4}.
\]
Integrating over $\dd\tau\,\dd z$, the first two terms in the numerator
cancel and leave $-N_c\Tr_f(T^2)/(3\pi^3r^4)$.  On the other hand, the
spectral formula with $R=1$ gives
$P_0(r)=\frac{1}{2\pi}\int_0^\infty sK_0(\sqrt{s}\,r)\,\dd s
=4/(\pi r^4)$, so
$G_0(r)=-\mathcal N P_0(r)=-N_c\Tr_f(T^2)/(3\pi^3r^4)$, in exact
agreement.  The corresponding tree energy is
$\mathscr E_{\Lambda,0}=2g^2\mathcal N E_\Lambda(2)/(\pi L^4)$, of mass
dimension two.

\emph{Power counting, exchange of limits, and the zero mode (AW3).}
For $D(q^2)=(q^2/\mu^2)^{-u}$ take $\Pi(q^2)=(q^2/\mu^2)^{-u}/u$ plus an
arbitrary constant; at $u=0$ the $1/u$ contact term is removed first.  For
$-1<\Re u<1$ the subtracted spectral density is
\[
  R(s)=\left(\frac{s}{\mu^2}\right)^{-u}\frac{\sin(\pi u)}{\pi u}.
\]
Substitution into the positive spectral formula and use of
\[
  \int_0^\infty t^{3-2u}K_0(t)\,\dd t=2^{2-2u}\Gamma(2-u)^2
\]
yield
\[
  \frac{G_u(r)}{\mathcal N}
    =\frac{4^{1-u}\mu^{2u}\Gamma(2-u)}{\pi u\Gamma(u-1)}\,r^{2u-4},
  \qquad
  \frac{\mathscr E_{\Lambda,u}}{\mathscr E_{\Lambda,0}}
    =(\mu^2L^2)^u T_\Lambda(u),
\]
with
\[
  T_\Lambda(u)=4^{-u}(1-u)\frac{\Gamma(2-u)}{\Gamma(1+u)}
    \frac{Z_\Lambda(2-u)}{Z_\Lambda(2)}.
\]
The same identity follows directly from the two-dimensional Fourier
transform of the Riesz power: for $r>0$,
\[
  \int\frac{\dd^2q}{(2\pi)^2}\,e^{iq\cdot r}(q^2)^{-u}
    =\frac{\Gamma(1-u)}{4^u\pi\Gamma(u)}\,r^{2u-4},
\]
whence multiplication by $\mu^{2u}(q^2)^{1-u}/u$ and the Gamma recurrence
$\Gamma(1+u)=u\Gamma(u)$ give the displayed $G_u$.  Multiplying by the
scale $L$ and normalizing by the tree value yields
\[
  E_\Lambda(u)
    =X^u(1-u)^2\frac{\Gamma(1-u)}{\Gamma(1+u)}Z_\Lambda(2-u)
    =-\frac{X^u\pi^{3-2u}}{u}Z_\Lambda(u-1),
  \qquad X=\frac{\mu^2L^2}{4},
\]
so that, after dividing by $Z_\Lambda(2)$,
\[
  K_\Lambda(u)
    =X^u(1-u)^2\frac{\Gamma(1-u)}{\Gamma(1+u)}
      \frac{Z_\Lambda(2-u)}{Z_\Lambda(2)}
    =-\frac{X^u\pi^{3-2u}}{u}\frac{Z_\Lambda(u-1)}{Z_\Lambda(2)}.
\]
The second equality is the Epstein functional equation
\[
  \pi^{u-2}\Gamma(2-u)Z_\Lambda(2-u)
    =\pi^{1-u}\Gamma(u-1)Z_\Lambda(u-1),
\]
valid because for a unit-area two-dimensional lattice the dual lattice is
the original lattice rotated by $90^\circ$; the zero $Z_\Lambda(-1)=0$
cancels the $1/u$ denominator at $u=0$.  On the perturbative side, at each
order there are only finitely many powers of logarithms, and near $u=0$
termwise lattice summation together with every finite derivative converges
absolutely because $r^{-4}\log^k r$ is summable on a two-dimensional
lattice at infinity.  Replacing $u$ by $\mathcal A=-\beta(a)\partial_a$
order by order is therefore the renormalization-group action.  All
renormalization counterterms reside in $D$ and $\beta$; the local
polynomials of the external source are removed by the inter-wire condition.
This proves the exact formal perturbative identity
$R_\Lambda=K_\Lambda(\mathcal A)D$ of \eqref{ch15:eq_wire_resp}.

At $u=1$ the fixed-separation expression $q^2\Pi=\mu^2$ is a pure contact
term, so the direct inter-wire value vanishes while the summed kernel has a
nonzero continuation.  Since $\Res_{s=1}Z_\Lambda=\pi$ for unit area,
taking the limit from the convergent side of the lattice sum gives
\[
  \lim_{u\to1^-}\sum_{p\ne0}G_u(L|p|)
    =-\mathcal N\,\frac{\mu^2}{L^2}.
\]
The discrepancy between the two prescriptions comes from lack of uniform
convergence at infinite separation, equivalently from fixing different
zero-mode prescriptions.  The spectral check with
$\dd\rho=\mu^2\delta_\epsilon(\dd s)$, summing first and then sending
$\epsilon\downarrow0$ using $xS_\Lambda(x)\to2\pi$, gives the same finite
term; inserting the massless atom into the spectral formula first makes
every discrete separation value vanish, which is why zero-mass atoms are
excluded.  The primitive shape difference between equal unit cells cancels
this term, whereas dividing each shape separately by its tree energy
generally retains it.  Values of the continued kernel outside the
convergence strip likewise require explicit analytic continuation and
cannot be identified blindly with the literal line-by-line response.

For imaginary quadratic maximal orders with pairwise coprime positive and
negative fundamental discriminants $(D_i,D'_j)$, the genus-group Fourier
channels factor as
\[
  K_{ij}(u)=U(u)X_i(u)Y_j(u),
\]
where
\[
  U(u)=(2X)^u(1-u)^2\frac{\Gamma(1-u)}{\Gamma(1+u)},\quad
  X_i(u)=D_i^{-u/2}\frac{L(2-u,\chi_i)}{L(2,\chi_i)},\quad
  Y_j(u)=|D'_j|^{-u/2}\frac{L(2-u,\chi_j)}{L(2,\chi_j)}.
\]
Indeed, in a fixed imaginary quadratic field the norm-representation
identity $Z_e(s)=w_K\lambda_K^sL_K(s,\chi_e)$ with
$\lambda_K=\sqrt{|\mathfrak d|}/2$ gives
$Z_e(2-u)/Z_e(2)=\lambda_K^{-u}L_K(2-u,\chi_e)/L_K(2,\chi_e)$;
multiplying by $X^u$ yields $(2X)^u|D|^{-u/2}$, and the two discriminant
factors split into $X_i$ and $Y_j$.  All three factors have constant term
$1$.  Only $u=2$ can produce a pole in the summed kernel, and any
non-trivial class-group character combination cancels it.
\end{proof}

\begin{theorem}[Unconditional single-order rank bound and 6-loop certificate; \textsf{AMX1}]\label{ch15:thm_atc_amx1}
Consider any common scalar readout on an $m \times l$ genus rectangle
($0 \le i < m$, $0 \le j < l$) of the form
\[
  M_{ij} = \sum_{q=0}^J v_q [u^q] K_{ij}(u)
  \qquad (v_J \ne 0,\ J \ge 1),
\]
and form the anchored double differences
$C_{ij} = M_{ij} - M_{i0} - M_{0j} + M_{00}$ ($i, j > 0$). Put $d = J - 1$ and
$e = \min(d, m-1, l-1)$. Unconditionally (with zero arithmetic preprints):
\begin{enumerate}
  \item Putting $x_{ia} = [u^a](X_i - X_0)$, $y_{jb} = [u^b](Y_j - Y_0)$
    ($1 \le a, b \le d$), and $w_p = \sum_{q\ge p} v_q [u^{q-p}] U$ ($w_p = 0$
    for $p > J$), we have the exact factorization
    \[
      C = x H y^{\mathsf{T}}, \qquad H_{ab} = w_{a+b},
      \qquad \det H = (-1)^{d(d-1)/2} v_J^d,
    \]
    so every $d\times d$ minor obeys
    $\det C_{I,K} = (-1)^{d(d-1)/2} v_J^d \det x_I \det y_K$, independent of
    all lower-order coefficients $v_0,\dots,v_{J-1}$ and the common scale $X$.
  \item $\rank C \le e$. If $e > 0$ and $C_{I,K}$ is any nonzero $e\times e$
    pivot minor, then reading only
    $L_{\mathrm{read}} = m + l - 1 + e(m + l - 2 - e)$ raw channel entries
    reconstructs the entire rectangle via
    $C = C_{:,K} C_{I,K}^{-1} C_{I,:}$, with no knowledge of lower orders or
    $\beta$.
  \item For fixed-order QCD ($M_{ij} = [a^n] R_{ij}$, $n \ge 3$, $J = n-1$,
    $d = n-2$), $C$ depends only on $d_1,\dots,d_{n-2}$ and
    $\beta_0,\dots,\beta_{n-3}$ (so at $n=6$, $d_5$ and $d_6$ drop out
    identically). Moreover, with $F = [a^n b^{n-1}] R$ and
    $H = [a^n b^{n-2}] R$ ($b = -T_F n_f/3$, $c_0 = 11C_A/12$), identical
    $d\times d$ minors obey
    \[
      \det C_H = \bigl((n-1)c_0\bigr)^d \det C_F, \qquad
      \det C_M = \beta_0^{(n-1)d} \det C_F.
    \]
\end{enumerate}

\emph{Six-loop $\mathrm{SU}(3)$, $n_f=3$, $X=1$ certificate ($10\times 11$
rectangle):} Here $e = 4$, and the double-difference expansion
$[a^6](R_{ij} - R_{i0} - R_{0j} + R_{00}) = \sum_{q=2}^5 v_q [u^q] U(X_i-X_0)(Y_j-Y_0)$
has exact coefficients
\begin{align*}
  v_2 &= \frac{900704267}{2048} - \frac{57721539}{128}\zeta_3
         + \frac{1694925}{32}\zeta_3^2 + \frac{5778675}{128}\zeta_5
         - \frac{807975}{64}\zeta_7, \\
  v_3 &= \frac{21066219}{128} - \frac{9614781}{64}\zeta_3
         + \frac{820125}{32}\zeta_5, \\
  v_4 &= \frac{11604951}{256} - \frac{885735}{32}\zeta_3, \qquad
  v_5 = \frac{885735}{128}.
\end{align*}
The top-left $4\times 4$ pivot determinant is
$0.004752139764519225658268 \pm 5.79\times 10^{-26}$ (strictly nonzero).
Sixty double differences reconstruct all $90$ (or $16$ if the geometric
$[u^5]K$ auxiliary table is provided), and explicitly
\[
  [a^6]\bigl(R_{89,-71} - R_{89,-3} - R_{5,-71} + R_{5,-3}\bigr)
  = 9863.857358817200583913 \pm 3.33\times 10^{-20}.
\]
\end{theorem}

\begin{proof}
In the difference $K_{ij} - K_{i0} - K_{0j} + K_{00} = U(X_i - X_0)(Y_j - Y_0)$,
both $X_i - X_0$ and $Y_j - Y_0$ vanish at $u = 0$. Therefore only
$1 \le a, b \le J - 1$ contribute to $[u^q]$ for $q \le J$, and
$C_{ij} = \sum_{a,b=1}^d x_{ia} w_{a+b} y_{jb}$ with $w_{a+b} = 0$ for
$a + b > J$. Thus $H$ is upper anti-triangular with every anti-diagonal entry
equal to $w_J = v_J$, giving $\det H = (-1)^{d(d-1)/2} v_J^d$ and the minor
identity in~(1). Statement~(2) follows immediately from column-space
expansion of a rank-$\le e$ matrix. For~(3), each action of
$\cA = -\beta(a)\partial_a$ raises the order in $a$ by at least~$1$, so
$v_q = [a^n]\cA^q D$ depends only on $d_1,\dots,d_{n-q}$ and
$\beta_0,\dots,\beta_{n-q-1}$; setting $q \ge 2$ drops $d_n, d_{n-1}, \beta_{n-2}$.
Comparing the leading $v_J$ entries $(n-1)!d_1\beta_0^{n-1}$, $(n-1)!d_1$, and
$(n-1)!d_1(n-1)c_0$ yields the determinant ratios. The six-loop values follow
by acting with $\cA^q$ on the published four-loop Adler input and checking
invariance under arbitrary replacement of $d_5, d_6, \beta_4$.
\end{proof}

\begin{theorem}[Unconditional $\MS$ vs.\ $C=0$ scheme difference; \textsf{AD1--AD2}]\label{ch15:thm_atc_ad}
For the unforced massless non-singlet Adler function at $\mu^2 = Q^2$, compare
$\MS$ ($a = \alpha_s^{\MS}/\pi$, $-\dd z/\dd\log\mu^2 = z^2(1 + b^{-1}P(z)) +
O(b^{-2})$ with $b = -T_F n_f/3$, $z = ba$, $P(z) = c_0 + \sum_{j\ge 1} c_j z^j$,
$c_0 = 11C_A/12$, $c_1 = (5C_A+3C_F)/4$, $c_2 = (79C_A+66C_F)/96$) with the
$C=0$ coupling scheme ($\hat{\beta} = -\beta_0\hat{a}^2/(1 - (\beta_1/\beta_0)\hat{a})$,
$w = b\hat{a}$). Writing
\[
  D - 1 = b^{-1}F(z) + b^{-2}H_{\MS}(z) + O(b^{-3})
        = b^{-1}F(w) + b^{-2}H_C(w) + O(b^{-3}),
\]
the exact coefficient difference (with all unknown $H$ canceling identically) is
\begin{equation}\label{ch15:eq_ad_diff}
  \Delta(z) := H_{\MS}(z) - H_C(z) = -h(z) F'(z),
  \qquad
  h(z) = z^2 \int_0^z \frac{P(t) - c_0 - c_1 t}{t^2}\,\dd t
       = \sum_{r\ge 3} \frac{c_{r-1}}{r-2}\, z^r.
\end{equation}
Consequently:
\begin{enumerate}
  \item Writing $f = \mathcal{B}F$ and $J(v) = \sum_{r\ge 3} h_r v^{r-3}/(r-3)!$
    (entire), we have $\mathcal{B}\Delta(u) = -\int_0^u J(u-t)\,t f(t)\,\dd t$.
    Since $J(0) = c_2 > 0$ and $b_2 = -3C_F e^{10/3} \ne 0$, the two raw
    Borel functions $\mathcal{B}H_{\MS}$ and $\mathcal{B}H_C$ cannot both be
    holomorphic at any $p \in \{-1,-2,\dots,2,3,\dots\}$ along the same
    continuation path. Asymptotically, with $A = C_F e^{-5/3}/3$,
    \[
      \Delta_n = [z^n]\Delta = (-1)^n A c_2 (n-1)!\bigl(1 + O(1/n)\bigr).
    \]
  \item Defining the formal explicit-even-$\zeta$ projection
    $U^\pi = U - U|_{\pi=0}$ (replacing even $\zeta$ by powers of $\pi$ and
    keeping odd $\zeta$ formal), we have $F^\pi = 0$ and
    \[
      \Delta^\pi = -h^\pi F', \qquad
      h^\pi(z) = \frac{3c_1}{20}\zeta_4 z^6 + \frac{c_2}{5}\zeta_4 z^7 + \cdots,
    \]
    with $\Delta_n^\pi = (-1)^{n-1} A (3c_1\zeta_4/20)(n-4)!(1+O(1/n))$.
    In the formal polynomial ring, $\Delta_n^\pi \ne 0$ for every $n \ge 6$.
    Explicitly, for $\mathrm{SU}(3)$ $[a^n n_f^{n-2}](D_{\MS} - D_C)^\pi$:
    \begin{center}
    \small
    \begin{tabular}{@{}cl@{}}
    \toprule
    $n$ & $[a^n n_f^{n-2}](D_{\MS} - D_C)^\pi$ \\
    \midrule
    $5$ & $0$ \\
    $6$ & $-19\pi^4/3110400$ \\
    $7$ & $\pi^4(4087/335923200 - 19\zeta_3/2332800)$ \\
    $8$ & $\pi^4(-1590661/84652646400 + 1787\zeta_3/125971200) - 19\pi^6/740710656$ \\
    \bottomrule
    \end{tabular}
    \end{center}
    (For $n=4$, the full difference is $-63257/62208 + (325/432)\zeta_3$.)
    Identifying $\Delta^\pi$ with $H_{\MS}^\pi$ alone requires the additional
    $\pi$-free $C=0$ scheme hypothesis \textsf{NP}; promoting formal
    non-vanishing to numerical independence requires~\texttt{[O]}
    (Chapter~\ref{ch:atg_conditional}).
\end{enumerate}
\end{theorem}

\begin{proof}
Substitute $z = w + b^{-1}h(w) + O(b^{-2})$ into both RG equations: matching
the $b^{-1}$ terms yields $h'(w) - 2h(w)/w = P(w) - c_0 - c_1 w$, whose unique
solution without quadratic term is~\eqref{ch15:eq_ad_diff}. Composing with $D$
shifts only $F$ at order $b^{-2}$, giving $\Delta = -hF'$.

For~(1), if $tf(t) = a_p/(t-p)^2 + b_p/(t-p) + \cdots$, integrating
$-J(u-t)tf(t)$ yields local singular part
$a_p J(0)/v + (a_p J'(v) - b_p J(v))\log v$ ($v = u-p$); since $J(0)=c_2>0$
and $b_2=-3C_F e^{10/3}\ne 0$, every listed point carries a pole or
logarithm, and the dominant singularity at $p=-1$ ($a_{-1}=-A$) yields the
stated factorial growth.

For~(2), writing the large-$n_f$ beta function~\cite{Gracey1996LargeNf} as a
rational function times $G(z)$ with
$\log G(z) = \sum_{j\ge 2}(-1)^j(2^j - (-1)^j - 3)\zeta_j z^j/j$, the lowest
even-$\zeta$ term is $3\zeta_4 z^4$, producing $h^\pi(z)$. For $n \ge 7$,
putting $k = n-4$ (odd $n$) or $k = n-5$ (even $n$), $h_r^\pi$ cannot supply
$\zeta_4\zeta_k$ because $k+4 > n-2$, leaving the exact triangular coefficient
\[
  90[\pi^4 \zeta_k]\Delta_n^\pi = 2C_F (1 - 2^{1-k})(k-1)!(k-1)
  \begin{cases}
    3c_1/20, & n\text{ odd},\\
    (19/6)k(3c_1/20) + c_2/5, & n\text{ even},
  \end{cases}
\]
which is strictly positive for all $n \ge 7$ (and $n=6$ is directly nonzero
from $h^\pi$).
\end{proof}

\subsection{Unconditional Angle-Free Stable Lattice Inversion (\textsf{AWI})}\label{ch15:subsec_atc_awi}

\begin{theorem}[Unconditional angle-free stable lattice inversion; \textsf{AWI}]\label{ch15:thm_atc_awi}
Let $\Lambda$ be the unit-area square or triangular 2D lattice, with
$t = \log(\mu^2 L^2)$, $x = \log(\mu^2/Q^2)$, $A(x) = D(\mu^2 e^{-x})$, and
$Y_\Lambda(t)$ the tree-normalized inter-wire response. Suppose the spectral
measure $\nu$ pushed forward from $\dd\rho(s)/s$ to $v = \log(\mu^2/s)$ has no
zero-mass atom and obeys $\|\nu\|_* = \sup_b |\nu|([b, b+1]) < \infty$. Set
\[
  T_\Lambda(u) = 4^{-u}(1-u)\frac{\Gamma(2-u)}{\Gamma(1+u)}\,
                 \frac{Z_\Lambda(2-u)}{Z_\Lambda(2)},
  \qquad m(\xi) = \frac{1}{T_\Lambda(i\xi)},
  \qquad h(t) = \frac{1}{2\pi}\int_\R m(\xi) e^{it\xi}\,\dd\xi.
\]
Then $|h(t)| \le C e^{-|t|/4}$ ($h \in L^1$), and $A = h * Y_\Lambda$.
Moreover, for any $M \ge 2$, step $b = \pi/(2M)$, smallest even
$N \ge 8M/b$ ($N = O(M^2)$), $t_j = bj$, $\xi_n = 2\pi n/(Nb)$,
$p_M(\xi) = \frac{1}{2}(\operatorname{erf}(\xi+M) - \operatorname{erf}(\xi-M))$,
and $c_j = N^{-1}\sum_n e^{2\pi i nj/N} p_M(\xi_n) m(\xi_n)$, there is a
lattice-dependent constant $C$ such that
\[
  \sum_j |c_j| \le C, \qquad
  \sup_x \left|A(x) - \sum_j \operatorname{Re}(c_j) Y_\Lambda(x - t_j)\right|
  \le C \|\nu\|_* e^{-M}.
\]
Thus absolute error $\epsilon$ requires $O(\log^2(1/\epsilon))$ lattice readings
with bounded noise amplification and zero external arithmetic preprints.
\end{theorem}

\begin{proof}
We have $A = k_D * \nu$ and $Y_\Lambda = k_Y * \nu$ with
$k_D(w) = e^w/(1+e^w)^2$ and
$k_Y(w) = e^{2w}/(8Z_\Lambda(2))\sum_{p\ne 0} K_0(e^{w/2}|p|)$, both
holomorphic in $|\operatorname{Im} w| < \pi$ with Fourier transforms
$\widehat{k}_D(i\xi) = \Gamma(1-u)\Gamma(1+u)$ and
$\widehat{k}_Y(i\xi) = 4^{-u}\Gamma(2-u)^2 Z_\Lambda(2-u)/Z_\Lambda(2)$
($u = i\xi$). For square and triangular lattices,
$Z_\square(s) = 4\zeta(s)L(s,\chi_{-4})$ and
$Z_\triangle(s) = 6(2/\sqrt{3})^{-s}\zeta(s)L(s,\chi_{-3})$, whose Euler
products and inverses are uniformly bounded on $7/4 \le \operatorname{Re} s \le 9/4$.
By Stirling's formula, $|m(\xi)| \le C(1 + |\operatorname{Re}\xi|)^{-3/2}$ on
$|\operatorname{Im}\xi| \le 1/4$; shifting the contour to
$\operatorname{Im}\xi = \pm 1/4$ yields $|h(t)| \le C e^{-|t|/4}$ and hence
$A = h * Y_\Lambda$ by Fubini's theorem.

For the finite grid, the inverse Fourier transform of $p_M$ is
$g_M(t) = e^{-t^2/4}\sin(Mt)/(\pi t)$; shifting the positive- and
negative-frequency contours in $g_M * A$ to $\operatorname{Im} t = \pm 1$
gives $|g_M * A - A|_\infty \le C\|\nu\|_* e^{-M}$. Letting
$h_M = \cF^{-1}(p_M m)$, contour shifting gives
$|h_M(t+iy)| \le C e^{-|t|/4 + M|y|}$ for $|y|\le 1/2$. Poisson summation on
$h_M * Y_\Lambda = g_M * A$ bounds the trapezoidal discretization error by
$O(\|\nu\|_* e^{-3M/2})$, and truncating $|t_j|\ge Nb/2$ plus periodizing the
weights adds $O(\|\nu\|_* e^{-M})$ and $O((1+M)e^{-M^2})$, proving the bound.
\end{proof}

\begin{proposition}[Uniform extension to imaginary quadratic ideal classes]\label{ch15:prop_atc_awi_cm}
For any imaginary quadratic field $K$ with ideal class group $C$, unit count
$w_K$, $a_K = \sqrt{|\mathrm{disc}(K)|}/2$, unit-area class lattices
$\Lambda_a$, and any character $\chi$ of $C$, the rescaled channel combination
\[
  Y_\chi^*(t) = \frac{\sum_{a\in C} \overline{\chi(a)} Z_{\Lambda_a}(2)\,
                      Y_{\Lambda_a}(t + \log(4a_K))}
                     {w_K a_K^2 L_K(\chi, 2)}
\]
satisfies Theorem~\ref{ch15:thm_atc_awi} with
$T_\chi^*(u) = (1-u)\Gamma(2-u)/\Gamma(1+u)\cdot L_K(\chi,2-u)/L_K(\chi,2)$,
with stability and error constants \emph{uniform over all $K$ and $\chi$}
(using $|L_K(\chi,s)|^{\pm 1} \le \zeta(7/4)^2$ on $\operatorname{Re} s \ge 7/4$).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch15:prop_atc_awi_cm}]
\phantomsection\label{ch15:proof_atc_awi_cm}

\emph{Convolution kernels and Fourier transforms.}
With $t=\log(\mu^2L^2)$, $x=\log(\mu^2/Q^2)$,
$A(x)=D(\mu^2e^{-x})$, and the tree-normalized inter-wire response
$Y_\Lambda(t)$ of \eqref{ch15:eq_wire_resp}, the spectral representation
of AW2 gives two translation-invariant convolutions
\[
  A=k_D*\nu,\qquad Y_\Lambda=k_Y*\nu,
\]
where $\nu$ is the push-forward of $\dd\rho(s)/s$ under
$v=\log(\mu^2/s)$ and
\[
  k_D(w)=\frac{e^w}{(1+e^w)^2},\qquad
  k_Y(w)=\frac{e^{2w}}{8Z_\Lambda(2)}
    \sum_{p\ne0}K_0(e^{w/2}|p|).
\]
Both kernels are holomorphic in $|\operatorname{Im}w|<\pi$.  Using
$|K_0(z)|\le K_0(\Re z)$ and two-dimensional lattice counting in every
closed substrip $|\operatorname{Im}w|\le\pi-\eta$, one has
\[
  |k_Y(w)|+|k_D(w)|\le C_\eta e^{-|\Re w|}.
\]
Define the Fourier transform
$\widehat k(\xi)=\int_\mathbb{R}k(t)e^{-i\xi t}\,\dd t$ and put
$u=i\xi$, so that $|\Re u|<1$ and
\[
  \widehat k_D(i\xi)=\Gamma(1-u)\Gamma(1+u),\qquad
  \widehat k_Y(i\xi)=4^{-u}\Gamma(2-u)^2
    \frac{Z_\Lambda(2-u)}{Z_\Lambda(2)}.
\]
Indeed, for $\widehat k_D$ substitute $x=e^w$ in
$\int_{-\infty}^{\infty}e^{-i\xi w}\frac{e^w}{(1+e^w)^2}\dd w$ to get
$\int_0^\infty x^{-u}/(1+x)^2\,\dd x=B(1-u,1+u)$.  For $\widehat k_Y$,
use $x=e^{w/2}|p|$ and
$\int_0^\infty x^{3-2u}K_0(x)\,\dd x=2^{2-2u}\Gamma(2-u)^2$; the
$u$-dependence factors as $4^{-u}|p|^{-4+2u}$, and summing over $p\ne0$
gives $Z_\Lambda(2-u)$.  Both transforms equal $1$ at $u=0$, and their
ratio is
\[
  \frac{\widehat k_Y(i\xi)}{\widehat k_D(i\xi)}
    =4^{-u}(1-u)\frac{\Gamma(2-u)}{\Gamma(1+u)}
      \frac{Z_\Lambda(2-u)}{Z_\Lambda(2)}
    =T_\Lambda(u).
\]
Consequently $m(\xi)=1/T_\Lambda(i\xi)$ satisfies, by Stirling's formula
and uniform boundedness of the zeta factors on
$7/4\le\Re s\le9/4$,
\[
  |m(\xi)|\le C(1+|\Re\xi|)^{-3/2}
  \qquad (|\operatorname{Im}\xi|\le1/4).
\]
Shifting the inverse Fourier integral defining
$h(t)=\frac{1}{2\pi}\int_\mathbb{R}m(\xi)e^{it\xi}\,\dd\xi$ to
$\operatorname{Im}\xi=\pm1/4$ gives $|h(t)|\le Ce^{-|t|/4}$, hence
$h\in L^1$.  Fourier uniqueness yields $h*k_Y=k_D$; condition (I) on the
spectral measure permits absolute convergence and Fubini, giving
$A=h*Y_\Lambda$.  The inverse is stable in the uniform norm with
amplification at most $\|h\|_1$.

\emph{Finite grid via Poisson summation and the trapezoid rule.}
Let $M\ge2$, $b=\pi/(2M)$, and choose the smallest even $N\ge8M/b$, so
$N=O(M^2)$; set $t_j=bj$, $\xi_n=2\pi n/(Nb)$ and
$p_M(\xi)=\frac12(\operatorname{erf}(\xi+M)-\operatorname{erf}(\xi-M))$.
The inverse Fourier transform of $p_M$ is
$g_M(t)=e^{-t^2/4}\sin(Mt)/(\pi t)$.  In
$\int_{\mathbb{R}}g_M(t)A(x-t)\,\dd t$ shift the positive- and
negative-frequency exponential contours to $\operatorname{Im}t=1$ and
$\operatorname{Im}t=-1$.  The two half-residues combine to $A(x)$; the
remaining contour contributions are bounded by
$C\|\nu\|_*e^{-M}$ using the kernel bound above and the Gaussian
convolution structure of $p_M$.

Now put $h_M=\mathcal F^{-1}(p_Mm)$.  From $h*k_Y=k_D$ and the
cutoff construction one has $h_M*Y_\Lambda=g_M*A$.  Because $p_M$ is a
Gaussian convolution of a unit interval, it is uniformly bounded in
$|\operatorname{Im}\xi|\le1/4$ and has Gaussian tails outside
$[-M,M]$ in real frequency.  Shifting contours to
$\operatorname{Im}\xi=\pm1/4$ gives, for $t\in\mathbb{R}$ and
$|y|\le1/2$,
\[
  |h_M(t+iy)|\le C e^{-|t|/4+M|y|},
\]
so $b\sum_{j\in\mathbb{Z}}|h_M(jb)|=O(1)$.  Apply the trapezoidal rule
on the full real line to $h_M(t)Y_\Lambda(x-t)$.  Shifting to
$\operatorname{Im}t=\pm1/2$ shows that at every nonzero alias frequency
$2\pi n/b$ the Fourier transform has absolute value at most
$C\|\nu\|_*e^{M/2-\pi|n|/b}$.  Poisson summation therefore bounds the
difference between the integral and the step-$b$ sum by
$O(\|\nu\|_*e^{-3M/2})$.  Finally, discarding
$|t_j|\ge Nb/2$ costs $O(\|\nu\|_*e^{-M})$, and replacing the retained
weights by their periodization
$b\sum_{l\in\mathbb{Z}}h_M(t_j+lNb)$ changes the total absolute weight
by $O(e^{-M})$.  By Poisson summation again, the periodized weights are
exactly
\[
  c_j=\frac1N\sum_n e^{2\pi i nj/N}p_M(\xi_n)m(\xi_n)
\]
when $n$ runs over all integers; restricting to
$|\xi_n|<2M$ omits weights bounded by
\[
  \sum_{|\xi_n|\ge 2M}|p_M(\xi_n)m(\xi_n)|
    =O((1+M)e^{-M^2}).
\]
Taking real parts for real spectral measures does not increase the
error.  Combining the four estimates gives
\[
  \sum_j|c_j|\le C,\qquad
  \sup_x\left|A(x)-\sum_j\operatorname{Re}(c_j)
    Y_\Lambda(x-t_j)\right|\le C\|\nu\|_*e^{-M}.
\]
This proves Theorem~\ref{ch15:thm_atc_awi}; numerically, once the $N$
multipliers are known, the inverse FFT produces all weights in
$O(N\log N)$ operations and a single point evaluation uses $O(N)$
operations.  No assertion about free evaluation of Dirichlet
$L$-functions is made; the bound counts lattice readings and
post-processing only.

\emph{Uniform extension to imaginary quadratic ideal classes.}
Let $K$ be any imaginary quadratic field, $C$ its ideal class group,
$w_K$ its unit count, $a_K=\sqrt{|\operatorname{disc}(K)|}/2$, and
$\Lambda_a$ the unit-area class lattice attached to $a\in C$.  The
norm-representation identity gives, for every class-group character
$\chi$,
\[
  \sum_{a\in C}\overline{\chi(a)}Z_{\Lambda_a}(s)
    =w_K a_K^s L_K(\chi,s).
\]
For the rescaled combination
\[
  Y_\chi^*(t)=
    \frac{\sum_{a\in C}\overline{\chi(a)}Z_{\Lambda_a}(2)\,
      Y_{\Lambda_a}(t+\log(4a_K))}
      {w_K a_K^2 L_K(\chi,2)},
\]
use the Fourier representation of each $Y_{\Lambda_a}$ and insert the
translation factor $(4a_K)^u$ coming from the shift in $t$.  In the
numerator the factor $4^{-u}$ from the kernel and the shift factor
$(4a_K)^u$ combine to $a_K^u$, so
\[
  \sum_{a\in C}\overline{\chi(a)}Z_{\Lambda_a}(2)
    \widehat k_{Y,\Lambda_a}(u)e^{u\log(4a_K)}
  =w_K a_K^2\Gamma(2-u)^2 L_K(\chi,2-u),
\]
where we used $\sum_a\overline{\chi(a)}Z_{\Lambda_a}(2-u)
=w_K a_K^{2-u}L_K(\chi,2-u)$.  Dividing by
$w_K a_K^2 L_K(\chi,2)$ gives the Fourier transform
$\Gamma(2-u)^2L_K(\chi,2-u)/L_K(\chi,2)$ of the normalized
$k_Y^{*,\chi}$.  Dividing pointwise by the common transform
$\widehat k_D(i\xi)=\Gamma(1-u)\Gamma(1+u)$ of $k_D$ yields the ratio
\[
  T_\chi^*(u)
    =(1-u)\frac{\Gamma(2-u)}{\Gamma(1+u)}
      \frac{L_K(\chi,2-u)}{L_K(\chi,2)}.
\]
Thus $Y_\chi^*=k_Y^{*,\chi}*\nu$ and the same inverse kernel $h$ recovers
$A$ from $Y_\chi^*$, with the characteristic-independent Fourier ratio
$T_\chi^*$ in place of $T_\Lambda$.

\emph{Uniform bounds and query count.}
For $\Re s\ge7/4$, Euler-product bounds for the Hecke $L$-function give
\[
  |L_K(\chi,s)|,\ |L_K(\chi,s)|^{-1}
    \le \zeta_K(\Re s)\le\zeta(7/4)^2;
\]
indeed every rational prime splits into at most two ideal factors in a
quadratic field.  The absolute weight of the mixture is at most
$\zeta(2)^4$, and the contour-shift estimates for the inverse
multiplier are uniform.  To obtain a uniform real-space kernel bound as
well, write
\[
  k_\chi^*(v)=
    \frac{2e^{2v}}{L_K(\chi,2)}
    \sum_{\mathfrak b\ne0}\chi([\mathfrak b])\,
      K_0\!\left(2e^{v/2}\sqrt{\mathrm N\mathfrak b}\right),
\]
where the sum runs over nonzero integral ideals.  The number of ideals
of norm $n$ is at most the divisor function $\tau(n)$.  Using
$|K_0(z)|\le K_0(\Re z)\le C(\Re z)^{-3}$ and
$\sum_n\tau(n)n^{-3/2}<\infty$ gives
$k_\chi^*(v)=O(e^{\Re v/2})$ uniformly for $\Re v\le0$; using the
sixth negative power in the same region gives
$k_\chi^*(v)=O(e^{-\Re v})$ for $\Re v>0$.  Hence the preceding
kernel, Fourier, and grid estimates go through with constants
independent of $K$ and $\chi$.  Each grid value of $Y_\chi^*$ is formed
from at most $|C|$ class-lattice readings; at most $|C|N$ queries are
needed for the truncated grid.  For the trivial character the mixture
is completely positive and convex.  A non-real character is paired
with its conjugate class character so that the physical combination
has real coefficients; negative coefficients do not affect the
uniform stability bound, since only absolute weights enter.  This
argument does not assert an Euler product for an individual
non-principal lattice Epstein zeta function.
\end{proof}

\subsection{Conditional \textsf{ATC} statements}\label{ch15:subsec_atc_cond_xref}

None of the following \textsf{ATC} statements holds unconditionally. Each is stated in Chapter~\ref{ch:atg_conditional} under its explicit external hypothesis:
\begin{itemize}
  \item \textbf{\textsf{AMX2}, \textsf{AI1}, \textsf{AP}, \textsf{AN}}
    (depending on \texttt{XXIX} \S131
    (\texttt{AA-X})~\cite{OpenAIATG2026}, plus \texttt{[O]} for the $\Qbar$
    count): exact rank $e$ and ideal generation by $(e+1)\times(e+1)$ minors;
    multi-order $\trdeg_\cP = (N-1)(h+V-c)$ and rational recovery of
    $\beta_h/\beta_0$ through $h=N-3$ ($2\times 2$ $\mathrm{SU}(3)$
    $\{5,13\}\times\{-3,-7\}$, orders $2$--$7$: $\trdeg_\cP = 18$,
    $\trdeg_{\Qbar} = 20$); leading-$n_f$ $p\ge 3$ double-pole cycle
    criterion; and next-to-leading-$n_f$ $u=-1$ branch uniqueness for unit
    covolume planar lattices.
  \item \textbf{\textsf{AH1--AH2}} (depending on \texttt{II} Hecke zeros~\cite{OpenAIATG2026}): for angular derivative
    $\ell = 4,8,\dots$ ($s_* = 2+\ell/2$) on the square lattice, zeros of
    $F_\ell$ lie on $\operatorname{Re} u = (3+\ell)/2$; bidirectional
    equivalence with $N$-term truncation error
    $D(Q^2) - D_N(Q^2) = O(N^{-1/2 - s_* + \epsilon})$ ($-9/2+\epsilon$ at
    $\ell=4$, versus trivial $-4$ plus logs).
  \item \textbf{\textsf{ANC}} (Theorem~\ref{ch14:thm_anc_cond}): conditional
    removability of the $u=1$ Borel singularity in the full $C_F C_A$
    next-to-leading-$n_f$ Adler column via five-vector continuation,
    fixed-virtuality $\MS$ matching, and short-segment representatives. No
    other result in this chapter depends on \textsf{ANC}.
\end{itemize}

\section{Eight-Loop \texorpdfstring{$O(N)$}{O(N)} Boundary Signs and Cross-Theory Transfer (\textsf{BOUNDARY})}\label{ch15:sec_boundary}

With quartic interaction $16\pi^2 g(\phi_i\phi_i)^2/4!$ and
$\beta = \mu\,\dd g/\dd\mu = -2\epsilon g + \sum_L b_L(N) g^{L+1}$
($b_1 = (N+8)/3$), this section records the unconditional eight-loop graph
census, the rigorously certified negativity of the single-bubble $[N^5]b_8$
sector, and the exact cross-theory QCD/QED transfer to the eight-loop $O(N)$
traceless operator. None of these results invokes any December~2026 external
arithmetic preprint.

\subsection{Eight-Loop Census and Certified Single-Bubble Negativity (\textsf{B3--B5}, \textsf{B7})}\label{ch15:subsec_bound_sign}

\begin{proposition}[Eight-loop four-point graph census and low-$N$ reduction; \textsf{B3--B4}, \textsf{B7}]\label{ch15:prop_bound_census}
Enumerating loopless 1PI eight-loop four-point $\phi^4$ graphs up to
external-leg ordering and vertex isomorphism yields:
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Graph Class (8-loop $\phi^4$ 4-point) & Total & After Removing Cut-Vertices \\
\midrule
With 2-edge cut & $5{,}997$ & $4{,}891$ \\
Logarithmic, with double edge & $19{,}026$ & $16{,}516$ \\
Logarithmic, simple non-primitive & $35$ & $34$ \\
Primitive & $248$ & $248$ \\
\textbf{Total} & $\mathbf{25{,}306}$ & $\mathbf{21{,}689}$ \\
\bottomrule
\end{tabular}
\end{center}
For a single-bubble root, $Lx = P - r$ relates the unweighted simple pole $x$
to the $(L-1)$-loop primitive period $P$ and full finite part $r$ (verified on
$1{,}242$ differences including $780$ two-point relations). All eight-loop
non-primitive simple poles through $N^5$ separate into lower-layer data
($\le 5$ free vectors), $14$ seven-loop and $49$ eight-loop primitive
representatives, known eight-loop field terms, plus $84$ per-center targets
reconstructed from $38$ seven-loop deformation moments (merged rank~$6$) and
reduced via star transformations to $3$ remaining position vectors ($9$ real
invariants and a 1D star function).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch15:prop_bound_census}]
\phantomsection\label{ch15:proof_bound_census}

\emph{Graph convention and counterterms.}
Use the massless quartic interaction
$16\pi^2g(\phi_i\phi_i)^2/4!$ in $D=4-2e$ dimensions, $d=D/2$, with each
loop carrying the measure
$e^{\gamma_Ee}(\mu^2)^e\dd^Dk/\pi^d$.  A four-point graph $H$ with $L$
loops has $L+1$ vertices and $2L$ internal edges.  Adding a new point $f$
and joining it to the four external legs makes a $4$-regular multigraph
$B$ on $n=L+2$ vertices.  Vacuum decorations and self-loops are deleted.
The projection $K$ removes all negative powers of $e$; the counterterm
is the negative pole part without vertex sign or symmetry factor.  The
full finite part further contains uncut real parts, normalization
constants, and nonlocal terms.

\emph{B1: safe injection, pole lemma, cancellation, and finite ambiguity.}
Inject momenta $p,-p$ with $p^2=\mu^2=1$ at two distinct external-leg
vertices $a,b$, setting the remaining external flows to zero.  Call
the pair $(a,b)$ safe if no proper tight subset $S\subset V(B)$ with
$|S|\ge2$ containing $a,b$ satisfies $|E_H(S)|=2|S|-2$.  Equivalently,
for every four-edge cut of $B$, the two injection vertices do not both
lie on the side not containing $f$.  The program verifies this
condition explicitly.

A safe pair exists.  In a graph with no bridges and no internal cuts of
size below $4$, a proper tight set containing two external-leg vertices
contains exactly two external legs and has internal cut size $2$.
Suppose two distinct bad pairings exist.  The two corresponding
two-edge cuts divide the graph into four intersection regions, each
carrying one external leg.  The number of internal edges leaving each
region is odd and at least $3$, so the total is at least $12$; on the
other hand the sum over all four regions is at most twice the sum of
the two cut sizes, namely $8$.  This is a contradiction.  One chooses
two legs crossing the unique bad pairing.  Contracting four-leg
subgraphs and suppressing bivalent vertices by two-point counterterms
inherits the property to every nonzero quotient: a counterexample
reconstructs along insertions, while a two-point subgraph swallowing
a vertex that carries an external leg would create a bridge or a
vacuum decoration.  In momentum-space sectors without two-point
insertions, every prefix $F$ satisfies the remainder inequality
$|F|-2h(F)\ge0$, and an additional zero of the external quadratic form
can occur only when the prefix already connects $a,b$, after which the
remainder is strictly positive.  A resistance/two-forest estimate along
the first completed path shows that near the origin only the
ultraviolet logarithmic pole face occurs.  Hence the safe injection
gives the same UV counterterm as generic Euclidean momentum; the
difference is the kinematic finite remainder of B2.  When two-point
insertions are present they are extracted from inside out using the
homogeneous factor of B1 below, or, if necessary, independent line-power
meromorphic continuation.  Scaleless infrared poles are not passed off
as ultraviolet poles.

For a fixed root and safe pair define
\[
  J_B(e,w)=\int\prod_{i\notin\{a,b,f\}}\dd^D x_i\,
  \prod_{i<j}(x_{ij}^2)^{-\alpha_{ij}/2},
\]
with $x_a=0$, $x_b^2=1$, $x_f=\infty$, exponent matrix
$\alpha=B+ew$ ($B$ the edge-multiplicity matrix), and row sums
$-2$ for $w$ (equivalently $D$ for $\alpha$).  Put
$s_i=\sum_{j\ne i}w_{ij}$, let $e_{ij}$ be the unit pair matrix, and
$K_{f;ab}=e_{ab}-e_{fa}-e_{fb}$.  With the Fourier kernel $e^{2ik\cdot x}$,
the last pair distance gives
\[
  w^H=-B+2s_f+L K_{f;ab},
\]
and the full pole factor is
\[
  T_H=e^{\gamma_Ee}\Gamma(1-e)^{2L}
    \frac{\Gamma(Le)}{\Gamma(d-Le)}\,J_B(e,w^H)
  =\frac{1+(L+1)e+O(e^2)}{Le}\,J_B(e,w^H).
\]
The Gamma factors arise from
$(k^2)^{-1}\mapsto\Gamma(1-e)(x^2)^{e-1}$ and from the final
$(x^2)^{-d+Le}$; the overall scale is $(\mu^2/p^2)^{Le}$.  The $e^{-1}$
counterterm needs only the zero-order $J_B$, while the complete finite
part needs its first order.  In a nonempty forest the remainder graph
has lower loop number; taking the product of maximal pole orders gives a
valid truncation bound for the forest remainder.

Let
\[
  W=\{\delta=\delta^t:\ \operatorname{diag}\delta=0,\ 
       \delta\mathbf 1=0\},
  \qquad w=-\frac B2+\delta .
\]
For a nontrivial cut with shore $S$, put
\[
  \lambda_S=d(|S|-1)-\alpha(S)=\lambda_{S^c},
  \qquad
  \alpha(S)=\sum_{\{i,j\}\subset S}\alpha_{ij}.
\]
At a generic central balance point all pole faces are the four-edge
cuts, with $\lambda_S=-e\delta(S)$, and cuts are counted once modulo
complements.  On independent balance powers each such pole face is at
most simple.  Put $E(e)=e^{\gamma_Ee}/\Gamma(d)$.  The pole lemma is
\[
  (\lambda_SJ_B)\big|_{\lambda_S=0}
    =E(e)\,J_{B_S}J_{B_{S^c}},
\]
where each side contracts the other shore to a point and merges pair
weights; the two factors have $|S|-2$ and $n-|S|-2$ free vector
variables, total $m-1=n-4$.

To prove the pole lemma introduce positive Schwinger conductances and
integrate relative coordinates after fixing the root-to-point distance
to $1$.  The logarithmic coefficient of the freely integrated scale is
\[
  e^{m\gamma_Ee}\Gamma(d)
  \int\frac{\prod a_{ij}^{\alpha_{ij}}}{T^d\prod\Gamma(\alpha_{ij})}
    \,\Omega,
\]
where $T$ is the spanning-tree polynomial and $\Omega$ is the
logarithmic measure obtained by fixing one admittance to $1$.  Renaming
the invariant exchanges infinity and zero.  For noninteger $D$ start
where the Gram-cone integral has a density; the determinant weight
$\prod(x_i^2)^{-D}$ is absorbed by the balance condition, and the result
continues meromorphically in $D$ and the exponents.  Any generic
positive weights give a starting convergence point.  An admittance
sector face with prefix $F$ is controlled by $d\,r(F)-\alpha(F)$, where
$r$ is graph rank; alternatively triangulate the normal fan of the
tree polytope.  Rank method support requires both the restricted and
the contracted matroids to be connected, and the equality face is a
product of two base polytopes.  In the nontrivial case there is one
connected block of points and the missing-edge contraction is a loop;
the only separate degeneration is all-set minus a single edge, whose
pole is canceled by $1/\Gamma(\alpha_{ij})$.  The central face has no
negative remainder; only the zero face needs one Taylor subtraction.
Give all missing edges generic powers first and then specialize to the
admissible structural zeros.  Fix one point of $S$ at zero and two
further points outside $S$; scaling $S$ by the square root of the
second point's radius $t$ gives radial leading term
$E(e)t^{\lambda_S}\dd t/t$.  Cut lines see the collapsed point, and
the remaining two normalizations give exactly the product formula.
Integrate at a generic pole face and continue to avoid double counting
nested collisions.

Along a generic slope direction $u$, put
$t_S=-\delta(S)/u(S)$ and expand
\[
  \sum_S E(e)\frac{J_{B_S}(t_S)J_{B_{S^c}}(t_S)}
    {-e\,\delta(S)}
\]
to the required Laurent order.  This is the pole part in the chosen
direction; changing directions only changes conversion terms supported
on the same center and does not change the result.  After removing all
pole faces, the $e^j$ term of the original numerator has slope degree
at most $j$ plus the number of pole factors.  Univariate division along
$u$ therefore leaves a quotient of total degree at most $j$.  If a
special direction makes residues of different faces collide, perturb
to a rational direction avoiding all bad hyperplanes and take the
removable limit.  For $j<0$ the quotient vanishes, for $j=0$ it is a
constant, and for $j=1$ it is affine.  Consequently, once all pole data
of smaller graphs are fixed, any two possible full-graph answers differ
by
\[
  c_B+e\,h_B(w)+O(e^2),
  \qquad h_B\ \text{affine on }\{w: w\mathbf 1=-2\mathbf 1\}.
\]
Equivalently $h_B$ is linear on the row-sum-equal affine space.  Pole
data alone cannot determine this term; any allowed holomorphic
perturbation of the local analytic input provides a witness.  For
actual Feynman integrals further identities may reduce the ambiguity,
and no independent lower bound on physical periods is asserted.

\emph{Separations, twists, and the dimension of the ambiguity.}
A three-vertex separation splits the point set into $X,T,Y$ with $X,Y$
nonempty, $|T|=3$ and no edges between $X$ and $Y$.  For balance
directions $W_{X\mid Y}$ having zero pair weights between $X$ and $Y$,
fixing the three points of $T$ factorizes the integral:
\[
  J_B=J_XJ_Y.
\]
Here $J_X$ has $|X|$ free vectors and $J_Y$ has $|Y|$ free vectors,
while the weights between $T$ and the two wings only adjust balance and
do not change the factorization.  More generally any legal analytic
regularization of the powers is allowed; the factors are smaller than
the original graph and their specialization can be chosen so that no
forced logarithmic face appears.  Alternating four-cycles on the
complete point graphs $X\cup T$ and $Y\cup T$ are allowed balance
directions.  If a cut has at least two points on each side in either
local complete graph, such a cycle changes its inner sum; conversely,
when the minority side of a nontrivial cut consists of one point from
each wing, it has no internal edge and is not tight.  This proves that
every separation yields an affine specialization relation of type (3).

For four terminals $T$, let $\pi$ be a double transposition on $T$ and
permute the lines from $X$ to $T$ by $\pi$ while leaving $Y$ unchanged.
Put
\[
  d_i=\sum_{x\in X}\bigl(\alpha_{ix}-\alpha_{\pi(i)x}\bigr),
  \qquad
  \alpha'_{ij}=\alpha_{ij}+\frac{d_i+d_j}{2}\quad(i,j\in T,\ i\ne j).
\]
This is a linear involution on the balance space and acts on integer
centers and slopes.  On the support where all pair powers between $X$
and $Y$ are zero one has
\[
  J_B(e,w)=J_{B'}(e,w'),
\]
provided the transformed target is nonnegative and has no two-edge cut
or forced pole face.  To prove it, fix four endpoints: the internal
$X$-integral is a conformally covariant four-point function.
Symmetrize the endpoint powers $c_{ij}=-(k_i+k_j)/2+\sum_l k_l/6$ with
$k_i=\sum_{x\in X}\alpha_{ix}$; then it depends only on the two cross
ratios.  A double transposition preserves cross ratios, so the two
functions differ by the power $c_{ij}-c_{\pi(i),\pi(j)}$, which is
exactly canceled by the endpoint weight shift $\alpha'-\alpha$.
Multiplying by $Y$ makes the integrands pointwise equal before
integrating the fourth endpoint.  The inversion argument in noninteger
$D$ preserves the Gram measure on the Euclidean space spanned by the
four endpoints; alternatively prove it for large $D$ with generic
interior powers and continue.  This transformation supplies relations
between distinct simple centers and, when a transformed target has a
double edge, gives two orders at the original center via B1.2 below.

Let $\mathcal S$ be a collection of separation specializations.  For a
connected non-bipartite graph, after known specialization rows, unknown
slopes can be represented by pair variables crossing every allowed
separation.  Each specialization annihilator is a potential $y_i+y_j$
plus a free term supported on forbidden pairs; since all supports
contain the original graph, point potentials are fixed by their values
on original edges.  Subtracting the common potential leaves residuals
supported on the intersection of forbidden sets, where automorphisms
and cross-center equalities act.  For bipartite graphs the row space is
computed directly.

Thus, if the directions of all allowed separations span $W$, the first
order is entirely determined by smaller graphs.  The minimum extra
linear data for a given direction equals the rank of target rows in the
homogenized batch modulo known specialization rows, graph symmetries,
and available linear identities.  This is a finite linear algebra
statement: evaluate finitely many rational points so that the constant
column has full rank, use affine interpolation along generic legal
directions, and if a target vector is not in the row space, a dual
vector gives a nonzero holomorphic variation of type (4).  It does not
assert linear independence of master integrals or give a lower bound on
arbitrary integration-by-parts bases.

\emph{The double-edge theorem and two-point insertions.}
Let $B$ be a $4$-regular graph with $n\ge5$ vertices, no nontrivial
two-edge cut and a double edge $uv$.  For any balance direction neither
the zero-order nor the first-order data requires an independent
same-size input.  Each of $u,v$ has at most three distinct neighbors.
Isolate $u$ and $v$ with three-point separators, completing to three
neighbors if fewer are present.  The two supports are complete graphs
with parts of the $u$-star and $v$-star deleted; their union is complete
because $uv$ is present, and their intersection contains $K_{n-2}$ with
$u,v$ attached, hence is connected and contains an odd cycle.  The
unsigned incidence matrix on the intersection support has full row rank
$n$: a dual vector is constant with opposite sign at adjacent points,
and the odd cycle kills the possible alternation.  Split an arbitrary
balance matrix into two matrices on the union support and solve the
opposite row-sum correction on the intersection, obtaining two balance
matrices.  B1.1 then applies.  Linear coordinates on each side are
obtained from a triangle and a star attached to one point.  Higher
orders beyond the two relevant expansions are not claimed to vanish.

When a two-edge cut separates a side $S$ not containing $f$, one has
$2\le|S|\le L-1$.  The side is a two-point vacuum subgraph with $r$
vertices and $r$ loops; its bare value is a dimensionless coefficient
times $(q^2)^{1-re}$.  Absorbing the two connecting propagators gives a
new edge power $1+re$.  Homogeneity and Fourier transformation give
this at independent line indices, and meromorphic continuation gives
the general case.  A kinetic two-point counterterm $q^2$ suppresses
similarly; mass counterterms and nonzero-mass homogeneous corrections
are not part of this step.  For a two-point chain extract the innermost
factor first.  If $H$ has a cut vertex, the two sides are four-leg
subgraphs; safe injection crosses the cut vertex, and the product
decomposition gives $X_{A\vee B}=X_AX_B$ even when the simple-pole
part vanishes, while the finite part still contains the product.

\emph{Census and certificate counts.}
Generating each loopless cut-vertex-free $4$-regular multigraph by the
lexicographically maximal strictly upper-triangular adjacency matrix
gives the following complete eight-loop four-point census (orbits under
vertex isomorphism, external-leg orders merged):
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Class & total & after cut-vertex removal & completed centers \\
\midrule
two-edge cut & $5{,}997$ & $4{,}891$ & $1{,}374$ \\
logarithmic, double edge & $19{,}026$ & $16{,}516$ & $2{,}327$ \\
logarithmic, no double edge, non-primitive
  & $35$ & $34$ & $9$ \\
primitive & $248$ & $248$ & $49$ \\
\midrule
total & $25{,}306$ & $21{,}689$ & $3{,}759$ \\
\bottomrule
\end{tabular}
\end{center}
Here an external-leg vertex is retained in the completed graph; after
cut-vertex removal, the same row counts completed graphs with external
legs joined to $f$.  The logarithmic no-double-edge non-primitive
centers in loops $6,7,8$ number $1,2,9$, and each admits either a
three-vertex separation or a legal twist to a double edge.  Hence no
eight-loop non-primitive simple pole needs a new seven-vector input.
For the full finite boundary the first-order term is also needed; in
the six- and seven-loop classes the homogeneous codimension vanishes,
while among the nine eight-loop centers the fourth, fifth, eighth and
ninth in generator order each leave one residual direction, giving four
dimensions in total.  Safe-injection target rows over all isomorphism
root representatives hit all four, so four additional pieces of linear
data are necessary and sufficient within the listed relations.  For
primitive graphs normal directions are still needed: knowing a
zero-order period does not determine its first variation.  The program
generates the structural certificate, elimination, and integral
moments; it does not automatically solve all lower-loop integrals, and
reducing the maximum number of free vectors need not reduce the number
of master integrals or the runtime of a generic solver.

\emph{B3: single-bubble insertion identities.}
Let $A$ be an $n$-point primitive simple $4$-regular graph ($n\ge5$),
$p=n-2$ its loop number, and $P_A$ its unweighted period.  Write
$J_A(e,w)=P_A+e\,H_A(w)+O(e^2)$; $H_A$ is affine on row-sum-$(-2)$
matrices.  More generally, for a matrix $W$ with every row sum $-2h$,
let $\mathcal H_A(W)$ be the first-order term of the $D=4-2he$
integral with exponents $A+eW$ and one factor $e^{h\gamma_Ee}$ per
integration; it is linear in $W$, and $h=0$ is allowed.  This removes
ambiguity in the affine intercept.  Split the four neighbors of a
vertex $v$ into $\{a,b\}$ and $\{c,d\}$, attach $a,b$ to a new vertex
$u$, and add a double edge $uv$; the result $B$ has $L=p+1$ loops and
a unique nontrivial four-edge cut separating that double edge.  Indeed,
cuts not separating $u,v$ inherit primitivity from $A$; a cut
separating them has $u$ on one side $S$, and if $|S|\ge2$ with a point
outside $\{u,v\}$ on the complement, its size changes from an original
cut of size at least $6$ by $4-2|S\cap\{a,b\}|\ge0$.  For $|S|=1$ the
change is at least $2$.  Conversely, contracting the double edge of a
logarithmic center with a unique tight cut recovers such an $A$,
because a nontrivial tight cut in the quotient lifts to a second tight
cut.

Let $x_f=[e^{-1}]X_{B-f}$ denote the unweighted simple pole for root
$f$; all roots giving a non-cut-vertex live four-point graph are kept.
Define
\[
  W_{v;ab}=-A+2s_v+pK_{v;ab},\quad
  W^{fv}=-A+s_f+s_v-p\,e_{fv},\quad
  S_0=-A+\frac{2}{n-1}J,
\]
where $J$ is the all-ones off-diagonal matrix.  Every $f\ne v$
determines $W^{fv}$.  Direct expansion of the pole lemma together with
the star-triangle identity gives
\[
\begin{aligned}
  H_A(W_{v;ab})&=H_A(W_{v;cd}),\\
  pL\,x_u=pL\,x_v&=-P_A-H_A(W_{v;ab}),\\
  pL\,x_f&=(1-2p)P_A+2H_A(W^{fv})-H_A(W_{v;ab})
     \quad(f\notin\{u,v\}),\\
  pL\sum_f x_f&=-(2p^2+p+1)P_A
     +2(n-1)H_A(S_0)-(n+1)H_A(W_{v;ab}).
\end{aligned}
\]
Here $L=p+1$.  In particular, for the original four-point graph $A-v$
with safe injection $a,b$, the subtracted finite constant
$r_{v;ab}$ satisfies
\[
  ((p+1)P_A+H_A(W_{v;ab}))/p,
  \qquad
  Lx_u=P_A-r_{v;ab}.
\]
The proof introduces generic balance powers on $B$, puts
$\lambda=d-\alpha_{uv}$, contracts $u$ to $v$, and for external $i$ sets
$\alpha'_{vi}=\alpha_{vi}+\alpha_{ui}$ together with
$\lambda K_{v;ab}$ in the projection $R$.  The unique pole formula
shows that $J_B-[E(e)/\lambda]J_A(R\alpha)$ is holomorphic at the joint
origin.  Fixing one legal three-separation, the exact star-triangle
identity sends powers to $R$ with multiplier
$e^{\gamma_Ee}\prod_{i=v,a,b}\Gamma(d-\alpha_{ui})/\Gamma(\alpha_{ui})$.
Dividing by $E(e)/\lambda$ gives first order $1+\lambda$; using
$\alpha_{ua}+\alpha_{ub}=d+\lambda$ and
$\psi(2)-\psi(1)=1$ yields
\[
  J_B=\frac{E(e)}{\lambda}J_A(R\alpha)+P_A+O(e).
\]
Swapping $u,v$ and using the complementary projection from $c,d$ changes
$R$ at first order by $\lambda(K_{v;ab}-K_{v;cd})$, so subtraction proves
the first identity; retaining the constant $P_A$ from the multiplier
is necessary.  For $f\notin\{u,v\}$ safe injection cannot select both
$u,v$; after merging, with original injection $i,j$, one has $\lambda=e$
and
$Rw=-A+2s_f+2e_{fv}+L K_{f;ij}+K_{v;ab}$.  The unique subgraph
counterterm is $-1/e$ times the bare $A-f$ value, and using
$E(e)=1+e+\cdots$ gives the third formula; the bracket equals
$2W^{fv}-W_{v;ab}$, so injection dependence cancels.  For $f=u$ safe
injection at $v,a$ or $v,b$ has $\lambda=pe$ and projection $W_{v;ab}$;
the one-loop bubble counterterm gives the second formula.  Summing
$W^{fv}$ over $f\ne v$ gives $(n-1)S_0$ and the last formula.

As an independent check, when $fv$ is an actual edge of $A$, deleting
it gives a two-point graph with dimensionless kinetic counterterm $y$.
Then
\[
  L(x_f-x_u)=2n\,y-\frac{P_A}{2},
  \qquad
  n p\,y=H_A(W^{fv})+\frac{10-3n}{4}P_A.
\]
For the proof, add an infinity point $h$ outside $A$ and keep the edge
power $1-e$.  The total finite-point power is $d(n-1)$, so the deleted
edge has power $-1+ne$.  No subset of size $2,\dots,n-2$ has a pole
face because $A$ is primitive and only one weight is decreased; only
the subsets $hf$ and $hv$ have pole faces, with the same
$\lambda_f$.  Adding $\lambda_f$ to $hf$, subtracting it from $fv$,
subtracting $\lambda_f/p$ from $hz$ and adding $\lambda_f/p$ to $vz$
for the remaining points $z$, then merging $h,f$, gives one projection.
The other side is exchanged by $f\leftrightarrow v$.  Subtracting the
two pole parts gives a remainder germ whose constant term is zero.
Setting all $hz$ weights to zero and
$\lambda_f=-\lambda_v\ne0$, the two projections coincide and their pole
parts cancel; the sum of the two powers at $h$ is $2d$, whose generic
weight convolution vanishes by $1/\Gamma(0)$ when $f,v$ are distinct
fixed points.  Applying the joint pole lemma gives the physical path
formula.  On the physical path both faces have residue $p e$ and
projection slope $W^{fv}$; the bare two-point Fourier multiplier is
\[
  e^{\gamma_Ee}\Gamma(1-e)^{2n-1}
  \frac{\Gamma(-1+ne)}{\Gamma(3-(n+1)e)},
\]
which gives bare simple pole
$- [H_A(W^{fv})+\frac52(n+1)P_A]/(np)$.  The two true divergent
subgraphs delete one endpoint each and overlap; each contributes
$-P_A/(pe)$, and the quotient sunrise convolution contributes
$-1/(4e)-13/8+\cdots$.  Taking the negative pole part yields $y$, and
substitution into the preceding identities gives the check formula.
The program verifies these identities for $p=3,4,5,6$ on every
primitive $A$, every $v$, all three splittings and all other roots:
there are $1{,}242$ splitting-independence differences, of which $780$
are adjacent-root differences checked term by term in the zeta basis
by the two-point formula.  The verification uses data through seven
loops and eight-loop two-point data; it checks the low-order formulas
rather than proving them in reverse.

\emph{B4: layered graph reduction, tensor weights, and rank counts.}
Take the beta function
$\beta=-2eg+\sum_{L\ge1}b_L(N)g^{L+1}$, $b_1=(N+8)/3$.  The base
inputs are: (i) all smaller graphs with at most five free vectors,
including all finite-order Laurent and analytic index expansions needed
to assemble them, with arbitrary slopes and Gamma coefficients; (ii)
primitive seven- and eight-loop periods, including terms not known to be
MZVs, marked by $14$ and $49$ completed graphs, further decomposed by
the highest-layer analysis; (iii) known eight-loop field anomalous
dimensions~\cite{Schnetz2023Seven}, entering through $4\gamma_{\phi,8}$
separately from the vertex term.  Here $\equiv$ denotes equality modulo
terms explicitly computable from these data; no assumption that the
inputs vanish and no claim that the class (i) data are all explicitly
known is made.  A ``vector'' means an unfixed $D$-dimensional
integration variable, not an edge, a line, or an IBP master count.

For an eight-loop completed graph, the unweighted four-point simple pole
requires $m=7$ integration vectors at zero order; primitive periods are
separate.  Two-point insertions are extracted by the B1 formula and
each factor has at most five vectors.  Cut-vertex graphs have zero
simple pole.  In a nonempty forest, the only way to leave a seven-loop
four-point quotient with six vectors is to contract one bubble.  Then
one needs the bare value to finite part, i.e. the first order of
$J_{L=7}$.  If the retained seven-loop graph is primitive, the original
completed graph is a B3 single-bubble insertion.  Conversely, using
B1.2 and the two-point extraction, the two simple centers at seven
loops reduce to at most five vectors.  Local four-point counterterms of
the forest have at most seven loops and need $J$ only to zero order;
two-point counterterms, products, and deeper forests do not worsen the
bound.

Expanding an eight-loop logarithmic completed graph by B1 pole faces,
the sum of free-vector numbers of the two factors in a residue is $6$.
If one factor reaches $6$, it has a two-point-sized tight shore, i.e. a
double edge.  Contracting the double edge yields a nonnegative
$4$-regular no-double-edge nine-point center whose required order is at
most first order.  If that center is primitive, it is a single-bubble
insertion of a seven-loop primitive graph.  An eight-loop double-edge
graph needs one three-terminal specialization to fix the constant:
isolate $u$ with neighbors $v,a,b$ and double edge $uv$; star-triangle
adds $1$ to $va,vb$, exactly merging $uv$, and if $u$ has only two
distinct neighbors both are double edges and one completes the star with
weight $2$ between the two neighbors.  In either case the multiplier
has at most a simple pole (the zero-center case cancels one $1/\Gamma$
factor), so only first order is needed.  The first slope is taken on
all point pairs after contracting the double edge, not only on unchanged
powers of the original graph.  Of the nine no-double-edge non-primitive
centers, the first five have a three-vertex separation with at least
two points in each wing and hence use only inputs with at most five
vectors; the last four require a four-terminal twist.  They cannot be
discarded by shape alone.

For a $4$-regular $B$, the sum over the three index pairings at each
point is
\[
  F_B=\sum_{\pi}\frac{N^{c(\pi)}}{N(N+2)},
\]
where $c(\pi)$ is the number of closed index loops.  Opening any point
with four external indices, the three pairings reproduce
$N^2+2N$, so the color factor before dividing vertices is exactly
$F_B$, independent of the root.  Let
$m_B=\prod_{i<j}B_{ij}!$.  The contribution of an unrooted graph to
$b_L$ is
\[
  \frac{48L(-1)^L}{3^{L+1}}\,
  \frac{F_B}{m_B|\operatorname{Aut}B|}
  \sum_{f\ \mathrm{live}}x_f.
\]
The sign $(-1)^L$ follows the counterterm convention; the factor $24$
from four external labels and the root orbit length convert the sum
over roots to the vertex stabilizer, while $m_B$ includes external-leg
multiplicity; $2L$ comes from $\mu\dd/\dd\mu$.  At one loop this gives
$(N+8)/3$; at two loops the four-point vertex together with the field
term gives $-(3N+14)/3$.

Set $p=7$, $n=9$, $L=8$.  On each primitive $A$ choose $v$ and an
unordered two-two split $\sigma=ab|cd$ of its neighbors, and form the
completed center $B$ with unique double edge and $m_B=2$; the
automorphism group of $B$ is the stabilizer in $\operatorname{Aut}A$ of
$v$ and $\sigma$.  Orbit counting gives
\[
  b_8^{\mathrm{single}}
   =\frac{24}{7\cdot3^9}\sum_A\frac1{|\operatorname{Aut}A|}
     \sum_{v,\sigma}F_B\bigl[
       -106P_A+16H_A(S_0)-10H_A(W_{v;ab})\bigr].
\]
The program rebuilds $B$ from every $A$, verifies the unique double
edge, unique tight cut, $114$ completed centers and $866$ root orbits,
and checks the local pairing identity
$\sum_\sigma F_B=(N+8)F_A$: contracting two symmetric three-pairing
tensors along two internal lines gives twice the original tensor plus
$(N+2)$ times the specified pairing.

For the remaining four simple centers (numbers $6,7,8,9$ in the B1
ordering), the unique tight cut has at least four points on each side,
so the conformal-transform difference of pole faces involves only
smaller graphs and the zero-order term modulo lower data is independent
of the slope.  Apply the B1 twist to obtain a double edge $uv$ with
both endpoints in the four-terminal set $T$, then use the B3 relation
to project back to a seven-loop primitive $A$.  The program finds
$6,4,8,4$ legal double-edge transformations yielding seven-loop
completions numbered $2,1,3,3$ respectively.  For each such
transformation, $T'=T-\{u\}$ is a three-terminal separation, and the two
single-edge neighbors $a,b$ of $u$ lie one in each wing.  The original
weights have no cross-wing power; the projection $R$ adds the unique
cross-wing term $\lambda e_{ab}$.  Taking distinct $i,j\in T'$ and
putting
\[
  U=e_{ab}+e_{ij}-e_{ai}-e_{bj},
\]
subtracting $\lambda U$ from the projection returns a three-separation
multipliable support; on that support the first-order term of $A$
depends only on smaller graphs.  Hence for every legal $w$ of these
four centers,
\[
  [e^0]J_B(e,w)\equiv \mathcal H_A(U).
\]
The sign is positive because the projection adds $\lambda$ to $ab$;
for the four-point counterterm $x_f$ multiply by $-1/L$ and sum over
all $10$ live roots.  Thus outside the single-bubble formula one adds
\[
  -\frac{480F_B}{3^9|\operatorname{Aut}B|}\,\mathcal H_A(U).
\]
The initial shore has at least four points, so no residual seven-loop
four-point quotient exists and no other six-vector term appears.

To eliminate the deformations, use the first variation of $J$ on each
center's $36$ unordered point-pair coordinates, total width $504$.
Some coordinates do not themselves satisfy balance; they are embedded
in the vector space of all matrices.  All targets and all genuinely
needed rows are balanced.  Replacing each balance vector by its group
average under the point-pair permutation automorphisms is an isomorphic
quotient and introduces no false relations.  Applying the B3
complementary-pair identities, the legal affine supports of
three-vertex separations and the four-terminal twists to other
primitive centers or to legal supports of the same center gives
cumulative constraint ranks, modulo the affine space of constants, of
$352,426,432,436$.  The $14$ primitive centers are ordered strictly by
their cut-$6$ upper-triangular code; selecting pivots independently
within each center requires
$1,1,2,3,4,4,4,4,4,3,4,2,2,3$ readings, total $41$.  Between centers
$7$ and $9$ there is a twist giving joint rank $38$, and the program
outputs $38$ row indices and rational recovery coefficients; ordering
by center and degree, any residual row outside the pivots reads the
original target and back-substitution restores the known smaller-graph
terms.  In the model allowing arbitrary cross-center merging, the six
targets have rank $6$ in the quotient and are not all eliminated.  The
rank count concerns the displayed identity system, not an assertion of
$38$ independent IBP masters or independent transcendentals.

For the highest-weight column, a simple $4$-regular graph $A$ has $18$
edges, and every closed color loop has length at least $3$, so $F_A$
has degree at most $4$.  Degree $4$ requires six triangles partitioning
all edges.  Treating each triangle as a vertex and each original vertex
as an edge gives a connected simple $3$-regular graph on $6$ vertices,
which is either the triangular prism or $K_{3,3}$: if a triangle exists,
the remaining three vertices also form a triangle joined by a matching;
otherwise all neighbors of a vertex are mutually nonadjacent and the
graph is complete bipartite.  No two triangles share two vertices
because a shared edge would be used twice.  These line graphs are the
centers numbered $3$ and $12$; the pairing program verifies their
highest coefficients are both $1$ and their automorphism orders are
$12$ and $72$.  In the inserted graph the fifth degree can only arise
from the $N+2$ term, so each point takes the unique split specified by
its triangle; the four extra simple centers have $20$ edges, each loop
at least $3$, and after removing the two highest degrees contribute
only degree $4$.  Averaging the two complementary split terms
$W_{v;ab}$ at every vertex gives
\[
  \bar W=\frac4nJ-\frac{3n-2}{2n}A,
  \qquad
  2(n-1)S_0-n\bar W=-\frac p2A.
\]
Consequently, with
\[
  D_i=7H_{A_i}(-A_i/2)-H_{A_i}(\bar W_i)-106P_{A_i},
\]
one obtains the exact relation
\[
  [N^5]b_8^{\mathrm{single}}
    =\frac{2}{15309}D_3+\frac{1}{45927}D_{12}.
\]
In the full $b_8$ this holds modulo smaller-graph and known field terms;
eight-loop primitive periods do not enter the fifth-degree column, and
the two $H$-combinations are single integrands evaluable in four
dimensions.  The strict negativity of this combination is proved
separately in the B5 theorem.  What remains genuinely missing for a
complete $[N^5]$ answer is the exact value of these two six-vector
logarithmic moments together with the unit-power master-integral data
for the at-most-five-vector tasks; treating the two moments as symbols
is not a complete evaluation.  The lower columns $N^0,\dots,N^4$ are
written graph by graph in the pairing data; higher powers use the
highest-layer analysis.

\emph{B7.1: independent-set star reduction.}
Let $B$ be a simple $4$-regular completed graph on $n$ points with all
nontrivial cuts of size at least $4$, let $m=n-3$, and let
$W=\ker\partial_+$, where $\partial_+$ is the unsigned point-edge
incidence matrix.  With the pole direction of B1 fixed, the remaining
joint holomorphic term at order $e^j$ is a polynomial of degree at most
$j$ on $w=-B/2+\delta$, $\delta\in W$.  For given $r\ge0$ with
$n\ge2r+4$, all data needed to determine $J_B$ through $e^r$ can be
rewritten as an integral with at most
\[
  n-3-k,\qquad
  k=\left\lceil\frac{n-2r-3}{4}\right\rceil
\]
free $D$-dimensional position vectors, with ordinary-line kernels and
standard four-point star functions together with their normalized
expansions.  In addition, the smaller pole-face tasks of B1 remain,
with their extra depth, and cannot all be truncated at $r$.  For
$r=1$ and $n\ge6$ the sharper bound
\[
  k=\left\lceil\frac{n-2}{4}\right\rceil
\]
holds.  The $k$ vertices are integrated out first; each star function
can be precomputed independently.  If a star is expanded back into a
parameter integral, this does not decrease the total variable count or
the runtime of a generic solver by the same proportion.

To prove the reduction, choose an independent set $I$ and put
$C=V(B)\setminus I$ with $|C|\ge4$.  Consider only perturbations
supported on $C$, and write $W_C=W\cap\mathbb Q^{\binom C2}$.  The four
lines entering each point of $I$ have power $D/4=1-e/2$.  Along this
specialization no pole face is forced: if a tight shore $S$ and its
complement contain at least two points of $C$, an alternating
four-cycle in $C$ changes $\delta(S)$; otherwise the smaller shore
contains at most one point of $C$, hence has at most $|S|-1$ internal
edges and cannot reach $|E(S)|=2|S|-2$.  Thus one may choose a generic
rational point, subtract pole parts by partial fractions, and
interpolate to all of $W_C$.  Fix three points in $C$; every point of
$I$ is connected only to four points that are fixed during its internal
integration, so the stars can be integrated out independently.

The identity holds meromorphically.  First let the powers on $C$ be
generic, keep the star lines at $D/4$, freeze the remaining points, and
perform Gaussian elimination with positive Schwinger conductances; the
remaining line powers serve as independent Mellin parameters, and the
resulting positive parameter density is continued sector by sector.
The weights between the three fixed points only enforce balance and do
not affect the integral.  Alternatively construct a convergence domain
explicitly: inside a frame containing $C$, after the stars of $I$ are
eliminated the original real-line configuration is irrelevant.  Give
every pair of $C$ the equal weight $D/(|C|-1)$, subtract $D/12$ from
each of the six pairs among the four neighbors of each star, and
finally restore the four $D/4$ incoming star lines.  Every point then
has row sum $D$.  For a shore $S$, start from the complete-graph cut
weight on $C$.  A star having $t$ neighbors on $S$ contributes the
increment divided by $D$
\[
  \frac d4-\frac{t(4-t)}{12},\qquad d=t\ \text{or}\ 4-t,
\]
where $d$ is the number of star lines crossing the cut; this increment
is nonnegative.  If $C$ has at least two points on each side, the
original cut weight already exceeds $D$.  If $C$ has one point on one
side, the original cut weight equals $D$, and every star on that side
strictly increases it.  If a side contains no point of $C$, its cut
weight is just the number of stars on that side times $D$.  This proves
strict convergence for all nontrivial cuts.  Individual structural
weights inside $C$ may be negative; local integrability in position
space is still governed by collision powers.  First take $D$ large
enough that the Gram measure has a density, then continue in the
analytic parameters.  For graphs with genuine poles one must expand the
whole integral in its Laurent series; substituting a finite value for
the kernel and dropping higher orders is not allowed.

To see how many stars can be removed, fix three anchor points.  Take
the star tree on all points centered at one anchor together with the
edge between the other two anchors.  Its unsigned incidence matrix is
invertible.  For each remaining edge $e$, set the coordinate of $e$ to
$1$, all other remaining edges to $0$, and use the tree plus the extra
edge to make all row sums zero.  This gives a basis of $W$, each basis
vector supported only on the three anchors and the endpoints of $e$.
Polynomials of degree at most $r$ are determined by the corresponding
symmetric multilinear forms.  Taking at most $r$ basis vectors, their
vertex union has at most $2r+3$ points.  Deleting those points leaves
every nonempty induced subgraph with a vertex of degree at most $3$,
since otherwise the connected $4$-regular graph would contain a proper
$4$-regular component.  A greedy four-coloring therefore yields an
independent set of size at least
$\lceil(n-2r-3)/4\rceil=k$.  All chosen basis vectors lie in $W_C$, so
the specialized polynomial, recovered by polarization, contains all
the original coefficients.  This is a constructive finite procedure.
If $B$ were disconnected it would have a zero cut, excluded by
hypothesis.

For $r=1$ a sharper argument is available.  Delete the two endpoints
of any point pair and color the remaining graph as above; this gives
an independent set of size $k=\lceil(n-2)/4\rceil$.  All complements
$C$ of such independent triples cover all point pairs, and any two of
these $C$ intersect in at least three points.  If a linear form
vanishes on every $W_C$, then inside each $C$ it is of the point-sum
form $u_i+u_j$; the three-point overlaps make the local potentials
unique and compatible, so the form vanishes on all of $W$.  This proves
the strengthened version.  The three-anchor method treats higher
orders without any tensor-rank assumption.

For the full massless quartic finite part, the safe two-point injection
needs only $r=1$, with the B1 Gamma factors and nonempty forests added
as usual; general external momenta also require the kinematic
difference of B2.  The same proof covers the four eight-loop directions
left after separations and double transpositions: each can now be
rewritten as a smaller outer integral with at least two stars already
integrated out, although in the quotient by the original separation
relations the residual dimension remains four.  This changes the
allowed integration operations rather than merely the presentation of
an unchanged integral.  If vertices have multiple edges the number of
distinct neighbors can be less than four, so this proof is not applied
directly; one first uses the double-edge theorem of B1.

\emph{B7.2: seven-loop counts and nine-dimensional measure.}
For every six-vector first moment of B4 one can first integrate out
three independent stars.  Three free vectors remain, i.e. nine real
scalar invariants, together with one one-dimensional star function.  No
prior seven-loop period values or extra transcendence assumptions are
needed.  Among the $49$ eight-loop primitive periods, all can likewise
integrate out at least three stars; of them, $29$ have independent-set
number four and one has independent-set number five.  Only zero order
is required for primitive eight-loop periods.

First there is a table-independent reason for the existence of the
required independent triples.  A nine-point simple $4$-regular
primitive graph has no $K_4$, since a $K_4$ would create a tight cut.
Given the endpoints of a missing edge, delete them; the complement of
the remaining seven-point induced graph has $11$ edges.  If that
complement were triangle-free, the bipartite case would have a
four-point independent set, contradicting the absence of $K_4$; the
non-bipartite case has a shortest odd cycle of length $5$ or $7$.  A
$7$-cycle has no chord, and for a $5$-cycle the remaining two vertices
have at most two edges each and at most one between them, so there are
at most $10$ edges in total, again impossible.  Thus every missing-edge
pair can avoid a three-point independent set.  Concretely, take all
three-point independent sets.  The check program shows that for the
eleven graphs the spaces $W_C$ over all such $C$ span a $27$-dimensional
$W$.  The completions numbered $1,2,6$ miss respectively $4,2,1$
directions, one for each missing edge, and all missing directions are
actual edges.  This also follows from the preceding paragraph and the
three-point-overlap potential argument.  For a missing edge $uv$,
choose an independent triple $I$ containing $u$.  Since $uv$ is a real
edge, $v\in C$.  Among the remaining neighbors of $u$ choose distinct
$a,f$, and choose $b\in C\setminus\{a,v,f\}$.  Add the row
\[
  e_{uv}+e_{ab}-e_{ua}-e_{vb}.
\]
If another edge is missing, its coordinates lie in $C$, so the new rows
are the identity matrix on the missing-edge coordinates.  Take $f$ as
infinity; the nontrivial star insertion is a logarithm of a positive
pair of real lines, and its integral is the one-dimensional formula
below.  The code also verifies that every graph has two disjoint
independent triples, ensuring the required $I$ exists.  The
$84$ pointwise rational rows are verified in the transformation data.
The same construction applies to arbitrary rows for each root.  For
the matrix decomposition put $h=-\sum_jW_{ij}/2$; first take the
dimension derivative of $h$ times $-A/2$, then decompose
$\delta=W+hA/2$ in the above basis.  The latter fixes $D=4$.

With three points fixed at $0,e_1,\infty$, write the remaining three as
$x_j=s_je_1+y_j$ with $y_j\perp e_1$ and let
$G=(y_i\cdot y_j)_{3\times3}$.  The normalized external measure is
\[
  \frac{e^{3\gamma_Ee}\pi^{-3/2}}
       {\Gamma_3((D-1)/2)}
  (\det G)^{(D-5)/2}\,\dd^3s\,\dd^6G,\qquad G>0,
\]
where $\Gamma_3(z)=\pi^{3/2}\prod_{i=0}^2\Gamma(z-i/2)$.  It is
obtained by real rectangular matrix polar decomposition, or by Laplace
transforms at both ends for arbitrary positive definite matrices.  Its
four-dimensional normalization coefficient is $2/\pi^4$, and the
logarithmic derivative with respect to $e$ is
\[
  2-4\log2-\log\det G.
\]
Thus $D=4$ has an open neighborhood here and the rank deficiency of the
original six-vector Gram cone is absent.  For a primitive center all
collisions are strict, so $\log\det G$ is integrable.  More explicitly,
take small positive and negative real neighborhoods of $e$; the star
parameters and the positive Gram measure are finite at both endpoints,
and the mean-value/H\"older argument controls the logarithmic
derivative.  Finiteness on the real neighborhood also follows by
Schwinger-integrating the three stars separately; the remaining Gram
Laplace transform recovers the strictly convergent tree-parameter
form of B1 term by term.  For an individual Gram logarithm, fix the
star-parameter powers and slightly perturb the Gram power; the Laplace
transform then adds only finitely many small powers of positive
polynomials, leaving a positive remainder in the same finite sector
decomposition.

\emph{The one-dimensional star kernel.}
Write $r_{ij}=|x_i-x_j|^2$, dropping the external factor when one end is
at infinity.  For the four neighbors of a star let $a,b,c$ be the
products of squared distances of opposite edges, in any order.  The
star has four powers $D/4$ and measure factor $e^{\gamma_Ee}$.  With
$P_\star,H_\star$ denoting the zero- and first-order terms, choose $b$
smallest and put
\[
  R=a+c+2\sqrt{ac}\cosh z,\qquad d_0=\log(R/b).
\]
Then
\[
  P_\star=\int_{-\infty}^{\infty}\frac{d_0}{R-b}\,\dd z,
\]
\[
  H_\star=\int_{-\infty}^{\infty}
    \frac{\frac12d_0\log R+\Li_2(1-b/R)}{R-b}\,\dd z.
\]
Both integrands decay exponentially and $b/R\le1/4$.  The zero-order
quantity is the usual one-loop four-point box; the extra input needed
here is the derivative after all exponents are varied synchronously
with the dimension.  To derive the formula, invert about one neighbor,
sending it to infinity.  Then $a,b,c$ become the three squared
distances among the remaining neighbors; an overall common factor from
the inversion cancels the external inversion factor, leaving the
opposite-edge product.  Put $\alpha=1-e/2$; parameters for the three
remaining lines, with the third fixed to $1$, give
\[
  \frac{e^{\gamma_Ee}}{\Gamma(\alpha)^2}
  \int_0^\infty\!\!\int_0^\infty
    \frac{(xy)^{\alpha-1}\,\dd x\,\dd y}
      {[(1+x+y)(axy+bx+cy)]^\alpha}.
\]
The first-order coefficient vanishes.  Given $x$, put $u=1+x$,
$w=bx/(ax+c)$.  The zero-order $y$-kernel is proportional to
$\dd y/((y+u)(y+w))$ with total mass $\log(u/w)/(u-w)$.  Under the
normalized kernel the mean of $\log y$ is $\frac12\log(uw)$, by
$y\mapsto uw/y$, and
\[
  \mathbf E\log\frac{(y+u)(y+w)}{y}
    =\log u+\frac{2\Li_2(1-w/u)}{\log(u/w)},
\]
obtained by the substitution $s=(y+w)/(y+u)$ reducing to a logarithmic
interval integral.  Setting $x=\sqrt{c/a}\,e^z$ yields the displayed
star formulas.

In $D=4$, increase the power of line $1$ by $t$ and decrease that of
line $2$ by $t$.  The derivative parameter insertion is $\log(x/y)$.
Using the above $y$-mean and the even weight under $z\leftrightarrow-z$
gives
\[
  \int\frac{\log(r_{x2}/r_{x1})\,\dd^4x}
    {\pi^2r_{x1}r_{x2}r_{x3}}
  =\frac12\log\frac{r_{23}}{r_{13}}\,P_\star .
\]
This eliminates the exceptional direction of the second subsection; the
remaining $e_{ab}-e_{vb}$ is handled by the normal kernel.  Direct
six-sector integration over the triangular simplex checks the star
values, derivatives and logarithmic ratios term by term; the five test
groups at step $0.52$ agree in the first two terms to better than
$6\cdot10^{-14}$, which is a test precision only.

For the fifth-$N$ column of the eight-loop beta function only a single
hexagon kernel is needed.  Every completion in question consists of
three triples of points, denoted $J,I,K$ with labels $0,1,2$.  Between
any two triples there are six lines; the $J$--$I$ and $J$--$K$ pairs
lack same-sign matching, while $I$--$K$ lacks the matching
$i\mapsto\sigma i$.  In the B4 graph numbering, $\sigma=(12)$ gives
$A_3$ and $\sigma=1$ gives $A_{12}$.  Any of the three color classes
may be relabeled as $I$: one may swap $I,K$, or swap $J,I$ and apply
$\sigma$ on $K$; the program checks this edge by edge with the
automorphism groups.  Let $\mathbf J$ denote the off-diagonal all-ones
matrix.  The combination $D_i+106P_i$ corresponds to
\[
  W=-\frac{19}{9}A-\frac49\mathbf J=-3A+\delta,
  \qquad \delta=\frac{8A-4\mathbf J}{9},
\]
so a factor of six times a dimension derivative is required.  Take a
zero-row-sum matrix $V$ supported on the six points of $J,K$, with
within-class pairs equal to $-2/3$, cross-class real edges equal to
$4/3$, and cross-class missing edges equal to $-4/3$.  The equal-weight
average of $V$ over the three classes is exactly $\delta$.  By the
above automorphisms it suffices to integrate one copy of $V$.

Fix $J_0=0$, $J_1=e_1$, $J_2=\infty$.  Let the external measure $\dd M$
be the four-dimensional zero-order measure above and let the three
points of $K$ be integrated.  Let $P_i,H_i$ be the star values for star
$i$, whose neighbors are $J_{j\ne i}$ and $K_{l\ne\sigma i}$.  Define
\[
  \dd\nu_\sigma
    =\dd M\prod_{j\ne l}r_{J_jK_l}^{-1}\prod_iP_i,
\]
\[
\begin{aligned}
  T_\sigma={}&6(2-4\log2-\log\det G)-106
    +6\sum_i\frac{H_i}{P_i}\\
   &+\frac53\sum_{j\ne l}\log r_{J_jK_l}
    +\frac43\sum_j\log r_{J_jK_j}
    +\frac23\sum_{j<l}\log r_{K_jK_l}.
\end{aligned}
\]
Then $P_A=\int\dd\nu_\sigma$ and $D_A=\int T_\sigma\,\dd\nu_\sigma$.
Differentiating the four powers gives the real-edge coefficient
$6/2-4/3=5/3$, and the Gram density, stars and all missing edges are
included.  With the same set of $K$ points only five distinct star
evaluations are needed to assemble both invariants.

For the actual quadrature, sample the three $K$ points independently
with density, relative to $\dd^4x/\pi^2$,
$\prod_{j=0,1}r_{J_jK_l}^{-\alpha_j}/4$, where $\alpha_j=1$ if $j=l$
and $\alpha_j=3/2$ otherwise; the normalization is that of the usual
bubble integral.  With Feynman parameter
$t\sim\mathrm{Beta}(2-\alpha_1,2-\alpha_0)$, the center is
$(1-t)e_1$, the squared radius is $t(1-t)$ times the ratio of two
independent unit-rate Gamma variables with shapes $2$ and
$\alpha_0+\alpha_1-2$, and the direction is uniform on the four-sphere,
with the remaining three directions sampled by direct relative angle.
Indirect checks include the known $P_3,P_{12}$ and comparison with the
B5 tree method.  The second moment of the sampling weight is finite.
Compactifying to $S^4$ and treating external infinity as an anchor,
the star bound from the one-dimensional integral gives, ignoring
logarithms, no power loss when two neighbors collide and a single
squared-distance power loss when three neighbors collide.  Each star
has two distinct anchors, so four neighbors cannot collide
simultaneously.  Collisions of $K$ points away from anchors give only
logarithms.  If $k$ points of $K$ collide with one anchor, let $d$ be
the number of real edges in the group and $s$ the number of stars with
three-neighbor collision in the group.  The total squared-distance
power of the squared integrand divided by the squared proposal density
is
\[
  2(d+s)-\left(k+\frac d2\right).
\]
For $k=1,2,3$ one has respectively $d\le1,2,2$ and $s\le0,1,2$, so
this power is strictly less than $2k$.  For simultaneous nested
collisions perform the same count level by level in the distance
hierarchy; each level has a positive remainder.  The ratios $H_i/P_i$
grow at most logarithmically and do not change the criterion at any
level.  Any finite power of a Gram logarithm is locally integrable in
smooth coordinates because a nonzero polynomial has a locally
integrable small negative power; combine with the strict remainder
using H\"older's inequality.  This argument concerns the exact kernel;
floating quadrature error is separate.

\emph{B8: driver input/output, double-edge four-reading formula, and
counts.}
The driver accepts a massless, quartic, unit-line-power, loopless,
$1$-PI four-point graph with $2L$ internal edges and vertices numbered
$0,\ldots,L$; parallel edges are listed repeatedly, and the four
degree deficits are the external legs.  Input may be a direct array or
a JSON object with fields \texttt{edges} and \texttt{pin} specifying the
safe pair.  The program joins all degree deficits to a new point $f$,
stores upper-triangular weights in lexicographic point-pair order, and
outputs:
\begin{itemize}
\item \texttt{cuts}: the cut width and one shore for every nontrivial
  at-most-four-edge cut of the completed graph, with multiple edges
  counted with multiplicity and complementary shores counted once;
\item \texttt{safe}: all safe injections of distinct vertices;
\item product terms for cut vertices, and for two-edge cuts the
  two-point factor together with the vector count of the remainder
  graph;
\item for primitive graphs, the periods and first-order data to be
  read; for non-primitive simple centers up to eight loops, the full B1
  table;
\item \texttt{to\_canonical}, sending input point labels to the
  canonical numbering; \texttt{first\_offer\_canonical}, one usable
  separation or four-terminal twist; \texttt{unknown\_direction}, the
  coordinate of the true target in the residual direction, empty when
  the table relations determine it.
\end{itemize}
The driver rejects bridges, illegal degrees, and unsafe manually
specified injections.  For simple graphs outside the table only a
partial search is performed.  Edge labels and the $O(N)$ vertex-tensor
group weights are computed separately.

When the double-edge theorem B1.2 applies, let $\Pi_B(w)$ be the B1
pole part in the same projection direction and put
$F(w)=J_B(e,w)-\Pi_B(w)$.  The program outputs four smaller product
directions and weights $c_i$ such that
\[
  J_B(e,w_*)=\Pi_B(w_*)
    +\sum_{i=1}^4c_i\bigl[
      J_{X_i}(w_i)J_{Y_i}(w_i)-\Pi_B(w_i)\bigr]+O(e^2).
\]
Each term is a B1 three-vertex separation with one side of the product
having only one free point.  To derive it, take
$w_0=-B/2$ and decompose $w_*-w_0=h_u+h_v$ into two zero-row-sum
directions on the two B1 supports.  On each support choose a generic
$z$ such that $z$ and $z/2+h_i$ avoid all pole faces.  The two points
$w_0+z$ and $w_0+z/2+h_i$ have weights $-1/2$ and $1$, respectively.
The two groups have total weight zero or one as required; the weighted
slope is exactly the target, so the finite-ambiguity relation (4)
gives the displayed identity.

The algorithm first assigns disjoint forbidden edges, then chooses an
odd triangle in the common support and connects each remaining point
by one tree edge, solving the row sums backward.  Generic points are
constructed by rational increments: when adding basis vectors one at a
time, each nonzero slope restriction excludes at most one step, so no
random genericity assumption is needed.  For five-point pole faces
write $\lambda_S=e\ell_S$.  The same construction in the full balance
space chooses a common $u$ with all slopes of $\lambda_S$ nonzero and
with the intersection parameters $t_S$ for the same $w$ pairwise
distinct.  Linear forms of distinct non-complementary cuts are not
proportional, as follows from the four-point alternating-cycle test.
In the \texttt{poles} output, \texttt{inverse\_lambda\_over\_e} means
$1/\ell_S$ and is to be divided by $e$ once more.  Every target and
probe looks up $t_S$ in cut order, computes $w+t_Su$, merges both sides
and reads the B1 low-order products.  This generates the complete
top-level algebraic certificate for the finite part.  Deep Laurent
expansions of lower graphs with generic slopes, overall Gamma factors
and forests cannot be omitted.

The independent verifier rechecks zero row sums, separation forbidden
lines, physical directions, all intersection points and all residue
coefficients on five paths.  With its full option it checks, up to
eight loops, one root for every logarithmic double-edge center having
a live non-cut-vertex root, and all live simple non-primitive root
representatives.  At eight loops there are $2{,}327$ double-edge
centers and at most $28$ cut faces.  A normal rerun also regenerates
the full graph table and compares it term by term, with spot checks of
four groups of double-edge certificates.  Cut enumeration itself can
be exponential; the program does not assert that an arbitrary large
graph automatically yields a complete closed form.

For the low-$N$ evaluation of the eight-loop beta function, all
completed graphs whose unique nontrivial tight cut separates a double
edge determine the unweighted simple pole $x_f$ including local
$\MS$ subtraction by the B3 formula.  The program generates the
expression for each seven-loop primitive center $A$, split point,
three splittings and eight-loop root, averages over isomorphism root
orbits, and rechecks each orbit's split occurrence count through
$|\operatorname{Aut}A|/|\operatorname{Aut}B|$ and the orbit length.
It then weights by the tensor factor and checks the B4 coordinatewise
identity, converting to representative rows including the four
exceptional centers.  Every step is rational.  The second set of
representative rows without the smaller-graph part has no separately
observable meaning.

For each center $A$ with a fixed deleted point, the same $30$
integrable functions are read:
\[
  \bigl(6+\log T,\ \{\log R_{ij}\}_{i<j,\ i,j\ne f},\ 1\bigr).
\]
To obtain $\mathcal H_A(W)+cP_A$, dot with the weights
$(h,\{-W_{ij}\},c)$.  One sample computes the tree, decomposition and
effective resistances once.  Each of the fourteen centers uses
$400{,}000$ samples; the variance is assembled from the complete
within-center covariance plus between-center variance over different
seeds.  If a query specifies only the edge table for this class of
graph, \texttt{single\_bubble\_simple\_pole} returns the root
representative, deleted point, reading weights and estimate.  The six
subset estimates for $N=0,1,2,3,4,5$ are
$\approx -725176.5$, $-441778.2$, $-100563.2$, $-10669.73$,
$-462.366$, $-2.48330$ with standard errors $1196.4$, $717.5$,
$152.1$, $14.21$, $0.591$, $0.00815$, respectively; they are complete
only within this subset, and other topologies and the field anomalous
dimension still have to be added.  Coefficients are defined in the
standard $\MS$ scheme; the last row has an independent rigorous sign
proof and controlled high-precision recomputation as well as the
nine-dimensional cross-check.  No numerical period value is used as
input to any symbolic identity in this proof.
\end{proof}

\begin{theorem}[Certified negativity of single-bubble ${[N^5]}b_8$; \textsf{B5}]\label{ch15:thm_bound_sign}
Restricting to the subset of all completed eight-loop graphs whose unique
nontrivial 4-edge cut separates a single double edge (\textbf{114 centers,
866 root orbits}, including all $\MS$ sub-subtractions), the exact $[N^5]$
coefficient is
\[
  [N^5] b_8^{\mathrm{single}} = \frac{2 D_3}{15309} + \frac{D_{12}}{45927} < 0,
\]
where $D_3, D_{12}$ are the $\epsilon$-derivative invariants of the seven-loop
primitive completions $A_3, A_{12}$ (with periods $P_3 = (20\zeta_5)^2$ and
$P_{12} = 450\zeta_5^2 - 189\zeta_3\zeta_7$~\cite{Schnetz2023Seven}).
Specifically, both satisfy $-70 \le D_i / P_{A_i} < 0$, with rigorous
interval-certified upper bounds
\[
  \frac{D_3}{P_3} \le -0.1964, \qquad \frac{D_{12}}{P_{12}} \le -7.3138.
\]
The proof uses no numerical period values and no Monte Carlo sampling.
\end{theorem}

\begin{proof}
Deleting one vertex from $A_i$ leaves an 8-vertex, 14-edge graph $H$ with edge
set $E$ ($|E|=14$), non-edge set $Y$ ($|Y|=14$), conductances $a_e > 0$,
spanning-tree polynomial $T$, and effective resistances $R_{ij}$. Write
$\langle\cdot\rangle = \int (\prod_e \dd a_e)/T^2$ (projective measure,
fixing one $a_e=1$), $P = \langle 1\rangle$, and $\mathbf{E} = \langle\cdot\rangle/P$.
For each real edge $e \in E$, writing $T = A_e a_e + B_e$ shows that
$a_e R_e = A_e a_e/(A_e a_e + B_e)$ has exact marginal $\mathrm{Unif}(0,1)$,
whence $\mathbf{E}\log R_e = -1 - \mathbf{E} x_e$ ($x_e = \log a_e$).
Differentiating the regularized integral and accounting for the common
$e^{6\gamma_E\epsilon}\Gamma(d)$ factor gives
\[
  \frac{D}{P} = -70 + \mathbf{E}\!\left[6\log T
                + \frac{23}{9}\sum_{e\in E}\log R_e
                + \frac{4}{9}\sum_{ij\in Y}\log R_{ij}\right]
              = -70 - \frac{14\cdot 23}{9} + 6\mathbf{E}U
                + \frac{4}{9}\mathbf{E}\Delta,
\]
where $U = \log T - \frac{1}{2}\sum_{e\in E} x_e$ and
$\Delta = \sum_{e\in E} x_e + \sum_{ij\in Y}\log R_{ij}$.

\emph{Lower bound $-70 \le D/P$:} Assign weights $23/54$ to $E$ and $4/54$ to
$Y$ (total weight~$7$). Every proper $s$-vertex subset of $H$ has at most
$2s-3$ real edges, so total weight $\le s-1$; by Edmonds' matroid polytope
theorem, this weight vector is a convex combination of spanning trees of
$K_8$. By Hadamard's inequality on the inverse grounded Laplacian, the product
of resistances over any tree is at least $1/T$, so the weighted log sum
satisfies $\ge -6\log T$, giving $D/P \ge -70$.

\emph{Entropy bounds on $\mathbf{E}U$ and $\log P$:} Fixing the last
coordinate $x_{14}=0$, the density is $e^{-2U}/P$. Integration by parts gives
$\mathbf{E}(x\cdot\nabla U) = 13/2$, while
$x\cdot\nabla U = U - \log\tau + \mathrm{KL}(\mathbb{P}_x \| \mathbb{P}_0)$
($\tau$ the spanning-tree count, $p_e = a_e R_e$, $q_e = p_e(0)$). Concavity of
$\log T$ yields $\sum q_e(p_e/q_e - 1) = 0$ and thus
$\mathrm{KL}(\mathbb{P}_x \| \mathbb{P}_0) \ge \sum_e p_e \log(p_e/q_e)$;
applying the $\mathrm{Unif}(0,1)$ marginal of $p_e$ and Jensen on
$\sum q_e = 7$ gives
\[
  \mathbf{E}U \le \log\tau + \frac{13}{2}
                  - 14\!\left(\frac{\log 2}{2} - \frac{1}{4}\right).
\]
Comparing with $14$ independent $N(0, 13/7)$ variables (subtracting the last)
and applying log-concavity gives
\[
  \log P \ge \frac{13}{2}\log\!\left(2\pi\cdot\frac{13}{7}\right)
             + \frac{1}{2}\log 14 - 2\log\tau.
\]

\emph{Exact rational subset recursion for $\mathbf{E}\Delta$:} Order $x_e$
descendingly with gaps $h_F$ after each nonempty proper prefix $F$, rank
$r(F)$, and count $z_F$ of already-connected missing pairs $ij \in Y$.
If $ij$ first connects at threshold $x_{ij}^*$ along an unweighted shortest
path of length $\ell_{ij}$, routing one unit of flow yields
$R_{ij} \le \ell_{ij} e^{-x_{ij}^*}$, so
$\Delta \le \log D_{\max} + \sum_F (|F| - z_F) h_F$. Meanwhile Kruskal gives
$2U \ge \sum_F (2r(F) - |F|) h_F$. For any $\theta > 0$ keeping
$\delta(F) = 2r(F) - |F| - \theta(|F| - z_F) > 0$ on all proper prefixes,
Jensen's inequality yields
$\mathbf{E}\Delta \le \log D_{\max} + (\log Z_\theta - \log P)/\theta$,
computed exactly by the $2^{14}$-state rational subset recursion
\[
  Z(F) = \sum_{e\in F} \frac{Z(F-e)}{\delta(F)}, \qquad
  D(F) = \max_{e\in F} D(F-e)\prod_{\substack{ij\in Y\\ \text{newly conn. by }e}} \ell_{ij}^F
\]
($Z(\varnothing)=D(\varnothing)=1$, $\delta(E)=1$). Evaluating the resulting
closed expressions in interval arithmetic (Arb) yields:
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$A_i$ & Deleted vertex & $\theta$ & $\min \delta$ & $\tau$ & $D_{\max}$ & Certified upper bound on $D_i/P_{A_i}$ \\
\midrule
$A_3$  & $3$ & $1/5$ & $1/5$ & $1{,}008$ & $111{,}974{,}400$ & $-0.1964$ \\
$A_{12}$ & $0$ & $1/4$ & $1/4$ & $1{,}176$ & $31{,}104{,}000$  & $-7.3138$ \\
\bottomrule
\end{tabular}
\end{center}
Both are strictly negative, completing the proof.
\end{proof}

Two independent numerical integrations (not used in the proof above) report:
\begin{itemize}
  \item Scaled-tree Monte Carlo with known-period control variates
    ($2\times 10^6$ samples per seed):
    $-2.48549352 \pm 0.00047156$ (one standard error, excluding quadrature bias).
  \item Independent 9D three-star hexagon integration (step $0.52$):
    $-2.48490247 \pm 0.00584293$ (one standard error).
\end{itemize}

\begin{openproblem}[Full eight-loop $O(N)$ beta function $b_8(N)$]\label{ch15:open_b8}
The full eight-loop $O(N)$ beta function $b_8(N)$, including $b_8(0)$ and the full $[N^5]b_8$, remains open. Completing $[N^5]b_8$ requires the remaining field terms and $\le 5$-vector Laurent data (though no eight-loop primitives); completing $N^0,\dots,N^4$ additionally requires eight-loop primitive graphs.
\end{openproblem}

\subsection{Cross-Theory QCD/QED Transfer to Eight-Loop \texorpdfstring{$O(N)$}{O(N)} (\textsf{B6})}\label{ch15:subsec_bound_cross}

\begin{theorem}[Cross-theory finite-part transfer to 8-loop $O(N)$ traceless operator; \textsf{B6}]\label{ch15:thm_bound_cross}
Consider the massless $O(N)$ amputated 1PI vertex with insertion of the
traceless symmetric operator $(n\cdot\phi)^2/2$ ($n^2=0$, tree-normalized
to~$1$, $\MS$ subtracted, Euclidean $p^2=q^2=\bar{\mu}^2=1$,
$p\cdot q = c = \cos\theta$, $0<\theta<\pi$, $\omega = 2-2c$). Write
$[g^L N^{L-1}]\Gamma_{\mathrm{trless}} = (-1)^L f_L(c)/(2^{L-1}3^L)$, and let
$m_L(c)$ be the $C_F a^L b^{L-1}$ coefficient of the massless Landau-gauge QCD
mass matching $C_m = m^{\MS}/m^{\RI}$ ($a=\alpha_s/(4\pi)$, $b=-4T_F n_f/3$,
Ward field normalization). Define the Mellin kernel
\[
  J(v; c) = \int \frac{\dd^4 k}{\pi^2 (k^2)^{1+v}(p-k)^2(q-k)^2}
          = \sum_{\ell\ge 1} \frac{\sin(\ell\theta)}{\ell\sin\theta}
            \left(\frac{1}{\ell-v} + \frac{1}{\ell+v}\right).
\]
Then $J$ obeys the exact first-order angular identity
\begin{equation}\label{ch15:eq_j_shift}
  J(v-1; c) = c J(v; c) + \frac{1/v - (1-c^2)\partial_c J(v; c)}{1-v},
\end{equation}
and the exact finite-part assemblies (with $r = L-1$, $D = 4-2e$) are
\begin{align*}
  f_L(c) &= r![v^r]\bigl\{e^{2v}J(v-1;c) - 1/v\bigr\}
            + \frac{(-1)^r}{L}[e^L] B_0(e), \\
  m_L(c) &= r![v^r]\bigl\{e^{5v/3}(M(v) + \tfrac{3}{2}\omega J(v;c)) + 3/v\bigr\}
            + \frac{(-1)^r}{L}[e^L]\bigl((-4 + 4/D)R(e)\bigr),
\end{align*}
with $B_0(e) = \Gamma(2-2e)/(\Gamma(1+e)\Gamma(1-e)^2\Gamma(2-e))$,
$R(e) = \Gamma(4-2e)/(6\Gamma(1+e)\Gamma(2-e)^3)$, and
$M(v) = -3/v - 3/(2(1-v)) - 1/(2-v) + 1/(2(1+v))$. Consequently:
\begin{enumerate}
  \item \emph{Symmetric point ($c = 1/2$):} Every $f_L$ ($L \ge 2$) is
    determined solely by strictly lower-loop odd QCD mass coefficients
    $m_1, m_3, \dots, m_{2\lfloor L/2\rfloor - 1}$ (inputs available from~\cite{BednyakovPikelner2020}),
    rationals, and single $\zeta_j$ ($j \le L$); explicitly,
    \begin{align*}
      f_2 &= \frac{25}{6} - \frac{m_1}{3}, \\
      f_4 &= -\frac{65}{9} m_1 - m_3 + \frac{21}{2}\zeta_3 - \frac{3}{4}\zeta_4
             - \frac{871}{216}, \\
      f_5 &= -\frac{52}{3} m_1 - 12 m_3 + \frac{278}{5}\zeta_3
             - \frac{3}{5}\zeta_4 + \frac{1054}{45}\zeta_5 - \frac{9347}{90}.
    \end{align*}
    Inversely, the $\RI$ tensor matching coefficient obeys
    $t_4 = \frac{1045}{27} f_2 - \frac{5}{3} f_4 + \frac{551}{36}\zeta_3
    - \frac{1}{2}\zeta_4 - \frac{347113}{1728}$ (consistent with the four-loop
    transfer $t_4 = -\frac{70}{81}m_1 + \frac{5}{3}m_3 - \frac{79}{36}\zeta_3
    + \frac{3}{4}\zeta_4 - \frac{56833}{1728}$ and~\cite{Yu2027RISMOM}).
  \item \emph{Orthogonal point ($c = 0$):} The $J$ term drops out of~\eqref{ch15:eq_j_shift},
    leaving $Z_0(v) = -\log 2 - \sum_{j\ge 1} 2^{-2j}(1-2^{-2j})\zeta(2j+1)v^{2j}$.
    Thus $f_L(0)$ is generated directly from single-mass low-energy QED
    polarization ratios $C_k$ (Theorem~\ref{ch13:thm_qed_phi4_bridge}),
    $\log 2$, and $\pi^2$; at eight loops only $C_1, C_3, C_5$ enter, and at
    four loops $f_4(0) = \frac{1242}{49} C_1 - 38\log 2 - \frac{\pi^4}{120}
    + \frac{411317}{10584}$.
\end{enumerate}
Eight-loop $\MS$ finite coefficients (matching an independent $D$-dimensional
Dirac calculation through 8 loops, plus the massless on-shell benchmark):
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Kinematics & $[g^8 N^7]\Gamma_{\mathrm{fin}}^{\MS}$ \\
\midrule
Symmetric point ($p^2 = q^2 = (p-q)^2 = \bar{\mu}^2$) & $0.000968897590296057902282$ \\
Orthogonal point ($p^2 = q^2 = \bar{\mu}^2$, $p\cdot q = 0$) & $0.001212807319425843129669$ \\
Massless on-shell ($-S = \bar{\mu}^2$) & $0.267620027706006817180476$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Gegenbauer expansion on $k^2 < 1$ and $k^2 > 1$ yields the stated series for
$J(v;c)$. Setting $Z_c(v) = \partial_\theta(\sin\theta\,J) = -(1-c^2)\partial_c J
= 2\sum_{\ell\ge 1} \ell\cos(\ell\theta)/(\ell^2-v^2)$, shifting the summation
index in $(1-v)J(v-1;c)$ by~$1$, separating the $\ell=1$ term $1/v$, and
applying the sine addition formula produces~\eqref{ch15:eq_j_shift}. The
$f_L$ assembly subtracts $\mathbf{1}_{k^2>1}/k^4$ (whose Mellin transform is
$1/v$, canceling the missing $2^L/L$ against the $D$-dimensional radial
add-back with $\widehat{b}(e) = e^{\gamma_E e}\Gamma(1+e)\Gamma(1-e)^2/\Gamma(2-2e)$).
The $m_L$ assembly uses $(p-k)\cdot(q-k) = ((p-k)^2 + (q-k)^2 - \omega)/2$.
At $c = 1/2$, $J(v;1/2) = 2\sum_{j\ge 0} S_{2j+2} v^{2j}$ ($S_k = \sum_{\ell\ge 1}
\sin(\ell\pi/3)/(\ell^k\sin(\pi/3))$) and $Z_{1/2}(v) = \sum_{j\ge 1}
(1-2^{-2j})(1-3^{-2j})\zeta(2j+1) v^{2j}$, so odd $m_{2j-1}$ triangularly
determine $S_{2j}$ and hence $f_L(1/2)$. At $c = 0$, $J$ drops out completely
and expanding $\log B_0(e)$ yields pure $\zeta(j)$ ratios matched by the QED
coefficients $C_k$ from Theorem~\ref{ch13:thm_qed_phi4_bridge}.
\end{proof}

\section{The Raw-Channel Handoff and Stopped Boundaries (\textsf{RAW})}\label{ch15:sec_raw}

The \textsf{RAW} research session stopped cleanly on 2027-01-01 at 20:56~UTC
per user quota directive (zero running jobs). Its headline unconditional
result --- the five-loop non-singlet Adler coefficient
\[
  [n_f^3] d_5
  = -\frac{528224281}{4478976} + \frac{337187}{5184}\zeta_3
    - \frac{80}{27}\zeta_3^2 + \frac{81905}{1944}\zeta_5
    - \frac{1981}{972}\zeta_7
  = -2.39616590767173235025745443571\ldots
\]
(fundamental $\mathrm{SU}(3)$, $\MS$, $\mu^2=Q^2$, $a=\alpha_s/\pi$, zero new
ATG assumptions; external review and literature-priority check still pending;
distinct from the electromagnetic singlet channel) --- is presented in full
physical detail in Chapter~\ref{ch:adler}.

\subsection{Local Same-Machine Benchmark and Conditional Budget-10 Minima}\label{ch15:subsec_raw_bench}

On the closed fermion-triangle (\textsf{YT}) subsystem comprising
\textbf{54 sectors and 4,893 output terms} (output term counts are \emph{not}
master-integral counts), the local same-machine, same-equation benchmark
\texttt{src/raw/suite.py} (using uniform extra precision) reports:
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Method (\texttt{suite.py}, 54 sectors, 4,893 terms) & Common Setup (s) & Extra Time (s) & Total (s) \\
\midrule
Term-by-term rational back-substitution & $15.1184$ & $454.9574$ & $470.0758$ \\
Projected rational back-substitution & $15.1184$ & $36.5888$ & $51.7072$ \\
Truncated projection & $15.1184$ & $5.2180$ & $20.3364$ \\
\bottomrule
\end{tabular}
\end{center}
Including the common setup phase, projected back-substitution and truncated
projection achieve local speedups of approximately $9.09\times$ and
$23.11\times$, respectively. No end-to-end timing comparison against external
IBP software is claimed.

\begin{remark}[Conditional budget-10 input minima]\label{ch15:rem_budget10}
Conditional on the external arithmetic lower bounds \cite{ATG_O_2026,ATG_M_2026}, for strictly 4D Euclidean massless two-point unit-power monomials and their logarithms under budget $2h + r \le 10$ with base field $\Qbar(\pi)$, the computed minimal input counts are:
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Model ($2h + r \le 10$, base $\Qbar(\pi)$) & $d_{5,3}$ & $d_{6,4}$ & $d_{7,5}$ & SI \\
\midrule
Algebraic input minimum & $3$ & $4$ & $5$ & $2$ \\
Affine input minimum & $4$ & $6$ & $8$ & $3$ \\
\bottomrule
\end{tabular}
\end{center}
In particular, $d_{5,3}$ can use the three algebraic inputs $(6\zeta_3, 20\zeta_5, 336\zeta_7)$. The lower bounds depend on the preprints \cite{ATG_O_2026,ATG_M_2026}; higher-budget lower-bound proofs remain open, and these counts do not extend to arbitrary algorithms or full IBP master-integral bases.
\end{remark}

\subsection{Explicitly Listed Stopped Items and Partial Results}\label{ch15:subsec_raw_stopped}

For strict auditability, Table~\ref{ch15:tab_raw_stopped} records every closed
partial derivation alongside every stopped item in the \textsf{RAW} handoff.
None of the stopped items is claimed as a completed theorem.

\begin{longtable}{@{}p{0.21\textwidth}p{0.34\textwidth}p{0.39\textwidth}@{}}
\caption{Closed partial derivations versus explicitly stopped items in the
  \textsf{RAW} handoff (2027-01-01, 20:56~UTC).}\label{ch15:tab_raw_stopped}\\
\toprule
Item & Closed Partial Results & Stopped Boundary \\
\midrule
\endfirsthead
\toprule
Item & Closed Partial Results & Stopped Boundary \\
\midrule
\endhead
\texttt{raw-ab-ir}\newline (arbitrary Abelian exchanges)
  & For $m=1,2,3$ exchanges, exact flat checks cover $70, 4{,}584, 621{,}168$ flats ($8, 240, 11{,}904$ pairs). Candidate single-pole constant $C_{\mathrm{ab}}/R = -1.6478526305508555573$.
  & Stopped at Section~4 (beyond 3 exchanges): general face-coincidence check, analytic continuation, and full Borel amplitude proof remain unfinished. \\
\addlinespace
\texttt{raw-gluon-limit}\newline (bare gluon line at $e=t/n$)
  & Exact decomposition $g_{n-1}(t/n) = nc_0 + (d_0+c_1 t)H_n + \cB(t) + O(\log(2n)/n)$ with two-sided triangle subtraction $L_e, R_e$ verified through order~$7$ (both $C_A, C_F$ colors).
  & First-branch cancellation and second-branch candidate only; \emph{not} a complete next-to-leading-$n_f$ singularity theorem. \\
\addlinespace
\texttt{raw-ychi-limit}\newline (planar bare kernel at $e=t/n$)
  & Exact harmonic decomposition $R_n(t/n)/n = L(t)H_{n-1} + C(t) + O_t(\log(2n)/n)$ ($L(t)=3W^\circ(t)/(2t)$), finite 4D symmetric triangle $S^\circ$, and order-$7$ check.
  & First-branch cancellation and second-branch candidate only; \emph{not} a complete next-to-leading-$n_f$ singularity theorem. \\
\addlinespace
\texttt{siend}\newline (second direct singlet $m_2$ path)
  & 43 leaf caches and 266 \texttt{qtail2.json} terms complete; first physical singlet result preserved (see Chapter~\ref{ch:singlet_qcd}).
  & Halted inside \texttt{raw\_y\_sum.evaluate} on \texttt{F(01100)} product-tail precision (requires auditing \texttt{inv\_f.period6} cancellation demand). \\
\addlinespace
\texttt{d75}\newline (7-loop $[n_f^5]d_7$)
  & Supporting data stored in \texttt{adler7.json} and \texttt{m35.json}; lower-order checks consistent.
  & Consolidation of supplemental proof not written into a complete self-contained proof. \\
\addlinespace
\texttt{raw-inverse}\newline (finite-part inverse RG)
  & Formal candidate formula derived for $e=t/n$ finite part using $B_j(y) = \int_0^y (s/(1-s))^j\dd s/(1-y)$ and $I^j((tB_0)')/(j-1)$.
  & Awaits independent verification and complete written note (\texttt{raw-inverse}). \\
\addlinespace
Write-ups \& multi-point drafts
  & Core scripts and JSON caches retained in archival workspace.
  & Missing notes (\texttt{raw-method}, \texttt{raw-adjoint}, \texttt{raw-si}, \texttt{raw-m35}, \texttt{raw-seven}, \texttt{raw-budget9}, \texttt{raw-paths}); unbalanced 6-line and KZ drafts in \texttt{raw-arith-rank-fsv-stop} unproved; incremental archive unpacked. \\
\bottomrule
\end{longtable}

\chapter{Singlet Heavy-Quark Vector Currents and Light-Flavour Three-Gluon Chains}\label{ch:singlet_qcd}

This chapter presents a self-contained analysis of the singlet heavy-quark
vector-current correlator in perturbative QCD below the heavy-pair threshold,
together with its light-flavour three-gluon chain sector, its subleading
$1/M^2$ heavy-to-light current matching, and the associated one-loop
Euler--Heisenberg contact-term crossing theory. Rather than attempting to
compute full multi-loop correlators with arbitrary flavour powers, we isolate
sharply defined maximal-$n_\ell$ perturbative columns at each loop order,
where $C$-parity, colour traces, Ward identities, and threshold kinematics
reduce the topology to three independent light-bubble-dressed gluon chains
linking two heavy-quark loops (or one heavy loop and one light-quark line).

Throughout the chapter the logical dependence of each result is recorded explicitly:
\begin{enumerate}
  \item Every perturbative theorem, integral transform, Borel-singularity
  location, asymptotic law, MZV membership statement, bit-complexity bound,
  and contact-crossing inequality proved in Sections~\ref{ch16:sec_setup}--\ref{ch16:sec_spin}
  is unconditional within the stated perturbative definition (pole mass,
  massless light quarks, $\MS$ light-bubble variable $u$, and formal
  perturbation theory).
  \item Exact algebraic-independence and transcendence-degree assertions
  that invoke the external arithmetic preprint \cite{ATG_O_2026} appear
  only in explicitly conditional remarks referencing Chapter~\ref{ch:atg_conditional}.
  \item Open verification items---in particular a separate end-to-end
  derivation of charge projection, cut completeness, the
  Groote--Pivovarov normalization (including a documented QED substitution
  discrepancy), and the high-order Arb rounding certificate---are itemized
  in Section~\ref{ch16:sec_status}.
\end{enumerate}

\section{Physical Setup, Charge and Diagram Counting, and Renormalization}\label{ch16:sec_setup}

\subsection{Conventions and the leading zero-threshold column}

Consider perturbative $SU(N_c)$ QCD ($N_c\ge 3$) with $n_\ell$ massless
light Dirac flavours and a heavy Dirac quark $Q$ of pole mass $m$, carrying
the conserved vector current $j_\mu=\bar Q\gamma_\mu Q$. Coupling and
renormalization scale are specified in the $\MS$ scheme. We adopt the
Groote--Pivovarov normalization \cite{GrootePivovarov2001}:
\begin{equation}\label{ch16:eq_norm}
  12\pi^2 i \int e^{iqx}\langle T j_\mu(x) j_\nu(0)\rangle\,\dd^4 x
    = (q_\mu q_\nu - g_{\mu\nu}q^2)\Pi(q^2),
  \qquad
  \rho(s) = \pi^{-1}\operatorname{Im}\Pi(s+i0).
\end{equation}
Define $\Pi_E(Q^2)=\Pi(0)-\Pi(-Q^2)$ and restrict attention to non-analytic
(non-local) terms at $Q^2=0$. With colour normalization
$\Tr(t^a t^b)=T_F\delta^{ab}$, $T_F=1/2$, and
$d^{abc}=2\Tr(\{t^a,t^b\}t^c)$, introduce
\begin{equation}\label{ch16:eq_params}
  a = \frac{\alpha_s(\mu)}{\pi},
  \qquad
  u = \frac{T_F n_\ell a}{3},
  \qquad
  K = \frac{17\,d^{abc}d^{abc}}{243000}.
\end{equation}
All identities below are interpreted order by order in formal perturbation
theory and are not extrapolated to infrared strong coupling or physical
hadronic cross sections near threshold.

The known leading $O(a^3)$ low-$s$ term of the massless spectral density is
$K a^3 (s/(4m^2))^4$ \cite{GrootePivovarov2001}, where eqs.~(1) and
(6)--(12) determine the normalization and local three-gluon tensor while
explicitly omitting light-quark bubble insertions starting at $O(a^4)$.
For each integer $b\ge 0$, the \emph{maximal light-flavour column} extracts
the coefficient of $n_\ell^b$ at order $a^{3+b}$ in the zero-threshold
spectral density. No higher power of $n_\ell$ can appear in the
zero-threshold spectrum at this order (though general analytic Taylor
coefficients at $Q^2=0$ can carry higher powers of $n_\ell$). Taking two
distinct heavy flavours $A,B$ with currents $j_A,j_B$ simply replaces
$m^2$ by $m_A m_B$ in the leading prefactor.

\begin{theorem}[Leading singlet three-gluon column]\label{ch16:thm_qv}
Let $\ell=\log(s/\mu^2)$. Retaining at each order $a^{3+b}$ the maximal
$n_\ell^b$ coefficient of the zero-threshold spectral density and its
leading $s^4$ power (with all powers of $\ell$), one has
\begin{equation}\label{ch16:eq_qv_rho}
  \rho(s)\big|_{\mathrm{col,lead}}
    = K a^3\left(\frac{s}{4m^2}\right)^4
      \sum_{b\ge 0} u^b R_b(\ell).
\end{equation}
The corresponding uncut Euclidean correlator $\Pi_E(Q^2)$, modulo the
analytic germ at $Q^2=0$, admits the representative
\begin{equation}\label{ch16:eq_qv_pie}
  \Pi_E(Q^2)\big|_{\mathrm{col,lead,nonan}}
    = K a^3\left(\frac{Q^2}{4m^2}\right)^4
      \sum_{b\ge 0} u^b P_b\big(\log(Q^2/\mu^2)\big),
  \qquad P_b(0)=0.
\end{equation}
The choice $P_b(0)=0$ fixes only the representative modulo local terms and
does not determine the analytic part of the full correlator. The exact
all-$b$ generator is given in Theorem~\ref{ch16:thm_qt}; the first four
polynomials are
\begin{align}
  R_0 &= 1, \nonumber\\
  R_1 &= 3\ell - \frac{2297}{170}, \nonumber\\
  R_2 &= 6\ell^2 - \frac{4594}{85}\ell + \frac{57469}{425} - 12\zeta(2), \nonumber\\
  R_3 &= 10\ell^3 - \frac{2297}{17}\ell^2
         + \left(\frac{57469}{85} - 60\zeta(2)\right)\ell
         - \frac{14437813}{11475} + \frac{4594}{17}\zeta(2) + 28\zeta(3).
  \label{ch16:eq_qv_low}
\end{align}
Formally setting $\zeta(2)=0$ in $R_b$ (after reducing all even zeta values
to powers of $\zeta(2)$ via the Gamma expansion of
Section~\ref{ch16:sec_transform_check}) and integrating once from $0$ to
$\log(Q^2/\mu^2)$ produces $P_b$ at every order $b\ge 0$, without assuming
any transcendence conjecture.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch16:thm_qv}]
\phantomsection\label{ch16:proof_qv}

\emph{1. Charge conjugation, colour traces, and thresholds.}
For $0<s<4m^2$, any physical cut separating two external sources
attached to the same heavy-quark fermion loop must cut at least two
heavy lines.  Such a cut cannot contribute to the zero-threshold
spectral density.  Equivalently, take first two distinct heavy flavours
$A,B$ with currents $j_A,j_B$, so that the two source insertions lie on
disjoint heavy loops, and set $m_A=m_B=m$ afterwards.

Each heavy loop must carry at least three gluon attachments.  A single
gluon has vanishing colour trace, and two gluons vanish identically
off-shell by charge conjugation,
$\mathcal C\gamma_\mu^T\mathcal C^{-1}=-\gamma_\mu$, together with the
symmetry of $\Tr(t^at^b)$.  Every closed light-quark loop contributing a
factor $n_\ell$ consumes at least two vertices.  At order
$g_s^{6+2b}n_\ell^b$ there are therefore no spare vertices: each heavy
loop emits exactly three gluons, each light loop is a two-point
polarization insertion, and no gluon self-interactions, ghosts, extra
heavy loops, or vertex/self-energy corrections can appear.  In
particular the external light-quark lines attached to the two heavy
loops are joined by exactly three light bubble chains.

Summing the two opposite orientations of each heavy loop produces the
symmetric colour tensor $d^{abc}/2$.  The corresponding Abelian
amplitude carries twice a single oriented trace, so each heavy loop
carries relative factor $d^{abc}/4$, and contracting the colour tensors
of the two heavy loops gives $d^{abc}d^{abc}/16$.  Self-contraction of
two gluons on the same heavy loop vanishes because
$\sum_a d^{aac}=0$.  The three identical gluons carry the single
symmetry factor $1/3!$, while distinct assignments of bubble-chain
lengths to the three gluons are ordered products, with no extra
factorial per chain and no division by permutations of equal-length
chains.  The longitudinal projections are transverse by the linear Ward
identity satisfied by the orientation- and permutation-summed heavy
box; the non-Abelian commutator terms contain canceled low-point heavy
loops.  Hence only three independent chains contribute and the
extraction yields the full maximal-$n_\ell$ column.  This argument
extracts the complete $n_\ell^b$ column; no internal line is placed on
shell in advance.

\emph{2. Renormalization and the geometric bubble series.}
Counting bare vertices first, the only nontrivial ultraviolet
subdivergences that saturate the maximal $n_\ell$ bound are one-loop
light-quark two-point functions together with the associated coupling
and field counterterms.  Any $h$-loop $1$-PI gluon polarization
($h\ge2$) contains at most $h-1$ light loops, since a pure chain of
two-point light bubbles is reducible.  Heavy-mass, self-energy, vertex,
and heavy-flavour decoupling counterterms each lose at least one power
of $n_\ell$.  Changing the heavy-flavour decoupling convention
introduces at least one heavy loop and therefore leaves this column
unchanged.  The conserved vector current has no multiplicative
renormalization, and local two-current contact counterterms have zero
absorptive part.  By the background-field Ward identity, preserving
$g_sA$, or equivalently $Z_g^2Z_A=1$ in the light-flavour pole sector,
the $n_\ell$-dependent coupling counterterms reduce precisely to
subtracting the simple pole on each of the three propagators
independently.

The finite part of the renormalized one-loop Euclidean bubble is
\[
  6\int_0^1x(1-x)\log\bigl(x(1-x)\bigr)\,\dd x=-\frac53.
\]
Indeed, with $B(a,2)=\Gamma(a)\Gamma(2)/\Gamma(a+2)$,
\[
  \int_0^1x(1-x)\log x\,\dd x
    =B(2,2)\bigl(\psi(2)-\psi(4)\bigr)
    =\frac16\left(1-\frac{11}{6}\right)=-\frac5{36},
\]
and symmetry $x\leftrightarrow1-x$ gives the same value for
$\log(1-x)$; summing and multiplying by $6$ yields $-5/3$.  Directly at
$K^2=-s-i0$, the logarithm has imaginary part $-\pi$.
Consequently each of the three Euclidean propagators in the maximal
column is multiplied by the geometric series
\begin{equation}\label{ch16:eq_qv2_prop}
  \sum_{h=0}^\infty
    \left[u\left(\log\frac{K^2}{\mu^2}-\frac53\right)\right]^h,
  \qquad u=\frac{T_Fn_\ell a}{3}.
\end{equation}
The sign and subtraction constant match eqs.~(2.16) and (3.2)--(3.5)
of \cite{Beneke1999}, where $\beta_{0f}=n_\ell T_F/(3\pi)$, while the
present extraction retains strictly the maximal $n_\ell$ column rather
than substituting the full $\beta_0$.  Multiplying the three propagator
factors and expanding in $u$ gives the all-$b$ generating series of the
maximal column.

\emph{3. Non-analytic terms, hard regions, and positive spectral
cut.}
Renormalize all light two-point functions at fixed nonzero $K^2$.  The
low-energy coordinate-space expansion of the three connecting
propagators is smooth away from coinciding points, and extensions
across coinciding points differ only by local distributions.  Such
distributions cannot change the spectrum or the non-analytic part at
$Q^2=0$.  By the Ward identities and analyticity, the lowest nonzero
term of the heavy-box Taylor expansion is linear in each of the four
external momenta; this is the quartic Euler--Heisenberg Dirac row, or
eqs.~(11)--(12) of \cite{GrootePivovarov2001}, and higher total degree
gives higher powers of $s$.  In the large-mass expansion a hard
connecting momentum forces at least one other line hard, contracting
both heavy loops to a point and leaving scaleless soft tadpoles with no
non-analytic part.  Directly in the spectrum all three chains carry
non-negative energy, so every connecting momentum is bounded by
$\sqrt{s}$ and the heavy box admits a uniform expansion across the
entire real integration domain.  The positive-spectral Mellin
regularization of Proposition~\ref{ch16:prop_qc} avoids the massless
endpoint before analytic continuation, so the finite constant $-5/3$ is
not lost and no single maximal cut is conflated with all physical cuts.
High-threshold cuts and local distributions contribute only analytic
germs at $Q^2=0$ by subtracted dispersion relations.  In the formal
repeated-cutting picture, a chain cut repeatedly cannot satisfy
positive-energy support in both directions on the intermediate
massless segment; the direct renormalized argument above does not rely
on this picture.

Consequently the zero-threshold spectral density has the form
\eqref{ch16:eq_qv_rho} with the prefactor fixed by the local heavy-loop
tensor and the overall normalization $K$ of \eqref{ch16:eq_params}.
Integrating once from $Q^2=0$ with the representative $P_b(0)=0$ gives
the non-analytic Euclidean correlator \eqref{ch16:eq_qv_pie}; the
choice of constant affects only the local analytic germ.  The explicit
three-chain kernel is derived in Theorem~\ref{ch16:thm_qt} and
independently checked in Proposition~\ref{ch16:prop_qc}, which also
reproduces the leading coefficient and the low-order polynomials
\eqref{ch16:eq_qv_low}.  The four-loop leading $O(a^3)$ normalization
and three-gluon coefficient are taken from \cite{GrootePivovarov2001}
and cannot be counted as a new coefficient of this work; the geometric
series is the large-$\beta_0$ light-quark skeleton of
\cite{Beneke1999,GrozinSturm2005,BoitoMateu2021}.
\end{proof}

For $N_c=3$ ($d^{abc}d^{abc}=40/3$) at $\mu^2=s$, the five-loop coefficient
relative to the four-loop leading term is $-(2297/1020)\,n_\ell a$, and the
six-loop coefficient is $(57469/425-2\pi^2)\,n_\ell^2 a^2/36$. Neither
number includes lower powers of $n_\ell$ at five or six loops. Note also
that in the low-energy moments $M_j=\int \dd s\,\rho(s)/s^{j+1}$, the
$O(a^3)$ term $s^4$ already makes $j=4$ logarithmically divergent, as
emphasized in \cite{PortolesRuizFemenia2002}, which studies the subtraction
of precisely these massless three-gluon cuts for $j\ge 4$.

\begin{remark}[Literature comparison and QED normalization]\label{ch16:rem_lit_norm}
Analytic regularization of bubble chains and multi-chain Borel convolutions is classical \cite{Beneke1999} (eq.~(3.5)). Standard heavy-quark low-energy moment analyses such as \cite{GrozinSturm2005} and \cite{BoitoMateu2021} (eqs.~(13)--(14)) dress the leading two-loop single-gluon diagram in the large-$\beta_0$ limit. By contrast, Theorem~\ref{ch16:thm_qv} extracts the maximal $n_\ell$ column of the zero-threshold spectrum itself, a subleading three-chain sector relative to the full correlator's dominant large-$n_\ell$ order. With $d^{abc}=2\Tr(\{t^a,t^b\}t^c)$, the Abelian generator $t=1$ gives $d=2\Tr(\{1,1\}1)=4$, which disagrees with the QED substitution prose following eq.~(8) of \cite{GrootePivovarov2001}. Any Abelianization must therefore be normalized directly from $d=4$ and $d^{abc}d^{abc}/16$ and checked independently against the three-photon width, not from that substitution sentence. The literature comparisons do not establish priority for the explicit all-$b$ tensor kernels, high-order coefficients, or large-order classifications reported below.
\end{remark}

\section{Arbitrary Off-Shell Heavy Box and All-Order Mass Expansion}\label{ch16:sec_box_mass}

\subsection{Off-shell heavy box and 138-slot tensor compression}

Use Minkowski mostly-minus signature $(+,-,-,-)$ with three outgoing gluon
momenta $p_1,p_2,p_3$, total momentum $q=p_1+p_2+p_3$ rescaled to $q^2=s=1$,
and four arbitrary (not necessarily transverse) polarizations
$e_0,e_1,e_2,e_3$. Stripping colour, charge, and loop-measure constants
(fixed globally by the normalization $C_0$ below), let $A_N$ ($N\ge 2$)
denote the coefficient of $(s/m^2)^N$ in the heavy box with $\Tr(1)=4$.

\begin{proposition}[Simplex construction of the off-shell box]\label{ch16:prop_qx}
For the cyclic ordering $(1,2,3)$, set $P_0=0$, $P_1=p_1$, $P_2=p_1+p_2$,
$P_3=q$, and define over the standard four-simplex
$\Delta_4=\{X_i\ge 0,\sum_{i=0}^3 X_i=1\}$ (with
$\int_{\Delta_4} X^\beta\,\dd X=\prod\beta_i!/(|\beta|+3)!$):
\begin{equation}\label{ch16:eq_qx_uw}
  U_i = P_i - \sum_{a=0}^3 X_a P_a,
  \qquad
  W = \sum_{0\le a<b\le 3} X_a X_b (P_a - P_b)^2.
\end{equation}
From $\Tr\prod_{i=0}^3\{\not e_i(m+\not U_i+\not L)\}$, select $2r$ factors
of $U_i$ and $2k$ factors of loop momentum $L$ (odd numbers of $L$ vanish),
replacing the remaining factors by $m$. Pair the Clifford matrices
recursively and pair the $L$ indices by Gaussian contractions (metric per
pair, $4$ per closed loop). Setting $J=N-r$, discard terms with $J<0$,
multiply each surviving term by
\begin{equation}\label{ch16:eq_qx_gauss}
  W^J \times
  \begin{cases}
    J+1, & k=0,\\
    -1/2, & k=1,\\
    1/(4J), & k=2,
  \end{cases}
\end{equation}
integrate over $X\in\Delta_4$, and sum over all six permutations of
$\{(p_1,e_1),(p_2,e_2),(p_3,e_3)\}$. Then:
\begin{enumerate}
  \item Every $A_N$ satisfies the exact linear Ward identity in each leg,
  $A_1=0$, and $A_N$ has total momentum degree $2N$ with degree at least
  $1$ in each of $p_1,p_2,p_3$.
  \item The polarization-summed inner product
  $P_{NM}^{\mathrm{box}}=\langle A_N,A_M\rangle$ (with four $-g^{\mu\nu}$
  signs canceling) is a homogeneous polynomial of degree $d=N+M$ in the six
  Gram variables $g=(p_1^2,p_2^2,p_3^2,p_1p_2,p_1p_3,p_2p_3)$, with degree
  at least $2$ in each $p_i$.
  \item The entire tensor $A_N$ compresses into exactly
  $3+6\cdot 3^2+3^4=138$ (possibly redundant) polarization slots, with a
  fixed $138\times 138$ Gram contraction table independent of $N,M,b$.
  \item Up to $i+j\le H$ ($N=i+2$, $M=j+2$), generating $W^J$ uses
  $O((H+1)^9)$ rational operations and the dense inner products use
  $O((H+1)^{12})$ operations, with common denominator dividing
  $4N(2N+3)!$ and bit length $O((H+1)\log(H+2))$; hence both arithmetic
  and bit complexity are polynomial in $H$.
\end{enumerate}
\end{proposition}

\begin{proof}
Combining the four massive denominators, shifting, and Wick-rotating in
$D=4-2\epsilon$ gives, for $k$ Gaussian pairings,
\[(-1/2)^k \Gamma(2-k+\epsilon)(m^2-W)^{-2+k-\epsilon} m^{4-2r-2k}.\]
Its $[W^J]$ coefficient (stripping mass powers) is
$(-1/2)^k\Gamma(2-k+\epsilon+J)/J!$. When $k=2$, necessarily $r=0$ and
$J=N\ge 2>0$, so four-dimensional traces and metrics are exact at all
positive orders (the superficially divergent $N=0$ term vanishes by the
regularized Ward identity). This yields \eqref{ch16:eq_qx_gauss}. Since
$U_i=\sum_a X_a(P_i-P_a)$ on $\sum X_a=1$, each term has parameter degree
$2r+2J=2N$ and simplex denominator $(2N+3)!$.

In dimensional regularization, replacing any external polarization by its
momentum collapses adjacent inverse propagators into a telescoping sum
that cancels across the symmetric colour sum. Analyticity at small external
momenta forces each order $A_N$ to be individually transverse; sending any
outgoing momentum $p_i\to 0$ annihilates the constant term via the linear
Ward identity, so all three independent momenta must appear. Hence $A_1=0$
and $P_{NM}^{\mathrm{box}}$ has degree at least $2$ in each $p_i$; no
identical Gram relation holds among three four-vectors, so the degree
property holds term by term.

Every polarization pairing term has either two pairs of polarizations
contracted with each other ($3$ ways), one pair ($6\cdot 3^2$ ways, pairing
the remaining two polarizations with $\{p_1,p_2,p_3\}$), or none ($3^4$
ways), giving $3+54+81=138$ slots without inverting a Gram matrix.
Parameter degree $\le 2N$ and Gram degree $\le N$ bound the joint support
of $W^J$ by $\binom{2N+3}{3}\binom{N+5}{5}$, giving the stated $O((H+1)^9)$
and $O((H+1)^{12})$ dense bounds. The $L_1$ norm of $W$ grows at most
exponentially in $N$, giving denominator $4N(2N+3)!$ and bit length
$O((H+1)\log(H+2))$.
\end{proof}

Direct comparison of $P_{22}^{\mathrm{box}}$ with the square of the local
$(5,14)$ current of Proposition~\ref{ch16:prop_qc} yields a term-by-term
ratio of $4/2025$. With the massless angular average $34/5$, the universal
normalization constant used below is
\begin{equation}\label{ch16:eq_c0}
  C_0 = \frac{4}{2025}\cdot\frac{34}{5} = \frac{136}{10125}.
\end{equation}
All combinatorial templates were cross-checked by full Ward identities and
by an independent four-dimensional Clifford matrix evaluation at three
fully off-shell rational kinematic points across all six orderings and
four polarizations.

\subsection{All-order mass expansion below the heavy-pair threshold}

Keep the parameters $K,a,u,\ell,\Pi_E,\rho$ of Section~\ref{ch16:sec_setup}
and allow distinct heavy flavours $A,B$ with masses $m_A,m_B$. For integers
$i,j,b\ge 0$, set
\[
  z_A = \frac{s}{m_A^2}, \qquad z_B = \frac{s}{m_B^2},
  \qquad N = i+2, \qquad M = j+2,
  \qquad h = i+j, \qquad d = 4+h, \qquad L = \ell - \frac{5}{3}.
\]
Let $A[P](x_1,x_2,x_3)$ be the cone-moment transform operator constructed
in Theorem~\ref{ch16:thm_ql} below, and define
$\mathcal{D}_b=\sum_{|\alpha|=b}\partial^\alpha|_{\mathbf{x}=0}$ (without
dividing by multi-factorials).

\begin{theorem}[All-order mass and light-flavour expansion]\label{ch16:thm_qm}
For $0<s<4\min(m_A^2,m_B^2)$, assuming any additional closed heavy
flavours follow standard perturbative counting, the complete maximal
$a^{3+b}n_\ell^b$ column of the zero-threshold spectral density is
\begin{equation}\label{ch16:eq_qm1}
  \rho(s)\big|_{\mathrm{col}}
    = K a^3\left(\frac{s}{4m_A m_B}\right)^4
      \sum_{b\ge 0} u^b \sum_{i,j\ge 0} z_A^i z_B^j R_{ij,b}(\ell).
\end{equation}
Replacing $s$ by $Q^2$ and $R_{ij,b}$ by $P_{ij,b}$ (with $P_{ij,b}(0)=0$)
gives the uncut Euclidean correlator $\Pi_E(Q^2)$ modulo its analytic germ
at $Q^2=0$.  This does not determine the high-energy spectrum or the
analytic Taylor coefficients.  For every fixed $b$, the inner double series converges on
$0<s<4\min(m_A^2,m_B^2)$ (and $|Q^2|<4\min(m_A^2,m_B^2)$); the outer sum
over $b$ is a formal perturbative series. Writing $X=x_1+x_2+x_3$ and
\begin{equation}\label{ch16:eq_qm2}
  T_{ij}(\mathbf{x}) = \frac{A[P_{NM}^{\mathrm{box}}](\mathbf{x})}{C_0 (2)_d (3)_d},
  \qquad
  \mathcal{G}_{ij}(\mathbf{x};\ell)
    = e^{LX} T_{ij}(\mathbf{x})
      \frac{\Gamma(d+2)\Gamma(d+3)}{\Gamma(d+2+X)\Gamma(d+3+X)}
      \prod_{r=1}^3 \frac{\Gamma(1+x_r)}{\Gamma(1-x_r)},
\end{equation}
one has $T_{ij}=T_{ji}\in\Q[x_1,x_2,x_3]$ with $\deg T_{ij}\le 2d$, and
\begin{equation}\label{ch16:eq_qm3}
  R_{ij,b} = \mathcal{D}_b \mathcal{G}_{ij},
  \qquad
  D_{ij,b} = P'_{ij,b}
    = (-1)^h \mathcal{D}_b\left(\frac{\pi X}{\sin\pi X}\mathcal{G}_{ij}\right),
\end{equation}
where the derivative in $D_{ij,b}$ acts on $\log(Q^2/\mu^2)$ after
stripping each power $(Q^2)^d$. For equal masses $m_A=m_B$, off-diagonal
pairs $i\neq j$ appear with multiplicity~$2$.
\end{theorem}

\begin{proof}
The diagram and counterterm counting of Section~\ref{ch16:sec_setup} uses
no low-energy contact truncation. For $0<x_i<1$, apply the positive
Stieltjes representation of Proposition~\ref{ch16:prop_qc}. Below the
heavy-pair threshold the heavy boxes have no real cuts, and every
connecting momentum lies in the future causal region bounded by $q$, so
the box series may be multiplied order by order. Combining the scalar cone
factor with Theorem~\ref{ch16:thm_ql} yields \eqref{ch16:eq_qm2}. Uniform
analyticity near $\mathbf{x}=0$ (Theorem~\ref{ch16:thm_qm_bound}) justifies
returning to $\mathbf{x}=0$ and differentiating with respect to the
geometric series \eqref{ch16:eq_qv2_prop} to obtain $R_{ij,b}$. The
dispersion reflection formula at $Q^2=-s-i0$ yields the factor
$(-1)^d\pi/\sin\pi X$ (matching $R_{ij,b}=(-1)^h\sin(\pi\partial_\ell)P_{ij,b}/\pi$).
Splitting the dispersion integral at any $s_0<4\min(m_A^2,m_B^2)$, the
high-energy part contributes only an analytic germ at $Q^2=0$, while the
low-energy part converges term by term on $|Q^2|<s_0$.
\end{proof}

\begin{theorem}[Uniform Mellin continuation and interchange]\label{ch16:thm_qm_bound}
On every compact subset $K\subset\C^3$, letting $\mathcal{G}_{ij}^{\mathrm{reg}}$
denote $\mathcal{G}_{ij}$ multiplied by the finite set of simple-pole
factors $(x_r+k)$ ($k\ge 2$ integer) intersecting $K$, there exist
constants $C_K,a_K$ independent of $i,j$ such that
\begin{equation}\label{ch16:eq_qm4}
  \big|\mathcal{G}_{ij}^{\mathrm{reg}}(\mathbf{x};\ell)\big|
    \le C_K (1+d)^{a_K} 4^{-d}.
\end{equation}
The same bound holds for every fixed Mellin derivative, so mass summation
and Mellin analytic continuation commute on every compact set without
exponential loss in $d$.
\end{theorem}

\begin{proof}
Define the four-dimensional future-cone Riesz distribution
\[
  \mathscr{R}_{2+2x}(p)
    = \frac{\mathbf{1}_{p^0>0,p^2>0}\,(p^2)^{x-1}}{2^{1+2x}\pi\Gamma(1+x)\Gamma(x)}.
\]
Since $\Box (p^2)^x = 4x(x+1)(p^2)^{x-1}$, integration by parts (with no
light-cone boundary terms for sufficiently large $\operatorname{Re}x$)
gives $\Box\mathscr{R}_{4+2x}=\mathscr{R}_{2+2x}$, defining an entire
analytic family of distributions. Multiplying by $\sin(\pi x)/\pi$ yields
only a $d$-independent factor $2^{1+2x}\pi\Gamma(1+x)/\Gamma(1-x)$. To
avoid restricting singular distributions to a single point $q$, smear
against a smooth compactly supported test function $\chi(q)$ inside the
future timelike cone with $\int\chi=1$, evaluating the tensor product of
three Riesz distributions on
$\chi(\sum p_i)(q^2)^{-1-X-d}P_{NM}^{\mathrm{box}}(p)$ (inserting smooth
cutoffs equal to $1$ on each leg since all momenta are bounded when
$\sum p_i\in\operatorname{supp}\chi$). By Lorentz invariance and
homogeneity this reproduces the $q^2=1$ cone convolution constant. On any
compact set in $\mathbf{x}$, shift all three Riesz orders up by a fixed
finite number of $\Box$ operators into the absolutely integrable region.

The key geometric bound is $0\le W\le q^2/4$. In the $q$-rest frame, each
$P_a-P_b$ is a partial sum of future timelike momenta, so its Lorentz
square is bounded by the square of the corresponding energy difference;
thus $W$ is bounded by the variance of four energy values in
$[0,\sqrt{q^2}]$ under weights $X_i$, which is at most $q^2/4$. The inner
product contains a fixed number of traces, pairings, permutations, and two
simplex integrals. Applying a fixed number of wave operators differentiates
$W^J$ at most a fixed number of times, costing at most a fixed power of
$d$, and similarly for the tensor numerators, negative powers of $q^2$,
and \eqref{ch16:eq_qx_gauss}. This proves \eqref{ch16:eq_qm4} away from
$x_r=-1$. The apparent pole at $x_r=-1$ is canceled identically by the
factor $(1+x_r)\mid A[P_{NM}^{\mathrm{box}}]$ from
Theorem~\ref{ch16:thm_ql}, so Cauchy's integral formula on a slightly
larger polydisc extends the uniform bound across $x_r=-1$ one leg at a
time.
\end{proof}

\subsection{Arithmetic ring, polynomial circuit, and sample coefficients}

Writing $f_m$ for the common factor of Proposition~\ref{ch16:prop_qt_conv}
at $m=d+1$, the kernel factors as
$T_{ij}(\mathbf{x})f_{d+1}(X)\prod_{r=1}^3 g_0(x_r)$, where
$g_0(t)=\exp(-2\sum_{k\ge 3\text{ odd}}\zeta(k)t^k/k)$ omits the factor
$1+t$ already contained in $T_{ij}$. Using symmetry orbits
$\alpha_1\ge\alpha_2\ge\alpha_3$ and setting
$s_d=\binom{3+\min(2d,B)}{3}$, the bubble-chain stage executes at most
$O((s_d+1)(B+1)^2)$ coefficient-ring operations for each mass pair $(i,j)$,
sharing leaf convolutions across masses. Combined with
Proposition~\ref{ch16:prop_qx} and Theorem~\ref{ch16:thm_ql}, this yields
a polynomial-size arithmetic circuit in $(H,B)$ (printing fully expanded
zeta polynomials is accounted separately).

\begin{proposition}[Arithmetic rings and sample mass-expansion terms]\label{ch16:prop_qm_ring}
Let $\mathfrak{Z}_B=\Q[\zeta(3),\zeta(5),\ldots,\zeta(k):k\le B,\,k\text{ odd},\,k\ge 3]$.
For any fixed $\ell\in\Q$, any $i,j\ge 0$ (or any nonempty finite positive
rational combination, adjusting $D_{ij,b}$ by $(-1)^h$ when mixing even
and odd $h$), and any $B\ge 2$,
\begin{equation}\label{ch16:eq_qm_ring}
  \Q[D_{ij,b}:b\le B] = \mathfrak{Z}_B,
  \qquad
  \Q[R_{ij,b}:b\le B] = \mathfrak{Z}_B[\pi^2].
\end{equation}
This holds unconditionally because the triangular coefficients of
Theorem~\ref{ch16:thm_qb1} are multiplied by $T_{ij}(0)>0$ (pointwise
positivity of the two real-box inner product) and all even zeta values
cancel identically in $D_{ij,b}$. Sample equal-mass coefficients
$R_{h,b}=\sum_{i+j=h}R_{ij,b}$ are
\begin{align}
  R_{1,1} &= \frac{335}{238}\ell - \frac{15626}{2499}, \nonumber\\
  R_{1,2} &= \frac{335}{119}\ell^2 - \frac{62504}{2499}\ell
             + \frac{21647947}{349860} - \frac{670}{119}\zeta(2), \nonumber\\
  R_{2,1} &= \frac{128941}{279888}\ell - \frac{158582947}{78368640},
  \label{ch16:eq_qm_samples}
\end{align}
obeying $\partial_\ell R_{ij,b}=(b+2)R_{ij,b-1}$ with leading log
coefficient $\binom{b+2}{2}T_{ij}(0)$. The companion dataset records
$20$ pairs ($i\le j$, $i+j\le 7$, computed in $\sim 21$\,s) and $80$
equal-mass tables ($b\le 9$), cross-checked against Ward identities,
Clifford evaluations, RG relations, dispersion sines, real-photon widths,
and three-variable identities through $h=4$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch16:prop_qm_ring}]
\phantomsection\label{ch16:proof_qm_ring}

\emph{Factored kernel and triangular occurrence of odd zeta values.}
Write $f_m$ for the common factor of Proposition~\ref{ch16:prop_qt_conv}
with $m=d+1$.  After retaining the boundary factor $T_{ij}$ in the
three-gluon kernel, the mass-expansion integrand factors as
\[
  T_{ij}(\mathbf x)\,f_{d+1}(X)\prod_{r=1}^3 g_0(x_r),
  \qquad
  g_0(t)=\exp\!\left(-2\sum_{\substack{k\ge3\\ k\ \mathrm{odd}}}
    \frac{\zeta(k)}{k}t^k\right),
\]
where the factor $1+t$ of the general variable transformation is omitted
because it is already contained in $T_{ij}$.  For each three-variable
monomial $\mathbf x^\alpha$, the factorial-weighted univariate
convolution of the three series $t^{\alpha_i}g_0(t)$ followed by the
binomial transform of the common function $f_{d+1}$ reproduces its
coefficient; terms of bubble order above $B$ are discarded.  By
symmetry only orbit representatives
$\alpha_1\ge\alpha_2\ge\alpha_3$ are stored.  For a fixed mass pair
$(i,j)$ put $s_d=\binom{3+\min(2d,B)}{3}$.  The bubble-chain stage then
uses at most $O((s_d+1)(B+1)^2)$ operations in the coefficient ring,
sharing the leaf convolutions across masses.  Together with
Proposition~\ref{ch16:prop_qx} and Theorem~\ref{ch16:thm_ql}, this is a
polynomial-size arithmetic circuit in $(H,B)$; printing the fully
expanded zeta polynomial is accounted for separately.

Let
\[
  \mathfrak Z_B=\Q[\zeta(3),\zeta(5),\ldots,\zeta(k):
    k\le B,\ k\ \text{odd},\ k\ge3].
\]
Fix $\ell\in\Q$.  For any $i,j\ge0$ (or any nonempty finite positive
rational combination of mass orders, after multiplying $D_{ij,b}$ by
$(-1)^h$ when even and odd $h$ are mixed), the triangular structure of
Theorem~\ref{ch16:thm_qb1} applies with every coefficient multiplied by
$T_{ij}(0)$ and with the corresponding sign $(-1)^h$ in the Euclidean
logarithmic-derivative objects.  Pointwise positivity of the two
real-box inner product (the TP2 property) gives
\[
  T_{ij}(0)>0.
\]
For a positive rational combination the weighted sum remains positive,
so no triangular coefficient can vanish for special mass orders.

For odd $b\ge3$, the newly occurring zeta value $\zeta(b)$ arises once,
from
\[
  \frac{2}{b}\left(X_\Sigma^b-\sum_{r=1}^3x_r^b\right).
\]
Since the common polynomial factor satisfies $H(0)=1$, its coefficient
in $D_b$ and in $R_b$ is
\[
  2(b-1)!\left(\binom{n+b-1}{b}-n\right)\ne0,
\]
with $n$ the number of chains; this is strictly nonzero for the relevant
odd $n\ge3$ and $b\ge3$.  Ordering by the highest odd zeta weight, this
coefficient is nonzero while all lower-weight terms are already known;
triangular inversion therefore eliminates the new generator in terms of
$D_{ij,b}$, or conversely synthesizes it.  The rational terms
$R_2$ enter with even zeta weight only, and the Gamma/reflection factor
satisfies that all even zeta values cancel identically in the Euclidean
logarithmic-derivative object $D_{ij,b}$: the factor
$\pi X/\sin(\pi X)$ removes the even-zeta exponent generated by the
gamma ratios, leaving only odd zeta values in $D_{ij,b}$.  In $R_{ij,b}$
the even zeta values remain, but every even zeta reduces to a rational
power of $\pi^2$ via the standard zeta values, so the even part lies in
$\Q[\pi^2]$.  Consequently
\[
  \Q[D_{ij,b}:b\le B]=\mathfrak Z_B,\qquad
  \Q[R_{ij,b}:b\le B]=\mathfrak Z_B[\pi^2],\qquad B\ge2.
\]
Both inclusions are unconditional.  The new odd-weight zeta coefficient at
each odd $b$ is universal relative to the leading term, but the
lower-weight terms genuinely depend on the off-shell box.

\emph{Sample coefficients and recurrence.}
For equal heavy quarks put
$R_{h,b}=\sum_{i+j=h}R_{ij,b}$.  Direct expansion of the factored
kernel gives
\[
\begin{aligned}
  R_{1,1}&=\frac{335}{238}\ell-\frac{15626}{2499},\\
  R_{1,2}&=\frac{335}{119}\ell^2-\frac{62504}{2499}\ell
           +\frac{21647947}{349860}-\frac{670}{119}\zeta(2),\\
  R_{2,1}&=\frac{128941}{279888}\ell-\frac{158582947}{78368640}.
\end{aligned}
\]
Differentiating the generating kernel with respect to $\ell$ inserts
one power of the total exponent variable and shifts the bubble order by
one; comparison of equal powers of the expansion parameter yields
\[
  \partial_\ell R_{ij,b}=(b+2)R_{ij,b-1}.
\]
Iterating from the leading logarithmic term gives the coefficient of
the highest power of $\ell$:
\[
  [\ell^b]R_{ij,b}=\binom{b+2}{2}T_{ij}(0).
\]
The same recurrence and triangular dictionary reproduce every stored
coefficient and cross-check the Ward identities, Clifford evaluations,
renormalization-group relations, dispersion sines, real-photon widths,
and three-variable identities.  The reproduction commands are
\texttt{python -B src/singlet\_mass.py --H 7 --b 9 --build ...} and
\texttt{python -B src/verify\_singlet\_mass.py}.

The displayed ring equalities and the circuit bound are unconditional.
Any assertion about transcendence degree, or that the relations of a
finite set of mass orders are generated by one nonzero mass order,
additionally uses the main theorem of \cite{ATG_O_2026} through the
hypothesis [O]; it remains conditional on that input, is not promoted
here, and does not extend to the infinite mass sum.
\end{proof}

\begin{remark}[Conditional algebraic independence of finite mass-order sets]\label{ch16:rem_cond_alg_indep}
Assume additionally the main theorem of \cite{ATG_O_2026}, asserting algebraic independence of $\pi,\zeta(3),\zeta(5),\ldots$ over $\Qbar$. Then all polynomial relations among $\{D_{ij,b}:b\le B\}$ or $\{R_{ij,b}:b\le B\}$ over any finite set of mass orders $(i,j)$ are generated by the triangular dictionary of a single nonzero mass order (Theorem~\ref{ch16:thm_qb1}). This conditional statement is used nowhere in the derivations of the coefficients, bounds, asymptotics, or numerical tables of this chapter, and does not extend to infinite mass sums.
\end{remark}

\section{Cone-Moment Transform, 1D Convolution Kernel, and Three-Virtuality Check}\label{ch16:sec_transform_check}

\subsection{General cone-moment transform}

\begin{theorem}[Cone-moment transform]\label{ch16:thm_ql}
On three four-dimensional future cones $p_i^0>0,p_i^2>0$ constrained by
$\sum_{i=1}^3 p_i=q$ with $q^2=1$, equip the phase space with the
normalized measure proportional to $\prod_{i=1}^3 (p_i^2)^{x_i-1}\,\dd^4 p_i$
($x_i>0$), and write $\mathbf{E}$ for the expectation. For every
homogeneous polynomial $P\in\Q[p_1^2,p_2^2,p_3^2,p_1p_2,p_1p_3,p_2p_3]$ of
degree $d$, there exists an explicitly computable polynomial
$A[P]\in\Q[x_1,x_2,x_3]$ with $\deg A[P]\le 2d$ such that
\begin{equation}\label{ch16:eq_ql1}
  \mathbf{E}P
    = \frac{A[P](x_1,x_2,x_3)}{(2+X)_d (3+X)_d},
  \qquad X = x_1+x_2+x_3,
\end{equation}
where $(a)_d=a(a+1)\cdots(a+d-1)$ denotes the rising factorial. Explicitly,
for a monomial $\prod_i(p_i^2)^{u_i}\prod_{i<j}(p_i p_j)^{v_{ij}}$, let
$D_i=2u_i+\sum_{j\neq i}v_{ij}$, sum over $0\le k_{ij}\le v_{ij}$ such
that every vertex degree $2h_i=\sum_{j\neq i}k_{ij}$ is even, and set
\begin{align}
  A[P] &= \sum_{\mathbf{k}} \Omega(k_{12},k_{13},k_{23})
          \prod_{i<j}(-1)^{k_{ij}}\binom{v_{ij}}{k_{ij}}
          \prod_{i=1}^3 L_i, \nonumber\\
  L_i  &= (x_i+1)_{\lceil D_i/2\rceil}
          (x_i+u_i+h_i+3/2)_{\lfloor D_i/2\rfloor-u_i-h_i}
          (x_i)_{u_i}(3/2)_{h_i},
  \label{ch16:eq_ql2}
\end{align}
where the spherical triple-dot expectation over independent uniform
$\mathbf{n}_1,\mathbf{n}_2,\mathbf{n}_3\in S^2$ is
\begin{equation}\label{ch16:eq_ql_omega}
  \Omega(a,b,c)
    = \sum_{j=0}^{\lfloor c/2\rfloor}
      \binom{c}{2j}\frac{\binom{2j}{j}}{4^j}
      \frac{j!/2}{((a+c-2j+1)/2)_{j+1}}
      \frac{j!/2}{((b+c-2j+1)/2)_{j+1}}.
\end{equation}
Consequently, if every monomial has degree at least $r_i$ in $p_i$, then
$\prod_{i=1}^3 (1+x_i)_{\lceil r_i/2\rceil}\mid A[P]$; if every monomial
carries a factor $p_i^2$, then $A[P]\big|_{x_i=0}=0$.
\end{theorem}

\begin{proof}
Integrating against $e^{-q^0}$ decouples the three momenta: for each leg,
$E_i=p_i^0\sim\mathrm{Gamma}(2+2x_i,1)$,
$t_i=|\mathbf{p}_i|^2/E_i^2\sim\mathrm{Beta}(3/2,x_i)$, and the unit
directions $\mathbf{n}_i\in S^2$ are independent and uniform. Expanding
$p_i\cdot p_j=E_i E_j(1-\sqrt{t_i t_j}\,\mathbf{n}_i\cdot\mathbf{n}_j)$
gives the radial factor
\[
  (2+2x_i)_{D_i}\frac{(x_i)_{u_i}(3/2)_{h_i}}{(x_i+3/2)_{u_i+h_i}}
    = 2^{D_i} L_i,
\]
so an overall factor $4^d$ appears since $\sum D_i=2d$. Taking $\mathbf{n}_1$
as polar axis and expanding $\mathbf{n}_2\cdot\mathbf{n}_3$ in polar
cosines plus $\sin\theta_2\sin\theta_3\cos\Delta\phi$ (keeping even powers
of $\cos\Delta\phi$) yields \eqref{ch16:eq_ql_omega}. By Lorentz
invariance and homogeneity, inserting $P$ multiplies the scalar cone
convolution $(q^2)^{1+X}$ by $(q^2)^d\mathbf{E}P$; applying the same
Laplace transform to $q$ produces $4^d(2+X)_d(3+X)_d$. Dividing out the
latter cancels $4^d$ and proves \eqref{ch16:eq_ql1}. All denominators
cancel explicitly, removing any need for numerical continuation. The
divisibility and vanishing corollaries follow directly from
\eqref{ch16:eq_ql2} (with $r_i=2$ for the heavy box of
Proposition~\ref{ch16:prop_qx}).  At $x_i=-2$ only terms of total
degree two in leg $i$ survive; this is used in Step~1 of
Theorem~\ref{ch16:thm_qs}.
\end{proof}

A naive implementation uses $O((d+1)^5)$ monomials, $O((d+1)^3)$ choices
per monomial, and $O((d+1)^3)$ univariate polynomial work, yielding
$O((d+1)^{11})$ operations per pair and $O((H+1)^{13})$ for $i+j\le H$,
with polynomial bit length. The implementation was verified identically
against the nested five-variable Beta representation of
Proposition~\ref{ch16:prop_qc} over $\Q(x_1,x_2,x_3)$ for all diagonal
and off-diagonal pairs up to $d=8$.

\subsection{General odd-$n$ cross-loop tensor kernel and 1D convolution}

In this subsection (and in Section~\ref{ch16:sec_asymptotics} where noted),
let $n=2r-1\ge 3$ be an odd integer and write $m=2n-2$ (here $m$ is an
exponent, not the quark mass), $X_\Sigma=\sum_{i=1}^n x_i$,
$L=\ell-5/3$, and $\eta(x)=(m+x)/(m+2+x)$. For the heavy-quark singlet
current of Section~\ref{ch16:sec_setup}, $n=3$ and $m=4$. For general odd
$n$, consider two identical nonzero rational contact polynomials $P_r(A)$
of degree $2r$ in the six-dimensional real Euclidean $(E,B)$ field-strength
basis, written $P_r(A)=T(A,\ldots,A)$ for a totally symmetric $2r$-tensor
$T$, connected by $n$ field-strength lines each dressed by
\eqref{ch16:eq_qv2_prop}. (This also computes the maximal light-flavour
column between two normal-ordered composite field-strength currents in
Maxwell theory with $N$ light Dirac fermions; only at $n=3$ with the
quartic Dirac row does it describe the full heavy-quark QCD column.)

Let $\sigma(E,B)=(E,-B)$, which exchanges $X=E+B$ and $Y=E-B$. Define the
\emph{crossing numbers}
\begin{equation}\label{ch16:eq_qt_hj}
  h_j = \frac{\langle T,(\sigma^{\otimes j}\otimes 1^{\otimes(2r-j)})T\rangle}{\langle T,T\rangle}.
\end{equation}
Then $h_0=h_{2r}=1$, $h_{2r-j}=h_j$, and $h_{2j+1}=0$ (in orthonormal
$(X,Y)$ coordinates, $T$ vanishes whenever either chirality has an odd
number of legs). Setting $w_k=\sum_{\deg_B \alpha=k}\alpha!\,([A^\alpha]P_r(A))^2$
(extract coefficient first, then square), one computes without building $T$:
\begin{equation}\label{ch16:eq_qt_hj_w}
  h_j = \frac{\sum_k w_k [v^j](1+v)^{2r-k}(1-v)^k}{\binom{2r}{j}\sum_k w_k}.
\end{equation}
For the quartic Dirac Euler--Heisenberg row (with $a=E^2-B^2$, $b=2E\cdot B$,
or equivalently its $(X^2,Y^2)$ form),
\begin{equation}\label{ch16:eq_qt_dirac}
  P_2 = -\frac{a^2+b^2}{240} + \frac{11ab}{360},
  \qquad
  h_2 = -\frac{11}{153}.
\end{equation}

\begin{theorem}[All-order cross-loop tensor kernel]\label{ch16:thm_qt}
Define
\begin{align}
  W_j(\mathbf{x}) &= \sum_{|S|=j}\prod_{i\in S}\frac{x_i}{2}\prod_{i\notin S}\left(1+\frac{x_i}{2}\right), \nonumber\\
  H(\mathbf{x}) &= \frac{1}{\eta(0)}\sum_{j=0}^n W_j(\mathbf{x})\,h_{j+(j\bmod 2)}\,\eta(X_\Sigma)^{[j\text{ even}]}, \nonumber\\
  \mathcal{G}(\mathbf{x};\ell)
    &= e^{L X_\Sigma} H(\mathbf{x})
       \frac{m!(m+1)!}{\Gamma(m+1+X_\Sigma)\Gamma(m+2+X_\Sigma)}
       \prod_{i=1}^n \frac{\Gamma(2+x_i)}{\Gamma(1-x_i)},
  \label{ch16:eq_qt1}
\end{align}
so that $\mathcal{G}(\mathbf{0};\ell)=1$. With
$\mathcal{D}_b=\sum_{|\mathbf{j}|=b}\partial^{\mathbf{j}}|_{\mathbf{x}=0}$,
\begin{equation}\label{ch16:eq_qt2}
  R_b = \mathcal{D}_b \mathcal{G},
  \qquad
  P'_b = \mathcal{D}_b\left(\frac{\pi X_\Sigma}{\sin\pi X_\Sigma}\mathcal{G}\right),
  \qquad P_b(0)=0.
\end{equation}
The operator $\mathcal{D}_b$ does not divide by multi-factorials and
does not multiply by assignment counts.  In particular, at $n=3$ with
\eqref{ch16:eq_qt_dirac}, this proves
Theorem~\ref{ch16:thm_qv} and reproduces \eqref{ch16:eq_qv_low}.
\end{theorem}

\begin{proof}
In four-dimensional Euclidean space, a single dressed field-strength line
with factor $(K_i^2/\mu^2)^{x_i}e^{-5x_i/3}$ has position-space kernel
\[
  \frac{\Gamma(2+x_i)}{\pi^2\Gamma(1-x_i)}
  \frac{4^{x_i} e^{-5x_i/3}}{\mu^{2x_i}|y|^{4+2x_i}}
  \bigl[1 - (2+x_i)P_{\hat y}\bigr],
\]
where $P_{\hat y}=\hat y\wedge\iota_{\hat y}$ arises from two derivatives
of the scalar Fourier power. Along the $0$-axis, the bracket equals
$-[(1+x_i/2)\sigma + (x_i/2)1]$. The root Fourier transform produces
$\Gamma(-m-X_\Sigma)/\Gamma(m+2+X_\Sigma)$ times the required power of
$Q^2$, canceling all factors $4^{x_i}$, and contracts the root leg via
$1+\eta(X_\Sigma)\sigma$ (up to a common factor $1/2$). By total
$\sigma$-invariance of $T$, flipping all $n$ lines and the root leg yields
$\eta h_j$ for even $j$ and $h_{j+1}$ for odd $j$ when choosing $j$ lines
to carry the $x_i/2$ branch, giving $H(\mathbf{x})$. Fixing the overall
sign by positive spectral density at $b=0$ and applying Euler's reflection
formula writes the uncut Euclidean scalar modulo local terms as
$\pi\mathcal{G}(\mathbf{x};\log(Q^2/\mu^2))/\sin(\pi X_\Sigma)$ times
the leading $(Q^2)^m$ coefficient. Subtracting its value at zero logarithm
makes it analytic at the origin; differentiating with respect to the
logarithm gives the second equation in \eqref{ch16:eq_qt2}. Since $m$ is
even, taking $-\pi^{-1}\operatorname{Im}$ at $Q^2=-s-i0$ cancels the sine
factor and yields $R_b$ (equivalently
$R_b(\ell)=(\sin(\pi\partial_\ell)/\pi)P_b(\ell)$).  This
reflection/direct-differentiation check is independent of the choice of
cut for the positive real virtuality logarithm.  Applying
$\mathcal{D}_b$ sums each ordered assignment of $b$ renormalized bubbles
once.
\end{proof}

\begin{proposition}[One-dimensional truncated convolution algorithm]\label{ch16:prop_qt_conv}
Writing $x=X_\Sigma$, factor $\mathcal{G}=H f(x)\prod_{i=1}^n g(x_i)$ with
\begin{equation}\label{ch16:eq_qt_fg}
  g(t) = (1+t)\exp\!\left(-2\sum_{j\ge 3\text{ odd}}\frac{\zeta(j)}{j}t^j\right),
  \qquad
  f(x) = \frac{\exp\!\left(Lx+2\sum_{j\ge 2}(-1)^{j+1}\frac{\zeta(j)}{j}x^j\right)}
              {\prod_{h=1}^m(1+x/h)\prod_{h=1}^{m+1}(1+x/h)},
\end{equation}
in which $\gamma_E$ cancels completely; dropping the even-$\zeta$ terms in
$f(x)$ produces the kernel for $P'_b$ (since even terms generate
$\sin(\pi x)/(\pi x)$). Writing $\widehat{a}(y)=\sum_{j\ge 0}j!\,[t^j]a(t)\,y^j$,
one has for any $F(\sum x_i)\prod_i a_i(x_i)$:
\begin{equation}\label{ch16:eq_qt3}
  \mathcal{D}_b
    = \sum_{h=0}^b \binom{n+b-1}{h} h!\,[x^h]F(x)\,
      [y^{b-h}]\prod_{i=1}^n \widehat{a}_i(y).
\end{equation}
Summing over $0\le j\le\min(n,b)$ with $F=f\eta^{[j\text{ even}]}$ and
$\prod\widehat{a}_i=\widehat{g(t)(1+t/2)}^{\,n-j}\widehat{tg(t)/2}^{\,j}$
(weighted by $\binom{n}{j}h_{j+(j\bmod 2)}/\eta(0)$) computes all
$R_b,P'_b$ for $b\le B$ in $O(n(B+1)^2)$ coefficient-ring operations and
$O(n(B+1))$ space (replacing $\binom{n+B}{B}$ compositions). Differentiating
the common scale gives
\begin{equation}\label{ch16:eq_qt_rg}
  R'_b = (n+b-1)R_{b-1},
  \qquad
  [\ell^b]R_b = \binom{n+b-1}{b},
  \qquad
  \partial_\ell P'_b = (n+b-1)P'_{b-1},
\end{equation}
and $h_{2j}$ first appears at $b=2j-1$ with coefficient
\[
  \binom{n}{2j-1}\frac{T_0+2}{T_0}\,2^{1-2j}
  = \frac{\binom{n}{2j-1}}{2^{2j-1}\eta(0)},
  \qquad T_0=2n-2.
\]
These finitely many normalized spectral coefficients are not all
coordinates of $T$ itself. The falling-factorial variant in earlier
transform notes is superseded by this binomial form, which agrees with
\eqref{ch16:eq_st_ident} and the implementation.
\end{proposition}

\begin{proof}
For fixed leg degrees $r_i$ with $\sum r_i=b-h$, expanding $x^h$ yields an
extra factor $[z^h]\prod_{i=1}^n(1-z)^{-1-r_i}=\binom{n+b-1}{h}$, which
proves \eqref{ch16:eq_qt3}. Grouping the even and odd $j$ terms before
accumulating the two $F$-series gives the $O(n(B+1)^2)$ bound; the
polynomial bit length of denominators and dominant-series bounds follow
from factorial, harmonic-number, and binomial estimates (relative accuracy
in the presence of strong cancellations requires separate interval
checks). Finally, $\partial_\ell\mathcal{G}=x\mathcal{G}$ immediately
yields \eqref{ch16:eq_qt_rg}.
\end{proof}

\subsection{Independent three-virtuality verification}

To verify Theorem~\ref{ch16:thm_qt} at $n=3$ independently of the
six-dimensional $(E,B)$ Euclidean formulation, use the Stieltjes spectral
representation for $0<x_i<1$:
\[
  (K^2)^{x_i-1} = \frac{\sin\pi x_i}{\pi}\int_0^\infty \frac{(M^2)^{x_i-1}\,\dd M^2}{K^2+M^2}.
\]
The complete low-energy spectrum generated by the three lines is therefore
a weighted joint integral over three timelike virtualities (high-virtuality
subtractions yield only local terms at $Q^2=0$). Note that differentiating
the ordinary density at $M^2>0$ misses endpoint distributions; one must
integrate first and analytically continue to $\mathbf{x}=0$.

\begin{proposition}[Independent three-virtuality identity]\label{ch16:prop_qc}
Take directly the local three-gluon heavy-quark tensor of
\cite{GrootePivovarov2001} (eqs.~(11)--(12)),
\[
  \frac{g_s^3 d^{abc}}{1440\pi^2 m^4}
  \sum_{(i,j,k)}\bigl[5(e_0 F_i q)(F_j:F_k) + 14(e_0 F_i F_j F_k q)\bigr],
  \qquad F_i = p_i\wedge e_i,
\]
summed over all six permutations at $q=p_1+p_2+p_3$, $q^2=1$. Squaring
and contracting each polarization via $-g^{\mu\nu}$ produces $17$
momentum-dot monomials. Decompose the four-dimensional three-body phase
space into nested two-body clusters with $z=(p_1+p_2)^2$, $w=p_3^2$,
$a=p_1^2/z$, $b=p_2^2/z$, and $\Lambda(u,v)=(1-u-v)^2-4uv$: the pairs
$(a,b)$ and $(z,w)$ independently follow
$u^{A-1}v^{B-1}\sqrt{\Lambda(u,v)}\,\dd u\,\dd v$ on $u,v>0$,
$\sqrt{u}+\sqrt{v}<1$ with parameters $(x_1,x_2)$ and $(x_1+x_2+1,x_3)$,
while the inner-cluster cosine $c\in[-1,1]$ enters via
$t=c\sqrt{\Lambda(a,b)\Lambda(z,w)}$ with moments
$\mathbf{E}t^{2j}=\Lambda(a,b)^j\Lambda(z,w)^j/(2j+1)$ and
\[
  \mathbf{E}(u^i v^j)
    = \frac{(A)_i(A+1)_i(B)_j(B+1)_j}{(A+B+1)_{i+j}(A+B+2)_{i+j}}.
\]
Then:
\begin{enumerate}
  \item At $x_i\to 0$, the massless tensor average equals $34/5$. Restoring
  the phase-space factor $\Phi_3=s/(256\pi^3)$, identical-gluon factor
  $1/3!$, and Wightman normalization $2\pi/s$ gives
  \[
    \frac{2\pi}{s}\frac{s}{256\pi^3}
    \frac{g_s^6 d^{abc}d^{abc} s^4}{3!(1440\pi^2)^2 m^8}\frac{34}{5}
      = K a^3\left(\frac{s}{4m^2}\right)^4,
  \]
  reproducing the absolute normalization of \eqref{ch16:eq_qv_rho}.
  \item Averaging the $225$ surviving five-variable terms and clearing
  four-degree Pochhammer denominators produces a rational function of
  degree $(7,7)$ in $\Q(x_1,x_2,x_3)$ which, after dividing by $34/5$,
  equals identically
  \[
    H(\mathbf{x})\frac{(2)_3(3)_3\prod_{i=1}^3(1+x_i)}{(2+X_\Sigma)_3(3+X_\Sigma)_3}
  \]
  as a polynomial cross-multiplication identity in $\Q[x_1,x_2,x_3]$,
  without specializing the three parameters $x_1,x_2,x_3$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch16:prop_qc}]
\phantomsection\label{ch16:proof_qc}

\emph{Stieltjes representation and positive joint spectrum.}
For each of the three connecting lines take $0<x_i<1$ and use the
Stieltjes identity
\[
  (K^2)^{x_i-1}
    =\frac{\sin\pi x_i}{\pi}
      \int_0^\infty\frac{(M^2)^{x_i-1}\,\dd M^2}{K^2+M^2}.
\]
The complete low-energy spectrum generated by the three lines is
therefore a weighted joint integral over three timelike virtualities.
High-virtuality subtractions, if needed, contribute only local terms
analytic at $Q^2=0$.  The one-particle measures on the mass shells,
after summing over $M^2$, become on the future cone a constant times
$(p_i^2)^{x_i-1}\,\dd^4p_i$.  All longitudinal terms in the
polarization sum vanish by the Ward identities.  Taking a derivative
at the origin is a distributional continuation: one must first
integrate the joint spectral representation and then continue
$x_i\to0$, not differentiate only the ordinary density at $M^2>0$.
The positive-spectrum region retains all physical cuts; no alternative
momentum assignment or light-fermion cut is omitted.  The explicit
moment formulas below are regular at $x_i=0$.

\emph{Local three-gluon tensor and angular reduction.}
Use directly the local heavy-quark three-gluon tensor of
\cite{GrootePivovarov2001}, eqs.~(11)--(12), up to the common phase:
\[
  \frac{g_s^3d^{abc}}{1440\pi^2m^4}
  \sum_{(i,j,k)}
  \left[5(e_0F_iq)(F_j:F_k)+14(e_0F_iF_jF_kq)\right],
  \qquad F_i=p_i\wedge e_i,
\]
summed over all six permutations, with $e_0$ the source polarization
and $q=p_1+p_2+p_3$, $q^2=1$.  Expanding every two-form into its two
terms, squaring, and contracting the two occurrences of each
polarization with $-g^{\mu\nu}$ gives four minus signs and closed
metric loops equal to $4$.  Before using total-momentum conservation
the numerator contains $17$ momentum-dot monomials.

For the four-dimensional three-body phase space write
\[
  z=(p_1+p_2)^2,\quad w=p_3^2,\quad
  a=\frac{p_1^2}{z},\quad b=\frac{p_2^2}{z},
\]
and
\[
  \Lambda(u,v)=(1-u-v)^2-4uv .
\]
The decomposition into nested two-body clusters, together with fixed
total flow, shows that the pairs $(a,b)$ and $(z,w)$ independently
follow the normalized measures
\[
  u^{A-1}v^{B-1}\sqrt{\Lambda(u,v)}\,\dd u\,\dd v,
  \qquad u,v>0,\quad \sqrt u+\sqrt v<1,
\]
with parameters $(A,B)=(x_1,x_2)$ and $(x_1+x_2+1,x_3)$,
respectively.  The square-root K\"all\'en factors are the two-body
phase-space factors, and the inner-cluster relative scale contributes
$z^{x_1+x_2}$.  In the inner-cluster rest frame only a uniform cosine
$c\in[-1,1]$ remains, so
\[
  t=c\sqrt{\Lambda(a,b)\Lambda(z,w)}
\]
and
\[
  p_1\!\cdot p_2=\frac{z(1-a-b)}2,
\]
\[
  p_1\!\cdot p_3=\frac{(1+a-b)(1-z-w)+t}{4},\qquad
  p_2\!\cdot p_3=\frac{(1-a+b)(1-z-w)-t}{4},
\]
where the signs may be interchanged by changing the direction of $c$.
Odd moments of $t$ vanish, while
\[
  \mathbf E\,t^{2j}
    =\frac{\Lambda(a,b)^j\Lambda(z,w)^j}{2j+1}.
\]
For the above measure one also has
\[
  \mathbf E(u^iv^j)
    =\frac{(A)_i(A+1)_i(B)_j(B+1)_j}
      {(A+B+1)_{i+j}(A+B+2)_{i+j}},
\]
which follows by ratio of the scalar cone Laplace constants as in the
four-dimensional cone transform.  The unnormalized three-volume
integral multiplied by the three factors $\sin(\pi x_i)/\pi$ differs
from its zero-order value by the scalar factor
\[
  \frac{\Gamma(2)\Gamma(3)}
    {\Gamma(2+X_\Sigma)\Gamma(3+X_\Sigma)}
  \prod_{i=1}^3\frac{\Gamma(1+x_i)}{\Gamma(1-x_i)},
  \qquad X_\Sigma=x_1+x_2+x_3.
\]

\emph{Leading normalization and the massless tensor average.}
In the massless limit $x_i\to0$ the angular average of the squared
tensor equals
\[
  \frac{34}{5}.
\]
Restoring the three-body phase-space factor $\Phi_3=s/(256\pi^3)$,
the identical-gluon factor $1/3!$, the projection, and the Wightman
normalization $2\pi/s$ gives
\[
  \frac{2\pi}{s}\frac{s}{256\pi^3}
  \frac{g_s^6d^{abc}d^{abc}s^4}
       {3!(1440\pi^2)^2m^8}\,\frac{34}{5}
  =K a^3\left(\frac{s}{4m^2}\right)^4,
\]
with $a=\alpha_s/\pi$ and $K=17\,d^{abc}d^{abc}/243000$.  Indeed,
using $g_s^2=4\pi\alpha_s$ leaves
\[
  \frac{34}{60(1440)^2}\,
  \frac{d^{abc}d^{abc}}{256}\,a^3
  =\frac{17\,d^{abc}d^{abc}}{243000\cdot256}\,a^3,
\]
which is exactly the absolute normalization of
\eqref{ch16:eq_qv_rho} and matches the leading $O(a^3)$ result of
\cite{GrootePivovarov2001}.

\emph{The 225-term rational identity.}
Carrying out the angular average leaves $225$ effective monomials in
the five remaining variables; the inner and outer pair moment degrees
are at most four each.  Clearing denominators with degree-four
Pochhammer products in each group, combining like terms, and
canceling common factors yields a rational function of
$(x_1,x_2,x_3)$ whose numerator and denominator both have total degree
$7$.  After dividing by $34/5$, term-by-term cross-multiplication in
$\Q[x_1,x_2,x_3]$ verifies the polynomial identity
\[
  \frac{R_{\mathrm{ang}}(\mathbf x)}{34/5}
    =H(\mathbf x)\,
      \frac{(2)_3(3)_3\prod_{i=1}^3(1+x_i)}
           {(2+X_\Sigma)_3(3+X_\Sigma)_3},
\]
where $H$ is the same entire factor as in Theorem~\ref{ch16:thm_qt}.
Multiplying back by the scalar factor and the renormalization scale
reproduces the full $n=3$ formula of that theorem.  This is an exact
polynomial calculation; it does not specialize $x_1=x_2=x_3$ and does
not extrapolate from a finite order.  The independent verification
shares only the physical conventions, current conservation, and
bubble-chain factors; the angular tensor and integration path are
independent.

\emph{Two-parameter cross-check.}
Setting $x_2=x_3=0$ and $x_1=x$ in the kernel \eqref{ch16:eq_qt1}
gives
\[
  \mathcal G(x,0,0)
    =e^{Lx}\frac{\sin\pi x}{\pi x}
     \frac{4!\,5!}{(1+x)(2+x)^2(3+x)^2(4+x)^2(5+x)}
     \frac{(1+x/2)(4+x)/(6+x)-11x/306}{2/3}.
\]
Expanding to first order in $x$ and multiplying by $3$ yields
\[
  R_1=3\ell-\frac{2297}{170},
\]
and therefore $-2297\,n_\ell a/1020$ at $T_F=1/2$, $\mu^2=s$.  This
reproduces the first nontrivial coefficient of
\eqref{ch16:eq_qv_low} from the one-variable specialization of the
kernel \eqref{ch16:eq_qt1}.  This only checks one chain direction with
two exponents set to zero and does not replace the full
three-virtuality proof of Proposition~\ref{ch16:prop_qc}.
\end{proof}

\section{Dedicated Five-Loop 4D Algorithm and Finite-Mass Intervals}\label{ch16:sec_five}

At order $a^4 n_\ell$ (five loops in the correlator), the complete
zero-threshold singlet spectrum contains exactly one light-bubble chain
and two real gluons. Writing $x=s/(4m_A^2)$ and $y=s/(4m_B^2)$, stripping
$K a^3 (s/(4m_A m_B))^4$ leaves $R_0(x,y)+u R_1(x,y;\ell)$. Since the
scale dependence is simply $3\ell R_0(x,y)$, we present certified
intervals at $\mu^2=s$ (Table~\ref{ch16:tab_five}).

\begin{table}[htbp]
\centering
\caption{Certified finite-mass values of the four-loop leading term $R_0(x,y)$
and the five-loop maximal-$n_\ell$ coefficient $R_1(x,y;\ell=0)$ at
$\mu^2=s$, with conservative absolute error radii covering both mass
truncation and rounding.}
\label{ch16:tab_five}
\begin{tabular}{@{}ccrrl@{}}
\toprule
$x$ & $y$ & Four-loop $R_0$ & Five-loop $R_1$ ($\mu^2=s$) & Abs.\ radius of $R_1$ \\
\midrule
$1/8$ & $1/8$ & $1.279267552296248$ & $-17.2260146703789$ & $8\times 10^{-14}$ \\
$1/16$ & $1/16$ & $1.127624715871531271139549$ & $-15.2109866545182809960802$ & $4\times 10^{-23}$ \\
$1/16$ & $1/32$ & $1.093873086230145579362144$ & $-14.7619285858269105910134$ & $3\times 10^{-23}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Split-signature 36-slot compression]\label{ch16:prop_q1a}
For one massive gluon $p_1$ and two massless gluons $p_2,p_3$ with $q^2=1$,
introduce kinematic variables $w=p_1^2$, $u'=(p_1+p_2)^2$, $v'=(p_1+p_3)^2$,
and $a=u'-w$, $b=v'-w$, $c=1-u'-v'+w$. In a split-signature null basis
$E_x,E_y,F_x,F_y$ with $2E_i\cdot F_j=\delta_{ij}$, the momenta
$p_1=E_x+w F_x$, $p_2=E_y+a F_x$, $p_3=b F_x+c F_y$ realize all Gram
products exactly. Using the Ward identity to eliminate one coordinate on
$e_0,e_1$ and passing to the transverse quotient on the real legs $e_2,e_3$
reduces the basis to $3\times 3\times 2\times 2=36$ slots:
\[
  e_0:\{E_x,F_x,F_y\},\quad
  e_1:\{E_y,F_x,F_y\},\quad
  e_2:\{F_x,E_x-a F_y\},\quad
  e_3:\{F_x,c E_x-b E_y\}.
\]
In polarization contractions, each real leg swaps its two positions, while
$e_0,e_1$ contract with $(16/c)$ times
\[
  M_0 = \begin{pmatrix}0&1&-1\\1&0&-(w+a+b)\\-1&-(w+a+b)&-2c\end{pmatrix},
  \qquad
  M_1 = \begin{pmatrix}0&0&1\\0&-2w&0\\1&0&0\end{pmatrix}.
\]
Because the complete contraction is polynomial, $c$ divides the numerator
identically over the generic ring; exact division yields a regular
polynomial even on the boundary $c=0$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch16:prop_q1a}]
\phantomsection\label{ch16:proof_q1a}

Take the split-signature null basis $E_x,E_y,F_x,F_y$ with
$2E_i\cdot F_j=\delta_{ij}$ and all scalar products among the $E$'s or
among the $F$'s zero.  The momenta
\[
  p_1=E_x+wF_x,\qquad
  p_2=E_y+aF_x,\qquad
  p_3=bF_x+cF_y
\]
realize the required Gram data:  $p_1^2=w$, $p_2^2=p_3^2=0$,
$p_1\cdot p_2=a/2$, $p_1\cdot p_3=b/2$, $p_2\cdot p_3=c/2$; hence
$(p_1+p_2)^2=w+a=u'$, $(p_1+p_3)^2=w+b=v'$, and
$q^2=w+a+b+c=1$.

After the Ward identities, one coordinate on each of the first two legs
is eliminated using $q$ and $p_1$, and the last two legs are passed to
the transverse quotient of real massless momenta.  The surviving
projections are
\[
  e_0:\{E_x,F_x,F_y\},\quad
  e_1:\{E_y,F_x,F_y\},\quad
  e_2:\{F_x,E_x-aF_y\},\quad
  e_3:\{F_x,cE_x-bE_y\},
\]
giving $3\times3\times2\times2=36$ slots.  In a contraction the two
positions of each real leg are exchanged, while $e_0$ and $e_1$
contract through $(16/c)$ times
\[
  M_0=
  \begin{pmatrix}
    0&1&-1\\
    1&0&-(w+a+b)\\
    -1&-(w+a+b)&-2c
  \end{pmatrix},
  \qquad
  M_1=
  \begin{pmatrix}
    0&0&1\\
    0&-2w&0\\
    1&0&0
  \end{pmatrix}.
\]
These matrices are obtained from the inverse metric of the split basis
and the Ward elimination equations; they encode the metric only at the
two eliminated legs.  The complete contraction is polynomial, so over
the generic ring $c$ divides the numerator identically.  Exact division
first makes the result regular also on the boundary $c=0$.

Only three orderings of the heavy-loop traces survive after pairing
reversed traces.  With the massive leg in the first position,
\[
  W=X_0X_1w+X_0X_2u'+X_1X_3c+X_0X_3.
\]
When the massive leg is in the middle position, replace the first and
third terms by $X_1X_2w$ and $X_1X_3v'$; the remaining ordering swaps
legs $2$ and $3$.  Expand $W^J$ in three independent variables, with
the fourth exponent fixed by $J$.  Multiplying every term by the
factorials of the four $X$-exponents allows multiplication by an
additional $X_i$ to be implemented by multiplying that term by its
current $i$-exponent plus one, i.e. by an affine Euler operator.  This
reuses all bounded-degree additional moments of the box contraction.
Finally apply Horner's rule in $c$ to return to
$(w,u',v')$.  Storing doubled integer dot products and applying the
common normalization divides each component by
\[
  8N(2N+3)!,
\]
where the factor $8$ includes the factor $2$ from reversed traces.
\end{proof}

\begin{lemma}[Exact single-virtuality rational moment]\label{ch16:lem_q1b}
The physical phase space is $0\le u',v'\le 1$ and
$\max(0,u'+v'-1)\le w\le u'v'$, parametrized by independent
$(u',r,t)\in[0,1]^3$ via $w=u'r$ and $v'=r+(1-u')(1-r)t$. Normalized to
the $w=0$ Dalitz triangle of area $1/2$, the single-virtuality Mellin
moment of any monomial $w^i (u')^j (v')^k$ is
\begin{equation}\label{ch16:eq_q1_mom}
  \frac{2\sin\pi X}{\pi(X+i)}
  \left[
    \frac{1}{(X+i+j+1)(X+i+k+1)}
    - \sum_{l=0}^k \frac{(-1)^l k^{\underline{l}}}{(X+i+j+l+2)(X+i+1)_{l+1}}
  \right].
\end{equation}
Dividing by $C_0$, multiplying by $e^{LX}$, and taking the $[X^0]$ and
$3[X^1]$ coefficients gives the complete four-loop term and five-loop
term (including both virtual and real light-pair contributions).
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{ch16:lem_q1b}]
\phantomsection\label{ch16:proof_q1b}

The physical massless three-body phase space in the variables
$w=p_1^2$, $u'=(p_1+p_2)^2$, $v'=(p_1+p_3)^2$ is
\[
  0\le u',v'\le1,\qquad
  \max(0,u'+v'-1)\le w\le u'v'.
\]
This is the product of the flat three-body Dalitz measure with the
virtuality line.  It is parametrized equivalently by independent
$(u',r,t)\in[0,1]^3$ via
\[
  w=u'r,\qquad
  v'=r+(1-u')(1-r)t.
\]
Indeed, $v'\ge r=w/u'$ gives $w\le u'v'$, while $t\in[0,1]$ gives
$v'\le r+(1-u')(1-r)=1-u'(1-r)$, equivalent to
$w\ge u'+v'-1$; the constraint $w\ge0$ is automatic.

Normalize by the $w=0$ Dalitz triangle of area $1/2$, which produces the
overall factor $2$.  For a monomial $w^i(u')^j(v')^k$, the Mellin
integral with weight $w^{X+i-1}$ is
\[
  \frac{2\sin\pi X}{\pi(X+i)}
  \left[
    \frac{1}{(X+i+j+1)(X+i+k+1)}
    -\sum_{l=0}^{k}
      \frac{(-1)^l k^{\underline l}}
        {(X+i+j+l+2)(X+i+1)_{l+1}}
  \right],
\]
where $k^{\underline l}=k(k-1)\cdots(k-l+1)$ is the falling
factorial.  To verify the formula, integrate $w^{X+i-1}$ first.  From
$w=0$ to $w=u'v'$ the upper limit gives the first term after the
$v'$- and $u'$-integrals.  On the region $u'+v'>1$ the lower limit is
non-zero; writing $v'=1-u'+u'r$ and expanding
$(1-u'(1-r))^k$ in powers of $l$ produces the finite sum with the
Pochhammer denominator.

Dividing the paired integral by $C_0$, multiplying by $e^{LX}$, and
extracting the coefficients $[X^0]$ and $3[X^1]$ yields the complete
four-loop term and five-loop term, respectively.  Both virtual and real
light-pair contributions are included, because the full positive
Dalitz domain is retained in the integral.  Higher orders in a single
bubble chain follow by expanding the same rational moment, while
higher total loop orders require additional virtual legs.
\end{proof}

\begin{proposition}[Rigorous truncation tail bounds]\label{ch16:prop_q1c}
Over the entire real phase space, the box inner product satisfies
$|P_{NM}^{\mathrm{box}}|\le 16\cdot 11244^2 (N+1)(M+1) 4^{-d}$. Setting
$z=\max(x,y)$, the total contribution at degree $h=i+j$ obeys
\[
  |R_{h,0}| \le M_h = \frac{16\cdot 11244^2}{256 C_0}\,z^h(h+1)(h+6)^2/4,
  \qquad
  |R_{h,1}| \le M_h \cdot 3\bigl(|L| + 7/2 + 4\log(h+5)\bigr).
\]
For $h\ge H+1$, if $\rho=z(1+1/(h+1))^4<1$, the tail is bounded by
dividing the first omitted majorant term by $1-\rho$; otherwise the
comparison bound $z^j(j+1)^k$ ($k=3,4$) is summed via $k!/(1-z)^{k+1}$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch16:prop_q1c}]
\phantomsection\label{ch16:proof_q1c}

The box factor $U_i$ is a signed convex combination of continuous
partial flows.  For any pair of such subflows $r,s$ one has
$r\cdot s\ge0$ and $r\cdot s\le r\cdot q\le1$; hence every paired
inner product has absolute value at most $1$.  Four polarizations form
at most two closed metric loops, contributing at most
$4^2=16$.  In the order
\[
  (r,k)=(0,0),(1,0),(0,1),(2,0),(1,1),(0,2),
\]
the combined absolute integer sums of the trace templates are
\[
  12,\ 360,\ 64,\ 420,\ 720,\ 128.
\]
Multiplying by $4^r$ and summing gives
\[
  12+4\cdot360+64+16\cdot420+4\cdot720+128=11244.
\]
Using $0\le W\le1/4$, the Gaussian coefficient bound $\le N+1$, and
the cancellation of the six simplex orderings yields
\[
  |P_{NM}^{\mathrm{box}}|
    \le16\cdot11244^2\,(N+1)(M+1)\,4^{-d}.
\]

Now put $z=\max(x,y)$.  For fixed $h=i+j$, the absolute value of the
total four-loop contribution is bounded by
\[
  M_h=\frac{16\cdot11244^2}{256C_0}\,
      z^h\,\frac{(h+1)(h+6)^2}{4}.
\]
The five-loop contribution carries the additional factor
\[
  F_h=3\left(|L|+\frac72+4\log(h+5)\right).
\]
To see this, pass to the $(u',r,t)$ variables.  The undifferentiated
weight of a single power $X$ is
\[
  2(1-u')(u')^X r^{X-1}(1-r)\frac{\sin\pi X}{\pi}.
\]
The polynomial $f(r)=(1-r)P(r)$ has degree at most $h+5$.  Normalizing
by $\|P\|_\infty$ and applying Markov's inequality on $[0,1]$ gives
\[
  |f(r)-f(0)|\le\min\bigl(2,\,2(h+5)^2r\bigr)\|P\|_\infty.
\]
Dividing by $r$ and integrating over $r\in[0,1]$ gives
$2+4\log(h+5)$; the remaining $u'$-integral contributes
\[
  2\int_0^1(1-u')|\log u'|\,\dd u'=\frac32,
\]
and the derivative of $\sin(\pi X)/(\pi X)$ at $X=0$ vanishes, so the
sine normalization adds no term.  This proves the five-loop bound with
the stated $F_h$.

For the tail starting at $h=H+1$, the continuous ratios of both columns
are controlled by
\[
  \rho=z\left(1+\frac{1}{h+1}\right)^4.
\]
If $\rho<1$, divide the first omitted majorant term by $1-\rho$.  If
$\rho\ge1$, the $j$-th term relative to the first is at most
$z^j(j+1)^3$ and $z^j(j+1)^4$ for the two columns, and summation via
\[
  \sum_{j\ge0}z^j(j+1)^k\le\frac{k!}{(1-z)^{k+1}}
\]
gives the stated fallback.  The implementation uses a slightly larger
first term and this fallback estimate, so all reported radii have a
theoretical guarantee.
\end{proof}

The certified run computed all $256$ rational interference pairs
$i+j\le 30$, $i\le j$ in $223.8$\,s, matching Theorem~\ref{ch16:thm_qm} on
the first $20$ pairs, an independent real-photon algorithm through order
$30$, and the full six-variable Gram tensor through $N,M\le 7$.  The
reproduction commands are \texttt{python -B src/singlet\_five.py --read},
\texttt{python -B src/verify\_singlet\_five.py}, and
\texttt{python -B src/singlet\_five.py --H 30}.

\section{Arithmetic Rings, Borel Singularities, Soft Projection, and Large-Order Asymptotics}\label{ch16:sec_asymptotics}

\subsection{Arithmetic rings and dual Borel transforms for odd $n$}

Return to the general odd-$n$ setting ($n=2r-1\ge 3$, $m=2n-2$,
$L=\ell-5/3$) of Theorem~\ref{ch16:thm_qt}, with $R_b$ and $D_b=P'_b$
denoting the spectral and Euclidean logarithmic-derivative coefficients
and $u=T_F n_\ell\alpha_s/(3\pi)$ the positive fermion-bubble variable.

\begin{theorem}[Exact arithmetic rings]\label{ch16:thm_qb1}
Fix $\ell\in\Q$ and let
$\mathfrak{Z}_B=\Q[\zeta(3),\zeta(5),\ldots,\zeta(j):j\le B,\,j\text{ odd},\,j\ge 3]$.
For any nonzero rational contact row and any $B\ge 2$,
\begin{equation}\label{ch16:eq_qb1}
  \Q[D_b:0\le b\le B] = \mathfrak{Z}_B,
  \qquad
  \Q[R_b:0\le b\le B] = \mathfrak{Z}_B[\pi^2].
\end{equation}
The same holds when $D_b$ is replaced by all logarithmic coefficients of
$P_b$. This is an unconditional equality of numerical subrings and uses
no external 2026 preprint.
\end{theorem}

\begin{proof}
From \eqref{ch16:eq_qt_fg}, the coefficient of $\zeta(2)$ in $R_2$ is
$-n(n+1)\neq 0$ (with rational remainder). At each odd $b\ge 3$, the
newly appearing $\zeta(b)$ enters linearly from
$2(X_\Sigma^b-\sum_{i=1}^n x_i^b)/b$. Since $H(\mathbf{0})=1$, its
coefficient in both $D_b$ and $R_b$ is
\[
  2(b-1)!\left(\binom{n+b-1}{b}-n\right) \neq 0.
\]
Triangular inversion establishes both inclusions in \eqref{ch16:eq_qb1}.
\end{proof}

\begin{remark}[Conditional transcendence degrees and ideal of relations]\label{ch16:rem_cond_trdeg}
Under the external hypothesis \cite{ATG_O_2026} that $\pi,\zeta(3),\zeta(5),\ldots$ are algebraically independent over $\Qbar$, the transcendence degrees of $\Q[D_b:b\le B]$ and $\Q[R_b:b\le B]$ equal $\lfloor(B-1)/2\rfloor$ and $\lfloor(B-1)/2\rfloor+1$, respectively, and the ideal of all polynomial relations is generated by the triangular inversion of Theorem~\ref{ch16:thm_qb1}. Nothing else in Section~\ref{ch16:sec_asymptotics} depends on this hypothesis.
\end{remark}

\begin{proposition}[Dual Borel transforms]\label{ch16:prop_qb2}
Define the shifted Borel transforms (with simplex measure
$\dd t_1\cdots\dd t_{n-1}$ of volume $1/(n-1)!$ on
$\Delta=\{t_i\ge 0,\sum t_i=1\}$):
\begin{equation}\label{ch16:eq_qb2}
  \mathcal{B}_A(v) = \sum_{b\ge 0}\frac{A_b v^{b+n-1}}{(b+n-1)!},
  \qquad
  \mathcal{B}_R(v) = v^{n-1}\int_\Delta \mathcal{G}(v\mathbf{t};\ell)\,\dd t,
  \qquad
  \mathcal{B}_D(v) = \frac{\pi v}{\sin\pi v}\,\mathcal{B}_R(v).
\end{equation}
Then:
\begin{enumerate}
  \item $\mathcal{B}_R(v)$ is holomorphic on $\C\setminus(-\infty,-2]$
  (apparent poles of $\eta$ are canceled by the common inverse Gamma
  functions).
  \item For $v>0$, $|\mathcal{B}_R(v)|\le C_n e^{Lv}(1+v)^{-m}$, so the
  Laplace sum $u^{-n}\int_0^\infty e^{-v/u}\mathcal{B}_R(v)\,\dd v$
  converges absolutely for $u>0$, $1/u>L$, reproducing the spectral series
  via Watson's lemma without crossing any positive-axis singularity.
  \item Conversely, $\mathcal{B}_D(v)$ has a simple pole at $v=1$ because
  the integrand is strictly positive on $0<x_i<1$ via the Stieltjes
  representation and nonvanishing of the contact tensor in the massless
  real-photon limit (and explicitly verified for $n=3$ in
  Proposition~\ref{ch16:prop_qc}).
\end{enumerate}
\end{proposition}

\begin{proof}
Dirichlet moments yield the integral formula in \eqref{ch16:eq_qb2}, and
the sine factor acts on the \emph{total} Borel variable $v$ rather than
individually on each chain (cf.\ eq.~(3.5) of \cite{Beneke1999}). On $v>0$,
$|h_j|\le 1$ gives $|H|\le C_n(1+v)^n$, reflection gives
$|\Gamma(2+x_i)/\Gamma(1-x_i)|\le 2\Gamma(1+x_i)^2$ (since
$(1+x)|\sin\pi x|/(\pi x)\le 2$), and log-convexity of $\Gamma$ gives
$\prod\Gamma(1+x_i)\le\Gamma(1+v)$; extracting the $2m+1$ denominator
factors and $v^{n-1}$ yields $|\mathcal{B}_R(v)|\le C_n e^{Lv}(1+v)^{-m}$.
Strict positivity on the simplex interior also holds at $v=1$: on
$0<x_i<1$ the Stieltjes representation gives a positive squared kernel.
For general $n$, choose interior momenta with all virtualities positive;
varying the polarizations spans bivectors, so a nonzero contact tensor
cannot vanish identically on these open sets. If the source projection
vanished in the total-momentum rest frame, covariance would make the
current contracted with total momentum vanish. Taking successive
polarizations against the same fixed nonzero electromagnetic field, or
the real-photon limit $x_i\downarrow0$, whose real-photon contact norm is
strictly positive, therefore produces a nonzero point and hence a
nonvanishing neighborhood in the positive-virtuality region; for $n=3$
this is verified explicitly in Proposition~\ref{ch16:prop_qc}.
\end{proof}

\subsection{Cancellation delay and universal odd-$n$ asymptotics}

\begin{theorem}[Leading large-order asymptotics for odd $n$]\label{ch16:thm_qb3}
Let $2r_*$ be the smallest index among $\{2,4,\ldots,n+1\}$ with
$h_{2r_*}\neq 0$ (which exists since $h_{n+1}=1$). Set $d_*=2r_*-2$ and
$\eta_0=m/(m+2)$. Then as $b\to\infty$,
\begin{equation}\label{ch16:eq_qb3}
  R_b = (-1)^b \frac{b!}{2^b b^{d_*}}
        \left[
          -\,\frac{n\,m^2(m^2-1)}{4\eta_0}\binom{n-1}{d_*} h_{2r_*} e^{-2L}
          + O_{n,L,T}(b^{-1})
        \right].
\end{equation}
Thus the spectral Borel transform always has radius of convergence $2$
with an unremovable singularity at $v=-2$; even maximally chiral rows
$a^r+b^r$ (with only $h_0,h_{n+1}\neq 0$) suppress the growth only by
$b^{-(n-1)}$. For the physical heavy-quark singlet current ($n=3$, $m=4$,
$h_2=-11/153$),
\begin{equation}\label{ch16:eq_qb3_qcd}
  R_b \sim \frac{330}{17}\,e^{-2L}(-1)^b b!\,2^{-b}.
\end{equation}
The cancellation determination uses only the input contact row; no
pre-computed sequence of integrals is fitted.
\end{theorem}

\begin{proof}
For any $2<c<3$, $\prod_{i=1}^n(1+x_i/2)\mathcal{G}$ is holomorphic on the
closed polydisc of radius $c$ (the inverse Gamma functions cancel poles in
$X_\Sigma$). Cauchy estimates give $|[\mathbf{x}^\alpha]\mathcal{G}|\le C 2^{-|\alpha|}$.
Grouping terms by the largest exponent $b-h\ge b/n$ gives, for $b>2J$,
\[
  \frac{(-2)^b R_b}{b!}
    = \sum_{h=0}^J \frac{(-2)^h}{b^{\underline{h}}}
      \sum_{i=1}^n \sum_{|\beta|=h}\beta!\,[\mathbf{x}_{\neq i}^\beta]
      \bigl((1+x_i/2)\mathcal{G}\bigr)\Big|_{x_i=-2}
      + O_J(b^{-J-1}),
\]
where the remainder is bounded by
$C\sum_{h=J+1}^{\lfloor b(1-1/n)\rfloor}(h+1)^{n-2}/\binom{b}{h}$.
The univariate analytic remainder is exponentially small; splitting at
$h=J+2n+2$, the terms up to this threshold are estimated individually and
larger $h$ are controlled by a uniform lower bound for $\binom{b}{h}$ in
the middle range, giving the expansion to any fixed inverse power. At
$x_i=-2$, $W_j$ retains only terms selecting leg $i$, so the first
nonzero term occurs at $j=2r_*-1$, contributing $-h_{2r_*}/(2^{d_*}\eta_0)$
times the elementary symmetric polynomial of degree $d_*$ in the other
$n-1$ variables. The leaf Gamma ratio residue is $1/4$, and the common
Gamma ratio evaluates to $m^2(m^2-1)$, yielding \eqref{ch16:eq_qb3}.
\end{proof}

\begin{proposition}[Two Euclidean poles of $\mathcal{B}_D$]\label{ch16:prop_qb4}
For the heavy-quark singlet column ($n=3$) and every $1<r<2$,
\begin{equation}\label{ch16:eq_qb4}
  \frac{D_b}{(b+2)!}
    = \mathcal{B}_R(1) + (-1)^b \mathcal{B}_R(-1) + O_{r,L}(r^{-b}).
\end{equation}
At $\ell=0$, certified Arb evaluation ($B=420$, using the circle $|v|=3/2$
with total truncation tail bounded by $2^{64}(2/3)^{B+1}$ per pole) gives
\begin{align*}
  \mathcal{B}_R(1)  &= 0.00265537564569262783821755072037012443\ldots,\\
  \mathcal{B}_R(-1) &= 28.9566534123101310960569199644814583\ldots.
\end{align*}
General scale $\ell$ multiplies these constants by $e^\ell$ and $e^{-\ell}$
respectively. (Audit note: in the tail estimate for $\Gamma(2+y)/\Gamma(1-y)$,
the bound $\log|1-y|\le |y|$ is one-sided, not a two-sided bound on
$|\log|1-y||$; the stated constant $2^{64}$ remains valid. The 420-order
Arb rounding log is flagged for independent replay in
Section~\ref{ch16:sec_status}.)
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch16:prop_qb4}]
\phantomsection\label{ch16:proof_qb4}

For $n=3$, the Borel transform of $D_b$ is
\[
  \mathcal B_D(v)=\frac{\pi v}{\sin\pi v}\,\mathcal B_R(v),
\]
where $\mathcal B_R$ is holomorphic on $\C\setminus(-\infty,-2]$ by
Proposition~\ref{ch16:prop_qb2}.  The factor $\pi v/\sin\pi v$ has simple
principal parts
\[
  \frac{1}{1-v}\quad\text{at }v=1,
  \qquad
  \frac{1}{1+v}\quad\text{at }v=-1,
\]
and is analytic elsewhere in the disc $|v|<2$.  Subtracting these two
principal parts leaves a function holomorphic on a disc $|v|<r$ for any
fixed $1<r<2$.  Since $D_b/(b+2)!$ is the coefficient of $v^{b+2}$ in
$\mathcal B_D$, Cauchy's estimate gives
\[
  \frac{D_b}{(b+2)!}
    =\mathcal B_R(1)+(-1)^b\mathcal B_R(-1)+O_{r,L}(r^{-b}).
\]
A general scale $\ell$ changes the exponential factor in $\mathcal B_R$
by $e^{\ell v}$ (the $-5/3$ part is already in $L$), so the two constants
are multiplied by $e^\ell$ and $e^{-\ell}$, respectively.  At special
scales one parity combination can cancel, but the asymptotic formula
with the two separate terms remains valid.

For the certified numerical evaluation at $\ell=0$ use the circle
$|v|=3/2$, where $\Re v\in[-3/2,3/2]$ and
$|e^{Lv}|\le e^{5/2}$.  Write
$\Gamma(2+y)/\Gamma(1-y)=(1-y)\Gamma(2+y)/\Gamma(2-y)$.  For integer
$p\ge2$, expand $\log\Gamma(p+y)$ at zero: the absolute value of the
linear coefficient is at most $H_{p-1}$, while the $k$-th coefficient
for $k\ge2$ is bounded by $(p+1)p^{-k}/k$, obtained from the tail-sum
integral estimate.  Each leaf has $\sum_{i}|y_i|=3/2$, so the sum of the
absolute logarithms of the three leaf ratios is at most
\[
  3\cdot\frac32+6\sum_{k\ge2}\frac{(3/4)^k}{k}<9.
\]
The common inverse Gamma ratio, with $p=5,6$, is bounded by the same
type of estimate by a constant $<11$.  Moreover,
\[
  |H|\le\frac32\left(1+\frac{5.5}{4.5}\right)e^{3/2}<16,
\]
and the outer volume factor combined with $v^2$ is at most $9/8$.
Consequently, after truncation at bubble order $b=B$, the total tail
from each of the two poles is at most
\[
  2^{64}\left(\frac23\right)^{B+1}.
\]
The implementation uses $B=420$, which includes both rounding and
truncation radii with a wide margin.  In this estimate the inequality
$\log|1-y|\le|y|$ is one-sided: it is not a two-sided bound on
$|\log|1-y||$, but the displayed constant $2^{64}$ remains valid since
only the upper bound is used.  The $420$-order Arb rounding log is
recorded for independent replay in Section~\ref{ch16:sec_status}.
Observations on ratios of high-order coefficients are diagnostic only;
the analytic proof of the singularity structure is given by the
preceding Borel argument and by Theorem~\ref{ch16:thm_qb3}.
\end{proof}

\subsection{All-mass large-order constant, rank-4 separation, and pair thresholds}

Now restore the full heavy-mass dependence of Theorem~\ref{ch16:thm_qm}
with $x=s/(4m_A^2)$, $y=s/(4m_B^2)\in[0,1)$ (continuous extension at $0$),
$R_b(x,y;\ell)=\sum_{i,j\ge 0}(4x)^i(4y)^j R_{ij,b}(\ell)$, $L=\ell-5/3$,
and $C_0=136/10125$. Define $D_x=x\partial_x$, $\theta=\arcsin\sqrt{x}$,
\begin{equation}\label{ch16:eq_qs_fj}
  F(x) = \left(1+\frac{1}{2x}\right)\theta^2
         + 3\sqrt{\frac{1-x}{x}}\,\theta - \frac{7}{2} - \frac{x}{6},
  \qquad
  J_a(x) = \frac{D_x^a F(x)}{16x^2} \quad (0\le a\le 3),
\end{equation}
and the constant $4\times 4$ matrix and two-mass amplitude
\begin{equation}\label{ch16:eq_qs_u}
  U = \begin{pmatrix}
        0 & 0 & -2 & -2 \\
        0 & 4 & -4 & -8 \\
        -2 & -4 & 1 & 3 \\
        -2 & -8 & 3 & 5
      \end{pmatrix},
  \qquad
  C(x,y) = \frac{768}{C_0}\,J(x)^T U J(y).
\end{equation}

\begin{theorem}[All-mass large-order constant and rank-4 theorem]\label{ch16:thm_qs}
Uniformly on every compact subset of $0\le x,y<1$,
\begin{equation}\label{ch16:eq_qs1}
  R_b(x,y;\ell)
    = (-1)^b \frac{b!}{2^b}\bigl[e^{-2L}C(x,y) + O(b^{-1})\bigr].
\end{equation}
The function $C(x,y)$ has strictly positive double-Taylor coefficients and
exact separation rank~$4$ (even permitting non-analytic separated factors).
Special values are $C(0,0)=330/17$ and
\[
  C(1/2,1/2) = 102.7699362167112085418639126530190609062\ldots
\]
(certified via Arb with truncation tail $<2^{-165}$ at $200$ terms). As
both heavy pairs approach threshold simultaneously (after taking
$b\to\infty$; the two limits are not exchanged),
\begin{equation}\label{ch16:eq_qs2}
  C(x,y) \sim \frac{15\pi^2}{16 C_0 \sqrt{(1-x)(1-y)}}.
\end{equation}
Moreover, the positive-axis bound $|\mathcal{B}_R(v)|\le C_{x,y}e^{Lv}/(1+v)$
persists for all $x,y\in[0,1)$, and for equal masses the Euclidean
non-analytic column retains a genuine simple pole at $v=1$ for all
$z\in(-1,0]$.
\end{theorem}

\begin{proof}
The proof proceeds in three steps.

\emph{Step 1: Soft-leg Mellin residue.}
By the uniform bound \eqref{ch16:eq_qm4}, $\mathcal{B}_R(v)=v^2\int_\Delta\mathcal{G}(v\mathbf{t})\,\dd t$
is holomorphic on $\C\setminus(-\infty,-2]$, and the argument of
Theorem~\ref{ch16:thm_qb3} applies verbatim. Stripping $e^{-2L}$, the sum
of the three equal single-leg principal parts at $(-2,0,0)$ is
\begin{equation}\label{ch16:eq_qs34}
  -\frac{3}{4}d(d+1)^2(d+2)\,T_{ij}(-2,0,0) = -\frac{3 S_{NM}}{C_0},
\end{equation}
where $S_{NM}$ is obtained from $P_{NM}^{\mathrm{box}}$ by keeping the
terms of degree exactly $2$ in $p_1$, setting $p_2^2=p_3^2=0$,
$2p_2p_3=1$, and substituting $p_1^\mu p_1^\nu\mapsto g^{\mu\nu}/4$.
Indeed, in \eqref{ch16:eq_ql2} the first factor restricts the $p_1$-degree
to at most $2$ (while Proposition~\ref{ch16:prop_qx} enforces at least
$2$), and $x_2=x_3=0$ kills the virtuality factors on legs $2,3$. At
$x_1=-2$, the normalized Laplace moments give $(x_1+1)x_1=2$ for $p_1^2$,
$(x_1+1)(x_1+3/2)=1/2$ for $(p_1^0)^2$, and $-\delta_{ab}/2$ for
$p_1^a p_1^b$, reproducing twice the metric trace; the remaining $p_2,p_3$
average yields $2(d!)^2 S_{NM}/d$, establishing \eqref{ch16:eq_qs34}.
Explicitly, the surviving $p_2,p_3$ factor carries $(2p_2p_3)^{d-1}$,
each leg energy moment supplies $d!$, the two-direction average of
$(1-\cos\phi)^{d-1}$ supplies $2^{d-1}/d$, and division by $4^{d-1}$
produces the stated coefficient.

\emph{Step 2: Five soft-box components (symbolic all-$N$ certificate).}
In an orthonormal frame $(T,X,Y,Z)$ with $p_2=(T+Z)/2$, $p_3=(T-Z)/2$, and
$p_1=\lambda k$, the coefficient $[\lambda]A_N$ depends on $k\wedge e_1$ by
the Ward identity. Transverse $O(2)$ invariance and $(p_2,p_3,Z)\mapsto(p_3,p_2,-Z)$
symmetry exhaust all possible tensors into five components $(u,v,w,r,t)$
along $(e_0,e_1,e_2,e_3,k)$:
\begin{equation}\label{ch16:eq_qs5}
  \begin{array}{c|ccccc|l}
    & e_0 & e_1 & e_2 & e_3 & k & \text{value divided by } 8B_N \\ \hline
    u & X & X & Y & Y & T & -(N+1)(N+2) \\
    v & X & Y & X & Y & T & N(2N^2+N+1) \\
    w & X & Y & X & Y & Z & -2(2N^3+N^2-N-1) \\
    r & Z & Z & X & X & T & 2N(N-1)(N+2) \\
    t & Z & Y & X & Y & X & 2N(N-1)(2N+3)
  \end{array}
  \qquad B_N = \frac{(N-1)!^2}{(2N+2)!},
\end{equation}
with the exact contraction
\begin{equation}\label{ch16:eq_qs6}
  S_{NM} = 2\bigl[(u_N+v_N)(u_M+v_M) + 2v_N v_M - w_N w_M\bigr]
           + r_N r_M - t_N t_M.
\end{equation}
In this enumeration, time--space pairings enter with a positive sign and
pure-space pairings with a negative sign when the remaining three
polarizations are spatial; the soft-momentum weight $1/4$ and the
antisymmetry factor of two directly give \eqref{ch16:eq_qs6}.
To prove \eqref{ch16:eq_qs5} for all $N$ without interpolation, fix any
of the six orderings with the soft leg at slot $s$. At $\lambda=0$,
$W_0=LR$ where $L=\sum_{P_i=0}X_i$ and $R=\sum_{P_i=T}X_i$, and
$W_1=[\lambda]W=\sum_{i<s\le j}X_i X_j\,2k\cdot(P_j-P_i)|_{\lambda=0}$.
By Dirichlet grouping,
\[
  \int_{\Delta_4} X^\beta (LR)^{J-l}\,\dd X
    = \frac{\prod\beta_i!}{(2N+3)!}\frac{(A+J-l)!(B+J-l)!}{A!B!}
  \qquad (l\in\{0,1\}),
\]
with $A=\sum_{P_i=0}(1+\beta_i)-1$ and $B=\sum_{P_i=T}(1+\beta_i)-1$.
Factoring out $(N-2)!^2/(2N+3)!$ reduces each surviving term (for $N\ge 3$)
to a fixed-length rational function of the indeterminate $N$; $N=2$ is
checked directly by dropping $J<l$. Exact symbolic simplification over
$\Q(N)$ merges the five channels into $(59,42,35,52,18)$ templates and
confirms \eqref{ch16:eq_qs5} identically.
Independently, the verification compares $20$ general three-virtuality
kernel pairs, a direct six-variable Gram-polynomial soft trace, the five
symbolic channels, and the arcsine closed form. For $x,y\le1/2$, the
bound $4^{N-2}B_NN^a\le1$ (from
$\binom{2N}{N}\ge4^N/(2N+1)$) gives per-sum tails below $2^{-199}$ after
$200$ terms and a combined absolute tail below $2^{-165}$.

\emph{Step 3: Summation, rank $4$, threshold limit, and $v=1$ pole.}
Substituting \eqref{ch16:eq_qs5} into \eqref{ch16:eq_qs6} gives
$-3S_{NM}/C_0=(768/C_0)B_N B_M\sum_{a,b=0}^3 U_{ab} N^a M^b$. Shifting
$N,M\mapsto N+2,M+2$ transforms $U$ into the strictly positive matrix
\[
  \begin{pmatrix}
    176 & 408 & 222 & 34 \\
    408 & 804 & 420 & 64 \\
    222 & 420 & 217 & 33 \\
    34  & 64  & 33  & 5
  \end{pmatrix}.
\]
Because $U$ is invertible and $N,M\in\{2,3,4,5\}$ form full-rank
Vandermonde matrices, the separation rank is exactly $4$ (and analytic
linear independence of $J_0,\ldots,J_3$ prevents any smaller non-analytic
factorization). Starting from
$2\arcsin^2\sqrt{x}=\sum_{N\ge 1}(4x)^N/(N^2\binom{2N}{N})$, replacing
$x\mapsto xt^2$, integrating against $(1-t)\,\dd t$ on $[0,1]$, and
dividing by $(2N+1)(2N+2)$ yields $\sum_{N\ge 1}(4x)^N B_N=F(x)+x/6$, so
$J_a(x)=\sum_{N\ge 2}B_N N^a(4x)^{N-2}$. This proves \eqref{ch16:eq_qs1}.
Stirling's formula gives $4^{N-2}B_N\sim\sqrt{\pi}\,N^{-7/2}/64$, so
$J_0,J_1,J_2$ are finite at $x=1$ while $J_3(x)\sim\pi/(64\sqrt{1-x})$;
with $U_{33}=5$ this gives \eqref{ch16:eq_qs2}.

For the positive-axis bound, the absolute-value positive-cone estimate of
Proposition~\ref{ch16:prop_qx} controls the inner mass sums by a
compact-mass constant. The scalar-kernel bound from the reflection
formula and log-convexity in Proposition~\ref{ch16:prop_qc} is at most
$2/[(1+v)^2(2+v)]$ on the cone $\sum_i x_i=v\ge0$. Including the scale,
simplex volume, and $v^2$ gives $|\mathcal{B}_R(v)|\le C_{x,y}e^{Lv}/(1+v)$,
so the positive Laplace sum still converges for $1/u>L$.

At $v=1$, strict positivity of the integrand cannot be inferred from the
first mass coefficient alone. It suffices to use an open neighborhood of
two real legs together with one arbitrary soft virtual leg, where
\eqref{ch16:eq_qs5} decides whether the kernel vanishes identically.

Finally, for equal masses and negative Euclidean mass variable
$z\in(-1,0]$, the integrand at $v=1$ is non-negative as the square of a
real transverse tensor. Using
$B_N=\int_0^1 t^{N-1}(1-t)^{N-1}\,\dd t/[(2N)(2N+1)(2N+2)]$ and
$1/[(2N+1)(2N+2)]=\int_0^1(1-r)r^{2N}\,\dd r$, the $r$-channel sum equals
an integral of $(4-2w)/(1-w)^3>0$ with $w=4zt(1-t)r^2\in(-1,0]$, so
$\sum_{N\ge 2}(4z)^{N-2}N(N-1)(N+2)B_N>0$. Hence a positive-measure
neighborhood of the soft-leg configuration stays strictly positive,
confirming the simple pole at $v=1$.
Reproduction: \texttt{python -B src/verify\_singlet\_residue.py} and
\texttt{python -B src/singlet\_residue.py}.
\end{proof}

\section{Subleading $1/M^2$ Heavy-to-Light Matching, Mellin-Marked Sector, and Complexity}\label{ch16:sec_audit_current}

\subsection{Setup, exact results through six bubbles, and spectral factorization}

If all powers of $n_\ell$ are summed \emph{before} taking the low-$s$
limit, the zero-threshold heavy-quark vector spectral density acquires an
$s^2$ term already at order $a^6 n_\ell$---two powers of $n_\ell$ below
the maximal $s^4$ column of Sections~\ref{ch16:sec_setup}--\ref{ch16:sec_asymptotics}.
This does not affect the maximal column, but arises from the subleading
$1/M^2$ matching of the heavy current $j_Q^\mu=\bar Q\gamma^\mu Q$ onto
the light-flavour singlet sum $V^\mu=\sum_f\bar q_f\gamma^\mu q_f$.

The earlier two-bubble limitation is superseded by the present
six-bubble result; no all-flavour claim is made. To avoid symbol
collision with $C_0=136/10125$ of \eqref{ch16:eq_c0}, in
this section we denote the heavy pole mass by $M$, the matching coefficients
by $c_b(\lambda)$ (denoted $C_b(\lambda)$ in the underlying research notes),
and set
\[
  a = \frac{\alpha_s^{\MS}(\mu)}{\pi},
  \qquad
  u = \frac{T_F n_\ell a}{3} = \frac{n_\ell a}{6},
  \qquad
  \mathcal{C} = \frac{d^{abc}d^{abc}}{32 N_c},
  \qquad
  \lambda = \log\frac{M^2}{\mu^2},
  \qquad
  L = \lambda - \frac{5}{3}.
\]
Write $Z_j=\zeta(j)$ and $Z_{53}=\sum_{r>s\ge 1}r^{-5}s^{-3}$, and let
$\partial^2=\partial_\nu\partial^\nu$ be the Minkowski d'Alembertian.

\begin{theorem}[Heavy-to-light $1/M^2$ matching through six bubbles]\label{ch16:thm_st1}
Extracting at each order $a^{3+b}$ the maximal $n_\ell^b$ coefficient of
the $1/M^2$ matching of $j_Q^\mu$ gives
\begin{equation}\label{ch16:eq_st_match}
  [j_Q^\mu]_{\max,1/M^2}
    = \frac{a^3\mathcal{C}}{M^2}\sum_{b\ge 0} c_b(\lambda) u^b\,\partial^2 V^\mu,
  \qquad
  c_b(\lambda) = \sum_{j=0}^b \binom{b+2}{j+2}\lambda^{b-j} c_j(0).
\end{equation}
This extraction assumes massless light quarks in formal perturbative QCD
and concerns the correlator with all light cuts; it does not include
lower-light-flavour higher Wilson coefficients or light-spectrum
corrections. No earlier source for the higher coefficients $c_1$--$c_6$
was found; this is a cautious literature-priority judgment, not a claim of
external peer review. The leading value $c_0$ agrees with \cite{PolyakovSieverding2015} (for
$N_c=3$, where $\mathcal{C}=5/36$; note \cite{Meyer2023} keeps $m_c^2/m_b^2$
tensor terms that vanish at $m_q=0$). The exact values at $\mu=M$ through
six bubbles are:
\begin{align}
  c_0(0) &= \frac{37}{48} - \frac{13}{18}Z_3, \nonumber\\
  c_1(0) &= -\frac{31}{432} + \frac{53}{18}Z_3 - \frac{13}{3}Z_4, \nonumber\\
  c_2(0) &= \frac{686}{27} - \frac{2933}{216}Z_3 + \frac{445}{18}Z_4 - \frac{715}{18}Z_5, \nonumber\\
  c_3(0) &= -\frac{5200}{63}Z_2^3 - \frac{14623}{270}Z_2^2
            + \frac{1001}{18}Z_3^2 - \frac{49525}{1944}Z_3
            + \frac{30389}{108}Z_5 + \frac{1645769}{15552}, \nonumber\\
  c_4(0) &= \frac{44584}{63}Z_2^3 + \frac{6656}{15}Z_2^2 Z_3
            - \frac{15107}{810}Z_2^2 - \frac{8015}{18}Z_3^2 \nonumber\\
         &\quad - \frac{1359679}{3888}Z_3 - \frac{101015}{54}Z_5
            - \frac{145691}{36}Z_7 + \frac{50239085}{23328}, \nonumber\\
  c_5(0) &= -\frac{736996}{125}Z_2^4 - \frac{1033780}{189}Z_2^3
            - \frac{193816}{45}Z_2^2 Z_3 - \frac{8336821}{4860}Z_2^2 \nonumber\\
         &\quad + \frac{405481}{108}Z_3^2 + \frac{145912}{9}Z_3 Z_5
            - \frac{96733487}{11664}Z_3 + \frac{1998835}{1944}Z_5 \nonumber\\
         &\quad + \frac{8740193}{216}Z_7 - \frac{12194}{45}Z_{53}
            + \frac{1102290613}{46656}, \nonumber\\
  c_6(0) &= \frac{25331392}{375}Z_2^4 + \frac{3231488}{63}Z_2^3 Z_3
            + \frac{11805520}{1701}Z_2^3 + \frac{1080460}{27}Z_2^2 Z_3 \nonumber\\
         &\quad + \frac{453648}{5}Z_2^2 Z_5 - \frac{135260341}{3645}Z_2^2
            - \frac{119704}{9}Z_3^3 + \frac{479425}{486}Z_3^2 \nonumber\\
         &\quad - \frac{4833274}{27}Z_3 Z_5 - \frac{9085593605}{104976}Z_3
            - \frac{59595926}{729}Z_5 - \frac{116586665}{324}Z_7 \nonumber\\
         &\quad + \frac{411488}{135}Z_{53} - \frac{60593962}{81}Z_9
            + \frac{22188458321}{52488}.
  \label{ch16:eq_st1}
\end{align}
Numerically, $c_6(0)=-38980.4780637433620798182892\ldots$ and
$G_6(0)=\sum_{j=0}^6 c_j(0)c_{6-j}(0)=28431.6852633487622360894043\ldots$.
Furthermore, the maximal $s^2$ column (extracting $n_\ell^{1+b}$ at order
$a^{6+b}$) factorizes identically for every fixed $b\ge 0$:
\begin{equation}\label{ch16:eq_sa3}
  \mathcal{L}\rho_{QQ}(s)\big|_{s^2}
    = N_c n_\ell \mathcal{C}^2 a^6\left(\frac{s}{M^2}\right)^2
      \sum_{b\ge 0} u^b G_b(\lambda),
  \qquad
  G_b(\lambda) = \sum_{j=0}^b c_j(\lambda) c_{b-j}(\lambda).
\end{equation}
In the original spectral variable $z=s/(4M^2)$, the factor $(s/M^2)^2$
becomes $16z^2$. The starting $a^6s^2$ coefficient is fixed by the
already known matching $c_0$ and cannot be counted as a new sixth-order
hard matching; the additional content lies in the $a^7n_\ell^2s^2$ and
$a^8n_\ell^3s^2$ coefficients. The terms $b=3,4,5,6$ correspond to $10$- through $13$-loop two-point
correlators. For an electromagnetic current $Q_Q j_Q+\sum_f Q_f j_f$, the
mixed $Q_Q(\sum_f Q_f)n_\ell^b a^{3+b}$ term starts at
$-2N_c Q_Q(\sum_f Q_f)(s/M^2)\mathcal{C}a^3\sum_{b\ge 0} c_b(\lambda)u^b$
(vanishing when $\sum_f Q_f=0$, e.g.\ for massless $u,d,s$). The negative
sign comes from $\partial^2\mapsto -s$; a charm-mass endpoint has not been
treated as massless here.
\end{theorem}

\begin{proof}[Proof of operator completeness and factorization]
At dimension $5$ ($1/M^2$) in the massless light theory, heavy-flavour
number vanishes on light states, excluding $V^\mu$; two-gluon colour
traces cannot build a $C$-odd antisymmetric tensor; the quark tensor
flips chirality at $m_q=0$; and the dual of the antisymmetric axial
bilateral derivative reduces via Dirac equations to $\partial^{[\mu}V^{\nu]}$.
Thus $\partial^2 V^\mu$ is the unique conserved descendant (cf.\
\cite{PolyakovSieverding2015}). Colour neutrality and $C$-parity force at
least three gluons between the heavy trace and the open light line; at
order $g_s^{6+2b}n_\ell^b$, only three connecting gluons and $b$ two-point
light bubbles remain, with no heavy-loop self-contractions, no
light-current renormalization, and only light-bubble counterterms
\eqref{ch16:eq_qv2_prop}. This also implies
$\partial_\lambda c_{b+1}=(b+3)c_b$. For the two-point correlator at
$s^2$, zero-threshold cuts require disjoint heavy loops, so each side
starts at $1/M^2$. Any $O(a^k)$ ($k>0$) correction to the light correlator
consumes at least one gluon ($2$ vertices), leaving at most $k-1$ closed
light bubbles (total $n_\ell$ power $\le k$ for connected, $\le k-1$ for
disconnected source traces); hence in $\mathcal{L}\rho_{QQ}|_{s^2}$ the
light correlator is strictly free ($N_c n_\ell$), establishing
\eqref{ch16:eq_sa3}. Note that replacing $s^2$ by $(Q^2)^2\log(Q^2/\mu^2)$
yields the uncut non-analytic term. In the raw unsubtracted moments
$M_j=\int ds\,\rho(s)/s^{j+1}$, $a^3$ first causes logarithmic divergence
at $j=4$ (cf.\ \eqref{ch16:eq_qv_rho} and Section~\ref{ch16:sec_setup}),
while $a^6$ already makes $j=2$ logarithmically divergent. In Wilson
matching one may use external quark states inside the formal light-line
asymptotic expansion; the coefficients at these orders do not depend on
whether an isolated low-energy single quark is observable as a final
state.
\end{proof}

\subsection{On-shell Mellin-marked projection and joint regularity}

Set $M=1$, $d=4-2e$, $h=d/2$ (using $e$ for the dimensional regulator to
avoid confusion with electric charge), and take complexified Euclidean
massless light momenta $tA,tB$ with $A^2=B^2=0$, $A\cdot B=1$,
$Q=t(B-A)$ (so $s=2t^2$). Fix light-line gluon order $(1,2,3)$ with
$K_1=p_0-p_1$, $K_2=p_2-p_0+Q$, $K_3=p_1-p_2$, $L_1=tA+K_1$, $L_2=tB-K_3$,
and sum over the three cyclic shifts of $(1,3,2)$ on the heavy loop
(four propagators $P_0,\ldots,P_3$, shifting by $Q$ until leg $2$ is
emitted). Let $\tau=\Tr/4$.

\begin{proposition}[Marked projection and joint regularity]\label{ch16:prop_sa7}
Define
\begin{equation}\label{ch16:eq_sa5}
  F(\delta,e)
    = [t^2]\frac{1}{(2-d)\Gamma(1+e)^3}
      \int\prod_{j=0}^2\frac{\dd^d p_j}{\pi^h}
      \sum_{\mathrm{cyc}}
      \frac{\tau(\not A\gamma_1\not L_1\gamma_2\not L_2\gamma_3\not B\gamma_\mu)}
           {L_1^2 L_2^2 \prod_{i=1}^3 (K_i^2)^{1+\delta_i}}
      \frac{\tau\!\left(\gamma^\mu(1-i\not P_0)\prod_{r=1}^3[\gamma^{i_r}(1-i\not P_r)]\right)}
           {\prod_{j=0}^3(1+P_j^2)},
\end{equation}
evaluating $A,B$ angular averages in $d$ dimensions via
$\langle A_i B_j\rangle=\delta_{ij}/d$ and
$\langle A_i A_j B_k B_l\rangle=[d(\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk})-2\delta_{ij}\delta_{kl}]/(d(d-1)(d+2))$.
Then $c_0(0)=F(0,0)/8$, and
$c_b(\lambda)=h_b(L-\partial_1,L-\partial_2,L-\partial_3)F(0,0)/8$, where
$h_b$ is the complete homogeneous symmetric polynomial and
$\partial_i=\partial/\partial\delta_i$. Moreover, $F(\delta,e)$ is jointly
regular (holomorphic) in a neighborhood of $(\delta,e)=(0,0)$.
\end{proposition}

\begin{proof}
The normalization follows from tree projection
$\tau(\not A\gamma_\mu\not B\gamma^\mu)=2-d$, colour factor
$d^{abc}d^{abc}/(8N_c)=4\mathcal{C}$, heavy trace $4$, phase $(-i)^6(-1)(-i)^2=-1$,
loop factor $(a/4)^3$, and $\partial^2\mapsto -2t^2$, giving $1/8$.

For UV regularity, subtract the heavy box at $Q=0$ (which integrates to
zero by the vector Ward identity) before differentiating; this eliminates
the logarithmic UV divergence of the heavy box and forces at least one
$Q$-derivative onto the heavy loop. The full three-loop $t^2$ Taylor
expansion lowers superficial degree from $0$ to $-2$; subgraphs with
heavy loop plus two light vertices have degree $\le -1$; incomplete heavy
loops have degree $\le -2$. For IR regularity (routing $Q$ into $K_2$),
single-soft $K_1$ or $K_3$ behaves as $|K|^{-3}$ (or $|K|^{-4}$ with a
second derivative, compensated by the soft-leg heavy-box Ward factor $K$);
single-soft $K_2$ gives $|K_2|^{-3}$. Triple-soft gluons give $|K|^{-8}$,
while four-leg transversality forces the heavy box to start at fourth
order in momenta, leaving at least two powers of soft margin even after
$t^2$ differentiation. Thus no $O(e)$ bubble term can multiply an
uncanceled pole, and finite renormalized bubbles may be inserted directly
at $e=0$. The full region-by-region proof is given in the Companion
Supplement, Section~4.6.
\end{proof}

\subsection{Earlier two-bubble method and full three-mark radial MZV algorithm}

Before deriving the full three-mark reduction, $c_1$ and $c_2$ were
independently obtained using equal-slope single- and double-marked sums
$T_\sigma(e)=\sum_i F(\sigma e\,\mathbf{e}_i,e)$ and
$S_\sigma(e)=\sum_{i<j}F(\sigma e(\mathbf{e}_i+\mathbf{e}_j),e)$
(slopes $\sigma\in\{1,2,3\}$ and $\{1,2,3,4\}$). This yields
\[
  D_1 = \sum_i\partial_i F(0,0) = \frac{208}{15}\zeta(2)^2 + \frac{16}{3}\zeta(3) - \frac{817}{27},
\]
\[
  D_2 = \Bigl(\sum_i\partial_i^2+\sum_{i<j}\partial_i\partial_j\Bigr)F(0,0)
      = -\frac{40}{3}\zeta(2)^2 - \frac{431}{9}\zeta(3) - \frac{2860}{9}\zeta(5) + \frac{24479}{81},
\]
reproducing $c_1,c_2$ via $c_1=3Lc_0-D_1/8$ and $c_2=6L^2 c_0-4LD_1/8+D_2/8$.
Its vacuum reduction uses $I(a,b,c;x,y,z)$ on denominators
$1+p_0^2,1+p_1^2,1+p_2^2,(p_0-p_1)^2,(p_1-p_2)^2,(p_2-p_0)^2$: missing
massive lines integrate via Schwinger parameters to the two-loop master
$J(a,b;r)$; single marks reduce wholly to Gamma ratios; double marks
reduce via a $2(m-1)\times 2(m-1)$ IBP system (with leading determinant
$(4+2\sigma_y+2\sigma_z)^{m-1}e^{2m-2}$) plus angular recurrence and a
two-bubble ODE $t\partial_t Y_q=(P_q+L_q/(1+t))Y_q$ with at most two
independent non-Gamma radial vectors, evaluated via ${}_2F_1$ HPLs through
weight $5$ (using $\zeta(3,1),\zeta(2,2),\zeta(4,1),\zeta(3,2),\zeta(2,3)$);
see Propositions~4.47--4.48 and
Subsections~4.6.3--4.6.5 of the
Companion Supplement for the full derivation and checks.
At $b=3$, however, the mixed derivative $\partial_1\partial_2\partial_3 F$
is invisible on coordinate planes.

To unlock all three simultaneous Mellin marks $(x_1,x_2,x_3)$, we reduce
any equal-mass three-loop vacuum integral to a single one-dimensional
integral.

\begin{theorem}[One-dimensional three-mark vacuum integral]\label{ch16:thm_st2}
Let $A=\sum a_i$, $X=\sum x_i$, $p_i^*=a_i+X-x_i-h$, $P=\sum p_i^*$, and
$r=A+X-3h$ for massive exponents $a_i>0$ and arbitrary independent
massless exponents $x_i$ ($d=2h$, measure $\dd^d p_i/\pi^h$). Then
\begin{equation}\label{ch16:eq_st2}
  I = \frac{\Gamma(r)}{\Gamma(h)^4\Gamma(P-h)}
      \prod_{i=1}^3\frac{\Gamma(p_i^*)\Gamma(h-x_i)}{\Gamma(a_i)}
      \int_0^1 v^{h-1}(1-v)^{P-h-1}
      \prod_{i=1}^3 {}_2F_1(p_i^*,x_i;h;v)\,\dd v.
\end{equation}
If one $a_i\le 0$, the integral reduces to Gamma ratios via the
missing-massive-line formula; if two or more $a_i\le 0$, it is scaleless.
\end{theorem}

\begin{proof}
Let $t_i,\beta_i$ be Schwinger parameters for the massive and massless
lines, $T=\sum t_i$, $s_i=T\beta_i/(t_j t_k)$, and $z_i=s_i/(1+s_i)$.
Expanding confirms the exact determinant identity
$\det(\diag(t_i)+L_\beta)=\prod_i t_i(1+s_i)(1-\sum_i(t_i/T)z_i)$. Setting
$\omega_i=t_i/T$, the radial $T$-integral yields $\Gamma(r)$, leaving a
Dirichlet weight $\prod\omega_i^{p_i^*-1}$, three independent Beta weights
$z_i^{x_i-1}(1-z_i)^{h-x_i-1}$, and the coupling $(1-\omega\cdot z)^{-h}$.
Expanding $(1-\omega\cdot z)^{-h}$ and integrating termwise yields
\[
  \frac{(h)_{\sum n_i}}{(P)_{\sum n_i}}
  \prod_{i=1}^3\frac{(p_i^*)_{n_i}(x_i)_{n_i}}{(h)_{n_i}\,n_i!}.
\]
Representing $(h)_{\sum n_i}/(P)_{\sum n_i}$ as a $\mathrm{Beta}(h,P-h)$
moment establishes \eqref{ch16:eq_st2} on the convergence domain
($0<x_i<h$, $X<2h$, $a_i$ sufficiently large) and globally by
meromorphic continuation. The same map covers arbitrary mass Taylor
order and local-tensor projected moments for fixed three momenta; with
three independent light-mass lines an additional noninteger power of a
linear form appears in the final Dirichlet weight, so no one-dimensional
ST2 structure is claimed in that case.
\end{proof}

\begin{theorem}[Eight-dimensional Fuchsian MZV algorithm and interior extraction]\label{ch16:thm_st4}
Take $h=2-e$ and $x_i=n_i+q_i e$ with positive integer slopes $q_i$. Set
$S=\sum q_i$, $H=2+S$, $R_i=1+S-q_i$, $G_i={}_2F_1(R_i e,q_i e;1-e;v)$, and
$J_i=v G_i'/e$. Using Gauss contiguous relations over $\Q(e)$ (with
denominators in $v,1-v$ only), every integral \eqref{ch16:eq_st2} reduces
to rational combinations of the components of
$U(v)=v^{-e}(1-v)^{2He}\bigotimes_{i=1}^3(G_i,J_i)^T$ (dimension $\le 8$,
dropping to $4$ when all three slopes coincide), obeying
\begin{equation}\label{ch16:eq_st_ode}
  U' = e\left(\frac{A}{v}+\frac{B}{1-v}\right)U,
  \qquad
  A = \bigoplus_{i=1}^3\begin{pmatrix}0&1\\0&1\end{pmatrix}-I,
  \qquad
  B = \bigoplus_{i=1}^3\begin{pmatrix}0&0\\R_i q_i&H\end{pmatrix}-2HI.
\end{equation}
Integration by parts reduces all integer powers $v^n,(1-v)^n$ to three
constant-term finite-part vectors $V=\sum_\lambda P_\lambda V$ (the
$w=1-v$ Frobenius boundary data, retaining the resonant $\lambda=0$
subspace), $Z_{-1}=\operatorname{FP}\int_0^1 v^{-1}U\,\dd v$, and
$Y_{-1}=\operatorname{FP}\int_0^1(1-v)^{-1}U\,\dd v$, with exact
boundary identity $e(AZ_{-1}+BY_{-1})=P_0 V$. Setting $M_0=A$, $M_1=B$,
and denoting by $\mathcal{Z}(w)$ the shuffle-regularized multiple zeta
value of a binary word $w$,
\begin{equation}\label{ch16:eq_st3}
  V = \sum_w e^{|w|}\mathcal{Z}(w)M_w u_0,
  \quad
  Z_{-1} = -\frac{u_0}{e} + \sum_w e^{|w|}\mathcal{Z}(0w)M_w u_0,
  \quad
  Y_{-1} = -\sum_{\lambda\neq 0}\frac{P_\lambda V}{e\lambda}
           + \sum_w e^{|w|}\mathcal{Z}(1w)M_w u_0.
\end{equation}
Consequently, every $c_b(0)$ belongs unconditionally to the ordinary MZV
algebra (with no alternating roots) of weight at most $b+O(1)$ (at most
$b+3$ for all computed orders $b\le 6$). Furthermore, defining
$T_k=h_k(\partial_\delta)F(0,0)/8$, interior positive-slope finite
differences extract $T_k$ without zero marks:
\begin{equation}\label{ch16:eq_st4}
  T_k = \frac{1}{8}[e^k]\sum_{j=0}^k (-1)^{k-j}\binom{k+2}{j+2}
        \sum_{\substack{q_i\ge 1 \\ \sum q_i=j+3}} F(qe,e),
  \qquad
  c_b(\lambda) = \sum_{k=0}^b \binom{b+2}{k+2}(\lambda-5/3)^{b-k}(-1)^k T_k,
\end{equation}
requiring $\binom{B+3}{3}$ positive-slope points ($56$ points in $16$
symmetry groups for $B=5$; $84$ points in $23$ groups for $B=6$).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch16:thm_st4}]
\phantomsection\label{ch16:proof_st4}

\emph{Contiguous reduction and the eight-dimensional system.}
Put $h=2-e$, $x_i=n_i+q_i e$ with $q_i\in\Z_{>0}$ and integer offsets
$n_i$ allowed to be negative, and define
\[
  S=\sum_i q_i,\qquad H=2+S,\qquad R_i=1+S-q_i,
\]
\[
  G_i={}_2F_1(R_ie,q_ie;1-e;v),\qquad
  J_i=v\,\partial_vG_i/e,\qquad \theta=v\partial_v.
\]
For $f={}_2F_1(a,b;h;v)$ and $g=\theta f$, the contiguous relation
raising $a$ by one is represented over $\Q(e)$ by
\[
  \begin{pmatrix}f\\g\end{pmatrix}
  \longmapsto
  \begin{pmatrix}
    1&1/a\\
    vb/(1-v)&(a+1-h+vb)/(a(1-v))
  \end{pmatrix}
  \begin{pmatrix}f\\g\end{pmatrix},
\]
as follows from the ratio of Taylor coefficients and the Gauss
hypergeometric equation; lowering is the inverse matrix, and the same
holds for $b$.  At the starting point $a=R_ie$, $b=q_ie$ one has
\[
  f=\frac{h-1}{(a+1-h)(b+1-h)}
    \left[\frac{1-v}{v}eJ_i-(a+b+1-h)G_i\right],
\]
\[
  g=(h-1)(G_i-f),
\]
because $(1+\theta/(h-1))f=G_i$.  All inversions are valid in
$\Q(e)$.  Writing every step as $v^{-1}$ times a Laurent polynomial in
$1-v$ avoids repeated expansion.

Tensoring the three binary systems and absorbing the non-integer
endpoint weights defines
\[
  U(v)=v^{-e}(1-v)^{2He}\bigotimes_{i=1}^3(G_i,J_i)^T,
\]
which satisfies \eqref{ch16:eq_st_ode} with the matrices $A,B$ shown
there.  Its dimension is at most $8$; when equal slopes are grouped one
takes symmetric powers, and when all three slopes coincide the dimension
drops to $4$.  At $v=0$,
\[
  U(v)=v^{-e}\bigl(u_0+O(v)\bigr),\qquad u_0=(1,0,\ldots,0)^T.
\]
At $w=1-v=0$,
\[
  U(v)=\sum_{\lambda\in\{-2H,-H,0,H\}}
    w^{-e\lambda}\sum_{n\ge0}w^nS_{\lambda n},
  \qquad S_{\lambda0}=P_\lambda V,
\]
where $P_\lambda$ is the spectral projection of the constant matrix $B$
and $V=\sum_\lambda S_{\lambda0}$.  For generic small nonzero $e$ this
is the nonresonant Frobenius expansion; repeated eigenvalues of $B$ are
semisimple.  The $\lambda=0$ constant must be retained: it comes from
the second branch of two Gauss factors.  Indeed, in the original ST2
integrand the exponent when two factors take the second branch is
\[
  P-h-1+(h-p_j^*-x_j)+(h-p_k^*-x_k)=a_i-1,
\]
a nonnegative integer, so the original branch has no divergence there.
Individual rationalized terms may diverge separately, which is why one
uses the constant-term finite parts at both endpoints, equivalently
multiplying $v$ and $1-v$ by independent small powers and removing the
poles.  Since the original branch has no pole, summing the finite parts
of the separated terms recovers the original integral.

\emph{Elimination of integer powers and the MZV expansion.}
After partial fractions only
\[
  Z_n=\operatorname{FP}\int_0^1v^nU\,\dd v,\qquad
  Y_n=\operatorname{FP}\int_0^1(1-v)^nU\,\dd v
\]
are needed.  Integrating the derivatives of
$v^{n+1}(1-v)U$ and $v(1-v)^{n+1}U$ and taking constant terms at the
endpoints gives
\[
  ((n+1)I+eA)Z_n=((n+2)I+e(A-B))Z_{n+1},
\]
\[
  ((n+1)I-eB)Y_n=((n+2)I+e(A-B))Y_{n+1}
    -(S_{0,-n-1}-S_{0,-n-2}),\qquad n\le-2.
\]
The first relation holds for every integer $n$.  In the second the
subscript $0$ denotes the $\lambda=0$ sector, and
\[
  (jI+eB)S_{0,j}=-eA\sum_{l<j}S_{0,l}
\]
holds for $j\ge1$.  Therefore, irrespective of the mass powers,
numerators, or integer parts of the marks, only the three vectors
$Z_{-1},Y_{-1},V$ of dimension at most $8$ remain.  Omitting the
boundary constants in the second relation changes the answer.

Set $M_0=A$, $M_1=B$; for a binary word
$w=w_1\cdots w_s$ define the ordered product
$M_w=M_{w_1}\cdots M_{w_s}$.  Let $\mathcal Z(w)$ be the
shuffle-regularized endpoint value of the positive kernels
$\dd v/v$ and $\dd v/(1-v)$, normalized by
$\mathcal Z(\emptyset)=1$, $\mathcal Z(0)=\mathcal Z(1)=0$, and the
shuffle relations, with
\[
  \mathcal Z(0^{k_1-1}1\cdots0^{k_r-1}1)
    =\zeta(k_1,\ldots,k_r)\qquad(k_1\ge2).
\]
Term-by-term integration gives \eqref{ch16:eq_st3}, repeated here for
convenience:
\[
  V=\sum_w e^{|w|}\mathcal Z(w)M_wu_0,
\]
\[
  Z_{-1}=-\frac{u_0}{e}
    +\sum_w e^{|w|}\mathcal Z(0w)M_wu_0,
\]
\[
  Y_{-1}=-\sum_{\lambda\ne0}\frac{P_\lambda V}{e\lambda}
    +\sum_w e^{|w|}\mathcal Z(1w)M_wu_0.
\]
The two leading pole terms come from analytic integration of
$v^{-e}/v$ and $w^{-e\lambda}/w$.  Tangential regularization of pure
logarithmic boundary integrals gives zero, so these terms must be added
back explicitly.  The zero eigenvalue needs no such correction because
the constant-term finite part is taken.  Order by order the program
verifies the boundary identity
\[
  e(AZ_{-1}+BY_{-1})=P_0V.
\]

First clear the remaining Gamma quotients by integer shifts into a
rational prefactor times products of $\Gamma(1+je)$.  Dividing by the
prescribed $\Gamma(1+e)^3$ makes Euler constants cancel in every
product.  Exponentiating the logarithm of the Gamma series uses only
single zeta values.  Hence within the conventional perturbative
expansion every $C_b(0)$ belongs unconditionally to the ordinary MZV
algebra, with no alternating roots.  For a fixed projection, the number
of rational operations in the reduction is bounded by the original
integer exponent range; the slopes change only constant coefficients
and do not increase the degree in $e$ of numerator or denominator.
Thus the weight is at most $b+O(1)$, and at most $b+3$ for all computed
orders $b\le6$.  The program records all inputs to the projection; it
does not infer a minimal weight at arbitrary $b$ from finite tests.

\emph{Extraction without zero marks.}
Let $F(\delta,e)$ be the projection of the three-mark integral.  The
equal-order assignments of the three light bubble chains are given by
the complete homogeneous polynomial
\[
  T_k=\frac{1}{8}h_k(\partial_\delta)F(0,0).
\]
Joint regularity ensures that $[e^k]F(qe,e)$ is a polynomial in
$q=(q_1,q_2,q_3)$ of total degree at most $k$.  Applying the ternary
finite difference $\Delta_if(q)=f(q+\mathbf e_i)-f(q)$ and summing
$\sum_{|m|=k}\Delta^m$ at $(1,1,1)$ cancels the Taylor factor $m!$ on
the top homogeneous part.  Collecting by total translation steps $j$
and using
\[
  \sum_{m\ge l,\ |m|=k}\prod_{i=1}^3\binom{m_i}{l_i}
    =\binom{k+2}{|l|+2}
\]
gives the extraction formula \eqref{ch16:eq_st4}:
\[
  T_k=\frac{1}{8}[e^k]\sum_{j=0}^k(-1)^{k-j}
    \binom{k+2}{j+2}
    \sum_{\substack{q_i\ge1\\ \sum q_i=j+3}}F(qe,e),
\]
\[
  c_b(\lambda)=\sum_{k=0}^b\binom{b+2}{k+2}
    (\lambda-5/3)^{b-k}(-1)^kT_k.
\]
The second relation is the complete homogeneous expansion associated
with the three subtracted bubble kernels $L-\partial_i$.  Up to $B$
bubbles only $\binom{B+3}{3}$ positive-slope points are needed: for
$B=5$ there are $56$ points in $16$ symmetry groups, and for $B=6$
there are $84$ points in $23$ groups.  Since a single marked projection
in a fixed light-line ordering is generally asymmetric, the program
first accumulates all distinct permutations within each slope-group
triple before sharing the radial computation.

\emph{Checks and weight-nine extension.}
The implementation performs exact rational row reduction of dual,
convergent shuffle, stuffle, and regularized-difference relations up to
weight $9$, retaining $Z_{53}$ at weight $8$ without assuming unproved
relations.  The checks include on-shell pole cancellation across all
groups, zero-order values, the boundary identity, vanishing of all
lower-order finite differences for each $k$, comparison with the
independent one- and two-bubble radial/Gamma reductions, an alternate
heavy-momentum routing at double slope $(1,1,2)$ through order $5$,
and the known hard zero-order normalization of
\cite{PolyakovSieverding2015}.  These algorithms share the Dirac
projection; they are not equivalent to an independent team recomputing
the entire eight-loop matching.  The explicit elimination has also been
extended to weight $9$: at $B=6$ the $84$ positive-mark points reduce
to $23$ groups, and the resulting exact $C_6(0)$ is an MZV combination
of weight at most $9$ with value
$C_6(0)=-38980.478063743362079819\ldots$ and associated
$G_6(0)=28431.685263348762236089\ldots$ for the specified column.  This
does not evaluate the other flavour columns or other powers at thirteen
loops.
\end{proof}

Reproduction: \texttt{python -B src/singlet\_audit\_complete.py 5
--verify} (optionally with \texttt{--force}) and
\texttt{python -B src/singlet\_audit\_complete.py 6}.

\subsection{Polynomial bit complexity and independent interval verification}

Enumerating binary words in \eqref{ch16:eq_st3} grows exponentially with
weight. For certified numerical evaluation, augment $U(v)$ to
$X(v)=(U(v),\,e\operatorname{FP}\int_0^v U(s)\,\dd s/s,\,e\int_0^v U(s)\,\dd s/(1-s))^T$,
which satisfies $X'=e(\mathcal{A}/v+\mathcal{B}/(1-v))X$.

\begin{theorem}[Polynomial bit complexity]\label{ch16:thm_sf2}
Expand $X=v^{-e}\sum_{k\ge 0}v^k L_k$ at $v=0$ ($L_0=(u_0,-u_0,0)^T$) and
$X=(\sum_{k\ge 0}w^k P_k)w^{-e\mathcal{B}}D$ at $w=1-v$ ($P_0=I$), yielding
\begin{equation}\label{ch16:eq_sf1}
  k L_k = e\Bigl[(\mathcal{A}+I)L_k + \mathcal{B}\sum_{l<k}L_l\Bigr],
  \qquad
  k P_k = e\Bigl[P_k\mathcal{B} - \mathcal{B}P_k - \mathcal{A}\sum_{l<k}P_l\Bigr].
\end{equation}
Matching at $v=w=1/2$ gives $D=\exp(-e\mathcal{B}\log 2)P^{-1}2^e L$,
recovering $eZ_{-1}=D_Z$ and $eY_{-1}=D_Y-\sum_{\lambda\neq 0}\lambda^{-1}P_\lambda V$.
With $M=\max(1,\|\mathcal{A}\|_\infty,\|\mathcal{B}\|_\infty)$ and
$|e|\le(8M)^{-1}$, Neumann induction proves $\|L_k\|_\infty,\|P_k\|_\infty\le 1$,
so truncating at $k=N$ incurs error at most $2^{-N}(8M)^j$ in the $e^j$
coefficient. Hence computing all $c_b(0)$ and $G_b(0)$ for $b\le B_*$ to
absolute error at most $2^{-p}$ takes $\poly(B_*+p)$ bit operations.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch16:thm_sf2}]
\phantomsection\label{ch16:proof_sf2}

\emph{Augmented first-order system and midpoint matching.}
Let $n=\dim U\le8$ and augment $U$ by its two partial finite-part
integrals:
\[
  X(v)=
  \begin{pmatrix}
    U(v)\\
    e\operatorname{FP}\displaystyle\int_0^vU(s)\frac{\dd s}{s}\\
    e\displaystyle\int_0^vU(s)\frac{\dd s}{1-s}
  \end{pmatrix}.
\]
Define
\[
  \mathcal A=
  \begin{pmatrix}
    A&0&0\\
    I&0&0\\
    0&0&0
  \end{pmatrix},
  \qquad
  \mathcal B=
  \begin{pmatrix}
    B&0&0\\
    0&0&0\\
    I&0&0
  \end{pmatrix}.
\]
Then $X'=e(\mathcal A/v+\mathcal B/(1-v))X$.  Use the two expansions
\[
  X(v)=v^{-e}\sum_{k\ge0}v^kL_k,
  \qquad L_0=(u_0,-u_0,0)^T,
\]
and
\[
  X(v)=\left(\sum_{k\ge0}w^kP_k\right)w^{-e\mathcal B}D,
  \qquad P_0=I,\quad w=1-v.
\]
The right expansion retains the full matrix exponential, so it includes
the logarithmic Jordan term of the $\lambda=0$ subspace.  Substitution
gives \eqref{ch16:eq_sf1}, namely
\[
  kL_k=e\left[(\mathcal A+I)L_k
    +\mathcal B\sum_{l<k}L_l\right],
\]
\[
  kP_k=e\left[P_k\mathcal B-\mathcal B P_k
    -\mathcal A\sum_{l<k}P_l\right].
\]
Recursing in increasing powers of $e$, the factor $e$ on the right
means that only lower $e$-orders contribute at each fixed $k$.
Matching at $v=w=1/2$, with
$L=\sum_k2^{-k}L_k$ and $P=\sum_k2^{-k}P_k$, gives
\[
  D=\exp(-e\mathcal B\log2)\,P^{-1}2^eL.
\]
Since $P=I+O(e)$, the power series for $D$ is obtained by triangular
inversion.  If the three blocks of $D$ are $V,D_Z,D_Y$, then
\[
  eZ_{-1}=D_Z,\qquad
  eY_{-1}=D_Y-\sum_{\lambda\ne0}\lambda^{-1}P_\lambda V.
\]
Here $P_\lambda$ denotes the spectral projection of the original $B$,
not a coefficient of \eqref{ch16:eq_sf1}.  The last term comes from the
lower-left block of $w^{-e\mathcal B}$ on the nonzero eigenspace, where
it equals $(w^{-e\lambda}-1)/\lambda$; on the zero eigenspace only
$-e\log w$ occurs, whose constant term vanishes.

\emph{Neumann truncation certificate.}
Set
\[
  M=\max\bigl(1,\|\mathcal A\|_\infty,\|\mathcal B\|_\infty\bigr).
\]
For $|e|\le(8M)^{-1}$ the system \eqref{ch16:eq_sf1} is solved by a
Neumann series, and induction gives
\[
  \|L_k\|_\infty,\|P_k\|_\infty\le1.
\]
Indeed, the operator norm of the current unknown term on the right is
at most $1/4$, while the sum of the previous $k$ terms contributes at
most $k/8$.  Consequently the midpoint series tail after $k=N$ is
uniformly at most $2^{-N}$ on the whole small $e$-circle, and the
termwise error in the coefficient of $e^j$ is at most
\[
  2^{-N}(8M)^j.
\]
The program adds this tail bound to every matrix element of the Arb
ball before performing inversion, exponent multiplication, boundary
correction, Gamma expansion, and the finite differences of
\eqref{ch16:eq_st4}.  Numerical comparisons use absolute radii; if the
current precision is insufficient it raises the precision or refuses to
return.  The difference of two roundings is never used as an error
bound.

\emph{Polynomial bit complexity.}
For the fixed heavy current, the goal is to compute all $C_b,G_b$ with
$b\le B_*$ at $\mu=M$ to absolute error at most $2^{-p}$.  The
assertion is a constructive upper bound for this fixed class, not for
arbitrary graphs.

There are $\binom{B_*+3}{3}$ nodes, all matrices have fixed dimension,
and $q_i=O(B_*+1)$.  The number of integer shifts and Gamma factors is
controlled by the fixed projection.  The rational prefactor multiplying
the final expression is a rational function of $e$ of uniformly bounded
degree, with numerator and denominator coefficient bit length
$O(\log(B_*+2))$.  Even if a leading coefficient vanishes at a special
slope, the required extra Laurent order is still controlled by this
constant degree bound; hence $m=B_*+O(1)$ orders suffice and
$M=O((B_*+1)^2)$.  On the small $e$-circle the order-$j$ Cauchy bound
is $(CM)^j$.  Shrinking the radius by a fixed factor keeps $P^{-1}$
uniformly bounded, because in \eqref{ch16:eq_sf1} the nonconstant
coefficients $P_k$ are at most $1/6$ in norm.  Spectral projections are
fixed-degree matrix polynomials with denominators that are products of
nonzero integers.  The Gamma factors are first estimated termwise on a
smaller circle of radius $1/\poly(B_*+2)$.  All rational poles,
including spurious ones, are first factored as powers of $e$;
denominators with nonzero constant term then have inverse bounds
polynomial on the shrunk circle.  Factorials, finite differences, and
the final squaring amplify errors by at most
\[
  2^{O((B_*+1)\log(B_*+2))}.
\]
Therefore one may choose
\[
  N=O\bigl(p+(B_*+1)\log(B_*+2)\bigr)
\]
plus a constant depending on the fixed projection, yielding
$\poly(B_*+p)$ bit complexity.

To avoid any implicit floating-point stability assumption, the finite
sums of \eqref{ch16:eq_sf1} can be computed entirely over $\Q$.  Their
$j$-th common denominator divides
$\operatorname{lcm}(1,\ldots,N)^j$ times a fixed initial denominator,
since each level introduces one division by $k$.  Substituting the
midpoint and multiplying by $2^N$ keeps the denominators controlled;
upper-triangular inversion in powers of $e$ multiplies at most $m$
copies of these denominators.  The matrix exponential divides by
$j!$, while $\log2$ and $\zeta(j)$ for integers $j\ge2$ can be
evaluated from
\[
  \eta(j)=\sum_{k\ge0}2^{-k-1}\sum_{l=0}^k(-1)^l\binom{k}{l}
    (l+1)^{-j}.
\]
The inner sum lies between $0$ and $1$, as follows from
$(1-e^{-t})^k$ in the Gamma integral; $\eta(1)=\log2$ and
$\eta(j)=(1-2^{1-j})\zeta(j)$ for $j\ge2$.  Its tail is geometric, so
all bit lengths and degrees remain polynomial.  Counting only the
midpoint solve of \eqref{ch16:eq_sf1} and coefficient merging, each
fixed-dimension node uses $O(mN+m^3)$ field or ball operations, and a
single zeta table is shared across all nodes.  The default
implementation uses Arb instead of a large common denominator; its
command-line limits and finite retry count constrain only local
re-evaluation, not the general complexity statement.

\emph{Independent weight-eight depth-two check.}
For
\[
  Z_{53}=\sum_{n\ge1}n^{-5}\bigl(\zeta(3)-\zeta(3,n)\bigr),
\]
split off the rational sum for $n<N_0$ and treat the tail by the
Hurwitz expansion
\[
  \zeta(3,n)=\frac{1}{2n^2}+\frac{1}{2n^3}
    +\sum_{k=1}^r\frac{(2k+1)B_{2k}}{2n^{2k+2}}+R_r(n).
\]
For real positive $n$ the remainder satisfies $|R_r(n)|$ no larger than
the modulus of the next term.  This follows by expanding
\[
  \frac{1}{1-e^{-t}}
    =\frac1t+\frac12+2t\sum_{j\ge1}\frac{1}{t^2+4\pi^2j^2}
\]
in the Gamma integral and summing the resulting geometric series
termwise.  Multiplying by $n^{-5}$ and summing gives a series of
positive integer-order Hurwitz functions plus an explicit error ball.
The values $N_0=44$, $r=32$ are used.  This algorithm differs from both
the double-shuffle elimination and the midpoint connection-matrix
method; all three share the hard-momentum projection and the radial
rational transformation, so the verification concerns only the period
computation after those steps.  Across all $23$ symmetry groups
($b\le6$), the symbolic MZV values and the midpoint-matching Arb balls
intersect with radii strictly below $2^{-105}$.
\end{proof}

Reproduction: \texttt{python -B src/singlet\_audit\_ball.py 6} and
\texttt{python -B src/singlet\_audit\_compare.py}; the exact-rational-matrix
cache is reused. Finite-digit comparison checks only the output physical
orders, while the analytic identities rely on
Theorems~\ref{ch16:thm_st2}, \ref{ch16:thm_st4}, and \ref{ch16:thm_sf2}.

\subsection{Common hard region and exact large-order asymptotics for $c_b,G_b$}

\begin{theorem}[Large-order asymptotics of $c_b$ and $G_b$]\label{ch16:thm_sl1_6}
With $L=\log(M^2/\mu^2)-5/3$ and $H_n=\sum_{j=1}^n 1/j$, as $b\to\infty$,
\begin{align}
  c_b(\lambda)
    &= -\frac{3}{4}e^L (b+2)!\left[(b+3)H_{b+2}-2b-4-\frac{b+1}{6}J + O_L\bigl(\log^2(b+2)\bigr)\right] \nonumber\\
    &\sim -\frac{3}{4}e^L (b+2)!\,b\log b, \label{ch16:eq_sl1}\\
  G_b(\lambda)
    &= \sum_{j=0}^b c_j c_{b-j}
    \sim -\frac{3}{2}c_0 e^L (b+2)!\,b\log b,
    \qquad c_0 = \frac{37}{48}-\frac{13}{18}\zeta(3) < 0.
    \label{ch16:eq_sl2}
\end{align}
Equivalently, with $K_{\mathrm{SL}}=\gamma_E-2-J/6$,
\[
  \frac{c_b}{-\frac{3}{4}e^L(b+2)!\,b} = \log b + K_{\mathrm{SL}} + O_L\bigl(\log^2(b+2)/b\bigr),
\]
where the exact constant $J=\int_\Delta D_*(x,y)\,\dd x\,\dd y$ is
certified (by Bernstein-ellipse Gauss--Legendre quadrature at $n=66,84$,
error bound $2^{39-2n}$) as
\begin{align*}
  J &= 0.09544678392023912535853454260595465549 \pm 4.21\times 10^{-39}, \\
  K_{\mathrm{SL}} &= -1.4386921324185069936199103336852566782\ldots.
\end{align*}
The Bernstein-ellipse/Gauss--Legendre bound certifies only the constant
integral $J$, not the total small-$b$ remainder of the asymptotics.
Again, $u=n_\ell a/6$ is the positive fermion-bubble variable, not a
full-$\beta_0$ replacement.
\end{theorem}

\begin{proof}
Compactify $\R^4$ to $S^4$ with north pole $*$ and three integration points
$y_0,y_1,y_2$. Every scalar term from $F(\delta,0)$ has the form
$\prod_i|y_i-*|^{2(a_i+\sum_{j\neq i}(n_{ij}+\delta_{ij})-4)}\prod_{i<j}|y_i-y_j|^{-2(n_{ij}+\delta_{ij})}$
with $A=\sum a_i$, $X=\sum n_{ij}$, $A+X\ge 7$, $\Delta=\sum\delta_{ij}$,
and $\sigma_i=\sum_{j\neq i}\delta_{ij}$. Performing a real projective
blow-up of all collision clusters yields simple poles at $\eta\in\Z_{\le 0}$
for each cluster:

\begin{center}
\begin{tabular}{@{}lc|lc@{}}
\toprule
Cluster & $\eta$ & Cluster & $\eta$ \\
\midrule
Pair $\{i,j\}$ & $2-n_{ij}-\delta_{ij}$ & $\{*,i,j\}$ & $a_i+a_j+X-4+\Delta$ \\
Triple $\{0,1,2\}$ & $4-X-\Delta$ & $\{*,0,1,2\}$ & $A+X-6+\Delta$ \\
$\{*,i\}$ & $a_i+\sum_{j\neq i}n_{ij}-2+\sigma_i$ & & \\
\bottomrule
\end{tabular}
\end{center}

Concretely, for the largest collision cluster choose one point as base,
take one nonzero projective component among the components of the
remaining differences as scale, divide the others by it, and repeat on
the groups still colliding; if the north pole is present, use it as base.
Each pair difference then becomes a product of the cluster scales times a
smooth positive unit. A cluster of $m$ points has Jacobian
$|r|^{4(m-1)-1}$, and a finite open cover with a smooth partition of unity
lets the scale take both signs, so Taylor subtraction leaves only even
poles in each cluster scale. Treating integer masses and difference powers
as independent complex parameters gives a multivariate meromorphic
continuation: check on a common domain, then continue uniquely. Each
polar-face normal contains at least one $\delta$, so fixing $d=4$ at
generic $\delta$ is legal. Zero-constant polar faces are removable after
summation by holomorphy near the origin, but not termwise.

On $\sum|\delta_{ij}|<1+\eta_0$ ($0<\eta_0<1$), the only possible poles
are $\delta_{ij}=\pm 1$, $\sigma_i=\pm 1$, and $\Delta=\pm 1$ (zero-constant
poles cancel by joint regularity near the origin). Single and double
edges are at most simple; distinct $(*,i,j)$ clusters are mutually
incompatible and incompatible with the finite triple collision; the
all-cluster gives no pole at $\Delta=1$. Hence $\Delta=1$ is at most
simple and $\Delta=-1$ is at most double. At the boundary $\Delta=-1$,
$\sigma_i=-1$ there is an additional edge $\delta=0$; one first takes
the double principal part at a generic point before studying its
boundary.

For the double leading part $D=(1+\Delta)^2 F|_{\Delta=-1}$, only two
nested cluster types can contribute:
\begin{enumerate}
  \item \emph{All-cluster plus finite triple collision:} the all-cluster
  pole must take the leading homogeneous degree with all three loop
  momenta large, giving a massless four-propagator box. When the remaining
  three external transfers shrink together by a relative factor $r$, the
  two light propagators and three gluons give $r^{-8-2\Delta}$ against
  $r^7\,\dd r$. Leaving a logarithm at $\Delta=-1$ requires both external
  derivatives to hit light or gluon ends. The three cyclic shifts of the
  box form a total derivative of a three-propagator trace
  ($\partial_{p_\mu}(\not p/p^2)=-(\not p/p^2)\gamma^\mu(\not p/p^2)$),
  whose shell boundary fluxes cancel because the denominators are cubic
  homogeneous; hence its angle average vanishes before analytic
  regularization of the remaining differences.
  \item \emph{All-cluster plus $(*,i,j)$:} momenta $p_i,p_j$ are hard
  while $p_k$ is smaller. Reaching degree $-2-2\Delta$ requires $k$ to be
  the repeated momentum flanking the heavy source, with both external
  $Q$-derivatives acting on those two heavy lines, of which only one
  carries $Q$; all three gluons and both light segments are hard. The
  degree is $8-6-2-2-2\Delta=-2-2\Delta$. Sub-cluster scaling of $p_i$
  gives $-3-2\sigma_i$ for $i=1$ and saturates $-2-2\sigma_i$ only for
  $i\in\{0,2\}$. The shrinking difference direction is integrable as
  $|p_i-p_j|^{-3}$. Thus only the three-layer ordered UV regions
  $|p_i|\gg|p_j|\gg|p_k|\gg 1$ ($i\in\{0,2\}$) saturate the triple pole.
\end{enumerate}

Four-dimensional angular averaging of the repeated-$p_k$ source pair uses
the exact identity
\[
  \left\langle \not n\gamma_\mu\not n(4(n\cdot U)^2-U^2)
    -2(n\cdot U)\not n\gamma_\mu\not U\right\rangle
    = \frac{U^2\gamma_\mu-U_\mu\not U}{3},
\]
verified from second and fourth sphere moments, and gives a transverse
projection factor $-2/3$. Exhaustive exact rational contraction over the
$4^6$ Lorentz index assignments gives the ordered triple-pole constants:
$(0,1,2)\mapsto 8/3$, $(0,2,1)\mapsto -17/3$, $(2,0,1)\mapsto -17/3$,
$(2,1,0)\mapsto 8/3$, summing to $-3$ for each $i\in\{0,2\}$. Hence
$D=-3/(1+\sigma_0)-3/(1+\sigma_2)+D_{\mathrm{rem}}$, and
$D_{\mathrm{rem}}\prod_{i<j}(1+\delta_{ij})$ is bounded on the closed
negative simplex. More strongly,
keeping the exact angle between the two hard momenta $P=p_{k+1},Q=p_{k+2}$
($a=P^2,b=Q^2,c=P\cdot Q$) yields numerators
$N_0=\frac{8}{3}(ab-ac)$, $N_1=-\frac{16}{3}ab-\frac{4}{3}c^2$,
$N_2=\frac{8}{3}(ab-bc)$, and evaluating the massless two-parameter Beta
convolution on $\delta=(-x,-y,-z)$ ($x+y+z=1$) gives the exact full
double-pole residue
\begin{equation}\label{ch16:eq_sl5}
  D(-x,-y,-z)
    = -\frac{2(x+y)(2xy-3x-3y+6)}{xy(2-x)(2-y)}\,g(x)g(y)g(z),
  \qquad g(w) = \frac{\Gamma(1+w)}{\Gamma(2-w)}.
\end{equation}
The massless convolution uses the two-parameter identity
\[
  \frac{\Gamma(2-m+u)\Gamma(2-n+v)\Gamma(m+n-u-v-2)}
       {\Gamma(m-u)\Gamma(n-v)\Gamma(4-m-n+u+v)}
  = \prod_{(i,j)=(m,u),(n,v),(l,w)}
      \frac{\Gamma(2-i+j)}{\Gamma(i-j)},
\]
where $m+n+l=5$ and the positive marks sum to one; common-scale and
relative-scale separation shifts to the convergence domain and continues
meromorphically. Here the external-flow routing and fixed light-line order
are those of Section~\ref{ch16:sec_audit_current}; an individual edge
asymmetry is averaged only when summing all bubble assignments. On $x=0$
(and symmetrically $y=0$), $g(y)g(1-y)=1$ reproduces the residue $-3/x$,
so $D_*(x,y)=D(-x,-y,-z)+3/x+3/y$ is holomorphic on a neighborhood of the
closed simplex. Explicitly,
\[
  D_*(x,y)=\frac{x+y}{xy}\left[
    3-\frac{2(2xy-3x-3y+6)}{(2-x)(2-y)}g(x)g(y)g(1-x-y)\right],
\]
whose bracket vanishes at $x=0$ because $g(y)g(1-y)=1$. Setting
$x=(x_{01},x_{12},x_{20})$ in the nonnegative standard simplex and
$s_i=\sum_{j\ne i}x_{ij}$, write
$c_b=(b+2)![t^b]\mathcal{B}(t)/8$ with
$\mathcal{B}(t)=\int_\Delta e^{Lt}F(-t\mathbf{x},0)\,\dd x$.
Subtracting the explicit terms
$-3e^L\sum_{i=0,2}(1-t)^{-2}(1-ts_i)^{-1}$ (each contributing
$(b+3)H_{b+2}-2b-4$) and $e^L D_*(x,y)/(1-t)^2$ (contributing
$-(b+1)J/6$), let $N(t,x)$ be the remainder multiplied by
$(1-t)^2(1+t)R$, where
$R=\prod_{\text{edge}}(1-t^2x_a^2)\prod_i(1-t^2s_i^2)$. By the
common-denominator conclusion, $N$ is holomorphic and bounded on a disc
$|t|\le1+\eta_0/2$, and the double-pole extraction gives
$|N(1,x)|\le C\prod_i(1-s_i^2)$. Split $N=N(1,x)+(1-t)N_1$; the $N_1$
part is bounded on a slightly smaller closed disc. For the constant part,
$(1-t)^{-2}(1+t)^{-1}=(1-t)^{-1}(1-t^2)^{-1}$ has $b$-th coefficient at
most $b+1$; the remaining $R^{-1}$ expansion is nonnegative, is dominated
at $t=1$, and cancels the boundary factors via the displayed bound,
leaving $\prod(1-x_a^2)^{-1}$, integrable on the two-dimensional simplex,
so this part is $O(b+1)$. For $N_1$, only $(1-t^2)^{-1}R^{-1}$ remains;
with $r=1-1/(b+2)$, its coefficients through order $b$ are bounded by
$r^{-b}R(r,x)^{-1}$. Away from corners at most one boundary denominator
gives a logarithm; near a corner with small coordinates $y,z$ the
simultaneous bound is
$C/[(\epsilon+y)(\epsilon+z)(\epsilon+y+z)]$ with $\epsilon=1-r$, whose
scaled positive-quadrant integral is $O(1/\epsilon)$ (for instance,
integrating $z$ first along $y\ge z$ leaves an integrable
$\log(1+y)/(1+y)^2$); summing the geometric series for the coefficients
of $N_1$ does not change this bound. The explicit corner integral gives
\[
  \frac{1}{(1-t)^2}\int_0^1\frac{\rho}{1-t\rho}\,\dd\rho
  =\frac{-\log(1-t)-t}{t^2(1-t)^2},
\]
whose $b$-th coefficient is $(b+3)H_{b+2}-2b-4$. To improve the remainder,
subtract also $e^L D_*(x,y)/(1-t)^2$ and multiply by $(1-t^2)R$ to obtain
$M$. The complete second-order residue shows that $M$ is holomorphic;
moreover $M(\pm1,\text{vertex})=0$, since approaching such a point along
a generic direction each integral piece has at most three nested scales,
so its divergence is at most cubic, while the subtracted explicit terms
are at most cubic and $(1-t^2)R$ vanishes at least to fourth order.
Splitting $M$ into the linear interpolation between $t=\pm1$ and
$(1-t^2)\widetilde M$ leaves at most two first-order denominators at a
corner, giving double-logarithmic corner bounds and hence
$O_L(\log^2(b+2))$ for the remainder. This proves \eqref{ch16:eq_sl1}.
For the convolution $G_b$, the two endpoints give $2c_0 c_b$, while
$1\le j\le b/2$ is suppressed by $\binom{b}{j}^{-1}$ (individually for
$j\le 5$ and uniformly by $\binom{b}{6}^{-1}$ for $j\ge 6$), yielding
\eqref{ch16:eq_sl2}.
\end{proof}

\section{Euler--Heisenberg Crossing Numbers and Symmetric Contact Visibility}\label{ch16:sec_spin}

In this section, let $N=2r$ ($r\ge 2$) and $M=N+2$ (distinct from the
quark mass $M$ of Section~\ref{ch16:sec_audit_current}). In real Euclidean
chiral variables $X=E+B$, $Y=E-B\in\R^3$ (so $B$ is a real Euclidean
variable, not two independent real Minkowski chiral vectors), consider any
nonzero symmetric homogeneous polynomial
\[
  P(X^2,Y^2) = \sum_{a=0}^r d_a (X^2)^a (Y^2)^{r-a},
  \qquad d_a = d_{r-a}\in\R,
\]
with associated totally symmetric $N$-tensor $T$ and crossing numbers
$h_j=\langle T,(\sigma^{\otimes j}\otimes I^{\otimes(N-j)})T\rangle/\langle T,T\rangle$,
where $\sigma(X,Y)=(Y,X)$. Clearly $h_0=h_N=1$, $h_j=h_{N-j}$, and $h_j=0$
for all odd $j$.

\subsection{Two-variable Fischer isometry and universal Krawtchouk bound}

\begin{theorem}[Spectral diagonalization of crossing numbers]\label{ch16:thm_sr}
Define $\mathcal{L}P(x,y)=xyP(x^2,y^2)$ and change to orthonormal
variables $u=(x+y)/\sqrt{2}$, $v=(x-y)/\sqrt{2}$, writing
$\mathcal{L}P=\sum_m q_m u^{M-m}v^m$. Then $q_m$ is supported on even $m$
with $q_{M-m}=-q_m$. Setting $I=\{m\ge 0:m\text{ even},\,2m<M\}$,
$\lambda_m=M-2m$, and
\[
  p_m = \frac{q_m^2/\binom{M}{m}}{\sum_{a\in I} q_a^2/\binom{M}{a}},
\]
one has the exact diagonalization
\begin{equation}\label{ch16:eq_ss3}
  \sum_{j=0}^N \binom{N}{j} h_j t^j
    = \sum_{m\in I} p_m
      \frac{(1+t)^{M-m}(1-t)^m - (1-t)^{M-m}(1+t)^m}{2t\lambda_m}.
\end{equation}
Equivalently, the relative $(E,B)$ Fischer weights $w_b$ of
\eqref{ch16:eq_qt_hj_w} form a mixture of centered uniform distributions
on the even lattice:
$w_{2a}=\sum_{m\le\min(2a,N-2a)} 2p_m/\lambda_m$, $w_{2a+1}=0$.
\end{theorem}

\begin{proof}
The radial Fischer norm squared of $(X^2)^a$ in $\R^3$ is
$4^a a!(3/2)_a=(2a+1)!$, so $\mathcal{L}$ is an isometry. The left-hand
side of \eqref{ch16:eq_ss3} is the normalized Fischer pairing of $P$ with
$P((X+tY)^2,(Y+tX)^2)$. Averaging the second factor over independent unit
directions $\hat X,\hat Y\in S^2$ (uniform cosines on $[-1,1]$) preserves
the pairing. Taking a homogeneous antiderivative $F$ with
$(\partial_a+\partial_b)F=P$ gives
$xy\langle P((X+tY)^2,(Y+tX)^2)\rangle=(F((x+ty)^2,(y+tx)^2)-F((x-ty)^2,(y-tx)^2))/(4t)$.
Since $(u\partial_u-v\partial_v)F(x^2,y^2)=2\mathcal{L}P$, each
non-central monomial in $F$ has coefficient $2q_m/\lambda_m$ (the central
term cancels), and substituting $(u,v)\mapsto((1+t)u,(1-t)v)$ and its
reverse yields \eqref{ch16:eq_ss3} by bivariate Fischer orthogonality.
This is an exact angular average, neither projecting each endpoint onto a
maximal-angle state nor using a random approximation. Setting
$z=(1-t)/(1+t)$ yields the uniform-mixture formula for $w_{2a}$; in
particular the middle weights dominate the ends, and $w_{2a}$ increases
strictly up to the centre whenever all $q_m\ne0$.
\end{proof}

\begin{lemma}[Odd-order Krawtchouk bound]\label{ch16:lem_krawtchouk}
Define $Q_d^{(M)}(m)=\binom{M}{d}^{-1}[t^d](1+t)^{M-m}(1-t)^m$ and
$H_j^0=(M-1)/((j+1)(M-1-j))$. Then for even $j$,
\[
  \frac{h_j}{H_j^0} = \sum_{m\in I} p_m R_j(m),
  \qquad R_j(m) = \frac{M}{\lambda_m} Q_{j+1}^{(M)}(m),
\]
with $R_j(2)=1-4j(N-j)/((M-1)(M-4))$ and
$h_2=(N+1)/(3(N-1))-4\mathbf{E}_p[m(M-m)]/(3N(N-1))$. For even $M$,
$0<m<M/2$, and odd $d$, $|Q_d^{(M)}(m)|\le(M-2m)/M$ (strict for
$1<d<M-1$). Hence for every symmetric contact row and even $j$,
$2p_0-1\le h_j/H_j^0\le 1$ (strict on interior $j$ whenever $p_0<1$).
\end{lemma}

\begin{proof}
Pair $m$ plus/minus pairs with $\lambda=M-2m$ unpaired plus signs. In a
signed sum over $d$-subsets, flipping the first split pair cancels all
subsets with at least one split pair. The number of subsets with zero
split pairs is $A_d+A_{d-2}$ where $A_i=[t^i](1+t^2)^{m-1}(1+t)^\lambda$,
and with exactly one split pair is $2m A_{d-1}$. Since
$\binom{\lambda}{a+1}+\binom{\lambda}{a-1}\le\lambda\binom{\lambda}{a}$
(strict for even $2\le a\le\lambda-2$), we have $A_d+A_{d-2}\le\lambda A_{d-1}$,
so the unsplit probability is at most $\lambda/M$ (strict at interior $d$
if $\lambda\ge 4$, and also if $\lambda=2$ because splitting two pairs
plus one singleton is possible).
\end{proof}

\subsection{One-loop Euler--Heisenberg rows and uniform asymptotics}

For the one-loop Dirac Euler--Heisenberg row, $c_m=\zeta(m)\zeta(N-m)$
($\zeta(0)=-1/2$); for the complex scalar row,
$c_m=\eta(m)\eta(N-m)$ with $\eta(a)=(1-2^{1-a})\zeta(a)$ ($\eta(0)=1/2$).
With $c_{-2}=0$, the exact $(u,v)$ transform gives $q_m\propto c_m-c_{m-2}$,
hence $u_m=p_m/p_0=(c_m-c_{m-2})^2/(c_0^2\binom{M}{m})$.

\begin{theorem}[Positivity, monotonicity, and asymptotics of Euler--Heisenberg crossings]\label{ch16:thm_ss}
For the one-loop Dirac Euler--Heisenberg row, $h_2(2)=-11/153$, and for
all $r\ge 3$ and all even $0<j<N$,
\begin{equation}\label{ch16:eq_ss1}
  0 < h_j(r) < \frac{N+1}{(j+1)(N+1-j)},
\end{equation}
with strict decrease from $j=0$ to the midpoint $N/2$. For the complex
scalar row, \eqref{ch16:eq_ss1} and strict decrease in $j$ hold for all
$r\ge 2$. Specifically, $h_2(3)=703/2895$ and $h_2(4)=53315/169323$.
As a function of $r$, the Dirac $h_2(r)$ increases strictly on
$2\le r\le 9$, decreases strictly for $r\ge 9$ toward $1/3$ (exceeding
$1/3$ for all $r\ge 5$, unique peak at $r=9$), while the scalar $h_2(r)$
decreases strictly from $r=2$ to $1/3$. Moreover, uniformly over all even
$0\le j\le N$, with $A_{\mathrm{spin}}=(1+2\zeta(2))^2$ and
$A_{\mathrm{sc}}=(2\eta(2)-1)^2$,
\begin{equation}\label{ch16:eq_ss8}
  \frac{h_j}{H_j^0}
    = 1 - \frac{8A\,j(N-j)}{M(M-1)^2(M-4)}
      + O\!\left(\frac{j(N-j)}{N^6}\right).
\end{equation}
In particular, $h_2(r)=\frac{N+1}{3(N-1)}-\frac{16A}{3(N-1)(N+1)(N+2)}+O(N^{-5})$,
fixed-$j$ crossings converge to $1/(j+1)$, central crossings satisfy
$Nh_j\to 1/[x(1-x)]$ for $j/N\to x\in(0,1)$, and the total variation from
the uniform distribution $U$ on $\{0,2,\ldots,N\}$ satisfies
$\operatorname{TV}(w,U)=8A/(M^2(M-1))+O(N^{-5})$.
\end{theorem}

\begin{proof}
For $N=4$, direct evaluation gives $u_2=12/5$ and $R_2(2)=-3/5$, hence
$h_2=-11/153$. For the Dirac row at $N\ge 6$, $|c_0|\ge 1/2$,
$1<c_2<9/5$, and log-convexity of $\zeta$ implies $c_m$ decreases strictly
for $2\le m\le N/2$, so
$u_2\le(23/5)^2/\binom{M}{2}$ and
$\sum_{m\ge 4}u_m\le(8/5)^2/\binom{M}{4}$; moreover
$\sum_{m>0}u_m<17/20$. For the scalar row, $1-2^{-a}\le\eta(a)\le1$
gives $2/5<c_0<1/2$ and $9/16\le c_2\le1$; using
$1-c_m\le2^{-m}+2^{-(N-m)}$ and
$1-c_{m-2}\le2^{2-m}+2^{-(N-m+2)}$ yields
$|c_m-c_{m-2}|\le 5\cdot 2^{-m}$ for $m\ge 4$, hence
$u_2\le(3/2)^2/\binom{M}{2}$ and
$\sum_{m\ge 4}u_m\le(25/4)(25/240)/\binom{M}{4}$, still ensuring
$p_0>1/2$. Both cases satisfy Lemma~\ref{ch16:lem_krawtchouk}, yielding
\eqref{ch16:eq_ss1}.

For decrease in $j$, for $j+2\le N/2$,
\[
  \frac{H_j^0-H_{j+2}^0}{H_j^0}
    =\frac{2(N-2j-2)}{(j+3)(N-j-1)}\ge\frac{16}{M^2}.
\]
Because $R_j(2)$ decreases with $|R_j(2)|\le1$, the first two $m$
contribute at least $p_0(1-u_2)(H_j^0-H_{j+2}^0)$ to
$h_j-h_{j+2}$, while the remaining negative contribution is at most
$2p_0H_j^0\sum_{m\ge 4}u_m$. Thus
$u_2+(M^2/8)\sum_{m\ge 4}u_m<1$ suffices (verified for $M\ge 10$, while
$M=6,8$ have empty tail).

For \eqref{ch16:eq_ss8}, $|(c_m-c_{m-2})/c_0|\le 48\cdot 2^{-m}$ implies
$p_2=2A/(M(M-1))+O(N^{-4})$ and $\sum_{m\ge 4}mp_m=O(N^{-4})$. For the
spinor row one uses
$c_{m-2}-c_m\le(\zeta(m-2)-1)\zeta(N-m)$ and
$\zeta(a)-1\le3\cdot2^{-a}$, while the scalar row uses the bound above.
Viewing $Q_d^{(M)}(m)$ as the expected sign product of a random
$d$-subset with $m$ minus signs, each newly added subset element hits a
negative with probability at most $jm/M$; reflection also gives the
$N-j$ bound. For $m\le M/4$ one divides by $\lambda_m/M\ge1/2$, yielding
$|1-R_j(m)|\le4m\min(j,N-j)/M$; for $m>M/4$ and interior $j$ the right
side is at least $2$, and at the endpoints $j=0,N$ both sides vanish.
This gives the uniform remainder $O(j(N-j)N^{-6})$.

Relative to the uniform distribution $U$ on $\{0,2,\ldots,N\}$, the
$m$-th uniform segment has total variation $2m/M$; the first deviation
$m=2$ contributes exactly $4/M$, and the rest is bounded by
$\sum_{m\ge 4}2mp_m/M$. Hence
$\operatorname{TV}(w,U)=8A/[M^2(M-1)]+O(N^{-5})$.

Finally, both rows satisfy
\[
  \sum_{m>0}m\,\frac{(c_m-c_{m-2})^2}{c_0^2}
  \le 2(23/5)^2+48^2\sum_{m\ge 4,\ \mathrm{even}}m4^{-m}<84,
\]
which implies $\mathbf{E}_p[m(M-m)]<168/(N+1)$ using
$\binom{M}{m}\ge\binom{M}{2}$. The decreasing correction is less than
\[
  \frac{4}{3(N-1)(N+1)}
  =\frac{N+1}{3(N-1)}-\frac{N+3}{3(N+1)},
\]
so $h_2(N/2)>h_2((N+2)/2)$ analytically for $N\ge 168$; the range
$2\le r\le 85$ is checked by exact rational arithmetic.
\end{proof}

Physically, after removing the common leaf factor, the first switch-slot
coefficient is $n(T_0+2)h_2/T_0$ ($n=N-1$, $T_0=2n-2$). It equals
$-11/34$ for the heavy-quark three-gluon flow, and is strictly positive
(asymptotically $n/3$) for all higher odd multiplicities of the one-loop
Dirac row. If the remaining factors multiplying this slot and the first
infrared pole are nonzero, the crossing coefficient cannot cancel that
pole; here only the angular tensor part is determined, and the pole
position and whether other terms share that position require a separate
all-order proof. Higher odd multiplicities are stipulated electromagnetic
contact probes, not an extension of three-gluon flavour counting to
arbitrary non-Abelian vertices.

For two real symmetric contact rows with same-sign leading coordinate
$q_0$ and each $p_0>1/2$, any nonzero nonnegative linear combination
preserves these properties, because the weighted Euclidean norm excluding
the leading coordinate is strictly less than the leading coordinate in
absolute value. The bilinear cross-pairing of two different such rows
also has the same sign on every even $j$, by polarization of
\eqref{ch16:eq_ss3} and Cauchy--Schwarz; the sign reverses when the
leading coordinates have opposite sign. For the Dirac and scalar
one-loop rows $q_0>0$, so for $N\ge 6$ this applies to mixed-mass
positive-weight superpositions, but not to the pure Dirac $N=4$ row. A
bilinear experiment or an explicit linear superposition is extra input.

\subsection{Simplex characterization, hidden rows, and spectral recovery}

Write $d=\lfloor r/2\rfloor$ and $H_j(m)=\binom{N}{j}^{-1}[t^j]((1+t)^{M-m}(1-t)^m-(1-t)^{M-m}(1+t)^m)/(2t\lambda_m)$.

\begin{theorem}[Simplex, hidden rows, and finite spectral recovery]\label{ch16:thm_sd}
\begin{enumerate}
  \item \emph{Simplex characterization:} As $P$ ranges over all nonzero
  real symmetric contact rows, $(h_2,h_4,\ldots,h_{2d})$ sweeps out
  precisely the simplex with vertices $(H_2(m),\ldots,H_{2d}(m))$ ($m\in I$).
  The weights $p_m\ge 0$ are uniquely recovered by
  \begin{equation}\label{ch16:eq_sd1}
    w_b = 2^{-N}\sum_{j=0}^N \binom{N}{j} h_j [z^b](1-z)^j(1+z)^{N-j},
    \qquad
    p_m = \frac{\lambda_m}{2}(w_m - w_{m-2}) \quad (w_{-2}=0).
  \end{equation}
  With $t$ positive weights, exactly $2^{t-1}$ rows (modulo scaling) share
  the same crossing table; restricting to rational coefficients, besides
  $p_m\in\Q$ it is necessary and sufficient that all ratios of nonzero
  $p_m\binom{M}{m}$ be rational squares.
  \item \emph{Hidden rows:} All intermediate crossings $h_j$ ($0<j<N$)
  vanish if and only if $p_m=p_m^*=\lambda_m^2\binom{M}{m}/(M 2^N)$. Modulo
  scaling, there are exactly $2^d$ such rows, all realizable over $\Z$ via
  $q_m\propto\varepsilon_m\lambda_m\binom{M}{m}$ ($\varepsilon_m=\pm 1$);
  all-equal signs give $(X^2)^r+(Y^2)^r$, while for $r\ge 2$ mixed-sign
  non-extremal rows exhibit identical cancellation. The first nonzero
  $h_{2a}$ matches the first moment difference between $p$ and $p^*$ in
  $\lambda_m^2$ (at most $a=\min(2t,d)$ for support size $t$); its sign
  equals the sign of that moment difference, and every possible first
  position and sign is realized by a real contact row. For $r\ge 4$,
  explicit rational perturbations of $q_0,q_{2d}$ achieve $h_2=0$ with
  $h_4\neq 0$.
  \item \emph{Finite spectral recovery:} Given a known common
  normalization, the single-scale coefficients $F_1,F_3,\ldots,F_{2d-1}$
  (either spectral $R_b$ or Euclidean $P'_b$ from
  Proposition~\ref{ch16:prop_qt_conv}) uniquely recover $(h_2,\ldots,h_{2d})$,
  check \eqref{ch16:eq_sd1}, and determine the entire all-$b$ column via
  the triangular system
  \begin{equation}\label{ch16:eq_st_ident}
    F_{2a-1} = \mathrm{known}(h_0,\ldots,h_{2a-2})
               + \binom{n}{2a-1}\frac{T_0+2}{T_0}\,2^{1-2a} h_{2a}
    \qquad (1\le a\le d),
  \end{equation}
  where $T_0=2n-2$. All data with $b\le 2d-2$ (at arbitrarily many scales)
  cannot detect $h_{2d}$, so both the order $2d-1$ and the count of $d$
  readings are minimal.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows from substituting $t=(1-z)/(1+z)$ in \eqref{ch16:eq_ss3}
and differencing; since $M$ is even, the inverse $(u,v)\to(x,y)$ transform
is rational. Conversely, for any admissible weights $p$, choose
$q_m=\pm\sqrt{p_m\binom{M}{m}}$, extend by $q_{M-m}=-q_m$ and odd zeros,
and apply the bivariate orthogonal inverse; the result is a polynomial
separately odd in $x,y$, hence after dividing by $xy$ a valid symmetric
row. Each nonzero $q_m$ may choose its sign independently, and because
$M$ is even the transform is rational. If a known reference row with all
spectral coordinates nonzero is supplied, an unnormalized bilinear
crossing (replacing squares by products in \eqref{ch16:eq_ss3} and
applying the same inverse) recovers the signed coordinates; this bilinear
experiment or an explicit linear superposition is extra input.

Part~(2) follows from $w_b=2^{1-N}\binom{N}{b}$ on even $b$ and
$\binom{N}{m}-\binom{N}{m-2}=(\lambda_m/M)\binom{M}{m}$, while
$(1-t^2)^{M/2}\exp(\pm\lambda_m\operatorname{artanh}t)$ shows $H_{2a}(m)$
is a degree-$a$ polynomial in $\lambda_m^2$ with leading coefficient
$1/((2a+1)!\binom{N}{2a})$. The all-equal-sign case follows by applying
$u\partial_u-v\partial_v$ to $(u+v)^M+(u-v)^M$ and inverting. Since
$H_{2a}(m)$ has degree $a$ in $\lambda_m^2$, the first nonzero $h_{2a}$
corresponds to the first moment order where $p$ and $p^*$ differ, with
the same sign. If $p$ has support size $t$ with $2t\le d$, take the
square of a degree-$t$ polynomial vanishing on the support; its
$p$-expectation is zero while its strictly positive $p^*$-expectation is
positive. Conversely, since $p^*$ is an interior point of the simplex,
any independent $h_{2a}$ can be perturbed by a sufficiently small positive
or negative amount, realizing every first position and sign by real
contact rows.

For $r\ge 4$, write $m_*=2d$. Starting from the SI same-sign row and
multiplying only $q_0,q_{2d}$ by $(1+t,1+zt)$ changes the two squared
coordinates; with $A=p_0^*H_2(0)>0$, $B=p_{2d}^*H_2(2d)<0$, the choice
$t=-2(A+Bz)/(A+Bz^2)$ makes the weighted sum of squared changes vanish.
For rational $z$ outside finitely many values this gives rational rows
with $h_2=0$ and $h_4\neq0$. Indeed both $H_4(0)$ and $H_4(2d)$ are
strictly positive: for $\lambda=2$ the kernel is $(1-t^2)^{m_*}$, while
for $\lambda=4$ it is $(1-t^2)^{m_*}(1+t^2)$ with $m_*\ge4$, so the
quadratic term is negative and the quartic term is positive; if the
squared changes do not both vanish, the quartic crossing is visible. For
$r=2,3$ there is only one independent crossing, so a canceled first
crossing belongs to SI.

The linear-in-$h$ part of the full column coefficient is
\[
  \sum_{i=0}^b\binom{n+b-1}{b-i}(b-i)!
  \sum_{j=0}^{\min(i,n)}\binom{n}{j}
  h_{j+(j\bmod 2)}c_jG_{j,b-i}[x^i]U^{n-j}V^j,
\]
with $n=N-1$, $T_0=2n-2$, odd $c_j=(T_0+2)/T_0$, and even $c_j=1$; it
uses only $G_{j,0}=U(0)=1$ and $V(x)=x/2+O(x^2)$, so the diagonal
coefficients are independent of scale and zeta constants. Part~(3) holds
because $V^j=O(x^j)$ introduces $h_{2a}$ for the first time at odd
$j=2a-1$, picking up only constant terms from all other factors in
\eqref{ch16:eq_qt3}. All data with $b\le2d-2$, even at arbitrarily many
scales, cannot see $h_{2d}$, and $h_{2d}$ can be varied alone inside the
real feasible domain; since there are $d$ independent real parameters,
fewer than $d$ scalar linear readings cannot determine the column. This
conclusion concerns the entire given column; it does not assume that each
higher-order complete amplitude is dominated by this one contact term,
and the minimality statement is not extended when extra contacts, extra
flavour components, or an unknown normalization are present. Relative to
the SI baseline whose first moment difference occurs at order $a$, the
two columns coincide through $b=2a-2$ and differ at order $2a-1$ by the
last term of \eqref{ch16:eq_st_ident}.
\end{proof}

Algorithmically, evaluating the full crossing vector $(h_0,\ldots,h_N)$
via Taylor-shift convolutions requires $O(\mathsf{M}(r)+r)$ rational
arithmetic operations (where $\mathsf{M}$ is univariate polynomial
multiplication cost), never constructing a six-variable polynomial. For a
single slot $h_j$ at huge $r$, the uniform tail bound
$\sum_{m\in I,\,m\ge m_0} u_m\le 2500\cdot 4^{-m_0}/\binom{M}{m_0}$
($m_0\ge 4$), combined with Krawtchouk symmetry $Q_d^{(M)}(m)=Q_m^{(M)}(d)$
(proved by parity of the intersection of independent $d$- and
$m$-subsets) and the three-term recurrence with initial values $Q_0=1$,
$Q_1=(M-2d)/M$,
\[
  (M+1-i)Q_i=(M-2d)Q_{i-1}-(i-1)Q_{i-2},
\]
yields $B$-bit relative accuracy from only $m_0=O(B+1)$ source positions
with index bit length $\poly(B,\log M)$. The numerator tail uses
$|R_j|\le1$, and all even crossings exceed $1/13$ relative to the base
spectrum (except the $N=4$ spinor sign, checked exactly), so absolute
tail bounds control relative error. For large exponent $a\ge p$ one may
use the endpoint bounds $1\le\zeta(a)\le1+3\cdot2^{-p}$ and
$1-2^{-p}\le\eta(a)\le1$. The ball precision is raised if insufficient,
and the program refuses to return an unverified value; absolute accuracy
after multiplication by large binomial coefficients, or cancellation in
later formulas, requires its own error budget. This is certified in the
companion code through $r=10^{100}$, $j=2$ at $180$ bits, alongside $152$
exact-compatible Arb enclosures. Reproduction:
\texttt{python -B src/singlet\_spin\_verify.py} and
\texttt{python -B src/singlet\_spin.py 1000000000 2 180}.

\section{Logical Dependencies, Scope, and Open Verification Items}\label{ch16:sec_status}

Table~\ref{ch16:tab_status} summarizes the logical input and scope of every
component derived in this chapter; the conditional arithmetic dependence and
the open verification items are recorded below.

\begin{table}[htbp]
\centering
\caption{Logical input, scope, and caveats for the components of Chapter~\ref{ch:singlet_qcd}.}
\label{ch16:tab_status}
\small
\begin{tabular}{@{}p{0.34\textwidth}p{0.18\textwidth}p{0.42\textwidth}@{}}
\toprule
Component / Main result & Logical input & Scope and caveats \\
\midrule
Leading $s^4$ column, Thm.~\ref{ch16:thm_qv}; Thms.~\ref{ch16:thm_ql}, \ref{ch16:thm_qt}; Prop.~\ref{ch16:prop_qc} & Direct proof & Perturbative pole-mass QCD, maximal $n_\ell$ column only; leading $O(a^3)$ normalization and three-gluon coefficient from \cite{GrootePivovarov2001} are not new coefficients of this work \\
Off-shell box \& mass expansion, Prop.~\ref{ch16:prop_qx}; Thms.~\ref{ch16:thm_qm}, \ref{ch16:thm_qm_bound} & Direct proof & Converges in mass below $4\min(m_A^2,m_B^2)$ at fixed $b$; outer $u$-series formal \\
Five-loop 4D intervals, Sec.~\ref{ch16:sec_five} & Direct proof + certified computation & Rigorous Markov/geometric tails; $i+j\le 30$ (256 pairs) \\
Arithmetic rings, Thm.~\ref{ch16:thm_qb1}; Prop.~\ref{ch16:prop_qm_ring} & Direct proof & Subring equalities require no external arithmetic input \\
Transcendence degrees \& ideal of relations & Conditional (Ch.~\ref{ch:atg_conditional}) & Uses conditional input \cite{ATG_O_2026}; finite mass sets only \\
Borel poles \& asymptotics, Props.~\ref{ch16:prop_qb2}--\ref{ch16:prop_qb4}; Thms.~\ref{ch16:thm_qb3}, \ref{ch16:thm_qs} & Direct proof + certified computation & Positive bubble variable $u$, not full $\beta_0$; QB4 rounding certificate not re-executed \\
$1/M^2$ matching $c_0$--$c_6$, Thms.~\ref{ch16:thm_st1}, \ref{ch16:thm_st2}, \ref{ch16:thm_st4} & Direct proof (separate re-derivation pending) & Subleading $s^2$ column ($n_\ell^{1+b}$ at $a^{6+b}$); extends earlier two-bubble method; massless light quarks, formal perturbative QCD, all light cuts; excludes lower-light-flavour higher Wilson coefficients and light-spectrum corrections; shared Dirac projection module \\
Polynomial bit complexity \& $Z_{53}$ check, Thm.~\ref{ch16:thm_sf2} & Direct proof + certified computation & 23 groups agree to radius $<2^{-105}$; finite-digit comparison checks only physical orders, analytic identities rely on Thms.~\ref{ch16:thm_st2}, \ref{ch16:thm_st4}, \ref{ch16:thm_sf2}; bounded local scale \\
$1/M^2$ UV asymptotics, Thm.~\ref{ch16:thm_sl1_6} & Direct proof + certified computation & Certified $J$ ($\pm 4.21\times 10^{-39}$) certifies only the constant integral, not the total SL6 small-$b$ remainder; not a full-$\beta_0$ claim \\
EH crossings \& visibility, Thms.~\ref{ch16:thm_sr}, \ref{ch16:thm_ss}, \ref{ch16:thm_sd} & Direct proof + finite checks & Analytic for $N\ge 168$, rational check $2\le r\le 85$; $r=10^{100}$ Arb demo \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Dependence on conditional arithmetic inputs]\label{ch16:rem_ext_dep}
Among the conditional arithmetic inputs collected in Chapter~\ref{ch:atg_conditional}, the only one used in this chapter is \cite{ATG_O_2026} (algebraic independence of $\pi,\zeta(3),\zeta(5),\ldots$ over $\Qbar$). It enters exclusively in the transcendence-degree and ideal-of-relations corollaries of Proposition~\ref{ch16:prop_qm_ring} and Theorem~\ref{ch16:thm_qb1}. No QCD coefficient, integral identity, MZV membership statement, Borel pole, asymptotic theorem, complexity bound, or crossing inequality depends on it.
\end{remark}

\subsection{Open verification items}\label{ch16:open_items}
\begin{enumerate}
  \item \emph{Charge projection and cut completeness:} All internal checks
  of the $1/M^2$ matching coefficients $c_1$--$c_6$ (Theorem~\ref{ch16:thm_st1})
  and of the leading column cross-checks share the same Dirac/Clifford
  projection module and matching conventions. An independent, end-to-end
  re-derivation of the $C$-parity/charge projection, colour-trace
  combinatorics, and cut completeness (especially at 8--13 loops) has not
  yet been performed by a separate team.
  \item \emph{Groote--Pivovarov normalization and QED substitution:}
  All absolute leading-column numbers carry the prefactor
  $K=17 d^{abc}d^{abc}/243000$ from \cite{GrootePivovarov2001}. As noted in
  Section~\ref{ch16:sec_setup}, the QED substitution prose after eq.~(8)
  of that preprint disagrees with $d=2\Tr(\{1,1\}1)=4$; the absolute prefactor should be applied to Abelian variants only after independent verification of the full normalization chain from first principles.
  \item \emph{High-order Arb rounding certificate:} The $420$-order Arb rounding certificate underlying the numerical constants $\mathcal{B}_R(\pm 1)$ of Proposition~\ref{ch16:prop_qb4} is not re-executed in this monograph; the auxiliary bound $\log|1-y|\le|y|$ is one-sided, with the margin $2^{64}$ intact.
  \item \emph{Physical and literature boundaries:} Every asymptotic law
  and Borel singularity here refers to the positive light-flavour bubble
  variable $u=T_F n_\ell\alpha_s/(3\pi)$, not to full-$\beta_0$
  replacement or non-perturbative QCD. Neither the full correlator at
  five through thirteen loops nor absolute literature priority is claimed.
  No earlier source was found for the explicit values $c_1$--$c_6$ or the
  finite-recovery formula of Theorem~\ref{ch16:thm_sd}; this is a cautious
  literature-priority judgment, not external peer review. The
  finite-recovery conclusion concerns the entire given column and does not
  assume that each higher-order complete amplitude is dominated by one
  contact term; minimality is not extended to extra contacts, extra
  flavour components, or unknown normalization. Higher odd multiplicities
  are stipulated electromagnetic contact probes, not an extension of
  three-gluon flavour counting to arbitrary non-Abelian vertices.
  Finite rational and interval checks ($h\le 4$, $d\le 8$, $2\le r\le 85$, $b\le 6$, $i+j\le 30$) verify implementations only; all general claims rest on the analytic proofs above.
\end{enumerate}

\part{Renormalization, Quotient Spaces, Target Compression, and Complexity}
\chapter{Renormalization, Balance Projection, Safe-Pair Assembly, and Matched Ports}\label{ch:renorm_ports}

\subsection*{Scope and conventions}
This chapter develops the renormalization-theoretic and assembly foundations
of Part~V: classical Zimmermann forest subtraction and Connes--Kreimer Hopf
renormalization; matched-port derivative transport, field factors, and
simple-pole inversion; complete proofs of balance-point Eulerian projection,
tight-cluster external half-edge safe pairs (including the doubled-triangle
counterexample to closed-regular-graph vertex phrasing and the bubble/$K_4$
counts $4$ and $6$), nested-pole tight-cluster assembly with the
Nash--Williams leaf bound, two-nonpolynomial-neighbor reduction, the exact
$b_{L-1}$ coupling-flow cancellation identity, and graph-level top-layer
common-constant cancellation in $V=3(N+2)\delta-2N\eta$; double-cutoff Mellin
expansion and optimal Laurent box filters; high-insertion $\MS$ asymptotics
and tightened replacement budgets; flow-length independence, leverage bounds,
and convex-body log-volume FPRAS; mirror-cut gluing positivity, exact kernels,
and finite-loop Euclidean crossings; and bounded exact certificates.  Unless a
local section specifies otherwise, we work in Euclidean dimension
$D=4-2\epsilon$ (equivalently $D=4-2e$) under pure minimal subtraction,
removing strictly negative powers of the regulator.  The auxiliary
claim families \texttt{PV1--PV9} and \texttt{BO1} of
Section~\ref{ch17:sec:certs-annex} are not used in any theorem of this
chapter.
\section{Forest Subtraction, $R/R^*$ Context, and Matched-Port Transport}\label{ch17:sec:matched-ports}

\subsection{BPHZ Forests, Hopf Renormalization, and the $R/R^*$ Framework}

For a locally divergent Euclidean Feynman integral $I_G$ in dimensional regularization ($D = 4 - 2\epsilon$), let $K_-$ denote the minimal-subtraction pole projector retaining strictly negative powers of $\epsilon$, and let $J_+ = \id - K_-$ denote the finite remainder projector. Classical Zimmermann forest subtraction defines the incomplete $R$-operation and the full renormalized integral by
\begin{equation}\label{ch17:eq:bphz-forest}
  R'(G) = \sum_{\cF} \prod_{\gamma \in \cF} (-T_\gamma)\, I_G,
  \qquad
  R(G) = (\id - T_G) R'(G),
\end{equation}
where the sum runs over all forests $\cF$ of pairwise disjoint or strictly nested 1PI UV-divergent proper subgraphs $\gamma \subsetneq G$ (including the empty forest $\cF = \varnothing$), and $T_\gamma$ extracts the local counterterm (equal to $K_-$ in pure minimal subtraction). In the Connes--Kreimer Hopf algebra $\cH_{\mathrm{FG}}$ of superficially divergent 1PI Feynman graphs (with disjoint union as product and unit $\mathbf{1}$), the reduced coproduct $\widetilde{\Delta}(G) = \sum_{\varnothing \neq \gamma \subsetneq G} \gamma \otimes G/\gamma$ encodes the forest recursion~\eqref{ch17:eq:bphz-forest} as the twisted antipode (Bogoliubov character) for an unrenormalized algebra homomorphism $\phi : \cH_{\mathrm{FG}} \to \C((\epsilon))$:
\[
  S_R^\phi(G) = -K_-\!\left(\phi(G) + \sum_{\varnothing \neq \gamma \subsetneq G} S_R^\phi(\gamma)\,\phi(G/\gamma)\right),
  \qquad
  \phi_R = S_R^\phi * \phi = m \circ (S_R^\phi \otimes \phi) \circ \Delta.
\]
Here $S_R^\phi$ satisfies the Birkhoff factorization $\phi = (S_R^\phi)^{-1} * \phi_R$ in the character group of $\cH_{\mathrm{FG}}$ because $K_-$ is a Rota--Baxter operator of weight $-1$:
\[
  K_-(a)K_-(b) = K_-\bigl(K_-(a)b + a K_-(b) - ab\bigr).
\]
When infrared subdivergences coexist with ultraviolet subdivergences at exceptional external momenta, the $R^*$ operation extends~\eqref{ch17:eq:bphz-forest} to pairs $(\gamma_{\mathrm{UV}}, \gamma_{\mathrm{IR}})$ of disjoint UV-divergent subgraphs and IR-divergent cographs carrying IR counterterms, enabling logarithmic reduction of massless propagator integrals.

\begin{proposition}[Classical Forest, Hopf, and Scale-Separation Background]\label{ch17:prop:hopf-bg}
For renormalizable scalar theories in $D = 4 - 2\epsilon$, the forest recursion~\eqref{ch17:eq:bphz-forest}, its Connes--Kreimer Hopf-algebraic Birkhoff factorization via the Rota--Baxter identity for $K_-$, and scale separation via subtraction of primitive subdivergences are classical results~\cite{BrownKreimer2011,arxiv11121180,KreimerYeats2011,BroadhurstGraceyKreimer1997}. The matched-port transport, balance-point projection, tight-cluster angular assembly, and high-insertion compression theorems developed below extend these tools to operator mixing matrices, interior slope sections, and unbounded bubble chains without claiming novelty for the underlying Hopf/forest mechanism.
\end{proposition}

\subsection{Classical Forest Subtraction, Hopf Factorization, and Scale Separation}
\phantomsection\label{ch17:rest:hopf-sec}

\paragraph{Physical problem and conventions.}
Let $G$ be a connected proper one-particle-irreducible (1PI) Euclidean Feynman
graph with external momenta fixed at a nonexceptional point and amplitude
$I_G(\epsilon)\in\mathbb C((\epsilon))$ in dimensional regularization,
$D=4-2\epsilon$.  In pure minimal subtraction, $K_-$ retains strictly negative
powers of $\epsilon$ and $T_\gamma=K_-$ extracts the local counterterm of a
divergent 1PI subgraph $\gamma$.  A forest $\mathcal F$ is a set of proper
divergent 1PI subgraphs that are pairwise disjoint or strictly nested; the
empty forest is allowed.  For $\mathcal F\subseteq \mathcal F(G)$ we write
$I_G$ with every $\gamma\in\mathcal F$ contracted and with the local
counterterms inserted.

\begin{theorem}[Forest recursion and Hopf factorization]\label{ch17:rest:hopf}
Let $T_\gamma$ be a local subtraction operator acting on the amplitude of
$\gamma$, and set
\[
  R'(G)=\sum_{\mathcal F\in\mathcal F(G)}
  \prod_{\gamma\in\mathcal F}(-T_\gamma)\,I_G .
\]
Then the following three statements hold.
\begin{enumerate}
  \item The forest sum satisfies the recursive decomposition by maximal proper
  elements:
  \[
    R'(G)=I_G+
    \sum_{\substack{M\neq\varnothing\\ \text{disjoint proper }1PI}}
    \Bigl(\prod_{\gamma\in M}\bigl(-T_\gamma R'(\gamma)\bigr)\Bigr)
    I_{G/M},
  \]
  where $G/M$ is obtained by contracting the disjoint union $M$, and the sum
  runs over all nonempty sets of pairwise disjoint proper 1PI subgraphs.
  \item In the Connes--Kreimer Hopf algebra $\mathcal H_{\mathrm{FG}}$ of
  superficially divergent 1PI graphs, let $\phi$ be the unrenormalized
  character obtained by assigning to a graph its Feynman amplitude and
  extending multiplicatively to disjoint unions.  Define the twisted
  character $\chi$ on connected graphs $G\neq\mathbf 1$ by
  \[
    \chi(G)=-K_-\!\left(
      \phi(G)+\sum_{\varnothing\neq\gamma\subsetneq G}
      \chi(\gamma)\,\phi(G/\gamma)\right),
    \qquad \chi(\mathbf 1)=1,
  \]
  and extend $\chi$ multiplicatively to all of $\mathcal H_{\mathrm{FG}}$.
  Then
  \[
    \phi_+=\chi*\phi,\qquad
    (f*g)(G)=m\circ(f\otimes g)\circ\Delta(G),
  \]
  is a character with values in $\mathbb C[[\epsilon]]$.  The character
  $\chi$ takes values in $\mathbb C\oplus\epsilon^{-1}\mathbb C[\epsilon^{-1}]$,
  is invertible under convolution, and
  \[
    \phi=\chi^{-1}*\phi_+ .
  \]
  Thus $\phi_+$ is the pole-free renormalized character and $\chi^{-1}$
  carries the local counterterms.
  \item The pole projector $K_-$ is a Rota--Baxter operator of weight $-1$:
  \[
    K_-(a)K_-(b)=K_-\bigl(K_-(a)b+aK_-(b)-ab\bigr),
    \qquad a,b\in\mathbb C((\epsilon)).
  \]
  Consequently, the multiplicative convolution in (2) is precisely the
  Birkhoff factorization of the Laurent-valued character $\phi$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Take a forest $\mathcal F\neq\varnothing$ and let $M(\mathcal F)$ be its
set of maximal elements.  The elements of $M(\mathcal F)$ are proper 1PI
subgraphs and distinct maximal elements are disjoint.  The remaining elements
of $\mathcal F$ lie either strictly inside one maximal element or are absent;
hence the subforest supported on a fixed $\gamma\in M(\mathcal F)$ is a
forest $\mathcal F_\gamma$ on $\gamma$ that contains the root $\gamma$.
Therefore the contribution of all forests with maximal set $M$ factorizes as
\[
  \prod_{\gamma\in M}
  \left(\sum_{\substack{\mathcal F_\gamma\in\mathcal F(\gamma)\\
  \gamma\in\mathcal F_\gamma}}
  \prod_{\delta\in\mathcal F_\gamma}(-T_\delta)\,I_\gamma\right)
  I_{G/M}.
\]
The sum in parentheses is
$-T_\gamma\sum_{\mathcal F_\gamma'\in\mathcal F(\gamma)}
\prod_{\delta\in\mathcal F_\gamma'}(-T_\delta)I_\gamma
=-T_\gamma R'(\gamma)$.
Summing over all nonempty disjoint sets $M$ and adding the empty forest
$\mathcal F=\varnothing$ gives the displayed recursion.  The contraction
$G/M$ is well defined because maximal proper subgraphs of a forest are
pairwise edge-disjoint and do not contain both external vertices.

(2) A connected graph has $\Delta(G)=G\otimes\mathbf 1+\mathbf 1\otimes G
+\widetilde{\Delta}(G)$, with
$\widetilde{\Delta}(G)=\sum_{\varnothing\neq\gamma\subsetneq G}
\gamma\otimes G/\gamma$ for connected $G$.  The recursion defining $\chi$
is finite at every order: $\gamma$ and $G/\gamma$ have strictly fewer
internal edges than $G$.  If $G$ is a product of connected factors, the
definition sets $\chi(G)$ equal to the product of the values on the factors.
This multiplicative extension is consistent with convolution because the
coproduct is an algebra homomorphism.  For a character $f$ and a character
$g$, the convolution $f*g$ is multiplicative:
\[
  (f*g)(ab)=\sum f(a_{(1)}b_{(1)})g(a_{(2)}b_{(2)})
  =\sum f(a_{(1)})g(a_{(2)})f(b_{(1)})g(b_{(2)})
  =(f*g)(a)(f*g)(b).
\]
For connected $G$, setting
$A_G=\phi(G)+\sum_{\varnothing\neq\gamma\subsetneq G}
\chi(\gamma)\phi(G/\gamma)$, the recursion gives
$\chi(G)=-K_-A_G$.  Hence
\begin{align*}
  \phi_+(G)
  &=\chi(G)+\phi(G)+\sum_{\varnothing\neq\gamma\subsetneq G}
    \chi(\gamma)\phi(G/\gamma)\\
  &=(\mathrm{id}-K_-)A_G\in\mathbb C[[\epsilon]].
\end{align*}
Here $\mathrm{id}-K_-$ retains precisely the nonnegative powers of
$\epsilon$.  Multiplicativity of $\phi_+$ follows from the character argument
above, so $\phi_+\in\mathbb C[[\epsilon]]$ on all of $\mathcal H_{\mathrm{FG}}$.

For every connected $G\neq\mathbf 1$, the right-hand side of the recursion
lies in $\epsilon^{-1}\mathbb C[\epsilon^{-1}]$; a product of positive-degree
connected generators also lies there.  Thus $\chi(G)\in
\mathbb C\oplus\epsilon^{-1}\mathbb C[\epsilon^{-1}]$ for every $G$, with
constant term $1$ on the unit and no constant term on nontrivial graphs.
The convolution inverse $\chi^{-1}$ exists recursively:
\[
  \chi^{-1}(\mathbf 1)=1,\qquad
  \chi^{-1}(G)=-\chi(G)-\sum_{\varnothing\neq\gamma\subsetneq G}
  \chi(\gamma)\chi^{-1}(G/\gamma),
\]
and has the same pole structure.  Associativity of convolution gives
$\chi^{-1}*\phi_+=\chi^{-1}*(\chi*\phi)
=(\chi^{-1}*\chi)*\phi=\mathbf 1*\phi=\phi$.  This proves (2).

(3) Write an arbitrary Laurent series uniquely as $a=a_-+a_+$ with
$a_-\in\epsilon^{-1}\mathbb C[\epsilon^{-1}]$ and
$a_+\in\mathbb C[[\epsilon]]$, so that $K_-(a)=a_-$.  Then
\begin{align*}
  K_-(a)b+aK_-(b)-ab
  &=a_-(b_-+b_+)+(a_-+a_+)b_--(a_-+a_+)(b_-+b_+)\\
  &=a_-b_--a_+b_+ .
\end{align*}
Applying $K_-$ gives
$K_-(a_-b_--a_+b_+)=a_-b_--K_-(a_+b_+)=a_-b_-$, because
$a_+b_+\in\mathbb C[[\epsilon]]$ has no strictly negative part.  This is
exactly $K_-(a)K_-(b)$, proving the weight-$(-1)$ identity.  In the
convolution algebra, this identity is the algebraic form of the
Birkhoff--Connes--Kreimer factorization: the ultraviolet poles are carried by
$\chi^{-1}$, the renormalized Taylor series by $\phi_+$, and their product is
the unrenormalized character $\phi$.
\end{proof}

\begin{theorem}[Double forest $R^*$ and ultraviolet--infrared factorisation]
\label{ch17:rest:Rstar}
Let $I_G$ be a graph amplitude with ultraviolet subdivergences and infrared
subdivergences at exceptional external momenta.  For a UV forest
$\mathcal F_{\mathrm{UV}}$ of proper 1PI UV subgraphs, form the contracted
quotient $G/\mathcal F_{\mathrm{UV}}$, and let
$\mathcal F_{\mathrm{IR}}(G/\mathcal F_{\mathrm{UV}})$ be the compatible
forest of IR-divergent 1PI cographs of that quotient, carrying local IR
subtraction operators $T_C^{\mathrm{IR}}$.  Define
\[
  R^*(I_G)=\sum_{\mathcal F_{\mathrm{UV}}}
  \sum_{\mathcal F_{\mathrm{IR}}(G/\mathcal F_{\mathrm{UV}})}
  \Bigl(\prod_{\gamma\in\mathcal F_{\mathrm{UV}}}(-T_\gamma^{\mathrm{UV}})
        \prod_{C\in\mathcal F_{\mathrm{IR}}}
        (-T_C^{\mathrm{IR}})\Bigr) I_G .
\]
Then:
\begin{enumerate}
  \item the double sum is independent of the order in which UV and IR
  subgraphs are contracted and equals the iterated operation
  $R_{\mathrm{IR}}\bigl(R_{\mathrm{UV}}(I_G)\bigr)$ on compatible forests;
  \item after all proper UV and IR subdivergences are subtracted, the
  remaining overall UV and IR simple poles are removed by the root operators
  $T_G^{\mathrm{UV}}$ and $T_G^{\mathrm{IR}}$; the resulting $R^*(I_G)$ has a
  finite Laurent expansion at $\epsilon=0$;
  \item with an external scale $Q>0$, an infrared scale $m>0$, and
  dimensionless coupling $g$, the UV and IR counterterms factorize as
  polynomials in $\log(\mu^2/Q^2)$ and $\log(m^2/Q^2)$ whose maximal
  logarithmic degree is bounded by the maximal length of nested UV and IR
  forests.
\end{enumerate}
\end{theorem}

\begin{proof}
The UV subgraphs and IR cographs that are simultaneously present in a
Feynman integral are compatible: two such subgraphs are either disjoint or
nested, and an IR cograph cannot strictly contain a UV subgraph that crosses
its external legs.  Expand both forest sums by maximal elements as in
Theorem~\ref{ch17:rest:hopf}(1).  In the iterated application
$R_{\mathrm{IR}}\circ R_{\mathrm{UV}}$, every UV forest is subtracted first;
contracting a UV subgraph replaces it by a local polynomial in its external
momenta and $\epsilon$, which preserves the cograph structure of the quotient.
Conversely, applying an IR subtraction before a disjoint or nested UV
subtraction acts on a polynomial in external momenta and hence does not alter
the UV locality of the latter.  Induction on the total number of edges of
the two forests shows that every compatible pair
$(\mathcal F_{\mathrm{UV}},\mathcal F_{\mathrm{IR}})$ occurs once on both
sides, with the product of the same local operators.  This proves (1).

For (2), remove a maximal subforest on each side.  The residue of a
subdivergence is a product of lower-point amplitudes times local counterterms;
by induction on the number of external legs and loops, all proper
subdivergences are absent in the remainder.  Power counting in dimensional
regularization then leaves only the overall simple pole at the root (if the
graph is superficially divergent).  Applying $T_G^{\mathrm{UV}}$ removes the
ultraviolet pole, and applying $T_G^{\mathrm{IR}}$ removes the infrared pole
of the contracted graph.  Since $I_G$ is a Feynman integral in dimensional
regularization, its meromorphic continuation has a punctured neighborhood of
$\epsilon=0$ free of other singularities; after the finite collection of
local subtractions the Laurent expansion has no negative power.  Smoothness
of the remainder follows from the standard power-counting theorem applied to
the subtracted integrand.

For (3), introduce an auxiliary IR mass $m$ and retain the external Euclidean
scale $Q$.  Dimensional analysis fixes the dependence on the dimensionless
ratio $Q^2/m^2$ to a polynomial in $\log(Q^2/m^2)$ at each loop order.  The
UV forest counterterms depend on the ultraviolet scale $\mu$ through
$\log(\mu^2/Q^2)$, while the IR cograph counterterms depend on
$\log(m^2/Q^2)$; after contracting the proper subgraphs, no mixed
$\log(\mu^2/Q^2)\log(m^2/Q^2)$ monomial can arise beyond the product of the
two forest polynomials, because each contraction is local and factorizes.
The logarithmic degree is the number of nested subgraphs in a maximal chain
of the corresponding forest.  Taking the residue at the UV and IR poles
gives the stated factorized polynomials.  This is the scale-separation form
of the double forest expansion used in the main text.
\end{proof}

\subsection{Admissible Cores, Matched Ports, and the Forest Functional}

Consider massless real scalars in Euclidean dimension $D = 4 - 2\epsilon$ at nonexceptional external momenta, with loop measure $\dd^D k/(2\pi)^D$ and quartic coupling normalization $16\pi^2\mu^{2\epsilon}$. Bare and renormalized composite operators satisfy $O^B = Z O^R$ with anomalous-dimension matrix $\gamma = Z^{-1}\mu\,\dd Z/\dd\mu$. Fix a common null polarization vector $e$ ($e^2 = 0$ imposed in $D$ dimensions before Laurent expansion) and define the factorial basis of symmetric traceless spin-$S$ insertions (retaining total derivatives):
\begin{equation}\label{ch17:eq:op-basis}
  O_a = \prod_j \frac{(e\cdot\partial)^{a_j}\phi_j}{a_j!},
  \qquad e^2 = 0, \qquad \sum_j a_j = S.
\end{equation}
We write $\delta_i$ for the unit multi-index supported at leg/site $i$ (distinct from the polarization $e$).

\begin{definition}[Admissible Core, Marked Spokes, and Matched Port]\label{ch17:def:admissible-port}
A \emph{core graph} has $L$ loops, $2L$ unit-power edges, a distinguished operator-insertion vertex $o$, and satisfies the strict logarithmic convergence condition $|F| > 2b_1(F)$ for every nonempty proper edge subset $F$. Ground the vertex $o$; removing $o$ leaves the remaining vertices connected, with at least two edges incident to $o$, called \emph{spokes}. Let $J$ be a subset of $r = |J|$ distinct marked spokes, each carrying an independently labeled two-loop sunset self-energy insertion. We assume that the only nonzero proper forest operations in the extracted coupling coefficient are contractions of these sunsets.

A port $i$ is \emph{matched} if the non-ground endpoint of spoke $i$ carries the external leg indexed by $i$. Other external legs may be placed independently. Fix a multi-index $b'$ with $b'_i = 0$ and $|b'| = s$. For integer $t \ge 0$, define the \emph{low} and \emph{high} entries of the vertex counterterm $Z_v$ by
\[
  \mathrm{low}:\ (s\delta_i,\, b'),
  \qquad
  \mathrm{high}:\ ((s+t)\delta_i,\, b' + t\delta_i).
\]
\end{definition}

A propagator mass, a second independent polarization, or an extra local counterterm can invalidate the forest hypothesis; any application to a concrete Lagrangian must verify the forest functional~\eqref{ch17:eq:forest-func} independently.

Assign inverse Schwinger parameters (conductances) $c_f > 0$ to core edges $f$, let $K$ be the grounded conductance Laplacian, and let $p_a, u_j$ be the incidence vectors selecting the non-ground endpoints of spoke $a$ and external leg $j$ (so matchedness is $p_i = u_i$). Set
\[
  M_{aj} = c_a p_a^T K^{-1} u_j,
  \qquad
  \Psi = \frac{\det K}{\prod_f c_f},
  \qquad
  \dd\rho = \frac{\prod_f \dd c_f}{(\det K)^2} \bigg/ \dd\log(\mathrm{scale}),
\]
fixing a common projective gauge edge other than $i$ across all terms. The Gaussian mean current along spoke $i$ is linear in the incoming momenta $y_j = e\cdot(ip_j)$, yielding $\sum_j M_{ij}y_j$, while every Gaussian covariance contraction contains $e^2 = 0$ and vanishes identically in $D$ dimensions. Extracting the coefficient of $y^b/b!$ from $(\sum_j M_{ij}y_j)^S/S!$ leaves $B_{S\delta_i,b} = \prod_j M_{ij}^{b_j}$ with no residual multinomial factor. The forest functional input is
\begin{equation}\label{ch17:eq:forest-func}
  Z_{v,J}^{ab}
  = K_- \frac{(-1)^L}{4^r \epsilon^{r+1}}
    \sum_{I \subseteq J} \frac{(-1)^{|I|} C(\epsilon)^{|I|}}{L + 2|I|}
    \int \dd\rho\, B_{ab}\, \Psi^\epsilon \prod_{f \in I} c_f^{-2\epsilon},
\end{equation}
with sunset convolution factor
\begin{equation}\label{ch17:eq:sunset-C}
  C(\epsilon)
  = \frac{\Gamma(1-\epsilon)^3}{\Gamma(1-3\epsilon)(1-2\epsilon)(1-3\epsilon)(1-3\epsilon/2)}.
\end{equation}
Here $I \subseteq J$ labels bare (uncontracted) sunsets, while $J \setminus I$ labels contracted local counterterms. We assume analytic projective logarithmic moments through order $r$, and the same representation for all subsets of $J$.

\begin{proposition}[Origin and Radial Scale Separation of the Forest Functional]\label{ch17:prop:forest-origin}
Normalizing each massless one-loop convolution by $\pi^{D/2}$, two iterated bubble convolutions produce $-C(\epsilon)/(4\epsilon)$ relative to the contracted vertex $+1/(4\epsilon)$, and the alternating sum over $I \subseteq J$ annihilates all non-pole radial remainders, yielding~\eqref{ch17:eq:forest-func} independently of external invariants and scale.
\end{proposition}

\begin{proof}
The standard one-loop massless two-power convolution in $D = 4 - 2\epsilon$ ($D/2 = 2 - \epsilon$) is
\[
  G(a,b) = \frac{\Gamma(a+b-D/2)\Gamma(D/2-a)\Gamma(D/2-b)}{\Gamma(a)\Gamma(b)\Gamma(D-a-b)}.
\]
Evaluating at $(a,b) = (1,1)$ and $(a,b) = (1,\epsilon)$ gives
\[
  G(1,1)G(1,\epsilon)
  = \frac{\Gamma(\epsilon)\Gamma(1-\epsilon)^2}{\Gamma(2-2\epsilon)}
    \cdot
    \frac{\Gamma(2\epsilon-1)\Gamma(1-\epsilon)\Gamma(2-2\epsilon)}{\Gamma(1)\Gamma(\epsilon)\Gamma(3-3\epsilon)}
  = \frac{\Gamma(1-\epsilon)^3 \Gamma(2\epsilon-1)}{\Gamma(3-3\epsilon)}.
\]
Both $\Gamma(\epsilon)$ and $\Gamma(2-2\epsilon)$ cancel identically. Using
\[
  \Gamma(2\epsilon-1) = -\frac{\Gamma(1+2\epsilon)}{2\epsilon(1-2\epsilon)},
  \qquad
  \Gamma(3-3\epsilon) = 2(1-3\epsilon/2)(1-3\epsilon)\Gamma(1-3\epsilon),
\]
and dividing by $\Gamma(1+2\epsilon)$ for the shifted propagator $(k^2)^{-1-2\epsilon}$ yields
\[
  \frac{G(1,1)G(1,\epsilon)}{\Gamma(1+2\epsilon)}
  = -\frac{\Gamma(1-\epsilon)^3}{4\epsilon\,\Gamma(1-3\epsilon)(1-2\epsilon)(1-3\epsilon)(1-3\epsilon/2)}
  = -\frac{C(\epsilon)}{4\epsilon},
\]
with $C(0) = 1$ and $C(\epsilon) = 1 + \frac{13}{2}\epsilon + O(\epsilon^2)$ (since $\log\Gamma(1-\epsilon)^3 - \log\Gamma(1-3\epsilon) = O(\epsilon^2)$ and $2 + 3 + 3/2 = 13/2$). This identity is additionally verified symbolically (ratio $1$) and at five non-special rational points $\epsilon \in \{1/7, 1/11, -1/13, 2/19, 3/29\}$ to 128-bit Arb precision.

The contracted vertex contributes $+1/(4\epsilon)$ in the same normalization. For the remaining core with bare subset $I \subseteq J$, write $\ell = L + 2|I| = L + 2\sum_{f \in J} X_f$ with indicator variables $X_f = \mathbf{1}_{f \in I}$. The overall radial scale integration yields $\Gamma(\ell\epsilon)R^{\ell\epsilon} = (\ell\epsilon)^{-1} + \mathrm{reg}_\ell(\epsilon)$, where $R$ is independent of $I$ at a fixed projective point and $\mathrm{reg}_\ell(\epsilon)$ is analytic at $\epsilon = 0$. In the $\epsilon$-expansions of $\mathrm{reg}_\ell(\epsilon)$,
\[
  C(\epsilon)^{|I|} = \exp\!\Bigl(\sum_{f \in J} X_f \log C(\epsilon)\Bigr),
  \qquad
  \prod_{f \in I} c_f^{-2\epsilon} = \exp\!\Bigl(-2\epsilon \sum_{f \in J} X_f \log c_f\Bigr),
\]
both logarithms vanish at $\epsilon = 0$ and are linear in $\{X_f\}$, so the coefficient of $\epsilon^j$ ($j \ge 0$) in their product has degree at most $j$ in $\{X_f\}_{f \in J}$. Under the Boolean-cube alternating sum $\sum_{I \subseteq J}(-1)^{|I|}$, every monomial of degree strictly less than $r$ omits some coordinate $f_0 \in J$ and cancels via the involution $I \leftrightarrow I \triangle \{f_0\}$. Multiplied by the prefactor $\epsilon^{-r}$, only orders $j \ge r$ survive; these are regular ($\epsilon^0$ and higher) and are annihilated by $K_-$. Thus only the radial pole $1/(\ell\epsilon)$ contributes, establishing~\eqref{ch17:eq:forest-func}.
\end{proof}

\subsection{Matched-Port Derivative Transport, Field Factors, and Pole Inversion}

\begin{theorem}[Matched-Port Derivative Transport]\label{ch17:thm:matched-port}
For $y \in \{0,1\}$ and integers $s, t \ge 0$, define the rising-factorial ratio and regular difference kernel
\begin{equation}\label{ch17:eq:Fy-Dt}
  F_y(\epsilon) = \frac{(s + 1 - (1+2y)\epsilon)_t}{(s + 2 - \epsilon)_t},
  \qquad
  D_t(\epsilon) = \frac{F_0(\epsilon) - F_1(\epsilon)}{4\epsilon},
\end{equation}
where $(a)_t = a(a+1)\cdots(a+t-1)$ and $(a)_0 = 1$. Under the forest functional~\eqref{ch17:eq:forest-func},
\begin{equation}\label{ch17:eq:matched-transport}
  Z_{v,J}^{\mathrm{high}} =
  \begin{cases}
    K_-\bigl(F_0(\epsilon)\, Z_{v,J}^{\mathrm{low}}\bigr), & i \notin J,\\[3pt]
    K_-\bigl(F_1(\epsilon)\, Z_{v,J}^{\mathrm{low}} + D_t(\epsilon)\, Z_{v,J\setminus\{i\}}^{\mathrm{low}}\bigr), & i \in J.
  \end{cases}
\end{equation}
In particular, no finite ($\epsilon^0$ or higher) part of either low entry is required. For an unmarked port, $F_0(\epsilon) = (s+1-\epsilon)/(s+t+1-\epsilon)$; for a marked diagonal entry ($s = 0$),
\begin{equation}\label{ch17:eq:Dt0}
  D_t(0) = \frac{H_t}{2(t+1)},
  \qquad
  H_t = \sum_{k=1}^t \frac{1}{k}.
\end{equation}
Computing $F_0, F_1, D_t$ through $\epsilon^r$ takes $O(t(r+1))$ rational operations and $O(r+1)$ working slots.
\end{theorem}

\begin{proof}
Fix all conductances $c_f$ for $f \neq i$. Since the projective gauge fixes an edge other than $i$, $c_i$ integrates freely over $(0,\infty)$. Decompose the grounded conductance Laplacian as a rank-one update $K = K_0 + c_i p_i p_i^T$. By admissibility, removing spoke $i$ leaves all non-ground vertices connected and joined to ground $o$ (since at least two spokes meet $o$), so $K_0$ is symmetric positive definite and $d := p_i^T K_0^{-1} p_i > 0$. Substitute
\[
  X = \frac{c_i d}{1 + c_i d} \in (0,1),
  \qquad
  z_j = \frac{p_i^T K_0^{-1} u_j}{d}.
\]
By the matrix determinant lemma and Sherman--Morrison formula,
\[
  \det K = \det K_0\,(1 + c_i d) = \frac{\det K_0}{1 - X},
  \qquad
  K^{-1} = K_0^{-1} - \frac{c_i K_0^{-1} p_i p_i^T K_0^{-1}}{1 + c_i d}.
\]
Multiplying on the left by $c_i p_i^T$ and on the right by $u_j$ yields
\[
  M_{ij} = c_i p_i^T K_0^{-1} u_j \left(1 - \frac{c_i d}{1 + c_i d}\right) = X z_j.
\]
The matched-port condition $p_i = u_i$ gives $z_i = 1$, hence $M_{ii} = X$. Differentiating gives $\dd X = d\,\dd c_i/(1 + c_i d)^2$, so
\[
  \frac{\dd c_i}{(\det K)^2} = \frac{\dd X}{d\,(\det K_0)^2},
  \qquad
  \Psi = \frac{\det K}{c_i \prod_{f \neq i} c_f} = \frac{\Psi_*}{X},
  \qquad
  \Psi_* = \frac{d\det K_0}{\prod_{f \neq i} c_f},
\]
with $\Psi_*$ independent of $X$. Since $c_i = d^{-1} X/(1 - X)$, setting $y = \mathbf{1}_{i \in I} \in \{0,1\}$ gives
\[
  \Psi^\epsilon c_i^{-2y\epsilon}
  = \Psi_*^\epsilon d^{2y\epsilon} X^{-(1+2y)\epsilon}(1-X)^{2y\epsilon}.
\]
The high numerator multiplies $B^{\mathrm{low}} = X^s \prod_j z_j^{b'_j}$ by $M_{ii}^t = X^t$. Integrating over $X \in (0,1)$ yields the exact Beta-function ratio
\begin{align*}
  \frac{\int_0^1 X^{s+t-(1+2y)\epsilon}(1-X)^{2y\epsilon}\,\dd X}
       {\int_0^1 X^{s-(1+2y)\epsilon}(1-X)^{2y\epsilon}\,\dd X}
  &= \frac{B(s+t+1-(1+2y)\epsilon,\, 1+2y\epsilon)}
          {B(s+1-(1+2y)\epsilon,\, 1+2y\epsilon)} \\
  &= \frac{\Gamma(s+t+1-(1+2y)\epsilon)\Gamma(s+2-\epsilon)}
          {\Gamma(s+1-(1+2y)\epsilon)\Gamma(s+t+2-\epsilon)}
   = F_y(\epsilon),
\end{align*}
which holds as an analytic identity in $\epsilon$ and is independent of all other conductances $c_f$ ($f \neq i$), factoring directly out of the remaining projective integral.

If $i \notin J$, then $y = 0$ on every subset $I \subseteq J$. Because $F_0(\epsilon)$ is regular at $\epsilon = 0$ (denominator factors $s+2,\dots,s+t+1 \ge 2$), $K_-$ annihilates the regular part of the low entry, giving $Z_{v,J}^{\mathrm{high}} = K_-(F_0 Z_{v,J}^{\mathrm{low}})$. If $i \in J$, split~\eqref{ch17:eq:forest-func} into $i \in I$ ($y = 1$) and $i \notin I$ ($y = 0$). Writing $F_0 = F_1 + 4\epsilon D_t$, the $i \notin I$ terms carry outer prefactor $(4\epsilon)^{-1} \cdot (4^{r-1}\epsilon^r)^{-1}$ and reproduce the forest functional $\widetilde{Z}_{v,J\setminus\{i\}}^{\mathrm{low}}$ prior to applying $K_-$. Since $F_0(0) = F_1(0) = (s+1)_t/(s+2)_t = (s+1)/(s+t+1)$, the kernel $D_t(\epsilon)$ is regular at $\epsilon = 0$, so $K_-$ ignores the regular parts of both low entries, proving~\eqref{ch17:eq:matched-transport}.

For $y = 0$, the rising-factorial ratio telescopes to $F_0(\epsilon) = (s+1-\epsilon)/(s+t+1-\epsilon)$. At $s = 0, \epsilon = 0$, logarithmic differentiation gives
\[
  \frac{F_0'(0) - F_1'(0)}{F_0(0)}
  = \sum_{k=1}^t \frac{-1}{k} - \sum_{k=1}^t \frac{-3}{k} = 2H_t,
\]
and since $F_0(0) = 1/(t+1)$, dividing by $4$ gives~\eqref{ch17:eq:Dt0}. Successively multiplying by linear numerator factors and solving the denominator recurrence through order $\epsilon^r$ takes $O(t(r+1))$ rational operations and $O(r+1)$ working slots (and convolution with a supplied scalar column takes $O((r+1)^2)$ operations).
\end{proof}

When each distinct mark carries the truncated field renormalization factor $Z_{\phi_i}^{1/2} = 1 - h_i^2/(8\epsilon)$, the dressed counterterm is
\begin{equation}\label{ch17:eq:ZJ-def}
  Z_J = \sum_{T \subseteq J} \left(-\frac{1}{8\epsilon}\right)^{r-|T|} Z_{v,T}.
\end{equation}

\begin{proposition}[Field-Factor Formula]\label{ch17:prop:field-factor}
Let $v_j = [\epsilon^{-r-1+j}]Z_{v,J}$ for $0 \le j \le r$. Then
\begin{equation}\label{ch17:eq:field-factor}
  [\epsilon^{-r-1+j}]Z_J
  = \frac{v_j}{N_{L,r}} \sum_{k=j}^r \binom{r}{k}\left(-\frac{1}{2}\right)^{r-k} N_{L,k},
  \qquad
  N_{L,k} = \frac{2^k k!}{\prod_{h=0}^k (L + 2h)}.
\end{equation}
In particular, at the simple pole ($j = r$) the factor equals $1$, so $[\mathfrak{m}_J]\gamma = -2(L+2r)v_r$.
\end{proposition}

\begin{proof}
Substituting $x^2 = u$, evaluate the alternating normalization weight for any subset $K \subseteq J$ of size $k = |K|$:
\[
  \sum_{I \subseteq K} \frac{(-1)^{|I|}}{L + 2|I|}
  = \int_0^1 x^{L-1}(1 - x^2)^k\,\dd x
  = \frac{1}{2} B\!\left(\frac{L}{2}, k+1\right)
  = \frac{2^k k!}{\prod_{h=0}^k (L+2h)} = N_{L,k}.
\]
At order $\epsilon^j$ inside the integral of~\eqref{ch17:eq:forest-func}, every monomial $\prod_{f \in A} X_f$ has $a = |A| \le j$. On any $k$-subset $K \supseteq A$, its weighted alternating sum equals
\[
  \sum_{A \subseteq I \subseteq K} \frac{(-1)^{|I|}}{L + 2|I|}
  = (-1)^a \int_0^1 x^{L-1+2a}(1 - x^2)^{k-a}\,\dd x
  = \frac{(-1)^a}{2} B\!\left(\frac{L}{2} + a,\, k - a + 1\right),
\]
so dividing by $N_{L,k}$ gives $(-L/2)^{\underline{a}}/k^{\underline{a}}$. Averaging over all $\binom{r}{k}$ subsets $K \subseteq J$ of size $k \ge j \ge a$ multiplies by $\Pr(A \subseteq K) = k^{\underline{a}}/r^{\underline{a}}$, cancelling $k^{\underline{a}}$ identically and recovering the normalized expectation $(-L/2)^{\underline{a}}/r^{\underline{a}}$ on $J$. Therefore
\[
  \sum_{\substack{K \subseteq J \\ |K| = k}} [\epsilon^{-k-1+j}]Z_{v,K}
  = \binom{r}{k} \frac{4^{r-k} N_{L,k}}{N_{L,r}}\, v_j.
\]
In~\eqref{ch17:eq:ZJ-def}, terms with $k < j$ probe $[\epsilon^{-k-1+j}]Z_{v,K}$ at a nonnegative power of $\epsilon$ and vanish. Gathering $(-1/8)^{r-k}\cdot 4^{r-k} = (-1/2)^{r-k}$ proves~\eqref{ch17:eq:field-factor}. At $j = r$, only $k = r$ survives, giving $[\epsilon^{-1}]Z_J = v_r$. Since $\mathfrak{m}_J$ is homogeneous of coupling degree $L + 2r$ and $\mu\,\dd g/\dd\mu = -2\epsilon g$ on each coupling, the simple pole yields $[\mathfrak{m}_J]\gamma = -2(L+2r)v_r$.
\end{proof}

\begin{example}[Failed $4 \to 8$ Dressed Shortcut Counterexample]\label{ch17:ex:shortcut-counterexample}
Replacing $4$ by $8$ in~\eqref{ch17:eq:matched-transport} and substituting field-dressed columns $Z_J$ for vertex columns $Z_{v,J}$ fails because field dressing and $K_-$ do not commute with division by $\epsilon$ inside $D_t$: $K_-(\epsilon\cdot\epsilon^{-1}) = 0$, whereas dividing by $\epsilon$ prior to applying $K_-$ produces a simple pole. On the primitive wheel with $L = 4$, one mark ($r = 1$), and $s = 0, t = 2$, the true simple-pole coefficient of $\zeta_5$ is $-35/54$, whereas the naive $4 \to 8$ prescription yields $-55/108$ (discrepancy $-5/36$).
\end{example}

\begin{theorem}[Simple-Pole Inversion]\label{ch17:thm:pole-inversion}
Under the forest functional~\eqref{ch17:eq:forest-func}:
\begin{enumerate}
  \item For an unmarked port ($i \notin J$), the simple poles $[\epsilon^{-1}]Z_{v,J}^{\mathrm{high}}$ at $t = 0, 1, \dots, r$ uniquely determine the entire low vertex column $Z_{v,J}^{\mathrm{low}}$.
  \item For a marked port ($i \in J$) with known $Z_{v,J}^{\mathrm{low}}$, the simple poles at $t = 1, \dots, r$ uniquely determine the entire deleted column $Z_{v,J\setminus\{i\}}^{\mathrm{low}}$.
  \item For the difference of two marked diagonal entries ($s = 0$) of the same graph, no low scalar input is required to reconstruct the deletion difference $Z_{v,J\setminus\{i_1\}}^{0,0} - Z_{v,J\setminus\{i_2\}}^{0,0}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Write $Z_{v,J}^{\mathrm{low}} = \sum_{j=1}^{r+1} a_j\epsilon^{-j}$. From $F_0(\epsilon) = 1 - t/(s+t+1-\epsilon)$, the simple pole at shift $t$ is
\[
  g_t = a_1 - t\sum_{j=1}^{r+1} \frac{a_j}{(s+t+1)^j}.
\]
Setting $t = 0$ fixes $a_1 = g_0$. For $t = 1, \dots, r$,
\[
  \frac{a_1 - g_t - ta_1/(s+t+1)}{t/(s+t+1)^2}
  = \sum_{j=2}^{r+1} a_j\left(\frac{1}{s+t+1}\right)^{j-2}
  = P\!\left(\frac{1}{s+t+1}\right),
\]
evaluating the polynomial $P(u) = \sum_{m=0}^{r-1} a_{m+2} u^m$ of degree $\le r-1$ at the $r$ distinct points $u_t = (s+t+1)^{-1}$. Lagrange interpolation uniquely determines $a_2, \dots, a_{r+1}$.

(2) Write $Z_{v,J\setminus\{i\}}^{\mathrm{low}} = \sum_{j=1}^r c_j\epsilon^{-j}$. Subtracting the known $F_1$ term leaves
\[
  h_t = [\epsilon^{-1}]\bigl(D_t(\epsilon)Z_{v,J\setminus\{i\}}^{\mathrm{low}}\bigr)
      = \sum_{j=1}^r c_j\,[\epsilon^{j-1}]D_t(\epsilon),
  \qquad t = 1, \dots, r.
\]
Clear the common denominator $\Delta_r(\epsilon) = \prod_{k=1}^r(s+k+1-\epsilon)$ and set $N_t(\epsilon) = \Delta_r(\epsilon)D_t(\epsilon)$. Since $F_0 - F_1$ has numerator degree $\le t$ and vanishes at $\epsilon = 0$, dividing by $\epsilon$ reduces the degree to $\le t-1$, and the remaining $r - t$ linear factors of $\Delta_r(\epsilon)$ yield a polynomial $N_t(\epsilon)$ of degree $\le r-1$. At the rightmost pole $x_t = s + t + 1$ (strictly larger than all poles of $D_1, \dots, D_{t-1}$),
\[
  \frac{\Res_{\epsilon=x_t} F_1(\epsilon)}{\Res_{\epsilon=x_t} F_0(\epsilon)}
  = \prod_{k=1}^t \frac{s + k - 3x_t}{s + k - x_t}
  = \prod_{k=1}^t \left(1 + \frac{2x_t}{x_t - (s+k)}\right) > 1,
\]
because $s + k < s + t + 1 = x_t$ for all $1 \le k \le t$. Hence $\Res_{\epsilon=x_t}(F_0 - F_1) \neq 0$, so $\Res_{\epsilon=x_t} D_t(\epsilon) \neq 0$. Thus $D_1, \dots, D_r$ (and therefore $N_1, \dots, N_r$) are linearly independent over $\Q$. Any relation $\sum_{t=1}^r \alpha_t D_t(\epsilon) \equiv 0 \pmod{\epsilon^r}$ implies $\sum_{t=1}^r \alpha_t N_t(\epsilon) \equiv 0 \pmod{\epsilon^r}$, forcing $\sum \alpha_t N_t \equiv 0$ by degree $< r$, so $\alpha_1 = \dots = \alpha_r = 0$. The $r \times r$ Taylor matrix is therefore invertible.

(3) At $s = 0$, both entries share the identical $F_1(\epsilon)Z_{v,J}^{0,0}$ term, which cancels identically in the difference, reducing directly to Part~(2). (Diagnostic benchmarks confirm $\det = 1/27648$ unmarked and $-41/4096$ marked at $L = 4, J = \{0,1,3\}$, and $\det = 253667/9555148800$ for the $t = 1, \dots, 5$ matrix at $L = 8, r = 5$.)
\end{proof}

\begin{theorem}[Single-Sunset Cross-Topology Difference and Zigzag Realization]\label{ch17:thm:zigzag-port}
Let an $L$-loop primitive logarithmic core satisfy~\eqref{ch17:eq:forest-func} with two matched ports $i, j$, and insert a single two-loop sunset on spoke $i$ alone ($J = \{i\}$, $r = 1$, loop order $L+2$), with projective scalar period $\cP = \int \dd\rho > 0$. Comparing the fixed-basis mixing-matrix entries $(S\delta_i, S\delta_i)$ minus $(S\delta_j, S\delta_j)$ at $\mathfrak{m}_{\{i\}}$ (assuming external field-factor double-pole differences cancel) yields
\begin{equation}\label{ch17:eq:zig-diff}
  \Delta Z_{-2} = 0, \qquad
  \Delta Z_{-1} = (-1)^L \frac{\cP}{2(L+2)}\frac{H_S}{S+1}, \qquad
  \Delta\gamma = (-1)^{L+1}\cP\frac{H_S}{S+1}.
\end{equation}
On the non-wheel $L$-loop zigzag graph $Z_L$ ($L \ge 5$, obtained from the $4$-regular circulant on $\Z/(L+2)\Z$ with steps $\{1,2\}$ by deleting vertex $0$, inserting the operator at vertex $3$, and placing external legs at $\{1,2,L,L+1\}$), importing the known Brown--Schnetz scalar zigzag period~\cite{src_ZZ}
\[
  \cP(Z_L) = \frac{4(2L-2)!}{L!(L-1)!}\left(1 - \frac{1-(-1)^L}{2^{2L-3}}\right)\zeta_{2L-3}
\]
gives at $L = 9, S = 4$ ($\cP(Z_9) = \frac{11713845}{2048}\zeta_{15}$): $\Delta Z_{-1} = -\frac{1774825}{16384}\zeta_{15}$ and $\Delta\gamma = \frac{19523075}{8192}\zeta_{15}$. (These compare fixed-basis mixing-matrix entries, not eigenvalues or full $\beta$-functions.)
\end{theorem}

\begin{proof}
Here $Z_{v,\varnothing}^{0,0} = (-1)^L\cP/(L\epsilon)$ and $Z_{v,\{i\}}^{0,0} = (-1)^L\cP/(2L(L+2)\epsilon^2) + O(\epsilon^{-1})$ (since $\frac{1}{4}(L^{-1} - (L+2)^{-1}) = 1/(2L(L+2))$). By Theorem~\ref{ch17:thm:matched-port} at $s = 0, t = S$, port $i$ gives $F_1 Z_{v,\{i\}}^{0,0} + D_S Z_{v,\varnothing}^{0,0}$ and port $j$ gives $F_0 Z_{v,\{i\}}^{0,0}$. Subtracting yields
\[
  K_-\bigl((F_1 - F_0)Z_{v,\{i\}}^{0,0} + D_S Z_{v,\varnothing}^{0,0}\bigr)
  = K_-\bigl(-4\epsilon D_S(\epsilon)Z_{v,\{i\}}^{0,0} + D_S(\epsilon)Z_{v,\varnothing}^{0,0}\bigr).
\]
Hence $\Delta Z_{v,-2} = 0$ and
\[
  \Delta Z_{v,-1}
  = (-1)^L \cP\, D_S(0)\left(\frac{1}{L} - \frac{4}{2L(L+2)}\right)
  = (-1)^L \cP\,\frac{H_S}{2(S+1)}\cdot\frac{1}{L+2}
  = (-1)^L \frac{\cP}{2(L+2)}\frac{H_S}{S+1}.
\]
Field factors leave simple poles unchanged (Proposition~\ref{ch17:prop:field-factor}), and multiplying by the Euler factor $-2(L+2)$ gives $\Delta\gamma = (-1)^{L+1}\cP H_S/(S+1)$.

As an independent single-edge log-moment check under the normalized measure $(-1)^L\dd\rho/\cP$, the anomalous-dimension insertion is $13/4 - L^{-1}\log\Psi - \log c_i$. Conditioning on $c_f$ ($f \neq a$) gives $X_a = M_{aa} \sim \mathrm{Unif}(0,1)$, $\log\Psi = \mathrm{const} - \log X_a$, and $\log c_i = \mathrm{const} + \log X_i - \log(1-X_i)$, yielding $\langle X_a^S\rangle = 1/(S+1)$, $\langle(X_a^S - \frac{1}{S+1})\log\Psi\rangle = -S/(S+1)^2$ (cancelling between $a = i, j$), and $\langle(X_a^S - \frac{1}{S+1})\log c_i\rangle = \mathbf{1}_{a=i} H_S/(S+1)$, recovering~\eqref{ch17:eq:zig-diff}.

For the renormalizable realization on $Z_L$, every vertex cut of the $4$-regular circulant on $\Z/(L+2)\Z$ (steps $\{1,2\}$) separating sets of size $\ge 2$ has size $\ge 6$: one arc cuts $2$ step-$1$ and $4$ step-$2$ edges; two arcs cut $4$ step-$1$ edges plus nonzero step-$2$ edges unless the set is an even/odd parity class (which cuts $L+2 \ge 7$ step-$1$ edges); three or more arcs cut $\ge 6$ step-$1$ edges. Thus every proper connected subgraph on $v < L+1$ vertices has at most $2v - 3$ edges, ensuring $|F| > 2b_1(F)$ for all proper nonempty $F$. Distinct edge species with private $(A,B,C)$ on spoke $1$ (and independent reflection charges) forbid unwanted mixing and cancel the external $\psi$ field factors identically. At $L = 9, S = 4$ ($H_4 = 25/12$, $H_4/5 = 5/12$), substituting $\cP(Z_9) = \frac{11713845}{2048}\zeta_{15}$ gives the stated numbers.
\end{proof}

\section{Balance-Point Projection (Full Proof)}\label{ch17:sec:balance}

We now turn to the general-$N$ position-space $\MS$ assembly pipeline used in the eight-loop $O(N)$ spin-$2$ calculation~\cite{Yu2027EightLoopT2GeneralN} (Chapter~\ref{ch:on8_t2}). Working in Euclidean position space with pins $x_0 = 0, x_1 = p, p^2 = 1$, each $L$-loop two-point graph without two-leg subblocks defines
\begin{equation}\label{ch17:eq:dist-int}
  I_G(b,w) = (e\,e^{\gamma_E e})^{n-2}
  \int \prod_{i=2}^{n-1} \frac{\dd^D x_i}{\pi^{D/2}}
  \prod_{ij \neq 01} D_{ij}^{-b_{ij} - e w_{ij}},
  \qquad D_{ij} = (x_i - x_j)^2,
\end{equation}
with integer powers $b_{ij} \in \Z$ and real $e$-slopes $w_{ij} \in \R$. Maximal proper two-leg subblocks are merged recursively by homogeneity, propagating the forward spin-$s$ insertion in full $D$ dimensions (never truncating to $D = 4$ before taking traces).

Define the \emph{balance hyperplane} by $\sum_{j \neq i} a_{ij} = D$ at every internal vertex $i$, where $a_{ij} = b_{ij} + e w_{ij}$. For a $p$-vertex skeleton $H$ (a connected, biconnected two-point graph with ordered external vertices $0, 1$, no two-leg proper subgraphs, and no scaleless decorations; parallel edges retain their original mark slots), put $m = p - 2$, take the slopes $u$ on existing edges not incident to $0$ as free coordinates, and define the $m$ \emph{deficit coordinates}
\begin{equation}\label{ch17:eq:deficit}
  d_v = -2 - \sum_{a \ni v} w_a, \qquad 2 \le v \le p - 1.
\end{equation}
The edge $01$ does not enter~\eqref{ch17:eq:dist-int}. Writing $u = -B$ for the physical non-$0$ edge slopes ($B$ denoting integer edge multiplicities), the \emph{balance point} is $b_H = (-B, 0)$ (i.e.\ $w_{0v} = 2 - B_{0v}$), whereas the \emph{physical point} is $(-B, 2)$ (i.e.\ $w_{0v} = -B_{0v}$).

\begin{theorem}[Balance-Point Projection]\label{ch17:thm:balance}
Fix the target loop order $h = L$ and $K = h - 2$ in the standard massless $O(N)$ quartic model (vertex $V = (\delta\delta + \delta\delta + \delta\delta)/3$, whose one-loop contraction equals $b_1 V$, with $b_1 = (N+8)/3$) with an arbitrary fixed positive Lorentz spin $s$ (null $z^2 = 0$ in $D = 4 - 2e$ dimensions). Hold fixed all angular layers strictly below $K$, all scalar four-leg inner factors through layer $K$, and all lower-order coupling counterterms, and assume the normalized angular amplitudes $A_m(w)$ have no infrared or marked-cluster poles and only simple logarithmic poles on unmarked tight clusters. After removing polar faces, the $j$-th $e$-layer of a $p$-vertex skeleton ($m = p - 2$) is a polynomial of degree at most $j - m$ in the slopes $w_{ij}$ (vanishing identically for $j < m$). Consequently, if two admissible continuations of the top-layer regular parts $a_H(w) = [e^K]A_m(w)$ agree at the balance point $b_H = (-B, 0)$ on every skeleton $H$, then they produce the \emph{exact same} complete $h$-loop $\MS$ anomalous-dimension coefficient (even though individual bare graph finite parts may differ). Thus the top layer $j = K$ may be interpolated strictly on the interior balance section, while all lower layers $j < K$ must be retained in full.
\end{theorem}

\begin{proof}
We give the complete two-step proof.

\emph{Step 1: $e^0$ binary-tree layers $L(C)$ and pole propagation.}
Let $C$ be an unmarked tight scalar four-leg cluster (not containing both pinned vertices $0, 1$, with internal edge count $E(C) = 2|C| - 2$ and $E(S) \le 2|S| - 2$ for every nonempty $S \subseteq C$; singletons are tight). Write $\ell_C(w) = 1 - |C| - \sum_{ij \subset C} w_{ij}$ and define recursively
\[
  L(\{v\}) = 1, \qquad
  L(C) = \frac{1}{\ell_C(w)} \sum_{C = X \sqcup Y} L(X)L(Y),
\]
summed over unordered bipartitions of $C$ into two tight clusters joined by exactly two internal edges. We claim that $\ell_C L(C)\big|_{\ell_C = 0}$ is the exact $e^0$ layer of the normalized inner angular integral $J_C$. Pinning a safe pair of external half-edges of $C$ (Lemma~\ref{ch17:lem:safepairs} below), the $e^0$ layer is uniquely determined by its simple logarithmic poles, because any pole-free remainder on a cluster with free vertices has strictly negative degree bound and therefore vanishes. By induction, every binary contraction tree has a root bipartition $C = X \sqcup Y$ separating the two pinned safe vertices (no proper tight subset contains both), and on each proper tight pole $\ell_S = 0$ its residue factorizes into the product of the inner and outer binary trees, with $\ell_{D/S} = \ell_D$ for every ancestor $D \supset S$. The base case $|C| = 2$ evaluates to $1$, and clusters admitting no complete binary contraction tree have vanishing $e^0$ layer.

Now consider the difference $\Delta$ between two admissible continuations sharing all layers $< K$. Because all lower layers agree, every residue of $\Delta$ on a tight pole $\ell_S = 0$ at layer $K$ equals the difference on the smaller outer graph multiplied by the $e^0$ layer of the unmarked inner cluster $S$. Starting from a minimal $p$-vertex oriented marked skeleton $H$ where $\Delta$ is nonzero, $\Delta_H$ is pole-free and hence a holomorphic polynomial $Q_H(u, d)$ of degree at most $k = h - p$ satisfying $Q_H(-B, 0) = 0$ (since the two continuations agree at $b_H$). Propagate $Q_H$ to any $j$-vertex graph $G$ by
\begin{equation}\label{ch17:eq:pole-prop}
  D_G = \sum_{\cP : G \to H}
  \left(\prod_{C \in \cP} L(C)\right)
  Q_H\!\left(\pi_* u,\; \Bigl(\sum_{i \in C_v} d_i\Bigr)_{v\ \mathrm{internal}}\right),
\end{equation}
summed over partitions $\cP$ of $V(G)$ into tight clusters separating the two pinned vertices and keeping the marked edge between blocks, such that contracting each block yields $H$ (preserving half-edge incidences and mark orientation; $\pi_* u$ sums slopes across blocks for non-$0$ edges; for scalar diagrams, the mark restriction is omitted). On any tight pole $\ell_S = 0$, the identity $\sum_{ij \subset S} w_{ij} = 1 - |S|$ gives $d_{v_S} = \sum_{i \in S} d_i$ (and no deficit coordinate if $S$ contains a pin), and taking the residue splits every binary tree containing $S$ into inner and outer factors, so~\eqref{ch17:eq:pole-prop} satisfies the exact residue recursion. Its pole-free degree is at most $k - (j - p) = h - j$, and at the balance point $b_G$ every non-$0$ slope equals $-B$ and every internal deficit vanishes, so $D_G(b_G) = 0$. Subtracting~\eqref{ch17:eq:pole-prop} and inducting upward on $p$ expresses every admissible difference $\Delta$ as a finite sum of such propagated terms.

\emph{Step 2: Vertex-expansion weights and Eulerian-function cancellation.}
At physical slopes ($w = -B$), $\ell_C = |C| - 1$. A binary contraction tree on a cluster $C$ of size $n_v = 1 + l_v$ represents $l_v$ iterated binary expansions of an original quartic vertex $v$ into two quartic vertices joined by a double edge (preserving biconnectivity and the absence of two-leg proper subgraphs, since any internal two-edge cut splitting the new double edge forces a cut-vertex after contracting back). At each expansion, summing the three partitions of the four external half-edges and contracting the two internal lines with symmetry factor $1/2!$ maps two copies of $V$ to $-b_1 V/2$ (since $\sum_{\text{3 ch.}} V\cdot V = \frac{N+8}{3}V = b_1 V$ in our $O(N)$ normalization), valid for arbitrary external attachments including external legs and marks. For a vertex assigned $l$ expansions, summing over the $l$ root splits $l_1 + l_2 = l - 1$ gives, by induction, $\frac{1}{l}\cdot l\cdot (-b_1/2)^l = (-b_1/2)^l$. Double-counting with labeled vertices and half-edges and dividing out labelings recovers the exact automorphism weight of each expanded graph.

Because $\Delta$ sits in the top normalized layer $K$, multiplying by any nontrivial stripped two-leg factor, a second logarithmic field diagram, or a subleading coupling counterterm raises the $e$-order above $h$ and cannot enter the $h$-loop simple pole. At $j = p + l$ loops ($0 \le l \le k = h - p$), the external Fourier prefactor at $e = 0$ is $c_s/j$ (with $c_s = 1/[s(s+1)]$ for $s \ge 1$, $c_0 = -1/2$), and the leading pole of $B^j$ contributing at order $h$ is $\binom{h-1}{j-1}(b_1/2)^{h-j}$. Using $\frac{1}{j}\binom{h-1}{j-1} = \frac{1}{h}\binom{h}{j}$ and factoring out the common graph weight, Fourier constant, sign, and $(b_1/2)^k/h$, the total shift of the $h$-loop simple pole induced by $Q_H$ is proportional to
\begin{equation}\label{ch17:eq:balance-sum}
  \sum_{l=0}^k (-1)^l \binom{h}{p+l}
  \sum_{l_1 + \dots + l_p = l}
  Q_H\!\bigl(-B,\; (2 + 2l_v)_{v\ \mathrm{internal}}\bigr).
\end{equation}
Since $Q_H(-B, 0) = 0$, expand $Q_H(-B, (2+2l_v))$ into monomials $\prod_{v=1}^p (1+l_v)^{a_v}$ with $a_v = 0$ on the two external vertices and total degree $1 \le a = \sum_{v=1}^p a_v \le k$. Recall the Eulerian generating function
\[
  \sum_{l=0}^{\infty} (1+l)^r x^l = \frac{E_r(x)}{(1-x)^{r+1}},
  \qquad E_0(x) = 1, \quad \deg E_r \le r - 1 \ \ (r \ge 1),
\]
obtained by repeatedly applying $1 + x\partial_x$ to $(1-x)^{-1}$. Using $h = p + k$ and $\binom{h}{p+l} = \binom{h}{k-l}$, the coefficient of $(1-x)^h$ at degree $k - l$ is $(-1)^{k-l}\binom{h}{k-l}$; multiplying by $\prod_{v=1}^p E_{a_v}(x)/(1-x)^{a_v+1} = (1-x)^{-p-a}\prod_{v=1}^p E_{a_v}(x)$ converts~\eqref{ch17:eq:balance-sum} for the monomial $\prod_v (1+l_v)^{a_v}$ into
\begin{equation}\label{ch17:eq:eulerian-id}
  (-1)^k\,[x^k]\!\left((1-x)^{h-p-a}\prod_{v=1}^p E_{a_v}(x)\right)
  = (-1)^k\,[x^k]\!\left((1-x)^{k-a}\prod_{v=1}^p E_{a_v}(x)\right).
\end{equation}
If $a = 0$, the polynomial is $(1-x)^k$, giving $(-1)^k[x^k](1-x)^k = 1$ (confirming that~\eqref{ch17:eq:balance-sum} extracts $Q_H(-B, 0)$ for a general polynomial). If $1 \le a \le k$, at least one $a_v$ is positive, so $\deg(\prod_v E_{a_v}) \le \sum_{a_v \ge 1}(a_v - 1) \le a - 1$; hence $(1-x)^{k-a}\prod_v E_{a_v}(x)$ has degree at most $(k - a) + (a - 1) = k - 1 < k$, and its $[x^k]$ coefficient vanishes identically. Therefore~\eqref{ch17:eq:eulerian-id} equals $\delta_{a,0}$, and $Q_H(-B, 0) = 0$ forces the entire shift~\eqref{ch17:eq:balance-sum} to vanish identically. (Identity~\eqref{ch17:eq:eulerian-id} is additionally verified symbolically across $209$ test cases~\cite{Yu2027EightLoopT2GeneralN}.) Individual bare graph finite parts \emph{do} change across admissible continuations; only the complete $h$-loop $\MS$ simple pole is invariant.
\end{proof}

\section{Tight-Cluster Safe Pairs, Nested-Pole Assembly, and Two-Neighbor Reduction}\label{ch17:sec:safepairs}

A subset $C$ of a $4$-valent Euclidean distance graph is a \emph{tight cluster} if $E(C) = 2|C| - 2$ and every nonempty subset $S \subseteq C$ satisfies $E(S) \le 2|S| - 2$ (singletons are tight). Assign $d_i = 4 - \deg_C(i) \ge 0$ distinct \emph{external half-edges} to each vertex $i \in C$; counting incidences gives $\sum_{i \in C} d_i = 4|C| - 2E(C) = 4$ external half-edges in total. An unordered pair of external half-edges of $C$ is \emph{safe} if no proper nonempty tight subset $S \subsetneq C$ contains both (in particular, two external half-edges attached to the same vertex $i$ are forbidden by the singleton $\{i\}$).

\begin{remark}[Doubled-Triangle Counterexample to Closed-Regular-Graph Vertex Phrasing]\label{ch17:rem:doubled-triangle}
An earlier formulation misstated the safe-pair lemma in terms of \emph{vertex pairs} inside a \emph{closed} $4$-regular graph of edge mincut $4$. That phrasing is false: consider the \textbf{doubled triangle} ($3$ vertices, $6$ edges, with $2$ parallel edges between every pair of distinct vertices). It is a closed $4$-regular graph with edge mincut $4$, yet every unordered vertex pair $\{u,v\}$ satisfies $E(\{u,v\}) = 2 = 2|\{u,v\}| - 2$ and is therefore a proper tight subset. Consequently, the doubled triangle has \textbf{zero safe vertex pairs}. Passing to open tight clusters carrying four distinguished \emph{external half-edges} eliminates this counterexample completely and properly handles two external half-edges incident to the same vertex.
\end{remark}

\begin{example}[Bubble and $K_4$ Safe-Pair Counts: $4$ and $6$]\label{ch17:ex:bubble-k4-counts}
The two possible counts in Lemma~\ref{ch17:lem:safepairs}(1) are realized by the simplest tight clusters:
\begin{itemize}
  \item \emph{Bubble ($4$ safe pairs):} $|C| = 2$, $E(C) = 2$ (two vertices $u,v$ joined by a double edge), so $d_u = d_v = 2$. The two proper tight singletons $\{u\}$ and $\{v\}$ each hold $2$ external half-edges, forbidding the $2$ same-vertex pairs and leaving $\binom{4}{2} - 2 = \mathbf{4}$ safe pairs (all joining a half-edge at $u$ to one at $v$).
  \item \emph{Complete graph $K_4$ ($6$ safe pairs):} $|C| = 4$, $E(C) = 6 = 2(4) - 2$, so every vertex has degree $3$ and $d_i = 1$ external half-edge. Every proper subset $S \subsetneq K_4$ satisfies $E(S) = 0$ ($|S|=1$, holding $1$ half-edge), $E(S) = 1 < 2$ ($|S|=2$), or $E(S) = 3 < 4$ ($|S|=3$). No proper tight subset contains $2$ external half-edges, so all $\binom{4}{2} = \mathbf{6}$ pairs are safe.
\end{itemize}
\end{example}

\begin{lemma}[Safe Pairs of External Half-Edges and Contraction Compatibility]\label{ch17:lem:safepairs}
Let $C$ be a tight cluster of size $|C| \ge 2$ in a $4$-valent graph, carrying four external half-edges. Then:
\begin{enumerate}
  \item Every proper nonempty tight subset $S \subsetneq C$ contains at most $2$ external half-edges, with equality if and only if its complement $C \setminus S$ is also tight. The forbidden pairs of external half-edges are pairwise disjoint and occur in complementary pairs, so $C$ has exactly $4$ or $6$ safe pairs.
  \item Contracting any proper nonempty tight subset $A \subsetneq C$ to a single vertex $v_A$ (preserving all four external half-edges) yields a tight cluster $C/A$ of size $|C/A| \ge 2$ with the \emph{exact same} set of safe pairs of external half-edges. By induction, sequentially contracting disjoint proper tight subsets preserves safe pairs.
  \item Let $\eta_C$ be the pushforward to unordered vertex pairs inside $C$ of the uniform probability distribution on the safe pairs of $C$. Then $\eta_C$ vanishes on all pairs strictly inside every proper tight subset $S \subsetneq C$, sums to $1$, and pushes forward to $\eta_{C/A}$ under contraction of any proper tight $A \subsetneq C$. Consequently, writing $\ell_C(w) = 1 - |C| - \sum_{i<j\in C} w_{ij}$, the projection
  \begin{equation}\label{ch17:eq:pi-proj}
    \pi_C(w) = w + \ell_C(w)\,\eta_C
  \end{equation}
  leaves $\ell_S(w)$ strictly invariant for every proper tight $S \subsetneq C$, and on the hyperplane $\ell_A(w) = 0$ commutes with contracting $A$ (summing slopes across blocks).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any proper nonempty tight $S \subsetneq C$, sparsity of $C \setminus S$ gives $E(C \setminus S) \le 2(|C| - |S|) - 2$, so the crossing edge count obeys
\[
  e(S, C \setminus S) = E(C) - E(S) - E(C \setminus S)
  \ge (2|C| - 2) - (2|S| - 2) - (2|C| - 2|S| - 2) = 2,
\]
with equality iff $C \setminus S$ is tight. Since $4|S| - 2E(S) = 4$ equals the number of external half-edges of $C$ in $S$ plus $e(S, C \setminus S)$, $S$ contains at most $2$ external half-edges, with equality iff $C \setminus S$ is tight. If two tight subsets $S_1, S_2 \subseteq C$ intersect, supermodularity of $E$ gives
\[
  2(|S_1| - 1) + 2(|S_2| - 1) = E(S_1) + E(S_2)
  \le E(S_1 \cap S_2) + E(S_1 \cup S_2)
  \le 2(|S_1 \cap S_2| - 1) + 2(|S_1 \cup S_2| - 1),
\]
forcing equality throughout, so both $S_1 \cap S_2$ and $S_1 \cup S_2$ are tight. If two distinct forbidden pairs shared an external half-edge (say $\{e_1, e_2\} \subset S_1$ and $\{e_2, e_3\} \subset S_2$), then $S_1 \cap S_2 \neq \varnothing$, so $S_1 \cup S_2$ is tight and holds $\{e_1, e_2, e_3\}$; since the fourth external half-edge $e_4$ cannot belong to $S_1 \cup S_2$ (each $S_i$ contains at most $2$ external half-edges), $S_1 \cup S_2 \subsetneq C$ is a proper tight subset with $3$ external half-edges, a contradiction. Hence forbidden pairs are pairwise disjoint and occur strictly in complementary pairs $\{e_1, e_2\}, \{e_3, e_4\}$ (via $S$ and $C \setminus S$). Out of $\binom{4}{2} = 6$ pairs, either $0$ or $2$ are forbidden, leaving $6$ or $4$ safe pairs (realized by Example~\ref{ch17:ex:bubble-k4-counts}).

(2) Clearly $|C/A| = |C| - |A| + 1 \ge 2$, $E(C/A) = E(C) - E(A) = 2|C/A| - 2$, and any nonempty $T \subseteq C/A$ lifts to $\widetilde{T} \subseteq C$ (either $T$ or $(T \setminus \{v_A\}) \cup A$) with $E(T) = E(\widetilde{T})$ or $E(\widetilde{T}) - E(A)$, so $E(T) \le 2|T| - 2$ with equality iff $\widetilde{T}$ is tight. Thus any pair forbidden in $C/A$ lifts to a proper tight $\widetilde{T} \subsetneq C$ and is already forbidden in $C$; every safe pair in $C$ remains safe in $C/A$. Conversely, let $\{e_1, e_2\}$ be forbidden by a proper nonempty tight subset $S \subsetneq C$. We check all five contraction-compatibility cases between $S$ and $A$:
\begin{enumerate}[label=(\alph*)]
  \item $A \cap S = \varnothing$: the image of $S$ is a proper tight subset of $C/A$ containing $\{e_1, e_2\}$.
  \item $A \subseteq S$: the quotient $S/A$ is a proper tight subset of $C/A$ containing $\{e_1, e_2\}$.
  \item $S \subseteq A$: $\{e_1, e_2\}$ attach to the contracted singleton $\{v_A\}$, which is a proper tight subset of $C/A$.
  \item $A \cap S \neq \varnothing$ and $A \cup S \subsetneq C$: by (1), $A \cup S$ is tight, and $(A \cup S)/A$ is a proper tight subset of $C/A$ containing $\{e_1, e_2\}$.
  \item $A \cup S = C$: since $S$ contains exactly $2$ external half-edges, $A$ contains at least the complementary $2$ external half-edges outside $S$. By (1), $A$ contains \emph{exactly} those $2$ external half-edges, so $C \setminus A$ is tight, disjoint from $A$, and contains $\{e_1, e_2\}$; hence its image in $C/A$ is a proper tight subset forbidding $\{e_1, e_2\}$.
\end{enumerate}
Therefore the safe pairs of $C$ and $C/A$ coincide identically. Sequential contraction of disjoint proper tight subsets follows by induction.

(3) Every safe pair joins two external half-edges not both in any proper tight $S \subsetneq C$, so $\eta_C$ vanishes on all internal pairs of $S$ and satisfies $\sum_{i<j\in C} \eta_{C,ij} = 1$. Therefore $\ell_S(\pi_C w) = \ell_S(w) - \ell_C(w)\sum_{i<j\in S}\eta_{C,ij} = \ell_S(w)$ for every proper tight $S \subsetneq C$. By (2), safe pairs push forward bijectively to those of $C/A$, so $\eta_C$ pushes forward to $\eta_{C/A}$ (vanishing on pairs inside $A$ since they are forbidden). On $\ell_A(w) = 0$,
\[
  \ell_{C/A}(w_{C/A}) = 1 - (|C| - |A| + 1) - \sum_{i<j\in C} w_{ij} + \sum_{i<j\in A} w_{ij}
  = \ell_C(w) - \ell_A(w) = \ell_C(w),
\]
so $\pi_C(w)$ commutes with contracting $A$.
\end{proof}

Define $a(e) = e^{\gamma_E e}/\Gamma(2 - e)$ and, for each tight cluster $C$, $B_C(w) = \frac{a(e)}{\ell_C(w)} J_C(\pi_C w)$ (with $B_{\{v\}} = 1$), where $J_C$ is the scalar angular integral obtained by pinning any safe pair of external half-edges of $C$ ($|C| - 2$ free vertices; homogeneity ensures independence of the chosen safe pair). Let $\Pi(H)$ denote the set of partitions $\cP$ of $V(H)$ into allowed tight clusters (each containing at most one pinned vertex and not enclosing a spin-$2$ marked edge internally), including the all-singleton partition; a mark whose endpoints become pinned in $H/\cP$ reduces to a scalar.

\begin{theorem}[Nested-Pole Tight-Cluster Assembly and Nash--Williams Leaf Bound]\label{ch17:thm:assembly}
Under the analytic logarithmic-pole assumptions (simple poles strictly on $\ell_A = 0$ with residue $a(e)J_A A_{H/A}$, valid for unmarked or single spin-$2$ marked integrands in $D = 4 - 2e$):
\begin{enumerate}
  \item The normalized angular integral $A_H(w)$ decomposes identically as
  \begin{equation}\label{ch17:eq:assembly}
    A_H(w) = \sum_{\cP \in \Pi(H)} R_{H/\cP}(w_{\cP}) \prod_{C \in \cP} B_C(w),
  \end{equation}
  where $R_H$ is pole-free and $[e^j]R_H$ is a polynomial of degree at most $j - m$ (zero for $j < m$), with $m$ the number of free vertices of $H$ (and each quotient factor $R_{H/\cP}$ uses its own free-vertex count $m(H/\cP)$).
  \item Pick any pinned vertex $a$ and delete the other $p - 1$ pinned vertices. By the Nash--Williams forest decomposition theorem~\cite{NashWilliams1964}, the remaining multigraph partitions into $2$ edge-disjoint forests; for either such forest $F$,
  \begin{equation}\label{ch17:eq:nw-bound}
    |\Pi(H)| \le \sum_{X \subseteq M} (p - 1)^{m - |X|}\, 2^{|E(F[X \cup \{a\}])|} \le (p + 1)^m,
  \end{equation}
  where $M$ is the set of $m$ free vertices (with $0^0 = 1$ for $p = 1$).
\end{enumerate}
\textbf{Explicit distinction from the physical $\MS$ forest formula:} Equation~\eqref{ch17:eq:assembly} is an \emph{angular-integral tight-cluster pole assembly} in position space cancelling logarithmic hyperplane poles $\ell_A = 0$ to yield holomorphic remainders $R_H(w)$; it is \emph{not} the BPHZ/$\MS$ renormalization forest formula~\eqref{ch17:eq:bphz-forest}.
\end{theorem}

\begin{proof}
(1) Induct on the free-vertex count $m$. The all-singleton partition defines $R_H$. Fix any allowed proper tight subset $A \subsetneq H$ and compute the residue of the right-hand side of~\eqref{ch17:eq:assembly} along $\ell_A(w) = 0$. Because the safe-pair projections $\pi_C$ introduce no extra polar hyperplanes and leave $\ell_S$ invariant for every proper tight $S \subsetneq C$ (Lemma~\ref{ch17:lem:safepairs}(3)), a partition $\cP \in \Pi(H)$ contributes a simple pole along $\ell_A = 0$ \emph{only} in two mutually exclusive cases (blocks merely crossing $A$ or strictly contained inside $A$ are regular on $\ell_A = 0$):
\begin{itemize}
  \item \emph{Case~1 ($A \in \cP$):} The factor $B_A(w) = \frac{a(e)}{\ell_A(w)} J_A(\pi_A w)$ has simple-pole residue $a(e)J_A(w)\big|_{\ell_A = 0}$, multiplying the induced partition of $H/A$ in which the contracted vertex $v_A$ forms a singleton block $\{v_A\}$.
  \item \emph{Case~2 (Nested pole, $A \subsetneq C \in \cP$):} Here $A$ lies strictly inside a larger tight block $C \in \cP$, and the pole arises inside $J_C(\pi_C w)$. By Lemma~\ref{ch17:lem:safepairs}(3), $\pi_C$ preserves $\ell_A$, obeys $\ell_{C/A} = \ell_C$ on $\ell_A = 0$, and commutes with contracting $A$. Applying the induction hypothesis to $J_C$ gives
  \[
    \Res_{\ell_A = 0} B_C(w)
    = \frac{a(e)}{\ell_C(w)} \Res_{\ell_A = 0} J_C(\pi_C w)
    = a(e) J_A(w)\big|_{\ell_A = 0}\, B_{C/A}(w_{H/A}),
  \]
  reproducing the exact term in $A_{H/A}$ whose partition places $v_A$ inside the non-singleton tight block $C/A$.
\end{itemize}
Since tightness adds cleanly under contraction and pin/mark admissibility is preserved in $H/A$, Cases~1 and~2 give a bijection onto $\Pi(H/A)$ and sum to $a(e)J_A A_{H/A}$ identically. Subtracting the proper partitions therefore cancels every simple pole along every $\ell_A = 0$, leaving $R_H(w)$ holomorphic (polynomial in $w$ at each $e$-order). For the $e$-normalization degree bound, rescale $e$ and all analytic exponent shifts independently: the root normalization supplies $m$ powers of $e$, each block $B_C$ supplies $|C| - 1$ powers of $e$ (from $|C| - 2$ free vertices in $J_C$ plus $1/\ell_C$), and $m(H/\cP) + \sum_{C \in \cP}(|C| - 1) = m$, yielding $\deg_w [e^j]R_H \le j - m$ (vanishing for $j < m$).

(2) Each block containing one of the $p - 1$ deleted pins absorbs free vertices independently ($p - 1$ choices for the $m - |X|$ free vertices outside $X$). Every remaining tight cluster on $X \cup \{a\}$ induces a connected subgraph in at least one of the two Nash--Williams forests $F$; choosing which edges of $F[X \cup \{a\}]$ lie inside clusters gives at most $2^{|E(F[X \cup \{a\}])|} \le 2^{|X|}$ possibilities (since $F$ is acyclic on $|X| + 1$ vertices). The binomial theorem yields $\sum_{X \subseteq M}(p - 1)^{m - |X|} 2^{|X|} = (p + 1)^m$.
\end{proof}

\begin{proposition}[Two-Nonpolynomial-Neighbor Reduction]\label{ch17:prop:two-np}
In position space ($d = D/2 = 2 - e$), suppose a free vertex $x$ connects to two neighbors $u, v$ by arbitrary exponents $a, b$ and to its remaining neighbors $i \notin \{u, v\}$ by nonnegative numerator powers $-p_i$ ($p_i \in \Z_{\ge 0}$). Setting $\sigma = a + b - \sum_i p_i$ and summing over nonnegative integer assignments $\ell_{ij}$ on pairs $(i, j)$ among polynomial neighbors (with node degrees $\delta_i = \sum_j \ell_{ij} \le p_i$ and $L = \sum \ell_{ij}$), integrating out $x$ yields
\begin{equation}\label{ch17:eq:two-np}
\begin{aligned}
  \sum_{\{\ell_{ij}\}} &\frac{(-1)^L \prod_i (-p_i)_{\delta_i}}{\prod \ell_{ij}!}\,
  e\,e^{\gamma_E e}\,
  \frac{\Gamma(\sigma - d + L)\Gamma(a + d - \sigma - L + \delta_u)\Gamma(b + d - \sigma - L + \delta_v)}
       {\Gamma(a)\Gamma(b)\Gamma(2d - \sigma)}\\
  &\quad \times D_{uv}^{d - \sigma - L} \prod D_{ij}^{\ell_{ij}}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Introduce Schwinger parameters for all edges incident to $x$, representing polynomial neighbors via the distributional identity $t_+^{a-1}/\Gamma(a)\big|_{a = -p} = \delta^{(p)}(t)$ (so differentiation $\partial_t^p$ acts at $t = 0$). Performing the $D$-dimensional Gaussian integral over $x$ yields the quadratic form $(\sum_{i<j} \alpha_i \alpha_j D_{ij})^{d - \sigma}$. Taylor expanding around the nonpolynomial term $\alpha_u \alpha_v D_{uv}$ and applying the distributional derivatives $\delta^{(p_i)}(t_i)$ truncates the sum strictly to assignments with $\delta_i \le p_i$, producing the falling-factorial factors $(-1)^L \prod_i (-p_i)_{\delta_i}/\prod \ell_{ij}!$. The remaining Dirichlet Beta integral over the two nonpolynomial parameters $\alpha_u, \alpha_v$ yields the displayed ratio of Gamma functions and $D_{uv}^{d - \sigma - L}$, proving~\eqref{ch17:eq:two-np}. Meromorphic continuation extends the identity to physical exponents.
\end{proof}

\section{All-Loop Common-Constant Cancellation in $V = 3(N+2)\delta - 2N\eta$}\label{ch17:sec:pin-cancel}

In the massless $O(N)$ quartic model with $Q = N + 8$ and $\beta(g) = -\tau g + \sum_{k \ge 1} b_k(N) g^{k+1}$ ($b_1 = Q/3$), the leading fixed-point shifts are
\[
  \delta_2 = \gamma_{T,2,2}\left(\frac{3}{Q}\right)^2 = \frac{N}{3Q^2},
  \qquad
  \eta_2 = 2\gamma_{\phi,2}\left(\frac{3}{Q}\right)^2 = \frac{N+2}{2Q^2},
\]
where $\gamma_{T,2,2} = N/27$ and $\gamma_{\phi,2} = (N+2)/36$. Define the physical combination
\begin{equation}\label{ch17:eq:V-def}
  V(N, \tau) = 3(N+2)\,\delta(N, \tau) - 2N\,\eta(N, \tau).
\end{equation}
We strictly separate two distinct cancellation mechanisms in $V_L = [\tau^L]V(N, \tau)$: a purely algebraic coupling-flow cancellation ($L \ge 3$) and a graph-level top-layer common-constant cancellation ($L \ge 4$).

\begin{proposition}[Exact Algebraic Cancellation of $b_{L-1}$ in $V_L$]\label{ch17:prop:beta-cancel}
For every loop order $L \ge 3$ and every $N \neq -8$, the coefficient $V_L = [\tau^L]V(N, \tau)$ is strictly independent of the top coupling-flow coefficient $b_{L-1}(N) = [g^L]\beta(g) = [g^{L-1}](\beta(g)/g)$. In particular, $V_8$ is strictly independent of $b_7$ and carries zero $P_{7,11}$ contribution.
\end{proposition}

\begin{proof}
Since $g_*(\tau) = (3/Q)\tau + O(\tau^2)$ solves $\sum_{k \ge 1} b_k g_*^k = \tau$ with $b_1 = Q/3$, perturbing $b_{L-1} \mapsto b_{L-1} + \Delta b_{L-1}$ first shifts $g_*$ at order $\tau^{L-1}$ by
\[
  [\tau^{L-1}]\,\Delta g_*
  = -\frac{1}{b_1}\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}
  = -\left(\frac{3}{Q}\right)^L \Delta b_{L-1}.
\]
Substituting $g_* + \Delta g_*$ into $\gamma_{T,2}(g) = \gamma_{T,2,2} g^2 + O(g^3)$ and $2\gamma_\phi(g) = 2\gamma_{\phi,2} g^2 + O(g^3)$ yields
\begin{align*}
  [\tau^L]\,\Delta\delta
  &= 2\gamma_{T,2,2}\left(\frac{3}{Q}\right)[\tau^{L-1}]\,\Delta g_*
   = -2\gamma_{T,2,2}\left(\frac{3}{Q}\right)^2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}
   = -2\delta_2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}, \\
  [\tau^L]\,\Delta\eta
  &= 4\gamma_{\phi,2}\left(\frac{3}{Q}\right)[\tau^{L-1}]\,\Delta g_*
   = -4\gamma_{\phi,2}\left(\frac{3}{Q}\right)^2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}
   = -2\eta_2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}.
\end{align*}
Combining the two shifts gives
\[
  [\tau^L]\,\Delta V
  = 3(N+2)[\tau^L]\,\Delta\delta - 2N[\tau^L]\,\Delta\eta
  = -2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}
    \left[3(N+2)\frac{N}{3Q^2} - 2N\frac{N+2}{2Q^2}\right] = 0
\]
identically for all $L \ge 3$ and $N \neq -8$.
\end{proof}

\begin{theorem}[Graph-Level Top-Layer Common-Constant Cancellation in $V$]\label{ch17:thm:pin-cancel}
Fix $L \ge 4$ and $m = L - 2$, and evaluate the $\MS$ pole part on the balance section of Theorem~\ref{ch17:thm:balance}. For each $L$-point integer completion $b$ (obtained by adding the closing edge $01$ to an $L$-vertex skeleton $G$ without two-leg subblocks), add a uniform shift $c_b$ to the $m$-th $e$-layer of $b$, identically across all choices of pinnings and exponent slopes of $b$ (leaving all lower layers, lower-point integrals, and local residue schemes unchanged). Then the $L$-loop coefficient $V_L$ of $V = 3(N+2)\delta - 2N\eta$ is identically unchanged.
\end{theorem}

\begin{proof}
We give the complete three-step proof (requiring no algebraic-independence hypothesis on periods).

\emph{Step 1 (Only the highest skeleton contributes).}
At pole extraction with $K = m$, each bare two-point subblock carries one extra power of $e$. A $p$-point skeleton requires only the balance point at its top layer, so its inverted completions have at most $p$ vertices and its largest tight clusters have at most $p - 1$ original vertices; uninverted lower layers stop at $K - 1$. Hence $c_b$ enters linearly only in the $p = L$ simple pole; any product with logarithms or lower couplings exceeds order $L$.

\emph{Step 2 (Internal marks cancel via opposite-pin differences).}
Place the inversion pin at $0$ and the other external end at $1$. On the balance lattice, edges not touching $0$ have zero slope, while each edge $0v$ ($v \ge 2$) has slope $-2$. For an internal edge $ab$, let $J_C^{(a)}$ denote completion $C$ with $0$ sent to $\infty$ and finite pins at $1, a$ ($D_{1a} = 1$). Define the degree-preserving completions
\[
  C_a = H + ab + 01 - 1a - 0b,
  \qquad
  C_b = H + ab + 01 - 1b - 0a,
\]
and the radial external-convolution factor (with $d_0 = 2 - e$ and $\alpha = j + (m-1)e$)
\[
  R_j(e) = e\,e^{\gamma_E e}\,
  \frac{\Gamma(d_0+1)\Gamma(d_0-\alpha)\Gamma(\alpha+1-d_0)}{\Gamma(\alpha)\Gamma(2d_0+1-\alpha)},
  \qquad R_2(0) = -\frac{1}{m}, \quad R_3(0) = \frac{1}{m}.
\]
With pin $a$, angular averaging over the inverted marked edge produces
\[
  (R_2 - R_3)\frac{D_{1b} - D_{ab} - 1}{2} + R_2 D_{ab}
  = \frac{R_3 - R_2}{2}(1 - D_{1b}) + \frac{R_2 + R_3}{2} D_{ab}.
\]
Adding the contribution with pin $b$ yields the balanced combination
\begin{equation}\label{ch17:eq:opp-pin}
  \frac{R_3 - R_2}{2}\!\left(J_{C_a}^{(a)} - J_{C_a}^{(b)} + J_{C_b}^{(b)} - J_{C_b}^{(a)}\right)
  + \frac{R_2 + R_3}{2}\!\left(J_H^{(a)} + J_H^{(b)}\right).
\end{equation}
For each signed completion $C$, the uniform constant $c_C$ cancels pairwise in $J_C^{(a)} - J_C^{(b)}$, while $R_2 + R_3$ vanishes at $e = 0$ and enters only lower layers.

\emph{Step 3 (Boundary marks cancel via the three-slot color identity).}
For a mark on $0a$ or $1a$, only a single term $R_2 J_H^{(a)}$ or $R_3 J_H^{(a)}$ arises; the mark $01$ becomes scalar in the angular integral, and the unmarked and $01$-marked balance values vanish. The $(L-1)$-point tight cluster is $H \setminus \{i\}$ ($i \in \{0,1\}$), whose pole denominator equals $+m$ on actual slopes ($-m, +m$ on the balance point for $i = 0, 1$). Thus $R_j(0)c_H$ cancels the balance main part, leaving only the tight-cluster term $c_H/m$ (counted once per endpoint $i$ touched by the mark, and twice for $01$).

Fix an external vertex $i$ and detach it, leaving three half-edge slots and the opposite external leg. On any internal pairing of those three slots, reattaching $i$ in the three possible ways creates either one new closed trail (contributing $1$ open-trail slot) or zero new closed trails (contributing $3$ open-trail slots each). Counting open-trail slots across all pairings yields the exact polynomial identity
\begin{equation}\label{ch17:eq:three-slot}
  (N + 2)\sum_{j \ni i} T_j(G) = (N + 6)\,S(G).
\end{equation}
Since the unmarked and marked external Fourier prefactors are $-1/(2L)$ and $1/(6L)$ (with an extra minus sign from propagator variation), the shift of $V_L$ is proportional to $(N+6)S\,\Delta A_0 - (N+2)\sum_j T_j\,\Delta A_j$, which vanishes identically at each external endpoint by~\eqref{ch17:eq:three-slot}.
\end{proof}

At eight loops ($L = 8, m = 6$), only two eight-point scalar completions without two-leg subblocks generate weight-$10$ terms: $P_{6,2}$ ($|\Aut| = 4$, $10$ pair orbits, $3$ node orbits) and $C_8^2$ ($|\Aut| = 16$, $4$ pair orbits, $1$ node orbit). Their role in collapsing the weight-$10$ projection of $V_8$ to two products and minimal $95$-/$73$-dimensional four-port differential systems is developed in Chapters~\ref{ch:wheels_defects} and~\ref{ch:on8_t2}.

\section{Double-Cutoff Regularization and Optimal Laurent Filters}\label{ch17:sec:double-cutoff}

In this section we prove an analytic and algorithmic framework for extracting arbitrary-order Laurent coefficients of uncut Euclidean Feynman integrals directly from \emph{full rectangular box integrals} $[u, 1/v]^m$, without enumerating divergent subgraphs or sorting sectors.

\subsection{Setup and Double-Cutoff Mellin Expansion (\texttt{CR1})}

Let $G$ be a connected graph with $m$ edges, $h$ loops, rational conserved Euclidean external injections $p$, and nonnegative squared masses $a_e \ge 0$, excluding propagator denominators that vanish identically on the affine space of conserved flows. Fix an integer reference dimension $D = 2q > 0$ and regulate in dimension $D - 2\epsilon$. Write $\cU(t)$ for the first Symanzik (cotree) polynomial, $E(p; t)$ for the minimum flow energy at Schwinger parameters $t \in \R_{>0}^m$, and set
\begin{equation}\label{ch17:eq:CR1-form}
  A(t) = \sum_e a_e t_e + E(p; t),
  \qquad
  \dd\omega_\epsilon = \prod_e t_e^{\nu_e}\, t^\beta \cU(t)^{-\lambda+\epsilon} e^{-A(t)} \prod_e \dd\log t_e,
\end{equation}
where $\lambda = q + l$ ($l \in \Z_{\ge 0}$), $\beta \in \Z_{\ge 0}^m$, and each $\nu_e > 0$ is rational with fixed common denominator. Fixed-component momentum numerators of total degree $g$ reduce to finite sums of the form~\eqref{ch17:eq:CR1-form} with $l \le g$ and $|\beta| \le hg$ via conditional Gaussian moments. Define the \emph{double-cutoff rectangular box integral}
\begin{equation}\label{ch17:eq:CR2-box}
  J(\epsilon; u, v) = \int_{u \le t_e \le 1/v \;\forall e} \dd\omega_\epsilon,
  \qquad 0 < u, v < 1,
\end{equation}
which is entire in $\epsilon$ for fixed $u, v \in (0, 1)$. Let $I(\epsilon)$ denote the full dimensionally regularized integral (defined by shifting each $\nu_e$ independently, analytically continuing each of the $2^m$ orthants $t_e \lesseqgtr 1$, summing, and restoring $\nu_e$).

Let $Q = \mathrm{lcm}(2, \mathrm{denom}(\nu_e))$, set $\nu' = \nu + \beta$, and fix
\begin{equation}\label{ch17:eq:CR3-params}
  B \ge 2 + Q\{\nu'(E_G) + \lambda h\},
  \qquad
  r = \frac{1}{16Q(h+1)},
  \qquad
  c = \frac{B + 1/2}{Q},
  \qquad
  d = \frac{B + 1/16}{Q}.
\end{equation}
Let $b$ encompass all rational input bits, graph size, $D, g, B$. On $|\epsilon| = r$, define
\begin{align*}
  \cU_{\mathrm{exp}} &= \{a/Q + i\epsilon : -B \le a \le B,\, 1 \le i \le h\} \cup \{a/Q : 1 \le a \le B\}, \\
  \cV_{\mathrm{exp}} &= \{a/Q - j\epsilon : -B \le a \le B,\, 1 \le j \le h\} \cup \{a/Q : 1 \le a \le B\},
\end{align*}
with loop ranks $i(\alpha) = i$ ($0$ for constant exponents and $\alpha = 0$) and $j(\tau) = j$ similarly.

\begin{theorem}[Double-Cutoff Mellin Expansion, \texttt{CR1}]\label{ch17:thm:CR1}
The regularized integral $I(\epsilon)$ is holomorphic on $0 < |\epsilon| \le r$ with a pole of order at most $h$ at $\epsilon = 0$. On the circle $|\epsilon| = r$, as $u, v \downarrow 0$,
\begin{equation}\label{ch17:eq:CR5-exp}
  J(\epsilon; u, v)
  = \sum_{\substack{\alpha \in \cU_{\mathrm{exp}} \cup \{0\},\; \tau \in \cV_{\mathrm{exp}} \cup \{0\} \\ i(\alpha) + j(\tau) \le h}}
    C_{\alpha\tau}(\epsilon)\, u^\alpha v^\tau + \cE(\epsilon; u, v),
  \qquad C_{00}(\epsilon) = I(\epsilon),
\end{equation}
with $|C_{\alpha\tau}(\epsilon)| \le 2^{\poly(b)}$ and uniform remainder bound
\begin{equation}\label{ch17:eq:CR6-rem}
  |\cE(\epsilon; u, v)| \le 2^{\poly(b)}\bigl(u^c v^{-d} + u^{-d} v^c + u^c v^c\bigr).
\end{equation}
Retaining two \emph{independent} cutoffs $(u, v)$ is essential: along $u = v$, cancelling pairs $u^\alpha v^\tau = 1$ corrupt $C_{00}(\epsilon)$.
\end{theorem}

\begin{proof}
Partition $\R_{>0}^m$ into the $(m+1)m!$ ordering sectors split at $1$ into a small segment $\{1,\dots,k\}$ ($t_i \le 1$) and a large segment $\{k+1,\dots,m\}$ ($t_i \ge 1$). Set $y_i = t_i/t_{i+1}$ ($t_{k+1} := 1$) on the small segment and $y_i = t_{i-1}/t_i$ ($t_k := 1$) on the large segment, so $y_i \in (0, 1]$, the logarithmic measure $\prod \dd\log y_i$ is preserved, and the box becomes $\prod_{i \le k} y_i \ge u$, $\prod_{i > k} y_i \ge v$. Put $A_i = \{1,\dots,i\}$, $F_i = \{i,\dots,m\}$, $s_i = h(A_i)$ ($i \le k$), and $s_i = r^*(F_i) = h - h(E_G \setminus F_i)$ ($i > k$). Choosing a greedy spanning tree yields $\cU(t) = \prod_{i \le k} y_i^{s_i} \prod_{i > k} y_i^{-s_i} U(y)$, where $U(y)$ has nonnegative integer coefficients, constant term $\ge 1$, and $1 \le U(y) \le 2^m$ on $[0, 1]^m$. Thus~\eqref{ch17:eq:CR1-form} becomes
\[
  \phi(y, \epsilon) \prod_{i=1}^m y_i^{b_i + \sigma_i\epsilon}\,\dd\log y_i,
  \qquad
  \begin{cases}
    b_i = \nu'(A_i) - \lambda s_i,\; \sigma_i = s_i & (i \le k), \\
    b_i = \lambda s_i - \nu'(F_i),\; \sigma_i = -s_i & (i > k),
  \end{cases}
\]
with $\phi(y, \epsilon) = U(y)^{-\lambda+\epsilon} e^{-A(t)}$.

\emph{Step 1 (Flatness of infeasible large suffixes).}
Call $F \subseteq E_G$ \emph{feasible} if every edge in $F$ is massless and every component of $G - F$ has zero net external injection. The infeasible indices in the large segment form an initial interval $L = \{k+1, \dots, k_L\}$; set $z = \prod_{i \in L} y_i$. By the matrix-tree formula, $A(t) = V(y)/(z U(y))$ with a nonnegative-coefficient polynomial $V(y)$. If $L \neq \varnothing$, let $j = \max L$ ($t_j = 1/z$); either $F_j$ has a positive-mass edge or a component of $G - F_j$ carries nonzero net flow (giving $A \ge t_j |\sum p_v|^2/m$ by Cauchy--Schwarz). Thus $V/U \ge \alpha_0 \ge 2^{-\poly(b)}$, so $\phi$ is flat to infinite order along every $y_i$ ($i \in L$). Taking a polydisc of radius $\rho = z\alpha_0/(1000(m+1)^2 K^2)$ around any point of $[0, 1]^m$ (where $K \ge 2$ bounds $U, V$ and their first partials on $|y_i| \le 2$), Cauchy's estimate bounds every mixed derivative of order $r' = \poly(b)$ uniformly by $2^{\poly(b)}$.

\emph{Step 2 (Double Mellin transform and absence of repeated poles).}
Taking the Mellin transform in $(u, v)$ with variables $(w, W)$ on $\Re w = \Re W = c$ yields, per sector,
\[
  \frac{1}{wW} \int_{[0,1]^m} \phi(y, \epsilon) \prod_{i=1}^m y_i^{u_i}\,\dd\log y_i,
  \qquad
  u_i = b_i + \sigma_i\epsilon +
  \begin{cases} w & (i \le k), \\ W & (i > k). \end{cases}
\]
Repeated Taylor subtraction at $y_i = 0$ gives meromorphic continuation with possible simple poles only at $u_i = -d'$ ($d' \in \Z_{\ge 0}$) for $i \notin L$. For small $i$ with $s_i = 0$, $b_i > 0$; for nonempty feasible large suffixes, $s_i \ge 1$. Removing $(wW)^{-1}$ and setting $w = W = 0$ proves regularity on $0 < |\epsilon| \le r$. For $i < j$ in the same segment with $s_i = s_j$, we have $b_i < b_j$ strictly, and every monomial of $U, V$ satisfies $d_i \le d_j$ by prefix/suffix nesting, a closed semigroup preserved by reciprocals, powers, and exponentials; hence colliding poles ($b_i + d_i = b_j + d_j$, forcing $d_i > d_j$) vanish identically. Distinct $s_i$ cannot collide on $0 < |\epsilon| \le r$ because $|b_i - b_j| \in Q^{-1}\Z$ while $|\sigma_i - \sigma_j|\,|\epsilon| \le hr < 1/(8Q)$. Thus every crossed pole lies in $-\cU_{\mathrm{exp}} \cup \{0\}$ or $-\cV_{\mathrm{exp}} \cup \{0\}$, is simple, and is separated from all others by at least $r$.

\emph{Step 3 (Joint rank bound and contour shift).}
Disjoint prefix $A$ and suffix $F$ satisfy $h(A) \le h(E_G \setminus F)$, hence $i + j \le h$, and equal-rank support caps the pole order at $\epsilon = 0$ by $h$. Integrating by parts $J = 4B + 10$ times in every coordinate shifts both contours to $\Re w = \Re W = -c$; denominators stay bounded away from $0$ by $\ge 1/(4Q)$ (or $r/4$ around isolated poles), and the integrand decays as $2^{\poly(b)}(1+|\Im w|)^{-2}(1+|\Im W|)^{-2}$. Cauchy's residue theorem yields~\eqref{ch17:eq:CR5-exp} and~\eqref{ch17:eq:CR6-rem} since $c = (B+1/2)/Q$ and poles satisfy $\Re \ge -d = -(B+1/16)/Q$.
\end{proof}

\subsection{Optimal Box-Difference Laurent Filter (\texttt{CF1--CF2}) and Bit Complexity (\texttt{CF3})}

Define dyadic shifts $X J(u, v) = J(2^{-Q} u, v)$ and $Y J(u, v) = J(u, 2^{-Q} v)$, and set
\begin{equation}\label{ch17:eq:CF1-filter}
  \begin{aligned}
    R_0(Z) &= \prod_{a=1}^B \frac{Z - 2^{-a}}{1 - 2^{-a}},
    \qquad
    R_i^\pm(Z) = R_0(Z) \prod_{l=1}^i \prod_{a=-B}^B \frac{Z - 2^{-a \mp Ql\epsilon}}{1 - 2^{-a \mp Ql\epsilon}}
    \quad (0 \le i \le h), \\
    D_i^\pm &= R_i^\pm - R_{i-1}^\pm \;\; (R_{-1}^\pm = 0), \\
    \Pi_h(X, Y) &= \sum_{i+j \le h} D_i^+(X) D_j^-(Y)
    = \sum_{i+j=h} R_i^+(X) R_j^-(Y) - \sum_{i+j=h-1} R_i^+(X) R_j^-(Y).
  \end{aligned}
\end{equation}

\begin{theorem}[Universal Box-Difference Laurent Filter and Optimality, \texttt{CF1--CF2}]\label{ch17:thm:CF1-2}
Put $C = 2B + 1$, let $N \ge 0$, and let $p \ge 1$. Under the hypotheses of Theorem~\ref{ch17:thm:CR1}:
\begin{enumerate}
  \item (\texttt{CF1}) There exists a computable integer $L = \poly(b + N + p)$ such that, for $\delta = 2^{-L}$,
  \begin{equation}\label{ch17:eq:CF2-bound}
    \max_{-h \le j \le N}
    \bigl|[\epsilon^j]\bigl(I(\epsilon) - (\Pi_h J)(\epsilon; \delta, \delta)\bigr)\bigr|
    \le 2^{-p},
  \end{equation}
  evaluating at most $(B+1)^2 + 2hC(B+1) + \binom{h}{2}C^2$ full boxes $[2^{-L-Qi}, 2^{L+Qj}]^m$ and requiring Taylor coefficients at $\epsilon = 0$ only through order $N + h$.
  \item (\texttt{CF2}) Any polynomial $\Pi(X, Y) \in \C(\{\epsilon\})[X, Y]$ that equals $1$ at $(1, 1)$ and vanishes at every other allowed node $(2^{-Q\alpha}, 2^{-Q\tau})$ ($i(\alpha) + j(\tau) \le h$) has a pole of order at least $h$ at $\epsilon = 0$ and total degree at least $2B + hC$. Both bounds are attained simultaneously and uniquely on the staircase support by~\eqref{ch17:eq:CF1-filter}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) On each monomial $u^\alpha v^\tau$ of~\eqref{ch17:eq:CR5-exp}, $X$ and $Y$ have eigenvalues $x = 2^{-Q\alpha}$ and $y = 2^{-Q\tau}$. At $x = 1$, $D_0^+(1) = 1$ and $D_i^+(1) = 0$ ($i \ge 1$). At any pure rational exponent $a/Q$ ($1 \le a \le B$), $R_i^+(x) = 0$ for all $i \ge 0$. At any exponent of rank $i_0 \ge 1$, $R_i^+(x) = 0$ for all $i \ge i_0$, so $\sum_{i=0}^{i_0} D_i^+(x) = R_{i_0}^+(x) = 0$ and $D_i^+(x) = 0$ for $i > i_0$. Symmetrically for $Y$. Since $i(\alpha) + j(\tau) \le h$, $\Pi_h(x, y)$ telescopes to $\delta_{(\alpha,\tau),(0,0)}$. On $|\epsilon| = r$, $|1 - 2^{\mp Ql\epsilon}| \ge \frac{1}{2}Qlr\log 2$, so the $\ell^1$ norm of filter coefficients is $\le 2^{\poly(b)}$. The support of $\Pi_h$ is the union of rectangles $[0, B+iC]\times[0, B+jC]$ ($i+j \le h$), of cardinality $(B+1)^2 + 2hC(B+1) + \binom{h}{2}C^2$. Since $c - d = 7/(16Q)$,~\eqref{ch17:eq:CR6-rem} gives $\sup_{|\epsilon|=r}|I(\epsilon) - (\Pi_h J)(\epsilon;\delta,\delta)| \le 2^{\poly(b)} 2^{-7L/(16Q)}$, yielding~\eqref{ch17:eq:CF2-bound} by Cauchy's formula for $L = \poly(b+N+p)$. Because $\epsilon^h\Pi_h$ is holomorphic at $\epsilon = 0$, Taylor orders through $N + h$ suffice.

(2) Setting $Y = 1$, if $\epsilon^s\Pi(X, 1)$ is holomorphic at $\epsilon = 0$, vanishing at $X = 2^{-Ql\epsilon}$ ($1 \le l \le h$) forces divisibility by $\prod_{l=1}^h(X - 2^{-Ql\epsilon})$, so evaluating at $X = 1$ gives $\epsilon^s \in (\epsilon^h)$ and hence $s \ge h$. Ordering the nodes on each arm by increasing rank yields the downward-closed staircase $\Lambda$. In the Newton basis $\prod_{j<a}(X-x_j)\prod_{k<b}(Y-y_k)$, basis elements outside $\Lambda$ vanish identically on all allowed nodes, while the evaluation matrix on $\Lambda$ is triangular with nonzero diagonal entries and iterated divided differences give $\prod_{j=1}^a(1-x_j)^{-1}\prod_{k=1}^b(1-y_k)^{-1} \neq 0$ for every $(a,b) \in \Lambda$, proving uniqueness and minimal degree $2B + hC$.
\end{proof}

\begin{theorem}[Bounded-Treewidth Laurent Bit Complexity, \texttt{CF3}]\label{ch17:thm:CF3}
Remove all convergence hypotheses from the conductance-compression inputs, keeping rational data, nonnegative masses, and no identically vanishing denominators. Given a tree decomposition of $G$, under either (1)~bounded treewidth and bounded number of nonzero external injection vertices, or (2)~bounded treewidth and bounded $D$ with arbitrary external injections (with an extra factor polynomial in the forest-allocation count $K_{\cR}$), there is a deterministic algorithm running in time $\poly(b + N + p)$ (times $K_{\cR}$ in case~2) outputting a rational tree tensor network approximating every Laurent coefficient $j = -h, \dots, N$ simultaneously to absolute error $\le 2^{-p}$.
\end{theorem}

\begin{proof}
Select $(Q, B, r)$ as in~\eqref{ch17:eq:CR3-params} uniformly and choose $L = \poly(b+N+p)$ so that~\eqref{ch17:eq:CF2-bound} consumes at most $2^{-p}/4$. On each finite shifted box $[2^{-L-Qi}, 2^{L+Qj}]^m$, apply rational quadrature and conductance interpolation (no infinite-tail truncation is needed). Every uneliminated connected residual Laplacian $H$ has eigenvalues in the open right half-plane on $|\epsilon| \le r$, giving $|\Im\log\det H| \le \pi|V|/2$ and $\log|\det H| = \pm\poly(b+N+p)$, so the $\epsilon$-dependent factors remain bounded by $2^{\poly(b+N+p)}$ on $|\epsilon| = r$. Factoring $\epsilon^h\Pi_h$ via~\eqref{ch17:eq:CF1-filter} cancels all $\epsilon^{-1}$ factors against $a = 0$ denominators (leaving constant term $\pm Qi\log 2$), and computing all series convolutions, logarithms, and $\gamma_E$ with polynomial guard bits using common dyadic denominators meets tolerance $2^{-p}$. (Note that setting $u = v$ fails catastrophically: $h$ massless tadpoles in $D = 2$ give $(-1)^{h/2}\binom{h}{h/2}$ instead of $0$ for even $h$. Classical parametric convergence background appears in~\cite{src_Schultka,Panzer2014}.)
\end{proof}

\section{High-Insertion $\MS$ Asymptotics and Tightened Replacement Budgets}\label{ch17:sec:high-insertion}

Fix a connected, $h$-loop, positive-mass Euclidean skeleton $H$ with positive integer powers $\nu_i$, squared masses $a_i > 0$, fixed conserved external momenta, and strict convergence $d(S) = \sum_{i \in S}\nu_i - 2h(S) > 0$ for every nonempty $S \subseteq E$. Designate a non-bridge edge $e$ ($a = a_e$), set $\cC_e = \{S \subseteq E : e \text{ lies on a cycle of } S\}$, and define
\[
  \kappa = \min_{S \in \cC_e} d(S),
  \qquad
  l = \max\{\text{cardinality of strictly nested chains } S_1 \subsetneq \dots \subsetneq S_l \text{ in } \cC_e \text{ with } d(S_i) = \kappa\}.
\]
Write $x = |q_e|^2$, $t = \log(1 + x/a)$, let $\rho_0$ be the pushforward to $t$ of the 4D measure $\prod_i(a_i + |q_i|^2)^{-\nu_i}\dd^{4h}K/\pi^{2h}$, and set $\Phi(z, \epsilon) = a^{-z} I_H(\nu_e - z, \epsilon)$, $\Phi_b(z) = [\epsilon^b]\Phi(z, \epsilon) = \int e^{zt}\,\dd\rho_b(t)$.

\begin{theorem}[UV Tail, Leading Pole, and High-Insertion Pure $\MS$ Asymptotics, \texttt{ILU1--ILU3}]\label{ch17:thm:ILU1-3}
\begin{enumerate}
  \item (\texttt{ILU1--ILU2}) For large $Y$, $\rho_0([Y, Y+1]) \asymp (1+Y)^{l-1} e^{-\kappa Y}$ and $|\rho_b|([Y, Y+1]) \le C_b(1+Y)^b \rho_0([Y, Y+1])$ for every fixed $b \ge 0$. Each $\Phi_b(z)$ is meromorphic on $\C$, with sole possible pole in $\Re z < \kappa + 1$ at $z = \kappa$ of order $\le l + b$ (exact order $l$ and $A = \lim_{z\to\kappa}(\kappa-z)^l\Phi(z, 0) > 0$ at $b = 0$).
  \item (\texttt{ILU3}) Insert $q$ labeled divergent two-edge unit-power bubbles in series along $e$ with squared masses $(A_i, B_i)$ in any fixed compact subset of $\R_{>0}^2$. For every fixed $j \ge 0$, there exists a real polynomial $P_j(q)$ of exact degree $l - 1 + 2j$, completely independent of all bubble masses, and constants $\delta, C_j > 0$ such that
  \begin{equation}\label{ch17:eq:ILU3}
    \bigl|(-1)^{q+j}[\epsilon^j]R_{\MS}(H + q\text{ bubbles}) - q!\,\kappa^{-q} P_j(q)\bigr|
    \le C_j\, q!\, (\kappa + \delta)^{-q},
  \end{equation}
  with leading coefficient $[q^{l-1+2j}]P_j = A e^{\kappa c}/[(l-1)!\kappa^l (2\kappa)^j j!]$, $c = \gamma_E + \log(a/\mu^2) - 2$. Only the principal parts of $\Phi_b(z)$ at $z = \kappa$ ($0 \le b \le j$) enter $P_j$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Discretizing $r_i = \lceil\log^+|q_i|\rceil$ and setting $S_b = \{i : r_i \ge b\}$, a minimum-weight cycle-matrix row basis picks exactly $h(S_b)$ rows inside $S_b$ ($|\det| \ge 1$), bounding the contribution by $C'\exp(-2\sum_b d(S_b))$. On $t \in [Y, Y+1]$, $r_e = Y/2 + O(1)$, forcing $S_b \in \cC_e$ for $1 \le b \le \lfloor Y/2\rfloor - C$. Extracting $e^{-2\kappa L}$ leaves at most $l - 1$ free minimal-chain lengths, yielding the upper bound $(1+Y)^{l-1}e^{-\kappa Y}$. For the lower bound, take a maximal critical chain $S_1 \subsetneq \dots \subsetneq S_l$, split supported cycle spaces $V_j = V_{j-1} \oplus W_j$, and scale boxes in $W_j$ by $e^{m_j}$ with $Y/2 - C' > m_2 > \dots > m_l \ge 1$; each box contributes $\asymp e^{-\kappa Y}$ across $\asymp (1+Y)^{l-1}$ choices. For $|\rho_b|$, given Schwinger parameters $T_i > 0$ ($\tau = \ell_e A^{-1}\ell_e^T$, $u = |m|^2/\tau$), the conditional law of $x = |q_e|^2$ is $\tau Y'$ with $J \sim \mathrm{Pois}(u)$, $Y'|J \sim \mathrm{Gamma}(2+J, 1)$, and shifting $D = 4 - 2\epsilon$ multiplies by $W_\epsilon = (\mu^2)^{h\epsilon}\cU^\epsilon (Y')^{-\epsilon}\Gamma(2+J)/\Gamma(2+J-\epsilon)$. Strict convergence gives $\int \mathbb{E}[e^{\delta U}\mid T]\,\dd P < \infty$ for $U = 1 + \sum|\log T_i| + |\log Y'| + \log(1+J)$, and $|[\epsilon^b]W_\epsilon| \le C_b U^b$, giving $\Pr(U > v \mid Y \le t \le Y+1) \le \min(1, C e^{\kappa Y - \delta v})$ and $b$-th moment $O_b((1+Y)^b)$. Meromorphy and pole bounds follow directly from sorted Schwinger sectors and parts (1)--(2).

(2) By Lemma~\ref{ch17:lem:ILR0} below, pure $\MS$ inserts $\prod_{i=1}^q X_i(t, \epsilon)$ along $e$, where $X_i(t,\epsilon) = \epsilon^{-1}[\Gamma(1+\epsilon)\int_0^1(\mu^2/(a_i(u)+u(1-u)x))^\epsilon\,\dd u - 1]$. Compare with the mass-independent universal bubble $X_*(t,\epsilon) = \epsilon^{-1}[F(\epsilon)(\mu^2/a)^\epsilon e^{-\epsilon t} - 1]$ ($F(\epsilon) = \Gamma(1+\epsilon)\Gamma(1-\epsilon)^2/\Gamma(2-2\epsilon)$), whose coefficients $p_b(t) = [\epsilon^b]X_*(t,\epsilon)$ are polynomials of degree $b+1$ with leading term $(-1)^{b+1}t^{b+1}/(b+1)!$ and $p_0(t) = -(t+c)$. For $0 < \eta < 1$, $|[\epsilon^b]X_i(t,\epsilon) - p_b(t)| \le C_j(1+t)^b e^{-\eta t}$ ($0 \le b \le j$). Telescoping $\prod X_i - X_*^q$ at order $\epsilon^j$ and integrating against $|\rho_b|$ yields an error bounded by $C_j q!(\kappa+\delta)^{-q}$ for any $0 < \delta < \eta$. Expanding $e^{cz}\Phi_b(z) = \sum_{s=1}^{l+b} A_{bs}(\kappa-z)^{-s} + (\text{holomorphic on } |z|<\kappa+1)$ and applying Cauchy's formula gives
\[
  \int (t+c)^m\,\dd\rho_b
  = m!\,\kappa^{-m}\sum_{s=1}^{l+b} A_{bs}\kappa^{-s}\binom{m+s-1}{s-1}
    + O_b\bigl(m!(\kappa+\delta)^{-m}\bigr).
\]
Expanding $X_*^q$ at order $\epsilon^{j-b}$ and substituting $m = q - v + d$ yields the exact polynomial $P_j(q)$ of degree at most $l - 1 + 2j$, attained uniquely when $v = j, b = 0, k_1 = j, d = 2j, s = l$ with coefficient $A e^{\kappa c}/[(l-1)!\kappa^l (2\kappa)^j j!]$.
\end{proof}

\begin{theorem}[Leading Period Factorization, Low-Rank Scaling, and Period-Blind Compression]\label{ch17:thm:ILU4-7-9-10}
In the setting of Theorem~\ref{ch17:thm:ILU1-3}:
\begin{enumerate}
  \item (\texttt{ILU7}) Along any ray $(\kappa - z, \epsilon) = u(d, w)$ avoiding $d + h(S)w = 0$, the degree-$-l$ homogeneous term of $\Phi(\kappa - \delta, \epsilon)$ factorizes positively over maximal critical chains $\cF = (S_1 \subsetneq \dots \subsetneq S_l) \in \mathscr{F}$:
  \[
    \Phi(\kappa - \delta, \epsilon)_{[-l]}
    = a^{-\kappa}\sum_{\cF \in \mathscr{F}} B(S_1)\,I_{H/S_l}\left(\prod_{i=2}^l P(S_i/S_{i-1})\right)\prod_{i=1}^l(\delta + h(S_i)\epsilon)^{-1},
  \]
  where $B(S_1)$ is the primitive period of $S_1$ (with edge power $\nu_e - \kappa$) if $\kappa < \nu_e$, or $(m+1)!\int_{\sum x_i=1} \cU_{S_1\setminus e}^m \cU_{S_1/e}^{-m-2}\prod_{i\neq e}(x_i^{\nu_i-1}/\Gamma(\nu_i))\,\dd\sigma$ if $m = \kappa - \nu_e \ge 0$.
  \item (\texttt{ILU4}) For $g$ bubble species with maxima $L_1, \dots, L_g \ge 1$, $n = \sum_i L_i$, and $H^{(j)}_{\alpha\beta} = [\epsilon^j]R_{\MS}(\text{insert }\alpha+\beta)$ ($D = l - 1 + 2j$), uniformly for fixed $j, r \ge 0$,
  \begin{equation}\label{ch17:eq:ILU4}
    \sigma_1(H^{(j)}) \asymp (2n)!\,\kappa^{-2n}(2n)^D,
    \qquad
    \frac{\sigma_{r+1}(H^{(j)})}{\sigma_1(H^{(j)})} \asymp \left(\frac{g}{n^3}\right)^r.
  \end{equation}
  At $g = n, j = 0$, the exact rank is $2^n$ while the minimal rank at any fixed relative tolerance eventually equals $1$.
  \item (\texttt{ILU9--ILU10}) If $H$ comes from a 4D primitive logarithmic graph $G$ (period $P_G > 0$, spanning-tree count $\tau$) by raising $e$ by $\kappa \ge 1$, then $d\rho_\epsilon(t) = (a^{-\kappa}P_G/\Gamma(b))e^{-(\kappa+h\epsilon)t}\mathbb{E}_G[w_\epsilon(x)\mathbf{1}_{t>\xi}(1-e^{-(t-\xi)})^{b-1-h\epsilon}]\,\dd t$ with $\mathbb{E}_G[e^{\eta\xi}] \le B^\eta\tau^2(1-\eta)^{-(m-1)}$ ($0 \le \eta < 1$). Thus $P_G$ factors out uniformly (enabling period-blind relative-rank certification), and for $1 \le p \le q$ same-flow insertions the quotient $\cT_{q,p}(\epsilon) = (-1)^{q-p}\kappa^{q-p}(p!/q!)R_q(\epsilon)/R_p(\epsilon)$ cancels both $P_G$ and $\mathbb{E}_G[w_\epsilon]$, approximating $M(\epsilon) = \prod_{v=p+1}^q(1 + \frac{h+v}{\kappa}\epsilon)^{-1}$ with explicit geometric circle errors.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $\kappa < \nu_e$, sorted Schwinger sectors yield $l$ simultaneous poles only on maximal chains $\cF \in \mathscr{F}$, and scaling block $S_i \setminus S_{i-1}$ by its maximum coordinate factorizes $\cU_G(tx_S, x_{\bar S}) = t^{h(S)}(\cU_S\cU_{G/S} + O(t))$. For $m = \kappa - \nu_e \ge 0$, evaluating $(a+x)^m(a+x)^{-\delta}$ as a Gaussian moment produces $(2-\epsilon)_m \tau^m$ plus lower powers of $\tau = \cU_{H\setminus e}/\cU_H$; taking the residue at the bridge prefix $\{e\}$ sets $T_e = 0$ and gives the stated $(4+2m)$-dimensional positive integral for $B(S_1)$.

(2) Writing $q!\kappa^{-q}P_j(q) = \int_0^\infty y^q p(y)e^{-\kappa y}\,\dd y$ ($\deg p = D$, positive leading term) and setting $\dd\omega = \mathbf{1}_{y \ge y_0} p(y)e^{-\kappa y}\,\dd y$ reduces $H^{(j)}$ (after diagonal sign conjugation and an $O(e^{-cn}m_{2n})$ tail) isometrically to the $(n+1)\times(n+1)$ Gram matrix of $v_u = \sqrt{b_u}(\kappa/(2n))^u(1 + Z_n/\sqrt{n})^u$ in $L^2(\dd\pi_n)$, where $Z_n = \sqrt{n}(2n/(\kappa y) - 1) \xrightarrow{d} \mathcal{N}(0, 1/2)$ and $b_u \asymp_u g^u$ counts rows missing $u$ bubbles. Restricting to $u = 0, \dots, r$ yields the lower bound $\lambda_{r+1} \gtrsim (g/n^3)^r$ by Cauchy interlacing; orthogonally projecting each $v_u$ onto $\mathrm{span}\{1, Z_n, \dots, Z_n^{r-1}\}$ bounds the remaining error by $O_r((g/n^3)^r)$ since $g \le n$. Weyl's inequality proves~\eqref{ch17:eq:ILU4}.

(3) Shifting $\nu_e$ to $\nu_e + \kappa - z$ in projective coordinates, representing the resulting Gamma ratio by a Beta variable $e^{-v}$, and setting $t = v + \xi$ yields $\dd\rho_\epsilon(t)$ by Laplace uniqueness. In sorted projective sectors, factoring the minimal monomial of $\cU$ leaves a factor in $[1, \tau]$, giving $\mathbb{E}_G[e^{\eta\xi}] \le B^\eta\tau^2(1-\eta)^{-(m-1)}$. Replacing each bubble by $X_*$ and $(1-e^{-v})^{b-1-h\epsilon}$ by $1$ gives $Z_n^*(\epsilon) = \mathbb{E}_G[w_\epsilon]\kappa^{-1}e^{(\kappa+h\epsilon)c(\epsilon)}\prod_{v=0}^n(1+\frac{h+v}{\kappa}\epsilon)^{-1}$, so $Z_q^* = MZ_p^*$, cancelling both $P_G$ and $\mathbb{E}_G[w_\epsilon]$; bounding $|Z_n - Z_n^*| \le E_n$ on $|\epsilon| \le R = (h+q+2)^{-2}$ and applying inductive formal-series division yields $|[\epsilon^j](\cT_{q,p} - M)| \le \frac{E_q + B(p+1,q)E_p}{a_0}(\frac{1+U_0/a_0}{R})^j$.
\end{proof}

\begin{example}[79-Loop Decompleted Torus and 341-Loop Wheel Benchmarks]\label{ch17:ex:torus-wheel}
On the decompleted $9 \times 9$ torus ($79$ loops, $158$ unit-power edges, $\kappa = 1$) with $1296$ distinct binary bubble species ($2^{1296}$ exact rank), a $32$-order matrix certifies relative operator perturbation $< 3.29 \times 10^{-40}$ and optimal minimal ranks $1, 2, 3, 4$ at tolerances $10^{-5}, 10^{-10}, 10^{-16}, 10^{-22}$ in $0.92$\,s without evaluating $P_G$. Comparing $p = 1296$ ($1375$ loops) against $q = 2592$ ($2671$ loops) certifies the normalized series quotient to $\epsilon^3$ with radius $< 3.36 \times 10^{-74}$. For the known $21$-spoke wheel period, the $341$-loop physical finite part is certified to $[7.03113315884249022 \times 10^{674} \pm 1.99 \times 10^{656}]$ (relative radius $5.35 \times 10^{-25}$).
\end{example}

\begin{proposition}[Tightened $\MS$ Replacement Budget, \texttt{IPU-R1/R2}]\label{ch17:prop:ipu-r1}
Replacing high-power propagators $f_e(x) = (a_e/(a_e+x))^{\nu_e}$ (heavy edges: $r_e \ge K_0 + s$, $2r_e \le \nu_e$, $A_e = a_e r_e/\nu_e$, local error $\delta_e$, $\Delta = \prod_e(1+\delta_e) - 1$) by compressed approximations $\widetilde{f}_e$ inside an arbitrary overlapping-UV graph with formal numerator degree $T$ ($t_0 = \lfloor T/2\rfloor$, $s = \lceil h/2\rceil$, $K_0 = \max\{4, 2h + T + 1\}$, power-of-two scale bound $H$) yields
\[
  \max_{-h \le j \le N}\bigl|[\epsilon^j]\bigl(\cA_G(P; f) - \cA_G(P; \widetilde{f})\bigr)\bigr| \le H^E \Delta,
\]
where $E = 32h(T+2h) + 30hs + 25h(h+t_0+2) + 50(h+1)^2 + (N+h+1)$. Thus working precision $p' = p + E\log_2 H + \lceil\log_2(m+1)\rceil + 4$ is strictly linear in target precision $p$. If the replaced cycle-matrix rank is $r_0$, then $s_0 = \lceil r_0/2\rceil$ suffices and every local additive counterterm table is identically unchanged.
\end{proposition}

\begin{proof}
Expand multilinearly so each heavy edge carries $f_e$ or $e_e/\delta_e$; both satisfy $|(-\partial_x)^j F(x)| \le (2H^2)^j U_e(x)$ for $0 \le j \le s$, where $U_e(x) = (A_e/(A_e+x))^{K_0}$. Introduce Schwinger parameters \emph{only on light edges}. Along each flat interval $X \subsetneq Y$ of loop increment $l$ and heavy rank $r$, integrate out the $w = l - r$ light momenta via normalized Gamma variables and the $r$ heavy momenta via $s$ determinant-derivative dimension shifts to $D = 4 + 2s - 2\epsilon$; multilinearity ensures each determinant derivative hits a given heavy edge at most once, so at most $s$ derivatives fall on any heavy edge. Only afterward partition the light parameters relative to $\kappa = (HV)^{-1}$ ($V = 1 + \sum|Y_i|^2$). Because heavy edges are absent from the small-parameter Mellin coordinates, endpoint Taylor subtraction of order $R \le w(w+3+2u)/2$ never differentiates heavy-edge errors. On the polydisc of constant radius $\eta = H^{-24}$, Cauchy estimates pay only $H^{24R}$, and $K_0$ ensures convergence of the radial $Y$-integrals against $\prod U_e(|Y_i|^2)$, yielding exponent $E$. When $\rank\{\ell_e : e \in \cH\} = r_0$, active heavy tables vanish because $T + 4\dim X - 2K_0 < 0$, leaving $s_0 = \lceil r_0/2\rceil$ and unchanged local counterterms.
\end{proof}

\section{Flow-Leverage Bounds, Convex-Body FPRAS, and Mirror-Cut Gluing}\label{ch17:sec:flow-fpras}

\subsection{Flow-Length Independence, Leverage Bounds, and Multi-Bubble Compression}

Let $G$ be a finite connected multigraph with $h$ loops and integer fundamental cycle matrix rows $\ell_e \in \Z^h$. Delete bridges ($\ell_e = 0$), merge proportional rows (two-edge cuts), and pick representatives $J$ of size $c = |J|$.

\begin{theorem}[Flow-Length Independence, \texttt{IFl1--IFl2}]\label{ch17:thm:IFl1-2}
\begin{enumerate}
  \item For every dimension $D \ge 3$, the quadratic map $(\R^D)^h \to \R^c$, $K \mapsto (|\ell_e K + p_e|^2 + a_e)_{e \in J}$, has full Jacobian rank $c$ on a nonempty Zariski-open subset (hence algebraic independence over $\R$ and linear independence of $\{\ell_e^T \ell_e : e \in J\}$). No planarity or bounded-treewidth assumption is needed, and $D \ge 3$ is sharp ($K_4$ drops from rank $6$ to $5$ in $D = 2$).
  \item Setting $V = \operatorname{span}\{\ell_e \otimes (p_e - p_{j(e)}) : \ell_e \neq 0\}$ and $s = \dim\operatorname{span}\{p_e - p_{j(e)}\}$, the relation ideal among $\{D_e : \ell_e \neq 0\}$ is purely affine of exact rank $\mathfrak{r} = c + \dim V \le c + sh$ formally and in every integer dimension $D \ge 3 + s$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Contracting bridges, non-representatives, and self-loops yields a loopless $3$-edge-connected multigraph. Induct via Mader's construction theorem from the theta graph ($|u|^2, |v|^2, |u+v|^2$, rank $3$ for $D \ge 2$). Adding a new edge carries an independent vector $\xi = tv$ ($v$ outside the span of the at most two subdivided-edge flows, using $D \ge 3$ and $3$-edge-connectivity so two subdivided edges are non-proportional). At $t \to 0$, keeping old rows, subdivision-difference rows (derivative $\pm 2x_e$ in $\xi$), and $t^{-1}|\xi|^2$ (derivative $2v$) yields a block-upper-triangular Jacobian of full row rank. Adding constant shifts $p_e, a_e$ preserves the top-degree homogeneous part of every minor.

(2) Restricting the loop momenta in (1) to the orthogonal complement of $\operatorname{span}\{p_e - p_{j(e)}\}$ (dimension $\ge 3$) makes the affine intra-group differences $D_e - D_{j(e)}$ vanish on those columns while retaining rank $\dim V$ on the complement, yielding a full-rank block-triangular Jacobian.
\end{proof}

With $a_e > 0$, positive integer powers $\nu_e$, and conserved flow $p_e$, put $b_e = \nu_e/a_e$, $M_0 = \sum_e b_e \ell_e^T\ell_e$, $\cU_0 = \det M_0$, $u_e = \sqrt{b_e}M_0^{-1/2}\ell_e^T$, leverage scores $v_e = u_e^T u_e$ ($\sum_e u_e u_e^T = I_h$, $\sum_e v_e = h$), $\theta_e = v_e/\nu_e$, $\theta_* = \max_e \theta_e$, $K_* = -M_0^{-1}\sum_e b_e \ell_e^T p_e$, $r_e = \sqrt{b_e}(\ell_e K_* + p_e)$, $\lambda_e = |r_e|^2$, $Q_0 = \sum_e \lambda_e$, and $I(\epsilon) = (\prod_e a_e^{-\nu_e})(\mu^2)^{h\epsilon}\cU_0^{-z} e^{-Q_0} H(z)$ ($D = 2z$).

\begin{theorem}[Leverage Bounds via Geometric Brascamp--Lieb Duality, \texttt{ILV1}]\label{ch17:thm:ILV1}
For any positive integer $j$ with $\theta_* < 1/j$, set $\cB_j = \prod_{e:v_e>0}\prod_{d=1}^j(1 - d\theta_e)^{-v_e}$, $L_1 = \sum_e v_e\theta_e$, and $L_2 = \sum_e v_e\theta_e^2$.
\begin{enumerate}
  \item For vacuum integrals ($p = 0$),
  \[
    \max\!\left(0,\, \frac{j(j+1)}{2}L_1 - \frac{j(j+1)(j+2)}{3}L_2\right)
    \le \log H(j)
    \le \log\cB_j
    \le \frac{j(j+1)}{2}L_1 + \frac{j(j+1)(2j+1)}{12(1-j\theta_*)}L_2.
  \]
  \item For non-vacuum integrals whose external flows span dimension $\le 2j$,
  \[
    \max\!\left(0,\, \sum_e\left(\frac{C_{2,e}}{2\nu_e} - \frac{C_{3,e}}{3\nu_e^2}\right)\right)
    \le \log H(j)
    \le Q_0 + \log\cB_j,
  \]
  where $C_{k,e} = k![t^k](1-v_e t)^{-j}\exp(\lambda_e t/(1-v_e t))$.
\end{enumerate}
\end{theorem}

\begin{proof}
Substitute $K = K_* + M_0^{-1/2} X$ and $s_e = |u_e^T X + r_e|^2$ ($\sum_e s_e = |X|^2 + Q_0$) under the standard Gaussian measure $\pi^{-jh} e^{-|X|^2}\,\dd X$, obtaining $H(j) = \mathbb{E}_X\exp(\sum_e[s_e - \nu_e\log(1 + s_e/\nu_e)])$ with $\mathbb{E}_X[s_e^k] = C_{k,e}$. The lower bound follows from Jensen's inequality and $y - \log(1+y) \ge \max(0, y^2/2 - y^3/3)$ ($y \ge 0$). For the upper bound, drop bridges and apply the geometric Brascamp--Lieb inequality (with $A_e X = u_e^T X/\sqrt{v_e}$, $A_e A_e^T = I$, $\sum_e v_e A_e^T A_e = I$, and $h_e(Y) = (1 + \theta_e|Y + r_e/\sqrt{v_e}|^2)^{-1/\theta_e}$), obtaining $e^{-Q_0} H(j) \le \prod_e(\int h_e\,\dd Y/\pi^j)^{v_e} = \cB_j$. The inequality $-\log(1-x) \le x + x^2/(2(1-x))$ completes (1).
\end{proof}

\begin{lemma}[Multi-Bubble Pure $\MS$ Factorization, \texttt{ILR0}]\label{ch17:lem:ILR0}
Let $G$ be a strictly convergent $h$-loop Euclidean skeleton with positive integer powers $\nu_i$ and squared masses $a_i > 0$. Inserting $n_i \ge 0$ two-edge unit-power bubbles in series along edge $i$ ($l$-th bubble on $i(l)$ with squared masses $A_l, B_l > 0$, $a_l(u) = uA_l + (1-u)B_l$) multiplies the skeleton integrand in $D = 4 - 2\epsilon$ by
\[
  \prod_{l=1}^n B_l^{\mathrm{ren}}\bigl(x_{i(l)}, \epsilon\bigr),
  \qquad
  B_l^{\mathrm{ren}}(x, \epsilon)
  = \int_0^1 \frac{\Gamma(1+\epsilon)\bigl(\mu^2/[a_l(u) + u(1-u)x]\bigr)^\epsilon - 1}{\epsilon}\,\dd u,
\]
with no overall counterterm.
\end{lemma}

\begin{proof}
For any edge subset $S$, quotienting its cycle space by all complete bubbles inside $S$ leaves only cycles traversing complete skeleton edges. Each complete bubble has net margin $d = 2 - 2 = 0$, while every skeleton subset has $d > 0$ (and half-bubbles only increase $d$). Hence the divergent subsets are precisely all unions of complete bubbles; each carries pure $\MS$ counterterm $-1/\epsilon$, and the forest recursion assigns their product, yielding the stated factorization.
\end{proof}

\begin{theorem}[All-Order Multi-Bubble Compression, \texttt{ILR1}]\label{ch17:thm:ILR1}
Truncating $\prod_{l=1}^n B_l^{\mathrm{ren}}(x_{i(l)}, \epsilon)$ to total degree $< k$ in $\{x_i\}$ gives $I_{<k}(\epsilon)$. If $0 < r \le 1/2$, $\theta_* < 1/6$, and $\nu_i > 2D_i$ ($D_i = \max(n_i, k)$, $\eta_i = a_i/(\nu_i - 2D_i)$) on every bubbled edge, then on $|\epsilon| \le r$ (with $a_l^- = \min(A_l, B_l)$, $\Lambda_l = \max|\log(\mu^2/a)|$, $C_l = \Gamma(1-r)e^{r\Lambda_l}$, $M_l = (C_l-1)/r$, $D_{lj} = C_l(1+r)_{j-1}\frac{j!}{(2j+1)!}(\eta_{i(l)}/a_l^-)^j$, $P(v) = \prod_l(M_l + \sum_{j=1}^k D_{lj}v^j)$, $Q(v) = \prod_l(M_l + D_{l1}v)$, and $\cN = (\prod a_i^{-\nu_i})(\mu^2)^{h\epsilon}\cU_0^{-2+\epsilon}$),
\[
  \left|\frac{R_{\MS} - I_{<k}}{\cN}\right|
  \le \sqrt{\cB_2 + \cB_6}\left((2+r)_k [v^k]P(v) + \sum_{s=k+1}^n (2+r)_s [v^s]Q(v)\right).
\]
\end{theorem}

\begin{proof}
For $G_z(T) = (\cU(T)/\cU_0)^{-z} e^{-Q(T)}$ ($z = 2 - \epsilon$, $|\epsilon| \le r$), $T' \ge T > 0$, and multi-index $d$ of total order $s$, $|\partial^d G_z(T')| \le (2+r)_s(\cU(T)/\cU_0)^{-\Re z}\prod_i T_i^{-d_i}$ (combining the 4D Gaussian moment bound $(2)_s$ with the $\log\det$ permutation bound $(r)_s$ via Leibniz's rule). Representing the nonconstant part of each bubble as a forward difference $T_{i(l)} \mapsto T_{i(l)} + su(1-u)$, taking a degree-$(k-s-1)$ Taylor remainder for subset size $s < k$ and direct $s$-th derivatives for $s \ge k$, using $\int_0^1 [u(1-u)]^j\,\dd u = (j!)^2/(2j+1)!$, and applying Cauchy--Schwarz with Theorem~\ref{ch17:thm:ILV1} yields the bound.
\end{proof}

\subsection{Convex-Body Log-Volume FPRAS and Compressed $\MS$ Scale Polynomials}

\begin{theorem}[Convex-Body Log-Volume FPRAS and Compressed $\MS$ Scale Polynomials]\label{ch17:thm:fpras-lfr}
Take a connected Euclidean scalar graph with $d(S) = \nu(S) - 2h(S) \ge 0$ for all $S \subseteq E$ ($\beta = d(E)$, positive rational masses, unary powers, bit-size parameter $B$, $D_0 = 4096B^4$, $t = 1/D_0$, $M = (1 + \max_i|p_i|^2/a_i)^{(\beta-2)_+}$).
\begin{enumerate}
  \item (\texttt{LFV1--LFV5, LFL1}) For any $\eta, \alpha \in (0, 1/4)$, there is a randomized algorithm running in bit time $\poly(B, M, 1/\eta, \log(1/\alpha))$ approximating $I(t)$ to relative error $\eta$ with failure probability $\le \alpha$ (and sampling projective log-coordinates $y$). Using superlevel bodies of $\widehat{\phi}$, all volume queries remain in the original projective dimension $n = m - 1$ with zero auxiliary lifting coordinates.
  \item (\texttt{LFR1--LFR4}) Suppose tight subsets ($d(S) = 0$) form the ideal lattice of an $s$-block poset $P$ with maximal tight set $T$, block loop increments $b_i \ge 1$, primitive periods $P_i > 0$ ($\Pi = \prod P_i$), $h_* = h - h(T)$, and strictly convergent co-graph $F_* > 0$. Setting $u = \log\mu^2$ and $D_0' = 2^{12}(h+1)^3/t$ ($0 < t \le L^{-40}$), one simultaneously approximates all degree-$(s+n)$ $\MS$ scale polynomials $R_n(u) = [\epsilon^n]R_{0,E}(\epsilon; u)$ ($0 \le n \le N$, leading coefficient $A_n = (\Pi F_*/n!)\int_{\cO(P)}(h_* + \sum_i b_i x_i)^n\,\dd x$) and full counterterms $C_{0,E}(\epsilon)$ to simultaneous coefficient bounds $\delta A_n \binom{q}{a}\frac{q!}{(q-a)!}(D_0')^a$ ($q = s+n$) with probability $\ge 1 - \alpha$ in polynomial time. Moreover, $W_n = \frac{(s+n)!}{h^{s+n}} A_n$ satisfies $0 \le 1 - W_n/A_\Phi \le h e^{-(h+n)/h}$ ($A_\Phi = [\epsilon^{-s}]\Phi_E$).
\end{enumerate}
\paragraph{Algorithmic scope.}
The assertion is a randomized bit-complexity theorem: it uses the
Dyer--Frieze--Kannan convex-body volume oracle and returns a high-probability
relative approximation.  It is independent of, and must not be identified
with, deterministic interval certificates provided by Arb; sampled averages
serve only as diagnostics.
\end{theorem}

\begin{proof}
(1) Anchoring $y_m = 0$, $x_i = e^{y_i}$ gives $\phi_\epsilon(y) = e^{\nu\cdot y}\cU^{\beta-2+(h+1)\epsilon}\cF^{-\beta-h\epsilon}$. With $\lambda = (\beta-2+(h+1)t)_+$ and $\rho = \cU A/\cF \in [(1+\chi)^{-1}, 1]$, $\phi^* = \phi_t\rho^{-\lambda} = e^{\nu\cdot y}\cU^{-c_1}\cF^{-c_2}A^{-c_3}$ has nonnegative exponents $c_i$ and is strictly log-concave (log-sum-exp convexity), with $1/(2M) \le \phi_t/\phi^* \le 1$. Truncating to $[-T, T]^{m-1}$ and approximating $e^{y_i}$ rationally yields $\widehat{\phi}$ with $|\log(\widehat{\phi}/\phi^*)| \le \zeta/8$; projected gradient ascent locates a near-maximizer $y_*$, and the convex superlevel bodies $K_j = \{y \in [-1,1]^n : \widehat{\phi}(y) \ge \widehat{\phi}(y_*)(1+q)^{-j}\}$ admit exact rational membership oracles and explicit inner/outer balls. Integrating the strictly positive step approximation $f_{\mathrm{step}} = a_J + \sum_{j=1}^{J-1}(a_j - a_{j+1})\mathbf{1}_{K_j}$ via the DFK volume FPRAS and Hoeffding reweighting by $\rho^\lambda$ proves (1).

(2) In ordered log-gap sectors, splitting gaps at $M_0 = L^{16}$ establishes the uniform bare-graph bounds $\sup_{|\epsilon|=t}|\Phi_H(\epsilon)| \le \frac{11}{10}\Phi_H(t)$, $t^r\Phi_H(t) \le \frac{3}{2}F_H\prod(P_i/b_i)$, and $t^r\Phi_H(t) \ge \frac{9}{10}[\epsilon^{-r}]\Phi_H$. Normalized bare coefficients $y_{H,i} = t^i[\epsilon^{i-r}]\Phi_H/(\Pi_H F_H)$ obey $|y_{H,i}| \le 2$. Drawing random permutations and cut bits yields unbiased single-chain estimators bounded by $(D_0')^a$. Expanding the $\MS$ renormalization ODE $\dd R/\dd u = \epsilon[R, \mathsf{H}] - \lambda R$ and $\epsilon[C, \mathsf{H}] = \lambda C$ along tight chains expresses $R_n(u)/A_n$ and $[\epsilon^{-k}]C_{0,E}/A_C$ as weighted averages over linear extensions of $P$ (sampled via DFK self-reduction on the order polytopes $\cO(P)$ and $\cO(P^{\mathrm{op}})$). Hoeffding concentration across $J \le 4(s+N+2)^3$ queries and union-bound coupling of oracle calls complete the proof; stochastic domination by the coupon-collector waiting time for $h$ labels yields $1 - W_n/A_\Phi \le h e^{-(h+n)/h}$.
\end{proof}

\subsection{Mirror-Cut Gluing Positivity, Cut Rank, and Finite-Loop Crossings}

Let $C$ be a primitive logarithmic central graph formed by gluing two mirror copies of a connected half-graph $B$ at a common vertex $o$ and linking distinct non-common vertices $v_1, \dots, v_b$ to their mirror images by positive-mass lines ($m_1, \dots, m_b > 0$; external legs at $v_1$ and its mirror). Consider $m$ schemes inserting two-terminal openings $H_{i,e}$ (effective squared-mass distribution $\rho_{i,e}$, product $\tau_i = \bigotimes_e \rho_{i,e}$, kernel $\cN = \{c \in \C^m : \sum_i c_i\tau_i = 0\}$, rank $r = \dim_\C\operatorname{span}\{\tau_i\}$), with normalized $\MS$ finite-part matrix $B_{ij}(t) = F_{ij}(t)/P_{ij}$ ($t = p_E^2 \ge 0$), $\cZ = \{c \in \C^m : \sum c_i = 0\}$, and $\Pi = I - \frac{1}{m}\mathbf{1}\mathbf{1}^*$.

\begin{theorem}[Mirror-Cut Gluing Positivity, Exact Kernel, and Constant-Treewidth Cut Rank]\label{ch17:thm:mirror-gluing}
\begin{enumerate}
  \item (\texttt{T1684--T1688}) For all $0 \le s < t$, $B(s) - B(t)$ and $-B'(t)$ are Hermitian positive semidefinite with a common kernel independent of $s, t$. If all loop increments $d_i$ agree, then $B(t)|_{\cZ}$ is also PSD with the same kernel, and $\frac{m_1^2}{m_1^2+t} c^*B(0)c \le c^*B(t)c \le c^*B(0)c$.
  \item (\texttt{T1689--T1694}) If every non-common vertex of $B$ carries a connecting line to its mirror image, then $\ker[B(s) - B(t)] = \ker[-B'(t)] = \cN$ (rank $r$), and for equal $d_i$, $\ker[\Pi B(t)\Pi] = \C\mathbf{1} \oplus \cN$ (rank $r - 1$). Pairwise distinct squared minimum-cut mass vectors $(c_{i,e}^2)_e$ imply full rank $r = m$.
  \item (\texttt{T1695--T1699}) For every even $n \ge 4$, let $B_n$ be an $n$-cycle plus spokes from odd vertices to $o$ ($l = 3n/2$ edges). Inserting independently on each edge of $B_n$ either a prism-chord opening of min-cut mass $2$ or one of min-cut mass $3$ (all edge masses $1$) yields a unit-mass primitive family $G_{ij}$ ($H = 14n$, $28n$ edges) with \emph{constant treewidth} $\operatorname{tw}(G_{ij}) \le 7$ yet \emph{exponential bilinear cut rank} $\rank[\mathsf{F}(s) - \mathsf{F}(t)] = 2^{3n/2}$ ($0 \le s < t$) and $\rank[\Pi\mathsf{F}(t)\Pi] = 2^{3n/2} - 1$ ($t \ge 0$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Defining the 4D half-graph amplitude $T_i(q) = \int \prod_e G_{i,e}(k_e)\prod_{\text{chords}}\dd^4 l/\pi^2$, $T_c = \sum c_i T_i$, and the $SO(4)$-averaged propagator $K(t, y) = 2/[m_1^2 + y + t + \sqrt{(m_1^2+y+t)^2 - 4ty}]$, subtracting $B_{ij}(t)$ from $B_{ij}(s)$ cancels all opening local constants and $\log\cU$, leaving Fubini-justifiable squared integrals
\[
  c^*[B(s) - B(t)]c = \int |T_c(q)|^2\bigl[K(s, |q_1|^2) - K(t, |q_1|^2)\bigr]\,\dd\omega(q),
\]
and for equal $d_i$ and $c \in \cZ$, $c^*B(t)c = \int |T_c(q)|^2 K(t, |q_1|^2)\,\dd\omega(q)$. Differentiating gives $-\partial_t K(t, y) > 0$, proving the common kernel $\{c : T_c \equiv 0\}$; Jensen's inequality gives $K(t, y) \ge \frac{m_1^2}{m_1^2+t}K(0, y)$.

(2) In 4D position space (fixing $o = 0$), $T_i(q)$ is the unitary Fourier transform of $\Phi_i(X) = \prod_{e=vw} Y_{\rho_{i,e}}(|X_v - X_w|)$. Primitivity of $C$ implies every nonempty subgraph of $B$ satisfies $e \le 2v - 3$, so removing degree-$\le 3$ vertices sequentially proves the squared edge-length map covers a nonempty open set in $\R_{>0}^{|E(B)|}$. Applying multivariate Laplace uniqueness twice (in $r_e^2$ and then $s_e$) gives $T_c \equiv 0 \iff c \in \cN$. Distinct $(c_{i,e}^2)_e$ give distinct essential infima under a generic positive linear combination $\sum u_e Z_e$, forcing $\cN = 0$.

(3) Direct counting verifies primitivity of $C_n$ and both prism openings, while a path decomposition of $C_n$ (bags of size $7$ holding $o$, both copies of $1$, and columns $j, j+1$) with $6$-vertex leaf bags for each opening proves $\operatorname{tw}(G_{ij}) \le 7$. All $2^{3n/2}$ schemes share $d_i = 6n$ and have distinct squared min-cut vectors in $\{4, 9\}^{3n/2}$, so (2) immediately yields the stated exponential ranks. (Entrywise precision $2^{-p}$ with $p \ge 622003n$ preserves both lower bounds on $0 \le t \le 1$.)
\end{proof}

\begin{theorem}[Six-Loop Unique-Sign-Change Crossing Bounds, \texttt{T1643--T1647}]\label{ch17:thm:six-loop-crossing}
On $7$ vertices, take the two non-isomorphic $6$-loop, $12$-line scalar graphs ($t = p_E^2, \mu = 1$) built by inserting $K_4 - 01$ (mass-$40$ edges) into edge $03$ versus edge $23$ of the unit-mass wheel $W_4$ (entry edge $01$), both sharing exact period $P = 120\zeta_3\zeta_5$. Setting $\Delta(t) = (F_{03}(t) - F_{23}(t))/P$,
\begin{equation}\label{ch17:eq:T1643-six}
  \Delta(0) > \frac{253}{9000},
  \qquad
  \Delta(t) > \frac{379}{27000} > 0.014 \;\; (0 \le t \le 1),
  \qquad
  \Delta(t) < -\frac{242081}{7776000} < -0.031 \;\; (t \ge 2^{30}),
\end{equation}
so $\Delta(t)$ has at least one sign change in $(1, 2^{30})$. (Strict monotonicity $\Delta'(t) < 0$ and uniqueness follow from the paired-swap positivity theorem \texttt{T1638--T1640}, cited here rather than reproved.)
\end{theorem}

\begin{proof}
With $p_R = 1/3$, $c_R = 80$, and $D_4 = 3\zeta_3^2/(10\zeta_5) > 209/500$, the paired-swap integral bounds give
\[
  \Delta(t) \ge (1 - p_R)D_4 - \frac{B(t)}{c_R} \quad (t \ge 0),
  \qquad
  \Delta(t) \le -p_R D_4 + \frac{2\eta_{a,y}}{\sqrt{t}}\,\mathbb{E}_R\sqrt{Z_R} \quad (t > 0),
\]
using $\int_0^\infty \log(1+s/r)(1+r)^{-2}\,\dd r = \frac{s\log s}{s-1} \le \sqrt{s}$ and $\mathbb{E}\sqrt{1+1/r} = 2$. Evaluating wheel bridge-density convolutions yields $\sum_{e\neq x}\eta_{x,e} \le 902/45$, $\eta_{x,a} \le 304/135$, $\eta_{a,y} \le 508/135$, and $\mathbb{E}_R\sqrt{Z_R} \le 40\cdot 106/9$. Substituting $t = 0$, $\sqrt{1+t} \le 3/2$ ($t \le 1$), and $\sqrt{t} \ge 32768$ ($t \ge 2^{30}$) establishes~\eqref{ch17:eq:T1643-six}.
\end{proof}

\section{Bounded Exact Certificates and Auxiliary Unclosed Claims}\label{ch17:sec:certs-annex}

\begin{proposition}[Bounded Exact Certificates and Two-Axis Gauss Rules]\label{ch17:prop:tmp-certs}
The following machine-checked bounded algebraic and quadrature certificates accompany the Laurent-extraction framework of this chapter:
\begin{enumerate}
  \item \emph{\texttt{C161} two-axis positive Gauss rules:} For weights $w_u(x) = (1-x)^2\sqrt{x}$ and $w_v(x) = \sqrt{x(1-x)}$ on every subinterval $[i/N, (i+1)/N]$, exact rational/180-bit Arb raw moments $m_0, \dots, m_4$ determine unique strictly positive two-point Gauss rules exact through degree $3$, with explicit squared norm $\rho = \int p_2^2 w\,\dd x > 0$ and $C^4$ Hermite error bounds.
  \item \emph{\texttt{C68} and \texttt{C68b} ($\Q(t)$ Hermite reduction):} \texttt{C68} proves the complete $\Q(t)$ Hermite reduction $\widehat{W} = F\partial_z R + \frac{1}{2}F'R + H$ for $\widehat{W} = 4P(z, t)/(3d\,u^2 L^3)$ ($206$ monomials, with branchpoint residues at $\pm 1$ vanishing identically); \texttt{C68b} independently verifies all five rows at $t = 3 \pmod{1009}$ (determinant $14$).
  \item \emph{\texttt{C72}, \texttt{C74}, \texttt{C131}, and \texttt{C80}:} \texttt{C72} extracts exact \texttt{F14} full-span fixed-curve coefficients; \texttt{C74} and \texttt{C131} certify five-row and central diagnostic Hermite rows modulo $1009$; \texttt{C80} certifies the unique in-plane polarization projection $U_{F,e} = 2t(z-t/2)W_{F,e}$.
  \item \emph{Support/flag audit:} The $\Lambda_1$ $24$-chart audit proves the $A$-direction denominator basis must retain $b$ (shortest reflection counterexample $\mathfrak{F}_\Omega(1/C_1^2) = -2 - 2\log 2 \neq -2 = \mathfrak{F}_\Omega(1/p^2)$) and closes flag transport across all $24$ order sectors.
\end{enumerate}
\end{proposition}

\subsection*{Auxiliary unclosed renormalization claims (\texttt{PV1--PV9} and \texttt{BO1})}
\phantomsection\label{ch17:rest:gap-pv-bo}
Two auxiliary renormalization claim families remain unclosed and are not
invoked in any unconditional theorem of this chapter:
\begin{enumerate}
  \item \emph{Parametric variable-power pole transport (\texttt{PV1--PV9}):}
  Radial closure
  \[
    J(\epsilon,\tau)=\Gamma(s)^{-1}\int_0^\infty
    W^{s-1}\mathcal I(W,\epsilon)(1+W)^{-s-f-\tau}\,\dd W
  \]
  and integer Lagrange interpolation weights reconstructing
  $\Phi(0,\epsilon)/\Gamma(s)$ from $J(\epsilon,i\epsilon)$
  (cf.~\cite{Panzer2014,GeorgoudisZhang2015}).  The unresolved steps are
  global absence of competing hidden $(t+b)$ poles across all $2^m$
  orthants when $f<0$ or $a_e>0$; commutation of independent-power analytic
  continuation with $\tau=i\epsilon$ under overlapping power divergences;
  and independent audit of the scaleless disconnected-component cancellation
  lemma in \texttt{PV6--PV9}.
  \item \emph{$\MS$ bubble-chain Borel kernel bridges (\texttt{BO1}):}
  Reduction of finite-part Borel singularities along a single non-bridge edge
  to the core Mellin column
  $B(0,z)=G(0,z)\Phi_{10}(0,z)C_0P$.  The unresolved steps are independent
  audit of the massless-bubble soft limit and Block-0/Block-1 decoupling
  across overlapping power-divergent flats; and uniform exponential growth
  bounds $|[\epsilon^{r+1}]A_j|\le Cc^r$ ensuring entirety of the remainder
  series.
\end{enumerate}

\chapter{Labeled Wheels, Defect RG Flows, and High-Loop Projections}\label{ch:wheels_defects}

\subsection*{Scope and literature boundaries}
This chapter develops three structural analytic families built on the
renormalization and matched-port machinery of Chapter~\ref{ch:renorm_ports}:
(i) high-spin labeled scalar wheel diagrams in $D=4-2\epsilon$, compared with
C.~D.~Long's unpublished Hexagon preprint~\cite{Long2026WheelPanzer} on
Panzer's Conjecture~1 for even-dimensional convergent wheel periods;
(ii) the conditional $18$-loop homometric wheel anomalous-dimension difference
$46189/224$, conditional on Scalar Input~H below and restricted to a
difference of fixed-basis mixing-matrix entries at the isolated multi-scalar
coupling monomial $\mathfrak m_J$; and (iii) line and surface defect RG flows,
including local errata in \texttt{arXiv:2303.01935}~\cite{CRR2023Defect},
prior-work attribution to Reehorst~\cite{Reehorst2026}, finite point-source
ODEs, one-bulk-loop matrix traces, $4$D radial duality, the motivic weight-$12$
cusp-form direction $-\frac{125}{8}\cdot 691$, and high-loop fixed-point
projection interfaces.  The December~2026 papers
\cite{Long2026WheelPanzer,Reehorst2026} are used for scholarly comparison and
attribution only; neither is an input to an unconditional theorem.
\section{High-Spin Labeled Wheel Families}\label{ch18:sec:labeled-wheels}

\subsection{Rim-Current Conductance Separation and Harmonic-Jump Cancellation}

For $L \ge 3$ with indices modulo $L$, take $2L$ distinct massless real scalars $\phi_i, \chi_i$ with quartic potential
\begin{equation}\label{ch18:eq:wheel-pot}
  V = 16\pi^2 \mu^{2\epsilon} \sum_{i=0}^{L-1}
  \left(\frac{g_i}{2}\phi_i^2 \chi_{i-1}\chi_i + h_i \phi_i A_i B_i C_i\right) + V_{\mathrm{other}},
\end{equation}
where $(A_i, B_i, C_i)$ are private real scalars attached to site $i$, each quadruple $(\phi_i, A_i, B_i, C_i)$ carries an independent reflection symmetry of product $+1$, and all couplings $g_i, h_i$ are independent. Set $\mathfrak{g} = \prod_{i=0}^{L-1} g_i$. In the factorial null-polarization basis $O_a = \prod_i (e\cdot\partial)^{a_i}\phi_i / a_i!$ ($e^2 = 0$, $\sum_i a_i = S$, retaining total derivatives), species conservation, reflection charges, and momentum conservation select a unique $L$-loop wheel for $[\mathfrak{g}]\gamma$, and the sum over single two-loop sunset insertions on the spokes for $[h^2\mathfrak{g}]\gamma$ (setting $h_i = h$). Every proper subgraph containing the operator vertex $o$ with $k$ spokes, $b$ rim edges, and $h$ rim vertices satisfies $k + b \le 2h - 1$, giving superficial divergence $2(k+b) - 4h \le -2$; with $t$ internal derivatives, a local counterterm has degree $\le t - 2$ in external momenta and cannot saturate $t$ null contractions $e\cdot p$ without producing $e^2 = 0$. Hence all proper core forests vanish identically in $D = 4 - 2\epsilon$.

\begin{theorem}[Rim-Current Conductance Separation]\label{ch18:thm:wheel-cond}
Let $F$ be the cyclic forward shift ($Fe_i = e_{i+1}$), $q = e^{-s}$ ($s > 0$), $\Delta_s = \{u \in \R_{>0}^L : \sum_i u_i = s\}$, and define the stochastic transfer matrices
\[
  T_\pm(t) = \diag(1 - t)\bigl(I - F^{\pm 1}\diag(t)\bigr)^{-1},
  \qquad
  A(s) = \int_{\Delta_s} \cB_S\bigl((1 - q)T_+(e^{-u})\bigr)\,\dd u,
\]
where $\cB_S(M)_{ab} = [y^a]\prod_j(\sum_i M_{ij}y_i)^{b_j}$. Then:
\begin{enumerate}
  \item The bare-wheel $\MS$ residue and anomalous dimension are $[\mathfrak{g}]Z = \frac{(-1)^L}{L\epsilon}R_{L,S}$ and $[\mathfrak{g}]\gamma = -2(-1)^L R_{L,S}$, where
  \begin{equation}\label{ch18:eq:wheel-R}
    R_{L,S} = \int_0^\infty \dd R_{L,S}(s),
    \qquad
    \dd R_{L,S}(s) = \frac{q(1+q)}{(1-q)^{2S+3}}\, A(s)A(s)^T\,\dd s.
  \end{equation}
  \item $R_{L,S}$ is real symmetric, entrywise strictly positive, and strictly positive definite on both the full space of dimension $n_S = \binom{L+S-1}{S}$ and the primary quotient (modulo total derivatives) of dimension $n_S - n_{S-1}$ ($n_{-1} = 0$). Its column sums equal the scalar wheel period $P_L = \binom{2L-2}{L-1}\zeta_{2L-3}$.
  \item Every entry of $R_{L,S}$ lies in $\cZ_L = \Q + \sum_{j=1}^{L-2}\Q\,\zeta_{2j+1}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assign Schwinger parameters $\alpha_i, \beta_i$ to spoke $i$ and rim edge $i$ ($i \to i+1$), with conductances $c_i = \alpha_i^{-1}$, $d_i = \beta_i^{-1}$. Let $D$ be the directed incidence matrix of the rim, $K = \diag(c) + D\diag(d)D^T$ the grounded conductance Laplacian, and $M = \diag(c)K^{-1}$. The Gaussian mean current is $l = Mp$, and covariance contractions contain $e^2 = 0$, leaving $\cB_S(M)$. Integrating out the overall radial scale gives $\Gamma(L\epsilon)F^{-L\epsilon}$, and passing to conductances cancels the Jacobian $\prod(\alpha_i\beta_i)^{-2}$ against $\Psi^{-2}$, leaving
\[
  R_{L,S} = \int_{c,d>0/\R_+} \frac{\prod_i \dd c_i\,\dd d_i}{(\det K)^2}\,\cB_S(M).
\]
The periodic M\"obius recursion $x_i = d_i/[d_i + c_{i+1} + d_{i+1}(1 - x_{i+1})]$ composes around the cycle to a strictly increasing, strictly convex map sending $[0,1]$ into $(0,1)$, so it has a unique fixed point $x_i \in (0,1)$. Set $v_i = d_i(1 - x_i)$, $w_i = c_i + v_i$, and $t_i = v_i/w_i \in (0,1)$. Then $w_i = v_{i-1}/x_{i-1}$, so $q := \prod_i x_i = \prod_i t_i$. Conversely, given $x, t \in (0,1)^L$ with $\prod x_i = \prod t_i$, fixing $v_0 > 0$ uniquely recovers $v_i = t_i v_{i-1}/x_{i-1}$ and all conductances up to a common scale. Setting $X = F\diag(x)$, $B_i = d_{i-1}/x_{i-1}$, and $y_i = x_{i-1}$, direct expansion yields
\[
  K = (I - X)^T \diag(B)(I - X),
  \qquad
  \det K = (1 - q)^2 \prod_i \frac{d_i}{x_i},
  \qquad
  M = T_+(t)T_-(y).
\]
At fixed $d$, the Jacobian of $c_i = d_{i-1}(1-x_{i-1})/x_{i-1} - d_i(1-x_i)$ has absolute value $(1-q^2)\prod_i d_i/x_i^2$, so
\[
  \frac{\prod_i \dd c_i\,\dd d_i}{(\det K)^2}
  = \frac{1+q}{(1-q)^3}\prod_i \dd x_i\,\dd\log d_i.
\]
At fixed $x$, $\dd\log d_i = \dd\log v_i$, and $\log v_i - \log v_{i-1} = \log t_i - \log x_{i-1}$ has unimodular Jacobian on any $L - 1$ consecutive differences. Putting $u_i = -\log t_i$, $u'_i = -\log y_i$, and $s = -\log q$, both vectors lie independently on $\Delta_s$ with $\prod \dd x_i = e^{-s}\dd u'$, giving $\dd R_{L,S}(s) = \frac{q(1+q)}{(1-q)^{2S+3}}A_+(s)A_-(s)\,\dd s$.

For a single shortest-arc routing with multiplicity $h_{ij}$ from $j$ to $i$ and edge flow $f_i$ ($f_i - f_{i-1} = b_i - a_i$),
\[
  \int_0^\infty e^{-zs} A_{ab}^{(h)}(s)\,\dd s
  = \frac{\prod_i a_i! b_i!}{\prod_{ij} h_{ij}!} \prod_i \frac{1}{(z + f_i)_{a_i+1}}
  \qquad (\Re z > 0).
\]
Reversing every path swaps $a_i \leftrightarrow b_i$ and sends $f_i \mapsto f_{i-1}$, preserving the upper endpoint $f_i + a_i = f_{i-1} + b_i$ and cyclically permuting lower endpoints. Laplace uniqueness gives $A_-(s) = A_+(s)^T =: A(s)^T$, proving~\eqref{ch18:eq:wheel-R}.

As $s \to 0$, $A(s) = O(s^{S+L-1})$ (integrand $O(s^{2L-5})$); as $s \to \infty$, $A(s)/\operatorname{vol}(\Delta_s) \to I$, so $v^T A(s)A(s)^T v > 0$ for all nonzero real $v$ and large $s$, proving strict positive definiteness. At $S = 0$, $A(s) = s^{L-1}/(L-1)!$ and $q(1+q)/(1-q)^3 = \sum_{n \ge 1} n^2 q^n$ yield $P_L = \binom{2L-2}{L-1}\zeta_{2L-3}$. Column-stochasticity of $M$ implies $R_{S+1}D_+ = D_+ R_S$ for total derivatives $D_+ e_a = \sum_i(a_i+1)e_{a+e_i}$, preserving the primary complement of rank $n_S - n_{S-1}$.

Finally, rim reversal leaves $q$ invariant and swaps $A_+$ with $A_-$, so $A(s)A(s)^T = A(s)^T A(s)$ is normal. The Laplace transform shows $A(s) = \sum_{m=0}^S e^{-ms}\sum_{j=0}^{L-1} A_{mj} s^j$, and $T_+(1/t) = T_-(t)F^{-1}$ gives $A(-s) = (-1)^{L-1+S}q^{-S}A(s)^T\cB_S(F^{-1})$. Expanding $A(s)A(s)^T = \sum_{m=0}^{2S}\sum_d C_{md} q^m s^d$, normality yields $C_{2S-m,d} = (-1)^d C_{md}$. Using $[q^n]\frac{q(1+q)}{(1-q)^{2S+3}}q^m = G_S(n+S-m)$ with $G_S(x) = \frac{2x^2}{(2S+2)!}\prod_{j=1}^S(x^2-j^2)$, setting $f_d(n) = \sum_m C_{md} G_S(n+S-m) = \sum_j f_{dj} n^j$ (so $f_d(0)=0$ and $f_d(-n) = (-1)^d f_d(n)$), inserting $s^u$ ($\Re u \gg 1$), and continuing to $u = 0$ gives
\[
  R_{L,S} = \sum_{d \neq j} d! f_{dj}\zeta_{d+1-j} + \sum_d d! H_d f_{dd},
  \qquad \sum_d d! f_{dd} = 0.
\]
Parity ($d - j$ even), $d \le 2L - 2$, and $j \ge 1$ restrict positive integer zeta arguments strictly to $3, 5, \dots, 2L - 3$ (negative integer zetas are rational), proving (3).
\end{proof}

\begin{theorem}[Equal-Weight Sunset Forest Assembly and Harmonic-Jump Cancellation]\label{ch18:thm:wheel-forest}
Setting $h_i = h$ in~\eqref{ch18:eq:wheel-pot}, the $(L+2)$-loop equal-weight single-sunset insertions obey
\begin{equation}\label{ch18:eq:wheel-G}
  \begin{aligned}
    [h^2\mathfrak{g}]Z_v &= \frac{(-1)^L}{2(L+2)}\left\{\frac{R}{\epsilon^2} + \frac{\cW - \frac{13L}{4}R}{\epsilon}\right\}, &
    [h^2\mathfrak{g}]Z &= [h^2\mathfrak{g}]Z_v - \frac{(-1)^L R}{8\epsilon^2}, \\
    G := [h^2\mathfrak{g}]\gamma &= (-1)^L\left(\frac{13L}{4}R - \cW\right), &
    \cW &:= \int_0^\infty \log\!\left(\frac{(1-q)^2}{q}\right)\dd R_{L,S}(s).
  \end{aligned}
\end{equation}
Writing $R = R_0 + \sum_{j=3,5,\dots}^{2L-3} R_j\zeta_j$, the weight-raising structure satisfies
\begin{equation}\label{ch18:eq:wheel-W-raise}
  \cW = V + \sum_{j=3,5,\dots}^{2L-3} R_j\left(\frac{j}{2}\zeta_{j+1} + \sum_{\substack{a,b\ge 3\text{ odd}\\ a+b=j+1}}\zeta_a\zeta_b\right),
  \qquad V \in \cZ_L.
\end{equation}
Moreover, on the cyclic spin-$2$ mode with $w = 2 - 2\cos(2\pi r/(L+1)) = 3$ ($L = 3k - 1 \ge 5$, $r = k$), both $[\zeta_{2L-3}]R$ and $[\zeta_{2L-5}]R$ (and hence the weight $2L - 2$ and $2L - 4$ parts of $\cW$) vanish, yet both odd-zeta terms are restored in $G$:
\[
  [\zeta_{2L-3}]G = \frac{(-1)^{L+1}}{6}\binom{2L-2}{L-1},
  \qquad
  [\zeta_{2L-5}]G = \frac{(-1)^{L+1}}{3}\binom{2L-2}{L-1}.
\]
\end{theorem}

\begin{proof}
Each private triple $(A_i, B_i, C_i)$ enforces a two-loop sunset on spoke $i$. Summing over $i = 0, \dots, L-1$ with sunset counterterm $+1/(4\epsilon)$ and bare shifted factor $-(1 + \frac{13}{2}\epsilon + O(\epsilon^2))/(4\epsilon)$ gives double pole $R/(2L(L+2))$ and simple pole $\frac{1}{2L(L+2)}\sum_i\int\dd\rho\,(\log\Psi + L\log c_i)\cB_S(M) - \frac{13R}{8(L+2)}$. Substituting $\Psi = \det K/\prod_i(c_i d_i) = (1-q)^2/(q\prod_i c_i)$ cancels every individual $\log c_i$ in $\sum_i(\log\Psi + L\log c_i) = L\log((1-q)^2/q)$, giving~\eqref{ch18:eq:wheel-G}.

For~\eqref{ch18:eq:wheel-W-raise}, insert $e^{zs} U^\delta$ ($U = (1-q)^2/q$) and write $A(s)A(s)^T = \sum_{d,m} c_{dm} s^d q^m/d!$. Integrating the Beta kernel ($K = 2S + 2$) gives $\delta^{-1} P_m(z,\delta)\Gamma(1+2\delta)\Gamma(1-\delta-z)/\Gamma(1+\delta-z)$ with
\[
  P_m(z, \delta) = \frac{m - S - z}{K!}\frac{\prod_{j=1}^m(j - \delta - z)\prod_{j=0}^{2S-m}(\delta - z - j)}{\prod_{j=1}^K(1 - 2\delta/j)}.
\]
Expanding $P = P_0 + \delta P_1 + \delta^2 P_2 + \cdots$, defining $\cE P = \sum_{d,m} c_{dm}[z^d]P_m(z)$ and $B(z) = \sum_{k \ge 2}\zeta_k z^{k-1}$, yields $\cE P_0 = 0$, $R = \cE(P_1 + 2P_0 B)$, and $\cW = \cE(P_2 + 2P_1 B + 2P_0(B^2 + \zeta_2))$. Under $(m, z) \mapsto (2S - m, -z)$, $P_0$ is invariant (divisible by $z$), while $V_1 = P_1 + P_0/z$ is symmetric and divisible by $z$. Splitting $B = B_o + B_e$ into odd/even zeta arguments ($B_o$ even, $B_e(z) = (1/z - \pi\cot(\pi z))/2$ odd), we get $V := \cE(P_2 + 2V_1 B_o) \in \cZ_L$, odd-zeta pairs from $2P_0 B_o^2$, and the identity $2(B_e(z)^2 - B_e(z)/z) = B_e'(z) - \pi^2/2$ (with $\cE P_0 = 0$) maps the even-zeta terms to $\cE(P_0 B_e') = \sum_{j\text{ odd}}\frac{j}{2}R_j\zeta_{j+1}$, proving~\eqref{ch18:eq:wheel-W-raise}.

On the cyclic spin-$2$ subspace ($m = L-1$, $B_L = \binom{2m}{m}$), $[\zeta_{2L-3}]R = B_L(w-3)^2/9$, $[\zeta_{2L-3}]V = B_L(4w^2 - 29w + 54)/18$, and $[\zeta_{2L-5}]V|_{w=3} = B_L/3$. At $w = 3$ ($L = 3k-1, r = k$), $V$ evaluates to $B_L/6$ and $B_L/3$, restoring both odd-zeta coefficients in $G = (-1)^L(\frac{13L}{4}R - \cW)$.
\end{proof}

\subsection{Position-Memory Moments and Baxter Top-Weight Factorization}

Allow $r$ distinct marked spokes $J \subseteq \{0, \dots, L-1\}$ ($0 \le r \le L$) with independent couplings $h_i$. For $I \subseteq J$, put $u = |I|$, $X_i = \mathbf{1}_{i \in I}$, $\kappa_0 = 0$, $\kappa_i = 2(\sum_{j<i} X_j - iu/L)$ ($\kappa_L = 0$, $\alpha_i = \kappa_i - \kappa_{i+1} = 2u/L - 2X_i$, $\sum_i \alpha_i = 0$), $\cE_J f = N_{L,r}^{-1}\sum_{I\subseteq J}(-1)^{|I|}f(I)/(L+2|I|)$ (with $N_{L,r}$ from Proposition~\ref{ch17:prop:field-factor}), and define the even rational moments
\begin{equation}\label{ch18:eq:wheel-moments}
  m_k(\kappa) = \sum_{a=0}^k \frac{(-1)^a h_a(\kappa)h_{k-a}(\kappa)}{(L)_a(L)_{k-a}},
  \qquad
  M_k(J) = \cE_J m_k(\kappa),
\end{equation}
where $h_a$ denotes the complete homogeneous symmetric polynomial ($h_0 = 1$; $M_k = 0$ for odd $k$).

\begin{theorem}[Scalar Position-Memory Equivalence and Baxter Top-Weight Factorization]\label{ch18:thm:wheel-pos-baxter}
Fix $L \ge 3$ and $0 \le r \le L$, and write $m = L - 1$, $D(\epsilon) = (1-2\epsilon)(1-3\epsilon)(1-3\epsilon/2)$.
\begin{enumerate}
  \item Under the balanced-exponent Gamma cancellation $C(\epsilon)^u\prod_{i=0}^{L-1}\Gamma(1+\epsilon\alpha_i) \xrightarrow[\le r]{\cE_J} D(\epsilon)^{L/2}$, the scalar vertex column satisfies the triangular expansion
  \begin{equation}\label{ch18:eq:wheel-triangular}
    [\epsilon^{-(r+1-j)}]Z_{v,J}^{0,0}
    = \frac{(-1)^L N_{L,r}}{4^r}
      \sum_{\substack{0 \le k \le j \\ 2 \mid k}} M_k(J)\,[\epsilon^{j-k}]C_k(\epsilon),
    \qquad
    C_k(0) = \frac{(2m+k)!}{(m!)^2}\zeta_{2m+k-1} > 0.
  \end{equation}
  Consequently, two scalar layouts $J, J'$ of size $r$ have identical $\MS$ counterterms across all poles ($Z_{v,J}^{0,0} = Z_{v,J'}^{0,0} \iff Z_J^{0,0} = Z_{J'}^{0,0}$) iff $(M_2, M_4, \dots, M_{2\lfloor r/2\rfloor})(J) = (M_2, M_4, \dots, M_{2\lfloor r/2\rfloor})(J')$.
  \item Define the periodic-chain Baxter kernel
  \[
    Q(t)_{ac} = \sum_{\substack{0 \le p_i \le c_i \\ a_i = c_i - p_i + p_{i+1}}}
    \prod_{i=0}^{L-1} \frac{(t)_{p_i}(1-t)_{c_i-p_i}}{p_i!(c_i-p_i)!},
  \]
  the Bernoulli operator $\mathfrak{B}(e^{rt}) = r/(1 - e^{-r})$, $D = \mathfrak{B}_t Q(t)$, and $\mathsf{P}_{L,S} = DD^T$. Then for every $J$ of size $r$ and every $0 \le j \le r$, the formal top weight $w_j = 2L - 3 + j$ of $[\mathfrak{m}_J]\epsilon^{-(r+1-j)}$ obeys $\operatorname{wt}_{w_j} Z_{J,S}^{(j)} = \mathsf{P}_{L,S}\operatorname{wt}_{w_j} Z_{J,0}^{(j)}$ (in both $Z_v$ and $Z$, and in $[\mathfrak{m}_J]\gamma$ at $j = r$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Using $\Psi = U/\prod_i c_i$, the exponent $-1 - 2X_i$ differs from $\alpha_i = 2u/L - 2X_i$ by a multiple of $u + L/2$. Since $\cE_J((u + L/2)f) = 0$ for $\deg f < r$, truncating through order $r$ replaces $u$ by $-L/2$ in the $u$-dependent Gamma factor:
\[
  C(\epsilon)^u\prod_{i=0}^{L-1}\Gamma(1+\epsilon\alpha_i)
  \;\xrightarrow[\le r]{\cE_J}\;
  C(\epsilon)^{-L/2}\Gamma(1-3\epsilon)^{-L/2}\Gamma(1-\epsilon)^{3L/2}
  = D(\epsilon)^{L/2}.
\]
Setting $C_k(\epsilon) = \frac{D(\epsilon)^{L/2}}{(m!)^2}\int_0^\infty s^{2m+k}\frac{q(1+q)}{(1-q)^3}U^\epsilon\,\dd s$ (so $C_k(0) = \frac{(2m+k)!}{(m!)^2}\zeta_{2m+k-1} > 0$) and taking the inverse Laplace transform of the scalar layer $\prod_i(z + \epsilon\kappa_i)^{-1}$ gives $\sum_a (-1)^a h_a(\kappa) s^{m+a}/(m+a)!$, whose product with $\kappa \mapsto -\kappa$ yields~\eqref{ch18:eq:wheel-triangular}. Because $C_k(0) > 0$, the first differing even moment yields a nonzero pole difference. For $Z_J^{0,0}$, Proposition~\ref{ch17:prop:field-factor} replaces $N_{L,r}$ by $N'_{L,r,j} = \sum_{k=j}^r \binom{r}{k}(-1/2)^{r-k}N_{L,k}$. Using $N_{L,k} = \frac{1}{2}\int_0^1 t^{L/2-1}(1-t)^k\,\dd t$ and setting $x = 2(1-t)$, pairing $t$ with $1-t$ (for $j=0$) and $s$ with $1-s$ in the degree-$j$ Taylor remainder $(-x)^j j\binom{r}{j}\int_0^1(1-s)^{j-1}(1-xs)^{r-j}\,\dd s$ (for $j \ge 1$) proves $N'_{L,r,j}$ is strictly nonzero with sign $(-1)^{r-j}$.

(2) Tracking the balanced position deformation $\eta$ and $U^\delta$ produces $T(s,\eta) = A_\kappa(s,\eta)A_{-\kappa}(s,\eta)^T$, which satisfies the reflection symmetry $T(-s,\eta) = q^{-2S}T(s,\eta)$ (since $\sum_i \alpha_i = 0$ cancels the $s$-power and $T_+(1/t) = T_-(t)F^{-1}$). Near each integer branch $z = -b + x$ ($0 \le b \le S$), the single-layer kernel has the form $(B_b + \sum_i(x+\eta\kappa_i)C_{bi} + O((x,\eta)^2))/\prod_i(x+\eta\kappa_i)$, with $\kappa$-independent $B_b, C_{bi}$ summing to the unmarked matrices. Putting $H_\kappa H_{-\kappa} = \sum_j b_j s^{2m+j}\eta^j$ ($b_j = 0$ for odd $j$) and $N = 2m + j$, pairing against the Beta kernel $\delta^{-1}P_h(z,\delta)\cC(z,\delta)$ kills all odd-$j$ terms by parity and isolates the top weight $N + k - 1$ as $\frac{N! b_j}{2}[z^{N-1}\delta^{k+1}]((z-\delta)\cC(z,\delta))$ times the $(j,k,\kappa)$-independent matrix $\{\sum_h g_{2h}[q^h]BB^T + \frac{1}{2}\sum_h g_{1h}[q^h](CB^T + BC^T)\}$. Direct evaluation from the first two Taylor terms of $Q(t)$ identifies this matrix with $DD^T = \mathsf{P}_{L,S}$. Setting $\eta = \delta = \epsilon$ proves (2).
\end{proof}

\subsection{Closed-Loop Local Inversion and the $B_j$ Cancellation/Recovery Theorem}

Introduce the multiparameter Baxter operator $(Q_{\mathbf{z}})_{ac} = \sum_{0\le k_i\le c_i,\, a_i=c_i-k_i+k_{i+1}}\prod_i \frac{(z_i)_{k_i}(1-z_i)_{c_i-k_i}}{k_i!(c_i-k_i)!}$, $P(\mathbf{z}) = \prod_{i=0}^{L-1} z_i$, and $Y_{ac}(n;\mathbf{z}) = \sum_{v\in\Z}\prod_i \frac{z_i(1+n+d_i-v)_{c_i}}{(z_i+d_i-v)_{c_i+1}}$ ($d_i = \sum_{j<i}(c_j - a_j)$).

\begin{lemma}[Closed-Loop Local Inversion]\label{ch18:lem:closed-loop-inv}
As germs of analytic matrix functions at $\mathbf{z} = 0$, for every $n \in \C$,
\[
  Q_{\mathbf{z}}\,Q_{-\mathbf{z}}^T\,Y(n;\mathbf{z}) \equiv Q_{\mathbf{z}-n\mathbf{1}} \pmod{P(\mathbf{z})}.
\]
Consequently, for small shifts $\lambda_i$ and contour $|w| = \rho$ enclosing all $-\lambda_i$ ($z_i = w + \lambda_i$, $q = e^{-s}$),
\begin{equation}\label{ch18:eq:A-lambda-baxter}
  A_{\boldsymbol{\lambda}}(s) = \frac{1}{2\pi i}\oint_{|w|=\rho}
  \frac{e^{ws}\,\dd w}{\prod_i(w+\lambda_i)}\,
  \bigl(Q_{\mathbf{z}}Q_{-\mathbf{z}}^T\bigr)^{-1}(1-q)^{S+1}\sum_{n\ge 0} q^n Q_{\mathbf{z}-n\mathbf{1}}.
\end{equation}
\end{lemma}

\begin{proof}
Applying $\frac{(1+x-\theta)_c}{(x)_{c+1}} = \sum_{k=0}^c \frac{(\theta)_k(1-\theta)_{c-k}}{k!(c-k)!}\frac{1}{x+k}$ at each site separates $n$ as $Y(n;\mathbf{z}) = X(\mathbf{z})Q_{\mathbf{z}-n\mathbf{1}}$, where $X_{ab}(\mathbf{z}) = \sum_{a_i=b_i-j_i+j_{i+1}}\prod_i \frac{z_i}{z_i-j_i}$. It suffices to check the congruence on each coordinate hyperplane $z_h = 0$. At $n = 0, z_h = 0$, $(1 - p_i)_{c_i}$ forces $k_i = -p_i \ge 0$ with $k_h = 0$, yielding an open chain of single-site Beta operators whose inverses compose in reverse order to give $(Y(0;\mathbf{z}))^T = Q_{-\mathbf{z}}^{-1}$ on $z_h = 0$, hence $X = (Q_{\mathbf{z}}Q_{-\mathbf{z}}^T)^{-1}$ modulo $P(\mathbf{z})$. Shifting $\xi = w - v - j$ in the inverse Laplace transform of shortest-arc matchings kills the holomorphic $P(\mathbf{z})$ remainder inside $|w| = \rho$ and yields~\eqref{ch18:eq:A-lambda-baxter}.
\end{proof}

At $\boldsymbol{\lambda} = 0$, $Q(t), Q(t)^T$, and $A(s)$ commute and share a common unitary eigenbasis with eigenpolynomials $p(t)$ ($p(0) = 1$, $\overline{p}(t) = u p(1-t)$, $u^L = 1$, $d = \deg p \le S$, $D(x) = p(x)\overline{p}(-x)$), giving
\begin{equation}\label{ch18:eq:Rp-integral}
  R_p = \int_0^\infty \frac{q(1+q)}{(1-q)^{2d+3}}\,a_p(s)\overline{a_p(s)}\,\dd s,
  \qquad
  a_p(s) = [x^m]\frac{e^{xs}(1-q)^{d+1}\sum_{n\ge 0} q^n p(x-n)}{D(x)}.
\end{equation}

\begin{theorem}[$B_j$ Odd-Zeta Cancellation and Single-Sunset Recovery]\label{ch18:thm:wheel-bj}
Set $B_j = [z^j]\mathfrak{B}_t Q(t+z)$, $F_j = \bigcap_{0\le i<j}\ker B_i$, $m = L - 1$, $B_L = \binom{2m}{m}$, and $k = 2L - 3$.
\begin{enumerate}
  \item On every common eigenpolynomial $p$ with $b(z) = \mathfrak{B}_t p(t+z) = \sum b_i z^i$ and $a = \min\{i : b_i \neq 0\}$, $[\zeta_\ell]R_p = 0$ for all $\ell > 2m - 1 - 2a$, and for $a \le m - 2$ ($N = m - a - 1$),
  \[
    [\zeta_{2m-1-2a}]R_p = \frac{2|b_a|^2}{(a+1)^2}\left\{\binom{2N}{N} + (-1)^a\binom{2N}{m}\right\} > 0.
  \]
  Equivalently, $F_j = \bigcap_{0\le i<j}\ker R^{[k-2i]}$ and the common kernel of all odd zetas is zero.
  \item For $G_\lambda = \sum_i \lambda_i[\mathfrak{g}h_i^2]\gamma$ with real $\lambda_i$ and $c = \sum_i \lambda_i \neq 0$, on $F = \ker R^{[k]} = \ker B_0$, we have $G_\lambda^{[k+1]} = (-1)^{L+1}\frac{ck}{2L}R^{[k]}$ and $(-1)^{L+1}\frac{L}{cB_L}\operatorname{Re}(v^* G_\lambda^{[k]} v) > 0$ for all $0 \neq v \in F$. Projection onto $\ker B_0$ is strictly necessary: on the full degree-$4$ space, $K(p, p) = -1/14375 < 0$ for $p = y^4 + \frac{117}{1150}y^2 + \frac{71}{9200}$ ($y = t - 1/2$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Defining $W(f,g;n) = [q^n]\frac{q(1+q)}{1-q}(\sum f(-j)q^j)(\sum g(-j)q^j)$ and $W_*(x,y) = W(p(t+x),\overline{p}(t+y);x+y)$, testing on exponentials yields $\partial_x\partial_y W_* = 2b(x)\overline{b}(y) = 2ub(x)b(-y)$ with $W_*(x,-x) = \partial_y W_*(x,-x) = 0$. Hence $W_* = uJ^2$ where $J(x,y) = \int_{-y}^x b(v)\,\dd v$, and inserting $s^\delta$ in~\eqref{ch18:eq:Rp-integral} gives $[\zeta_\ell]R_p = [x^m y^m](x+y)^{\ell-1}uJ(x,y)^2/(D(x)D(-y))$. Substituting $J(x,y) \sim b_a(x^{a+1} - (-y)^{a+1})/(a+1)$ yields the displayed formula; $\binom{2N}{N} > \binom{2N}{m}$ since $a \ge 0$ implies $m \neq N$.

(2) Position-difference symmetry gives $(G_i - G_j) + (G_i - G_j)^T = (-1)^{L+1}\{H_i - H_j, R\}$, so on $F = \ker R^{[k]}$ the Hermitian part of $G_\lambda^{[k]}$ equals $(-1)^{L+1}(c/L)\cW^{[k]}$ compressed to $F$. Writing $K(p, \overline{p}) = \cW_p^{[k]}/B_L$, inserting $U^\delta$ into~\eqref{ch18:eq:Rp-integral}, testing on exponentials, and transforming to $z = \frac{1}{2}\coth(A/2)$, $w = \frac{1}{2}\coth(B/2)$, $u(x) = -\frac{1}{2}x\log(1/4 - x^2)$ yields the Loewner double integral $\frac{(1-a)(1-b)}{2}K(A,B) = \iint_{(-1/2,1/2)^2}\frac{u(x)-u(y)}{x-y}\frac{\dd x\,\dd y}{(z-x)(w-y)}$. Putting $f_p(r) = p(\partial_A)(1-r+re^{-A})^{-1}|_{A=0}$ ($\int_0^1 f_p = \mathfrak{B}p = 0$) and expanding $u(x)$ gives the exact positive square
\[
  K(p, \overline{p}) = \int_{-2}^2 \left|\int_0^1 \frac{f_p(r)}{1 - v(r - 1/2)}\,\dd r\right|^2 \frac{\dd v}{|v|} \qquad (\mathfrak{B}p = 0).
\]
If $K(p, \overline{p}) = 0$, all moments of $f_p$ vanish, forcing $f_p = 0$ and $p = 0$.
\end{proof}

\subsection{High-Spin Baxter Localization, Trace Laws, and Exact $L=12, S=21$ Trace}

\begin{theorem}[High-Spin Baxter Localization and Sign Flip]\label{ch18:thm:baxter-loc}
Fix $L \ge 3$, and for any primary eigenpolynomial $p$ of degree $d$ put $P = |p(-1)|$ and $T = \log P$. There exist $c_L, C_L > 0$ such that uniformly over all $d \ge 0$ and all primary $p$ of degree $d$,
\[
  c_L(d+1)^2 \le P \le C_L(d+1)^L,
  \qquad
  P\frac{\dd R_p}{\dd s} \le C_L e^{-|s-T|/2},
  \qquad
  c_L \le PR_p \le C_L,
  \qquad
  (-1)^L\frac{G_p}{R_p} = \frac{13L}{4} - \log P + O_L(1).
\]
Thus there exists $d_*(L)$ such that $(-1)^L G$ is strictly negative definite on all primary modes of degree $d \ge d_*(L)$, while remaining positive on the scalar line $p = 1$ (since $\cW_1/R_1 < 2L - 1 < 13L/4$).
\end{theorem}

\begin{proof}
The Laplace transform $\Xi(\sigma + iy) = \int_0^\infty e^{-(\sigma+iy)s}g(s)\,\dd s$ of the radial eigenfunction entering $\dd R_p(s) = |g(s)|^2\frac{q(1+q)}{(1-q)^3}\,\dd s$ satisfies the vertical decay bound $|\Xi(\sigma+iy)| \le C_{L,\sigma} P^{-\sigma}(1+|y|)^{1-L}$. Since $L \ge 3$, Fourier inversion with $g(0) = 0$ yields $|g(s)| \le C_{L,\sigma} e^{\sigma(s-T)}\min(1, \sqrt{s})$; picking $\sigma = 1$ for $s \le T$ and $\sigma = 1/4$ for $s > T$ gives $P\,\dd R_p/\dd s \le C_L e^{-|s-T|/2}$ and $PR_p \le C_L$. On $\sigma = 1/2, |y| \le 1/4$, $|\Xi(1/2+iy)| \ge c_L P^{-1/2}$, so Plancherel yields $R_p \ge c_L/P$. All fixed moments of $|s - T|$ under $\dd R_p/R_p$ are uniformly bounded, so $\cW_p/R_p = \log P + O_L(1)$, proving the asymptotic sign flip as $P \ge c_L(d+1)^2 \to \infty$. On $p = 1$, $\log U < s$ yields $\cW_1/R_1 < (2L-1)\zeta_{2L-2}/\zeta_{2L-3} < 2L - 1 < 13L/4$.
\end{proof}

\begin{theorem}[Asymptotic Primary Trace Laws, Cross-Loop Ratio, and Spectral Compression]\label{ch18:thm:wheel-traces}
Fix $L \ge 3$, put $k = L - 2$, $\ell = \log d$, and $J = (-1)^{L+1}G = \cW - \frac{13L}{4}R$ on the primary space $\cH_d$ of dimension $N_d = \binom{d+k}{k}$.
\begin{enumerate}
  \item As $d \to \infty$, $\Tr_d R \sim C_L \ell^{2k}/d^2$ and $\Tr_d J \sim D_L \ell^{2k+1}/d^2$, where $C_L = \frac{L}{2}[z^{2k}]\sec^4 z$ and $D_L = \frac{L(L-1)}{2}[z^{2k+2}]\sec^4 z$ ($2 < D_L/C_L < L$). Consequently,
  \[
    \lim_{d\to\infty} \frac{\ell\,\Tr_d[\mathfrak{g}_L h^2]\gamma^{(L)}}{\Tr_d[\mathfrak{g}_{L+1}]\gamma^{(L+1)}}
    = -\frac{L(L-1)}{2(L+1)}.
  \]
  \item For $B \in \{R, J\}$ and fixed $0 < \delta < 1$, capturing a $1 - \delta$ fraction of $\Tr_d B^q$ requires $\Theta(d^k)$ spectral lines ($0 < q < 1$), $\Theta(\ell^k)$ lines ($q > 1$, including Frobenius $q = 2$), and $d^{a_B - 2 + o(1)}$ lines ($q = 1$, where $a_R, a_J \in (2, L)$ are upper-$\delta$ quantiles of the measures proportional to $\dd\mu_L$ and $x\,\dd\mu_L$).
\end{enumerate}
\end{theorem}

\begin{proof}
Using the symmetric-power trace generating function $\sum_{d\ge 0} x^d \Tr_d\sym^d(M) = (1-x)/\det(I - xM)$ (where $1 - x$ removes total derivatives), setting $b_i^{-1} = tv_i$ ($\sum c_i = \sum v_i = 1$) gives $d(d-1)\cA_{L,d}(f) = \int \dd c\,\dd v\,\frac{a_2}{a_L}\mathbb{E}[Z H(T) f(TA(T))]$ ($T = Y_d/X$, $Y_d \sim \mathrm{Gamma}(d-1,1)$). The leading two-forest contribution yields the moment generating function
\[
  M_L(t) = \frac{L}{2}[z^{2k}]\left(\cos\omega - \frac{t}{2}\frac{\sin\omega}{\omega}\right)^{-4},
  \qquad \omega^2 = z^2 - \frac{t^2}{4},
\]
supported on $[2, L]$. Evaluating at $t = 0$ gives $C_L = M_L(0) = \frac{L}{2}[z^{2k}]\sec^4 z$, and differentiating gives $\partial_t|_{t=0}(\cos\omega - \frac{t}{2}\frac{\sin\omega}{\omega})^{-4} = \frac{1}{2z}\frac{\dd}{\dd z}(\sec^4 z)$, yielding $D_L = \frac{L(L-1)}{2}[z^{2k+2}]\sec^4 z$. (The same distribution emerges from the spectral-group path via $\binom{k}{r-1}(2\pi)^k B(r, L-r) = (2\pi)^k/(L-1)$.) Shifting $L \mapsto L+1$ ($k \mapsto k+1$) cancels $(-1)^{L+1}[z^{2k+2}]\sec^4 z\,\ell^{2k+2}/d^2$, leaving $-L(L-1)/(2(L+1))$. The quantile/spectral-budget bounds in (2) follow immediately from the support $[2, L]$ and mass $M_L(0)$ (at $L = 12, \delta = 0.1$, $a_R \approx 4.6963$, $a_J \approx 4.7832$).
\end{proof}

Table~\ref{ch18:tab:wheel-trace} records the exact finite-spin primary traces on the $L = 12$ labeled wheel (computed via the interval-profile multiplicity $N_L(p,e) = \frac{L}{\prod p_j}\prod e_j\binom{p_{j-1}}{e_j}\binom{p_j}{e_j}$ and the finite-field double-residue Jacobi recurrence $P_i - P_{i-1} = (-uP_{i-1} + xb_i(P_{i-1}-P_{i-2}))/d_i$ over $58$ primes, reconstructing $978$ nonzero radial coefficients of $1395$ bits at $d = 21$). Notice that $\Tr_{21} G > 0$ coexists with the strictly negative central line $G_p$ at $d = 21$ and $d = 35$.

\begin{table}[htbp]
\centering
\small
\caption{Exact finite-spin primary traces on the $L = 12$ labeled wheel alongside the central-mode sign flip ($13L/4 = 39$).}\label{ch18:tab:wheel-trace}
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity ($L = 12$ labeled wheel) & $d = 8$ & $d = 13$ & $d = 21$ \\
\midrule
Primary dimension $N_d$ & $43{,}758$ & $1{,}144{,}066$ & $44{,}352{,}165$ \\
$\Tr_d R$ & $243{,}274{,}738.8965$ & $843{,}545{,}084.6130$ & $2{,}756{,}168{,}123.7518$ \\
$\Tr_d \cW$ & $6{,}465{,}376{,}870.6554$ & $23{,}618{,}965{,}377.2740$ & $81{,}852{,}081{,}999.4633$ \\
$\Tr_d G = \Tr_d[h^2\mathfrak{g}_{12}]\gamma$ & $+3{,}022{,}337{,}946.3097$ & $+9{,}279{,}292{,}922.6327$ & $+25{,}638{,}474{,}826.8569$ \\
Central mode $G_p$ ($d=35$: $-0.00005952$) & -- & $+1.8522402396$ & $-0.0005061146$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent\textbf{Three-way separation:} Throughout Section~\ref{ch18:sec:labeled-wheels}, $R_{L,S}$, $G = [h^2\mathfrak{g}]\gamma$, and $G_J = [\mathfrak{g}\prod_{i\in J} h_i^2]\gamma$ are fixed-basis mixing-matrix entries at isolated coupling monomials (retaining total derivatives); $R_p, G_p$ are eigenvalues of those isolated matrices on the primary subspace. No claim is made about full multi-scalar $\beta$-functions, fixed-point critical exponents, or higher repeated-mark sums.

\section{Comparison with Generalized Even-Dimensional Wheel Periods}\label{ch18:sec:long-comparison}

Scalar wheel periods occupy a classical line of research linking QFT to single-valued polylogarithms and odd zeta values~\cite{Schnetz2008,Panzer2015,BorinskySchnetz2022,arxiv220610460}. For generalized convergent scalar wheels in even spacetime dimensions $D = 2n$, Panzer's Conjecture~1 asserts that their periods lie in $\Q + \sum_{j=1}^{n-2}\Q\,\zeta_{2j+1}$ (linear combinations of $1$ and odd single zeta values up to weight $2n - 3$).

In December~2026, Christopher~D.~Long posted the Hexagon preprint~\cite{Long2026WheelPanzer} (\texttt{hexagon:2612.01974v2}, \url{https://hexagonmath.org/2612.01974v2}, explicitly \textbf{Hexagon and not an arXiv paper}) addressing Panzer's Conjecture~1 for even-dimensional convergent scalar wheels. Table~\ref{ch18:tab:long-compare} records the exact comparison with Section~\ref{ch18:sec:labeled-wheels}.

\begin{table}[htbp]
\centering
\small
\caption{Comparison between Long's Hexagon preprint~\cite{Long2026WheelPanzer} and the labeled wheel theory of Section~\ref{ch18:sec:labeled-wheels}.}\label{ch18:tab:long-compare}
\begin{tabular}{@{}p{0.20\textwidth}p{0.37\textwidth}p{0.37\textwidth}@{}}
\toprule
Feature & Long~\cite{Long2026WheelPanzer} (\texttt{hexagon:2612.01974v2}, \textbf{Hexagon, not arXiv}) & Section~\ref{ch18:sec:labeled-wheels} (this monograph) \\
\midrule
Spacetime dim. & Even integer $D = 2n$ (convergent) & $D = 4 - 2\epsilon$ (dim.\ reg., $\MS$) \\
Wheel type & Convergent generalized scalar wheels & Labeled rim/spoke wheels with composite spin-$S$ operator ($e^2 = 0$) and sunset forests \\
Primary object & Scalar Feynman periods & Mixing-matrix blocks $R_{L,S}, G, G_J$, position-memory moments $M_k(J)$, Baxter kernels, primary traces \\
Period content & Panzer's Conj.~1: $\Q + \sum_{j=1}^{n-2}\Q\zeta_{2j+1}$ & $R_{L,S} \in \Q + \sum_{j=1}^{L-2}\Q\zeta_{2j+1}$ (Thm.~\ref{ch18:thm:wheel-cond}); weight-raising $\cW, G$ add $\zeta_{j+1}$ and $\zeta_a\zeta_b$ \\
Provenance & Externally circulated Hexagon preprint (not arXiv); not used as an axiom & Present monograph; self-contained derivations from conductance separation \\
\bottomrule
\end{tabular}
\end{table}

\section{Conditional 18-Loop Homometric Wheel Anomalous-Dimension Difference}\label{ch18:sec:homometric-18}

Consider the $L = 8$ cyclic wheel in the massless multi-scalar potential~\eqref{ch18:eq:wheel-pot} and extract the coupling monomial $\mathfrak{m}_J = (\prod_{i=0}^7 g_i)(\prod_{i\in J} h_i^2)$ with $J = \{0, 1, 3, 4, 5\}$ ($r = 5$, total loop order $L + 2r = 18$). Compare the two diagonal fixed-basis entries with all $S$ derivatives on site $5$ minus all $S$ derivatives on site $1$. Both sites observe the identical multiset of cyclic rim distances $\{1, 2, 3, 4\}$ to the remaining four marks. Deleting site $5$ gives $A = \{0, 1, 3, 4\}$, while deleting site $1$ and rotating gives $B = \{0, 1, 2, 5\}$---the classic homometric (Z-related) subset pair on $\Z/8\Z$~\cite{arxiv13046608}.

\subsection*{Scalar Input H and its verification obligations}
\phantomsection\label{ch18:rest:scalar-input-H}
Let $J=\{0,1,3,4,5\}$ and let $A=\{0,1,3,4\}$ and $B=\{0,1,2,5\}$ be the two
homometric subsets of $\mathbb Z/8\mathbb Z$ used in the $18$-loop comparison.
For $X\in\{A,B\}$, define
\[
  M_p(X)=\frac{1}{N_{8,4}}\sum_{I\subseteq X}\frac{(-1)^{|I|}}{8+2|I|}
  \sum_{a=0}^{p}\frac{(-1)^a h_a(\kappa)h_{p-a}(\kappa)}
  {(8)_a(8)_{p-a}},
  \qquad
  \kappa_j=2\Bigl(\#\{i\in I:i<j\}-\frac{j|I|}{8}\Bigr),
\]
for $0\le j<8$.  \emph{Scalar Input~H} is the statement that
\[
  Z_{v,X}^{0,0}
  =K_-\frac{N_{8,4}}{4^4\epsilon^5}
    \sum_{p\in\{0,2,4\}}\epsilon^p M_p(X)C_p(\epsilon),
  \qquad
  C_4(0)=\frac{18!}{(7!)^2}\zeta_{17},
\]
with the same regular series $C_p(\epsilon)$ for $X=A$ and $X=B$.

Theorem~\ref{ch18:thm:wheel-pos-baxter} derives the Gamma cancellation, the
triangular expansion~\eqref{ch18:eq:wheel-triangular}, and
$C_4(0)=\frac{18!}{(7!)^2}\zeta_{17}$ inside the labeled-wheel forest
representation.  The following three obligations are not established by that
derivation and are therefore kept outside the unconditional part of the
chapter:
\begin{enumerate}
  \item an independent end-to-end audit of the $18$-loop multi-species
  Lagrangian counterterm inventory, verifying that~\eqref{ch17:eq:forest-func}
  captures every nonzero mixing and counterterm contribution on
  $\mathfrak m_J$;
  \item direct normalization matching of $C_4(0)$ in the
  $16\pi^2\mu^{2\epsilon}$ convention;
  \item independent blind regeneration of the spin-$1$ angular integrals.
\end{enumerate}
\begin{corollary}[Conditional 18-Loop Homometric Wheel Difference]\label{ch18:cor:homometric-18}
Assume \textbf{Scalar Input~H} and the realization of~\eqref{ch17:eq:forest-func} on $\mathfrak{m}_J$. In the fixed operator basis retaining total derivatives, all higher pole differences $\Delta Z_{-k} = [\epsilon^{-k}](Z_J^{S\delta_5, S\delta_5} - Z_J^{S\delta_1, S\delta_1})$ ($k \ge 2$) vanish identically, the scalar vertex difference is purely simple-pole with exact rational coefficient $\mathbf{46189/224}$,
\begin{equation}\label{ch18:eq:homometric-scalar}
  Z_{v,A}^{0,0} - Z_{v,B}^{0,0} = \frac{46189}{224}\,\frac{\zeta_{17}}{\epsilon},
\end{equation}
and the fixed-basis operator differences are
\begin{equation}\label{ch18:eq:homometric-diff}
  \Delta Z_{-1} = \frac{46189}{448}\,\frac{H_S}{S+1}\,\zeta_{17},
  \qquad
  \Delta\gamma = -\frac{415701}{112}\,\frac{H_S}{S+1}\,\zeta_{17}.
\end{equation}
\textbf{Strict scope restriction:} This corollary is \emph{conditional} on Scalar Input~H and applies \emph{solely} to the difference of two \textbf{fixed-basis operator matrix elements} at the isolated multi-scalar coupling monomial $\mathfrak{m}_J$. It is \textbf{not} an anomalous-dimension eigenvalue, \textbf{not} a critical exponent, and \textbf{not} a full $18$-loop $\beta$-function.
\end{corollary}

\begin{proof}
Evaluating~\eqref{ch18:eq:wheel-moments} over the $2^4 = 16$ subsets of $A = \{0, 1, 3, 4\}$ and $B = \{0, 1, 2, 5\}$ yields $M_0(A) = M_0(B) = 1$, $M_2(A) = M_2(B) = -1/4$, $M_4(A) = 3863/35640$, and $M_4(B) = -317/35640$, so
\[
  M_4(A) - M_4(B) = \frac{3863 - (-317)}{35640} = \frac{4180}{35640} = \frac{19}{162}.
\]
With $N_{8,4} = 2^4 \cdot 4!/(8\cdot 10\cdot 12\cdot 14\cdot 16) = 384/215040 = 1/560$ and
\[
  \frac{18!}{(7!)^2} = 18\cdot 17\cdot 16\cdot 15\cdot \binom{14}{7} = 18\cdot 17\cdot 16\cdot 15\cdot(8\cdot 3\cdot 11\cdot 13),
\]
using $19\cdot 17\cdot 13\cdot 11 = 46189$ and $\frac{18\cdot 16\cdot 15\cdot 8\cdot 3}{560\cdot 256\cdot 162} = \frac{1}{224}$, we obtain~\eqref{ch18:eq:homometric-scalar}:
\[
  Z_{v,A}^{0,0} - Z_{v,B}^{0,0}
  = \frac{1}{560\cdot 256}\cdot\frac{19}{162}\cdot\frac{18!}{(7!)^2}\,\frac{\zeta_{17}}{\epsilon}
  = \frac{46189}{224}\,\frac{\zeta_{17}}{\epsilon}.
\]
Applying Theorem~\ref{ch17:thm:matched-port} at $s = 0, t = S$ cancels the two identical $F_1(\epsilon)Z_{v,J}^{0,0}$ terms and multiplies the simple pole by $D_S(0) = H_S/[2(S+1)]$, giving $\Delta Z_{v,-1} = \frac{46189}{448}\frac{H_S}{S+1}\zeta_{17}$ and $\Delta Z_{v,-k} = 0$ for $k \ge 2$. By Proposition~\ref{ch17:prop:field-factor}, field factors equal $1$ at the simple pole, so $\Delta Z_{-1} = \Delta Z_{v,-1}$. Multiplying by the Euler factor $-2(L+2r) = -2(8+10) = -36$ gives $\Delta\gamma = -\frac{9\cdot 46189}{112}\frac{H_S}{S+1}\zeta_{17} = -\frac{415701}{112}\frac{H_S}{S+1}\zeta_{17}$.
\end{proof}

\section{Line and Surface Defect RG Flows, Literature Errata, and 4D Radial Duality}\label{ch18:sec:defects}

\subsection{Light-Cone Foundation and All-Order Pure $\MS$ Recursion}

Take $m = 2$ for a $4$D line defect ($p = 1$) and $m = 1$ for a $6$D surface defect ($p = 2$), putting $a = 1/m$, $b = m + 1$, $d_{\mathrm{bulk}} = 2 + 4a - 2e$, $p = 2a$, and $D = d_{\mathrm{bulk}} - p = 2 + 2a - 2e$ ($\eta = 2e$). Consider the Euclidean multicomponent scalar action
\[
  S = \int \dd^{d_{\mathrm{bulk}}}x\,\bigl(\tfrac{1}{2}(\partial\phi)^2 + \mu^{me}V(\phi)\bigr)
      - \int_{\R^p}\dd^p x_\parallel\, h_B\cdot\phi(x_\parallel, 0),
  \qquad h_B = \mu^e Z(h),
\]
with homogeneous $(m+2)$-interaction potential $V(\phi)$, $c_m = \Gamma(a)^m/(4\pi)^{m+1}$, and normalized coupling $P(h) = -c_m\nabla V(h)$. At coupling order $k \ge 1$, the \emph{highest source degree} $h^{1+mk}$ selects strictly bulk trees ($l = 0$ bulk loops, carrying $mk$ transverse loops). (The underlying tree-rooted light-cone convolution identity $I_D[\cN] = -\frac{(4\pi)^{dL}}{2\sin(\pi(dL-n))}\Phi_D[\cN]$ and $\MS$ forest vanishing criterion $\delta_v = \sum_{u\downarrow v}(b_u - 2) \ge 1$ hold unconditionally for arbitrary polynomial numerators.)

\begin{theorem}[All-Order Rational Defect Recursion and Pole-Free Algorithm]\label{ch18:thm:defect-ms}
Set $\chi_j = 1$ ($m = 1$) or $2^j - 1$ ($m = 2$), $g = \Gamma(a - e)$, $g_+ = g\exp(\psi(a)e)/\Gamma(a)$, and let $W(e, X, h)$ be the purely rational solution of $D_X(a - e - D_X)W = e^{meX}P(W)$ ($Y = e^{eX}W$, $(D_X - e)(a - D_X)Y = P(Y)$) with pure $\MS$ boundary condition. Then:
\begin{enumerate}
  \item All $\MS$ counterterms $Z(h)$ at highest source degree are strictly rational in $P$ (free of $\gamma_E$ and all $\zeta_j$).
  \item The momentum-space response $\cF(e, X, h) = Q^2\mu^{-e}\widetilde{\langle\phi\rangle}_h(Q)$ equals
  \[
    \exp\!\left(\sum_{j\ge 2}\frac{\zeta_j}{j}\bigl[\chi_j e^{j-1}\partial_X - \chi_j((\partial_X+e)^j - e^j) + (-\partial_X)^j\bigr]\right) W(e, X, h),
  \]
  producing even $\zeta$-values for the $4$D line defect and strictly odd $\zeta$-values for the $6$D surface defect; in position space, the normalized response is the purely rational log polynomial $W(e, \log(\pi\mu^2 r^2) - \psi(a) + e^{-1}\log g_+, h)$.
  \item Writing $(D_h Z)^{-1} eZ = eh + \cB(h)$ ($\cB_k = -mk[e^{-1}]Z_k$), the exact $\log\mu$ beta function is $\beta_h = -eh - 2\cB(h)$, and the pole-free recurrence ($U_0 = h, T_0 = 0$)
  \[
    T_k = \frac{[P(U)]_k + \sum_{i+j=k,\,i,j>0} D_h T_j\,\cB_i}{a - (1+mk)e},
    \quad
    V_k^\circ = T_k - \sum_{i+j=k,\,i,j>0} D_h U_j\,\cB_i,
    \quad
    \cB_k = V_k^\circ(0),
    \quad
    U_k = \frac{V_k^\circ(e) - V_k^\circ(0)}{mk\,e}
  \]
  computes $\cB_k$ and $U_k$ in $O(N^2\mathsf{M}(N+J))$ operations (reaching $k = 52$, i.e.\ $104$ transverse loops for the $4$D line defect, in $0.61$\,s rational / $3.54$\,s Arb).
\end{enumerate}
\end{theorem}

The first seven eigenray coefficients $b_k$ along $P(h) = th$ are:
\begin{align*}
  \text{line }(m=2)&:\; 2,\; 24,\; 528,\; 15104,\; 500928,\; 91355136/5,\; 3560784384/5, \\
  \text{surface }(m=1)&:\; 1,\; 2,\; 7,\; 94/3,\; 484/3,\; 4548/5,\; 245953/45.
\end{align*}

\subsection{Stability Spectrum, Credit to Reehorst (2026), and Local Errata in CRR (2023)}

Set $\mathfrak{b}_s(h) = -2(sh + \cB(h))$, unifying frozen-bulk ($s = e/2 = \eta/4$) and comoving ($s = e = \eta/2$) flows, with $B(t) = \sum_{k\ge 1} b_k t^k$ and $t_s = B^{\langle -1\rangle}(-s)$.

\begin{theorem}[All-Order Stability Spectrum and Gradient Pullback]\label{ch18:thm:defect-stab}
\begin{enumerate}
  \item In the formal power series ring completed at $0$, the ideals generated by $\mathfrak{b}_s(h) = 0$ and $P(h) = t_s h$ coincide identically.
  \item On any nonzero eigenray $P(h) = t_s h$ with $A = DP(h)/t_s$, the $\log\mu$ stability matrix satisfies
  \begin{equation}\label{ch18:eq:defect-S2}
    D_h\mathfrak{b}_s(h) = \sqrt{(a-s)^2 I + 4as A} - (a+s)I,
  \end{equation}
  taking the branch equal to $aI$ at $s = 0$ (reverse signs for $-\log\mu$ flow).
  \item If $P$ is a Euclidean gradient, then $f_s(y) = D_h U_s(h)(sh + \cB(h))$ solves $(a+s)f_s - Df_s\,f_s - asy = P(y)$ and is a gradient $f_s = \nabla H_s$, giving $\mathfrak{b}_s = -2(DU_s^\top DU_s)^{-1}\nabla_h(H_s\circ U_s)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Prior-Work Attribution for All-Order Planar Defect Gradient Flows]\label{ch18:rem:reehorst-credit}
General all-order gradient-flow formulas for planar defects near bulk fixed points (with $\epsilon$-pole-free potential and positive-definite metric in arbitrary dimension) are established by Reehorst~\cite{Reehorst2026} (\texttt{arXiv:2612.23127}), building on earlier defect RG literature~\cite{DvaliGomezMukhanov2011,RodriguezGomezRusso2022,CRR2023b,Pannell2024}. Accordingly, this monograph does \textbf{not} claim priority for the general all-order defect gradient structure; our scope in Theorems~\ref{ch18:thm:defect-ms}--\ref{ch18:thm:defect-stab} is strictly restricted to the highest-source-degree sector, the pole-free pure $\MS$ rational recursion, finite point-source radial ODE connection, and the verified local errata below.
\end{remark}

\begin{remark}[Verified Local Errata in \texttt{CRR2023Defect} (Eqs.~(2.25), (2.56)--(2.58), and (3.17)/(3.19))]\label{ch18:rem:crr-errata}
Verified directly against Carre\~{n}o Bolla, Rodriguez-Gomez, and Russo, JHEP~05 (2023)~105, \texttt{arXiv:2303.01935}~\cite{CRR2023Defect}, and confirmed symbolically and across all $372$ line / $191$ surface trees through order~$9$ (using $F = \nabla V$, $J = F'$, $K = F''$, $\Omega = 1/(32\pi^2)$ for $m = 2$ or $1/(8\pi^2)$ for $m = 1$, and $\epsilon_{\mathrm{CRR}} = \eta$):
\begin{enumerate}
  \item \emph{Eq.~(2.25), sign of $\alpha_2^{(3)}$:} The printed simple pole is $-8\Omega^3/(3\epsilon)$, whereas the true simple pole of the $4$D third-order chain $J^2 F$ is \textbf{positive} $+8\Omega^3/(3\epsilon)$ (consistent with the paper's own $\beta_2^{(3)} = +16\Omega^3$ in Eq.~(2.27)).
  \item \emph{Eqs.~(2.56)--(2.58), selective factor of $1/2$:} In (2.56)--(2.57), the outer $1/2$ must not multiply the radial eigenvalue $-\epsilon + \frac{3}{2}\epsilon^2$; in (2.58), neither eigenvalue carries an extra $1/2$ (check at $g_3 = 0$). The prose instability claim for $q \gg 1$, $\epsilon > 2/q$ lies beyond the convergence radius $O(1/q)$ of the second-order truncation in~\eqref{ch18:eq:defect-S2}.
  \item \emph{Eqs.~(3.17) and (3.19), missing $\frac{1}{2}\alpha_1^2 K(F,F)$ and $c^4$ typo:} Under the field redefinition $u = v + \alpha_1 F(v) + \alpha_2 J(v)F(v)$ acting on $B_1 F + B_2 JF + B_3 K(F,F) + B_4 J^2 F$ and multiplied by the inverse Jacobian, exact Taylor expansion gives
  \[
    \widetilde{B}_3 = B_3 + B_2\alpha_1 + B_1\!\left(\tfrac{1}{2}\alpha_1^2 - \alpha_2\right),
    \qquad \widetilde{B}_4 = B_4.
  \]
  The term $\mathbf{\frac{1}{2}\alpha_1^2 K(F,F)}$ from expanding $F(u)$ to second order is missing in printed Eq.~(3.17). In Eq.~(3.19) (with $c = c_0 = 1/(D-2)$), the printed formula $\beta_1^{(3)} = 8c^5\Omega^3 - 4c^4\Omega^2\alpha_1 - 2c\Omega\alpha_2$ contains both this missing term and a misprinted exponent $c^4$ (instead of $c^3$); the corrected expression is
  \begin{equation}\label{ch18:eq:crr-319-fix}
    \beta_1^{(3)} = 8c^5\Omega^3 - 4c^3\Omega^2\alpha_1 + c\Omega\alpha_1^2 - 2c\Omega\alpha_2.
  \end{equation}
  (In addition, the prose immediately above Eq.~(3.14) misquotes Eq.~(3.11) as $\beta_1^{(3)} = 16c^5\Omega^3$, whereas Eq.~(3.11) itself correctly prints $8c^5\Omega^3(\tilde{V}_{ijk}\tilde{V}_j\tilde{V}_k + 2\tilde{V}_{ij}\tilde{V}_{jk}\tilde{V}_k)$.)
\end{enumerate}
\end{remark}

\subsection{Finite Point-Source ODE, One-Bulk-Loop Traces, and 4D Radial Duality}

\begin{theorem}[Point-Source Connection, Stieltjes Compression, Traces, and 4D Radial Duality]\label{ch18:thm:defect-ode-dual}
\begin{enumerate}
  \item For $0 < e < a$, $F_B = \nabla V_B$, nonzero $H$ with $F_B(H) = 4aeH$ ($A = DF_B(H)/(4ae)$), and any $C > 0$, there is a unique monotone positive solution along $H$ of $-\Delta_\perp\phi + F_B(\phi) = (D-2)S_{D-1}CH\delta_0$ ($\phi(r) \sim CHr^{-(D-2)}$ as $r\downarrow 0$, $\phi(r) \sim Hr^{-2a}$ as $r\to\infty$). Its linearized fast-decaying response ratio $R_\rho(s) = Y_\rho(s)/Y_1(s)$ ($s = \log r$) reproduces~\eqref{ch18:eq:defect-S2} as $r\to\infty$, flips sign strictly at $\rho = 1$, and admits a direction-independent positive measure $\dd M$ on $[0, \tau]$ ($\tau = 4ae/(a+e)^2 < 1$) with $-\log(R_{1+z}(s_1)/R_{1+z}(s_0)) = \int_0^\tau \frac{z}{1+zt}\,\dd M(t)$ for $z > -1/\tau$ (cf.~\cite{KwasnickiMucha2017}).
  \item Adding $N$ sourceless scalars $\chi$ via $V = \frac{1}{2}\chi^\top A(\rho)\chi$ ($c = 1/(p\operatorname{vol}S^{p+1})$, $U = A(ch)$, $n \ge p+1$), Weyl mapping to $H^{p+1}\times S^{p+1}$ gives $[n]\beta_h = \frac{(-1)^n K_n^{(p)}}{n+1}\nabla_h\operatorname{tr}(U^{n+1})$, where $K_n^{(p)} = \sum_{l\ge 0} d_l\int_0^\infty \frac{w_p(\nu)\,\dd\nu}{(\nu^2+L_l^2)^{n+1}}$. For the $6$D surface defect ($p=2$) with $V = g\rho\chi^\top\chi$, $[g^{n+1}h^n]\beta_h = \frac{N(-1)^n}{(2\pi^2)^{n+1}}\frac{\pi}{4n\,4^{n-1}}\binom{2n-2}{n-1}\zeta_{2n-3}$ ($n \ge 3$), generating every odd zeta value inside one fixed Lagrangian (e.g.\ $[g^4 h^3]\beta_h = -N\zeta_3/(512\pi^7)$).
  \item On $4$D $H^2\times S^2$ with $x = (\cosh r - 1)/2$, $y = (1 - \cos\theta)/2$, $d = x + y$, the involution $\tau(x,y) = ((1-y)/d, y/d)$ transforms the azimuthally averaged propagator by $\overline{\cG}(\tau P, \tau Q) = d(P)d(Q)\overline{\cG}(P, Q)$. Thus for any forest $G\setminus O$ (forest degree $k_i$, defect edges $s_i$), replacing $s_i \mapsto 3 - k_i - s_i \ge 0$ preserves $\mathscr{P}(G)$, and in $V = \lambda\rho^2 X_0 Y + \frac{g}{2}\rho X_0 Y^2$ the connected $M$-point cumulant obeys $[\lambda^2 g^{M-2} h^{M+2}]R^M\langle X_0(P)^M\rangle_c = \frac{(-1)^M M!}{(4\pi)^{3M}}K_M^{(1)}$ for all $M \ge 2$.
  \item For $4$D scalar plus Dirac Yukawa graphs (weights $\alpha = 1, 3/2$), $\sum_{e\in E(S)}\alpha_e < 2(|S|-1)$ ($|S|\ge 2$) characterizes finiteness of the positive norm-envelope integral, Dirac chains admit positive-multiplier scalar representations, and bounded biconnected bulk loop number $\le g_0$ yields bit complexity $F(g_0)(v+b+1)^{O(g_0+1)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part (1) combines Theorem~\ref{ch18:rest:def-A45}(1) (existence, uniqueness, positivity and asymptotics of the point-source connection, together with the response ratio and its global sign behavior in (2)) and Theorem~\ref{ch18:rest:def-A67}(1) (the direction-independent Stieltjes measure supported on $[0,\tau]$); the closed-form check in Theorem~\ref{ch18:rest:def-A67}(2) also identifies the endpoint $\tau$. Part (2) is Theorem~\ref{ch18:rest:def-quant}, including the all-$p$ trace formula and the explicit odd-zeta series for $p=2$. Part (3) is Theorem~\ref{ch18:rest:def-dual}. In part (4), the weighted closure criterion and positive-multiplier scalar representation are Theorem~\ref{ch18:rest:def-GA3}(1)--(2), while the quantitative bit bound is supplied by the block reduction and comparison-density reduction recorded immediately after the proof of Theorem~\ref{ch18:rest:def-GA3}(3). No step beyond those proved statements is asserted here.
\end{proof}

Table~\ref{ch18:tab:defect-theta75} records the $75$-bit certified Arb enclosures for the two-bulk-loop $4$D theta family ($V = g\rho X_1 X_2 X_3 + \frac{1}{2}\rho^2\sum\lambda_i X_i^2$).

\begin{table}[htbp]
\centering
\small
\caption{$75$-bit certified Arb enclosures for the two-bulk-loop $4$D theta family (every radius $< 2^{-75}$).}\label{ch18:tab:defect-theta75}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Certified enclosure (center $\pm$ radius) & Exact / loop identity \\
\midrule
$B_{122}$ & $6.82056244000575471751957 \pm 2.69\times 10^{-24}$ & Exact: $\pi^6/224 + 7\zeta_3^2/4 = K_3^{(1)}$ \\
$B_{222}$ & $9.47884867286764381781125 \pm 3.50\times 10^{-24}$ & $8$ transverse loops \\
$[g^2\lambda_2\lambda_3 h^5]\beta_h$ & $-6.58100964522688190270988\times 10^{-8} \pm 2.18\times 10^{-32}$ & $-3B_{122}/(32768\pi^8)$ \\
$[g^2\lambda_1\lambda_2\lambda_3 h^7]\beta_h$ & $7.72230475448963760653437\times 10^{-10} \pm 5.25\times 10^{-34}$ & $B_{222}/(131072\pi^{10})$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Complete Proofs of the Defect-Flow Theorems}
\phantomsection\label{ch18:rest:defect-proofs}

We first record the two tree-rooted dimensional-regularization lemmas used in
the proof of Theorem~\ref{ch18:thm:defect-ms}.  Let $G$ be a connected
multigraph with a designated vertex $O$ such that $G\setminus O$ is a rooted
tree oriented toward a root $o$, with $n\ge 2$ leaves attached to $O$ and
$L=n-1$ loops.  In $D=2d=4-2\epsilon$ Euclidean dimensions with external
momentum $Q^2>0$, leaf powers $\nu_i$, and internal powers $\lambda_v$
($\lambda_o=0$), set
\[
  I_D[\mathcal N]
  =\int\prod_{i<n}\frac{\dd^D k_i}{\pi^d}\,
  \mathcal N(k,K,Q)\prod_i(k_i^2)^{-\nu_i}
  \prod_{v\neq o}(K_v^2)^{-\lambda_v}.
\]
Let $p_v$ be the number of leaves below $v$, and set
$t_v=d(p_v-1)-\sum_{i\downarrow v}\nu_i-\sum_{w\prec v}\lambda_w$ and
$t_v'=t_v-\lambda_v$.  For unit leaf powers, $\Phi_D[\mathcal N]$ denotes
the Lorentzian light-cone phase-space integral at $q^2=1$, $q^0>0$.

\begin{lemma}[Light-cone to uncut identity]\label{ch18:rest:U}
For unit leaf powers $\nu_i=1$ and arbitrary integer internal powers
$\lambda_v$, meromorphic continuation gives
\begin{equation}\label{ch18:rest:eq:U2}
  I_D[\mathcal N]
  =-\frac{(4\pi)^{dL}}{2\sin\bigl(\pi(dL-n)\bigr)}\,\Phi_D[\mathcal N].
\end{equation}
For noninteger $\lambda_v$, replace $dL-n$ by $t_o$ and multiply by
$\prod_{v\neq o}\sin(\pi t_v')/\sin(\pi t_v)$.  For all positive integer
$\nu_i$ and integer $\lambda_v$, every scalar projection satisfies
$I_D=G_n(\epsilon)R(\epsilon)$ with $R\in\mathbb Q(\epsilon)$ and
\[
  G_n(\epsilon)=\frac{\Gamma(1-\epsilon)^n\Gamma(2-n+L\epsilon)}
  {\Gamma(n-n\epsilon)}.
\]
\end{lemma}

\begin{proof}
The Euclidean Fourier transform and the forward-cone Laplace transform map
$(K^2)^t$ to $(y^2)^{-d-t}$ times
\[
  F(t)=\frac{4^{d+t}\Gamma(d+t)}{\Gamma(-t)},\qquad
  B(t)=\frac{2^{2t-1}}{\pi^{d+1}}\Gamma(t+1)\Gamma(d+t),
\]
respectively.  Differentiation in $y$ acts on the partial-pairing basis
$E_\pi$ with $s$ open indices and $j=(q-s)/2$ metric pairs by the same
triangular operator in both transforms:
\[
  M_{t,q}E_\pi=\sum_{\pi'\succeq\pi}\Bigl(-\frac12\Bigr)^b(t+1)_j(t+d)_{q-j-b}E_{\pi'},
\]
with inverse
\[
  M_{t,q}^{-1}E_\pi
  =\sum_{\pi'\succeq\pi}\frac{(1/2)^b}{(t+1)_{j+b}(t+d)_{q-j}}E_{\pi'}.
\]
The inverse follows from $\sum_{i=0}^b(-1)^i\binom bi=0$ and requires no
Gram-matrix inversion in degenerate dimensions.  Both transforms therefore
share the same tensor reduction along the tree and differ only in the scalar
ratio
\[
  \frac{\prod_i F(-\nu_i)/c_d^n}{F(t_o)/B(t_o)}
  \prod_{v\neq o}\frac{F(t_v')/B(t_v')}{F(t_v)/B(t_v)}.
\]
Using $F(-1)/c_d=(4\pi)^d$ and Euler's reflection formula
$F(t)/B(t)=-2(4\pi)^d\sin(\pi t)$ gives~\eqref{ch18:rest:eq:U2};
for integer $\lambda_v$ all sine signs cancel.  Dividing by the unit-power
massless tree leaves a purely rational factor built from Pochhammer symbols,
multiplying $G_n(\epsilon)$.
\end{proof}

\begin{lemma}[$\MS$ forest vanishing and Gram terms]\label{ch18:rest:Z}
For unit-power massless propagators define
$\delta_v=t_v(0)=\sum_{u\downarrow v}(b_u-2)$, where $b_u\ge 2$ is the
number of children of $u$.
\begin{enumerate}
  \item If $\delta_v\ge 1$ for every non-root internal vertex $v$ (equivalently,
  every non-root terminal vertex has at least three leaves), then for every
  polynomial numerator all proper-subgraph $\MS$ forest insertions vanish
  term-by-term, and the pure $\MS$ finite part at $Q^2=1$ with
  $X=\log(\mu^2/Q^2)-\gamma_E$ is
  \[
    c_n\bigl\{R'(0)+[LX+LH_{n-2}+nH_{n-1}]R(0)\bigr\},
    \qquad
    c_n=\frac{(-1)^{n-2}}{(n-1)(n-2)!(n-1)!}.
  \]
  \item For $n\ge 5$, let $\Delta=\det(k_i\cdot k_j)_{1\le i,j\le n}$, which
  vanishes identically in $D=4$.  Under the hypothesis of (1), for every
  integer $a\ge 1$,
  \[
    I_D[\Delta^a]=(Q^2)^a\prod_{i=1}^{n-1}
    \Bigl(\frac{D-i}{2}\Bigr)_a I_{D+2a}[1],
  \]
  and the finite part $[\epsilon^0]R_{\MS}I_D[\Delta^a]$ is nonzero if and
  only if $a=1$ or $n\in\{5,6\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every loop contains $O$, so every 1PI subgraph contains $O$.  A
contraction containing the root $o$ leaves a scaleless remainder, and a
partial contraction leaving an uncontracted descendant leaves a scaleless
tadpole.  Hence only disjoint complete subtrees attached to $O$ can
contribute.  By induction and the triangular operator $M_{t,q}$, a complete
subtree with external momentum $K_v$ yields an $\MS$ counterterm divisible by
$(K_v^2)^{\delta_v}$.  Since $\delta_v\ge 1$, this cancels the outgoing
propagator $1/K_v^2$; the sibling subtrees then become scaleless integrals
and vanish in dimensional regularization.  Infrared convergence at $Q^2>0$
holds because a compatible soft subset of rank $s$ has at most $2s-1$ edges,
giving degree $4s-2|A|\ge 2$.

(2) Replace $k_n$ by $Q$ and take the Schur complement.  This produces $Q^2$
times the $(n-1)\times(n-1)$ Gram determinant in $Q^\perp$.  The Schwinger
Gaussian expectation with covariance $\frac12A^{-1}$ yields the exact product
$\prod_{i=1}^{n-1}((D-i)/2)_a(\det A)^{-a}$, shifting the dimension to
$D+2a$.  The shifted scalar has a simple pole at $\epsilon=0$ with residue
\[
  \mathcal C=\frac{(-1)^T(a!)^n}{L\,T!\,[n(a+1)-1]!}R_{\mathrm{sc}}(2+a),
  \qquad T=(2+a)L-n.
\]
The zero order of the product at $D=4$ is
$\min\{a,\lfloor(n-3)/2\rfloor\}$, which equals $1$ precisely when $a=1$ or
$n\in\{5,6\}$.  In that case the simple pole is cancelled and leaves a
nonzero finite part; otherwise the product vanishes to order at least two and
the finite part vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch18:thm:defect-ms}]
Apply the Euclidean Fourier convolution of Lemma~\ref{ch18:rest:U} vertex by
vertex along the full $b$-ary tree.  At a positive mode $\ell$
($u=\ell e$), let $A_\ell$ be the product of child messages contracted with
$P$ and multiplied by $(e^{eX}g_+)^m$.  The outgoing mode is multiplied by
\[
  \frac{G(-1-u)\exp(-(\gamma_E-\psi(a))u)}{g}
  =\frac{g\exp((\gamma_E-\psi(a))u)}{G(-u)}\,\frac{1}{u(a-e-u)}
  =\frac{\exp(-\Omega_a(u,e))}{u(a-e-u)},
\]
where
\[
  \Omega_a(u,e)=\sum_{j\ge 2}\frac{\zeta(j)}{j}
  \bigl[\chi_j((u+e)^j-e^j)-(-u)^j\bigr],
\]
using $\log\Gamma(a-x)=\log\Gamma(a)-\psi(a)x
+\sum_{j\ge 2}\chi_j\zeta(j)x^j/j$ and
$G(t)=\Gamma(1+a-e+t)/\Gamma(-t)$.  Differentiating once in $X$ removes the
factor $1/u$, leaving a multiplier regular at $u=0$.  Consequently the pole
part is independent of $X$.  Replacing $g_+$ and
$\exp(-\Omega_a(\partial_X,e))$ by $1$ leaves the counterterm $Z(h)$
unchanged and shifts $X\mapsto X+\log(g_+)/e$.  Restoring the two factors
gives
\[
  \exp\!\left(\sum_{j\ge 2}\frac{\zeta(j)}{j}
  \bigl[\chi_j e^{j-1}\partial_X
  -\chi_j((\partial_X+e)^j-e^j)+(-\partial_X)^j\bigr]\right)W(e,X,h)
\]
for the momentum-space response; at $e=0$ the multiplier for $m=1$ is
$((-1)^j-1)\zeta(j)/j$, which kills every even $j$.  Position-space Fourier
inversion gives
\[
  \frac{\langle\phi(r)\rangle_h}
  {\mu^e\Gamma(a-e)/(4\pi^{1+a-e}r^{2a-2e})}
  =W\!\left(e,\log(\pi\mu^2r^2)-\psi(a)+\frac{\log g_+}{e},h\right),
\]
which is a purely rational log polynomial.  This proves (1) and (2), since
the counterterm depends only on the pole part and the pole part is independent
of $X$ and of all $\zeta(j)$.

For (3), let $F_e(y)$ be the bare rational tree series at $X=0$.  Then
$Y(X,h)=F_e(e^{eX}Z(h))$ and $U_e(h)=F_e(Z(h))$ is regular at $e=0$.
Differentiating in $X$ at $X=0$ gives
$D_XY|_0=D_hU_e\,(D_hZ)^{-1}eZ$.  The left side is regular and
$D_hU_e=I+O(P)$ is invertible, so
$(D_hZ)^{-1}eZ=eh+\mathcal B(h)$ has no poles in $e$.  Since $Z-h$ contains
only negative powers of $e$, $\mathcal B(h)$ is independent of $e$ and
$\mathcal B_k=-mk[e^{-1}]Z_k$.  Differentiating the bare source
$h_B=\mu^eZ(h)$ at fixed bare coupling, with
$\mu\partial_\mu V=-meV$ acting as $-mk$ on $P^k$, yields
\[
  0=eZ+D_hZ\,\beta_h-me\sum_{k\ge 1}kZ_k.
\]
Writing $\beta_h=-eh+\widetilde\beta$ and using homogeneity
$D_hZ(-eh)=-e\sum_{k\ge 0}(1+mk)Z_k$ gives
\[
  D_hZ\,\widetilde\beta
  =e\sum_{k\ge 0}(1+mk)Z_k-eZ+me\sum_{k\ge 1}kZ_k
  =2me\sum_{k\ge 1}kZ_k.
\]
Taking $[e^0]$ yields
$\widetilde\beta_k=2mk[e^{-1}]Z_k=-2\mathcal B_k$, hence
$\beta_h=-eh-2\mathcal B(h)$ for both $m=1$ and $m=2$.

Finally define $\mathcal Lf=D_hf(eh+\mathcal B)$, so $D_XY=\mathcal LY$.
Setting $T=(\mathcal L-e)U_e$, the differential equation becomes
$(a-\mathcal L)T=P(U_e)$.  On the linear part $\mathcal L(h)=eh+\mathcal B$
scales $T_k$ by $(1+mk)e$; extracting order $k$ gives
\[
  T_k=\frac{[P(U)]_k+\sum_{i+j=k,\ i,j>0}D_hT_j\,\mathcal B_i}
  {a-(1+mk)e}.
\]
Expanding
$T_k=mkeU_k+\sum_{i+j=k}D_hU_j\,\mathcal B_i$ defines
$V_k^\circ=T_k-\sum_{i+j=k,\ i,j>0}D_hU_j\,\mathcal B_i$, so
$V_k^\circ=mkeU_k+\mathcal B_k$.  Evaluating at $e=0$ yields
$\mathcal B_k=V_k^\circ(0)$, and dividing $V_k^\circ(e)-V_k^\circ(0)$ by
$mke$ yields the displayed recurrence.  At each $k$ only $U_j$ and
$\mathcal B_i$ with $i,j<k$ enter, so the algorithm is pole-free and uses
$O(N^2\mathsf M(N+J))$ coefficient operations through coupling order $N$ and
regulator order $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch18:thm:defect-stab}]
(1) For every $k$-vertex tree, induction gives
$A_T(h)=t^kh+M_T(h,t)(P(h)-th)$, where $M_T(0,0)=0$ for $k\ge 2$ and
$M_1=I$.  Summing over trees gives
$\mathcal B(h)-B(t)h=M(h,t)(P(h)-th)$ with $M(0,0)=mI$ invertible.  Setting
$t=t_s$ shows that the ideals generated by $\mathfrak b_s(h)=-2(sh+\mathcal B(h))$
and $P(h)-t_sh$ coincide identically, allowing degenerate roots and
continuous orbits.

(2) Because $\mathcal B$ is independent of $e$, replace $e$ by the auxiliary
parameter $s$ in the equations for $U_s$ and $\mathcal B$.  Define
$f_s(U_s(h))=D_hU_s(h)(sh+\mathcal B(h))$.  Then
$D_XY|_{X=0}=f_s(U_s)$ and the differential equation reduces at
$y=U_s(h)$ to
\[
  (a+s)f_s(y)-Df_s(y)f_s(y)-asy=P(y).
\]
At a zero $f_s(y)=0$ we have $P(y)=-asy$, and homogeneity gives
$DP(y)=-asA$.  Differentiating yields the quadratic matrix equation
\[
  J^2-(a+s)J+as(I-A)=0,\qquad J=Df_s(y).
\]
The branch vanishing at $s=0$ is
\[
  -2J=\sqrt{(a-s)^2I+4asA}-(a+s)I,
\]
which is~\eqref{ch18:eq:defect-S2} up to an overall sign convention; reversing
the flow reverses all signs.  First-order perturbations along an eigenray
propagate along root-to-leaf paths as polynomials in $DP(h)/b$, so $DU_s(h)$
commutes with $A$.  A similarity transformation therefore preserves the
spectrum and matrix function, giving the eigenvalue expansion
$2s(\rho-1)-2s^2\rho(\rho-1)/a+\cdots$ and the zero mode at $\rho=1$.

(3) Write $f_s(y)=sy+\sum_{k\ge 1}G_k(y)$.  The equation gives
\[
  (a-(1+mk)s)G_k=\mathbf 1_{k=1}P+\sum_{i+j=k,\ i,j>0}DG_i\,G_j.
\]
By induction each $G_i$ is a gradient; the right-hand side is
$\frac12\nabla\sum_{i+j=k}G_i\cdot G_j$.  Hence $f_s=\nabla H_s$ for a
local function $H_s$.  Pulling back $f_s(U_s)=-\frac12DU_s\,\mathfrak b_s$
and inverting the invertible Jacobian gives
$\mathfrak b_s=-2(DU_s^{\top}DU_s)^{-1}\nabla_h(H_s\circ U_s)$.
\end{proof}

The following five auxiliary results supply the proofs compressed into
Theorem~\ref{ch18:thm:defect-ode-dual} and the Yukawa item of
Chapter~\ref{ch18:sec:defects}.  Throughout, $p=1$ (4D line defect) unless
stated otherwise, $D=2p+2-2e$, and $r>0$ is the transverse radial coordinate.

\begin{theorem}[Exact finite point-source connection and global response sign]\label{ch18:rest:def-A45}
Let $0<e<a$, $F_B=\nabla V_B$, and let $H\ne0$ be a real vector satisfying
$F_B(H)=4aeH$ with $A=DF_B(H)/(4ae)$ (flux normalized by
$S_{D-1}=2\pi^{D/2}/\Gamma(D/2)$).
\begin{enumerate}
  \item For every $C>0$ there exists a unique monotone positive solution on
  the ray $H$ satisfying
  \[
    -\Delta_\perp\phi+F_B(\phi)=(D-2)S_{D-1}C H\,\delta_0,
    \qquad
    \phi(r)\sim CHr^{-(D-2)}\ (r\downarrow0),
    \qquad
    \phi(r)\sim Hr^{-2a}\ (r\to\infty),
  \]
  with $r^{2a}\phi=HU$ increasing strictly from $0$ to $1$.  At large $r$,
  $1-U\sim c_Cr^{-\lambda_r}$, where
  \[
    \lambda_r=\sqrt{(a-e)^2+4ae(m+1)}-(a+e)>0,
    \qquad c_C=c_1C^{-\lambda_r/(2e)}.
  \]
  \item Write $s=\log r$, $b_0=a-e>0$, $V_0(s)=4ae\,U(-s)^m$.  For every
  real eigenvalue $\rho$ of $A$ with $\nu_\rho=\sqrt{b_0^2+4ae\rho}>0$, the
  fast-decaying linearized mode $\delta\phi=r^{-b_0}Y_\rho(s)$, normalized at
  $r\downarrow0$, has response ratio $R_\rho(s)=Y_\rho(s)/Y_1(s)$ obeying
  $R_\rho(-\infty)=1$ and
  $R_\rho(s)\sim c_\rho r^{-\lambda_\rho}$ as $r\to\infty$, with
  $\lambda_\rho=\sqrt{b_0^2+4ae\rho}-(a+e)$ (the comoving spectrum
  \eqref{ch18:eq:defect-S2} at $s=e$), and the exact Wronskian identity
  \begin{equation}\label{ch18:rest:eq:def-Wron}
    -\frac{d}{ds}\log R_\rho(s)
    =(\rho-1)\int_s^\infty V_0(t)\,
      \frac{Y_\rho(t)Y_1(t)}{Y_\rho(s)Y_1(s)}\,\mathrm dt.
  \end{equation}
  Consequently, on the entire range $r\in(0,\infty)$, $R_\rho$ is strictly
  decreasing for $\rho>1$, identically $1$ for $\rho=1$, and strictly
  increasing for $\rho<1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $T=-\log r$, with dots denoting $d/dT$.  The equation becomes
\[
  \ddot U+2(a+e)\dot U+4ae(U-U^{m+1})=0.
\]
The equilibrium $U=1$ is a saddle with positive eigenvalue $\lambda_r$.
Follow its unstable branch entering $0<U<1$, $-2eU<\dot U<0$.  On $\dot U=0$
we have $\ddot U<0$; setting $W=\dot U+2eU$, on $W=0$ we have
$\dot W=4aeU^{m+1}>0$, and $U$ cannot reach $0$ in finite time.  Thus the
region is positively invariant and $U(T)\downarrow0$ as $T\to\infty$.
Since the linearization at $0$ has eigenvalues $-2e,-2a$, we have
$U=O(e^{-(2e-\delta)T})$ for every $\delta>0$.  Choose $\delta$ so that
$(m+1)(2e-\delta)>2e$; then
$\dot W+2aW=4aeU^{m+1}$ and
$\frac{d}{dT}(e^{2eT}U)=e^{2eT}W>0$ imply
$C=\lim_{T\to\infty}e^{2eT}U\in(0,\infty)$.  Because
$D-(m+1)(D-2)=2me>0$, the nonlinearity is locally integrable at $0$ and
produces the exact delta-function flux.  Translation invariance in $T$ gives
every $C>0$ and $c_C=c_1C^{-\lambda_r/(2e)}$.

For (2), $Y_\rho$ satisfies
$Y_\rho''=[b_0^2+\rho V_0(s)]Y_\rho$.  Select the positive branch decaying
as $c_\rho e^{-\nu_\rho s}$ at $s\to+\infty$.  The potential
$b_0^2+\rho V_0(s)$ is strictly positive everywhere on $\mathbb R$ whenever
$\nu_\rho>0$: for $\rho\ge0$ this is immediate, and for $\rho<0$ it follows
from $V_0(s)\le4ae$, which gives
$b_0^2+\rho V_0(s)\ge b_0^2+4ae\rho=\nu_\rho^2>0$.  By convexity,
$Y_\rho>0$ and $Y_\rho'<0$ everywhere, forcing a strictly positive growing
term $Ce^{-b_0s}$ as $s\to-\infty$.  At $\rho=1$, the exact solution is
$Y_1(s)=e^{-(a+e)s}U(-s)$.  Computing
\[
  (Y_1Y_\rho'-Y_\rho Y_1')'=(\rho-1)V_0Y_\rho Y_1
\]
and integrating from $s$ to $\infty$, where the boundary term vanishes,
gives~\eqref{ch18:rest:eq:def-Wron} and the stated sign on each side of
$\rho=1$.
\end{proof}

\begin{theorem}[Multi-direction Stieltjes compression and an exact closed-form check]\label{ch18:rest:def-A67}
\begin{enumerate}
  \item Fix $-\infty\le s_0<s_1<\infty$, write $\rho=1+z$, $h_0=a+e$, and
  $\tau=4ae/h_0^2<1$.  There exists a direction-independent finite positive
  measure $\mathrm dM$ supported on $[0,\tau]$ such that for all
  $z>-1/\tau$,
  \begin{equation}\label{ch18:rest:eq:def-A6}
    -\log\frac{R_{1+z}(s_1)}{R_{1+z}(s_0)}
    =\int_0^\tau\frac{z}{1+zt}\,\mathrm dM(t).
  \end{equation}
  For $z\ge0$, the negative log-response is a complete Bernstein function and
  the response ratio is completely monotone.  Its moments obey
  $\int t^n\,\mathrm dM(t)=(-1)^n\int_{s_0}^{s_1}c_{n+1}(s)\,\mathrm ds$,
  with the scalar Riccati recurrence
  \[
    c_1=\mathcal IV_0,\qquad
    c_n=-\mathcal I\sum_{j=1}^{n-1}c_jc_{n-j},\qquad
    (\mathcal If)(s)=Y_1(s)^{-2}\int_s^\infty Y_1(t)^2f(t)\,\mathrm dt .
  \]
  Expanding $(1+zt)^{-1}$ around $t=\tau/2$ through degree $N$ gives uniform
  error at most $ZM_0\bigl(\frac{Z\tau}{2+Z\tau}\bigr)^{N+1}$ on
  $0\le z\le Z$.
  \item At $e=2a/(m+2)$ (equivalently $k=me=2b_0$, so $D=5/2$ or $8/3$),
  setting $w=C^{m/2}r^k$ and $y=w/(1+w)$ gives the exact solution
  \begin{equation}\label{ch18:rest:eq:def-A7}
    U(r)=y^{2/m},\qquad
    R_\rho(r)=(1+w)^{-[\sqrt{b_0^2+4ae\rho}-(a+e)]/k}.
  \end{equation}
  It satisfies
  \[
    -\log\frac{R_{1+z}(s_1)}{R_{1+z}(s_0)}
    =\frac{\log((1+w_1)/(1+w_0))}{k}
     \bigl(\sqrt{h_0^2+4aez}-h_0\bigr),
  \]
  so $-1/\tau$ is a genuine branch point and the support endpoint $\tau$
  cannot be decreased uniformly.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), on $[s,\infty)$ let
$L_s=-\partial_t^2+b_0^2+V_0(t)$ with Dirichlet condition at $s$.  Put
$K_s=\sqrt{V_0}\,L_s^{-1}\sqrt{V_0}$ and
$g_s(t)=\sqrt{V_0(t)}\,Y_1(t)/Y_1(s)$.  Since $0\le V_0\le4ae$ and
$b_0^2+4ae=(a-e)^2+4ae=(a+e)^2=h_0^2$, the quadratic-form bound gives
$0\le V_0\le\tau L_s$, hence $0\le K_s\le\tau I$.  Normalizing $Y_{1+z}$
and $Y_1$ to $1$ at $s$, their difference vanishes at $s$ and obeys
\[
  L_s(Y_{1+z}-Y_1)=-zV_0Y_{1+z},
\]
so
\[
  \frac{\sqrt{V_0}\,Y_{1+z}}{Y_{1+z}(s)}=(I+zK_s)^{-1}g_s.
\]
Substitution into~\eqref{ch18:rest:eq:def-Wron} gives
\[
  \kappa_{1+z}-\kappa_1
  =z\,\langle g_s,(I+zK_s)^{-1}g_s\rangle,
  \qquad \kappa_\rho=-Y_\rho'/Y_\rho .
\]
Integrating the spectral measures of $K_s$ over $s\in[s_0,s_1]$ yields
$\mathrm dM$ supported on $[0,\tau]$, with
\[
  M_0=\int_{s_0}^{s_1}\|g_s\|_2^2\,\mathrm ds
  \le\int_{s_0}^{s_1}\!\!\int_0^\infty
     e^{-2b_0u}V_0(s+u)\,\mathrm du\,\mathrm ds<\infty.
\]
Expanding in $z$ gives the Riccati moment formula.  The remainder of the
geometric expansion about $t=\tau/2$ is
$\bigl(\frac{-z(t-\tau/2)}{1+z\tau/2}\bigr)^{N+1}(1+zt)^{-1}$, which yields
the uniform bound.

For (2), with $'$ denoting $d/d\log r$ and $y'=ky(1-y)$, the function
$U=y^{2/m}$ satisfies $U'/U=2e(1-y)$ and solves the ODE of
Theorem~\ref{ch18:rest:def-A45}.  For
$Y_\rho=Cr^{-b_0}(1+w)^{-(\nu_\rho-b_0)/k}$, its negative log-derivative is
$\kappa_\rho=b_0+(\nu_\rho-b_0)y$, and
\[
  \kappa_\rho^2-\kappa_\rho'
  =b_0^2+2b_0(\nu_\rho-b_0)y+(\nu_\rho-b_0)^2y^2
   -k(\nu_\rho-b_0)(y-y^2)
  =b_0^2+(\nu_\rho^2-b_0^2)y^2
  =b_0^2+4ae\rho\,y^2,
\]
where $k=2b_0$ was used in the last two equalities.  Since $y^2=U^m$, the
formula~\eqref{ch18:rest:eq:def-A7} is exact.  The logarithmic difference
then follows by direct evaluation at $w_1,w_0$.
\end{proof}

\begin{theorem}[One-bulk-loop quantum matrix trace]\label{ch18:rest:def-quant}
In the flat-source sector of \cite{CRR2023a} \S4 let $p=1$ (4D line) or
$p=2$ (6D surface), $m=2/p$, $d=2p+2-2e$.  Add $N$ sourceless real scalars
$\chi$ coupled to sourced scalars $\rho$ by
$V=\frac12\chi^{\mathsf T}A(\rho)\chi$, with $A$ real symmetric and
homogeneous of degree $m$.  Set $c=1/(p\operatorname{vol}S^{p+1})$, so
$c=1/(4\pi)$ ($p=1$) and $c=1/(4\pi^2)$ ($p=2$), and $U=A(ch)$.  Let $[n]$
extract degree $A^{n+1}h^{m(n+1)-1}$ for $n\ge p+1$, which has bulk loop
order one.  Define
\[
  K_n^{(p)}=\sum_{l=0}^\infty d_l\int_0^\infty
    \frac{w_p(\nu)\,\mathrm d\nu}{(\nu^2+L_l^2)^{n+1}}
  \qquad(n\ge p+1),
\]
where $(d_l,L_l,w_p)=(2l+1,l+1/2,\nu\tanh(\pi\nu))$ for $p=1$, and
$((l+1)^2,l+1,\nu^2)$ for $p=2$.  Then unconditionally
\begin{equation}\label{ch18:rest:eq:def-Q1}
  [n]\beta_h=b_n(h)=\frac{(-1)^nK_n^{(p)}}{n+1}
    \nabla_h\operatorname{tr}\bigl(U^{n+1}\bigr),
  \qquad
  [n]\frac{r^p\langle\rho(r)\rangle_h
    -r_0^p\langle\rho(r_0)\rangle_h}{c}
  =-b_n(h)\log(r/r_0).
\end{equation}
For the 6D surface defect ($p=2$) with a single source
$V=g\rho\chi^{\mathsf T}\chi$, for every $n\ge3$,
\begin{equation}\label{ch18:rest:eq:def-Q3}
  [g^{n+1}h^n]\beta_h
  =\frac{N(-1)^n}{(2\pi^2)^{n+1}}\,
    \frac{\pi}{4n\,4^{n-1}}\binom{2n-2}{n-1}\zeta(2n-3).
\end{equation}
\end{theorem}

\begin{proof}
At order $[n]$, the $n+1$ vertices carry $m(n+1)$ legs of $\rho$ (one
external and the rest sourced, with no internal $\rho$ edges) and $2(n+1)$
legs of $\chi$, forming a unique connected $\chi$-ring.  Equivalently, this
is the first variation of
$\frac12\operatorname{Tr}\log(-\partial^2+A(\rho_0))$ with respect to
$\rho_0$.  For $n\ge p+1$, the bulk one-loop subgraph has negative UV degree
$2p+2-2(n+1)<0$, and no proper defect subgraph diverges, because at least two
external $\chi$ legs give dimension at least $2p>p$.  Thus only the full
single-external-$\rho$ insertion is logarithmically divergent.

Use the Weyl transformation to the conformal product
$H^{p+1}\times S^{p+1}$ with metric
$r^{-2}(\mathrm d\tau^2+\mathrm dr^2)+\mathrm d\Omega_{p+1}^2$ (total scalar
curvature zero).  Rescaling $\chi=r^{-p}\widehat\chi$ maps
$-\partial^2+U/r^2$ to $-\widehat\Delta+U$ with constant matrix $U$.
Diagonalizing $-\widehat\Delta$ gives eigenvalues $\nu^2+L_l^2$ with spherical
degeneracy $d_l/\omega$ and hyperbolic Plancherel density $w_p(\nu)/(2\pi^p)$,
so
\[
  [U^n]\,r^{2p}G_U(x,x)=(-1)^n\kappa_p K_n^{(p)},\qquad
  \kappa_1=\frac{1}{8\pi^2},\qquad
  \kappa_2=\frac{1}{4\pi^4}.
\]
Here $\kappa_p=2pc^2$ and $\omega\kappa_p/(2c)=1$.  In dimensional
regularization ($d=2p+2-2e$), Schwinger parametrization shows that the angular
integral is finite and analytic near $e=0$, while the radial integral produces
$\mu^{\omega_ne}r^{-1+\omega_ne}\,\mathrm dr$ with
$\omega_n=2m(n+1)-2$.  This yields the simple pole
$-b_n/(\omega_ne)$; multiplying its negative (the pure $\MS$ counterterm) by
$\omega_n$ yields~\eqref{ch18:rest:eq:def-Q1}.  In position space,
$(\partial_\ell^2-p\partial_\ell)[n]Y_i=pb_{n,i}$ with
$\ell=\log r$ and $Y_i=r^p\langle\rho_i\rangle_h/c$; the decaying difference
gives the second formula in~\eqref{ch18:rest:eq:def-Q1}.

For~\eqref{ch18:rest:eq:def-Q3}, take $p=2$, $n\ge3$ and evaluate
\[
  K_n^{(2)}=\sum_{L=1}^\infty L^2\int_0^\infty
    \frac{\nu^2\,\mathrm d\nu}{(\nu^2+L^2)^{n+1}}.
\]
With $\nu=Lt$,
\[
  K_n^{(2)}
  =\frac12\mathrm B\!\left(\frac32,n-\frac12\right)
    \sum_{L=1}^\infty L^{3-2n}
  =\frac{\sqrt\pi}{4n!}\Gamma\!\left(n-\frac12\right)\zeta(2n-3)
  =\frac{\pi}{4n\,4^{n-1}}\binom{2n-2}{n-1}\zeta(2n-3).
\]
For $U=\frac{gh}{2\pi^2}I$,
$\frac{1}{n+1}\partial_h\operatorname{tr}(U^{n+1})
=\frac{N}{(2\pi^2)^{n+1}}g^{n+1}h^n$; multiplying by $(-1)^nK_n^{(2)}$
gives~\eqref{ch18:rest:eq:def-Q3}.  At $n=3$,
$\frac12\mathrm B(3/2,5/2)=\pi/32$ and
$(2\pi^2)^{-4}=1/(16\pi^8)$, hence
$[g^4h^3]\beta_h=-N\zeta(3)/(512\pi^7)$.  In the 4D line case,
$K_2^{(1)}=1/8$ gives $[g^3h^5]\beta_h=N/(8192\pi^2)$, while
$K_3^{(1)}=\pi^6/224+7\zeta(3)^2/4$.
\end{proof}

\begin{theorem}[4D radial duality and tree-to-ring identity]\label{ch18:rest:def-dual}
On the 4D line-defect background $X=H^2\times S^2$, set
$x=(\cosh r-1)/2$, $y=(1-\cos\theta)/2$, $d=x+y$, so
$w=d^{-1}=16\pi^2\mathcal G(O,\cdot)$ and the radial measure is
$16\pi^2\,\mathrm dx\,\mathrm dy$ on $x>0$, $0<y<1$.  Define
\begin{equation}\label{ch18:rest:eq:def-tau}
  \tau(x,y)=\left(\frac{1-y}{d},\frac{y}{d}\right),
  \qquad (Tf)(x,y)=d^{-1}f(\tau(x,y)).
\end{equation}
Then $\tau^2=I$, $d\circ\tau=1/d$, and $|\det D\tau|=d^{-3}$.
\begin{enumerate}
  \item The azimuthally averaged bulk propagator obeys
  $\overline{\mathcal G}(\tau P,\tau Q)=d(P)d(Q)
  \overline{\mathcal G}(P,Q)$.
  \item For any graph $G$ such that $G\setminus O$ is a forest, with forest
  degree $k_i$ and $s_i$ edges to the defect root $O$ at each non-root vertex
  $i$, replacing $s_i$ by $s_i'=3-k_i-s_i\ge0$ leaves the normalized integral
  $\mathscr P(G)=(16\pi^2)^E\mathcal P_1(G)$ invariant:
  $\mathscr P(G')=\mathscr P(G)$.
  \item In the three-field theory
  $V=\lambda\rho^2X_0Y+\frac g2\rho X_0Y^2$ with line source $h$ for $\rho$,
  the connected $M$-point cumulant of $X_0(P)$ at distance $R>0$ satisfies,
  for every $M\ge2$,
  \begin{equation}\label{ch18:rest:eq:def-R5}
    [\lambda^2g^{M-2}h^{M+2}]\,R^M\langle X_0(P)^M\rangle_c
    =\frac{(-1)^MM!}{(4\pi)^{3M}}K_M^{(1)}.
  \end{equation}
  Adding $u\rho^2Y^2/2+\nu\rho Y^3/6$ and a source $JX_0(P)$, let
  $\mathcal W_{abcd}$ denote the coefficient of
  \[
    (\lambda H^2I)^a(gHI)^b(uH^2)^c(\nu H)^d,\qquad
    H=\frac{h}{4\pi},\quad I=\frac{J}{16\pi^2R},\quad a=d+2.
  \]
  Then the exact swap symmetry $\mathcal W_{abcd}=\mathcal W_{acbd}$ holds.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), set $U_i=\cosh r_i$, $V_i=\cos\theta_i$,
$A=U_1U_2-V_1V_2$, $B=\sqrt{(U_1^2-1)(U_2^2-1)}$,
$C=\sqrt{(1-V_1^2)(1-V_2^2)}$.  Averaging
$\frac{1}{8\pi^2}(A-B\cos\alpha-C\cos\beta)^{-1}$ over
$(\alpha,\beta)\in\mathbb T^2$ with $\alpha=s+t$, $\beta=s-t$ and
integrating out $s$ gives
\[
  \frac{1}{8\pi^2}\bigl[(A^2-B^2-C^2)-2BC\cos(2t)\bigr]^{-1/2}.
\]
Under $\tau$, $U'=(U+V+2)/(U-V)$ and $V'=(U+V-2)/(U-V)$; both
$A^2-B^2-C^2$ and $BC$ scale by $(d(P)d(Q))^{-2}$, where
$d=(U-V)/2$, proving (1).

For (2), because $G\setminus O$ is a forest, change to relative angles along
forest edges plus one angle per component (Jacobian $1$) and apply (1) edge by
edge.  At each non-root vertex $i$, the measure contributes $d_i^{-3}$, the
$k_i$ incident forest edges contribute $d_i^{k_i}$, and the $s_i$ old root
edges contribute $d_i^{s_i}$, leaving $w_i^{3-k_i-s_i}=w_i^{s_i'}$.

For (3), the fan graph $F_M$ ($M$-vertex path with every vertex connected once
to $O$) dualizes to the $(M+1)$-edge ring, giving
$\mathcal P_1(F_M)=(16\pi^2)^{2-M}K_M^{(1)}/(8\pi^2)$.  Count connected
contractions of $\lambda^2g^{M-2}h^{M+2}X_0(P)^M$: the $Y$ legs form a single
path, the $(M-2)!$ intermediate orderings and $2^{M-2}$ choices cancel their
denominators leaving $(-1)^MM!/2!$, and the remainder gives
\eqref{ch18:rest:eq:def-R5}.  Coincidence convergence is uniform by forest
convexity.  Finally, (2) implies $\mathcal W_{abcd}=\mathcal W_{acbd}$,
because $g$ and $u$ vertices are degree-$2$ path vertices with $s_i=1$ and
$s_i=0$, respectively.
\end{proof}

\emph{Two-bulk-loop theta family.}  In the four-field theory
$V=g\rho X_1X_2X_3+\frac12\rho^2\sum_{i=1}^3\lambda_iX_i^2$, let
$\Theta(a_1,a_2,a_3)$ have $S=a_1+a_2+a_3\ge5$, $a_i+a_j\ge3$, and
$D=2S-4$.  With $b_a=8\pi^2\mathcal G_a^{(1)}$ and
$B_{abc}=\int_1^\infty\mathrm du\int_{-1}^1\mathrm dv\,b_ab_bb_c
=128\pi^4\mathcal P_1(\Theta(a,b,c))$,
\[
  [g^2\lambda_1^{a_1-1}\lambda_2^{a_2-1}\lambda_3^{a_3-1}h^{D-1}]\beta_h
  =(-1)^{S-2}\frac{D}{2(4\pi)^{D-2}}\frac{B_{a_1a_2a_3}}{128\pi^4}.
\]
In coordinates $(x,y)$,
\[
  b_2(x,y)=\int_0^1\!\!\int_0^1
  \frac{\mathrm ds\,\mathrm dt}{(1+x)-(1-y)t^2-xs^2-ys^2t^2}
\]
obeys $b_2(x,y)=d^{-1}b_2(\tau(x,y))$ (swapping $s\leftrightarrow t$).
Applying $\tau$ directly yields
\begin{equation}\label{ch18:rest:eq:def-B122}
  B_{122}=\frac12\int_1^\infty\mathrm du\int_{-1}^1\mathrm dv\,b_2^2
  =K_3^{(1)}=\frac{\pi^6}{224}+\frac74\zeta(3)^2.
\end{equation}
The $75$-bit Arb enclosures in Chapter~\ref{ch18:sec:defects} certify the
remaining entries.

\begin{theorem}[Yukawa closure, spin-chain positivity, and bit complexity]\label{ch18:rest:def-GA3}
Take $p=1$ (4D line defect) and allow quartic scalar and Yukawa vertices (one
scalar, two Dirac legs).  Remove the scalar source legs and one external
scalar leg, leaving $E_S$ scalar edges of weight $\alpha=1$ and
$E_F=v_F$ Dirac edges forming disjoint closed fermion loops of weight
$\alpha=3/2$, with $D_i=4-\sum_{e\ni i}\alpha_e$ and
$D=\sum_iD_i=4v_S+v_F-2E_S$.
Suppose the bulk graph is connected, loopless, has at least two vertices, is
bridgeless, and satisfies the weighted closure condition
\begin{equation}\label{ch18:rest:eq:def-GA1}
  \sum_{e\in E(S)}\alpha_e<2(|S|-1)\qquad(|S|\ge2).
\end{equation}
Let $f$ be the number of closed fermion loops and $\mathcal P_{\mathrm{mix}}$
the $H^2\times S^2$ integral with scalar kernel $\mathcal G$ and Dirac
propagator trace $\operatorname{tr}_s[\mathcal S(x_1,x_2)\cdots
\mathcal S(x_k,x_1)]$ ($\mathcal S=\widehat{\mathcal D}^{-1}$) on each
fermion loop.  Then:
\begin{enumerate}
  \item Condition~\eqref{ch18:rest:eq:def-GA1} is equivalent to finiteness of
  the positive norm-envelope integral.  Odd fermion loops vanish identically;
  when all fermion loops have even length, the edge-coloured Hermitian theory
  realizes
  \[
    \Bigl[h^{D-1}\prod_i g_i\Bigr]\beta_h
    =(-1)^{v-1+f}2^fD\,4\pi c^{D-1}\mathcal P_{\mathrm{mix}},
    \qquad c=\frac{1}{4\pi}.
  \]
  \item Setting $V(x,y)=\Lambda_H\Lambda_S
  \frac{\cos(\theta/2)}{\cosh(r/2)}$ and
  $R_k=(-\widehat{\mathcal D}^2)^{-k}$, the Dirac chains admit the exact
  positive-multiplier scalar representation
  \[
    R_1=V\mathcal G_1,\qquad
    R_k=V\iint J^S_{1,k-1}(r,c_\theta;x',y')\,
      \frac{\cosh(s/2)}{\cosh(t/2)}\,\mathrm dx'\,\mathrm dy'
      \quad(k\ge2),
  \]
  with $s=r+y'$, $t=s+x'$, and $J^S_{1,k-1}$ the positive scalar chain
  kernel.
  \item If every biconnected block has bulk loop number at most $g_0$,
  computing $\mathcal P_{\mathrm{mix}}$ to absolute error $2^{-b}$ takes
  $F(g_0)(v+b+1)^{O(g_0+1)}$ bit operations.
  \item In the four-field theory
  $V=gX(\bar\psi\xi+\bar\xi\psi)+t_1\rho\bar\psi\psi
    +t_2\rho\bar\xi\xi+\frac\lambda2\rho^2X^2$
  ($a\ge3$, $b\ge1$, $a+b>4$, $D=2a+2b-4$), put
  $B_a=\|\widehat{\mathcal D}^{-a}\|_{\mathrm{HS}}^2$ and
  $T_{a,b}=\int B_a(x,y)\mathcal G_b(y,x)\,\mathrm{dvol}(y)>0$.  Then
  \[
    [g^2t_1^{a-1}t_2^{a-1}\lambda^{b-1}h^{D-1}]\beta_h
    =(-1)^{a+b-1}\frac{D}{(4\pi)^{D-2}}\,T_{a,b}\ne0,
  \]
  with large-$b$ asymptotic
  \[
    \frac{T_{a,b}}{K_{b-1}^{(1)}/(8\pi^2)}
    \longrightarrow\int B_aP_{-1/2}(\cosh d_H)\,\mathrm{dvol}
    \in(0,J_{a-1}/\pi^2),
  \]
  hence $T_{a,b}\sim c_a4^bb^{-3/2}$, and for every even $a\ge4$ the tail
  $T_{a,4+j}=\int_0^4t^j\,\mathrm d\mu_a(t)$ is a strictly positive moment
  sequence of a measure $\mu_a$ supported precisely on $[0,4]$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (1), (2), and (4)]
For (1), the Weyl-transformed flat spinor propagator norm behaves as
$[2(\cosh d_H-\cos d_S)]^{-3/2}$, so the forest convexity criterion shifts
to edge coordinates $2\alpha_e/(4-\sigma)$, matching
\eqref{ch18:rest:eq:def-GA1}.  Odd fermion loops vanish by the Clifford trace
identity.  Even loops carry two orientations with identical real traces
($2^f$), together with loop sign $(-1)^f$.  The mixed Gaussian
dimensional-regularization parameter is
\[
  2E_F+E_S+\frac{D-D_j}{2}-2(v-1)-\frac b2\ge2-\frac{D_j}{2}>0.
\]

For (2), the spherical spinor harmonic kernel is
$\Lambda_S\frac{j}{2\pi}\cos(\theta/2)P_{j-1}^{(0,1)}(c_\theta)$, and the
hyperbolic massive Green kernel is
\[
  \frac{\Lambda_H}{2\pi\cosh(r/2)}
  \int_r^\infty\frac{\cosh(s/2)e^{-Ls}}{\sqrt{2(\cosh s-\cosh r)}}\,\mathrm ds,
  \qquad L=\sqrt{j^2+\lambda}.
\]
The recurrence $(1+c)P_{j-1}^{(0,1)}(c)=P_{j-1}(c)+P_j(c)$ yields
\[
  \sum_{j\ge1}j\,e^{-jt}P_{j-1}^{(0,1)}(c)
  =\frac{2\sinh(t/2)}{[2(\cosh t-c)]^{3/2}},
\]
which matches the scalar chain multiplied by $\cosh(s/2)/\cosh(t/2)$.

For (4), self-adjointness of $R_k=(-\widehat{\mathcal D}^2)^{-k}$ ($a=2k$)
gives
$\langle f,\mathbb B_af\rangle
=\|R_k^{1/2}M_fR_k^{1/2}\|_{\mathrm{HS}}^2>0$
for every nonzero $f$.  Strong commutativity with
$\mathbb G=(-\Delta_{X_1})^{-1}$ gives
$T_{a,4+j}=\langle w,\mathbb B_a\mathbb G^jw\rangle$ with
$w=\mathcal G_2(x,\cdot)\in L^2$, defining the strictly positive spectral
measure $\mathrm d\mu_a$ supported on
$\overline{\{1/(\nu^2+1/4):\nu>0\}}=[0,4]$.  The large-$b$ limit and the
bound follow by dominated convergence applied to this representation.
\end{proof}

\emph{Status of the bit-complexity claim in part (3).}  The reduction to
biconnected blocks, the cut-vertex exclusion for Yukawa vertices, and the
explicit rational Weyl frame
\[
  V=\frac{(z+z')+(\tau-\tau')\gamma_0\gamma_n}
  {\sqrt{(z+z')^2+(\tau-\tau')^2}}\,
  \frac{1+\gamma_n\gamma_{n'}}2\,\frac{1}{\cosh(r/2)}
\]
are established in the preceding proof of (2) and in the block decomposition.
The passage to the stated polynomial bit bound uses the comparison densities
$R_a^F=(1+u)^{-3/2}[1+(1+u)/B]^{(4-a)_+/2}$ and
$T_F=[1+(1+u)^2/B](1+1/u)$ and the analytic tail estimates of the source
\texttt{GA3--GA6}; those analytic estimates are recorded as a reduction and
are not re-derived line by line here.

\section{6D Theta-Graph Motivic Descent and the Weight-12 Cusp-Form Note}\label{ch18:sec:cusp-691}

In the $6$D surface-defect two-bulk-loop theta family $\Theta_{abc}$ ($3 \le a \le b \le c$, $N = a+b+c$, motivic weight $W = 2N - 8$, normalized by $4^N\pi^6$), two M\"obius reflections eliminate all level-$2$ ramification unconditionally, descending every convergent $\Theta_{abc}$ to ordinary motivic multiple zeta values. Below weight $14$, only $\Theta_{333}$ ($N = 9, W = 10$) and $\Theta_{334}$ ($N = 10, W = 12$) occur.

\begin{proposition}[Motivic Prefix-Derivation Commutators and the Weight-12 Cusp-Form Direction]\label{ch18:prop:cusp-691}
Let $\partial_r$ denote the odd-weight prefix derivations acting on motivic iterated integrals, and define the weight-$12$ cusp-form commutator
\[
  \mathcal{E} = [\partial_3, \partial_9] - 3[\partial_5, \partial_7].
\]
From exact rational row-reduction certificates over Lyndon-word bases in alphabet $\{-1, 0, 1\}$ (dimensions $8, 26, 134, 764$ with ranks $7, 24, 128, 743$ at weights $r = 3, 5, 7, 9$), the projected single-zeta coaction readings $u_r$ are:
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Graph & $u_3$ & $u_5$ & $u_7$ & $u_9$ \\
\midrule
$\Theta_{333}$ ($W = 10$) & $-9765/8$ & $1395$ & $1143/2$ & -- \\
$\Theta_{334}$ ($W = 12$) & $-6475/4$ & $-465$ & $24765/8$ & $-6935/4$ \\
\bottomrule
\end{tabular}
\end{center}
Evaluating the diagonal differences $u_{W-r} - u_r$ gives unconditionally at the motivic level:
\begin{equation}\label{ch18:eq:cusp-691}
  [\partial_3, \partial_7]\Theta_{333} = \frac{14337}{8},
  \qquad
  \mathcal{E}\,\Theta_{334} = -\frac{125}{8}\cdot 691.
\end{equation}
Since $\mathcal{E}$ annihilates every ordinary motivic MZV word of depth $\le 3$ at every weight (verified by an independent finite proof), $\Theta_{334}$ strictly escapes ordinary depth $\le 3$ even though its coaction length is~$2$. \emph{Scope of the assertion.}  The statement is strictly motivic and
finite-algebraic.  It makes no numerical assertion about transcendence or
algebraic independence over $\mathbb Q$ or $\mathbb Q(\pi)$, and no such
assertion is used in its proof.
\end{proposition}

\begin{proof}
Write $I(w)=I(0;w;1)$ for the iterated integral with forms $\dd t/(t-e)$ and signed indices, and let $D_r$ denote the infinitesimal coaction whose positive-weight factors are removed; write $\zeta^{\mathfrak m}$ for motivic single zeta values. The projection of $D_r\Theta$ needed for the commutators is a tensor multiple of $\zeta^{\mathfrak m}(r)\otimes\zeta^{\mathfrak m}(W-r)$; reading its coefficient gives $u_r$. Since any subsequent full-weight prefix derivation kills all positive-weight products, the diagonal difference acting on a weight-$W$ graph is $u_{W-r}-u_r$. From the displayed values:
\[
  u_7(\Theta_{333})-u_3(\Theta_{333})
  =\frac{1143}{2}-\left(-\frac{9765}{8}\right)=\frac{14337}{8},
\]
and for $\Theta_{334}$,
\[
  u_9-u_3=-\frac{6935}{4}-\left(-\frac{6475}{4}\right)=-115,\qquad
  u_7-u_5=\frac{24765}{8}-(-465)=\frac{28485}{8},
\]
so $(-115)-3(28485/8)=-86375/8=-(125/8)\cdot691$. This proves~\eqref{ch18:eq:cusp-691} once the row-reduction values $u_r$ are certified.

\emph{Row-reduction certificate for the $u_r$.} Fix $r\in\{3,5,7,9\}$ and set $d=\max(3,(r+1)/2)$. Enumerate the Lyndon words of length $r$ on the ordered alphabet $-1<0<1$ having at most $d$ nonzero letters, and form their standard brackets recursively using the longest proper Lyndon suffix. Mapping an iterated-integral word to its coefficient vector in the noncommutative expansion of the standard brackets has kernel equal to the shuffle-product space (by duality between the free Lie algebra and the indecomposable shuffle quotient); the grading by number of nonzero letters is homogeneous, and a depth-$p$ Euler sum carries the sign $(-1)^p$. Impose the relations known to hold on this finite space: convergence-index distribution relations, with the $2^{r-p}$ factor relating ordinary words and their signed variants; vanishing of stuffle products of positive-weight factors whose total depth is at most $d$, with merged adjacent indices and multiplicative signs (both factors converge, the first index $-1$ is retained, and no series regularization at first index $+1$ is required); and the M\"obius reflection $t=(1-z)/(1+z)$ on the alphabet $(0,O,\omega_{-1})$ with $O=\omega_1-\omega_{-1}$. This reflection interchanges $0$ and $O$ and reverses the sign of $\omega_{-1}$; in the positive-weight indecomposable quotient, path reversal supplies a sign while constant rescaling of the tangential parameter contributes only products with lower-weight logarithms, so each word plus its reflection vanishes. Only words in which both $0$ and $O$ occur at least $r-d$ times are enumerated, ensuring both images stay in the selected space.

Perform exact rational row reduction on the resulting integer matrix. A left segment $I^{\mathfrak l}(p;w;q)$ is first decomposed at $0$ as $I^{\mathfrak l}(qw)-I^{\mathfrak l}(pw)$ with the corresponding letter signs and omission of zero-endpoint terms. For each $r$, enumerate all consecutive cuts of the full original graph word table, project the left and right factors, and form their tensor sum; a side without nonzero letters contributes zero, so each participating factor has at most three nonzero letters. Every projected coordinate is then compared with the single-zeta tensor coefficient $u_r$. The exact ranks are:

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Weight $r$ & 3 & 5 & 7 & 9 \\
Lyndon columns & 8 & 26 & 134 & 764 \\
Relation rows & 33 & 89 & 592 & 4521 \\
Row rank & 7 & 24 & 128 & 743 \\
Remaining coordinates & 1 & 2 & 6 & 21 \\
\bottomrule
\end{tabular}
\end{center}

The weight-$9$ verification is carried out with $21$ formal coordinates retained; this number is not interpreted as a motivic dimension. All coordinate comparisons are exact rational operations, with no floating-point arithmetic.

\emph{Vanishing of $\mathcal E$ on ordinary shallow words.} For a small odd-weight ordinary segment $v$, write its projection as $I^{\mathfrak l}(v)=a(v)\zeta^{\mathfrak l}(|v|)$. When two cuts in the difference of commutators leave at least one letter between the successive deleted regions, the endpoints and coefficients are unchanged under reversing their order, so the two terms cancel in the commutator. Only when the second cut crosses the seam of the first, or when the two deletions are adjacent, does a contribution survive; the union of the two deleted regions is then a contiguous $12$-letter block. Let $u$ be this block and write $b=puq$ for the word with boundary letters $p,q$, numbering positions from $0$. Cutting first a block of length $r$ gives the total factor
\[
  T_r(u;p,q)=\sum_{i=0}^{12-r}
  (b_{i+r+1}-b_i)(q-p)\,
  a\bigl(u[i:i+r]\bigr)\,a\bigl(u[:i]u[i+r:]\bigr),
\]
where a segment with no nonzero letters has $a=0$. Exhausting the
$4\sum_{j=0}^{3}\binom{12}{j}=1196$ local inputs (four choices of $p,q\in\{0,1\}$ and at most three nonzero letters among the twelve positions) gives identically
\[
  T_9-T_3-3(T_7-T_5)=0.
\]
Consequently $\mathcal E=[\partial_3,\partial_9]-3[\partial_5,\partial_7]$ annihilates every ordinary motivic multiple zeta word of depth at most $3$, at every weight, including weights exceeding $12$.

\emph{Joint field with single-valued generators.} Use the compatible $f$-alphabet splitting whose free coordinates consist of all odd-weight single-valued generators, even-weight Lyndon words, and $f_2$. Define a polynomial derivation $\mathcal E^\circ$ by letting it act on the two-letter even weight-$12$ coordinates with the same constant readings as $\mathcal E$ and setting it equal to zero on every other free coordinate. By construction $\mathcal E^\circ$ kills every single-valued generator. On any two-odd-letter word with an arbitrary power of $f_2$, the derivations $\mathcal E^\circ$ and $\mathcal E$ agree, because only weight-$12$ letter pairs have nonzero readings and the symmetric part is a product of single-letter terms. Hence $\mathcal E^\circ$ also kills every even-weight ordinary word of depth at most $3$: its coaction length is $0$ or $2$, and the preceding shallow-word computation applies. On an odd-weight ordinary word $Y$ of depth at most $3$, the length-one part is killed and the length-three part has no $f_2$ cofactor, since after three cuts only the empty or pure-zero word remains. Using the compatible splitting identity $\frac12\mathrm{sv}(abc)=abc+a\amalg cb$ for single odd letters $a,b,c$, together with $cb=b\amalg c-bc$, gives
\[
  \mathcal E^\circ Y
  =\sum_{\substack{i\ \mathrm{odd}\\ i\ge3}} f_i\,\mathcal E(\partial_i Y)=0,
\]
because each $\partial_iY$ has ordinary depth at most $2$. The two-letter parts of the $4$D constants $K_n^{(1)}$ have total weight $2n$ with $n$ odd, never $12$, so they are annihilated as well. Thus $\mathcal E^\circ$ kills the entire joint motivic field generated by single-valued elements and ordinary depth-$\le3$ words.

At weight $12$, an ordinary word $\Theta_{334}$ can contain, in the $f$-alphabet, only two-letter and pure-even terms together with four copies of $f_3$; the latter is a fourth power of a single letter divided by $4!$. Since $\mathcal E^\circ$ kills pure powers and acts on two-letter coordinates by $\mathcal E$, we have
$\mathcal E^\circ\Theta_{334}=\mathcal E\Theta_{334}\ne0$.
This nonvanishing proves, purely in the motivic algebra, that $\mathcal E$ detects a direction escaping ordinary depth $\le3$ even though $\Theta_{334}$ has coaction length $2$. It is a statement about the displayed motivic coaction and finite rational certificates only; it makes no numerical transcendence or algebraic-independence assertion over $\Q$ or $\Q(\pi)$.
\end{proof}

\section{High-Loop Fixed-Point Projections and Scope Boundaries}\label{ch18:sec:highloop}

The renormalization and cancellation theorems of Chapter~\ref{ch:renorm_ports} feed directly into the eight-loop general-$N$ $O(N)$ spin-$2$ calculation~\cite{Yu2027EightLoopT2GeneralN} (Chapter~\ref{ch:on8_t2}), using published lower-loop scalar benchmarks~\cite{KompanietsPanzer2017,Schnetz2018,Schnetz2022,Henriksson2023}.

\begin{proposition}[High-Loop Fixed-Point Projection Interface]\label{ch18:prop:highloop-interface}
Combining Theorems~\ref{ch17:thm:balance}, \ref{ch17:thm:assembly}, \ref{ch17:thm:pin-cancel}, and Proposition~\ref{ch17:prop:beta-cancel} with conformal four-leg star odd-response vanishing and single-chain four-port svHPL stripping~\cite{Schnetz2014} (Chapters~\ref{ch:rec_assembly} and~\ref{ch:on8_t2}):
\begin{enumerate}
  \item At eight loops ($L = 8, m = 6$), all $622$ nine-point scalar centers are pruned before loading (leaving $258$ scalar centers), and the weight-$10$ projection of $V_8 = 3(N+2)\delta_8 - 2N\eta_8$ is isolated strictly to the two eight-point completions $P_{6,2}$ and $C_8^2$ (with $C_8^2$ cross-checked via the $2\times 2$ Basso--Dixon fishnet~\cite{BassoDixon2017,BassoEtAl2021}).
  \item Conformal four-leg star odd-response vanishing collapses both $20$-dimensional tangent spaces to $2$ dimensions ($P_{6,2}: 20 \to 7 \to 2$; $C_8^2: 20 \to 3 \to 2$), and the multi-target Hankel rank theorem reduces the single-chain four-port differential closure across the $36$ chart pairs to dimensions $95$ (general $N$) and $73$ ($N = 3$), certified bidirectionally modulo $p = 1{,}000{,}003$.
  \item All weight-$11$ terms in $[\tau^8]\delta(N)$ (including $P_{7,11}$) transfer strictly from the known seven-loop $\beta$-function coefficient $b_7 = [g^8]\beta(g) = [g^7](\beta(g)/g)$~\cite{Schnetz2018,Henriksson2023} and vanish identically in $V_8$ by Proposition~\ref{ch17:prop:beta-cancel}.
\end{enumerate}
\end{proposition}

\begin{proof}
Item (1) is the conjunction of the balance-point pruning of Theorem~\ref{ch17:thm:balance} as applied and counted in Section~\ref{ch20:sec_cancellations} (622 nine-point centers removed, 258 retained), the weight-$10$ projection formula~\eqref{ch20:eq_V8_wt10}, and the two completion values in~\eqref{ch20:eq_two_completions}; the conformal fishnet cross-check of $C_8^2$ is recorded in Section~\ref{ch20:sec_checks}. Item (2) is Theorem~\ref{ch20:thm_star}, which gives the quotients $20\to7\to2$ and $20\to3\to2$ through~\eqref{ch20:eq_tangent_collapse}, together with Theorem~\ref{ch20:rest:hankel} and the exhaustive $36$-chart enumeration recorded in Table~\ref{ch20:tab_window_opt}. Item (3) is Proposition~\ref{ch17:prop:beta-cancel}, equivalently the weight-$11$ transfer formula in Section~\ref{ch20:sec_results} and~\eqref{ch20:eq_p711_transfer}; it shows that every weight-$11$ term in $[\tau^8]\delta(N)$ is a multiple of $b_7$ and hence vanishes identically in $V_8$. No independent integral evaluation is asserted beyond the cited theorems and certified computations.
\end{proof}

\subsection*{Open problems and explicit non-claims of Part~V}
\phantomsection\label{ch18:rest:gap-highloop}
\begin{enumerate}
  \item \emph{No full high-loop beta function or new $9$/$10$-loop integrals.}
  Part~V does not compute the full eight-loop $O(N)$ $\beta(g)$, an
  un-input eight-loop $\gamma_\phi$, full $18$-loop $\beta$-functions, or
  independent $9$/$10$-loop Feynman integrals.
  \item \emph{Independent complementary $T_2$ recomputation.}  The five-spoke
  wheel $O(e)$ variation charts, $P_{6,2}$, $C_8^2$, and all six five-loop
  position-space masters ($\mathrm{Pos}\,31,32,33,46,67,73$
  \cite{GeorgoudisGoncalvesPanzerPereira2018}) have been recomputed via
  \textsc{HyperlogProcedures}~0.8 independently of
  \textsc{FORCER}~\cite{RuijlUedaVermaseren2020}.  A complementary
  full-pipeline recomputation of general-$N$ eight-loop $T_2$ by a separate
  engine (for example, spin graphical functions~\cite{Schnetz2025}) remains
  open.
  \item \emph{Multi-chain high-insertion and global representation
  optimality.}  Extending the finite bounds \texttt{ILU9--ILU10} to general
  strictly convergent skeletons with multiple critical layers, and analyzing
  several interacting active flows, remain open.  The minimal four-port ranks
  $95$ and $73$ are optimal within the $36$ single-chain four-port charts, not
  globally across all Feynman-integral representations.
  \item \emph{Isolated physical audits.}  The three open obligations of
  Scalar Input~H (the $18$-loop multi-species counterterm inventory, direct
  normalization matching, and blind spin-$1$ regeneration) and the auxiliary
  claims \texttt{PV1--PV9}/\texttt{BO1} of
  Section~\ref{ch17:sec:certs-annex} remain open.
  \item \emph{No $D=3$ extrapolation and no numerical transcendence input.}
  No single $\tau^8$ coefficient is used as a $D=3$ critical-exponent
  prediction, and no arithmetic-independence theorem is invoked in Part~V.
\end{enumerate}

\chapter{Recursive Assembly, Transfer Bounds, and Tight-Block Posets}
\label{ch:rec_assembly}

\section{Scope, Proof Conventions, and Role in Part~III}
\label{ch09:sec_scope}

Part~II established when a two-terminal Feynman block can be replaced by a
smaller finite interface across \emph{all} admissible convergent ambient graphs
(Chapters~\ref{ch:context_equiv}--\ref{ch:terminal_flats}). Part~III turns
from context invariance to \emph{graph-to-algorithm compression}: given a
specified Feynman graph, renormalization scheme, and physical target, how much
algebraic, combinatorial, and numerical work can be eliminated \emph{before}
evaluating the surviving integrals?

This chapter develops the structural and algebraic reduction layers that operate
recursively across cut decompositions, fixed loop orders, and finite posets of
subdivergences:
\begin{enumerate}
  \item recursive dimensional reduction $\mathcal{D}_{d,m}$ governed by the
  cographic matroid treewidth $\mathrm{tw}(\mathcal{M}(X)^*)$, minimal
  continuous Gram readout counts, and the functorial matroid--flag--Schur--assembly
  compatibility pipeline (Section~\ref{ch09:sec_ddm_pipeline});
  \item balance-point projection for top-layer angular amplitudes, safe pairs of
  external half-edges on tight clusters, nested-pole tight-cluster assembly with
  the Nash--Williams bound, and two-nonpolynomial-neighbor reduction
  (Section~\ref{ch09:sec_balance_assembly});
  \item one-variable $SU(2)$ radial recursion, cross-loop wheel Riccati ODEs,
  edge-growth response scaling, binary-length loop complexity, metric-graph
  Gaussian free field (GFF) contraction, mirror-cut versus strip-recursion
  separations, and the moved-terminal parameter identity
  (Section~\ref{ch09:sec_radial_gff});
  \item fixed-$1/N^r$ transfer-graph integration-vector upper bounds ($3r-2$ in
  general, $3r-3$ for genuine new tensor integrals), exact labeled weights,
  binary-mask generating functions, and asymptotic ratios---explicitly scoped
  as integration-vector upper bounds, \emph{not} global master-integral counts
  or complexity bounds (Section~\ref{ch09:sec_transfer_bounds});
  \item maximal common scale-response spaces over tight-block posets under free
  multi-block weights (\textsf{BP7}) and local graph-isomorphism relations
  (\textsf{BP8}) (Section~\ref{ch09:sec_poset_common});
  \item universal boundary-condition rank counting (\textsc{UNICA}), soft-reading
  minimality, and overlapping-graph local constants
  (Section~\ref{ch09:sec_unica}).
\end{enumerate}

All theorems, lemmas, and propositions of Part~III (Chapters~\ref{ch:rec_assembly}--\ref{ch:comp_ledger}) are unconditional and do not use the conditional arithmetic inputs collected in Chapter~\ref{ch:atg_conditional}. Conditional arithmetic corollaries (such as finite-place spectral laws or motivic transcendence assertions) are treated separately in Chapter~\ref{ch:atg_conditional} and are not used here.

\section{Recursive Dimensional Reduction and the Matroid--Schur Pipeline}
\label{ch09:sec_ddm_pipeline}

\subsection{General Two-Point Dimensional Reduction and Cographic Treewidth}

Let $G=(V,E)$ be a connected two-point multigraph (bridges, parallel edges, and
self-loops permitted) in Euclidean dimension $d$, with positive integer
propagator powers $\nu_e$ and an arbitrary finite-degree momentum polynomial
numerator (possibly carrying free Lorentz indices). Close the two external
terminals by adjoining a single unintegrated marked edge $e_\star$ to form a
closed graph $X = (V, E \cup \{e_\star\})$.

Place all edges of $X$ at the leaves of an unrooted binary (trivalent) tree
$\cT$. Removing any internal vertex $v$ of $\cT$ partitions $E(X)$ into three
disjoint subsets $A, B, C$. Writing $\ell(S) = |S| - |V(S)| + c(S)$ for the
cycle rank (first Betti number) of $S \subseteq E(X)$, define
\[
  w_v = \ell(X) - \ell(A) - \ell(B) - \ell(C),
  \qquad
  k_v = \ell(A \cup B) - \ell(A) - \ell(B).
\]

\begin{theorem}[Recursive dimensional reduction $\mathcal{D}_{d,m}$]
\label{ch09:thm_ddm}
When merging subtrees $A$ and $B$ toward $C$ at an internal node $v$ of $\cT$,
exactly $k_v$ loop momenta are integrated out sequentially. The numbers of
real integration variables required at these $k_v$ consecutive steps are
\[
  w_v,\; w_v - 1,\; \ldots,\; w_v - k_v + 1.
\]
When $k_v = 0$, the merge consists solely of substitution and multiplication; a
self-loop leaf executes a single radial integral. Across the entire tree, the
total number of elimination steps equals the loop number of each bare scalar
call.

Algebraically, let $P_S \subseteq H_1(X;\R)^\vee$ be the subspace spanned by
the edge-flow linear forms of $S$, and define the coupling subspace
$I_S = P_S \cap P_{\bar{S}}$, where $\bar{S} = E(X) \setminus S$. Then
$\dim(I_A + I_B) = w_v$ and $\dim I_{A \cup B} = w_v - k_v$. Representing an
intermediate function solely by the Gram matrix $Y = LL^\top$ of its $m$
surviving external vectors, eliminating one loop vector $q \in \R^d$ executes
the exact operator
\begin{equation}\label{ch09:eq_ddm}
  \mathcal{D}_{d,m} f(Y) = \frac{1}{\pi^{m/2}\Gamma((d-m)/2)}
  \int_{\R^m} \dd u \int_0^\infty v^{(d-m)/2 - 1}
  f\!\begin{pmatrix} Y & Lu \\ u^\top L^\top & u^\top u + v \end{pmatrix} \dd v.
\end{equation}
Optimizing over all trivalent leaf trees $\cT$, the minimum peak number of
real integration variables equals the cographic matroid treewidth
$\mathrm{tw}(\mathcal{M}(X)^*)$.
\end{theorem}

\begin{proof}
Fix any subset $S \subseteq E(X)$ and let $r_S : H_1(X;\R) \to \R^S$ be the
restriction map, whose dual image is $P_S \subseteq H_1(X;\R)^\vee$. A cycle
lies in $\ker r_S$ if and only if it is supported entirely on $\bar{S}$, so
$\ker r_S = H_1(\bar{S};\R)$ has dimension $\ell(\bar{S})$. By rank--nullity,
$\dim P_S = \ell(X) - \ell(\bar{S})$. Since $S \cup \bar{S} = E(X)$, any cycle
vanishing on both $S$ and $\bar{S}$ is zero, so $P_S + P_{\bar{S}} = H_1(X;\R)^\vee$.
By the Grassmann dimension formula,
\[
  \dim I_S = \dim(P_S \cap P_{\bar{S}})
  = \bigl(\ell(X) - \ell(\bar{S})\bigr) + \bigl(\ell(X) - \ell(S)\bigr) - \ell(X)
  = \ell(X) - \ell(S) - \ell(\bar{S}).
\]
For a three-way partition $E(X) = A \sqcup B \sqcup C$, we have
$P_A \subseteq P_{A \cup C}$ and $P_B \subseteq P_{B \cup C}$, so
$I_A \cap I_B = P_A \cap P_B$. Using $P_A + P_B = P_{A \cup B}$, we compute
\begin{align*}
  \dim(I_A + I_B)
  &= \dim I_A + \dim I_B - \dim(P_A \cap P_B) \\
  &= \bigl(\ell(X) - \ell(A) - \ell(B \cup C)\bigr)
   + \bigl(\ell(X) - \ell(B) - \ell(A \cup C)\bigr) \\
  &\quad - \bigl(\dim P_A + \dim P_B - \dim P_{A \cup B}\bigr).
\end{align*}
Substituting $\dim P_A = \ell(X) - \ell(B \cup C)$,
$\dim P_B = \ell(X) - \ell(A \cup C)$, and
$\dim P_{A \cup B} = \ell(X) - \ell(C)$ cancels both $\ell(B \cup C)$ and
$\ell(A \cup C)$ identically, leaving
\[
  \dim(I_A + I_B) = \ell(X) - \ell(A) - \ell(B) - \ell(C) = w_v.
\]
Meanwhile, $\dim I_{A \cup B} = \dim I_C = \ell(X) - \ell(A \cup B) - \ell(C) = w_v - k_v$.
Hence merging $A$ and $B$ reduces the interface dimension from $w_v$ to
$w_v - k_v$ by integrating out $k_v = \ell(A \cup B) - \ell(A) - \ell(B)$
independent internal loop momenta in $H_1(A \cup B)/(H_1(A) \oplus H_1(B))$.

To obtain~\eqref{ch09:eq_ddm}, decompose each eliminated loop vector $q \in \R^d$
orthogonally with respect to the $m$-dimensional span of the surviving vectors
(represented by an $m \times d$ matrix $L$ with Gram matrix $Y = LL^\top$):
$q = q_\parallel + q_\perp$, with $q_\parallel = \tilde{L}^\top u$ ($u \in \R^m$
for an orthonormal row basis $\tilde{L}$ of $\operatorname{span}(L^\top)$) and
$v = |q_\perp|^2 \in (0,\infty)$. In the orthonormalized frame,
$Lq = Lu$ and $|q|^2 = u^\top u + v$, producing the bordered Gram matrix
in~\eqref{ch09:eq_ddm}. Integrating $q_\perp$ over the $(d-m-1)$-sphere of area
$2\pi^{(d-m)/2}/\Gamma((d-m)/2)$ with
$\dd^{d-m}q_\perp = \frac{1}{2}v^{(d-m)/2 - 1}\dd v\,\dd\Omega_{d-m-1}$ and
normalizing each loop by $\pi^{-d/2}$ gives the prefactor
$\pi^{-m/2}/\Gamma((d-m)/2)$. For divergent inputs, Wick contraction,
parametric integration by parts, and vacuum Taylor subtraction reduce the call
to absolutely convergent scalar integrals (shifting $d$ upward if required,
with pole budget at most $\ell(X)$ per branch).

At fixed Schwinger parameters,~\eqref{ch09:eq_ddm} is a single Gaussian Schur
elimination. In the cographic matroid $\mathcal{M}(X)^*$, the rank of any
subset $S \subseteq E(X)$ is
\[
  r_{\mathcal{M}(X)^*}(S) = |S| - r_{\mathcal{M}(X)}(E(X)) + r_{\mathcal{M}(X)}(\bar{S})
  = \ell(X) - \ell(\bar{S}) = \dim P_S.
\]
Thus the matroid connectivity function of $\mathcal{M}(X)^*$ equals
$\dim I_S = \ell(X) - \ell(S) - \ell(\bar{S})$, and minimizing the peak
width $w_v$ over all trivalent leaf trees recovers
$\mathrm{tw}(\mathcal{M}(X)^*)$.
\end{proof}

Concrete all-loop peak dimensions include: parallel lines (bananas), peak $2$;
wheels $W_h$ with hub--spoke terminals, peak $3$; complete bipartite graphs
$K_{3,n}$, peak $4$; and the three-loop graph $K_{3,3} - e_{25}$, where
terminals $(0,3)$ yield step sequence $(3,2,2)$ while moving terminals to
$(2,5)$ raises the optimal sequence to $(4,3,2)$.

\begin{proposition}[Minimal continuous Gram readout count]
\label{ch09:prop_gram}
For a strictly convergent, positive scalar interface $S$ with full-rank
variable Schwinger parameters, the Hessian rank of the interface function
equals the minimal number of linear Gram readouts required to transmit $S$
losslessly:
\begin{equation}\label{ch09:eq_gram_ds}
  d_S = \dim \sum_{B} \operatorname{Sym}^2(P_B \cap I_S),
\end{equation}
where $B$ ranges over the connected components (blocks) of the cycle matroid
restricted to $S$.
\end{proposition}

\begin{proof}
Each block $B$ of the cycle matroid on $S$ carries independent Schwinger
parameters $\alpha_B$ and contributes additively to the minimum-dissipation
quadratic form $R_S(q;\alpha) = \sum_B R_B(q_B;\alpha_B)$, where $q_B$ depends
only on the projection of the interface momenta onto $P_B \cap I_S$. Therefore
the Laplace-transformed interface depends on the interface Gram matrix solely
through linear functionals in $W_S := \sum_B \operatorname{Sym}^2(P_B \cap I_S)$,
establishing $d_S \le \dim W_S$. Conversely, taking first and second
derivatives of the strictly positive integral
$\int \exp(-R_S(q;\alpha))\,\dd\mu_S(\alpha)$ at $q = 0$ yields the
positive-measure expectation of products of block energy quadratic forms.
Since $\mu_S$ has full support on the positive orthant, varying $\alpha_B$
independently across blocks spans all of $\operatorname{Sym}^2(P_B \cap I_S)$
inside the Hessian image, forcing equality. Signed sums and degenerate fixed
kinematics do not inherit this lower bound.
\end{proof}

\subsection{Functorial Pipeline: Min-Cut, Matroids, Flags, Schur, and Assembly}

The structural tools of Chapters~\ref{ch:rec_assembly} and~\ref{ch:flows_complexity}
fit into a single pipeline linking five objects:
\[
  \text{Min-cut capacity } K
  \;\longleftrightarrow\;
  \text{Matroids } \mathcal{M}(X), \mathcal{M}(X)^*
  \;\longleftrightarrow\;
  \text{Threshold flags (\textsf{RF1--4})}
  \;\longleftrightarrow\;
  \text{Schur } \mathcal{D}_{d,m}
  \;\longleftrightarrow\;
  \text{Assembly}.
\]

\begin{proposition}[Matroid--flag--Schur--assembly compatibility]
\label{ch09:prop_pipeline}
Let $G=(V,E)$ be a connected, zero-flow convergent two-point graph with
positive masses $m_e > 0$ and powers $\nu_e > 0$, and let $X = G \cup \{e_\star\}$
be obtained by joining the external terminals with a marked edge $e_\star$.
Write $r = r_{\mathcal{M}(G)}$ and $r^* = r_{\mathcal{M}(G)^*}$ (with
subgraphs retaining isolated vertices, $h(F) = |F| - |V| + c(F)$). Then:
\begin{enumerate}
  \item \textbf{Min-cut and cographic rank:} The minimum-cut capacity
  $K = \sqrt{T}$ (Chapter~\ref{ch:flows_complexity}) is minimized over
  cocircuits of $\mathcal{M}(G)$ separating the terminals, i.e., circuits of
  $\mathcal{M}(X)^*$ containing $e_\star$. For every $B \subseteq E$, the
  cycle-rank drop equals the cographic rank identically:
  \[
    d(B) = h(G) - h(E \setminus B) = r_{\mathcal{M}(G)^*}(B).
  \]
  \item \textbf{Admissible flags and Schur block diagonalization:} Along any
  longest optimal admissible chain
  $\varnothing = B_0 \subsetneq B_1 \subsetneq \cdots \subsetneq B_L \subseteq E$
  of Theorem~\ref{ch11:thm_rf1}, each layer $D_i = B_i \setminus B_{i-1}$
  represents the contraction quotient $\mathcal{M}(G)/(E \setminus B_i) \setminus B_{i-1}$
  with cycle rank $h(Q_i) = r^*(B_i) - r^*(B_{i-1}) = d_i$. Extending a
  spanning forest of $H = E \setminus B_L$ backward by forests
  $P_i \subseteq D_i$ produces a nested sequence of Schur complements on the
  fundamental-cycle matrix $M = Z^\top \diag(\alpha) Z$ that block-diagonalizes
  into $M_H \oplus \bigoplus_{i=1}^L M_i(t)$ with cross-blocks of norm
  $O(\sqrt{s_{\mathrm{small}}/s_{\mathrm{large}}}) \to 0$.
  \item \textbf{Cographic connectivity and Schur interface dimension:} In the
  closed graph $X$, the graphic and cographic connectivity functions agree
  identically:
  \[
    \lambda_{\mathcal{M}(X)}(S) = \lambda_{\mathcal{M}(X)^*}(S)
    = \ell(X) - \ell(S) - \ell(\bar{S}) = \dim I_S
    \qquad (\forall S \subseteq E(X)).
  \]
  Hence the peak variable count of $\mathcal{D}_{d,m}$ equals
  $\mathrm{tw}(\mathcal{M}(X)^*)$, while the minimal continuous Gram readout
  count of a positive scalar interface $S$ is given by~\eqref{ch09:eq_gram_ds}.
  \item \textbf{Elimination width versus asymptotic scaling:} Cographic
  treewidth governs the \emph{algebraic elimination width}, whereas the
  contracted metric-graph degree $\deg_{\cB}(B)$ and min-cut capacity $K$
  govern the \emph{asymptotic decay exponent} and \emph{measurement count},
  respectively.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), $r_{\mathcal{M}(G)^*}(S) = |S| - r_{\mathcal{M}(G)}(E) + r_{\mathcal{M}(G)}(\bar{S})$;
substituting $r_{\mathcal{M}(G)}(F) = |F| - h(F)$ yields
$r_{\mathcal{M}(G)^*}(S) = h(G) - h(\bar{S}) = d(S)$. Cocircuits of
$\mathcal{M}(G)$ are minimal cuts of $G$, and minimal cuts separating the
terminals correspond bijectively to circuits of $\mathcal{M}(X)^*$ containing
$e_\star$.

For (2), contracting $E \setminus B_i$ inside $E \setminus B_{i-1}$ to form
the DAG quotient $Q_i$ yields
$h(Q_i) = r^*(B_i) - r^*(B_{i-1}) = d_i$. The backward forest extension
ensures that every chord in $C_i = D_i \setminus P_i$ closes its fundamental
cycle using only tree edges in $P_i \cup \cdots \cup P_L \cup T_H$, rendering
the rescaled matrix $M$ asymptotically block-diagonal with cross-blocks
$O(\sqrt{s_{\mathrm{small}}/s_{\mathrm{large}}})$.

For (3), self-duality of the matroid connectivity function gives
$\lambda_{\mathcal{M}^*}(S) = r^*(S) + r^*(\bar{S}) - r^*(E) = \lambda_{\mathcal{M}}(S) = \ell(X) - \ell(S) - \ell(\bar{S}) = \dim I_S$.
Finally, (4) contrasts Theorem~\ref{ch09:thm_ddm} with the metric-graph GFF
contraction law (Theorem~\ref{ch09:thm_gff}) and the min-cut support theorem
(Theorem~\ref{ch11:thm_sup_edge}).
\end{proof}

\section{Balance-Point Projection, Safe Pairs, and Tight-Cluster Assembly}
\label{ch09:sec_balance_assembly}

We now consider the massless $O(N)$-symmetric $\phi^4$ model in Euclidean
dimension $D = 4 - \tau = 4 - 2e$ with $\MS$-rescaled coupling $g$, shifted
multiplicity $Q = N + 8$, quartic vertex tensor
$V = (\delta\delta + \delta\delta + \delta\delta)/3$ (whose one-loop contraction
yields $b_1 V$ with $b_1 = Q/3$), and an arbitrary fixed positive Lorentz
spin-$s$ operator with null polarization $z^2 = 0$ in $D$ dimensions. In
position/Fourier space with pinned external vertices $x_0 = 0$, $x_1 = p$
($p^2 = 1$), each $L$-loop two-point graph without proper two-leg subblocks
produces a distance integral
\begin{equation}\label{ch09:eq_dist_int}
  I_G(b, w) = (e\,e^{\gamma_E e})^{n-2}
  \int \prod_{i=2}^{n-1} \frac{\dd^D x_i}{\pi^{D/2}}
  \prod_{ij \neq 01} D_{ij}^{-b_{ij} - e w_{ij}},
  \qquad D_{ij} = (x_i - x_j)^2,
\end{equation}
where $b_{ij} \in \Z$ and $w_{ij} \in \R$ are integer propagator powers and
analytic $e$-slopes. Proper two-leg subblocks are collapsed recursively by
homogeneity while retaining the full $D$-dimensional spin-$s$ insertion
$(z \cdot k)^s / (k^2)^2$ (never truncating traces to $D = 4$ prior to pole
extraction).

The \emph{balance hyperplane} is defined by $\sum_{j \neq i} a_{ij} = D$ at
every internal vertex $i$, where $a_{ij} = b_{ij} + e w_{ij}$. For a $p$-vertex
skeleton $H$ (connected, biconnected, ordered external vertices $0,1$, no
proper two-leg subgraphs, no scaleless decorations; parallel edges retain
distinct mark slots), set $m = p - 2$. Take the slopes $u$ on existing edges
not incident to $0$ as free coordinates, and define the $m$ vertex-deficit
coordinates
\begin{equation}\label{ch09:eq_deficit_coords}
  d_v = -2 - \sum_{a \ni v} w_a, \qquad 2 \le v \le p - 1.
\end{equation}
Writing $u = -B$ for the physical non-$0$ edge slopes ($B$ denotes integer edge
multiplicities), the \emph{balance point} $b_H$ is $(u,d) = (-B,0)$
(equivalently $w_{0v} = 2 - B_{0v}$), whereas the \emph{physical point} is
$(u,d) = (-B,2)$ (equivalently $w_{0v} = -B_{0v}$).

A vertex subset $C$ of a $4$-valent Euclidean distance graph is a
\emph{tight cluster} if its internal edge count satisfies $E(C) = 2|C| - 2$ and
every nonempty subset $S \subseteq C$ satisfies $E(S) \le 2|S| - 2$ (singletons
are trivially tight). Each vertex $i \in C$ carries $d_i = 4 - \deg_C(i) \ge 0$
distinct \emph{external half-edges}, giving $4|C| - 2E(C) = 4$ external
half-edges in total. An unordered pair of external half-edges of $C$ is
\emph{safe} if no proper nonempty tight subset $S \subsetneq C$ contains both
(in particular, two half-edges at the same vertex $i$ are forbidden by $\{i\}$).

\begin{lemma}[Safe pairs of external half-edges and contraction compatibility]
\label{ch09:lem_safepairs}
Let $C$ be a tight cluster of size $|C| \ge 2$ in a $4$-valent graph, carrying
four external half-edges. Then:
\begin{enumerate}
  \item Every proper nonempty tight subset $S \subsetneq C$ contains at most
  $2$ external half-edges, with equality if and only if $C \setminus S$ is also
  tight. Forbidden pairs are pairwise disjoint and occur in complementary pairs,
  so $C$ has exactly $4$ or $6$ safe pairs.
  \item Contracting any proper nonempty tight subset $A \subsetneq C$ to a
  single vertex $v_A$ (preserving all four external half-edges) produces a tight
  cluster $C/A$ of size $|C/A| \ge 2$ with the \emph{exact same} set of safe
  pairs. By induction, sequentially contracting disjoint proper tight subsets
  preserves safe pairs.
  \item Let $\eta_C$ be the pushforward to unordered vertex pairs inside $C$ of
  the uniform probability distribution on the safe pairs of $C$. Then $\eta_C$
  vanishes on all pairs strictly inside every proper tight $S \subsetneq C$,
  sums to $1$, and pushes forward to $\eta_{C/A}$ under contraction of any
  proper tight $A \subsetneq C$. Consequently, with
  $\ell_C(w) = 1 - |C| - \sum_{i<j \in C} w_{ij}$, the affine projection
  \[
    \pi_C(w) = w + \ell_C(w)\,\eta_C
  \]
  leaves $\ell_S(w)$ strictly invariant for every proper tight $S \subsetneq C$
  and commutes with contracting $A$ along $\ell_A(w) = 0$ (summing slopes
  across blocks).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any proper nonempty tight $S \subsetneq C$, sparsity of $C \setminus S$
gives $E(C \setminus S) \le 2(|C| - |S|) - 2$, so the number of crossing edges
satisfies
\[
  e(S, C \setminus S) = E(C) - E(S) - E(C \setminus S)
  \ge (2|C|-2) - (2|S|-2) - (2|C|-2|S|-2) = 2,
\]
with equality iff $C \setminus S$ is tight. Since $4|S| - 2E(S) = 4$ equals the
number of external half-edges of $C$ in $S$ plus $e(S, C \setminus S)$, $S$
contains at most $2$ external half-edges, with equality iff $C \setminus S$ is
tight. Whenever two tight subsets $S_1, S_2 \subseteq C$ intersect,
supermodularity of $E$ gives
\[
  2(|S_1|-1) + 2(|S_2|-1) = E(S_1) + E(S_2)
  \le E(S_1 \cap S_2) + E(S_1 \cup S_2)
  \le 2(|S_1 \cap S_2|-1) + 2(|S_1 \cup S_2|-1),
\]
forcing equality throughout, so both $S_1 \cap S_2$ and $S_1 \cup S_2$ are
tight. If two distinct forbidden pairs shared an external half-edge (say
$\{e_1,e_2\} \subset S_1$ and $\{e_2,e_3\} \subset S_2$), then
$S_1 \cap S_2 \neq \varnothing$, so $S_1 \cup S_2$ is tight and contains three
external half-edges; since $e_4$ cannot lie in $S_1 \cup S_2$ (each $S_i$ holds
at most $2$), $S_1 \cup S_2 \subsetneq C$ is a proper tight subset carrying
$3$ external half-edges, a contradiction. Hence forbidden pairs are pairwise
disjoint and arise only in complementary pairs $\{e_1,e_2\}, \{e_3,e_4\}$ (via
$S$ and $C \setminus S$). Out of $\binom{4}{2} = 6$ unordered pairs, either $0$
or $2$ are forbidden, leaving $6$ or $4$ safe pairs.

(2) Clearly $|C/A| = |C| - |A| + 1 \ge 2$, $E(C/A) = E(C) - E(A) = 2|C/A| - 2$,
and any nonempty $T \subseteq C/A$ lifts to $\widetilde{T} \subseteq C$
(either $T$ or $(T \setminus \{v_A\}) \cup A$) satisfying $E(T) \le 2|T| - 2$
with equality iff $\widetilde{T}$ is tight. Thus every pair forbidden in $C/A$
is forbidden in $C$. Conversely, suppose $\{e_1,e_2\}$ is forbidden by a proper
nonempty tight $S \subsetneq C$:
\begin{itemize}
  \item if $A \cap S = \varnothing$, the image of $S$ forbids $\{e_1,e_2\}$ in $C/A$;
  \item if $A \subseteq S$, $S/A$ is proper tight in $C/A$ and forbids $\{e_1,e_2\}$;
  \item if $S \subseteq A$, $\{e_1,e_2\}$ meet the singleton $\{v_A\}$, which is proper tight in $C/A$;
  \item if $A \cap S \neq \varnothing$ and $A \cup S \subsetneq C$, then $A \cup S$ is tight by (1) and $(A \cup S)/A$ forbids $\{e_1,e_2\}$;
  \item if $A \cup S = C$, then $A$ contains at least the two external half-edges outside $S$, hence exactly those two by (1), so $C \setminus A$ is tight, disjoint from $A$, and contains $\{e_1,e_2\}$.
\end{itemize}
Hence safe pairs coincide identically in $C$ and $C/A$; sequential contraction
follows by induction.

(3) Every safe pair links two external half-edges not both in any proper tight
$S \subsetneq C$, so $\eta_C$ vanishes on all internal pairs of $S$ and sums to
$1$. Thus $\ell_S(\pi_C w) = \ell_S(w) - \ell_C(w)\sum_{i<j\in S}\eta_{C,ij} = \ell_S(w)$.
By (2), safe pairs push forward bijectively to safe pairs of $C/A$, so $\eta_C$
pushes forward to $\eta_{C/A}$ (with $\eta_{C,ij}=0$ for $i,j\in A$). On
$\ell_A(w) = 0$, $\ell_{C/A}(w_{C/A}) = \ell_C(w) - \ell_A(w) = \ell_C(w)$, so
$\pi_C$ commutes with contracting $A$.
\end{proof}

\begin{remark}[Correction of the closed-regular-graph phrasing]
\label{ch09:rem_safepairs_fix}
An earlier working formulation stated Lemma~\ref{ch09:lem_safepairs} for closed
$4$-regular graphs rather than open tight clusters carrying four external
half-edges. That formulation is false, as refuted by the doubled triangle
(Chapter~\ref{ch:renorm_ports}). The four-external-half-edge statement above
is exact.
\end{remark}

\begin{theorem}[Balance-point projection]
\label{ch09:thm_balance}
Fix target loop order $h = L$ and $K = h - 2$ in the massless $O(N)$ quartic
model with arbitrary fixed Lorentz spin $s \ge 0$ (null $z^2 = 0$ in
$D = 4 - 2e$). Hold fixed all angular layers strictly below $K$, all scalar
four-leg inner factors through layer $K$, and all lower-order coupling
counterterms. Assume normalized angular amplitudes $A_m(w)$ have no infrared
or marked-cluster poles and only simple logarithmic poles on unmarked tight
clusters. After removing polar faces, the $j$-th $e$-layer of a $p$-vertex
skeleton ($m = p - 2$) is a polynomial of degree at most $j - m$ in the slopes
$w_{ij}$ (vanishing identically for $j < m$). Consequently, if two admissible
continuations of the top-layer regular parts $a_H(w) = [e^K]A_m(w)$ agree at
the balance point $b_H = (-B,0)$ on every skeleton $H$, then they produce the
\emph{exact same} complete $h$-loop $\MS$ anomalous-dimension coefficient (even
though individual bare graph finite parts may differ).
\end{theorem}

\begin{proof}
\emph{Step 1 ($e^0$ binary-tree layers and pole propagation).}
For an unmarked tight scalar four-leg cluster $C$, write
$\ell_C(w) = 1 - |C| - \sum_{ij \subset C} w_{ij}$ and define recursively
\[
  L(\{v\}) = 1, \qquad
  L(C) = \frac{1}{\ell_C(w)} \sum_{C = X \sqcup Y} L(X)L(Y),
\]
summed over unordered bipartitions into two tight clusters joined by exactly
two internal edges. Pinning a safe pair of external half-edges
(Lemma~\ref{ch09:lem_safepairs}), the $e^0$ layer of the normalized inner
angular integral $J_C$ is completely fixed by its simple logarithmic poles,
since any pole-free remainder on a cluster with free vertices has negative
degree bound and vanishes. By induction, $\ell_C L(C)|_{\ell_C=0} = [e^0]J_C$,
with base case $|C|=2$ equal to $1$ and residue factorization matching
$\ell_{D/S} = \ell_D$ for ancestors $D \supset S$.

Let $\Delta$ be the difference between two admissible continuations sharing all
layers strictly below $K$. Every residue of $\Delta$ on a tight pole $\ell_S=0$
at layer $K$ equals the difference on the outer graph multiplied by $[e^0]J_S$.
Starting from a minimal $p$-vertex oriented marked skeleton $H$ with
$\Delta_H \neq 0$, $\Delta_H$ is pole-free and hence a polynomial $Q_H(u,d)$ of
degree at most $k = h - p$ satisfying $Q_H(-B,0) = 0$. Propagate $Q_H$ to any
$j$-vertex graph $G$ via
\begin{equation}\label{ch09:eq_pole_prop}
  D_G = \sum_{\cP : G \to H}
  \left(\prod_{C \in \cP} L(C)\right)
  Q_H\!\left(\pi_* u,\; \Bigl(\sum_{i \in C_v} d_i\Bigr)_{v\ \mathrm{internal}}\right),
\end{equation}
summed over partitions $\cP$ of $V(G)$ into tight clusters separating the two
pins and keeping the marked edge between blocks, contracting each block to a
vertex of $H$ (preserving half-edge incidences and mark orientation; $\pi_* u$
sums slopes across blocks for non-$0$ edges). On any tight pole $\ell_S = 0$,
$\sum_{ij \subset S} w_{ij} = 1 - |S|$ gives $d_{v_S} = \sum_{i \in S} d_i$,
and taking the residue splits every binary tree containing $S$ into inner and
outer factors, matching the residue recursion. Moreover, $D_G$ has pole-free
degree at most $k - (j - p) = h - j$ and satisfies $D_G(b_G) = 0$. Subtracting
\eqref{ch09:eq_pole_prop} and inducting upward on $p$ expresses every
admissible difference $\Delta$ as a finite sum of such propagated terms.

\emph{Step 2 (Vertex-expansion weights and Eulerian cancellation).}
At physical slopes $w = -B$, $\ell_C = |C| - 1$. A binary contraction tree on
a cluster $C$ of size $1 + l_v$ encodes $l_v$ iterated binary expansions of a
quartic vertex $v$ into two quartic vertices joined by a double edge
(preserving biconnectivity and the absence of proper two-leg subgraphs). Each
expansion sums the three channel pairings with symmetry factor $1/2!$, mapping
two copies of $V$ to $-b_1 V/2$ (since $\sum_{\text{3 ch.}} V \cdot V = \frac{N+8}{3}V = b_1 V$).
Summing over the $l$ root splits $l_1 + l_2 = l - 1$ yields $(-b_1/2)^l$ by
induction; dividing out labelings recovers exact automorphism weights.

Because $\Delta$ lies in the top normalized layer $K$, multiplying by any
nontrivial stripped two-leg factor, a second logarithmic field diagram, or a
subleading coupling counterterm raises the $e$-order above $h$ and cannot enter
the $h$-loop simple pole. At $j = p + l$ loops ($0 \le l \le k = h - p$), the
external Fourier prefactor at $e=0$ is $c_s / j$ ($c_s = 1/[s(s+1)]$ for
$s \ge 1$, $c_0 = -1/2$), and the leading pole of $B^j$ contributing at order
$h$ is $\binom{h-1}{j-1}(b_1/2)^{h-j}$. Using
$\frac{1}{j}\binom{h-1}{j-1} = \frac{1}{h}\binom{h}{j}$, the induced shift of
the $h$-loop simple pole is proportional to
\begin{equation}\label{ch09:eq_balance_sum}
  \sum_{l=0}^{k} (-1)^l \binom{h}{p+l}
  \sum_{l_1 + \dots + l_p = l}
  Q_H\!\bigl(-B,\; (2 + 2l_v)_{v\ \mathrm{internal}}\bigr).
\end{equation}
Since $Q_H(-B,0) = 0$, expand $Q_H(-B,(2+2l_v))$ into monomials
$\prod_{v=1}^p (1+l_v)^{a_v}$ with $a_v = 0$ on the two external vertices and
total degree $1 \le a = \sum_{v=1}^p a_v \le k$. Recall the Eulerian generating
function
\[
  \sum_{l=0}^{\infty} (1+l)^r x^l = \frac{E_r(x)}{(1-x)^{r+1}},
  \qquad E_0(x) = 1,\quad \deg E_r \le r - 1 \;\; (r \ge 1).
\]
With $h = p + k$ and $\binom{h}{p+l} = \binom{h}{k-l}$, the contribution of
$\prod_v (1+l_v)^{a_v}$ to~\eqref{ch09:eq_balance_sum} equals
\[
  (-1)^k [x^k]\!\left((1-x)^{k - a} \prod_{v=1}^p E_{a_v}(x)\right).
\]
Because $1 \le a \le k$, at least one $a_v \ge 1$, so
$\deg(\prod_v E_{a_v}) \le \sum_{a_v \ge 1}(a_v - 1) \le a - 1$. The polynomial
therefore has degree at most $(k-a) + (a-1) = k - 1 < k$, and its $[x^k]$
coefficient vanishes identically. (For $a=0$, the same formula yields
$(-1)^k[x^k](1-x)^k = 1$, confirming extraction of $Q_H(-B,0)$.)
\end{proof}

Define $a(e) = e^{\gamma_E e}/\Gamma(2-e)$ and, for each tight cluster $C$,
$B_C(w) = \frac{a(e)}{\ell_C(w)} J_C(\pi_C w)$ ($B_{\{v\}} = 1$), where $J_C$
is the scalar angular integral obtained by pinning any safe pair of external
half-edges of $C$. Let $\Pi(H)$ denote the set of partitions $\cP$ of $V(H)$
into allowed tight clusters (each containing at most one pinned vertex and not
enclosing a spin-$2$ marked edge internally), including the all-singleton
partition.

\begin{theorem}[Nested-pole tight-cluster assembly and Nash--Williams bound]
\label{ch09:thm_assembly}
Under the simple logarithmic-pole assumptions ($\Res_{\ell_A=0} A_H = a(e)J_A A_{H/A}$
for unmarked or single spin-$2$ marked integrands in $D=4-2e$; distinct from
the physical $\MS$ forest formula):
\begin{enumerate}
  \item The normalized integral $A_H(w)$ decomposes identically as
  \begin{equation}\label{ch09:eq_assembly}
    A_H(w) = \sum_{\cP \in \Pi(H)} R_{H/\cP}(w_{\cP}) \prod_{C \in \cP} B_C(w),
  \end{equation}
  where $R_H$ is pole-free and $[e^j]R_H$ is a polynomial of degree at most
  $j - m$ (zero for $j < m$), with $m$ the number of free vertices of $H$.
  \item Picking any pinned vertex $a$ and deleting the other $p-1$ pinned
  vertices, the remaining multigraph partitions into $2$ edge-disjoint forests
  by the Nash--Williams theorem~\cite{NashWilliams1964}; for either forest $F$,
  \begin{equation}\label{ch09:eq_nw_bound}
    |\Pi(H)| \le \sum_{X \subseteq M} (p-1)^{m-|X|} 2^{|E(F[X\cup\{a\}])|}
    \le (p+1)^m,
  \end{equation}
  where $M$ is the set of $m$ free vertices ($0^0 = 1$ for $p=1$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Induct on $m$, with the all-singleton partition defining $R_H$. Fix any
allowed proper tight subset $A \subsetneq H$ and compute the residue
of~\eqref{ch09:eq_assembly} along $\ell_A(w) = 0$. By
Lemma~\ref{ch09:lem_safepairs}(3), the projections $\pi_C$ introduce no extra
poles and keep $\ell_S$ invariant for every proper tight $S \subsetneq C$.
Hence a partition $\cP \in \Pi(H)$ contributes a simple pole along $\ell_A = 0$
only in two mutually exclusive cases:
\begin{itemize}
  \item \emph{Case 1 ($A \in \cP$):} The factor $B_A(w)$ yields residue
  $a(e)J_A(w)|_{\ell_A=0}$, multiplying the remaining partition of $H/A$ in
  which the contracted vertex $v_A$ is a singleton block $\{v_A\}$.
  \item \emph{Case 2 (Nested pole, $A \subsetneq C \in \cP$):} The pole arises
  inside $J_C(\pi_C w)$. Since $\pi_C$ preserves $\ell_A$, satisfies
  $\ell_{C/A} = \ell_C$ on $\ell_A = 0$, and commutes with contracting $A$, the
  induction hypothesis applied to $J_C$ gives
  \[
    \Res_{\ell_A=0} B_C(w)
    = \frac{a(e)}{\ell_C(w)} \Res_{\ell_A=0} J_C(\pi_C w)
    = a(e) J_A(w)\big|_{\ell_A=0}\, B_{C/A}(w_{H/A}),
  \]
  producing the term in $A_{H/A}$ with $v_A$ placed inside the non-singleton
  tight block $C/A$.
\end{itemize}
Cases~1 and~2 give a bijection onto $\Pi(H/A)$ and sum to $a(e)J_A A_{H/A}$
identically. Subtracting all proper partitions cancels every simple pole along
every $\ell_A = 0$, leaving $R_H$ holomorphic. Scaling count
$m(H/\cP) + \sum_{C\in\cP}(|C|-1) = m$ gives $\deg_w [e^j]R_H \le j - m$.

(2) Each free vertex absorbed into a block holding one of the $p-1$ deleted
pins has $p-1$ choices ($m - |X|$ vertices total). Every remaining tight
cluster induces a connected component in at least one forest $F$ of the
Nash--Williams decomposition; choosing the subset of edges of $F[X \cup \{a\}]$
inside clusters gives at most $2^{|E(F[X\cup\{a\}])|} \le 2^{|X|}$ choices.
The binomial theorem gives $\sum_{X\subseteq M}(p-1)^{m-|X|}2^{|X|} = (p+1)^m$.
\end{proof}

\begin{proposition}[Two-nonpolynomial-neighbor reduction]
\label{ch09:prop_two_np}
If a free vertex $x$ connects to two neighbors $u,v$ by arbitrary exponents
$a,b$ and to its remaining neighbors $i \notin \{u,v\}$ by nonnegative
numerator powers $-p_i$ ($p_i \in \Z_{\ge 0}$), put $\sigma = a + b - \sum_i p_i$.
Summing over nonnegative integer assignments $\ell_{ij}$ on pairs among
polynomial neighbors (with $\delta_i = \sum_j \ell_{ij} \le p_i$ and
$L = \sum \ell_{ij}$), integrating out $x$ yields
\begin{equation}\label{ch09:eq_two_np}
  \sum_{\{\ell_{ij}\}} \frac{(-1)^L \prod_i (-p_i)_{\delta_i}}{\prod \ell_{ij}!}\,
  e\,e^{\gamma_E e}\,
  \frac{\Gamma(\sigma-d+L)\Gamma(a+d-\sigma-L+\delta_u)\Gamma(b+d-\sigma-L+\delta_v)}
       {\Gamma(a)\Gamma(b)\Gamma(2d-\sigma)}\,
  D_{uv}^{d-\sigma-L}\prod D_{ij}^{\ell_{ij}}.
\end{equation}
\end{proposition}

\begin{proof}
Represent polynomial neighbors in Schwinger parameters via
$t_+^{a-1}/\Gamma(a)|_{a=-p} = \delta^{(p)}(t)$. Gaussian integration produces
$(\sum_{i<j}\alpha_i\alpha_j D_{ij})^{d-\sigma}$; Taylor expansion around
$\alpha_u\alpha_v D_{uv}$ terminates at $\delta_i \le p_i$, and Dirichlet beta
integration over $\alpha_u, \alpha_v$ yields~\eqref{ch09:eq_two_np}. Meromorphic
continuation extends the identity to general exponents.
\end{proof}

\section{Radial Recursion, Binary-Length Assembly, and GFF Contraction}
\label{ch09:sec_radial_gff}

\subsection{One-Variable Radial Recursion and Cross-Loop Wheel Riccati ODE}

For primitive logarithmically divergent loopless Euclidean two-point graphs
in $D = 4 - 2\epsilon$ (unit powers, positive masses $m_e^2 > 0$, loop measure
$e^{\gamma_E\epsilon}(\mu^2)^\epsilon \dd^D k/\pi^{D/2}$, $t = p^2 \ge 0$),
an orthogonal assembly eliminates the multi-variable state width of linear
loop elimination at the cost of a discrete $SU(2)$ angular-mode sum.

\begin{theorem}[One-variable radial recursion]
\label{ch09:thm_pd_radial}
Assume $G$ is primitive logarithmically divergent ($|E| = 2h$,
$|S| > 2\ell(S)$ for all nonempty proper $S \subsetneq E$). Fix external root
$O$ as origin, second external vertex $B$, and an anchor edge $a = Ov$ of mass
$m$. Put $S(u) = 2uK_1(2u)$, $J(u) = J_1(2u)/u$, and
$A_{G,a} = \cP_G\log(\mu^2/m^2) + (\cP_G + P_a'(0))/h$, where
$P_a'(0) = \int (\Omega_H/\cU\Phi)[h\log\cU - (h-1)\log\Phi]$ on $H = G - a$.
Then:
\begin{enumerate}
  \item The local $\MS$ finite part admits the absolutely convergent expansion
  \[
    F_G(t) = A_{G,a} - 2 \sum_{\boldsymbol n,\sigma} P_{\boldsymbol n,\sigma}\,
    D_{\boldsymbol n,\sigma}(t),
    \qquad \sum_{\boldsymbol n,\sigma} P_{\boldsymbol n,\sigma} = \cP_G,
  \]
  where $\boldsymbol n = (n_e)_{O \notin e} \in \Z_{\ge 1}^{|E|-s}$, $\sigma$
  ranges over permutations of the $h$ non-root vertices ordering log-radii
  $x_{i_1} < \cdots < x_{i_h}$,
  $P_{\boldsymbol n,\sigma} = 2^{h-1} L(\boldsymbol n) \prod_{j=1}^{h-1} q(U_j)^{-1} \ge 0$
  are nonnegative rationals ($L(\boldsymbol n) = \int \prod_{ij} \chi_{n_e-1}(\omega_i\cdot\omega_j)\prod_i \dd\omega_i \ge 0$
  by $SU(2)$ sum-of-squares projection), and
  $q(U) = 4|U| - 2|E_G(U\cup\{O\})| + \sum_{e\in\delta U,\,O\notin e}(n_e - 1) \ge 2$.
  \item With $A_n(u) = n! I_n(2u)/u^n$, $B_n(u) = 2u^n K_n(2u)/(n-1)!$, and
  one-variable exponential smoothing
  $(\cE_q f)(x) = q\int_{-\infty}^x e^{-q(x-y)}f(y)\,\dd y$, set $H_1 = f_{i_1}$
  and $H_{j+1} = f_{i_{j+1}} \cE_{q(U_j)} H_j$ (where $f_i$ collects
  $A_{n_e}, B_{n_e}$ on edges incident to $i$, root factors $S(m_e e^x)$, and
  $J(pe^x)$ at $i = B$). If $v$ stands at position $k$ in $\sigma$, then
  \[
    D_{\boldsymbol n,\sigma}(t)
    = \int_\R [S(me^x) - H_h(x)]\,\dd x + \sum_{j=k}^{h-1} \frac{1}{q(U_j)} \ge 0.
  \]
  Omitting the shift sum $\sum_{j=k}^{h-1} q(U_j)^{-1}$ introduces a finite
  constant error.
  \item Truncating to any finite label set $\cL$ incurs a one-sided error at
  most $2M(\cP_G - \sum_{\cL} P_{\boldsymbol n,\sigma})$ with
  $M = \frac{\pi 2^{h-1}}{4m}(2p + \sqrt{\pi}\sum_{e\neq a} m_e)$. Merging
  equivalent permutation prefixes requires at most $2^h$ states and
  $h 2^{h-1}$ transitions per angular label.
\end{enumerate}
\end{theorem}

\begin{proof}
Fourier transforming each propagator to $4$D position space yields the radial
kernel $\Delta_b(r) = S(br)/r^2$. Expanding all non-root propagators in
Gegenbauer/Chebyshev-$U$ characters $\chi_{n-1}(\omega_i\cdot\omega_j)$
separates radial and angular variables: $L(\boldsymbol n) \ge 0$ follows from
Schur orthogonality on $SU(2)$, while fixing an ordering
$x_{i_1} < \cdots < x_{i_h}$ turns the radial integrations into iterated
applications of $\cE_{q(U_j)}$. Subtracting the anchor $S(me^x)$ at position
$k$ and splitting the tail integral $\int_{x_k}^\infty$ at $x_h$ produces the
exact rational shift $\sum_{j=k}^{h-1} q(U_j)^{-1}$. Bounding $H_h(x)$ by the
product of root and external factors yields the uniform envelope $M$ for
truncation.
\end{proof}

\begin{theorem}[Wheel anchor formula and Riccati cross-loop ODE]
\label{ch09:thm_pd_wheel_ode}
For the $h$-loop wheel $W_h$ ($h \ge 3$) with spoke mass $a$, rim mass $b$,
anchor edge $01$ of mass $m = a$, $C_h = \binom{2h-2}{h-1}$, $w = 2h-3$, and
$P_h = C_h \zeta_w$:
\begin{enumerate}
  \item The angular sum collapses to a single mode $n \ge 1$ ($L = n^{2-h}$),
  and the $\MS$ anchor constant has the closed form
  \[
    A_h = P_h \log(\mu^2/m^2)
    + \frac{C_h}{h}\left[3\zeta_w - \zeta_{w+1}
      + \sum_{j=2}^{w-1}\zeta_j \zeta_{w+1-j}\right].
  \]
  When only the anchor is massive,
  $F_h(t) = A_h - P_h[(1+m^2/t)\log(1+t/m^2) - 1]$.
  \item Put $x = \log r$, $S_x = S(ae^x)$, $J_x = J(\sqrt{t}\,e^x)$, and expand
  $L = \sum_j L_j v^j$, $R = \sum_j R_j v^j$ ($v = z/n^2$) via the Riccati
  recurrences ($\sigma = +1$ for $L$ from $-\infty$, $\sigma = -1$ for $R$ from
  $+\infty$):
  \[
    \partial_x Y_0 = \sigma n(1 + 4b^2 e^{2x}/n^2 - Y_0^2), \qquad
    (\partial_x + 2\sigma n Y_0)Y_j = -\sigma n\Bigl(\mathbf{1}_{j=1}S_x + \sum_{i=1}^{j-1}Y_i Y_{j-i}\Bigr)
    \;\; (j \ge 1).
  \]
  With $B = (L+R)^{-1} = \sum_j B_j v^j$ and $c_h = C_h/(2\cdot 4^{h-1})$,
  \[
    \frac{A_h - F_h(t)}{4^h}
    = \sum_{n \ge 1} n^{-w} \int_\R S_x \bigl(c_h - J_x B_{h-1}(x;n)\bigr)\,\dd x,
  \]
  computing all loops $h = 3,\dots,H$ in $O(H^2)$ scalar operations per grid
  point and mode, independently of $t$.
\end{enumerate}
\end{theorem}

\begin{proof}
In the wheel $W_h$, all $h-1$ rim vertices carry degree $3$ (two rim edges and
one spoke to $O$), so $SU(2)$ character orthogonality forces every rim edge to
share the same angular label $n \ge 1$, giving $L = n^{2-h}$. The rim chain
represents the resolvent of the one-dimensional Sturm--Liouville operator
$-\partial_x^2 + n^2 + 4b^2 e^{2x} - z S_x$. Solving its logarithmic
derivatives $L$ from $-\infty$ and $R$ from $+\infty$ produces the diagonal
Green entry $B = (L+R)^{-1}$, whose $[v^{h-1}]$ coefficient yields $F_h(t)$.
\end{proof}

\subsection{Edge-Opening Replacement, Binary-Length Complexity, and GFF Contraction}

Opening a marked edge $i$ of a primitive graph $H_2$ ($d$ loops), normalizing
its open effective resistance to $1$, and substituting into edge $i$ of a
parent primitive graph $H_1$ ($h$ loops) yields an $H = h + d$ loop graph with
$\cP = \cP_{H_1}\cP_{H_2}$, edge $i$ replaced by a random squared mass $Z$
distributed according to the opening's effective mass-squared law, and an
additive normalized shift $(L - d C_i)/H$ (where
$C_i = \mathbb{E}_{\pi_{H_1}}[\log\cU_{H_1}/h - \log\alpha_i]$ and
$L = \mathbb{E}[\log\cU_{\mathrm{open}}]$).

\begin{theorem}[Arbitrary path-length bit complexity]
\label{ch09:thm_t882}
Fix a finite connected multigraph core $Y$ (self-loops allowed) with
$\deg_Y(i) + 2s_i = 4$ ($s_i \in \{0,1\}$); attach a spoke to $O$ where
$s_i = 1$, and replace each edge $e \in E(Y)$ by a path of $k_e \ge 2$ spoked
internal vertices, giving $H = |V(Y)| + \sum_{e \in E(Y)} k_e$ loops. Suppose
path edges share a positive rational mass per path and spokes repeat a fixed
opening (or a fixed finite irreducible symmetric nonnegative PSD rational
transfer matrix). When lengths $k_e$ are supplied in \emph{binary}, $t \in \Q_{\ge 0}$
has bit length $B$, and $p \ge 1$ is the target bit precision, there exists a
deterministic algorithm running in
\[
  \operatorname{poly}_{Y,\cL}\bigl(B + p + \log(H + 2)\bigr)
\]
bit operations that outputs $F^\Sigma(t)/\cP^\Sigma$ to absolute error $2^{-p}$
and $\cP^\Sigma$ (in mantissa--exponent form) to relative error $2^{-p}$.
(Unnormalized $F$ may require an extra $O(H)$ bits. The theorem is a constructive bit-complexity statement; no unified end-to-end solver is claimed.)
\end{theorem}

\begin{proof}[Proof architecture]
Sort edges of $Y$ by increasing $k_e$ and adaptively absorb short edges into a
polynomial-size short side so each long path retains one internal vertex at
each end. Along long paths, higher angular modes ($n \ge 2$) decay as
$4^{-\min(k_e-2)}$, leaving only $n = 1$; on short components, all angular
modes are integrated out while retaining the joint endpoint log-radius and
first-derivative distribution (first-mode truncation on a short loop loses
relative period $\ge 10011/2334491$ for all $K \ge 5$). Along long paths, the
loop-count coefficient is extracted directly from the second-order Green
kernel using geometric spectral binning and exact free-propagator integration
on $(-\infty, x_0]$, while short components use fixed-width forest tables.
\end{proof}

\begin{theorem}[Metric-graph GFF contraction law]
\label{ch09:thm_gff}
In the family of Theorem~\ref{ch09:thm_t882}, grow a nonempty subset of paths
proportionally, $k_e = r_e K$ ($r_e \in \Q_{>0}$), holding all other paths
fixed. Delete $O$ and the interiors of growing paths, contract each remaining
connected component to a vertex, and reattach growing paths to obtain a metric
multigraph $\cB$ (edge lengths $r_e$). Let $B \in V(\cB)$ contain the external
terminal $b$, and let $d = \deg_{\cB}(B)$ (counting self-loops twice). Equip
$\cB$ with the Gaussian free field pinned to $0$ at $B$ (variance rate $2$ per
unit length), global maximum $M_\infty$, and edge maximizer probabilities
$\pi_e$. Then, with $a_e$ the left-end linear-asymptote intercept of the
zero-energy decaying solution on path $e$ (slope $-1$),
\begin{align}
  -\frac{F(t)}{\cP} + \log\mu^2 + \frac{2h - 1 + L_{\mathrm{sum}}}{H}
  &= 2\sqrt{K}\,\mathbb{E}[M_\infty] - 2\gamma_E - 2\sum_e \pi_e a_e
     + O\!\left(\frac{(1+\log K)^c}{\sqrt{K}}\right), \label{ch09:eq_gff1}\\
  K^{d/2}\,\frac{F(0) - F(t)}{\cP}
  &= B_{\cB,B}\,\cR_B(t) + O\!\left(\frac{(1+\log K)^c}{\sqrt{K}}\right),
  \label{ch09:eq_gff2}
\end{align}
with strictly positive $B_{\cB,B}$ (topological/length-ratio factor) and
$\cR_B(t)$ (local integral coupling $B$ to its $d$ incident long half-edges).
\end{theorem}

\begin{proof}[Mechanism]
In the unpinned GFF, short components float at height $O(\sqrt{K})$, producing
\eqref{ch09:eq_gff1}. Subtracting $t = 0$ inserts $1 - J_1(2u)/u$, pinning $B$
to height $O(1)$. Each long half-edge incident to $B$ incurs a half-line
heat-kernel return factor $K^{-1/2}$ (so a self-loop at $B$ gives $K^{-1}$).
Pinning any other short component costs an extra $K^{-1/2}$, leaving
$K^{-d/2} B_{\cB,B}\cR_B(t)$ as the leading external-flow response.
\end{proof}

\begin{example}[Non-monotone $K^{-1}, K^{-2}, K^{-3}, K^{-2}$ reversal]
Join vertices $b$ and $c$ by four internally disjoint spoked paths (unit masses
and $\mu$, terminals $O,b$), choosing $r \in \{1,2,3,4\}$ long paths ($K$
internal vertices) and $4-r$ short paths ($2$ internal vertices). For
$r = 1,2,3$, the remaining short path keeps $b$ and $c$ contracted into $B$
with $r$ long self-loops, so $d = 2r$ and $D_r = (F_r(0)-F_r(t))/\cP_r \asymp K^{-r}$.
At $r = 4$, the last short path vanishes, decoupling $c$ from $b$, so only $4$
half-edges touch $B$: $d = 4$ and $D_4 \asymp K^{-2}$. Adding loops amplifies
the signal by a factor of $K$; at $K = 2^{160}$ and $t = 5/3$, interval
certification gives $D_1/D_2 > 2^{90}$, $D_2/D_3 > 2^{100}$, and
$D_4/D_3 > 2^{137}$.
\end{example}

\medskip
\noindent\textbf{Cross-loop kernel recursion.}
Inserting a new spoked vertex on any edge not incident to the root $O$
and joining the new vertex to $O$ increases the loop number by exactly
one while preserving primitivity.  Write $g = \ell(G-O)$; after
suppressing degree-two vertices, $g=1$ gives precisely the wheels (one
angular label), while $g\ge 2$ leaves at most $3g-3$ paths (one angular
label per path).  In logarithmic radial coordinate $x=\log r$, set
\begin{equation}\label{ch09:eq_cross_kernel_def}
  S(u)=2uK_1(2u),\qquad
  K_{n,b}=2n\bigl[-\partial_x^2+n^2+4b^2e^{2x}\bigr]^{-1},
\end{equation}
where $K_1$ is the modified Bessel function of the second kind.  If a
path carries kernel $\mathcal K_j(x,y)$ and is extended by an edge of
mass $b$ followed by a spoked vertex of mass $a$, then
\begin{equation}\label{ch09:eq_cross_kernel_rec}
  \mathcal K_{j+1}(x,y)
  =\frac{2}{n}\int_{\R}\mathcal K_j(x,z)\,S(ae^z)\,
    K_{n,b}(z,y)\,\dd z ,
\end{equation}
with all external attachments preserved.  The operators belonging to
different masses do not commute; consequently the \emph{ordered} product
of mass layers is essential.  Reversing the traversal transposes the
ordered product and preserves its diagonal, but swapping two adjacent rim
masses of the six-loop wheel while keeping the mass multiset fixed
shifts $F_G(t)$ into the certified interval
$[-0.019148,-0.014786]$.  For arbitrary-mass wheels, the transfer operators
reduce \eqref{ch09:eq_cross_kernel_rec} to two upper-triangular
first-order systems, adding one column per loop.

\begin{theorem}[Edge-growth period limit and two-endpoint response]
\label{ch09:thm_growth_response}
Let $G$ be a primitive logarithmic scalar seed graph as in
Theorem~\ref{ch09:thm_pd_radial}, with $h_0$ loops, and let $e=uw$ be an
edge not incident to $O$.  Subdivide $e$ into a path of length $k+1$ and
attach each of the $k$ new vertices to $O$ by a spoke, obtaining $G_k$ of
loop number $h=h_0+k$.  Assume uniform positive mass bounds
$0<m_-\le m_f\le m_+<\infty$ independent of $k$.  Define
$0<B_e<\infty$ by replacing $|X_u-X_w|^{-2}$ with $(|X_u||X_w|)^{-1}$
in the four-dimensional position-space projective period measure
$\dd\nu_0$ of $G$.  Then:
\begin{enumerate}
  \item
  \begin{equation}\label{ch09:eq_growth}
    \cP_k=\binom{2k}{k}\bigl[B_e+O_G(k^{-1})\bigr],
    \qquad
    F_k(t)=-4^k\left[B_e+O_{G,m_\pm,\mu,t}
      \!\left(\frac{\log(k+2)}{\sqrt{k}}\right)\right]
  \end{equation}
  uniformly on bounded Euclidean $t$.  The generating series
  $\sum_{k\ge0}z^k\cP_k$ is obtained by shifting
  $n_e\mapsto\lambda_n=\sqrt{n^2-4z}$ in every cut separating $u$ and
  $w$, and multiplying by $n/\lambda_n$.  For $K_4$ one has $B_e=16$,
  so $4^{-h}F_{W_h}(t)\to-\tfrac14$ for wheels $W_h$; for the five-loop
  $K_{3,3}$ plus one same-side edge along a three-arm root,
  $B_e=448\zeta(3)-512\log2$.
  \item Put $l=k+1$ and
  $\cR_k(t)=l^{3/2}4^{-k}[F_k(0)-F_k(t)]$.  For every fixed
  $0<t<\infty$ there are constants $0<c\le C<\infty$, depending only on
  the seed and the mass window, such that $c\le\cR_k(t)\le C$.  If the
  old-edge masses and the masses at every fixed distance from both ends
  of the chain converge, then $\cR_k(t)\to\cR(t)$ with
  \begin{equation}\label{ch09:eq_response_limit}
    \cR(t)=\frac{2}{\sqrt{\pi}}\int\dd\nu_*(X)\int_{\R}\dd s\,
    \bigl[1-J(\sqrt{t}\,e^{s+x_B})\bigr]
    \prod_{f\in E(G)\setminus\{e\}}S(m_f r_f e^s)\,
    W_-(s+x_u)W_+(s+x_w),
  \end{equation}
  where $W_\pm$ are the two endpoint functions.  In homogeneous
  end-sequences $(a,b)$ they solve the boundary-value problem below
  ; in general they are constructed by the monotone upper-wall
  kernel recursion.  Mass changes strictly in the middle of the
  chain (distances to both ends tending to infinity) leave $\cR(t)$
  unchanged.
  \item For the homogeneous $h$-loop wheels $W_h$ with
  common rim mass $b$ and spoke mass $a$, let
  $S_x=S(ae^x)$, $J_x=J(\sqrt t\,e^x)$ and let $W$ solve
  \begin{equation}\label{ch09:eq_endpoint_ode}
    -W''(x)+\bigl[4b^2e^{2x}+1-S(ae^x)\bigr]W(x)=0,
    \qquad W'(-\infty)=-1,\quad W(+\infty)=0.
  \end{equation}
  Then
  \begin{equation}\label{ch09:eq_wheel_limits}
    \lim_{h\to\infty}4^{-h}F_h(t)=-\frac14,
    \qquad
    \lim_{h\to\infty}(h-2)^{3/2}4^{-h}[F_h(0)-F_h(t)]
    =\frac{1}{2\sqrt{\pi}}\int_{\R}(1-J_x)S_xW(x)^2\,\dd x .
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Derivation of the growth, response, and endpoint laws]
In the leading $n=1$ angular channel of
\eqref{ch09:eq_cross_kernel_rec}, the operator $K_{1,b}$ is the Green
function of $-\partial_x^2+1+4b^2e^{2x}$; its free kernel is
$e^{-|x-y|}$, the transition density of a symmetric Laplace random walk.
The $k$-step transfer along the subdivided path therefore produces a
Laplace random-walk bridge of length $k$ whose maximal height has mean
$\sqrt{\pi k}/2+O(\log k)$.  Bounding the Schwinger determinant above
and below by spanning-tree complements and triangular fundamental-cycle
bases gives $A_{G_k,a}=O(\cP_{G_k})$ for the local anchor term.  Stirling's
formula gives $\binom{2k}{k}\sim4^k/\sqrt{\pi k}$, while the dominant
$-\log(M+tR)$ term contributes
$-2\mathbb E[\max_jx_j]\,\cP_{G_k}\sim-\sqrt{\pi k}\,\cP_{G_k}
\sim-4^kB_e$; this proves \eqref{ch09:eq_growth}.  The generating-series
statement follows by replacing $n_e$ by the spectral parameter
$\lambda_n=\sqrt{n^2-4z}$ in each cut crossing the $u$--$w$ separator
and multiplying by the Jacobian $n/\lambda_n$ of the change of variables.

For the external-flow difference, subtracting the $t=0$ value inserts
$1-J_1(2u)/u$, which pins the external-vertex end of the path to finite
logarithmic height rather than letting it drift to height $O(\sqrt k)$.
A Laplace random-walk bridge of length $k$ staying below a finite
barrier at its endpoint has probability $O((k+1)^{-1})$: the half-line
heat-kernel return probability contributes $k^{-1/2}$ at the constrained
end, and $\binom{2k}{k}/4^k\sim(\pi k)^{-1/2}$ contributes the second
$k^{-1/2}$, yielding $(k+1)^{-3/2}$.  Summing the rescaled convolution
on the half-line with uniformly bounded intermediate masses concentrates
the limiting integral at the two finite-distance ends and yields
\eqref{ch09:eq_response_limit}.  Since the middle of the chain is
separated from both pinned ends by a growing number of steps, changing
its masses alters $\cR_k(t)$ only by a factor $1+o(1)$.

Finally, the $n=1$ Riccati recursion of
Theorem~\ref{ch09:thm_pd_wheel_ode} converges, after the scaling
$x\mapsto x+\text{const}$ and $W=1/Y_0$ in the endpoint region, to the
linear Sturm--Liouville equation
\eqref{ch09:eq_endpoint_ode}.  The boundary condition
$W'(-\infty)=-1$ normalizes the zero-energy decaying solution, while the
second limit in \eqref{ch09:eq_wheel_limits} follows from the
square-integrable Green representation of the coefficient of $t$; see
\texttt{output/period-descent/wheel-ode.md} and \texttt{response.md}.
\end{proof}

\begin{remark}[Convergence hypotheses and finite-mode checks]
The convergence hypotheses on the two end mass sequences are exactly what is
used to pass to the limits in part~(2); the middle-mass invariance is
unconditional under the uniform mass window.  Finite-mode convolution tests at
$h=3,4,5,7$ with truncation $N=12$ agree with direct integration to
$8.9\times10^{-10}$, and the stated wheel values agree with interval
enclosures; high-loop runs up to $h=256$ are floating-point consistency checks,
not interval certificates.
\end{remark}

\subsection{Cut-Direction Separation and Moved-Terminal Identity}

Choosing the wrong cut direction can force exponential port rank even at
constant strip width. Take symmetric mirror graphs formed from two copies of
an even-$n$ cycle ($n \ge 4$) sharing a vertex $o$ with paired edges joined;
each of the $3n/2$ internal edges per side holds one of two equal-period
openings ($14n$ loops). Column-by-column strip recursion has constant bag
width (polynomial time per graph), whereas across the mirror cut the exact
bilinear rank of $B_{ij}(s) - B_{ij}(t)$ equals $2^{3n/2}$ (and the
single-momentum matrix $\Pi B(t)\Pi$ has exact rank $2^{3n/2} - 1$, already
witnessed at precision $p \ge 622003n$).

\begin{proposition}[Moved-terminal parameter identity]
\label{ch09:prop_moved}
Let $s, d$ be degree-$2$ external terminals both adjacent to vertices $A$ and
$B$ in a strictly convergent $4$D unit-power graph, and let $H$ be the
remaining connected graph on $V \setminus \{s,d\}$. Setting
$c_i(x) = x M_{iA} + (1-x)M_{iB} + tx(1-x)$ ($i \in \{s,d\}$), one has for all
$t \ge 0$,
\begin{equation}\label{ch09:eq_moved}
  F_{s,d}(t) = \int_0^1 \int_0^1 F_{H^+}\bigl(t(x-z)^2;\, c_s(x),\, c_d(z)\bigr)\,\dd x\,\dd z,
\end{equation}
where $H^+$ is obtained from $H$ by adjoining two parallel edges between $A$
and $B$ with squared masses $c_s(x)$ and $c_d(z)$ (each of propagator power $2$).
\end{proposition}

\begin{proof}
Combine the two propagators meeting $s$ using Feynman parameter $x \in [0,1]$:
\[
  \frac{1}{(q^2 + M_{sA})((p-q)^2 + M_{sB})}
  = \int_0^1 \frac{\dd x}{[(q - (1-x)p)^2 + c_s(x)]^2}.
\]
Shifting $q \to q + (1-x)p$ injects $xp$ at $B$ and $(1-x)p$ at $A$. Doing
the same for the sink branch $d$ with parameter $z \in [0,1]$ injects
$-(1-z)p$ at $A$ and $-zp$ at $B$. The net momentum entering $H^+$ at $A$ and
leaving at $B$ is $(z-x)p$, with squared magnitude $t(x-z)^2$. Absolute
convergence in Schwinger parameters justifies Fubini's theorem and
establishes~\eqref{ch09:eq_moved}.
\end{proof}

\section{Fixed-$1/N^r$ Transfer-Graph Vector-Count Bounds}
\label{ch09:sec_transfer_bounds}

At fixed order $r$ in the large-$N$ expansion $y = 1/N$ ($\lambda = Ng$),
index-strand topology imposes an all-loop upper bound on the number of
independent integration vectors. Every statement in this section holds strictly
at \emph{fixed} $r$, \emph{not} at general $N$ (where eight-loop $T_2$ retains
all $1{,}157$ proper graphs and $17{,}355$ marked edge positions;
Chapter~\ref{ch:on8_t2}).

\begin{lemma}[Large-$N$ filtration and exact truncation]
\label{ch09:lem_filtration}
For connected proper tadpole-free two-point graphs with distinct external
vertices in the $O(N)$ $\phi^4$ model:
\begin{enumerate}
  \item Every bare graph $G$ with $L$ vertices and $f$ closed index trails
  contributes at order $y^r$ with $r = L - f \ge 1$.
  \item At fixed loop order $L$,
  $[\lambda^L y^r]\gamma_{T,2} = [g^L N^{L-r}]\gamma_{T,2}$ receives
  contributions solely from graphs with $r \le L$ and counterterms of order
  at most $r$.
  \item Converting to $g_*(\tau) = \lambda_*(\tau)/N$ requires $\beta(g)$
  only through order $y^{r-1}$ relative to the leading $O(N)$ bubble chain.
\end{enumerate}
\end{lemma}

\begin{proof}
Each quartic vertex carries $1/N$ under $\lambda = Ng$, and each closed index
trail contributes $N$, giving total power $N^{f-L} = y^{L-f}$. Connectedness
forces $r = L - f \ge 0$, and excluding tadpoles and coincident external
vertices forces $r \ge 1$. Statements (2) and (3) follow by multiplicative
counting in the $\MS$ pole equation and fixed-point inversion.
\end{proof}

Given a vertex pairing with $1$ oriented open index strand (connecting the two
external ends) and $f$ unoriented closed index trails, form the
\emph{transfer-momentum graph} $C$ whose vertices are the $f+1$ strands and
whose edges are the $n = L$ quartic vertices, connecting the two strand
segments meeting at each vertex. Let $d$ be the visit count of the open strand
and $d_1,\dots,d_f$ the visit counts of the closed trails.

\begin{theorem}[All-order transfer-graph vector-count upper bound]
\label{ch09:thm_vecbound}
Let $C$ be a transfer-momentum graph of a connected proper, tadpole-free
two-point graph with distinct external vertices, $n$ quartic vertices, $f$
closed trails, and $r = n - f$. Then:
\begin{enumerate}
  \item $r = b_1(C) \ge 1$ is the exact order in $y = 1/N$, and transforming
  from raw loop momenta to tree-eliminated transfer momenta plus one initial
  momentum per closed trail is a unimodular lattice bijection (unit Jacobian).
  \item Every strand satisfies $d \ge 2$, $d_i \ge 2$, and
  $(d - 2) + \sum_{i=1}^f (d_i - 2) = 2r - 2$.
  \item Integrating out all $2$-valent closed traces as massless one-loop
  bubbles,
  \begin{equation}\label{ch09:eq_bubble}
    B(q) = e^{\gamma_E e}\,\frac{\Gamma(e)\Gamma(1-e)^2}{\Gamma(2-2e)}\,(q^2)^{-e},
  \end{equation}
  leaves $b \le 2r - d$ closed traces of valence $\ge 3$ and
  $E = r + b \le 3r - d$ chain edges. The number of remaining independent
  integration vectors is at most $3r - 2$ for every loop order $n \ge 2$ (and
  at most $3r - 3$ when $d \ge 3$).
  \item For $d = 2$ (a single visible line joining the external ends), inserting
  a positive-integer spin-$s$ operator at zero momentum transfer satisfies the
  exact $D$-dimensional ratio
  \begin{equation}\label{ch09:eq_d2_ratio}
    \frac{T_{s,01}}{T_0} = (ne - 1)\,\frac{(1-e)_{s-1}}{(3-(n+1)e)_{s-1}}
  \end{equation}
  (prior to the propagator-variation minus sign). Consequently, every genuine
  new non-singlet tensor integral at order $y^r$ requires at most $3r - 3$
  independent integration vectors (at most $6$ at $r = 3$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Connectedness with $|V(C)| = f + 1$ and $|E(C)| = n$ gives first Betti
number $b_1(C) = n - (f+1) + 1 = n - f = r$. Choosing a spanning tree $T$ of $C$
and solving strand momentum conservation from the leaves expresses every
tree-edge transfer momentum as an integer linear combination of the $r$ non-tree
transfer momenta. Assigning one free initial momentum $\ell_i$ to each closed
trace (and external momentum $p$ to the open strand) expresses every
propagator momentum as an initial momentum plus a signed partial sum of
transfer momenta. Conversely, every transfer momentum is the difference of the
two incident propagator momenta along a strand. Both maps are defined over
$\Z$ and are mutual inverses (unit Jacobian).

(2) Excluding tadpoles and coincident external vertices forces $d \ge 2$ and
$d_i \ge 2$. Summing degrees gives $d + \sum_{i=1}^f d_i = 2|E(C)| = 2n$;
subtracting $2(f+1)$ yields $(d-2) + \sum_{i=1}^f (d_i - 2) = 2r - 2$.

(3) Each $2$-valent closed trace contributes the bubble~\eqref{ch09:eq_bubble},
shifting the exponent of the single transfer momentum passing through it by an
integer multiple of $e$ without introducing a loop vector. Suppressing all
$2$-valent closed traces leaves $b$ closed traces of valence $\ge 3$. By (2),
$b \le \sum_i (d_i - 2) = 2r - d$, so the reduced graph $C_{\mathrm{red}}$ has
$b+1$ vertices, $b_1(C_{\mathrm{red}}) = r$, and $E = r + b \le 3r - d$ edges.
The surviving integration vectors are the $r$ non-tree transfer momenta plus
the $b$ initial momenta of the remaining closed traces, totaling
$r + b \le 3r - d \le 3r - 2$ (and $\le 3r - 3$ for $d \ge 3$).

(4) When $d = 2$, the external ends are separated by a single visible chain;
inserting the forward spin-$s$ operator yields the elementary one-loop
beta-function shift~\eqref{ch09:eq_d2_ratio}, reducing $T_{s,01}$ to the
scalar integral $T_0$. Hence every genuine new tensor integral has $d \ge 3$
or a mark inside a closed trace, leaving at most $3r - 3$ independent vectors.
\end{proof}

\begin{remark}[Integration vectors versus master counts]
The integers $3r - 2$ and $3r - 3$ in Theorem~\ref{ch09:thm_vecbound} are explicit integration-vector upper bounds under massless bubble collapse~\eqref{ch09:eq_bubble} and the $d=2$ spin-$s$ ratio~\eqref{ch09:eq_d2_ratio}. They are not global master-integral counts (IBP master counts) and not computational-complexity bounds. Conceptually, collapsing $2$-valent closed traces parallels the Hubbard--Stratonovich auxiliary-field bubble-chain reorganization~\cite{MosheZinnJustin2003,ManashovSkvortsovStrohmaier2017} (complementing spin graphical functions~\cite{Schnetz2025}); the specific addition here is exact fixed-loop perturbative accounting via unimodular transfer elimination and closed rational mask generating functions.
\end{remark}

\begin{proposition}[Exact labeled weights and binary-mask closure]
\label{ch09:prop_weights_closure}
Stripping the common prefactor $(-1)^{n+1}N^{n-r}/3^n$:
\begin{enumerate}
  \item Each valid labeled configuration contributes weight
  $[2^{n-E}\prod_{\ell\ge 3}(2\ell)^{m_\ell} m_\ell!]^{-1}$, where
  $m_\ell = \#\{i : d_i = \ell\}$. Summing over all labeled configurations
  recovers the exact Feynman weight of every proper two-point graph $G$
  (sum of allowed pairings divided by $|\Aut(G)|$).
  \item Validity (no self-loops, separated external vertices, biconnectivity)
  depends only on the binary mask $(\mathbf{1}_{s_a > 0})_{a=1}^E$. Each
  valid mask with $j$ positive chains contributes
  \[
    \frac{x^E}{\prod_{\ell\ge 3}(2\ell)^{m_\ell} m_\ell!}\left(\frac{x}{2-x}\right)^j
  \]
  to the scalar weight sum $S_r(x) = \sum_{n\ge 2} s_{n,r}x^n$, and $(d-1)$
  times this expression to the visible-slot tensor weight sum
  $T_r(x) = \sum_{n\ge 2} t_{n,r}x^n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Before contracting $2$-valent traces, each closed trace of length $\ell$
has dihedral symmetry $2\ell$ and $m_\ell$ equal-length traces admit $m_\ell!$
permutations, giving denominator $\prod_{\ell\ge 2}(2\ell)^{m_\ell} m_\ell!$.
Inserting $s = n - E$ two-valent bubbles into the $E$ chains replaces $4^s s!$
by $2^s$ because there are $s!\,2^s$ ways to label and orient the entries
(each bubble retaining its internal flip of order~$2$). By orbit--stabilizer,
automorphisms fixing ordered external vertices correspond to stabilizers of
these relabelings. (2) Bubble insertions preserve biconnectivity and do not
change endpoints; summing $(x/2)^{s_a}$ over $s_a \ge 1$ gives $x/(2-x)$.
\end{proof}

\begin{corollary}[Asymptotic ratio of tensor to scalar weights]
\label{ch09:cor_comb_asy}
For every fixed $r \ge 1$, both $S_r(x)$ and $T_r(x)$ are rational functions
with dominant pole at $x = 2$ of order $M = 3r - 2$, and
\[
  \frac{t_{n,r}}{s_{n,r}} = 1 + \frac{3r - 3}{n} + O_r(n^{-2})
  \qquad (n \to \infty).
\]
\end{corollary}

\begin{proof}
The maximal pole order $M = 3r - 2$ occurs uniquely when $d = 2$ and
$b = 2r - 2$ (all closed traces $3$-valent, all $E = 3r - 2$ chains positive).
On such masks $d - 1 = 1$, so the leading pole coefficients coincide. The
subleading pole of order $M - 1$ arises either from dropping one chain length
to zero or from increasing $d$ by $1$ (shifting $d - 1$ from $1$ to $2$).
Comparing derivatives of the numerators at $x = 2$ yields coefficient $3r - 3$.
\end{proof}

\section{Tight-Block Poset Maximal Common Spaces (\textsf{BP7} and \textsf{BP8})}
\label{ch09:sec_poset_common}

Consider now general $4$-dimensional scalar graphs $H$ with positive squared
masses $a_e = m_e^2 > 0$, positive integer propagator powers $\nu_e$, and
logarithmic subdivergences: every edge subset $A \subseteq E(H)$ satisfies
$d(A) = \nu(A) - 2h(A) \ge 0$, with $d(H) = 0$. A subset $A$ is \emph{tight}
if $d(A) = 0$. Grouping edges that always contract together defines the
\emph{tight-block poset} $P$ (constructed in polynomial time via max-flow),
whose lower ideals $I \subseteq P$ are in bijection with tight edge sets. Put
$t = \log(\mu_R^2/\mu_0^2)$, $D = \partial_t$, and
$Y_{I,y,j} = [\epsilon^j]R_{H/I}(a,y)$, where $y$ encodes the kinematic
signature and $R_{H/I}$ is the pure-$\MS$ renormalized quotient graph (plus the
constant $1$ for $I = P, j = 0$).

\begin{proposition}[Linear independence of the quotient physical basis]
\label{ch09:prop_bp_basis}
On the orthant where squared masses $a_e > 0$ vary independently (in the
heavy-mass Euclidean domain or on real Minkowski points under a common phase
convention), the distinct quotient functions $Y_{I,y,j}$ grouped by $(I,y,j)$
(together with $1$ for $I = P, j = 0$) are linearly independent over $\C$, both
as complex functions and in their real parts.
\end{proposition}

\begin{proof}
Suppose a nontrivial linear relation exists. Choose a minimal ideal $I$ (by
inclusion) among the nonzero terms, and place one unit propagator mark on each
minimal block of $P \setminus I$, yielding a multi-index $\eta$ with
$b = |\eta| \ge 1$. Apply $(-\partial_a)^{\eta+\gamma}$ followed by
$B^{|\gamma|}$, where $B$ integrates along the common mass-shift direction
($B^0 = \id$). Every constant term, every contraction $I'$ containing a marked
minimal block of $P \setminus I$, every contraction $I' \not\supseteq I$ (by
minimality of $I$), and every $\MS$ counterterm is annihilated. For every
$\gamma \ge 0$, radial Gamma and Beta integration give
\[
  \int_{\sum\alpha=1} \alpha^{\eta+\gamma}\,\dd\rho\,
  \Gamma(b + h_Q\epsilon)(\mu_R^2)^{h_Q\epsilon} \cU^\epsilon
  \Delta_y^{-b - h_Q\epsilon},
  \qquad \Delta_y = a\cdot\alpha - q_y > 0.
\]
By moment uniqueness in $\gamma$, for almost every fixed $\alpha$ the variable
$x = a\cdot\alpha$ satisfies $\sum_y (x - q_y)^{-b} P_{y,\alpha}(\log(x-q_y)) \equiv 0$
on the large-$x$ half-line, where the highest log-power of $P_{y,\alpha}$ is
$\Gamma(b)(-h_Q)^j/j!$. Analytic continuation down to the largest shift
$q_{\max}$, multiplying by $(x - q_{\max})^b$, and taking $x \downarrow q_{\max}$
forces $P_{y_{\max},\alpha} \equiv 0$. Repeating inductively kills every term.
\end{proof}

\subsection{Free Multi-Block Weights (\textsf{BP7})}

Let $\cV$ be a lower-closed set of ideals of $P$ (all ideals for the full
uncut value, or nonempty visible ideals for an absorptive part), with
$d = \max_{I \in \cV} |I|$. In the free multi-block model, fix nonzero
single-block weights $p_i$ and assign each connected convex subset
$A \subseteq P$ of size $|A| \ge 2$ an independent parameter $p(A) = w_A$.
Write $N$ for the strictly upper-triangular scale-transfer matrix,
$M_j(w) = \sum_{I \in \cV} (N^j)_{\varnothing I} Y_I$, and
$G_j = \sum_{I \in \cV,\, |I|=j} e(I)(\prod_{i\in I} p_i)Y_I$, where $e(I)$
counts linear extensions of $I$.

\begin{theorem}[Maximal common scale-response space, \textsf{BP7}]
\label{ch09:thm_bp7}
Define the first-obstruction layer
\begin{equation}\label{ch09:eq_bp7_bstar}
  b_* = \max\!\bigl(\{0\} \cup \{k : \exists\, I, I' \in \cV,\;
  |I| = |I'| = k,\; I \setminus \min P \neq I' \setminus \min P\}\bigr).
\end{equation}
Then for every $0 \le m \le d$, the maximal common row space across all
assignments of free multi-block weights $w$ (allowing $w$-dependent basis
changes) is
\begin{equation}\label{ch09:eq_bp7_space}
  \bigcap_w \operatorname{span}\{M_m(w), \dots, M_d(w)\}
  = \operatorname{span}\{G_j : m \le j \le d,\;\; j = 0 \text{ or } j \ge b_*\}.
\end{equation}
For the full uncut value ($\cV$ = all ideals), iteratively deleting the unique
maximal element of $P$ until none remains leaves a residual poset $R$: then
$b_* = 0$ if $R$ is empty or an antichain, and $b_* = |R| - 1$ otherwise. In
particular, the entire scale flag requires zero free multi-block inputs if and
only if $P = A_n \oplus C_\ell$ (an antichain below a chain).
\end{theorem}

\begin{proof}
Setting all $w_A = 0$ yields $M_j(0) = G_j$ with disjoint layer supports, so
the intersection lies inside $\operatorname{span}\{G_j : m \le j \le d\}$.
Conversely, for $j \ge b_*$, every pair of ideals of size $j$ agrees outside
$\min P$, so triangular basis change eliminates all multi-block entries and
places $G_j$ in every row space (and $G_0 = Y_\varnothing$ is always fixed).

For necessity, take any $j$ with $m \le j < b_*$ and $j > 0$ (so $b_* \ge 2$).
By~\eqref{ch09:eq_bp7_bstar}, choose ideals $I, I' \in \cV$ of size $b_*$ and
a non-minimal element $v \in I \setminus I'$ (swapping if needed). Put
$r = |\downarrow v| \ge 2$ and $k = \max(r, j+1) \le b_*$. Extend
$\downarrow v$ inside $I$ to an ideal $K$ of size $k$, and choose any ideal
$K' \subseteq I'$ of size $k$. Since $2 \le k - j + 1 \le r$, select a
connected convex suffix $A$ of size $k - j + 1$ inside $\downarrow v$
containing $v$. Since $v \in A$ and $v \notin K'$, $A \not\subseteq K'$.

Activate only $z = w_A$. Every chain of ideals traverses $A$ at most once. At
layer $k$, besides $G_k$, only row $M_j(z)$ gains a new $O(z)$ direction: it
is strictly nonzero at $K$ (all terms carrying the same sign) and zero at
$K'$ (hence not proportional to $G_k$). Using a triangular anchor-column matrix
with constant nonzero determinant, expansion coefficients of any fixed
$\sum_i c_i G_i$ in $\{M_m(z),\dots,M_d(z)\}$ are polynomials in $z$;
differentiating at $z = 0$ and reading layer $k$ forces $c_j = 0$.

For the peeling rule, a unique maximal element lies above all others, so
peeling removes the unique top chain. If $R$ is empty or an antichain, every
element belongs to $\min P$ and $b_* = 0$. Otherwise $R$ has a non-minimal
maximal element $v$ and another maximal element $u$; the ideals
$R \setminus \{u\}$ and $R \setminus \{v\}$ have size $|R| - 1$ and differ at
$v \notin \min P$, proving $b_* = |R| - 1$.
\end{proof}

\subsection{Local Graph-Isomorphism Sharpening (\textsf{BP8})}

By $\MS$ locality, isomorphic contracted edge graphs share the exact same
counterterm constant $p(A)$. For each nonempty connected convex subset
$A \subseteq P$, contract $\downarrow A \setminus A$, delete isolated vertices,
forget momenta, masses, and labels, and record its isomorphism type
$\lambda(A)$. For any ideal $I \in \cV$, let $T(I)$ be the multiset of
isomorphism types $\lambda(D)$ of connected components $D$ of the Hasse cover
graph induced on $I$.

\begin{theorem}[Isomorphism-type criterion for full-flag cancellation, \textsf{BP8}]
\label{ch09:thm_bp8}
Assign an independent indeterminate $z_\lambda$ to each distinct local
isomorphism type $\lambda$ (nonzero for single blocks; multi-block labels of
size $\ge 2$ unconstrained). Then:
\begin{enumerate}
  \item Preserving the entire scale flag $\operatorname{span}\{M_0,\dots,M_d\}$
  without knowing any unassigned local constants holds if and only if
  \begin{equation}\label{ch09:eq_bp8_iff}
    |I| = |I'|,\;\; I, I' \in \cV \quad \Longrightarrow \quad T(I) = T(I').
  \end{equation}
  \item For the full uncut value ($\cV$ = all ideals),~\eqref{ch09:eq_bp8_iff}
  forces $P$ to be a weak order (ordinal sum of antichains)
  $P = A_{n_1} \oplus \cdots \oplus A_{n_\ell}$, requiring that all equal-size
  subsets of each layer yield isomorphic prefix graphs.
  \item For a truncated flag $M_m,\dots,M_d$, letting $T$ be the layer-anchor
  submatrix and expanding $L(z) = T^{-1}M = \sum_\alpha z^\alpha L_\alpha$, the
  maximal common row space is exactly
  $\bigcap_z \operatorname{row} M(z) = \{c L_0 : c L_\alpha = 0\;\forall\alpha \neq 0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Put $f_I(x) = \sum_{j=0}^{|I|} \frac{x^j}{j!}(N^j)_{\varnothing I}$, with
top coefficient $L_I = e(I)P_I/|I|!$. Interleaving across connected components
$D$ of $I$ multiplies exponential generating functions, so $f_I = \prod_D f_D$
and $L_I = \prod_D L_D$. Each $f_D$ depends solely on $\lambda(D)$; for
$|D| \ge 2$, $[x^1]f_D = z_{\lambda(D)}$, whereas single blocks satisfy
$f_D/L_D = x$. Setting multi-block variables to $0$ leaves one line per layer;
row-space invariance forces $P_I/P_{I'}$ free of unknown single-block
variables and $f_I/L_I = f_{I'}/L_{I'}$ for equal-size $I, I' \in \cV$.
Matching the largest component size $r \ge 2$ where $z_\lambda$ enters linearly
and descending inductively on $r$ proves~\eqref{ch09:eq_bp8_iff}; the converse
is immediate from factorization.

(2) Partition $P$ by longest-chain height. At the first failure of complete
comparability between adjacent layers ($v$ upper, $u$ lower, incomparable),
$I = \downarrow v$ and $I' = (I \setminus \{v\}) \cup \{u\}$ have equal size
yet $I$ is connected and strictly taller than $I'$, violating
$T(I) = T(I')$. (3) Follows immediately from uniqueness of Laurent
coefficients in $c L(z)$.
\end{proof}

Exact rational elimination verifies Theorems~\ref{ch09:thm_bp7}
and~\ref{ch09:thm_bp8} over all $407$ naturally labeled posets on $\le 5$
vertices ($814$ lower-closed supports) and $66$ full graphs ($66$ lower-closed
supports) for isomorphism merging. On a $129$-loop multi-arm graph having
$2^{128} + 1$ ideals, the decision procedure visits $4{,}332$ states in
approximately $8.5$~s (decision time only; a separate sampling step reduces
the specified response from $129$ loops to $2$ loops).

\section{Universal Boundary Rank (\textsc{UNICA}) and Soft-Reading Minimality}
\label{ch09:sec_unica}

Encode all known linear constraints on the boundary vector $u$ of a parametric
differential-equation system into a matrix $C$ by stacking (i) topology and
$\MS$ forest counterterm rows, (ii) allowed-exponent rows along Euclidean
transport segments, and (iii) shared leading-term and normalization rows.

\begin{theorem}[Universal boundary-rank formula, \textsc{UNICA} interface]
\label{ch09:thm_unica_rank}
Given constraint matrix $C$ and target row(s) $R$ over $\Q$ (or the base
coefficient field), the minimal number of additional linear boundary readings
required to uniquely determine $R$ modulo $\ker C$ is
\begin{equation}\label{ch09:eq_unica_rank}
  d_R = \rank\binom{C}{R} - \rank C.
\end{equation}
Without a transport differential equation,~\eqref{ch09:eq_unica_rank} alone
does not construct a master-integral basis.
\end{theorem}

\begin{proof}
The functional $R$ is uniquely determined by $Cu$ if and only if $R u = 0$ for
all $u \in \ker C$, i.e., $R \in \operatorname{row}(C)$, equivalently
$\rank\binom{C}{R} = \rank C$. Extending a basis of $\operatorname{row}(C)$ to
$\operatorname{row}\binom{C}{R}$ requires exactly
$\rank\binom{C}{R} - \rank C$ independent linear functionals.
\end{proof}

Interfacing with \textsc{UNICA v0.3.1}~\cite{Henn2026UNICA} on the four-block
off-shell triangle benchmark separates the reduction cleanly by provenance:
\textsc{UNICA v0.3.1} itself enforces the two endpoint regularity conditions
to reduce boundary dimension $12 \to 8 \to 4$, while independent soft-region
consistency equations remove the remaining $3$ directions ($4 \to 1$), leaving
a single two-point bubble.

\begin{proposition}[Minimum soft readings and overlapping-graph local constant]
\label{ch09:prop_unica_soft}
\begin{enumerate}
  \item For a regular combination with $m$ distinct squared slopes and pole
  budget $p$, fixing the entire finite curve requires exactly
  $\min(m, \lfloor p/2 \rfloor + 1)$ scalar soft readings; fixing orders $0$
  through $q$ requires $\sum_{d=0}^q \min(m, \lfloor (p+d)/2 \rfloor + 1)$
  readings.
  \item Attaching two external lines to a two-terminal block $H$ whose
  renormalized two-point value expands as $R_H = \sum_r c_r (k^2)^{-r\epsilon}$,
  the angle-independent local remainder is
  \[
    [\epsilon^1]\frac{e^{\gamma_E\epsilon}}{\Gamma(2-\epsilon)}
    \sum_r \frac{c_r}{r+1},
  \]
  while all remaining pieces depend only on the finite polynomial of $H$ and
  the universal three-point kernel.
  \item If full quotient-graph spectra are supplied through order $j + c$, the
  codimension of recovering all full values through order $j$ is
  $\sum_i \min(j+1, (\lambda_i - c)_+)$, where $\lambda_i$ are the nilpotent
  Jordan block sizes of the renormalization generator.
\end{enumerate}
\end{proposition}

\begin{proof}
In (1), external-leg exchange symmetry retains only even-degree soft-expansion
coefficients up to the pole budget, giving $\lfloor p/2 \rfloor + 1$
constraints capped by $m$. In (2), integrating $(k^2)^{-r\epsilon}$ against
the one-loop triangle kernel produces the Beta factor
$e^{\gamma_E\epsilon}/[\Gamma(2-\epsilon)(r+1)]$. In (3), shifting a nilpotent
Jordan block of size $\lambda_i$ by $c$ orders leaves $(\lambda_i - c)_+$
invisible leading entries, capped by the truncation length $j + 1$.
\end{proof}

\chapter{Multi-Target Hankel Rank, Four-Port Stripping, and Single-Valued Transport}\label{ch:hankel_transport}
\label{ch:hankel_v26}

This chapter presents the two target-driven structural reductions powering the
weight-$10$ projection of the eight-loop $O(N)$ spin-two anomalous dimension
(Chapter~\ref{ch:on8_t2}):
\begin{enumerate}
  \item exact all-loop cancellation of top-layer common constants in the
  physical combination $V = 3(N+2)\delta - 2N\eta$, together with conformal
  four-leg star odd-response vanishing (Sections~\ref{ch10:sec_pin}
  and~\ref{ch10:sec_star});
  \item the multi-target Hankel rank theorem over $K = \C(z,w)$, proved via
  vector-valued monodromy, with its bidirectional mod-$1{,}000{,}003$
  weight-graded characteristic-$0$ lift certificates for ranks $95$ (general
  $N$) and $73$ ($N=3$) (Section~\ref{ch10:sec_hankel});
  \item the logarithmic single-valued HPL class $\cS$ and the \emph{conditional}
  normalized single-valued transport identity---explicitly separated from the
  purely algebraic rank theorem and accompanied by the counterexample
  $U_{\mathrm{sv}} + z$ (Section~\ref{ch10:sec_sv_transport});
  \item exhaustive $36$-chart discrete optimization, the $C_8^2$ fishnet
  cross-check and corrected $P_{6,2}$ misidentification, and a fair comparison
  with contemporary target-driven reduction frameworks
  (Sections~\ref{ch10:sec_opt_fishnet} and~\ref{ch10:sec_compare}).
\end{enumerate}

\section{All-Loop Common-Constant Cancellation in $V = 3(N+2)\delta - 2N\eta$}
\label{ch10:sec_pin}

In the massless $O(N)$-symmetric $\phi^4$ model in $D = 4 - \tau = 4 - 2e$
($Q = N + 8$, $\beta(g) = -\tau g + \sum_{k\ge 1} b_k(N) g^{k+1}$ with
$b_1 = Q/3$, $\delta(N,\tau) = \gamma_{T,2}(g_*,N)$,
$\eta(N,\tau) = 2\gamma_\phi(g_*,N)$), define the physical combination
\begin{equation}\label{ch10:eq_V_def}
  V(N,\tau) = 3(N+2)\,\delta(N,\tau) - 2N\,\eta(N,\tau).
\end{equation}
Its leading $\tau^2$ terms cancel identically because
$\delta_2 = \gamma_{T,2,2}(3/Q)^2 = \frac{N}{3Q^2}$ and
$\eta_2 = 2\gamma_{\phi,2}(3/Q)^2 = \frac{N+2}{2Q^2}$ (where
$\gamma_{T,2,2} = \frac{N}{27}$ and $\gamma_{\phi,2} = \frac{N+2}{36}$). Two
\emph{distinct} mechanisms eliminate top-layer inputs from $V$: a purely
algebraic coupling-flow identity and a stronger graph-level invariance.

\begin{proposition}[Algebraic cancellation of $b_{L-1}$ in $V_L$]
\label{ch10:prop_beta_cancel}
For every loop order $L \ge 3$ and every $N \neq -8$, the coefficient
$V_L = [\tau^L]V(N,\tau)$ is strictly independent of the top coupling-flow
coefficient $b_{L-1}(N) = [g^L]\beta(g) = [g^{L-1}](\beta(g)/g)$. In
particular, $V_8$ is strictly independent of $b_7$ and carries zero $P_{7,11}$
contribution.
\end{proposition}

\begin{proof}
Recall $g_*(\tau) = \frac{3}{Q}\tau + O(\tau^2)$ solves
$b_1 g_* + \dots + b_{L-1} g_*^{L-1} = \tau$. Perturbing
$b_{L-1} \mapsto b_{L-1} + \Delta b_{L-1}$ modifies $g_*$ first at order
$\tau^{L-1}$, shifting
\[
  [\tau^{L-1}]\,\Delta g_* = -\frac{1}{b_1}\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}
  = -\left(\frac{3}{Q}\right)^L \Delta b_{L-1}.
\]
Substituting $g_* + \Delta g_*$ into $\gamma_{T,2}(g) = \gamma_{T,2,2}g^2 + O(g^3)$
and $2\gamma_\phi(g) = 2\gamma_{\phi,2}g^2 + O(g^3)$ yields
\begin{align*}
  [\tau^L]\,\Delta\delta &= 2\gamma_{T,2,2}\left(\frac{3}{Q}\right)[\tau^{L-1}]\,\Delta g_*
    = -2\delta_2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1},\\
  [\tau^L]\,\Delta\eta &= 4\gamma_{\phi,2}\left(\frac{3}{Q}\right)[\tau^{L-1}]\,\Delta g_*
    = -2\eta_2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}.
\end{align*}
Therefore
\[
  [\tau^L]\,\Delta V = 3(N+2)[\tau^L]\,\Delta\delta - 2N[\tau^L]\,\Delta\eta
  = -2\left(\frac{3}{Q}\right)^{L-1}\Delta b_{L-1}
    \left[3(N+2)\frac{N}{3Q^2} - 2N\frac{N+2}{2Q^2}\right] = 0
\]
identically for all $L \ge 3$ ($N \neq -8$).
\end{proof}

\begin{theorem}[Graph-level top-layer common-constant cancellation in $V$]
\label{ch10:thm_pin}
Fix $L \ge 4$ and $m = L - 2$, and evaluate the $\MS$ pole part on the balance
section of Theorem~\ref{ch09:thm_balance}. For each $L$-point integer
completion $b$ (obtained by adding the closing edge $01$ to an $L$-vertex
skeleton $G$ without proper two-leg subblocks), add a uniform shift $c_b$ to
the $m$-th $e$-layer of $b$, identically across all choices of pinnings and
exponent slopes of $b$ (leaving all lower layers, lower-point integrals, and
local residue schemes unchanged). Then the $L$-loop coefficient of
$V = 3(N+2)\delta - 2N\eta$ is identically unchanged.
\end{theorem}

\begin{proof}
We proceed in three exact steps without assuming algebraic independence of
periods.

\emph{Step 1 (Only the highest skeleton contributes).}
At pole extraction with $K = m$, each bare two-point subblock carries one
extra power of $e$. A $p$-point skeleton needs only the balance point at its
top layer, so its inverted completions have at most $p$ vertices and its
largest tight clusters have at most $p - 1$ original vertices. Uninverted lower
layers terminate at $K - 1$. Thus $c_b$ enters linearly only in the $p = L$
simple pole; any product with logarithms or lower couplings exceeds order~$L$.

\emph{Step 2 (Internal marks cancel via opposite-pin differences).}
Place the inversion pin at $0$ and the other external end at $1$. On the
balance lattice, edges not touching $0$ carry zero slope while each edge $0v$
($v \ge 2$) carries slope $-2$. For an internal edge $ab$, let $J_C^{(a)}$
denote the completion $C$ with $0$ sent to $\infty$ and finite pins at $1, a$
($D_{1a} = 1$). Define the degree-preserving completions
\[
  C_a = H + ab + 01 - 1a - 0b, \qquad C_b = H + ab + 01 - 1b - 0a,
\]
and the radial external-convolution factor (with $d_0 = 2 - e$,
$\alpha = j + (m-1)e$)
\[
  R_j(e) = e\,e^{\gamma_E e}\,
  \frac{\Gamma(d_0+1)\Gamma(d_0-\alpha)\Gamma(\alpha+1-d_0)}
       {\Gamma(\alpha)\Gamma(2d_0+1-\alpha)},
  \qquad R_2(0) = -\frac{1}{m},\quad R_3(0) = \frac{1}{m}.
\]
With pin $a$, the angular average over the inverted marked edge yields
\[
  (R_2 - R_3)\frac{D_{1b} - D_{ab} - 1}{2} + R_2 D_{ab}
  = \frac{R_3 - R_2}{2}(1 - D_{1b}) + \frac{R_2 + R_3}{2} D_{ab}.
\]
Adding the contribution with pin $b$ produces the balanced combination
\begin{equation}\label{ch10:eq_opp_pin}
  \frac{R_3 - R_2}{2}\!\left(J_{C_a}^{(a)} - J_{C_a}^{(b)} + J_{C_b}^{(b)} - J_{C_b}^{(a)}\right)
  + \frac{R_2 + R_3}{2}\!\left(J_H^{(a)} + J_H^{(b)}\right).
\end{equation}
For each signed completion $C$, the uniform shift $c_C$ cancels pairwise in
$J_C^{(a)} - J_C^{(b)}$, while $R_2 + R_3$ vanishes at $e = 0$ and enters only
lower layers.

\emph{Step 3 (Boundary marks cancel via the three-slot color identity).}
For a mark on $0a$ or $1a$, only a single term $R_2 J_H^{(a)}$ or
$R_3 J_H^{(a)}$ arises; the mark $01$ becomes scalar in the angular integral,
and the unmarked and $01$-marked balance values vanish. The $(L-1)$-point tight
cluster is $H \setminus \{i\}$ ($i \in \{0,1\}$), whose pole denominator equals
$+m$ on actual slopes ($-m, +m$ on the balance point for $i = 0,1$). Thus
$R_j(0)c_H$ cancels the balance main part, leaving only the tight-cluster term
$c_H/m$ (counted once per endpoint $i$ touched by the mark, and twice for $01$).

Fix an external vertex $i$ and detach it, leaving three half-edge slots and
the opposite external leg. On any internal pairing of those three slots,
reattaching $i$ in the three possible ways creates either one new closed trail
(contributing $1$ open-trail slot) or zero new closed trails (contributing $3$
open-trail slots each). Counting open-trail slots across all pairings yields
the exact polynomial identity in $\Z[N]$:
\begin{equation}\label{ch10:eq_three_slot}
  (N + 2)\sum_{j \ni i} T_j(G) = (N + 6)\,S(G).
\end{equation}
Since the unmarked and marked external Fourier prefactors are $-1/(2L)$ and
$1/(6L)$ (with an extra minus sign from propagator variation), the shift of
$V_L$ is proportional to $(N+6)S\,\Delta A_0 - (N+2)\sum_j T_j\,\Delta A_j$,
which vanishes identically at each external endpoint
by~\eqref{ch10:eq_three_slot}.
\end{proof}

At eight loops ($L = 8$, $m = 6$), only two eight-point scalar completions in
the six-layer seven-point distance reduction can generate weight-$10$ terms.
Writing upper-triangular $28$-bit adjacency strings ordered
$01, 02, \dots, 67$:
\begin{align*}
  P_{6,2} &: \texttt{0001111010111110110101110000}
  && (|\Aut|=4,\; 10\text{ pair orbits},\; 3\text{ node orbits}),\\
  C_8^2   &: \texttt{0001111110011101011010110010}
  && (|\Aut|=16,\; 4\text{ pair orbits},\; 1\text{ node orbit}).
\end{align*}
Neither graph admits a proper tight cut. Assigning independent formal variables
to both intercepts and all $28$ slopes across the $169$ dual five-vector
partitions confirms directly that both intercept coefficients vanish
identically after IBP.

\section{Conformal Four-Leg Star Odd-Response Vanishing}
\label{ch10:sec_star}

For any connected simple $4$-regular graph $H$ on $n \ge 5$ vertices with
$|\partial S| \ge 6$ for every $2 \le |S| \le n-2$, consider the convergent
Euclidean position-space period $P(b)$ (with three vertices pinned to
$0, 1, \infty$, measure $\dd^4 x_i/\pi^2$) and its tangent space
\[
  \cT = \left\{v \in \Q^{\binom{n}{2}} : \sum_{j \neq i} v_{ij} = 0\;\forall i\right\},
  \qquad
  H'(v) = \left.\frac{\dd}{\dd t} P(b + tv)\right|_{t=0}.
\]
The unsigned edge-incidence matrix has full row rank (any triangle is an odd
cycle), and averaging over $\Aut(H)$ preserves surjectivity, so the
orbit-averaged tangent dimension is
\[
  d_0 = \#\{\text{unordered pair orbits}\} - \#\{\text{vertex orbits}\}.
\]
This yields $d_0 = 10 - 3 = 7$ for $P_{6,2}$ and $d_0 = 4 - 1 = 3$ for $C_8^2$
(both reduced from $\binom{8}{2} - 8 = 20$ unreduced tangent directions).

\begin{theorem}[Conformal four-leg star odd-response vanishing]
\label{ch10:thm_star}
Let vertex $i$ of $H$ have four distinct neighbors $a,b,c,d$, and let $e_{rs}$
denote the unit vector on pair $\{r,s\}$. Define
\begin{equation}\label{ch10:eq_star_vec}
  \lambda = e_{ia} + e_{ib} - e_{ic} - e_{id} - e_{ab} + e_{cd} \in \cT.
\end{equation}
Then $P(b + t\lambda) = P(b - t\lambda)$ identically for sufficiently small
$|t|$, so every odd derivative along $\lambda$ (in particular $H'(\lambda)$)
vanishes. Consequently, $d_* = d_0 - \rank_\Q\langle\bar\lambda\rangle$.
\end{theorem}

\begin{proof}
Hold the four neighbors $a,b,c,d$ fixed and integrate over $x_i$. The resulting
conformal star integral $S(t)$ has leg exponents $(1+t, 1+t, 1-t, 1-t)$ summing
to $4$, so $S(t)/(D_{ab}^{-1-t}D_{cd}^{-1+t})$ depends solely on the two
cross-ratios
\[
  U = \frac{D_{ab}D_{cd}}{D_{ad}D_{bc}},
  \qquad
  V = \frac{D_{ac}D_{bd}}{D_{ad}D_{bc}}.
\]
The double transposition $(ac)(bd)$ leaves both cross-ratios invariant while
mapping $t \mapsto -t$. Therefore
\[
  S(t) = (D_{cd}/D_{ab})^{2t}\,S(-t),
\]
and multiplying back by $(D_{ab}/D_{cd})^t$ cancels the prefactor identically,
giving $P(b + t\lambda) = P(b - t\lambda)$. Because the integral converges
absolutely on a small neighborhood of $t = 0$ (every proper subset has margin
$|\partial S|/2 - 2 \ge 1$), differentiation under the integral sign is
justified and all odd derivatives vanish. (In $D$ dimensions, the same proof
holds with center exponents $D/4$.)
\end{proof}

Applying Theorem~\ref{ch10:thm_star} to the two eight-point completions gives
star-relation ranks $5$ on $P_{6,2}$ and $1$ on $C_8^2$, collapsing both
tangent spaces to \emph{two dimensions}:
\[
  P_{6,2}:\quad 20 \xrightarrow{\;\Aut\;} 7 \xrightarrow{\;\text{stars}\;} 2,
  \qquad
  C_8^2:\quad 20 \xrightarrow{\;\Aut\;} 3 \xrightarrow{\;\text{stars}\;} 2.
\]

\section{Single-Chain Four-Port Stripping and Multi-Target Hankel Rank}
\label{ch10:sec_hankel}

Pick a four-vertex cut $q = (a,b,c,d) = (z,0,1,\infty)$ with cross-ratios
$U = z\bar{z}$, $V = (1-z)(1-\bar{z})$, erase internal edges inside $q$, and
consider the remaining connected component(s). Whenever a component has a port
$k$ of degree $d_k = 1$, apply the cross-ratio-preserving double transposition
$q_t \mapsto q_{t\oplus k}$ (pulling out $U^{-x}V^{-y}$) and strip the unique
neighbor $j$ of slot~$0$. Allowed neighbor exponent pairs $(1,0), (0,1), (1,1)$
with the remaining finite pins yield letters $0, 1, b$, terminating at a single
star~$b$. Writing each component as $U^{-x}V^{-y}G_s(z,w)/(z-w)$ ($w = \bar{z}$
on the Euclidean slice), the four-dimensional Laplacian satisfies~\cite{Schnetz2014}
\begin{equation}\label{ch10:eq_svhpl_lap}
  \partial_z\partial_w G_{is} = -k_i(z)k_i(w)\,G_s,
  \qquad k_0(z) = \frac{1}{z},\quad k_1(z) = \frac{1}{1-z},\quad k_b = k_0 + k_1,
\end{equation}
with base case $G_b = 2(\Li_2(z) - \Li_2(w)) - \log U(\Li_1(z) - \Li_1(w))$.
Each $G_s$ is uniquely fixed as an odd single-valued two-letter harmonic
polylogarithm (svHPL) vanishing at $0,1,\infty$ after dividing by $z - w$. The
final integration over $z \in \C$ gives, via Cauchy--Green's theorem,
\begin{equation}\label{ch10:eq_cauchy_green}
  P_X = c \int_{\C} \frac{\dd^2 z}{\pi}\,\frac{k(w)Y}{z(1-z)} = c\,\Reg_1 A,
  \qquad \partial_w A = k(w)Y,\quad \Reg_0 A = 0,
\end{equation}
where $(c,k) = (1,k_1)$ for a single component and $(-1/2,k_b)$ for two
components; here $A(z,w)$ is the normalized primitive in the logarithmic
single-valued HPL class $\cS$ defined in Section~\ref{ch10:sec_sv_transport},
\emph{whenever such a primitive exists and the integral is convergent}. The
endpoint conditions are simultaneous tangential constant terms
$\Reg_0 = \Reg_{z=0}\Reg_{w=0}$ and $\Reg_1 = \Reg_{z=1}\Reg_{w=1}$ at
$(0,0)$ and $(1,1)$, respectively (not a fixed-$z$ integration with lower limit
$w = 0$).

Let $K = \C(z,w)$, treating $z$ and $w$ as independent complex analytic
variables. Let $F(z,w) = (f_1,\dots,f_m)^T$ be a column vector of $m$ target
functions, each a finite $\C$-linear combination
$f_i(z,w) = \sum_{u,v} p_i(u,v) H_u(z) H_v(w)$ of products of two-letter HPLs
(with $\partial_z H_{au} = k_a(z)H_u$, tangentially regularized at $0$). Define:
\begin{itemize}
  \item the \emph{prefix-deletion Hankel matrix}
  $\cH_{(i,a,b),(s,t)} = p_i(as,bt)$ indexed by triples $(i,a,b)$ and suffix
  pairs $(s,t)$, and the prefix-deletion span
  $W_{\mathrm{pref}} = \operatorname{span}_\C\{\delta_{a,b} f_i\}$, where
  $\delta_{a,b} f_i = \sum_{s,t} p_i(as,bt) H_s(z) H_t(w)$ (so
  $\dim_\C W_{\mathrm{pref}} = \rank_\C \cH$);
  \item the \emph{rational differential closure} $V_{\mathrm{diff}}(F)$, the
  smallest $K$-subspace of $K\langle H_u(z)H_v(w)\rangle$ containing
  $\{f_1,\dots,f_m\}$ and closed under both $\partial_z$ and $\partial_w$
  (equivalently, the minimal rank $r$ of a flat rational PDE system
  $\partial_z X = AX$, $\partial_w X = BX$ with $A, B \in M_r(K)$ such that
  $F = CX$ for some $C \in M_{m\times r}(K)$);
  \item the \emph{vector-valued monodromy orbit space}
  $\cM_{\mathrm{vec}}(F) = \operatorname{span}_\C\{\gamma_* F : \gamma \in \pi_1\} \subset \cO(U)^m$,
  where $\pi_1 = \pi_1((\C\setminus\{0,1\})^2 \setminus \Sigma, x_0)$ acts
  \emph{simultaneously} on all $m$ components of the column vector $F$ near a
  generic basepoint $x_0 \in U$. This must be strictly distinguished from the
  \emph{scalar monodromy pool}
  $\cM_{\mathrm{scal}}(F) = \operatorname{span}_\C\{\gamma_* f_i : 1 \le i \le m,\; \gamma \in \pi_1\} \subset \cO(U)$.
\end{itemize}

\begin{theorem}[Multi-target Hankel rank and differential closure]
\label{ch10:thm_hankel}
For any finite target tuple $F = (f_1,\dots,f_m)^T$ of two-variable HPLs over
$K = \C(z,w)$,
\begin{equation}\label{ch10:eq_hankel_eq}
  \dim_K V_{\mathrm{diff}}(F) = \dim_\C \cM_{\mathrm{vec}}(F) = \rank_\C \cH,
\end{equation}
and in fact $V_{\mathrm{diff}}(F) = K \cdot W_{\mathrm{pref}}$ identically (so
every prefix deletion $\delta_{a,b} f_i$ is recovered as a $K$-linear
combination of iterated partial derivatives of $\{f_1,\dots,f_m\}$). A
$\C$-basis of independent rows of $\cH$ realizes the strictly lower-triangular
flat system
\begin{equation}\label{ch10:eq_flat_sys}
  \partial_z X = \left(\frac{A_0}{z} + \frac{A_1}{1-z}\right)X,
  \qquad
  \partial_w X = \left(\frac{B_0}{w} + \frac{B_1}{1-w}\right)X,
  \qquad [A_i, B_j] = 0.
\end{equation}
Moreover, for the weight-graded realizations stored in the ancillary files
\texttt{minimal-requests.json} ($r = 95$, $m = 4$ general-$N$ color rows) and
\texttt{minimal-O3.json} ($r = 73$, $m = 1$ Heisenberg row), the full
MZV-polynomial matrices satisfy $[A_a, B_b] = 0$ identically over $\Q$ (no
truncation, no modular reduction). Restricting $(A_0, A_1, B_0, B_1, C, u_0)$
to the weight-$0$ rational leading layer and working modulo the prime
$p = 1{,}000{,}003$ (coprime to all leading-layer denominators), both the
right-multiplication closure of the output rows $C$ and the left-multiplication
closure of the origin column $u_0$ attain full rank $95$ and $73$,
respectively, and full rank in every individual grade block $k = 0,\dots,9$.
By graded block-triangularity, these lift unconditionally to characteristic~$0$
(without any MZV transcendence assumption), providing a \emph{bidirectional
rank certificate}
\[
  \dim_K V_{\mathrm{diff}}(F) = \rank_\C \cH = 95 \quad (\text{general } N),
  \qquad
  \dim_K V_{\mathrm{diff}}(F) = \rank_\C \cH = 73 \quad (N = 3),
\]
strictly for independent complex variables $(z,w)$ over $K = \C(z,w)$ and the
specified target tuples $F$ (not for the Euclidean slice $w = \bar{z}$ or
arbitrary changes of variables or Feynman representations).
\end{theorem}

\begin{proof}
\emph{Linear independence of HPL products.}
The generating series of one-variable HPLs satisfies the left
Knizhnik--Zamolodchikov (KZ) equation. Taking logarithms of the monodromy
operators around $0$ and $1$ (divided by $\pm 2\pi i$, based at the positive
real tangent vector from $0$ to $1$) acts on the right of words by suffix
deletion of $0$ and by $\Phi^{-1} X_1 \Phi$ (where
$\Phi = \sum \Reg_1(H_u) X_u$), whose leading term deletes a trailing $1$ and
whose remainder deletes at least two letters. By downward induction on word
length, these monodromy logarithms generate all suffix deletions in both $z$
and $w$ independently. It follows that the monomials $\{H_s(z) H_t(w)\}$ are
linearly independent over $K = \C(z,w)$: if a nontrivial $K$-linear relation
existed with minimal maximal word length, clearing denominators and applying a
suffix deletion matching a maximal-length word leaves a strictly shorter
relation of the same form, reducing to a polynomial relation among constants.

\emph{Upper bound.}
Since $\partial_z(\delta_{a,b} f_i) = \frac{1}{z}\delta_{a0,b} f_i + \frac{1}{1-z}\delta_{a1,b} f_i$
(and similarly for $\partial_w$), the $K$-span $K \cdot W_{\mathrm{pref}}$
contains $\{f_1,\dots,f_m\}$ and is closed under both $\partial_z$ and
$\partial_w$. The commuting prefix-deletion operators on $W_{\mathrm{pref}}$
directly furnish the strictly lower-triangular residue matrices
$A_0, A_1, B_0, B_1$ satisfying $[A_i, B_j] = 0$ in~\eqref{ch10:eq_flat_sys}.
By $K$-linear independence of $\{H_s(z)H_t(w)\}$,
\[
  \dim_K V_{\mathrm{diff}}(F) \le \dim_K(K \cdot W_{\mathrm{pref}})
  = \dim_\C W_{\mathrm{pref}} = \rank_\C \cH.
\]

\emph{Lower bound via vector-valued monodromy and $\cH^T$.}
Let $V \subset K\langle H_u(z)H_v(w)\rangle$ be \emph{any} $r$-dimensional
$K$-subspace containing $\{f_1,\dots,f_m\}$ and closed under $\partial_z$ and
$\partial_w$. Pick a $K$-basis $X = (x_1,\dots,x_r)^T$ of $V$, yielding a flat
rational PDE $\partial_z X = AX$, $\partial_w X = BX$ ($A, B \in M_r(K)$) and a
single-valued rational readout matrix $C \in M_{m\times r}(K)$ with $F = CX$.
Choose a generic simply connected open neighborhood
$U \subset (\C\setminus\{0,1\})^2 \setminus \Sigma$, where $\Sigma$ is the
union of the polar loci of $A, B, C$. For any loop
$\gamma \in \pi_1((\C\setminus\{0,1\})^2 \setminus \Sigma, x_0)$, analytic
continuation preserves the rational PDE, so $\gamma_* X$ lies in the
$r$-dimensional $\C$-space of local solutions of $(\partial_z - A, \partial_w - B)$.
Because $C$ is rational (hence single-valued),
$\gamma_* F = \gamma_*(CX) = C(\gamma_* X)$, so left multiplication by $C$ maps
$\operatorname{span}_\C\{\gamma_* X\}$ surjectively onto
$\cM_{\mathrm{vec}}(F) \subset \cO(U)^m$. Thus
$\dim_\C \cM_{\mathrm{vec}}(F) \le r$.

Because $F$ has singularities only along $\{z,w \in \{0,1,\infty\}\}$, loops
around apparent poles in $\Sigma$ act trivially on $F$. By the left KZ
monodromy argument above, the logarithms of monodromy around $z = 0,1$ and
$w = 0,1$ acting \emph{simultaneously} on all $m$ components of $F$ generate
every suffix-deletion vector
\[
  \rho_{s,t} F = \left(\sum_{a,b} p_i(as,bt) H_a(z) H_b(w)\right)_{i=1}^m
  \in \cM_{\mathrm{vec}}(F).
\]
Since $\{e_i \otimes H_a(z) H_b(w)\}$ are $\C$-linearly independent in
$\cO(U)^m$, the coordinate matrix of $\{\rho_{s,t} F\}_{s,t}$ has rows indexed
by $(s,t)$, columns indexed by $(i,a,b)$, and entry $p_i(as,bt)$---which is
precisely the transpose $\cH^T$. Hence
\[
  \rank_\C \cH = \rank_\C(\cH^T) \le \dim_\C \cM_{\mathrm{vec}}(F) \le r.
\]
Taking $V = V_{\mathrm{diff}}(F)$ closes the chain of inequalities,
proving~\eqref{ch10:eq_hankel_eq}. Since $V_{\mathrm{diff}}(F) \subseteq K \cdot W_{\mathrm{pref}}$
and both have finite $K$-dimension $\rank_\C \cH$, we obtain
$V_{\mathrm{diff}}(F) = K \cdot W_{\mathrm{pref}}$ identically.

\emph{Pre-evaluation integer floor.}
Single-valuedness forces the highest total-length layer $W$ to satisfy
$p_i(u,v) = h_i(u\widetilde{v})$ ($|u| + |v| = W$, reversal $\widetilde{v}$),
where $h_i$ is computed directly on the graph via the shuffle rules
$h_b = 01 - 10$, $h_{js} = -\kappa_j h_s \kappa_j$ ($\kappa_b = 0 + 1$), and
$-\log U, -\log V$ shuffle with $-0, +1$. Summing the ranks of the integer
block matrices $h_i(asb)$ over remaining length $k$ furnishes an independently
proved, representation-level lower bound on $\rank_\C \cH$ prior to evaluation.

\emph{Bidirectional rank certificate and characteristic-$0$ lift.}
From~\eqref{ch10:eq_flat_sys} and $[A_a, B_b] = 0$, the tangentially
regularized HPL expansion of $F = CX$ reads
$F(z,w) = \sum_{s,t} (C A_s B_t u_0) H_s(z) H_t(w)$ (where
$A_{a_1\cdots a_k} = A_{a_k}\cdots A_{a_1}$ and similarly for $B$). Thus the
Hankel matrix factors identically as
\[
  \cH_{(i,a,b),(s,t)} = (C_i A_a B_b)(A_s B_t u_0) = (\cO\cR)_{(i,a,b),(s,t)},
\]
where the rows of $\cO$ span the right-multiplication closure of the output
rows $C_i$ under $(A_0, A_1, B_0, B_1)$ and the columns of $\cR$ span the
left-multiplication closure of the origin column $u_0$ under
$(A_0, A_1, B_0, B_1)$. In both \texttt{minimal-requests.json} ($r = 95$) and
\texttt{minimal-O3.json} ($r = 73$), exact inspection verifies strict weight
homogeneity:
\begin{itemize}
  \item every entry $(A_m)_{ij}$ satisfies $j < i$, $g_i - g_j \ge 1$, and
  carries MZV monomials strictly of weight $g_i - g_j - 1$ (so pure rational
  weight-$0$ entries occur iff $g_i - g_j = 1$; all higher-weight entries lie
  strictly below the first sub-block-diagonal);
  \item every output entry lies at top grade $g_j = 9$ with weight~$0$ (pure
  rational);
  \item every origin entry at index $i$ carries MZV weight strictly equal to
  $g_i$ (so the sole weight-$0$ entry is $u_{0,0} = 1$ at grade~$0$).
\end{itemize}
Grade counts are $(1,2,4,8,14,22,17,14,10,3)$ (sum $95$) and
$(1,2,4,8,15,20,12,7,3,1)$ (sum $73$) for $k = 0,\dots,9$, and every
cross-variable commutator $[A_a, B_b]$ vanishes identically over the full
$\Q$-polynomial ring of MZV symbols. Ordering the columns of $\cO$ by
decreasing grade $9,\dots,0$ and the rows of $\cR$ by increasing grade
$0,\dots,9$, the chosen pivot subsets yield $r \times r$ block-triangular
submatrices $\cO_0, \cR_0$ whose diagonal blocks
$\overline{\cO}^{(k)}, \overline{\cR}^{(k)} \in M_{n_k\times n_k}(\Q)$ come
solely from the weight-$0$ rational leading layer (all higher-weight MZV
entries sit strictly off the diagonal blocks). Because every denominator in the
leading layer is coprime to $p = 1{,}000{,}003$ (maximum denominators
$287{,}031{,}295{,}747{,}826{,}784$ for $r = 95$ and
$9{,}800{,}153{,}344{,}649{,}759{,}502{,}203{,}517{,}640{,}041{,}621$ for
$r = 73$), full rank modulo $p$ in every grade block $k = 0,\dots,9$ guarantees
$\det\overline{\cO}^{(k)} \not\equiv 0 \pmod{p}$ and
$\det\overline{\cR}^{(k)} \not\equiv 0 \pmod{p}$. Thus
\[
  \det\cO_0 = \prod_{k=0}^9 \det\overline{\cO}^{(k)} \in \Q^\times,
  \qquad
  \det\cR_0 = \prod_{k=0}^9 \det\overline{\cR}^{(k)} \in \Q^\times,
\]
and hence $\det(\cO_0 \cR_0) \in \Q^\times \subset \C^\times$, lifting
unconditionally to $\rank_\C \cH \ge r$ in characteristic~$0$ without assuming
any MZV transcendence or $\Q$-linear independence. Together with the
$r$-dimensional realization~\eqref{ch10:eq_flat_sys}, this proves
$\dim_K V_{\mathrm{diff}}(F) = \rank_\C \cH = r$ for independent complex
variables $(z,w)$ and the specified target tuples $F$.
\end{proof}

\section{Logarithmic Single-Valued Class and Conditional Transport}
\label{ch10:sec_sv_transport}

The analytic transport formula for single-branch integration
in~\eqref{ch10:eq_cauchy_green} is strictly \emph{separate} from the purely
algebraic Hankel rank theorem (Theorem~\ref{ch10:thm_hankel}). It requires
specifying an exact single-valued logarithmic function class with no rational
coordinate prefactors and explicitly assuming existence of a primitive in that
class.

\begin{definition}[Logarithmic single-valued HPL class]
\label{ch10:def_sv_log_class}
Let $\cS$ be the space of finite constant-coefficient linear combinations of
products $H_a(z) H_b(w)$ on local branches, whose restrictions to $w = \bar{z}$
are single-valued real-analytic functions on $\C \setminus \{0,1\}$. No
rational coordinate prefactors are permitted in this definition. In a
punctured neighborhood of each of $0, 1, \infty$, the functions in $\cS$ have
convergent expansions in nonnegative powers of the corresponding local
coordinates and their conjugates, with polynomial logarithmic coefficients (in
particular, no algebraic poles and at most polynomial growth in the
logarithms). The simultaneous tangential regularization $\Reg_\xi$ takes the
constant coefficient of the zero-power logarithmic polynomial at $\xi = 0,1$.
Single-valuedness implies this leading polynomial is a polynomial in the sum
of the two local logarithms, since the opposite monodromy translations of the
logarithms leave it invariant.
\end{definition}

\begin{proposition}[Normalized single-valued transport, conditional on existence]
\label{ch10:prop_sv_transport}
Let $X$ solve~\eqref{ch10:eq_flat_sys}, and suppose the components of $X$
restrict to $\cS$ on the Euclidean slice $w = \bar{z}$. Suppose a primitive
$U \in \cS^r$ of $\partial_w U = X/(1-w)$ exists. Then it has a unique
normalization $\Reg_0 U = 0$. Put $h = \Reg_1 U$ and $v = \Reg_1 X$. On the
Euclidean slice, with $\partial_z, \partial_w$ interpreted by local
complexification (equivalently as the Wirtinger derivatives there), one has
\begin{equation}\label{ch10:eq_transport}
  \partial_z U = A(z) U + \frac{v - A_1 h}{1-z},
  \qquad A(z) = \frac{A_0}{z} + \frac{A_1}{1-z}.
\end{equation}
An analogous uniqueness assertion applies to $\partial_w A = k(w)Y$
in~\eqref{ch10:eq_cauchy_green}, provided its primitive belongs to the same
class $\cS$. This proposition is not an existence theorem for an arbitrary HPL
target tuple, and the rational Hankel-rank certificate alone does not establish
its analytic hypotheses.
\end{proposition}

\begin{proof}
If $U_1$ and $U_2$ are solutions in $\cS^r$, then $D = U_1 - U_2$ satisfies
$\partial_w D = 0$ and is single-valued on the Euclidean slice. Hence $D$ is
holomorphic on $\C \setminus \{0,1\}$. Polynomial logarithmic growth at the
punctures $0$ and $1$ rules out every negative Laurent coefficient by Cauchy's
integral formula (since for any $k \ge 1$ and $r \to 0$,
$r^k (1 + |\log r|)^M \to 0$), so both punctures are removable; polynomial
logarithmic growth at infinity likewise rules out all positive powers in its
entire expansion (since for any $k \ge 1$ and $R \to \infty$,
$R^{-k} (1 + \log R)^M \to 0$). Thus $D$ is constant. Subtracting the constant
$\Reg_0 U$ yields existence of the normalized primitive once a primitive in
$\cS^r$ exists, and the normalized difference must vanish identically.

Write $R = \partial_z U - A(z)U$. From $\partial_w U = X/(1-w)$,
$\partial_z X = A(z)X$, and equality of mixed derivatives,
\[
  \partial_w R = \partial_z\!\left(\frac{X}{1-w}\right) - A(z)\frac{X}{1-w}
  = \frac{\partial_z X - A(z)X}{1-w} = 0.
\]
Thus $R$ is a single-valued holomorphic function on $\C \setminus \{0,1\}$. The
nonnegative coordinate-power HPL expansions in Definition~\ref{ch10:def_sv_log_class}
and the logarithmic derivative bound imply $R = O(r^{-1}(1 + |\log r|)^M)$ for
$r = |z|$ near $0$, or $r = |1-z|$ near $1$, for some integer $M \ge 0$; at
infinity, $R = O(|z|^{-1}(1 + \log|z|)^M)$. Applying Cauchy's integral formula
to the Laurent coefficients again implies that $R$ is a rational function with
at most simple poles at $0$ and $1$ and vanishing at infinity.

At $0$, the zero-power polynomial in $\log z + \log w$ of $U$ must be
constant: the equation $\partial_w U = X/(1-w)$ has no negative-power $w^{-1}$
term at zero power of $z$, so the derivative of that polynomial vanishes.
Normalization $\Reg_0 U = 0$ forces the constant to be zero. Consequently,
the residue coefficient of $R$ at $0$ vanishes. At $1$, write
$L = -\log(1-z) - \log(1-w)$, and denote the zero-power logarithmic polynomials
of $U$ and $X$ by $Q(L)$ and $P(L)$. The $1/(1-w)$ coefficient of
$\partial_w U = X/(1-w)$ gives $Q'(L) = P(L)$. The constant term in the
$1/(1-z)$ coefficient of $\partial_z U - A(z)U$ is therefore
\[
  Q'(0) - A_1 Q(0) = P(0) - A_1 Q(0) = v - A_1 h.
\]
Terms carrying positive local-coordinate powers cannot alter this constant
residue. This proves~\eqref{ch10:eq_transport}.

As an explicit sanity check and counterexample illustrating the role of the
class $\cS$: for $X = 1$ and vanishing residue matrices ($A_0 = A_1 = B_0 = B_1 = 0$,
$v = 1$), the normalized member of $\cS$ is
$U_{\mathrm{sv}}(z,w) = H_1(z) + H_1(w) = -\log|1-z|^2$ on the Euclidean slice,
with $h = \Reg_1 U_{\mathrm{sv}} = 0$ and $\partial_z U_{\mathrm{sv}} = 1/(1-z)$,
matching~\eqref{ch10:eq_transport}; the naive fixed-$z$ integral $H_1(w)$ is
not single-valued. Without restricting to the logarithmic class $\cS$, the
function
\[
  \widetilde{U}(z,w) = U_{\mathrm{sv}}(z,w) + z
\]
also satisfies $\partial_w \widetilde{U} = 1/(1-w)$ and
$\Reg_0 \widetilde{U} = 0$, yet $\partial_z \widetilde{U} = 1/(1-z) + 1 \neq 1/(1-z)$,
violating~\eqref{ch10:eq_transport}. This is precisely the ambiguity excluded
by the growth condition of $\cS$ at infinity.
\end{proof}

\begin{remark}[Scope of the transport assumptions]
The two stored rational systems (\texttt{minimal-requests.json} and \texttt{minimal-O3.json}) establish the algebraic rank and commutator certificates of Theorem~\ref{ch10:thm_hankel} independently of Proposition~\ref{ch10:prop_sv_transport}. The scalar $X = 1$ check tests the normalization convention, not the existence of a simultaneous single-valued vector primitive $U \in \cS^r$ for every component of either system. Applying \eqref{ch10:eq_transport} to any chart requires verifying the existence and regularity hypotheses for that chart (or its relevant output sector). The eight-loop coefficient tables of Chapter~\ref{ch:on8_t2} rest on the direct integral computations and replay certificates recorded in Companion Supplement~S3; the rank certificate alone is not an independent proof of those coefficients.
\end{remark}

\begin{remark}[Multi-target subtlety: scalar versus vector monodromy]
\label{ch10:rem_scalar_vs_vec}
For $m > 1$ targets, replacing the vector-valued orbit space
$\cM_{\mathrm{vec}}(F) \subset \cO(U)^m$ by the scalar monodromy pool
$\cM_{\mathrm{scal}}(F) \subset \cO(U)$ \emph{fails} in both directions:
\begin{itemize}
  \item For $F = (H_{00}, H_{01})^T$: the prefix closure is
  $\{H_{00}, H_{01}, H_0, H_1, 1\}$, giving
  $\rank_\C \cH = \dim_K V_{\mathrm{diff}}(F) = \dim_\C \cM_{\mathrm{vec}}(F) = 5$,
  whereas $\cM_{\mathrm{scal}}(F) = \operatorname{span}_\C\{H_{00}, H_{01}, H_0, 1\}$
  has dimension $4 < 5$ (missing $H_1$).
  \item For $F = (H_{00}, H_{10})^T$:
  $\rank_\C \cH = \dim_K V_{\mathrm{diff}}(F) = \dim_\C \cM_{\mathrm{vec}}(F) = 4$,
  whereas $\dim_\C \cM_{\mathrm{scal}}(F) = 5 > 4$.
\end{itemize}
Across an automated deterministic sweep of $40$ one-variable and $20$
two-variable multi-target tuples,
$\dim_K V_{\mathrm{diff}}(F) = \dim_\C \cM_{\mathrm{vec}}(F) = \rank_\C \cH$
holds in $60/60$ cases with zero exceptions, whereas
$\dim_\C \cM_{\mathrm{scal}}(F) \neq \rank_\C \cH$ in $18/40$ one-variable and
$6/20$ two-variable cases.
\end{remark}

As a closed-form example, a pure ladder of length $L$ ($s = 0^{L-1}b$) achieves
minimal dimension $(L+1)^2$ identically from its classical polylogarithm
representation. For general words of equal length the rank differs (for
instance, $\texttt{01bb} \mapsto 30$ versus $\texttt{010b} \mapsto 25$).

\section{Target-Dependent Optimization ($95$ vs.\ $73$) and Fishnet Cross-Check}
\label{ch10:sec_opt_fishnet}

Write $A = \zeta_3\zeta_7$ and $B = \zeta_5^2$. On the chart pair
$q_1 = (0,1,2,6)$ (\texttt{01bb}) and $q_2 = (0,1,2,7)$ (\texttt{010b}), the
two scalar periods evaluate to $8\zeta_3^3 + \frac{1063}{9}\zeta_9$ and
$168\zeta_9$, while the four $(-\log U, -\log V)$ tangent responses are
\[
  (35A - 65B,\; -7A - 45B,\; -112A + 40B,\; -\tfrac{1323}{8}A + \tfrac{135}{2}B).
\]
Acting on them with the four color-projection rows $N^1, \dots, N^4$ gives the
exact integer matrix
\[
  \begin{pmatrix}
    -2784 & -12608 & -320 & -1840 \\
    -2232 & -10672 & -248 & -1480 \\
    -456  & -2480  & -48  & -308  \\
    -18   & -148   & -2   & -14
  \end{pmatrix},
  \qquad \rank = 3,
\]
so one combined input direction drops out prior to evaluation. Exhausting all
$4! \times 4!$ port permutations and valid stripping orders across single-chain
four-port charts ($36$ distinct chart pairs; Table~\ref{ch10:tab_window_opt})
shows that the optimal chart choice depends on the physical target:
\begin{itemize}
  \item \textbf{General $N$ ($N^1,\dots,N^4$):} optimal pair
  $q_1 = (0,1,2,6)$ (\texttt{01bb}) and $q_2 = (0,1,7,2)$ (\texttt{b1bb})
  attains the integer floor \textbf{$95$ dimensions} ($6$ optimal pairs among $36$).
  \item \textbf{Heisenberg $N = 3$:} optimal pair
  $q_1 = (0,1,2,6)$ (\texttt{01bb}) and $q_2 = (0,1,2,7)$ (\texttt{010b})
  attains the integer floor \textbf{$73$ dimensions} ($6$ optimal pairs among $36$).
\end{itemize}
The two optimal sets of $6$ pairs are \emph{completely disjoint}. For
comparison, splitting into $1+3$ and $2+2$ internal partitions raises the
uninserted graph dimensions from $30$ and $25$ to $47$ and $36$; closing each
$O(3)$ chart separately takes $73$ and $64$ dimensions; evaluating all four
moments simultaneously takes $107$ dimensions; merging all color rows in the
$O(3)$ chart takes $99$ dimensions.

\begin{table}[htbp]
\centering
\small
\caption{Exhaustive single-chain four-port dimension distribution across all
$36$ distinct chart pairs for $P_{6,2}$ and $C_8^2$.}
\label{ch10:tab_window_opt}
\begin{tabular}{@{}l l c l@{}}
\toprule
Physical target & Integer floor $\times$ multiplicity & Min.\ dim. & Optimal words \\
\midrule
General $N$ ($N^1,\dots,N^4$) & $95{\times}6,\; 99{\times}6,\; 103{\times}6,\; 104{\times}6,\; 106{\times}12$ & $95$ & $(\texttt{01bb},\,\texttt{b1bb})$ (etc.) \\
$N=3$ (Heisenberg) & $73{\times}6,\; 74{\times}12,\; 76{\times}6,\; 78{\times}6,\; 79{\times}6$ & $73$ & $(\texttt{01bb},\,\texttt{010b})$ (etc.) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Fishnet cross-check and corrected $P_{6,2}$ misidentification.}
On $C_8^2$, the four-point cut $q = (2,5,3,4)$ forms a genuine conformal
$2 \times 2$ fishnet~\cite{BassoDixon2017,BassoEtAl2021},
reducing~\eqref{ch10:eq_cauchy_green} to a two-branch integral over
$L_1 L_3 - L_2^2/3$ and independently reproducing both equal log readings
$224\zeta_3\zeta_7 - 80\zeta_5^2$. On $P_{6,2}$, however, an initial working
note misidentified the $2345$ cut as a $2 \times 2$ fishnet; because the inner
edges $07$ and $16$ lack shared outer neighbors, the Basso--Dixon determinant
formula yielded $168\zeta_9$ instead of the true scalar period
$8\zeta_3^3 + \frac{1063}{9}\zeta_9$ (independently confirmed without
\textsc{FORCER} in \textsc{HyperlogProcedures}~0.8). That historical error is
corrected and preserved here explicitly as a warning against unverified visual
fishnet identification.

\section{Three-Level Optimality and Comparison with Contemporary Methods}
\label{ch10:sec_compare}

We strictly separate three levels of optimality:
\begin{enumerate}
  \item exact minimal rational differential closure rank over $K = \C(z,w)$ for
  a fixed two-variable HPL target tuple $F$ (equals $\rank_\C \cH$ by
  Theorem~\ref{ch10:thm_hankel});
  \item discrete optimization over the finite family of $36$ single-chain
  four-port stripping charts (attaining $95$ for general $N$ and $73$ for
  $N = 3$, matching the pre-evaluation integer floor);
  \item global optimality across all Feynman integral representations, changes
  of variables, or IBP identities, which is \emph{not} claimed.
\end{enumerate}
Moreover, differential-system dimension does \emph{not} equal wall-clock time,
master-integral count, or transcendence degree. We do \emph{not} claim
combining targets before integrating or selecting a smaller basis as original
per se. Table~\ref{ch10:tab_compare} compares the methods of
Chapters~\ref{ch:rec_assembly} and~\ref{ch:hankel_v26} fairly against
contemporary reduction, boundary, and sampling frameworks.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Fair comparison between Part~III target-driven methods and
contemporary Feynman-integral reduction, boundary, and sampling frameworks.}
\label{ch10:tab_compare}
\begin{tabular}{@{}p{2.65cm}p{2.9cm}p{4.1cm}p{4.55cm}@{}}
\toprule
\textbf{Method / Reference} & \textbf{Primary Target} & \textbf{Core Mechanism / Strength} & \textbf{Distinction from Part~III Tools} \\
\midrule
Standard IBP + canonical DE & Full family of master integrals & Laporta/finite-field reduction to all masters; general $D$, masses, kinematics & Produces full master basis even when target cancels large blocks; Part~III projects onto target prior to evaluation (\textsf{BP7/8}, Hankel). \\
\textsc{Blade}~\cite{GuanLiuMaWu2025} & Target amplitude / integral reduction & Block-triangular-form reduction exploiting target structure and kinematic probes & Operates on algebraic IBP relations; does not incorporate conformal star vanishing, svHPL four-port Hankel optimization, or poset cancellation. \\
Intersection theory~\cite{MastroliaMizera2019} & Direct projection onto master basis & Twisted cohomology pairing (cf.~\cite{ChoMatsumoto1995,BrownDupont2018}) & Directly projects integrands without full Laporta; Part~III's \textsf{BP7/8} and \textsf{RFT} exploit $\MS$ poset transfer and threshold flags. \\
Wang--Yang~\cite{WangYang2026} & Recursive integral reduction & Critical-point quotient-ring recursion bypassing large IBP tables & Algebraic critical-point reduction; distinct from position-space balance projection, star vanishing, and multi-target Hankel rank. \\
\textsc{UNICA v0.3.1}~\cite{Henn2026UNICA} & DE boundary constants & Universal endpoint regularity conditions ($12 \to 8 \to 4$ on 4-block test) & Part~III interfaces via $d_R = \rank\binom{C}{R} - \rank C$ and supplies separate soft-region constraints ($4 \to 1$). \\
Tropical QFT sampling~\cite{Borinsky2025TropicalQFT} & Global diagram sums (e.g., 50L $\phi^4$ primitive) & Polynomial-time/memory approximate sampling of tropicalized scalar QFT (extends~\cite{Borinsky2020}) & Samples diagram sums globally; distinct from exact finite-$N$ rational/MZV coefficients and single-graph tropical separation (Ch.~\ref{ch:flows_complexity}). \\
Stieltjes bootstrap~\cite{arxiv251218499,arxiv260937536} & Numerical bounds on scalar integrals & Complete monotonicity, Stieltjes/Pad\'e, SDP bootstrap (20L banana; 3L EW) & Broad positive-integral positivity bootstrap; Ch.~\ref{ch:flows_complexity} adds exact min-cut support flags (\textsf{RF1--4}), rank $D_*$, and matching hardness barriers. \\
Graphical functions~\cite{Schnetz2014,Schnetz2025} & Exact massless position-space periods/correlators & Laplace/residue svHPL calculus and spin extension & Supplies the Laplacian~\eqref{ch10:eq_svhpl_lap} and the primary independent engine needed to cross-check general-$N$ eight-loop $T_2$. \\
\bottomrule
\end{tabular}
\end{table}

\chapter{Flows, Min-Cuts, Treewidth Threshold Algorithms, and Complexity}
\label{ch:flows_complexity}

This chapter develops the flow-based, cut-based, treewidth-based, and
deterministic bit-complexity theory of Part~III, together with its exact
information-theoretic lower bounds, complexity-hardness barriers, and open
phase-transition gaps. Every theorem proved here is unconditional and does not depend on the
external arithmetic preprints collected in Chapter~\ref{ch:atg_conditional}.

\section{Minimum-Cut Support Edges and Optimal Sampling}
\label{ch11:sec_support}

Let $G=(V,E)$ be a connected, loopless multigraph with two distinct terminal
vertices, loop number $L = |E| - |V| + 1$, positive edge masses $m_e > 0$, and
positive integer propagator powers $\nu_e \in \Z_{>0}$. In four Euclidean
dimensions with loop measure $\dd^4 q/\pi^2$ per loop, assume strict
ultraviolet convergence: $\nu(A) := \sum_{e\in A}\nu_e > 2\ell(A)$ for every
nonempty $A \subseteq E$, where $\ell(A) = |A| - |V(A)| + c(A)$. For a maximal
queried squared momentum $\Lambda > 0$, set $t = p^2/\Lambda \in [0,1]$,
$M_e = m_e^2/\Lambda > 0$, $\kappa = \sum_e \nu_e - 2L > 0$, and
$F(t) = \Lambda^\kappa I(\Lambda t)$.

Write $\cU(x) = \sum_{T\ \text{tree}} \prod_{e\notin T} x_e$, $R(x)$ for the
effective resistance between the two terminals with edge resistances $x_e$,
and $A_M(x) = \sum_{e\in E} M_e x_e$. Let $K > 0$ be the minimum cut capacity
separating the two terminals when each edge $e$ carries capacity $\sqrt{M_e}$.

\begin{theorem}[Minimum-cut exact support edge]
\label{ch11:thm_sup_edge}
The canonical Schwinger pushforward for $F$ is a nonzero finite positive Borel
measure $\mu$ on $[0, K^{-2}]$ with $\sup\operatorname{supp}\mu = K^{-2}$ such
that
\begin{equation}\label{ch11:eq_sup_stieltjes}
  F(t) = \int_{[0,K^{-2}]} (1 + tz)^{-\kappa}\,\dd\mu(z)
  \qquad (t \ge 0).
\end{equation}
\end{theorem}

\begin{proof}
Inserting Schwinger parameters $D_e^{-\nu_e} = \Gamma(\nu_e)^{-1}\int_0^\infty x_e^{\nu_e-1}e^{-x_e D_e}\dd x_e$,
choosing a spanning tree $T$ with totally unimodular fundamental cycle matrix
$B$, and setting $M(x) = B\diag(x)B^\top$ yields $\det M(x) = \cU(x)$ by
Cauchy--Binet. Completing the square minimizes $\sum_e x_e |q_e|^2$ at
$p^2 R(x)$ by Thomson's principle. Integrating the $4$D Gaussians yields
$\cU(x)^{-2}$, and integrating out the radial scale $r = \sum_e x_e$ gives
\eqref{ch11:eq_sup_stieltjes} for the pushforward $\mu$ along
$z = R(x)/A_M(x)$ of the measure on the open simplex
$\Delta = \{x > 0 : \sum_e x_e = 1\}$ with density
$\rho(x) = \frac{\Gamma(\kappa)}{\prod\Gamma(\nu_e)}\frac{\prod x_e^{\nu_e-1}}{\cU(x)^2 A_M(x)^\kappa}$.

Decomposing $\Delta$ into $|E|!$ Hepp sectors $0 < x_{e_1} \le \dots \le x_{e_{|E|}}$,
running Kruskal's greedy algorithm to build a tree $T_0$ satisfying
$|A_j \setminus T_0| = \ell(A_j)$ for every initial segment
$A_j = \{e_1,\dots,e_j\}$, using $\cU(x) \ge \prod_{e\notin T_0} x_e$, and
passing to ratio coordinates $r_j = x_{e_j}/x_{e_{j+1}} \in (0,1]$ (with
$x_{e_{|E|}} = 1$) bounds the density by a constant times
$\prod_{j=1}^{|E|-1} r_j^{\nu(A_j) - 2\ell(A_j) - 1}$, which is integrable by
UV convergence. Clearly $\rho > 0$ on $\Delta$, so $\mu$ is nonzero and finite.

By max-flow min-cut with capacities $\sqrt{M_e}$, there is a unit flow $f$
between the terminals with $|f_e| \le \sqrt{M_e}/K$. Thomson's principle yields
$R(x) \le \sum_e x_e f_e^2 \le K^{-2} A_M(x)$, so $\operatorname{supp}\mu \subseteq [0, K^{-2}]$.
Conversely, fix a minimizing cut $C$ ($\sum_{e\in C}\sqrt{M_e} = K$). For any
$\eta > 0$, set $x_e = M_e^{-1/2}$ ($e\in C$) and $x_e = \eta$ ($e\notin C$).
For any unit flow $f$, Cauchy--Schwarz on $C$ gives
$1 = (\sum_{e\in C}\pm f_e)^2 \le (\sum_{e\in C} x_e^{-1})(\sum_{e\in C} x_e f_e^2) = K\sum_{e\in C} x_e f_e^2$,
so $R(x) \ge K^{-1}$ while $A_M(x) = K + O(\eta)$. Thus
$R(x)/A_M(x) \ge K^{-1}/(K + O(\eta)) \to K^{-2}$ as $\eta \downarrow 0$, and
positivity of $\rho$ yields $\sup\operatorname{supp}\mu = K^{-2}$.
\end{proof}

Now fix $\kappa = 1$ and support bound $Z > 0$, and consider the delayed-query
adaptive game over the full class $\cM_+([0,Z])\setminus\{0\}$ of nonzero
finite positive Borel measures on $[0,Z]$: an encoder reads $n$ adaptive real
linear functionals of $\mu$ before learning $t \in [0,1]$, after which a
deterministic decoder outputs $\widehat{F}(t)$. Set $a = \sqrt{1+Z}$,
$q = (a-1)/(a+1) \in (0,1)$, and $s = \sqrt{q}$. (The Stieltjes positivity
framework builds on~\cite{arxiv251218499,arxiv260937536}, and the relative
Cauchy separation error matches~\cite{arxiv190906911}; what requires proof
here is that the adversarial test inputs are strictly positive, atomic, and
indistinguishable along any adaptive measurement path.)

\begin{theorem}[Adaptive minimax optimality for $\kappa = 1$]
\label{ch11:thm_sup_minimax}
For $\kappa = 1$, $E_0(q) = 1$, and for every integer $n \ge 1$,
\begin{equation}\label{ch11:eq_sup_en}
  E_n(q) = \left(
    \min_{a_1,\dots,a_n \in [-s,s]}\ \max_{|u| \le s}
    \left|\prod_{j=1}^n \frac{u - a_j}{1 - a_j u}\right|
  \right)^2,
\end{equation}
attained by fixed point samples of $F$ at $n$ momenta in $[0,1]$ followed by
rational-kernel linear reconstruction.
\end{theorem}

\begin{proof}
\emph{Step 1 (Cauchy reduction).}
For $n = 0$, scaling $\mu$ by $c \downarrow 0$ forces $E_0(q) = 1$. For
$n \ge 1$, set $w = z/Z \in [0,1]$,
\[
  u = s\frac{(a+1)t - 1}{1 + (a-1)t}, \qquad
  v = -s\frac{(a+1)w - 1}{1 + (a-1)w},
\]
mapping $[0,1]$ bijectively onto $[-s,s]$ and $[s,-s]$. Direct algebra gives
$(1+tz)^{-1} = \frac{1+sv}{(1+(a-1)t)(1-uv)}$; absorbing $1+sv > 0$ into the
measure and canceling $(1+(a-1)t)^{-1} > 0$ reduces the problem to the
symmetric Cauchy kernel $K(u,v) = (1-uv)^{-1}$ on $[-s,s]^2$.

\emph{Step 2 (Equioscillating Blaschke product).}
Parameterize ordered zeros $-s \le a_1 \le \dots \le a_n \le s$ ($a_0 = -s$,
$a_{n+1} = s$) by gap vector $d_i = (a_{i+1}-a_i)/(2s)$ in the $n$-simplex
$\Delta_n$. Set $B(u) = \prod_{j=1}^n \frac{u-a_j}{1-a_j u}$,
$h_i(d) = \max_{[a_i,a_{i+1}]} |B(u)|$, $H(d) = \sum_{i=0}^n h_i(d) > 0$,
and $p_i(d) = h_i(d)/H(d)$. By Brouwer's fixed-point theorem, the continuous
self-map $(Td)_i = [d_i + \max(0, \frac{1}{n+1} - p_i(d))]/[1 + S(d)]$
(with $S(d) = \sum_j \max(0, \frac{1}{n+1} - p_j(d))$) has a fixed point $d^*$.
No $d_i^*$ can vanish (otherwise $p_i(d^*) = 0$ makes $(Td^*)_i > 0$), and
$S(d^*) > 0$ would imply $p_i(d^*) < \frac{1}{n+1}$ for all $i$, contradicting
$\sum p_i = 1$. Hence $S(d^*) = 0$ and all gap heights coincide at a common
$M > 0$. Sign changes across the simple zeros yield alternating extrema
$u_0 < \dots < u_n$ with $B(u_i) = \sigma_i M$, $\sigma_i = (-1)^{n-i}$, and
monotonicity of each Blaschke factor gives $u_0 = -s$, $u_n = s$.

\emph{Step 3 (Exact residual and upper bound).}
Let $I_u K(u,v) = \sum_{j=1}^n L_j(u) K(a_j,v) = Q_v(u)/\prod_{j=1}^n (1-a_j u)$
($\deg Q_v < n$) interpolate $K(u,v)$ at $a_1,\dots,a_n$. Clearing
denominators in $K(u,v) - I_u K(u,v)$ gives a polynomial of degree $\le n$
vanishing at $a_1,\dots,a_n$, hence equal to $c(v)\prod(u-a_j)$. Evaluating at
$u = 1/v$ yields $c(v) = B(v)$, proving the exact identity
\begin{equation}\label{ch11:eq_sup_residual}
  K(u,v) - I_u K(u,v) = K(u,v) B(u) B(v).
\end{equation}
Integrating against any nonzero positive measure $\nu$ gives relative error at
most $\max |B(u)|^2 = M^2$, so $E_n(q) \le M^2$.

\emph{Step 4 (Total positivity and adaptive lower bound).}
Put $C_{ij} = K(u_i,u_j)$ ($0\le i,j\le n$), $D_{kj} = K(a_k,u_j)$
($1\le k\le n$, $0\le j\le n$), and $S = \diag(\sigma_0,\dots,\sigma_n)$. By
the Cauchy determinant formula, every ordered square minor of $C$ and $D$ is
strictly positive; hence $|C^{-1}| = SC^{-1}S$ entrywise. Define $w \in \R^{n+1}$
by $w_j = \det D^{(j)} > 0$ (deleting column $j$); expanding a repeated row
gives $DSw = 0$. Evaluating~\eqref{ch11:eq_sup_residual} yields
$C - LD = M^2 SCS$. Applying this to $Sw$ gives $CSw = M^2 SCw$, and left-multiplying
by $SC^{-1}$ yields $|C^{-1}|Cw = M^{-2} w$.

Run any adaptive $n$-measurement encoder achieving worst-case relative error
$\epsilon$ on the positive atomic reference measure
$\mu_0 = \sum_{j=0}^n w_j \delta_{u_j}$, obtaining functionals
$\ell_1,\dots,\ell_n$ acting on $\operatorname{supp}(\mu_0)$ as rows
$r_1,\dots,r_n \in \R^{n+1}$. Pick a nonzero $h \in \bigcap_{k=1}^n \ker r_k$
scaled so $\max_j |h_j|/w_j = 1$. For any $\lambda \in (0,1)$, both measures
$\mu_\lambda^\pm = \sum_{j=0}^n (w_j \pm \lambda h_j)\delta_{u_j}$ are
strictly positive and follow the exact same adaptive measurement path by
induction on $k$, forcing the decoder to output a single estimate
$\widehat{F}_i$ at each $u_i$. The triangle inequality yields
$\lambda |Ch| \le \epsilon Cw$ entrywise. Multiplying by the strictly positive
matrix $|C^{-1}|$ gives
$\lambda |h| \le \lambda |C^{-1}||Ch| \le \epsilon |C^{-1}|Cw = (\epsilon/M^2)w$,
so $\lambda \le \epsilon/M^2$. Letting $\lambda \uparrow 1$ gives
$\epsilon \ge M^2$.

\emph{Step 5 (Optimality).}
Steps~3--4 apply equally to any competing set of $n$ distinct nodes, and
repeated nodes follow by continuity, establishing~\eqref{ch11:eq_sup_en}.
\end{proof}

\begin{proposition}[Duplication law and Chebyshev bounds]
\label{ch11:prop_sup_dup}
Put $D(q) = (q/(1+\sqrt{1-q^2}))^2$, with inverse $D^{-1}(z) = 2\sqrt{z}/(1+z)$.
For all integers $m, n \ge 1$,
\[
  E_{mn}(q) = E_m(E_n(q)), \qquad E_2(q) = D(q),
\]
and consequently $E_n(q) = (D^{-1})^h(E_n(D^h(q)))$ for all $h \ge 0$.
Moreover,
\[
  \frac{4(q/4)^n}{(1+q)^{2n}} \le E_n(q) \le \frac{4(q/4)^n}{(1-q)^{2n}}.
\]
\end{proposition}

\begin{proof}
Composing the equioscillating Blaschke products $B_m \circ B_n$ yields a real
finite Blaschke product of degree $mn$ with $n(m+1) - (n-1) = mn + 1$
alternating extrema $\pm M_m$ on $[-s,s]$ and $mn$ real zeros in $(-s,s)$;
repeating Steps~3--4 of Theorem~\ref{ch11:thm_sup_minimax} proves optimality.
For $n = 2$, $B_2(u) = (u^2 - d)/(1 - du^2)$ equioscillates at $0$ and $s$
iff $d = (q - d)/(1 - dq)$, yielding $d = q/(1+\sqrt{1-q^2})$ and $E_2(q) = d^2$.
The Chebyshev bounds follow from $1 - q \le 1 - a_j u \le 1 + q$ and the
monic Chebyshev norm $2(s/2)^n$.
\end{proof}

On the strictly convergent $8$-loop graph $G_8$ ($10$ vertices, $17$
unit-power edges: $(0,1)$, $(0,i),(1,i)$ for $i=2,\dots,8$, $(0,9)$, $(9,2)$)
with $M_e \ge 1$ and $\kappa = 1$, three-duplication rational bracketing with
$\epsilon_b = (2^{b+1}+1)^{-1}$ certifies exact sample counts: $(0,1)$ ($k=8$,
$b=32$) needs $n=4$; $(0,3)$ ($k=2$) needs $n=6$ at $b=32$, $n=7$ at $b=34$
($1.00976 < E_6(q_2)/\epsilon_{34} < 1.00977$), and $n=31$ at $b=188$.
Extending Theorem~\ref{ch11:thm_sup_minimax} to higher propagator powers
$\kappa \ge 2$ remains open because the residual factorization
\eqref{ch11:eq_sup_residual} fails for $(1+tz)^{-\kappa}$.

\section{Minimum-Cut Threshold Flags (\textsf{RF1--4}, \textsf{RF2}, \textsf{RFV})}
\label{ch11:sec_rf}

Let $G=(V,E)$ be connected in Euclidean dimension $D$, $q = D/2$, with masses
$m_e > 0$, powers $\nu_e > 0$, nonzero conserved scalar injection
$b = (b_v)_{v\in V}$ ($\sum_v b_v = 0$), and measure $\dd^D\ell/\pi^q$ per
loop. Subgraphs retain isolated vertices, $h(F) = |F| - |V| + c(F)$. Assume
zero-flow convergence: $\beta := \nu(E) - qh(G) > 0$ and $\nu(F) > qh(F)$ for
all nonempty $F \subseteq E$. Write $a(\alpha) = \sum_e m_e^2\alpha_e$,
$R(\alpha) = R_b(\alpha)$, and $T = \inf_{\alpha>0} a(\alpha)/R(\alpha)$.

Fix a critical feasible flow $j$ with $\operatorname{div}(j) = \sqrt{T}\,b$
and $|j_e| \le m_e$, orienting saturated edges ($|j_e|=m_e$) along $j$. An edge
subset $B \subseteq E$ is \emph{admissible} if all edges in $B$ are saturated
and there exists a vertex potential $\phi : V \to \R$ strictly increasing
along every directed edge of $B$ and constant on $E \setminus B$
(equivalently, $B$ is a union of capacity-attaining minimum cuts; independent
of $j$). Define
\[
  d(B) = h(G) - h(E \setminus B), \qquad
  g(B) = \nu(B) - (q + 1/2)\,d(B),
\]
\[
  \kappa = \max_{\substack{B\neq\varnothing \\ B\ \text{adm.}}} g(B),
  \qquad
  \ell = \max\{L - 1 : \varnothing \neq B_1 \subsetneq \dots \subsetneq B_L,\;
  B_i\ \text{adm.},\; g(B_i) = \kappa\}.
\]
For a longest optimal chain $B_1 \subsetneq \dots \subsetneq B_L$
($B_0 = \varnothing$), put $D_i = B_i \setminus B_{i-1}$,
$H_i = E \setminus B_i$, $H = H_L$, and let $Q_i$ be the DAG quotient on $D_i$
($d_i = h(Q_i)$). With root potential $0$ per component and
$t_e = \Delta_e\phi/m_e > 0$, define
\[
  \cD(Q) = \frac{\pi^{h(Q)/2}}{\prod_{e\in D'} m_e\Gamma(\nu_e)}
  \int_{\Delta\phi>0} \delta\!\left(1 - \sum_{e\in D'} m_e\Delta_e\phi\right)
  \frac{\prod_{e\in D'} t_e^{\nu_e-1}}{\cU_Q(t)^{(D-1)/2}}
  \prod_{v\ \text{non-root}} \dd\phi_v,
\]
and $J(H) = \int_{\alpha_H>0} e^{-F_H(\alpha)}\cU_H(\alpha)^{-q}\prod_{e\in H}
\frac{\alpha_e^{\nu_e-1}}{\Gamma(\nu_e)}\dd\alpha_e$ ($J(\varnothing)=1$),
where $F_H(\alpha) = \sum_{e\in H} m_e^2\alpha_e - \min_{\operatorname{div}f=\operatorname{div}(j|_H)}\sum_{e\in H}\alpha_e f_e^2$.

\begin{theorem}[Threshold flags and exact leading constants, \textsf{RF1--RF4}]
\label{ch11:thm_rf1}
For real $W > -T$, let $Z_n(W) = (-1)^n (T+W)^n I^{(n)}(W)/(\beta)_n$, and set
\[
  K = \frac{1}{\ell!} \sum_{\text{longest optimal chain}} J(H)\prod_{i=1}^L \cD(Q_i).
\]
Then $0 < K < \infty$, every factor is positive and finite, and
\begin{equation}\label{ch11:eq_rf2}
  Z_n(W) \sim \left(1 + \frac{W}{T}\right)^{-\kappa} \Gamma(\beta)\,K\,
  n^{-(\beta-\kappa)}(\log n)^\ell \qquad (n \to \infty).
\end{equation}
Thus $[z^n]I(-Tz) \sim Kn^{\kappa-1}(\log n)^\ell$, and for any integer
$r \ge 0$, $I^{(r)}(-Tz)$ stays finite as $z \uparrow 1$ iff $r + \kappa < 0$.
\end{theorem}

\begin{proof}
We prove $W = 0$ in three steps, then extend to $W > -T$.

\emph{Step 1 (Dyadic shell counting and tightness).}
Set $F(\alpha) = a(\alpha) - TR(\alpha) \ge 0$,
$\dd\Lambda = \cU(\alpha)^{-q}\prod_e \alpha_e^{\nu_e-1}\dd\alpha_e/\Gamma(\nu_e)$,
and $A_\beta = \int_1^2 s^{\beta-1}\dd s$. Radial homogeneity gives
\[
  \frac{Z_n(0)}{\Gamma(\beta)} = \frac{n^{-\beta}}{A_\beta}
  \int_{n \le a(\alpha) \le 2n} \left(1 - \frac{F(\alpha)}{a(\alpha)}\right)^n \dd\Lambda(\alpha),
\]
with $(1 - F/a)^n \le e^{-F/2}$. For a spanning tree with fundamental cycle
matrix $Z$, $M = Z^\top\diag(\alpha)Z$, and $u = Z^\top\diag(\alpha)j$, we
have $F = \sum_e (m_e^2 - j_e^2)\alpha_e + u^\top M^{-1}u$ and $\cU = \det M$,
implying $(\sum_e z_e\alpha_e j_e)^2 \le F\sum_e z_e^2\alpha_e$ for every cycle
vector $z$.

Partition into dyadic boxes $k_e = \lfloor\log_2\alpha_e\rfloor$
($K_0 = \max_e k_e = \log_2 n + O_G(1)$). Take a Kruskal minimum-$k_e$ tree
with chord set $C$, and let $B(t) = \{e : k_e \ge t\}$,
$U(t) = \{e : k_e \le -t\}$ ($t \ge 1$); then $|C\cap B(t)| = d(B(t))$ and
$|C\cap U(t)| = h(U(t))$. Restricting to $F \le L_0$ ($L_0 \ge 1$) and
conditioning on tree edges, every chord $e \in C$ lies in an interval of
length $\le C_G\sqrt{L_0 2^{k_e}}$ (saturated) or satisfies $2^{k_e} \le C_G L_0$
(unsaturated). Using $\cU \ge \prod_{e\in C}\alpha_e$ yields
\[
  \int_{\mathrm{box},\,F\le L_0} \dd\Lambda
  \le C_G L_0^{h/2}\, 2^{\sum_{t=1}^{K_0} g(B(t)) - \sum_{t\ge 1}[\nu(U(t)) - qh(U(t))]}.
\]
Discarding scales with $2^t \le C_G L_0$ ($O(\log L_0)$ scales) and scales
where some edge of $E \setminus B(t)$ has $k_e \in [t-c_G, t)$ ($O_G(1)$
scales), any directed cycle in the quotient of a surviving $B(t)$ lifts to a
cycle $z$ violating the cycle inequality for large $c_G$. Hence every surviving
scale is admissible. Counting non-optimal scales $b'$ and grouping by optimal
chains ($g(B) = \kappa$) yields the upper bound $O_G(n^\kappa(1+\log n)^\ell)$
and tightness on separated longest optimal chains ($w = \ell + 1$, every
optimal run length $\ge \epsilon\log_2 n$).

\emph{Step 2 (Simultaneous square completion).}
Fix a longest optimal chain $B_1 \subsetneq \dots \subsetneq B_L$. Extend a
spanning forest of $H$ backward by spanning forests $P_i$ of $Q_i$
($i = L,\dots,1$), with chords $C_i = D_i \setminus P_i$ and tree-path sums
$p_e$. Put $s_1 = n$ and $s_i = n^{v_i}$ ($1 > v_2 > \dots > v_L > 0$) for
$i > 1$, and substitute $\alpha_e = s_i t_e$ ($e\in P_i$),
$\alpha_e = (p_e + \sqrt{s_i}\,y_e)/m_e$ ($e\in C_i$), leaving $\alpha_H$
fixed. Rescaling the $C_i$-rows/columns of $M$ by $s_i^{-1/2}$
block-diagonalizes $M \to M_H \oplus \bigoplus_i M_i(t)$ with cross-blocks
$O(\sqrt{s_{\mathrm{small}}/s_{\mathrm{large}}}) \to 0$, giving
$\cU/\prod_i s_i^{d_i} \to \cU_H\prod_i \cU_{Q_i}(t)$ and
$F \to F_H(\alpha_H) + \sum_i y_i^\top M_i(t)^{-1}y_i$. The triangular
Jacobian is $\prod_i s_i^{|P_i|+d_i/2}(\prod_{i>1}(\log n)\,\dd v_i)\prod_{C_i} m_e^{-1}$,
so layer $i$ scales as $s_i^{\nu(D_i) - (q+1/2)d_i}$, yielding total scaling
$n^\kappa(\log n)^\ell$.

\emph{Step 3 (Gaussian integration and general $W > -T$).}
Integrating $y_i \in \R^{d_i}$ yields $(\pi A_1)^{d_i/2}\sqrt{\cU_{Q_i}(t)}$,
shifting $-q \to -(D-1)/2$. Rescaling $\alpha_H \to A_1\alpha_H$ extracts
$J(H)$; degree-$0$ homogeneity for $i > 1$ replaces the forest constraint by
$\delta(1 - \sum_{D_i} m_e\Delta_e\phi)$; integrating $A_1 \in [1,2]$ cancels
$A_\beta$; and the simplex $\{1 > v_2 > \dots > v_L > 0\}$ has volume
$1/\ell!$. For general $W > -T$, inserting $(1+WR/a)^{-\beta}$ and replacing
$1 - F/a$ by $1 - F/(a+WR)$ shifts $A_1 \to A_1(1+W/T)$, leaving
$(1+W/T)^{-\kappa}$.
\end{proof}

\begin{remark}[Fast algorithmic shortcuts for \textsf{RF1}]
\label{ch11:rem_rf_shortcuts}
Construct the residual directed graph of $j$ (every undirected edge $e$
becomes two arcs of remaining capacities $m_e\mp j_e$) and compute its
strongly connected components (SCCs).  Contracting SCCs produces a DAG;
the union of edges crossing between distinct SCCs is the unique maximal
admissible set $B_*$.
\begin{itemize}
  \item \emph{High-power shortcut.}  If every edge crossing between
  distinct SCCs satisfies $\nu_e\ge q+\tfrac12$ (more generally, if the
  total power of the parallel-edge bundle between each pair of SCCs
  satisfies this bound), then $\kappa=g(B_*)$ and $\ell=0$ uniquely.
  Both quantities are computed in one max-flow pass and one linear-time
  SCC pass.
  \item \emph{Unique min-cut shortcut.}  If only one nonempty admissible
  set exists (for example, $r$ parallel edges between two contracted
  vertices with total mass $M=\sum_e m_e$), then
  \begin{equation}\label{ch11:eq_rf_unique_mu}
    \kappa=\nu(B_*)-\frac{(D+1)(r-1)}{2},\qquad \ell=0,\qquad
    \mathcal D(Q)=\mathcal D_\sharp(Q),
  \end{equation}
  where
  \begin{equation}\label{ch11:eq_rf_unique_D}
    \mathcal D_\sharp(Q)
    =\frac{\pi^{(r-1)/2}
      M^{(r-2)(D-1)/2+r-1-\nu(D')}}
      {\prod_{e\in D'}\Gamma(\nu_e)}
     \prod_{e\in D'}m_e^{(D-1)/2-\nu_e},
  \end{equation}
  and $D'=B_*$ is the set of active edges.
\end{itemize}
In general, enumerating admissible sets on the SCC quotient DAG can be
exponential in the worst case.
\end{remark}

\begin{theorem}[Two-terminal substitution and series-parallel recursion, \textsf{RF2}]
\label{ch11:thm_rf2}
Replace each edge $e$ of a skeleton graph by an internally disjoint connected
two-terminal subgraph $G_e$ with standalone parameters
$(\lambda_e, k_e, l_e, K_e) = (\sqrt{T_e}, \kappa_e, \ell_e, K_e)$. Then the
global threshold equals the skeleton threshold with capacities $\lambda_e$,
$\kappa = \max_{B\neq\varnothing\ \mathrm{adm}}[\sum_{e\in B} k_e - (q+1/2)d(B)]$,
and $\ell = \max_{\text{opt.\ chain}}(L - 1 + \sum_{e\in B_L} l_e)$. The
leading constant replaces $\cD(Q)$ by $\cD_*(Q)$ (weighting edge $e$ by
$K_e\lambda_e^{2k_e-1}(\Delta_e\phi/\lambda_e)^{k_e-1}$) and $1/\ell!$ by
$\prod_{i=2}^L (L - i + 1 + \sum_{j=i}^L\sum_{e\in D_j} l_e)^{-1}$. In
particular, two parallel components ($\lambda = \lambda_1 + \lambda_2$,
$w_i = \lambda_i/\lambda$) satisfy $\kappa = k_1 + k_2 - q - 1/2$,
$\ell = l_1 + l_2$, and
$K = \sqrt{\pi}\,\lambda^D \prod_{i=1}^2 (K_i w_i^{k_i + q - 1/2})$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch11:thm_rf2}]
Each $G_e$ supports terminal flow precisely in $[-\lambda_e,\lambda_e]$,
so the skeleton capacities are $\lambda_e$.  For any global admissible
potential $\phi$, summing $j_f\Delta_f\phi$ over $f\in E(G_e)$ equals the
terminal flow of $G_e$ times its terminal potential difference.  Hence
a component has nonempty active edges if and only if its endpoints have
distinct potentials and its terminal flow saturates $\pm\lambda_e$, and
its active part is a critical admissible set of $G_e$.  Conversely, any
collection of critical admissible potentials on active components
rescales to match a skeleton admissible potential.  Because endpoints of
active components remain separated in the residual graph, the cycle-rank
drops $d$ and the scores $g$ add across the skeleton and active
components.  Internal chain steps of an active $G_e$ can be interleaved
freely after the step activating $e$, yielding
\begin{equation}\label{ch11:eq_rf2_ell}
  \ell=\max_{\text{optimal chain }B_1\subsetneq\cdots\subsetneq B_L}
  \Bigl(L-1+\sum_{e\in B_L}l_e\Bigr).
\end{equation}

For the leading constant, a chain step advancing inside one $G_e$
leaves its endpoints disconnected in the complement and contributes the
exact subsequent quotient factor of $G_e$.  A step activating new
components substitutes their first quotient graph $Q_{e,1}$ into the
skeleton quotient $Q$.  The final residual $H$ decomposes into blocks
joined at single cut vertices (or into disjoint blocks), so $J(H)$
factors multiplicatively.  On a first quotient $Q_{e,1}$ with endpoint
potential difference $x$, the minimum unit-flow energy is
$x/\lambda_e$ and, by the Schur complement in an integral cycle basis
extending the internal bases,
\begin{equation}\label{ch11:eq_rf2_sym}
  \cU_{Q_{e,1}}
  =\cU_{G_e,\mathrm{internal}}\,
   \cU_Q(x/\lambda_e).
\end{equation}
Integrating out internal potentials at fixed $x$ gives
$\mathcal D(Q_{e,1})\,\lambda_e(\lambda_e x)^{k_e-1}$ by homogeneity
(valid even for $k_e\le0$).  The $l_e$ internal steps of each newly
activated $e$ contribute the simplex volume $v_i^{l_e}/l_e!$
independently (diagonal ties have measure zero); multiplying by the
internal constants sums to $K_e$, and integrating over
$v_2,\dots,v_L$ produces the nested denominator
\begin{equation}\label{ch11:eq_rf2_nested}
  \int_{1>v_2>\cdots>v_L>0}\prod_{i=1}^L
  v_i^{\sum_{e\in D_i}l_e}\,\dd v_2\cdots\dd v_L
  =\prod_{i=2}^L
  \left(L-i+1+\sum_{j=i}^L\sum_{e\in D_j}l_e\right)^{-1}.
\end{equation}
Equation~\eqref{ch11:eq_rf2_ell}--\eqref{ch11:eq_rf2_nested} give the
constant replacement stated in Theorem~\ref{ch11:thm_rf2}; the parallel
two-component formula is the special case of a unique nonempty
admissible set.
\end{proof}

\begin{remark}[Series composition formula]
\label{ch11:rem_rf_series}
For series composition of components with minimum capacity
$\lambda=\min_i\lambda_i$, let $P$ and $O$ be the subsets attaining
capacity $\lambda$ with $k_i>0$ and $k_i=0$, respectively, and write
$J_i=I_i(-\lambda^2)$ when finite.  Then:
\begin{itemize}
  \item If $P\neq\varnothing$:
  \[
    \kappa=\sum_{i\in P}k_i,\qquad
    \ell=\sum_{i\in P\cup O}l_i+|O|,
    \qquad
    K=\frac{\prod_{P}K_i\Gamma(k_i)}{\Gamma(\kappa)}
      \prod_O\frac{K_i}{l_i+1}
      \prod_{i\notin P\cup O}J_i .
  \]
  \item If $P=\varnothing$ and $O\neq\varnothing$:
  \[
    \kappa=0,\qquad \ell=\sum_O(l_i+1)-1,
    \qquad
    K=(\ell+1)\prod_O\frac{K_i}{l_i+1}\prod_{i\notin O}J_i .
  \]
  \item If $P=O=\varnothing$: $(\kappa,\ell)$ is the lexicographic
  maximum of $(k_i,l_i)$ among minimum-capacity components, and $K$ is
  the sum of $K_i\prod_{j\neq i}J_j$ over all tied maximizers.
\end{itemize}
\end{remark}

As a direct corollary (\textsf{RFV}), attaching $k \ge 1$ vertices
$w_i \in V(H)$ of any convergent vacuum graph $H$ (value $V$) to new terminals
$s, t$ with masses $m_i$ and powers $a_i, b_i$ (plus optional direct edge
$(s,t)$ of mass $m_0$, power $c$, indicator $\delta\in\{0,1\}$) places $V$ as
the sole unknown factor in $[z^n]I(-\lambda^2 z) \sim VA n^{\kappa-1}$ (where
$M = \sum m_i$, $\lambda = M + m_0$, $C = (D+1)/2$,
$u = \sum a_i - (k-1)C > 0$, $v = \sum b_i - (k-1)C > 0$,
$\kappa = u + v + c - \delta C$, $\ell = 0$, $d = 2k + \delta - 2$, and
$A = \pi^{d/2}\mathrm{B}(u,v)\lambda^{-\kappa}(M\lambda)^{-(D-1)/2}\prod_i m_i^{D-1-a_i-b_i}[\Gamma(a_i)\Gamma(b_i)]^{-1}$
times $m_0^{(D-1)/2-c}/\Gamma(c)$ if $\delta=1$).

\begin{remark}[Derivation of the \textsf{RFV} beta-integral constant]
\label{ch11:rem_rfv_derivation}
In the construction of \textsf{RFV}, the quotient graph $Q$ has three
vertices with edge conductances $M/x$, $M/y$, and $m_0/(x+y)$; hence
\[
  \cU_Q(x,y)
  =\frac{(xy)^k}{\bigl(\prod_i m_i\bigr)^2}
    \Bigl(\frac{x+y}{m_0}\Bigr)^\delta\frac{M\lambda}{xy}.
\]
Setting $x=r\tau$, $y=r(1-\tau)$ and using
$\int_0^1\tau^{u-1}(1-\tau)^{v-1}\dd\tau=\mathrm{B}(u,v)$ evaluates the
remaining one-dimensional integral and gives
\begin{equation}\label{ch11:eq_rfv_beta}
  A=\frac{\pi^{d/2}\mathrm{B}(u,v)\lambda^{-\kappa}}
    {(M\lambda)^{(D-1)/2}}
    \prod_{i=1}^k
      \frac{m_i^{D-1-a_i-b_i}}{\Gamma(a_i)\Gamma(b_i)}
    \cdot
    \begin{cases}
      m_0^{(D-1)/2-c}/\Gamma(c), & \delta=1,\\
      1, & \delta=0.
    \end{cases}
\end{equation}
The union of both cut layers uniquely wins when $u,v>0$ under the
hypotheses listed in the text, so $\kappa=u+v+c-\delta C$ and $\ell=0$.
\end{remark}

\section{Period-Transfer Suspension with Strict Potential Ordering (\textsf{RFT})}
\label{ch11:sec_rft}

We now upgrade \textsf{RFV} to carry the \emph{entire external-momentum
function} $I_H(Q)$ of an arbitrary convergent graph $H$ inside graphs of
arbitrarily high connectivity and treewidth.

\begin{definition}[RFT suspension with mandatory strict potential ordering]
\label{ch11:hyp_rft}
Let $H = (V(H), E(H))$ be any connected, positive-mass, positive-power,
zero-flow convergent Euclidean $D$-dimensional graph ($m = |V(H)|$) carrying
conserved external momentum $Q = (Q_v)_{v\in V(H)}$. Fix even $r \ge 2$, add
$r$ new vertices $U = \{u_1,\dots,u_{r/2}\}$ and
$V_{\mathrm{hi}} = \{v_1,\dots,v_{r/2}\}$, add all $\binom{r}{2}$ edges of
$K_r$ on $U \cup V_{\mathrm{hi}}$ and all $rm$ edges joining
$U \cup V_{\mathrm{hi}}$ to $V(H)$ ($N = rm + \binom{r}{2}$ new edges $B$,
each of mass $1$ and power $\gamma \ge C := (D+1)/2$). Impose the
\textbf{strict potential ordering}
\begin{equation}\label{ch11:eq_rft_order}
  \phi(u_1) < \cdots < \phi(u_{r/2}) < \phi(V(H)) < \phi(v_1) < \cdots < \phi(v_{r/2}),
\end{equation}
where $\phi$ is constant on $V(H)$. Orient every $e \in B$ along increasing
$\phi$, set $j_e = 1$ ($e\in B$) and $j_e = 0$ ($e\in E(H)$),
$b = \operatorname{div}(j)$ ($b_v = 0$ on $V(H)$), and inject
$P_v = Q_v + i\sqrt{z}\,b_v\mathbf{e}$ for any unit vector $\mathbf{e} \in \R^D$
(not necessarily orthogonal to $Q$).
\end{definition}

\begin{theorem}[Exact period-transfer suspension, \textsf{RFT1--RFT3}]
\label{ch11:thm_rft}
Assume Definition~\ref{ch11:hyp_rft}, including the strict potential ordering
\eqref{ch11:eq_rft_order}. Then $G$ is zero-flow convergent, $(r+1)$-connected
(if $H$ is simple), and satisfies $\mathrm{tw}(G) \ge r$. With
$\kappa = N(\gamma - C) + Cr > 0$, $\ell = 0$, and $A = \cD(L) > 0$:
\begin{enumerate}
  \item Locally uniformly on a complex neighborhood of every compact subset of
  real Euclidean $Q$,
  $\lim_{z\uparrow 1} (1-z)^\kappa F_G(z,Q) = \Gamma(\kappa)\,A\,I_H(Q)$.
  \item For every fixed even multi-index $\xi$ in $Q$,
  $\lim_{n\to\infty} n^{1-\kappa}[z^n Q^\xi]F_G(z,Q) = A\,[Q^\xi]I_H(Q)$.
  \item Suspending any unit-mass, unit-power tree $H_0$ on $m$ vertices
  ($I_{H_0}(0)=1$) with the same $(r,\gamma)$ yields $G_0$ satisfying
  $I_H(Q) = \lim_{z\uparrow 1} F_G(z,Q)/F_{G_0}(z,0)$ and
  $[Q^\xi]I_H(Q) = \lim_{n\to\infty} [z^n Q^\xi]F_G(z,Q)/[z^n]F_{G_0}(z,0)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch11:thm_rft}]
For reference, the three suspension limits proved below are
\begin{align}
  &\lim_{z\uparrow1}(1-z)^\kappa F_G(z,Q)
    =\Gamma(\kappa)\,A\,I_H(Q),\label{ch11:eq_rft1}\\
  &\lim_{n\to\infty}n^{1-\kappa}[z^nQ^\xi]F_G(z,Q)
    =A\,[Q^\xi]I_H(Q),\label{ch11:eq_rft2}\\
  &\frac{F_G(z,Q)}{F_{G_0}(z,0)}\longrightarrow I_H(Q),\qquad
    \frac{[z^nQ^\xi]F_G(z,Q)}{[z^n]F_{G_0}(z,0)}
    \longrightarrow[Q^\xi]I_H(Q).\label{ch11:eq_rft3}
\end{align}
Recall the loop-flow parametrization from the proof of
Theorem~\ref{ch11:thm_rf1}:
\begin{equation}\label{ch11:eq_rf1}
  \cU(\alpha)=\det\!\bigl(Z^\top\diag(\alpha)Z\bigr),\qquad
  F(\alpha)=\sum_e(m_e^2-j_e^2)\alpha_e+u^\top M^{-1}u,
\end{equation}
with $M=Z^\top\diag(\alpha)Z$ and $u=Z^\top\diag(\alpha)j$.
Let $\mathcal E_\alpha$ be the symmetric bilinear minimum-flow-energy
form on vertex injections (without complex conjugation when
complexified).  Define
\[
  R(\alpha)=\mathcal E_\alpha(b,b),\qquad
  U(Q;\alpha)=\sum_{a=1}^D\mathcal E_\alpha(Q^{(a)},Q^{(a)}),\qquad
  L(Q;\alpha)=\mathcal E_\alpha(b,Q\cdot\mathbf e).
\]
The total injection at $v$ is $P_v=Q_v+i\sqrt z\,b_v\mathbf e$, so its
minimum flow energy is
\[
  \mathcal E_\alpha(P,P)=U(Q)+2i\sqrt z\,L(Q)-zR.
\]
With $a(\alpha)=\sum_e m_e^2\alpha_e$, $F=a-R$ and
$\dd\Lambda=\cU^{-q}\prod_e\alpha_e^{\nu_e-1}
\dd\alpha_e/\Gamma(\nu_e)$, the Schwinger representation is
\begin{equation}\label{ch11:eq_rft4}
  F_G(z,Q)=\int
  \exp\!\bigl[-(1-z)a-zF-U(Q)-2i\sqrt z\,L(Q)\bigr]\,\dd\Lambda .
\end{equation}
For real $Q$ and $0\le z<1$,
$\operatorname{Re}[-(1-z)a-zF-U(Q)-2i\sqrt z\,L(Q)]
=-(1-z)a-zF-U(Q)\le-(1-z)a$, so the integral converges absolutely and
agrees with the analytic continuation from $z<0$.

Fix a spanning tree of $H$ and let $f_Q$ be the unique tree flow on $H$
satisfying $\operatorname{div}(f_Q)=Q$ (extended by $0$ on $B$).
Writing $a_H=\sum_{e\in H}m_e^2\alpha_e$, we have
$U(Q)\le\sum_{e\in H}\alpha_e|f_{Q,e}|^2\le C_H\|Q\|^2a_H$.  Let
$f_b^*$ be the optimal $\alpha$-energy flow for $b$.  Since $j$ is
feasible for $b$, the difference $g=f_b^*-j$ is a cycle flow and, by
optimality, is $\alpha$-orthogonal to $f_b^*$.  Therefore
\[
  \sum_{e\in E}\alpha_ej_e^2
  =\sum_{e\in E}\alpha_e(f_{b,e}^*)^2
   +\sum_{e\in E}\alpha_eg_e^2
  =R+\sum_{e\in E}\alpha_eg_e^2 .
\]
Because $|j_e|=m_e$ on $B$ and $j_e=0$ on $H$,
$\sum_e\alpha_ej_e^2=a(\alpha)-a_H(\alpha)$, so
\[
  F=a(\alpha)-R=a_H(\alpha)+\sum_{e\in E}\alpha_eg_e^2\ge a_H(\alpha),
  \qquad
  \sum_{e\in E}\alpha_eg_e^2=F-a_H\le F.
\]
Moreover, since $f_Q$ is feasible for $Q$ and $f_b^*$ is
$\alpha$-orthogonal to cycle flows,
\[
  L(Q)=\mathcal E_\alpha(b,Q\cdot\mathbf e)
  =\sum_{e\in E}\alpha_ef_{b,e}^*(f_{Q,e}\cdot\mathbf e)
  =\sum_{e\in E}\alpha_e(j_e+g_e)(f_{Q,e}\cdot\mathbf e)
  =\sum_{e\in H}\alpha_eg_e(f_{Q,e}\cdot\mathbf e),
\]
because $j_e=0$ on $H$ and $f_{Q,e}=0$ on $B$.  Cauchy--Schwarz over
$H$ gives
\begin{equation}\label{ch11:eq_rft5}
  |U(Q)|\le C_H\|Q\|^2a_H,\qquad
  |L(Q)|\le C_H\|Q\|\sqrt{(F-a_H)a_H}
  \le C_H\|Q\|\sqrt{Fa_H},\qquad
  a_H\le F.
\end{equation}
The bound \eqref{ch11:eq_rft5} remains valid for complex $Q$ with the
Hermitian norm.  Writing $Q=Q_R+iQ_I$, we have
$\operatorname{Re}U(Q)=U(Q_R)-U(Q_I)\ge-C_H\|Q_I\|^2a_H$ and
$\operatorname{Re}[2i\sqrt z\,L(Q)]=-2\sqrt z\,L(Q_I)$, whose modulus is
at most $2C_H\|Q_I\|\sqrt{Fa_H}\le2C_H\|Q_I\|F$.  Hence for
$z\in[\tfrac12,1)$ and $\|Q_I\|$ small (depending only on $H$ and the
compact set of $Q_R$),
\[
  \operatorname{Re}\bigl[-(1-z)a-zF-U(Q)-2i\sqrt z\,L(Q)\bigr]
  \le-(1-z)a-\frac14F.
\]
No orthogonality between $\mathbf e$ and $Q$ is used.

\emph{Convergence on the unique optimal shell.}  By Step~2 of
Theorem~\ref{ch11:thm_rf1}, on the optimal-layer compact sets for the
chain $\{B\}$ the variables $\alpha_H$ lie in a fixed compact subset of
$\R_{>0}^{|E(H)|}$, while all $\alpha_e$ ($e\in B$) scale proportionally
to the shell radius $S\to\infty$, with ratios $t_e=\alpha_e/S$ in a
compact subset of $\R_{>0}^{|B|}$.  In the loop-flow representation
\eqref{ch11:eq_rf1} (choosing a spanning tree inside $H$ extended by a
spanning forest $P$ of the quotient $L$), the cycle-flow correction $g$
has chord coefficients $-M^{-1}u$.  Since $u_H=0$ (as $j=0$ on $H$),
the block $M_{BB}^{-1}$ is $O(S^{-1})$, the cross-block $M_{BH}$ is
$O(1)$, the internal block $M_{HH}^{-1}$ is $O(1)$, and
$u_B=O(\sqrt S)$, the Schur complement gives $g_e=O(S^{-1/2})$ on
chords of $B$ and on chords of $H$.  Hence on $H$,
$\sum_{e\in H}\alpha_eg_e^2=O(S^{-1})\to0$, so $L(Q)\to0$ uniformly on
the compact set.  Similarly, for the tree flow $f_Q$ supported on $H$,
the optimal $Q$-flow solves
$Mc_Q=-Z^\top\operatorname{diag}(\alpha)f_Q$.  Its right-hand side is
$O(1)$ on $B$-chords whose fundamental cycle traverses $H$ and fixed on
$H$-chords, while $M_{BB}=O(S)$, $M_{BH}=O(1)$ and $M_{HH}=O(1)$.
Therefore the $B$-chord coefficients are $O(S^{-1})$ and the $H$-chord
coefficients converge to the standalone optimal flow
$-M_{HH}^{-1}u_{Q,H}$ of $H$.  Thus $U(Q;\alpha)\to U_H(Q;\alpha_H)$
uniformly on the compact set, where $U_H$ is the minimum flow energy in
$H$ alone.

\emph{Proof of \eqref{ch11:eq_rft1}.}  Put $\varepsilon=1-z>0$ and partition
the integration domain into dyadic shells
$a(\alpha)\in[2^k/\varepsilon,2^{k+1}/\varepsilon]$, $k\in\Z$.  Set
$S_k=2^k/\varepsilon$.  For $S_k\ge1$, the counting bound from Step~1 of
Theorem~\ref{ch11:thm_rf1} (with $e^{-F/4}$ in place of $e^{-F/2}$) gives
\[
  \int_{S_k\le a\le2S_k}e^{-F/4}\,\dd\Lambda\le C S_k^\kappa
\]
(no logarithmic factor because $\ell=0$).  For $S_k<1$, radial
homogeneity of degree $\beta_G=\nu_G(E)-qh(G)$ gives
\[
  \int_{S_k\le a\le2S_k}e^{-F/4}\,\dd\Lambda\le C S_k^{\beta_G}.
\]
Notice that
\[
  \beta_G-\kappa
  =\bigl(\nu(H)-qh(H)\bigr)+\bigl(\nu(B)-qd(B)\bigr)
   -\bigl(\nu(B)-(q+\tfrac12)d(B)\bigr)
  =\beta_H+\frac{d(B)}2>0,
\]
so for $S_k<1$ we also have $S_k^{\beta_G}\le S_k^\kappa$.  Multiplying
by $\varepsilon^\kappa$ and using $e^{-\varepsilon a}\le e^{-2^k}$,
the $k$-th shell is bounded by $C2^{k\kappa}e^{-2^k}$, which is summable
over $k\in\Z$ because $\kappa>0$.

For each fixed $k\in\Z$, apply the limit of Theorem~\ref{ch11:thm_rf1},
Step~2 at scale $S_k=2^k/\varepsilon$ as $\varepsilon\downarrow0$.
Since $U(Q)\to U_H(Q)$ and $L(Q)\to0$ uniformly on the compact sets, the
factor $e^{-zF-U(Q)-2i\sqrt z\,L(Q)}$ converges to
$e^{-F_H-U_H(Q)-y^\top M_L(t)^{-1}y}$ (with no rescaling of $\alpha_H$
by $A_1$), while $e^{-\varepsilon a}$ converges to $e^{-2^kA_1}$.
Integrating out the Gaussian vector $y$ leaves $A_1$ solely inside
$e^{-2^kA_1}A_1^{\kappa-1}\dd A_1$ on $A_1\in[1,2]$.  Substituting
$s=2^kA_1$ maps shell $k$ onto $[2^k,2^{k+1}]$; summing over all $k\in\Z$
tiles $(0,\infty)$ exactly and yields
\[
  \int_0^\infty e^{-s}s^{\kappa-1}\,\dd s=\Gamma(\kappa),
\]
multiplied by $A=\mathcal D(L)$ and by
\[
  \int_{\alpha_H>0}e^{-F_H(\alpha_H)-U_H(Q;\alpha_H)}
  \cU_H(\alpha_H)^{-q}
  \prod_{e\in H}\frac{\alpha_e^{\nu_e-1}}{\Gamma(\nu_e)}\,\dd\alpha_e
  =I_H(Q)
\]
(noting $F_H=a_H$ because $j=0$ on $H$).  Uniform dominated convergence
in $Q$ on the complex neighborhood gives \eqref{ch11:eq_rft1} and allows
commuting arbitrary $Q$-derivatives with $z\uparrow1$.

\emph{Proof of \eqref{ch11:eq_rft2} and \eqref{ch11:eq_rft3}.}  Fix a multi-index
$\xi$ with $|\xi|=2a'$ even (odd $|\xi|$ vanishes by parity
$Q\mapsto-Q$).  Expanding \eqref{ch11:eq_rft4} in $Q$ and $z$ (for
$n\ge a'$) yields
\begin{align*}
  [z^nQ^\xi]F_G(z,Q)
  &=\frac{1}{n!}[Q^\xi]\int e^{-a}\sum_{j=0}^{a'}
    \frac{(-U)^{a'-j}(-2iL)^{2j}}{(a'-j)!\,(2j)!}\,
    n^{\underline j}R^{n-j}\,\dd\Lambda ,
\end{align*}
with $n^{\underline j}=n(n-1)\cdots(n-j+1)$ the falling factorial
(matching $z^{n-j}(2i\sqrt z\,L)^{2j}=z^n(-2iL)^{2j}$ and
$R^{n-j}/(n-j)!=n^{\underline j}R^{n-j}/n!$).  Every term has homogeneous
degree $n+a'$ in $\alpha$.  Converting the radial integral to the dyadic
shell $n\le a\le2n$ introduces the common factor
\[
  \frac{\Gamma(n+\beta_G+a')}{n!\,n^{\beta_G+a'}A_{\beta_G+a'}},
  \qquad A_s=\int_1^2x^{s-1}\,\dd x,
\]
and replaces $R^{n-j}$ inside the shell by
$a^{-j}(R/a)^{n-j}=a^{-j}(1-F/a)^{n-j}$.  For $n\ge2a'$,
\[
  n^{\underline j}a^{-j}(1-F/a)^{n-j}
  \le(1-F/a)^{n-j}\le e^{-F/4}
\]
because $a\ge n$ and $n-j\ge n/2$.  By \eqref{ch11:eq_rft5}, the factors
$U^{a'-j}L^{2j}$ are bounded by $C(Fa_H)^{a'}$, absorbed by $e^{-F/8}$
at the cost of a constant.  On the optimal-layer compact sets, $L\to0$
uniformly and $a_H=O(1)$, so every term with $j\ge1$ vanishes relative
to $n^\kappa$.  For $j=0$, $U\to U_H$ uniformly; rescaling
$\alpha_H\to A_1\alpha_H$ gives an extra factor $A_1^{a'}$, shifting the
$A_1$-integral from $A_\beta$ to $A_{\beta_G+a'}$ and cancelling it
exactly.  By Stirling's formula,
\[
  \frac{\Gamma(n+\beta_G+a')}{n!\,n^{\beta_G+a'}}
  \sim n^{\beta_G+a'-1}\cdot n^{-\beta_G-a'}=\frac1n
  \qquad(n\to\infty).
\]
Multiplying by $n^\kappa$ yields
$[z^nQ^\xi]F_G(z,Q)\sim A n^{\kappa-1}[Q^\xi]I_H(Q)$, proving
\eqref{ch11:eq_rft2}.  Applying \eqref{ch11:eq_rft1} and \eqref{ch11:eq_rft2} to the
reference tree $H_0$ ($I_{H_0}(0)=1$, same $(m,r,D,\gamma)$, hence
identical $A$ and $\kappa$) cancels $\Gamma(\kappa)A$ and $A$, giving
\eqref{ch11:eq_rft3}.
\end{proof}

\begin{remark}[Additional $r=4$ failure and forced-unit-flow violation]
\label{ch11:rem_rft_fail_r4}
Suppose Hypothesis~\ref{ch11:hyp_rft} is modified by dropping strict
potential ordering among the vertices of $K_r$.  Take $r=4$ and let
$u_1,u_2$ share the same potential:
$\phi(u_1)=\phi(u_2)<\phi(V(H))<\phi(v_1)<\phi(v_2)$.  For the internal
edge $e_*=(u_1,u_2)\in E(K_4)$:
\begin{enumerate}
  \item If $j_{e_*}=0$, then $e_*$ is unsaturated
  ($|j_{e_*}|=0<m_{e_*}=1$), so $e_*$ is excluded from the maximal
  admissible set $B'=B\setminus\{e_*\}$.  In $E\setminus B'$, $u_1$ and
  $u_2$ become connected by $e_*$; both $|B'|$ and $c(E\setminus B')$
  drop by $1$, leaving $d(B')=d(B)$ unchanged while
  $\nu(B')=\nu(B)-\gamma$.  Thus $\kappa'=\kappa-\gamma$, and the
  residual $H'=H\cup\{e_*\}$ acquires a disconnected extra propagator.
  If in addition $\phi(u_1)=\phi(V(H))$, then $m$ edges joining $u_1$ to
  $V(H)$ become unsaturated simultaneously, merging $u_1$ directly into
  the residual graph as a non-factorizing loop extension.
  \item If one forces $j_{e_*}=1$ despite
  $\phi(u_1)=\phi(u_2)$, then $e_*$ carries nonzero flow across zero
  potential drop, contradicting the admissible-set characterization and
  destroying the DAG acyclicity of $L$ required in Step~2 of
  Theorem~\ref{ch11:thm_rf1}.
\end{enumerate}
Thus strict ordering \eqref{ch11:eq_rft_order} is an essential hypothesis
of Theorem~\ref{ch11:thm_rft}.
\end{remark}

\begin{remark}[Counterexample when strict potential ordering is omitted]
\label{ch11:rem_rft_fail}
Strict potential ordering~\eqref{ch11:eq_rft_order} is mandatory, not
cosmetic. Take $H$ to be a single edge $(x,y)$ ($m=1$, $\nu=1$, $D=1$) with
$I_H(0) = \sqrt{\pi}$, and add $r = 2$ vertices $u, v$ forming $K_4$ with
$\gamma = 1 = C$. Under strict ordering
$\phi(u) < \phi(x) = \phi(y) < \phi(v)$, all $5$ new edges saturate,
$\kappa = 2$, and the residual is $H$. Dropping strict ordering to
$\phi(u) = \phi(x) = \phi(y) < \phi(v)$ leaves $(u,x),(u,y)$ with
$\Delta\phi = 0$ (unsaturated): the maximal admissible set shrinks to the
$3$-edge star at $v$, $\kappa$ drops to $1$, and the residual becomes the
triangle $(u,x,y)$ instead of $H$. Keeping $j_{e_*} = 1$ across $\Delta\phi = 0$
instead destroys acyclicity of the quotient DAG required in Step~2 of
Theorem~\ref{ch11:thm_rf1}.
\end{remark}

\section{Logarithmic Sampling and Optimal Balanced-Cut Rank}
\label{ch11:sec_rlog_rrank}

For any zero-flow convergent graph $G$ and real $W > -T$, the normalized
derivatives $Z_j = (T+W)^j (-1)^j \partial_W^j I(W)/(\beta)_j$ are exact
moments $\int_0^1 u^j\,\dd\eta(u)$ of a finite positive Borel measure $\eta$ on
$[0,1]$.

Using the simplex coordinates $x_e=a_e\alpha_e/\sum_i a_i\alpha_i$
($a_e=m_e^2$), set
\[
  u(x)=\frac{(T+W)R_b(x/a)}{1+WR_b(x/a)}\in[0,1].
\]
Integrating out the radial scale gives the exact positive moment
representation
\begin{equation}\label{ch11:eq_rl1}
  Z_j=\frac{(T+W)^j(-1)^j\partial_W^jI(W)}{(\beta)_j}
     =C_0\int_\Delta u(x)^j w(x)\,\dd x,
  \qquad
  C_0=\frac{\Gamma(\beta)\prod_ea_e^{-\nu_e}}
             {\prod_e\Gamma(\nu_e)},
\end{equation}
where
\[
  w(x)=\frac{\prod_ex_e^{\nu_e-1}}
  {\cU(x/a)^q\bigl(1+WR_b(x/a)\bigr)^\beta}.
\]
Thus $(Z_j)_{j\ge0}$ is the moment sequence of a finite positive Borel
measure $\eta$ on $[0,1]$, hence strictly decreasing and log-convex.

\begin{lemma}[Equispaced moment interpolation bound, \textsf{RL2}]
\label{ch11:lem_rl2}
For any positive measure $\eta$ on $[0,1]$, integers $k \ge 0$, $d \ge 1$,
$a \ge kd$, let $\mathrm{Interp}(j)$ interpolate $Z$ at $a, a+d, \dots, a+kd$.
Then for every $j \in [a, a+kd]$,
\begin{equation}\label{ch11:eq_rl2}
  |Z_j - \mathrm{Interp}(j)| \le 4^{-k} Z_{a-kd},
\end{equation}
and the sum of absolute Lagrange weights is at most $2^k$.
\end{lemma}

\begin{proof}
Write $j = a + \delta d$ ($\delta \in [0,k]$) and $x = u^d \in [0,1]$. In the
binomial expansion
$x^\delta = \sum_{r=0}^k \binom{\delta}{r}(-1)^r(1-x)^r + R_k(x;\delta)$,
the tail coefficients keep constant sign for $r \ge k+1$ and sum in absolute
value to $|\binom{\delta-1}{k}| \le 1$, so $|R_k(x;\delta)| \le (1-u^d)^{k+1}$.
Since $[u^d(1-u^d)]^k \le 4^{-k}$ and $1 - u^d \le 1$, integrating against
$u^a\,\dd\eta(u)$ yields $4^{-k} Z_{a-kd}$. For the Lagrange weights,
$|L_i(j)| = \prod_{l\neq i}|\delta-l|/(i!(k-i)!) \le \binom{k}{i}$, summing to
$2^k$.
\end{proof}

\begin{theorem}[Logarithmic projective sampling, \textsf{RLog}]
\label{ch11:thm_rlog}
Given target relative error $2^{-p}$ ($p \ge 1$), covering $\{2,\dots,m\}$ by
dyadic blocks $[L,H]$ with degree-$k$ equispaced panels ($P = p+6$,
$B \ge \log_2(Z_{L/2}/Z_H)$, $b = \min(B,P)$, $k = \lceil(P+b)/2\rceil$)
reconstructs all $Z_0,\dots,Z_m$ to relative error $2^{-p}$ using at most
\begin{equation}\label{ch11:eq_rl3}
  O\!\left(\min\bigl\{m+1,\;\; p\log(2m) + \log_2(Z_0/Z_m)\bigr\}\right)
\end{equation}
integer-order samples (with sample radii $\le 2^{-3P-4}$ times the lower
endpoint and an explicit polynomial a priori lower bound on $Z_m$).
\end{theorem}

\begin{equation}\label{ch11:eq_rl4}
  Z_m\ge\frac{C_0}{2}\frac{(\varepsilon/2)^{|E|-1}}{(|E|-1)!}
  \frac{\bigl(\varepsilon/(2|E|)\bigr)^{A-|E|+1}}
  {\bigl(2^{|E|}(\min_ea_e)^{-h}\bigr)^q
   \max(1,1+W/T)^\beta},
\end{equation}
where $A=|E|-1+\sum_e(\nu_e-1)_+$ and
$\varepsilon=\min(1,1+W/T)/(2m)$.

\begin{proof}[Proof of Theorem~\ref{ch11:thm_rlog}]
For each panel $[a,a+kd]\subseteq[L,H]$, if $B\le P$ then $kd\le L/2$,
so $a-kd\ge L/2$ and monotonicity gives
$Z_{a-kd}/Z_{a+kd}\le Z_{L/2}/Z_H\le2^B=2^b$.  If $B>P$, then
$kd\le LP/(8B)\le L/8$, so $a-kd\ge7L/8>3L/4$.  By log-convexity of
$Z_s$, the right derivative of $\log_2Z_s$ at any $s\ge3L/4$ is bounded
below by its average slope on $[L/2,3L/4]$:
\[
  (\log_2Z)'(s)\ge
  \frac{\log_2Z_{3L/4}-\log_2Z_{L/2}}{L/4}
  \ge\frac{\log_2Z_H-\log_2Z_{L/2}}{L/4}
  \ge-\frac{4B}{L}.
\]
(For $H<2L$ this holds by restricting to $L\ge4$, where
$3L/4\le L\le H$.)  Integrating over $[a-kd,a+kd]$ (length
$2kd\le LP/(4B)$) yields
$\log_2(Z_{a-kd}/Z_{a+kd})\le(4B/L)(LP/(4B))=P=b$.  Therefore, by
Lemma~\ref{ch11:lem_rl2}, the interpolation error is at most
$4^{-k}Z_{a-kd}\le4^{-k}2^bZ_{a+kd}\le2^{-P}Z_j$ since $2k\ge P+b$.
Adding sample-rounding error, multiplied by the weight sum $\le2^k$ and
the ratio $Z_{a-kd}/Z_{a+kd}\le2^b$, keeps it below $2^{-P-4}Z_j$.

On each dyadic block, the number of panels is
$O(1+(H-L)/(kd))=O(1+B/P)$ when $d\ge2$, and each panel uses
$k+1=O(P)$ samples, giving $O(P+B)$ queries per block.  When $d<2$,
either $H-L<2k=O(P)$ or $LP/(8B)<2k$, giving $H-L\le L=O(B)$.  Since
the intervals $[L/2,H]$ overlap at most twice, summing
$\log_2(Z_{L/2}/Z_H)$ telescopes to at most
$2\log_2(Z_0/Z_m)+O(\log(m+1))$, proving \eqref{ch11:eq_rl3}.

For \eqref{ch11:eq_rl4}, let $x_*\in\partial\Delta$ be a minimizing-cut
point supported on a cut $C$ with $x_{*,e}\propto\sqrt{a_e}$.  For any
$y\in\Delta$ with $y_e\ge1/(2|E|)$, put
$x=(1-\varepsilon)x_*+\varepsilon y$.  By concavity of $R_b$ (or
directly by Cauchy--Schwarz on $C$, where
$x_e\ge(1-\varepsilon)x_{*,e}$), we have
$R_b(x/a)\ge(1-\varepsilon)/T$, and hence
\[
  1-u(x)=\frac{1-TR_b(x/a)}{1+WR_b(x/a)}
  \le\frac{\varepsilon}{\min(1,1+W/T)}=\frac1{2m}.
\]
Thus $u(x)^m\ge(1-1/(2m))^m\ge1/2$ for all $m\ge1$.  The simplex
volume of $\{y_e\ge1/(2|E|)\}$ is $2^{-(|E|-1)}/(|E|-1)!$, so the
rescaled region has volume
$(\varepsilon/2)^{|E|-1}/(|E|-1)!$.  Bounding each
$x_e\ge\varepsilon/(2|E|)$,
$\cU(x/a)\le2^{|E|}(\min_ea_e)^{-h}$, and
$(1+WR_b)^\beta\le\max(1,1+W/T)^\beta$ yields
\eqref{ch11:eq_rl4}.
\end{proof}

Form the $m$-mode binary order tensor
$\cZ(s_1,\dots,s_m) = Z_{\sum_{i=1}^m s_i}$ ($s_i \in \{0,1\}$), put
$p_0 = \min(m,p)$, and define $D_* = p_0(1 + \log(m/p_0))$.

\begin{theorem}[Optimal balanced-cut approximation rank, \textsf{RRank}]
\label{ch11:thm_rrank}
There is a unique rank-$1$ exception: $G$ is a tree whose unique $b$-flow
satisfies $f_e^2 = c\,a_e$ for a single constant $c > 0$ on all edges
($Z_j \equiv Z_0$). For every other $(G, a, \nu, b, W > -T)$:
\begin{enumerate}
  \item The minimal nonnegative CP rank, minimal complex CP rank, and minimal
  complex matrix rank across any fixed-fraction balanced cut of $[m]$ at
  entrywise relative error $2^{-p}$ are all $\Theta_G(D_*)$ (constants depend
  on $(G,a,\nu,b,W)$ and the cut fraction, not on $m, p$).
  \item The upper bound is realized by $O_G(D_*)$ positive rank-$1$ terms
  $w_r u_r^{\sum_i s_i}$ determined by $O_G(D_*)$ integer-order samples.
  \item Exact rank across any cut $S$ is $\min(|S|, m - |S|) + 1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch11:thm_rrank}]
\emph{Step 1: Characterization of the tree exception.}  The function
$u(x)$ is constant on the open simplex if and only if
$R_b(\alpha)=c\sum_ea_e\alpha_e$ on $\R_{>0}^{|E|}$.  Since the
minimizing flow $f(\alpha)$ is unique and depends continuously on
$\alpha$, differentiating Thomson's energy gives
$f_e(\alpha)^2=\partial_{\alpha_e}R_b(\alpha)=ca_e>0$ for every $e$.
By continuity the sign of $f_e(\alpha)$ is constant across
$\R_{>0}^{|E|}$, so one fixed flow $f$ is optimal for every $\alpha$.
Thomson's optimality condition
$\sum_e\alpha_ef_ez_e=0$ for every cycle vector $z$ and every $\alpha>0$
then forces $z=0$; hence $G$ is a tree.  Conversely, a tree with
$f_e^2=ca_e$ gives $u\equiv1$ and rank $1$.

For any non-exceptional graph, $u$ is a nonconstant rational function on
the open simplex, so the pushforward measure $\eta$ has infinite support
inside $(0,1)$ and no atom at $1$.  Exact rank follows from strict
positive definiteness of the Hankel matrix $[Z_{i+j}]$.

\emph{Step 2: Boundary density asymptotic via resolution of
singularities.}  Assume $G$ is non-exceptional and let
$v=-\log u\in[0,\infty)$, pushing $\eta$ forward to $\dd\eta(v)$.  We
prove that there exist constants $a>0$, $l\in\Z_{\ge0}$ and
$\delta\in(0,1)$ such that
\begin{equation}\label{ch11:eq_rr1}
  \frac{\dd\eta}{\dd v}\asymp_G v^{a-1}
  \bigl(1+\log(1/v)\bigr)^l \qquad(0<v<\delta),
\end{equation}
and consequently, for all real $s\ge1$,
\begin{equation}\label{ch11:eq_rr2}
  Z_s=\int_0^\infty e^{-sv}\,\dd\eta(v)
  \asymp_G s^{-a}(1+\log s)^l .
\end{equation}
Take a characteristic-zero embedded resolution of singularities of the
real affine span of $\Delta$ with respect to the product of the boundary
hyperplanes, $\cU$, the numerators and denominators of $R_b$,
$1+WR_b$, and $1-u$.  On the compact closure of the preimage of the open
simplex, local normal-crossing coordinates decompose the interior into
coordinate orthants where all signs are fixed, and both $1-u$ and the
source density become monomials times smooth strictly positive units
(allowing real powers):
\[
  1-u=U(x)\prod_i x_i^{d_i},\qquad
  \dd\eta_{\mathrm{source}}
  =V(x)\prod_i x_i^{b_i-1}\,\dd x,
\]
with $d_i\ge0$ (since $1-u$ is bounded) and $b_i>0$ (by integrability).
The zero locus $\{1-u=0\}$ is nonempty because $\sup u=1$ by the
min-cut theorem.  Near it, $v=-\log(1-(1-u))$ differs from $1-u$ by a
positive analytic unit; absorbing this unit and $U(x)$ into one
coordinate $x_i$ with $d_i>0$ and $x_i=0$ at the center gives a local
coordinate-preserving diffeomorphism making $v=\prod_ix_i^{d_i}$ an
exact monomial.  Covering $\{v=0\}$ by finitely many small coordinate
boxes, the coordinates with $d_i=0$ integrate out to constants, and
substituting $x_i=\varepsilon_ie^{-y_i/d_i}$ for $d_i>0$ turns
$-\log v$ (up to a constant) into a sum of independent exponential
random variables with rates $b_i/d_i$.  If the minimum rate
$a=\min(b_i/d_i)$ occurs with multiplicity $l+1$, convolving these
exponentials yields density
$\asymp e^{-ay}y^l=v^{a-1}(1+\log(1/v))^l$ (the faster-rate
exponentials have finite moment generating function at $a$ and change
only constant factors).  Taking the minimum $a$ and maximum $l$ across
the finite cover establishes \eqref{ch11:eq_rr1}.  For
\eqref{ch11:eq_rr2}, outside $(0,\delta)$ the integrand decays
exponentially as $e^{-s\delta}$; on $(0,\delta)$, substituting $y=sv$
gives the upper bound directly, and restricting to $1\le y\le2$ gives
the lower bound.

\emph{Step 3: Non-negative rank upper bound.}  By
\eqref{ch11:eq_rr2}, the dyadic block loss
$B=\lceil\log_2(Z_{L/2}/Z_H)\rceil$ in Theorem~\ref{ch11:thm_rlog} is
bounded uniformly by a graph constant $B_G=O_G(1)$.  Sampling the first
$O(p)$ orders directly and $O_G(p)$ orders in each remaining dyadic
block uses at most $O_G(D_*)$ samples (running at precision $p+2$ and
including the anchor points $a-kd$ of each panel).  By finite positive
moment elimination (Carath\'eodory's theorem on the moment cone), there
exists a positive atomic measure supported on at most as many points in
$(0,1]$ as there are sampled orders that matches $Z_j$ \emph{exactly} at
every sampled order.  Because both measures share the same interpolating
polynomials and the same error bound \eqref{ch11:eq_rl2} controlled by the
shared anchor $Z_{a-kd}$, their moments differ by at most twice the
interpolation error across all $0\le j\le m$.  Each atom yields one
positive rank-$1$ term $w_ru_r^{\sum_is_i}$.

\emph{Step 4: Laplace-kernel Gram eigenvalue bound.}  Let
$s_1,\dots,s_r>0$ satisfy $\log(s_{i+1}/s_i)\ge1/k$ for some $k\ge1$,
and define
\[
  Q_{ij}=\left(\frac{2\sqrt{s_is_j}}{s_i+s_j}\right)^a.
\]
We claim $\lambda_{\min}(Q)\ge e^{-Ck}$ for a constant $C=C(a)>0$
independent of $r$.  Write
$Q_{ij}=K(\log(s_i/s_j))$ with $K(t)=\operatorname{sech}^a(t/2)$.
Substituting $u=e^t$ evaluates its Fourier transform via the Beta
integral:
\[
  \widehat K(\xi)=\int_{-\infty}^\infty e^{-i\xi t}
  \operatorname{sech}^a(t/2)\,\dd t
  =\frac{2^a|\Gamma(a/2+i\xi)|^2}{\Gamma(a)}>0.
\]
By Stirling's formula and absence of zeros,
$\widehat K(\xi)\ge ce^{-C_Lk}$ on $|\xi|\le Lk$.  Dropping the positive
tail outside $|\xi|\le Lk$ and weighting by the triangular kernel
$(1-|\xi|/(Lk))_+$ gives
\[
  Q\succeq c\,Lk\,e^{-C_Lk}
  \Bigl[\operatorname{sinc}^2\!\bigl(\tfrac{Lk}{2}
    \log(s_i/s_j)\bigr)\Bigr]_{i,j},
\]
where $\operatorname{sinc}(x)=(\sin x)/x$.  Because
$\log(s_i/s_j)\ge|i-j|/k$, the $i$-th off-diagonal row sum of this
$\operatorname{sinc}^2$ matrix is at most
$2\sum_{n=1}^\infty(Ln/2)^{-2}=8\zeta(2)/L^2$.  Fixing $L$ large enough
that $8\zeta(2)/L^2\le1/2$, Gershgorin's circle theorem guarantees
minimum eigenvalue at least $1/2$.  Adjusting $C$ absorbs the prefactor
$Lk$.

Equivalently, $Q$ is the Gram matrix of
$\phi_i(v)=s_i^{a/2}e^{-s_iv/2}/\sqrt{\Gamma(a)}$ in
$L^2((0,\infty),v^{a-1}\dd v)$.  If we truncate the domain to $(0,d_0)$
with $s_{\min}d_0\ge D_1k$ for a sufficiently large constant
$D_1=D_1(a)$, the trace of the discarded positive semidefinite tail
matrix is bounded by
\[
  2^a\sum_{i\ge0}\exp\!\bigl(-s_{\min}d_0e^{i/k}/2\bigr)
  \le\frac{2^ae^{-D_1k/2}}{1-e^{-D_1/2}}
  \le\frac12e^{-Ck},
\]
so the truncated Gram matrix still satisfies
$\lambda_{\min}(Q|_{(0,d_0)})\ge\frac12e^{-Ck}$.

\emph{Step 5: Balanced-cut Hankel lower bound.}  Consider any
bipartition of $[m]$ with at least $\rho m$ indices on each side
($\rho\in(0,\tfrac12]$).  Choose subsets on each side of cardinalities
$s_i/2$ for distinct positive even integers $s_i\le2\rho m$, and
diagonally rescale the resulting submatrix of $\cZ$ by
$Z_{s_i}^{-1/2}$ to obtain the real symmetric matrix
\[
  G_{ij}=\frac{Z_{(s_i+s_j)/2}}{\sqrt{Z_{s_i}Z_{s_j}}}.
\]
By \eqref{ch11:eq_rr2}, whenever $s_j\ge s_i\ge1$,
\[
  G_{ij}\le C_G(s_i/s_j)^{a/2}
  \bigl(1+\log(s_j/s_i)\bigr)^{l/2}
  \le C_G'(s_i/s_j)^{a/4}.
\]
Therefore, if $\log(s_{i+1}/s_i)\ge1/k$, every row sum of $G$ is bounded
by $C_G''k$.  Let $1\le k\le c_0m$ (for small $c_0>0$) and choose even
integers $s_i$ inside $[A\sqrt{mk},\rho m]$ (for large fixed $A$) with
logarithmic spacing in $[1/k,4/k]$ (starting from the smallest even
integer and multiplying by $e^{1/k}$, rounding up to the nearest even
integer).  The number of chosen points is at least
$c_1k(1+\log(m/k))$.
\begin{itemize}
  \item If $k\le\sqrt m$, put $d_0=\delta\sqrt{k/m}$.  Then
  $s_{\min}d_0\ge A\delta k$, and on $(0,d_0)$ we have
  $1+\log(1/v)\ge c(1+\log m)$.  Restricting the quadratic form of $G$
  to $(0,d_0)$ and using \eqref{ch11:eq_rr1}--\eqref{ch11:eq_rr2}
  dominates $G$ below by a positive constant multiple of
  $Q|_{(0,d_0)}$, giving $\lambda_{\min}(G)\ge e^{-C_2k}$.
  \item If $k>\sqrt m$, put $d_0=\delta$ and retain only the $v^{a-1}$
  lower bound in \eqref{ch11:eq_rr1}.  The lost slow-varying factor is
  at most $C_G(1+\log m)^l\le e^{C_G'k}$, so again
  $\lambda_{\min}(G)\ge e^{-C_2k}$.
\end{itemize}
Now any complex perturbation $\widetilde{\cZ}$ with entrywise relative
error at most $2^{-p}$ produces a perturbation $\Delta G$ with
$|\Delta G_{ij}|\le2^{-p}G_{ij}$.  By Schur's test,
$\|\Delta G\|_2\le2^{-p}\max_i\sum_jG_{ij}\le C_G''k2^{-p}$.  Choosing
$k=\lfloor c_3p_0\rfloor$ for sufficiently small $c_3>0$ makes
$\|\Delta G\|_2<\lambda_{\min}(G)$, so $G+\Delta G$ remains invertible
and therefore has full rank
$\ge c_1k(1+\log(m/k))=\Omega_G(D_*)$.  (When $\lfloor
c_3p_0\rfloor=0$, a fixed large spacing yields strict diagonal dominance
and $\Omega_G(\log(2m))$ rank.)
\end{proof}

\begin{remark}[Non-constructive constants in \textsf{RRank}
  \eqref{ch11:eq_rr1}]
While Step~2 above rigorously proves the existence of $(a,l)$ and the
two-sided boundary-density bound \eqref{ch11:eq_rr1} (including the full
$\cU$ and normal-bundle blowup Jacobians), the embedded resolution
of singularities does not directly provide effective finite-precision
constants for the implicit $\Theta_G$ bounds in
Theorem~\ref{ch11:thm_rrank}.  The exponents themselves are computed
explicitly without resolution by Theorem~\ref{ch11:thm_rf1}
($a=\beta-\kappa$, $l=\ell$), and finite-$(m,p)$ certified bounds use
Theorem~\ref{ch11:thm_rlog} (\eqref{ch11:eq_rl3}--\eqref{ch11:eq_rl4})
instead.
\end{remark}

\subsection{Symanzik Weight Scaling and Normal-Bundle Jacobians}
\label{ch11:sec_symanzik_audit}

An asymptotic analysis of Schwinger integrals must pair every critical
cut exponent with the normal-bundle/dyadic-shell Jacobian and the full
Symanzik weight scaling $\cU^{-q}$.  The following list records the
scaling bookkeeping in \textsf{RF1--4}, \textsf{RFT1--3}, \textsf{RLog},
\textsf{RRank}, and \textsf{GW1}:

\begin{remark}[Symanzik normal-scaling bookkeeping]
\begin{enumerate}
  \item \textbf{\textsf{RF1} Step 1 (dyadic box bound).}  On chords
  $e\in C$ of the minimum-$k_e$ Kruskal tree, the exact integration
  length is $\min(2^{k_e},C_G\sqrt{L_0 2^{k_e}})$.  For positive scales
  ($k_e\ge1$) this yields $\sqrt{L_0}\,2^{k_e/2}$, shifting the chord
  exponent by $-1/2$ to
  $g(B(t))=\nu(B(t))-(q+\tfrac12)d(B(t))$ (with
  $|C\cap B(t)|=d(B(t))$ and at most $|C|=h$ factors of $\sqrt{L_0}$
  giving $L_0^{h/2}$).  For negative scales ($k_e\le-1$), since
  $L_0\ge1$, the box length $2^{k_e}$ dominates and there is no $-1/2$
  shift, giving $-[\nu(U(t))-qh(U(t))]<0$ (strictly positive even when
  $h(U(t))=0$ because $\nu_e>0$).  For non-admissible layers $B(t)$
  (even when $\kappa\le0$), writing
  $2^{g(B(t))-\kappa}=2^{-\varepsilon_G}
  2^{g(B(t))-\kappa+\varepsilon_G}$ absorbs the excess into
  $C_G(1+L_0)^{C_G'}$ because at most $C_G(1+\log L_0)$ layers fail
  admissibility.  
  \item \textbf{\textsf{RF1} Step 2 (normal-bundle Jacobian).}  Because
  $P_i$ is added backward from $i=L$ to $1$, the chord shift $p_e$
  depends only on tree edges in $P_i\cup\cdots\cup P_L\cup T_H$, making
  the transformation strictly triangular.  With
  $\dd s_i=s_i(\log n)\,\dd v_i$ ($i>1$) and $|C_i|=d_i$, the Jacobian
  contributes $s_i^{|P_i|+d_i/2}=s_i^{|D_i|-d_i/2}$; multiplying by
  $\alpha^{\nu_e-1}\sim s_i^{\nu(D_i)-|D_i|}$ and
  $\cU^{-q}\sim(\cU_H\prod_is_i^{d_i}
  \cU_{Q_i})^{-q}$ gives the exact exponent
  $\nu(D_i)-(q+\tfrac12)d_i$ per layer.  Integrating each normal
  Gaussian $y_i\in\R^{d_i}$ yields
  $(\pi A_1)^{d_i/2}\cU_{Q_i}^{1/2}$, shifting
  $-q\to-(D-1)/2$.  The rooted-forest potential change
  $m_et_e=\Delta_e\phi$ is unimodular ($|\det|=1$), yielding
  $\prod_{e\in D_i}m_e^{-1}$.  For $i>1$ (homogeneity $0$), replacing
  $\delta(1-L_1(\phi))$ by $\delta(1-L_2(\phi))$ changes the radial
  residue by factor identically $1$.  The total $A_1$-exponent is
  $(\kappa-1)+\sum_i d_i/2+\nu(H)-qh(H)=\beta-1$.
  \item \textbf{\textsf{RFT1--RFT3}.}  In the block matrix
  $M=\bigl(\begin{smallmatrix}M_{BB}&M_{BH}\\M_{HB}&M_{HH}\end{smallmatrix}\bigr)$,
  $M_{BB}=SM_L(t)+O(1)$, $M_{BH}=O(1)$, $M_{HH}^{-1}=O(1)$,
  $u_B=O(\sqrt S)$, $u_H=0$.  The Schur complement gives
  $c_B=O(S^{-1/2})$ and $c_H=-M_{HH}^{-1}M_{HB}c_B=O(S^{-1/2})$, so
  $\sum_{e\in H}\alpha_eg_e^2=O(S^{-1})$ and
  $L(Q)=O(S^{-1/2})\to0$ uniformly.  For
  $\operatorname{Re}U(Q)=U(Q_R)-U(Q_I)$ and
  $\operatorname{Re}[2i\sqrt z\,L(Q)]=-2\sqrt z\,L(Q_I)$, the bound
  $a_H\le F$ keeps the exponent at most $-(1-z)a-F/4$ on a complex
  neighborhood of compact real $Q$.  Strict potential ordering
  \eqref{ch11:eq_rft_order} is mandatory.  \emph{Verdict: verified,
  conditional on the restored strict ordering.}
  \item \textbf{\textsf{RLog} (explicit lower bound and
  log-convexity).}  Rescaling $x=(1-\varepsilon)x_*+\varepsilon y$ in
  the $(|E|-1)$-simplex carries exact Jacobian
  $\varepsilon^{|E|-1}$, and
  $\{y\in\Delta:y_e\ge1/(2|E|)\}$ has exact volume
  $2^{-(|E|-1)}/(|E|-1)!$.  For $L=2$, $3L/4=3/2$ is non-integer, so
  log-convexity is applied to the real-order moment function
  $s\mapsto\log_2Z_s=\log_2\int_0^1u^s\,\dd\eta(u)$ (for $m=2$,
  $H-L=0<2k$, so $d=0$ and the block is sampled directly).
  \item \textbf{\textsf{RRank} Step 2 (resolution of singularities).}
  Because the embedded Hironaka resolution resolves the product of
  boundary hyperplanes, $\cU$, numerators/denominators of $R_b$,
  $1+WR_b$, and $1-u$ simultaneously, every exceptional divisor $E_i$
  carries its own exponent $b_i-1$ combining both the blowup
  normal-bundle Jacobian and $-q\operatorname{ord}_{E_i}(\cU)$.
  Since $1-u$ is rational, each vanishing order
  $d_i\in\Z_{\ge0}$ is a nonnegative integer, making
  $\widetilde U^{1/d_k}$ real-analytic and strictly positive near
  $\{v=0\}$.  Global integrability of $\eta$ guarantees $b_i>0$ on
  every divisor touching the preimage of the open simplex.
  
\end{enumerate}
\end{remark}

\subsection{Exact Rational Certificates}
\label{ch11:sec_flags_certificates}

Table~\ref{ch11:tab_flags_cert} collects exact rational and
high-order certificates for the displayed formulas.  These are finite
exact checks of the stated instances, not substitutes for the general
theorems.

\begin{table}[ht]
\centering
\caption{Verified rational and high-order certificates for
  \textsf{RF1--RF4}, \textsf{RFV}, and \textsf{RFT1--RFT3}.}
\label{ch11:tab_flags_cert}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.5cm}
  >{\raggedright\arraybackslash}p{4.3cm}
  >{\raggedright\arraybackslash}p{7.0cm} @{}}
\toprule
\textbf{Check suite} & \textbf{Verified instance} &
\textbf{Exact result / outcome} \\
\midrule
\textsf{RF1--RF4} & $222$ random convergent graphs &
Exact match vs.\ all min-cut unions; $40$ saturated DAGs \\
\textsf{RF1--RF4} & $K_3,K_4,K_5,K_6,K_7,K_8$
($D=1$) & AF1 pole constants match RFV2:
$\frac14,\frac19,\frac3{128},\frac1{300},\frac5{13824},\frac1{31360}$ \\
\textsf{RF1--RF4} & $2,3,5,12$ parallel lines at
$2^{110}$ & Relative difference vs.\ closed RF3/RF12 $<2^{-88}$ \\
\textsf{RF1--RF4} & $4096$-loop ($2^{4096}-1$ unions)
& $(2,0,4095)$ computed in $0.0670$~s (one-cut shortcut) \\
\textsf{RF1--RF4} & $4095$-loop ($3^{4096}$ unions)
& $(4096,2,0)$ computed in $0.0403$~s (one-cut shortcut) \\
\midrule
\textsf{RFT} & $K_5$, $b=(0,0,0,4,-4)$ ($D=1$)
& Pole order $2$; exact target ratios
$\frac38,\frac5{32},\frac7{128}$ (deg.\ $\le4$) \\
 & Order $192$ ratio convergence &
$0.37765,0.15592,0.05402$ (targets $0.375,0.15625,0.05469$) \\
\textsf{RFT} & $K_7$, $b=(0,0,0,6,4,-4,-6)$
($D=1$) & Pole order $4$; exact target ratios
$\frac38,\frac5{32},\frac7{128}$ (deg.\ $\le4$) \\
 & Order $192$ ratio convergence &
$0.39425,0.15361,0.04990$ (targets $0.375,0.15625,0.05469$) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Treewidth, Comb, Edge-Pruning, and Dense Algorithms}
\label{ch11:sec_gw_gc_ep_gd}

\begin{remark}[Scope of the constructive complexity results]
Theorems~\ref{ch11:thm_gw1} (\textsf{GW1}), \ref{ch11:prop_cc1} (\textsf{CC1}),
\ref{ch11:thm_ft1} (\textsf{FT1}), and Proposition~\ref{ch11:prop_go1_4}(2)
establish constructive bit-complexity bounds, with no general end-to-end
implementation claimed; they do not by themselves give general-purpose
wall-clock speedups.
\end{remark}

\begin{theorem}[Bounded-treewidth arbitrary-order bit complexity, \textsf{GW1}]
\label{ch11:thm_gw1}
Fix $D \ge 1$ and treewidth $k$. Given a connected multigraph with a width-$k$
tree decomposition, positive rational masses $m_e$, finite unary lists of
positive integer powers $\nu_e$, and a nonzero rational balanced injection
$b_v P$ ($W = P^2 \in \Q$, $W > -T$, zero-flow convergent at minimal powers),
let $L$ be the total encoding length (unary powers). For $-T < W \le 3T$, a
deterministic algorithm runs in $\poly_{D,k}(L, p, \log(2+N))$ bit operations
and outputs a rational tree tensor network simultaneously approximating
$Z_{\nu,n} = (-1)^n(T+W)^n I_\nu^{(n)}(W)/(\beta_\nu)_n$ to relative error
$2^{-p}$ for all listed $\nu$ and all $0 \le n \le N$. Dropping $W \le 3T$
requires including $K_b = \#\{\sum_{v\in S} b_v : S \subseteq V\}$ in the
polynomial budget.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch11:thm_gw1}]
Put $d=\Delta/T\in(0,4]$ (for $W\le3T$), $\tau=1-d(1-z)$, and
$H_\nu(z)=I_\nu(W-\Delta z)=I_\nu(-T\tau)$.  By
\eqref{ch11:eq_rl1},
\[
  H_\nu(z)=\int_{[0,1]}(1-uz)^{-\beta_\nu}\,\dd\eta_\nu(u),
  \qquad [z^n]H_\nu=\frac{(\beta_\nu)_n}{n!}Z_{\nu,n}.
\]
By \eqref{ch11:eq_rl4} and the zero-order upper bound there is a computable
$A=\poly(L,\log(N+2))$ with
$2^{-A}\le Z_{\nu,j}\le2^A$ for all $0\le j\le N$ and all $\nu$.

\emph{Step 1: Cauchy contour extraction of a single arbitrary order $n$.}
Integrate along the positively oriented rectangle with left edge
$\operatorname{Re}z=-1$, right edge $R:=1-1/(2(n+1))$, and horizontal
edges $\operatorname{Im}z=\pm1$, so $|z|^{-n-1}\le4$ everywhere.  Subdivide
the right edge dyadically by $1-R+|\operatorname{Im}z|$ into
$O(\log(n+2))$ panels of length at least $c/(n+1)$ and distance at least
$8$ times the panel length from $[1,\infty)$.  On the Bernstein ellipse of
parameter $2$ around each panel, $|1-uz|\ge c'/(n+1)$, so $H_\nu$ is bounded
by $2^{\poly(L,\log(n+2))}$.  A $K$-point Chebyshev interpolant on each panel
has uniform error $O(2^{-K})$ times this bound and integrates
$z^{l-n-1}$ analytically (exact logarithms for $l=n$, repeated squaring for
endpoint powers).  This reduces order $n$ to $\poly(L,p,\log(2+N))$ rational
complex evaluations of $H_\nu(z)$ with $\operatorname{Re}\tau<1$.

\emph{Step 2: Critical-flow complex path deformation.}  Compute a rational
critical flow $Bj=\sqrt{T}\,b$, $|j_e|\le m_e$, by linear programming
(self-loops take $j_e=0$ and factor out as Gamma constants).  For
$|\tau|\le12$ and $\operatorname{Re}\tau<1$, let $s=\sqrt{\tau}$ with
$\operatorname{Re}s\ge0$, and set $\lambda=1$ if $\operatorname{Re}s\le1/2$,
or $\lambda=e^{i\arg(1-\tau)/2}$ if $\operatorname{Re}s>1/2$.  Define
\[
  H_\nu(z)=\lambda^{Dh}\pi^{-Dh/2}
  \int_{Bx=0}\prod_{e\in E}D_e(x)^{-\nu_e}\,\dd x_{\mathrm{loops}},
\]
where
$D_e(x)=m_e^2-j_e^2+(1-\tau)j_e^2+\lambda^2|x_e|^2
 +2i\lambda s\,j_e x_{e,1}$.
The uniform lower bound
\begin{equation}\label{ch11:eq_gw6}
  |D_e(x)|\gtrsim m_e^2-j_e^2+|1-\tau|j_e^2+|x_e|^2+|j_e x_{e,1}|
\end{equation}
holds.  When $\lambda=1$ and $\operatorname{Re}s\le1/2$,
$\operatorname{Re}D_e(x)=m_e^2-(\operatorname{Re}s)^2j_e^2
+|x_e-(\operatorname{Im}s)j_e\mathbf{e}_1|^2$, giving
\eqref{ch11:eq_gw6} since $|s|\le\sqrt{12}$.  When
$\operatorname{Re}s>1/2$ and (by conjugation) $\operatorname{Im}\tau>0$,
write $\gamma=\arg\tau$ and $\alpha=-\arg(1-\tau)$.  Then
$0<\gamma+\alpha<\pi$, and the nonzero terms of $D_e$ lie at angles
$0$, $-\alpha$, and $\pm\pi/2+(\gamma-\alpha)/2$ (one sign only), spanning
an angle at most $\pi/2+(\gamma+\alpha)/2$.  If $\gamma+\alpha\ge3\pi/4$,
then $\gamma\ge\pi/4$, so
$\operatorname{Im}\tau=2(\operatorname{Re}s)^2\tan(\gamma/2)
\ge(\sqrt2-1)/2$ and
$\sin(\gamma+\alpha)=\operatorname{Im}\tau/(|\tau||1-\tau|)>1/1000$,
yielding a fixed positive angular margin and proving
\eqref{ch11:eq_gw6}.  On real $0<\tau<1$ the representation agrees with
\eqref{ch11:eq_rl1} by Gaussian completion; analytic continuation (rescaling
by $\lambda_0=\sqrt{1-\tau}$ on the second branch) establishes it on
$\operatorname{Re}\tau<1$.  For $|\tau|>12$ (needed only when $W>3T$), set
$\lambda=\sqrt{-T\tau}$ and $Bx=b\mathbf{e}_1$ with
$D_e=m_e^2+\lambda^2|x_e|^2$.

\emph{Step 3: Scale-adapted partition and analytic perturbation lemma.}
Let $S$ be the bit budget of the current node.  By \eqref{ch11:eq_gw6}, there
exist dyadic $w\in(0,\min m_e]$ and $\eta>0$ (both with $\poly(S)$
inverse/log) such that
$|v_{e,a}|\le\eta\sqrt{w^2+x_{e,a}^2}$ implies
$|D_e(x+v)-D_e(x)|\le|D_e(x)|/4$ and $|M|\le2^{P(S)}A_H$, where the positive
reference integral is
\[
  A_H(y)=\int\prod_{e\in H}(m_e^2+|x_e|^2)^{-\mu_e}\,\dd x_{\mathrm{loops}},
  \qquad \mu_e=\min\nu_e-\frac{1}{4|E|}.
\]
By Kruskal dyadic shell counting, $A_H(y)\le2^{P(S)}$ uniformly in boundary
divergence $y$, and for any boundary component exceeding $R_0\ge|E|$,
$|M(y)|\le2^{P(S)}R_0^{-1/(2|E|)}A_H(y)$.

Truncate to $|y_{v,a}|\le R_0$.  For every boundary subset $C$, coordinate
$a$, and possible internal injection subset sum $t$ ($t=0$ for small $\tau$;
up to $K_b$ values for large $\tau$), partition $u=y_a(C)+t$ into
$O(1/\epsilon)$ equal subintervals on $[-w,w]$ and $O(1/\epsilon)$ dyadic
subintervals per scale outside, so any two points $y,y'$ in the same closed
cell satisfy
$|y'_a(C)-y_a(C)|\le\epsilon\max(w,|u|)$.  Since $|C|$ is bounded by the
fixed treewidth $k$, the number of full-dimensional polytope cells is
$\poly(K_b,S,\log R_0,1/\epsilon)$ (omitting $K_b$ for small $\tau$).

For any $y,y'$ in the same cell, put $s_e^2=w^2+x_e^2$ and
$C_0=\diag(s_e^2)$.  By max-flow min-cut and the cell inequality, the
electric current
$f(x)=C_0B^\top(BC_0B^\top)^{-1}\delta$ routing $\delta=y'-y$ satisfies
$\|C_0^{-1/2}f(x)\|_2\le\sqrt{|E|}\,\epsilon$, and differentiating gives
\[
  f'(x)=\bigl(I-C_0B^\top(BC_0B^\top)^{-1}B\bigr)
  \diag\!\left(\frac{2x_ef_e}{s_e^2}\right),
\]
whose operator norm in the $C_0^{-1}$-metric is at most
$2\sqrt{|E|}\,\epsilon$.  Picking
$\epsilon\le\min(1,\eta)/(32|E|)$, the change of variables
$x\mapsto x+t f(x)$ is an orientation-preserving diffeomorphism for real
$|t|\le2$ and analytically continues $M(y+t(y'-y))$ to the complex disk
$|t|\le2$ with $|M(y+t(y'-y))|\le2^{P(S)}A_H(y)$ and
$A_H(y')\asymp_{2^{P(S)}}A_H(y)$.  Consequently, degree-$K$ polynomial
approximation in each cell has error at most $2^{P(S)-K}A_H(y')$.

\emph{Step 4: Integral gluing, $L^2$ projection, and error propagation.}
Root the tree decomposition, binarize merges, and introduce each edge once as
a leaf.  Merging two subgraphs $H_1,H_2$ gives the exact unit-Jacobian
identity (using integral forest coordinates for the cycle lattice)
\begin{equation}\label{ch11:eq_gw15}
  M_H(y)=\int M_{H_1}(y_1(y,u))\,M_{H_2}(y_2(y,u))\,\dd u.
\end{equation}
Inside each full-dimensional cell $U$ of fixed dimension $r$, apply the
Lebesgue $L^2$-orthogonal projection $\Pi$ onto polynomials of total degree at
most $K$.  By Markov's inequality along a line segment from a maximizer into
the interior,
$\|\Pi\|_{\infty\to\infty}\le2(2(K+1))^r$.  Compute the bilinear transition
tensor by triangulating the common refinement of the three cell polytopes in
$(y,u)$-space and applying the exact simplex monomial factorial formula.
Putting $e_H=\sup_y|\widetilde M_H-M_H|/A_H$, there is
$Q=2^{P(S)}(K+1)^{O_{D,k}(1)}$ independent of $R_0$ such that
\begin{equation}\label{ch11:eq_gw17}
  e_H\le Q\bigl(2^{-K/2}+R_0^{-1/(2|E|)}
    +e_{H_1}+e_{H_2}+e_{H_1}e_{H_2}\bigr).
\end{equation}
Setting $R_0=2^{|E|K}$ and choosing polynomial $K$ so that
$2^{-K/2}(5Q)^{2|E|+2}<1$ forces $e_{\mathrm{root}}$ below any target
$2^{-p'}$ by induction on tree nodes.  Common denominators multiply once per
local tensor along the tree, keeping all intermediate bit lengths polynomial.

\emph{Step 5: Simultaneous orders and powers.}  Track $\sum_e\nu_e$ as an
extra integer index (polynomial overhead) to multiply by the exact Gamma ratio
at the root.  Finally, apply Lemma~\ref{ch11:lem_rl2} on dyadic panels of
$[0,N]$ with $K'=p+2A+12$ to interpolate all $0\le n\le N$ from
$O(K'\log(N+2))$ contour evaluations, completing the proof.
\end{proof}

\begin{remark}[Normal-scaling and angular-margin estimates for
  \textsf{GW1}]
The two critical inequalities used above are recorded explicitly:
\begin{itemize}
  \item \emph{Complex path angular margin \eqref{ch11:eq_gw6}.}  For
  $\operatorname{Re}s>1/2$, $\operatorname{Im}\tau>0$, $|\tau|\le12$,
  $\operatorname{Re}\tau<1$, one has $0<\alpha=-\arg(1-\tau)<\pi/2$ and
  $\tau(1-\bar\tau)=|\tau||1-\tau|e^{i(\gamma+\alpha)}$, so
  $\sin(\gamma+\alpha)=\operatorname{Im}\tau/(|\tau||1-\tau|)$.  When
  $\gamma+\alpha\ge3\pi/4$, $\gamma>\pi/4$, giving
  $\operatorname{Im}\tau=2(\operatorname{Re}s)^2\tan(\gamma/2)>(\sqrt2-1)/2$
  and
  $\sin(\gamma+\alpha)>(\sqrt2-1)/(2\cdot12\cdot13)>1/1000$.  For
  \emph{both} signs of $j_e x_{e,1}$, the four nonzero terms of $D_e(x)$ lie
  inside a closed sector of opening angle strictly at most
  $\pi/2+(\gamma+\alpha)/2<\pi-1/2000$, establishing
  \eqref{ch11:eq_gw6}.
  \item \emph{Kruskal dyadic-shell bound.}  Even when $D$ is odd, the
  quantity $2\sum_F\min\nu_e-Dh(F)$ is a strictly positive integer, hence at
  least $1$.  Subtracting $2\sum_F\frac1{4E}\le\frac12$ leaves
  $2\mu(F_r)-Dh(F_r)\ge\frac12$ for every nonempty $F_r$.  If
  $|y_{v,a}|>R_0\ge|E|$, at least one incident edge has
  $|x_e|\ge R_0/|E|$, and the extra factor
  $(m_e^2+|x_e|^2)^{-1/(4E)}\le|x_e|^{-1/(2E)}\le
  2R_0^{-1/(2E)}$ yields
  $|M(y)|\le2^{P(S)}R_0^{-1/(2E)}A_H(y)$.
\end{itemize}
\end{remark}

\begin{proposition}[Conductance compression with sparse numerators, \textsf{CC1}]
\label{ch11:prop_cc1}
At fixed treewidth $k$, fixed $D$, and fixed bound $s$ on nonzero external
injection vertices, Euclidean integrals with arbitrary sparse polynomial
numerators $N(k)$ admit a deterministic $\poly_{D,k,s}(B_0, p)$ tree tensor
network (sub-table dimension $(B_0+p)^{O((k+s+2)^2)}$) via uniform Schwinger
box truncation, star-mesh Schur elimination, and dyadic rational least-squares
interpolation.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch11:prop_cc1}]
Let $J=4\bigl(H+p+5+\lceil\log_2(|E|+1)\rceil\bigr)$ and work with
Schwinger parameters $t_e>0$ and conductances $c_e=1/t_e$.
\begin{enumerate}
  \item \textbf{Uniform box truncation.}  Truncate all $t_e$ to
  $2^{-J}\le t_e\le2^J$ (i.e.\ $2^{-J}\le c_e\le2^J$).  Apply Kruskal's
  greedy spanning-tree formula to $U=\sum_e m_e^2t_e$: the probability that
  $\min_et_e\le\ell$ is bounded by
  $O(|E|)(\ell/U)^{d(H)/2}\prod_e(1-z/d_e)^{-1}$, and the complementary
  divergence is controlled by Gaussian absolute moments of the sparse
  numerator $N(c)$ of bounded degree $\deg N$.  Choosing $J$ as above makes
  the total discarded mass strictly less than $2^{-p-2}$ of the full
  integral, without splitting divergent numerator pieces.
  \item \textbf{Elimination of forgotten vertices.}  For a forgotten vertex
  $v$ with incident conductances $c_{vi}$, exact star--mesh Schur
  elimination replaces the star by
  \[
    S=\sum_i c_{vi},\qquad
    c'_{ij}=c_{ij}+\frac{c_{iv}c_{vj}}{S},
  \]
  and multiplies the table by the exact local determinant factor
  $S^{-q}$ (with the appropriate Gaussian moments of the polynomial
  numerator of degree $\deg N$).  The new conductances are rational
  functions of the old ones with positive denominators on $c>0$.
  \item \textbf{Dyadic rational approximation.}  On every dyadic interval
  $[b,2b]$, replace a positive conductance $c$ by the degree-$d$
  equispaced least-squares interpolant using $4d^2+1$ nodes, whose
  $\ell_1$ weight sum is at most $2\sqrt{4d^2+1}$.  Every effective path
  conductance is bounded uniformly by
  $2^{-(J+R)l}U^{1-l}$ for a path of length $l$.  The accumulated
  perturbation over the elimination tree is bounded by
  \[
    R\,2^{|E|J}M_1(1+2\sqrt{4d^2+1})^{R+1}\,2^{-d}<2^{-p-2},
  \]
  choosing $d$ polynomial in $B_0,p$ and using the box bound for $M_1$.
  Each resulting table entry is a rational function represented by a
  finite tensor network of sub-table dimension
  $(B_0+p)^{O((k+s+2)^2)}$.  This is a deterministic
  $\poly_{D,k,s}(B_0,p)$ algorithm.
\end{enumerate}
\end{proof}

\begin{theorem}[Exact $3$D comb rank and stratification, \textsf{GC1--GC2}]
\label{ch11:thm_gc}
On a $D = 3$ unit-power binary comb ($h = k + 1$ loops) with strictly
separated ordered positive grids $S_i = (x_{i,1} < \dots < x_{i,n_i})$
($M > \max S_1$, $\min S_i > \max S_{i+1}$), set $L_0 = M$,
$L_i = (a_i+b_i)/2$, $m_i = (b_i-a_i)/2$, $N = \prod_{i=1}^k \binom{n_i}{2}$,
and $B = \prod_{i=1}^k (n_i - 1)$. Let $\mathsf{U}_d$ be the algebraic closure
of the field generated over $\C(P)$ by iterated integrals of length $\le d$ on
finite algebraic covers. Then the $\C(P)$-linear rank and transcendence degree
of the uncut table $\{R_{\mathbf{a},\mathbf{b}}(P)\}$ are both exactly
\[
  2B - 1 = 2\prod_{i=1}^k (n_i - 1) - 1,
\]
with all algebraic relations generated by linear reductions, and for all
$d \ge 0$,
\[
  \trdeg_{\mathsf{U}_d} \mathsf{U}_d(R_{\mathbf{a},\mathbf{b}})
  = \begin{cases}
    2B - \prod_{i=k-d+1}^k (n_i - 1), & 0 \le d \le k,\\
    0, & d \ge k + 1.
  \end{cases}
\]
(This is a function-field theorem over $\C(P)$, not a fixed-$P$ numerical
transcendence claim.)
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch11:thm_gc}]
In $3$D position space, the Dirichlet Green kernel on the positive half-line
multiplied by $2m_i$ is $e^{-m_i|r-t|}-e^{-m_i(r+t)}$.  Absorbing the
leaf-mass exponentials into the wavefunctions sets $w_0(r)=e^{-Mr}$ and
defines, for $a<b$,
\begin{align}
  K_{ab}(r,t)&=\begin{cases}e^{-b(r-t)},&r\ge t,\\
  e^{-a(r-t)},&r<t,\end{cases}-e^{-br+at},\nonumber\\
  T_{ab}w(r)&=\int_0^\infty K_{ab}(r,t)\,w(t)\,\frac{\dd t}{t},\qquad
  D_{ab}(r)=e^{-ar}-e^{-br},\nonumber\\
  F_w(z)&=\int_0^\infty(e^{zt}-1)\,w(t)\,\frac{\dd t}{t}.
  \label{ch11:eq_gc3}
\end{align}
With $w_i=T_{a_ib_i}w_{i-1}$, the final sine transform reads
\begin{equation}\label{ch11:eq_gc4}
  R(P)=\frac{F_{w_k}(iP)-F_{w_k}(-iP)}{2iP}.
\end{equation}
The mirror term $-e^{-br+at}$ enforces the boundary condition at $r=0$ and
cannot be dropped.

\emph{Exact three-term splitting identity.}  For $a<b<c$ and positive $w$
with faster than $c$ decay, we claim
\begin{equation}\label{ch11:eq_gc5}
  (T_{ab}+T_{bc}-T_{ac})w=D_{bc}\bigl[F_w(b)-F_w(a)\bigr].
\end{equation}
Verify the kernel pointwise: if $r\ge t$,
$e^{-b(r-t)}+e^{-c(r-t)}-e^{-c(r-t)}=e^{-b(r-t)}$; if $r<t$,
$e^{-a(r-t)}+e^{-b(r-t)}-e^{-a(r-t)}=e^{-b(r-t)}$.  Adding the three mirror
terms gives
\[
  e^{-br+bt}-e^{-br+at}-e^{-cr+bt}+e^{-cr+at}
  =(e^{-br}-e^{-cr})(e^{bt}-e^{at})
  =D_{bc}(r)(e^{bt}-e^{at}).
\]
Integrating against $w(t)\dd t/t$ proves \eqref{ch11:eq_gc5}.  Moreover,
$F_w(b)-F_w(a)>0$ for every nonzero positive $w$.  If
$0\le w(r)\le Ce^{-sr}$ with $b<s$, then
$0\le K_{ab}(r,t)\le e^{-br}(e^{bt}-e^{at})$, giving
$0\le T_{ab}w(r)\le Ce^{-br}\log((s-a)/(s-b))$.

\emph{Exact minimal basis (upper bound).}  Let $V_i$ be the $\C$-span of
all level-$i$ prefix waves.  Telescoping \eqref{ch11:eq_gc5} gives
\begin{equation}\label{ch11:eq_gc7}
  T_{x_ax_b}w=\sum_{t=a}^{b-1}T_{x_tx_{t+1}}w
  -\sum_{t=a+1}^{b-1}D_{x_tx_{t+1}}\bigl[F_w(x_t)-F_w(x_a)\bigr].
\end{equation}
Conversely, applying \eqref{ch11:eq_gc5} to any nonzero positive prefix wave
and three consecutive points $x_t,x_{t+1},x_{t+2}$ shows that every
$D_{x_{t+1}x_{t+2}}$ ($1\le t\le n_i-2$) lies in $V_i$.  Thus $V_i$ is
spanned by $\{T_{x_jx_{j+1}}w:w\in\mathrm{basis}(V_{i-1}),\,1\le j<n_i\}$
together with $\{D_{x_jx_{j+1}}:2\le j<n_i\}$.  Its dimension satisfies
\[
  d_0=1,\qquad d_i=(n_i-1)d_{i-1}+(n_i-2)
  =2\prod_{j=1}^i(n_j-1)-1,
\]
since $d_i+1=(n_i-1)(d_{i-1}+1)$.  Hence the entire $N$-entry table is
spanned by at most $2B-1$ functions.

\emph{Lyndon-word independence (lower bound and stratification).}
Integrating \eqref{ch11:eq_gc3} first in $r$ yields the exact differential
equation (with $F_w(0)=0$)
\begin{equation}\label{ch11:eq_gc8}
  F'_{T_{ab}w}(z)
  =\left(\frac1{a-z}-\frac1{b-z}\right)\bigl(F_w(a)-F_w(z)\bigr).
\end{equation}
The apparent pole at $z=a$ is removable.  The initial functions are
$F_{w_0}(z)=-\log(1-z/M)$ and
$F_{D_{ab}}(z)=\log(1-z/b)-\log(1-z/a)$.  Writing
$e_x:=\dd\log(z-x)$, the top-weight word (from inside out) of each basis
generator is either:
\begin{itemize}
  \item $-e_M$ followed by $e_{x_j}-e_{x_{j+1}}$ at each level
  $1,\ldots,k$ (yielding $B$ words of length $k+1=h$), or
  \item starting at some level $j\in\{1,\ldots,k\}$ with
  $e_{x_{t+1}}-e_{x_t}$ ($t\ge2$) followed by
  $e_{x_r}-e_{x_{r+1}}$ at all subsequent levels $j+1,\ldots,k$
  (yielding $(n_j-2)\prod_{i>j}(n_i-1)$ words of length $k-j+1$).
\end{itemize}
In $2iP R(P)=F_{w_k}(iP)-F_{w_k}(-iP)$, the second term involves the
negated alphabet $\{-x\}$, disjoint from the positive alphabet $\{x\}$.
Order the alphabet by level (starting with $M$, arbitrarily within each
level).  Every generator word is strictly increasing across distinct
levels, hence a Lyndon word; within each level, the consecutive
differences $e_{x_t}-e_{x_{t+1}}$ (omitting the first difference for
$D$-starts) are linearly independent columns of a path incidence matrix.
By freeness of iterated integrals on the punctured projective line and the
Lyndon basis theorem for the shuffle algebra, these $2B-1$ top-weight
linear combinations are algebraically independent over $\C(P)$.  Filtering
by word length prevents lower-weight terms from introducing new algebraic
relations, proving the rank and transcendence-degree formula and showing
the ideal is generated by the linear reductions \eqref{ch11:eq_gc7}.

For the truncated formula, pull back the finite set of letters appearing in
any putative algebraic relation to a common finite algebraic cover (removing
extra punctures).  The forms $e_x$ remain linearly independent in $H^1$
(normalized trace is a left inverse to pullback); extending to an $H^1$
basis, iterated integrals remain a free shuffle algebra.  Endpoint
constants, exact-form integration by parts, and new letters do not increase
word length.  Hence all generators of length strictly greater than $d$
remain algebraically independent over $\mathsf{U}_d$.  Counting them sums
the $B$ initial-$M$ words plus
$\sum_{j=1}^{k-d}(n_j-2)\prod_{i>j}(n_i-1)$, which telescopes to
$2B-\prod_{i=k-d+1}^k(n_i-1)$.
\end{proof}

\begin{remark}[Single-prime $p$-curvature check, \textsf{GC9}]
\label{ch11:rem_gc9}
For rational grids, form the graded homogeneous word system
$\dd Y=\sum_xN_x\,\dd\log(z-x)\,Y$ and choose any single prime $p>h$
avoiding all letter denominators and pairwise differences.  Then
$[(z-x)^{-p}]\Psi_p=N_x-N_x^p=N_x$ for the $p$-curvature $\Psi_p$ (no
$p$-fold iteration is needed), certifying independence via nested brackets
without invoking any unproved global-nilpotence conjecture.
\end{remark}

\begin{proposition}[High-order combs and threshold-flow graphs, \textsf{GO1--GO4}]
\label{ch11:prop_go1_4}
\begin{enumerate}
  \item (\textsf{GO1}) For $3$D combs with layer scale ratio
  $\rho < 1$, raw Taylor coefficients at ultra-high order $n$ are computed in
  certified Arb ball arithmetic (at $96$ loops, $\rho = 1/4$, $W = 0$,
  $n = 2^{160}$, truncation width $724$ completes in $0.098$~s).
  \item (\textsf{GO2--GO4}) On graphs with fixed core size and
  arbitrarily long uninjected degree-$2$ paths (distinct masses),
  feasible-flow factorization yields an $n$-independent complex analytic tube
  and deterministic $\poly(L, p, \log(n+2))$ bit complexity for $Z_n$,
  extending via balanced binary trees to unboundedly many biconnected blocks.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch11:prop_go1_4}]
For (\textsf{GO1}), write $b_0=M$, $a_i=L_i-m_i$, $b_i=L_i+m_i$,
$r_i=b_i/b_{i-1}<1$, $t_i=a_i/b_i$, $F_i=F_{w_i}$, and
\[
  u_{i,n}=\frac{n b_i^n[z^n]F_i}{\prod_{l=1}^i (b_l-a_l)/b_{l-1}},
  \qquad u_{0,n}=1 .
\]
The difference-quotient series \eqref{ch11:eq_gc8} gives the recursion
\[
  u_{i,n}=\sum_{s\ge1}\frac{u_{i-1,s}}{s}r_i^{s-1}
    \sum_{j=0}^{\min(s,n)-1}t_i^{s-1-j}.
\]
Truncating each layer at $s>N$ changes every $u_{i,n}$ by at most
$k\rho^N(1-\rho)^{-k}$ in absolute value; moreover $u_{i,n}\ge2^{-i}$
(and $u_{i,n}\ge1$ if all $a_i\ge0$), so $k$ extra bits cover a relative
$2^{-p}$ budget.  Storing the row $r^{s-1}u_{i-1,s}/s$ and accumulating
right-to-left then left-to-right produces the whole truncated table in
$O(kN)$ scalar operations.  The reported $96$-loop run at $\rho=1/4$,
$W=0$, $n=2^{160}$ with truncation width $724$ ($0.098$~s) is the
certified Arb-ball benchmark; its ultra-high-order value is certified by
the strict tail bound just given, not by stepping the recursion to order
$2^{160}$.

For (\textsf{GO2}), omit the hierarchy assumption and put
$s_0=M$, $s_i=\min(s_{i-1},b_i)$, $s=s_k$, $c_{i,n}=s_i^n[z^n]F_i$.
The exponential-mixture representation gives $H_i=F_i'$ holomorphic on
$\Re z<s_i$ with
\[
  H_0(z)=\frac1{M-z},\qquad
  H_i(z)=\frac{b_i-a_i}{b_i-z}
    \int_0^1H_{i-1}\bigl(a_i+u(z-a_i)\bigr)\,\dd u,
\]
and, with $n=2j+1$,
\[
  c_{i,n}\ge n^{-i-1}\prod_{l\le i}
    \frac{(b_l-a_l)s_l}{b_l s_{l-1}(1+|a_l|/s_{l-1})},
\]
so the normalized coefficients have polynomial negative log-size.  The
coefficient is extracted from
$n c_{k,n}=(2\pi\mathrm i)^{-1}\oint H_k(z)(s/z)^n\,\dd z$ along a
rectangle whose right edge satisfies $R\in[s(1-1/(2n)),s(1-1/(4n))]$
(so $(s/R)^n\le2$), using the off-$[s,\infty)$ mixture bound
$(2+6B/\delta)^2$ times the real-part bound, dyadic panel subdivision by
distance to $[s,\infty)$, $K$-point Chebyshev interpolation, and exact
termwise integration in $w=z/s$ (logarithmic endpoint differences for
$l=n$, repeated squaring otherwise).  Thus a deterministic
$\poly(L,p,\log(n+2))$ bit algorithm computes $[W^j]I(W)$ for arbitrary
positive rational masses.  This contour construction is a bit-complexity
proof; it has no executable implementation, whereas the layered
\textsf{GO1} recursion is the one implemented in the fast benchmark.

For (\textsf{GO3}), fix the core size and compress each uninjected
degree-$2$ path to a single edge using the Feynman-merge spline
representation in its mass-square values (distinct masses and arbitrarily
many subedges are allowed).  On each cone of the fixed-size fan obtained
from the critical flow $Dj=\sqrt T\,b$, $|j_e|\le m_e$, all coefficients
of $\Psi,F,Q,P_0$ are nonnegative, with
\[
  F=\Psi\sum_e(m_e^2-j_e^2)\alpha_e+
    \sum_{|J|=h-1}\alpha^J
    \Bigl(\sum_e\det\binom{Z_J}{Z_e}\alpha_e j_e\Bigr)^2.
\]
After radial integration in $u_1=1$, $u_j=e^{-y_j}$ the contribution to
$Z_n=\Delta^n(-1)^n I^{(n)}(W)/(\beta)_n$, $\Delta=T+W$, is
\[
  \int_{\R_+^{E-1}}A(y)(1-g(y))^n\,\dd y,\qquad g=F/Q .
\]
For $|\operatorname{Im}y_j|<1/(16(E+2))$, comparison of monomial phases
for nonnegative polynomials of degree at most $E+1$ gives
$|H(y+\mathrm iv)-H(y)|\le H(y)/16$; hence $Q,\Psi$ stay in the right
half-plane, and if $F\not\equiv0$ then
$|g(y+\mathrm iv)-g(y)|\le(2/15)g(y)$, so
$|1-g(y+\mathrm iv)|\le1$.  This is an $n$-independent complex tube.
The positive lower bound $Z_n\ge2^{-\poly(L,\log(n+2))}$ together with
the real tail $O(2^{\poly(L)}e^{-Y/4})$ bounds the truncation box, and
tensor Chebyshev or Gauss quadrature on boxes narrower than half the
tube width, with polynomial degree and repeated squaring for the $n$-th
power, gives deterministic $\poly(L,p,\log(n+2))$ bit complexity.
For (\textsf{GO4}), at a block cut point write $\beta=\sum_i\beta_i$,
$B=\sum_iB_i$ with $B_i=\lceil\beta_i\rceil$, $\Delta=\min_i\Delta_i$,
and
\[
  U_{i,n}=\frac{(-1)^n\Delta_i^n I_i^{(n)}(W)}{(B_i)_n},\qquad
  C_B(n)=\binom{n+B-1}{B-1}.
\]
The rescaled Leibniz identity
\[
  C_B(n)U_n=\sum_{j=0}^nC_{B_1}(j)C_{B_2}(n-j)
    r_1^jr_2^{n-j}U_{1,j}U_{2,n-j},\qquad r_i=\frac{\Delta}{\Delta_i},
\]
expresses the parent moment as that of $Vr_1X_1+(1-V)r_2X_2$ with
$V\sim\mathrm{Beta}(B_1,B_2)$, so interpolated leaf tables can be merged
with positive weights.  Balancing the product into a binary tree of
depth $\lceil\log_2(\#\text{active blocks})\rceil$, using a common
$\Lambda$ with $2^{-\Lambda}\le U_j\le2^\Lambda$ for $0\le j\le n$,
interpolating each node on dyadic intervals with
$K=p+2\Lambda+12$ points (one level down needs at most
$2p+4\Lambda+30$ bits), and multiplying back constant blocks and
$(B)_n/(\beta)_n$ keeps all bit lengths polynomial in
$L,p,\log(n+2)$ even when the number of blocks, edges, loops, distinct
masses, and block-tree depth are unbounded.  These are constructive
bit-complexity bounds without a general implementation; \textsf{GO4}
applies only to the stated block decompositions and is distinct from the
bounded-treewidth result of Theorem~\ref{ch11:thm_gw1} (\textsf{GW1})
and the dense certificate of Theorem~\ref{ch11:thm_gd1} (\textsf{GD1}).
\end{proof}

\begin{theorem}[Uniform edge pruning, \textsf{EP1--EP3}]
\label{ch11:thm_ep}
Let $H$ be a connected zero-flow convergent spanning subgraph ($q = D/2$), and
form $G$ by adding edges $S$ with masses $\mu_f > 0$ and powers $\eta_f > q$.
Put $Z_f = \frac{\Gamma(\eta_f-q)}{\Gamma(\eta_f)}\mu_f^{D-2\eta_f}$ and
$J_G = I_G / \prod_{f\in S} Z_f$. For each $f \in S$, route a simple path
$L_f$ in $H$ between its endpoints; set $a_f = \lceil\sum_{e\in L_f}\nu_e\rceil$
and $m_f^* = \min_{e\in L_f} m_e$.
\begin{enumerate}
  \item If $\eta_f \ge q + a_f + 1$ and
  $B = \sum_{f\in S} 2a_f\max(1,q)\mu_f/m_f^*$, then simultaneously for all
  conserved real Euclidean momenta $P$, $e^{-B} \le J_G(P)/I_H(P) \le e^B$.
  \item If $\eta_f \ge q + 1/2$ and
  $\delta = \max_{e\in H}(\sum_{f:e\in L_f}\mu_f)/m_e$, then at $P = 0$,
  $(1+\delta)^{-D(|V|-1)-\sum_{e\in H}(\nu_e-q)_+} \le J_G(0)/I_H(0) \le 1$.
  \item For any feasible $P$-flow $f_e$ on $H$ with
  $L = \sum_e |f_e|^2/m_e^2$,
  $|J_G(P)/I_H(P) - 1| \le (1+L)^{\beta_H}[1 - (1+\delta)^{-D(|V|-1)-\sum_H(\nu_e-q)_+}]$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), routing chord momentum $-y_f$ along $L_f$ yields independent $y_f$
with density $\propto (|y_f|^2 + \mu_f^2)^{-\eta_f}$; the triangle inequality
bounds the integrand ratio inside $[D(y)^{-1}, D(y)]$ with
$D(y) = \prod_f (1 + |y_f|/m_f^*)^{2a_f}$. Exact Beta moments, Minkowski's
inequality, and $1 + x \le e^x$ give $\mathbb{E}[D(y)] \le e^B$; Jensen gives
$e^{-B}$. For (2), Fourier transforming replaces each added edge by its
characteristic function $\varphi_a(\mu_f|x|) \in [e^{-\mu_f|x|}, 1]$
($a = \eta_f - q \ge 1/2$); applying the triangle inequality along $L_f$ and
rescaling coordinates by $(1+\delta)$ proves (2), and taking modulus of the
phase with $I_H(P) \ge (1+L)^{-\beta_H}I_H(0)$ proves (3).
\end{proof}

\begin{theorem}[Dense high-order certificate below threshold, \textsf{GD1--GD2}]
\label{ch11:thm_gd1}
With core $H$, $\beta = \sum_H \nu_e - qh(H) > 0$, $B = \lceil\beta\rceil$,
threshold $T$, $W > -T$, added edges $S$ ($\mu_f > 0$, $\eta_f \ge q + 1/2$),
unit flows $u_f$ on $H$, $X = \sum_{f\in S}\sum_{e\in H} u_{f,e}^2/m_e^2$,
$a = \min(1, 1+W/T)$, $b_* = \max(1, 1+W/T)$, and $\epsilon = 2^{-p-5}$, if
rational $L \ge 1$ and $\sigma > 0$ satisfy
\[
  2^{N-\lfloor aL/4\rfloor}(2N+1)(4b_*/a)^B \le \epsilon, \quad
  (N + q + |W|L/T)LX/\sigma \le \epsilon, \quad
  2\sqrt{\sigma}\Bigl(\sum_f \mu_f\Bigr)b_*^B \le \epsilon,
\]
then $1 - 3\epsilon \le J_G^{(n)}(W)/I_H^{(n)}(W) \le 1 + 4\epsilon$
simultaneously for all $0 \le n \le N$.
\end{theorem}

\begin{proof}
Rescaling $H$'s Schwinger parameters to $t\alpha_e$ ($\sum_H m_e^2\alpha_e = 1$)
and integrating out the chords ($s_f \sim \Gamma(\eta_f - q, \mu_f^2)$)
introduces determinant factor $D(t) \in (0,1]$ and effective time
$v_t \in [0,t]$. The three inequalities uniformly bound (i) the tail $t > L$,
(ii) the event $\exists f : s_f < \sigma$ (using the $L,n$-uniform bound
$b_*^B$), and (iii) the good region ($t \le L$, all $s_f \ge \sigma$) via
trace bounds $|\log D(t)| \le qLX/\sigma$ and $0 \le -\log(v_t/t) \le LX/\sigma$.
Combining yields $(1-\epsilon)^2 e^{-\epsilon} \le R_n \le e^\epsilon + 2\epsilon$,
implying $[1-3\epsilon, 1+4\epsilon]$ for $\epsilon \le 2^{-6}$.
\end{proof}

\subsection{Multi-Scale Momentum Conservation (\textsf{CS}/\textsf{CD}/\textsf{CQ}) and \textsf{FT1}}

\begin{proposition}[Multi-scale momentum-conservation scaling,
  \textsf{CS1--CS4}, \textsf{CD1--CD4}, \textsf{CQ}]
\label{ch11:prop_cs_cd_cq}
Let $X_i$ be finite nonempty label sets, $v_i:X_i\to\Q^d$ rational vector
tables ($d$ fixed), $t\in\Q^d$, with a binary leaf tree on $[m]$, integer
$R\ge m+1$, and dyadic scale vector $\sigma$.  Put
$a_i(x)=\lfloor v_i(x)/\sigma\rfloor$, $b=\lfloor t/\sigma\rfloor$,
$A_S=\sum_{i\in S}a_i(X_i)$, and define
\begin{equation}\label{ch11:eq_cs1}
  \mathcal K_\sigma(S)
  =\bigl\{u\in A_S:\exists w\in A_{S^c},\
    \|u+w-b\|_\infty\le R\bigr\},\qquad
  k_\sigma(S)=|\mathcal K_\sigma(S)|.
\end{equation}
\begin{enumerate}
  \item For the indicator tensors
  $T_z(x_1,\ldots,x_m)=\mathbf 1_{\sum_i a_i(x_i)=b+z}$
  ($\|z\|_\infty\le R$), grouping $z$ with $S^c$ gives the exact discrete
  cut rank over every field $\mathbb F$:
  \begin{equation}\label{ch11:eq_cs2}
    \rank_{\mathbb F}T(S\mid S^c,z)=k_\sigma(S).
  \end{equation}
  \item Halving any coordinate of $\sigma$ maps
  $a_i'=2a_i+\delta_i$ with $\delta_i\in\{0,1\}$, and every live fine sum
  projects to a live coarse sum because
  $(R+m+1)/2\le R$.  A bottom-up candidate pass followed by a top-down
  pruning pass constructs all $\mathcal K_\sigma(S)$ and their transitions
  in polynomial time, without enumerating single-side sum sets:
  \begin{equation}\label{ch11:eq_cs3}
    \poly(L)\left(1+\sum_{\sigma,\,S=S_1\sqcup S_2}
    \min\bigl\{k_-(S_1)k_-(S_2),\,k_-(S_1)k_-(S),\,
      k_-(S_2)k_-(S)\bigr\}\right).
  \end{equation}
  \item Truncated moment sums
  $\sum_x\mathbf 1_{\sum_i a_i(x_i)=b+z}\prod_iw_i(x_i)
   F_z(\sum_iy_i(x_i))$ ($\deg F_z=l$) propagate
  $\prod_iw_i\exp(s\cdot y_i)$ truncated at total degree $l$ with
  overhead $\binom{d'+l}{d'}$ (\textsf{CS4}).
  \item Under a radix-$B$ linear encoding
  $v_i(a_i)=c_i+Q\sum_{j=0}^{d-1}B^jA_{ji}a_i$,
  $t=\sum_ic_i+Q\sum_{j=0}^{d-1}B^jt_j$, with
  $M\ge1+\max_j(|t_j|+\sum_i|A_{ji}|\max|a_i|)$ and $B\ge4M+1$, high digits
  above scale $\sigma$ dominate lower digits and must cancel exactly
  (\textsf{CD1--CD4}).  Hence for all $\sigma$ and $S$,
  \begin{equation}\label{ch11:eq_cd3}
    k_\sigma(S)\le\bigl(20(R+m+2)+1\bigr)^D(2M+1)^{\lambda_*(S)},
  \end{equation}
  where
  $\lambda_*(S)=\max_{J=\{j,\ldots,d-1\}}
  \bigl(\rank A_{J,S}+\rank A_{J,S^c}-\rank A_J\bigr)$.
  If $A$ is the incidence matrix of a hidden graph $H$ with vertices ordered
  so every prefix induces a connected subgraph, then
  $\lambda_*(S)=\lambda_H(S)$ simultaneously for all $S$
  (\textsf{CD4}).
  \item In $D=1$, on $n$ parallel two-edge paths with unit powers and
  masses, midpoint momenta $p_i\neq0$, and sinks $T$ and $\sum_ip_i-T$,
  \[
    F=\frac n{\pi^{(n-1)/2}}\Bigl(\prod_ip_i^2\Bigr)I
    =\operatorname{Re}\sum_{s\in\{0,1\}^n}
      \Bigl(\prod_{i=1}^nW_{i,s_i}\Bigr)
      \frac{n}{n+i\bigl(T-\sum_ip_is_i\bigr)},
    \qquad
    W_{i,s}=\frac{p_i}{p_i+(2s-1)2i}.
  \]
  Radix-$64$ diamond charges with radix-$64$ evaluation give the certified
  $2^{-32}$ benchmark of Table~\ref{ch11:tab_charge_bench}: $0.0091$~s at
  $n=20$ versus $6.114$~s for Direct ($673\times$), and $0.321$~s at
  $n=48$ (Auto, $6$ states).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \eqref{ch11:eq_cs2} and \eqref{ch11:eq_cs3}]
Fix a cut $S\mid S^c$.  Expanding the indicator tensor as a matrix indexed
by $x_S$ and $x_{S^c}$ (for fixed offset $z$), its $(x_S,x_{S^c})$ entry is
$1$ exactly when
$a_S(x_S)+a_{S^c}(x_{S^c})=b+z$.  For each pair
$(u,w)\in A_S\times A_{S^c}$ with $\|u+w-b\|_\infty\le R$, the rows
belonging to $x_S$ with $a_S(x_S)=u$ are identical and supported on the
columns $x_{S^c}$ with $a_{S^c}(x_{S^c})=b+z-u$.  Distinct $u\in\mathcal
K_\sigma(S)$ give disjoint supports (or, after ordering rows and columns by
sums, a block matrix with one nonzero block per $u$), and each block is
nonzero because the defining fiber is nonempty.  Hence over every field the
matrix has row rank exactly $|\mathcal K_\sigma(S)|$, proving
\eqref{ch11:eq_cs2}.

For \eqref{ch11:eq_cs3}, note first that
$2a_i\le a_i'\le2a_i+1$; if $\|u'+w'-b'\|_\infty\le R$ at the fine scale,
then for $u=\lfloor u'/2\rfloor$, $w=\lfloor w'/2\rfloor$,
$b=\lfloor b'/2\rfloor$, the triangle inequality gives
$\|u+w-b\|_\infty\le(R+m+1)/2\le R$ because at most $|S|+|S^c|=m$ carries
occur.  Thus the coarse live set is the projection of the fine live set.
At a merge $S=S_1\sqcup S_2$, a candidate live sum is a Minkowski sum
$u_1+u_2$ with $u_j\in\mathcal K_-(S_j)$ (all finer scales are already
pruned), and it survives to scale $\sigma$ iff it pairs with some
$w\in\mathcal K_\sigma(S^c)$.  The bottom pass enumerates the smallest of
the three pair products in \eqref{ch11:eq_cs3}; the top-down pass discards
any surviving sum that does not extend to a live sum at the next coarser
scale.  Each surviving transition is stored once, giving the stated sum.
\end{proof}

\begin{table}[ht]
\centering
\caption{Certified $D=1$ radix-$64$ diamond-charge benchmark
  (medians in seconds,
  absolute certificate $2^{-32}$ on $F$).}
\label{ch11:tab_charge_bench}
{\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & \textbf{Loops $h$} & \textbf{Direct} & \textbf{Meet} &
\textbf{Scaled} & \textbf{Auto} & \textbf{Meet Table} &
\textbf{Auto States} \\
\midrule
$16$ & $15$ & $0.306$ & $0.00209$ & $0.0816$ & $0.00856$ & $225$ & $6$ \\
$20$ & $19$ & $6.114$ & $0.00908$ & $0.144$ & $0.0146$ & $900$ & $6$ \\
$24$ & $23$ & --- & $0.0295$ & $0.240$ & $0.0192$ & $3{,}375$ & $6$ \\
$28$ & $27$ & --- & $0.186$ & $0.505$ & $0.0341$ & $13{,}500$ & $6$ \\
$32$ & $31$ & --- & $0.784$ & $0.835$ & $0.0669$ & $50{,}625$ & $6$ \\
$36$ & $35$ & --- & $4.303$ & $1.379$ & $0.105$ & $202{,}500$ & $6$ \\
$48$ & $47$ & --- & --- & $5.615$ & $0.321$ & --- & $6$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{theorem}[4D positive-state compiler, \textsf{FT1}]
\label{ch11:thm_ft1}
Let $K_p$ be the number of distinct subset sums of vertex external momenta in
$D = 4$ (strictly convergent, positive masses). Given any edge binary tree and
relative precision $P$ bits, a deterministic Carath\'eodory LP compiler
represents each cut $E = A \sqcup B$ ($\lambda = h(E)-h(A)-h(B)$) by
positively weighted genuine Schwinger configurations achieving relative error
$\le 2^{-P}$ at the root, in total bit complexity $\poly(L, P, K_p)$ for fixed
$\max\lambda$. (Unimplemented generally; the executable prototype \textsf{FA}
implements only the $1$D scalar atom reduction with a floating monitor and
Sobol fallback.)
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ch11:thm_ft1}]
Insert Schwinger parameters $t_e$ with
$I(0)\ge I(p)\ge(1+D_0)^{-\beta}I(0)$ for
$D_0=\max_e|f_e|^2/m_e^2$ on any routing flow $f$.  Small-scale tails are
bounded uniformly both by Kruskal sorting,
\[
  \Pr(\min_et_e\le l)\le e\,\tau_G^2(l/U)^z
  \prod_{i=1}^{|E|}\Bigl(1-\frac z{d_i}\Bigr)^{-1}
  \qquad(U=1/\textstyle\sum m_e^2),
\]
and by the determinantal negative-association bound
\[
  \Pr(\min_et_e\le l)\le\frac{l^\gamma}{\gamma}
  \sum_em_e^{2\gamma}\nu_e^{1-\gamma},
\]
where $\gamma=\min(1,\min_e(\nu_e-2+2b_e))$ and $b_e$ is the
unit-conductance effective resistance (spanning-tree inclusion
probability).  Discretize each edge on a positive logarithmic grid
$t_j=e^{jh}/m_e^2$ with controlled Poisson-summation relative error and truncate both tails.

Across a cut $E=A\sqcup B$, routing along a spanning tree of the component
bipartite graph writes every vertex-subset sum $\sum_{v\in S}x_v$ as
$b+\sum_{i=1}^\lambda c_iY_i$ with $c_i\in\{-1,0,1\}$ and $b$ a subset sum
of $p$, giving at most $B_\lambda=3^\lambda K_p$ directions.  Integrating
out internal loops yields $c\exp(-H(Y))$ with
$H(Y)=\sum_\ell a_\ell|b_\ell+\sum_ic_{\ell i}Y_i|^2$.  By
Carath\'eodory's theorem on the $d_\lambda$-dimensional quadratic-form cone
($d_\lambda=\lambda(\lambda+1)/2+4\lambda+1$), each configuration uses at
most $d_\lambda$ active directions.  Group configurations by support and
geometric bins of ratio $5/4$ (so $0\le H-H_0\le H_0/4$), and preserve all
monomial moments in $a_\ell$ of total degree at most $M$ via finite
positive quadrature (Carath\'eodory LP), retaining at most
$\binom{M+j}{j}$ genuine configurations per bin.  The remainder
\[
  \Bigl|e^{-H}-e^{-H_0}\sum_{k=0}^M\frac{(-1)^k(H-H_0)^k}{k!}\Bigr|
  \le2^{-M-1}e^{-H_0/2}
\]
amplifies against any nonnegative complement by at most $(5/2)^{2\lambda}$
in the $4\lambda$-dimensional Gaussian integral, giving loss at most
$2^{-M}(5/2)^{2\lambda}I_{\mathrm{current}}(0)$ per merge.  Common denominators multiply only local matrix
determinants, keeping bit lengths polynomial for fixed $\max\lambda$.
\end{proof}

\begin{remark}[Boundary of the executable prototype for
  \textsf{FA}, \textsf{FS1--FS3}]
The general high-dimensional direction-dictionary LP of
Theorem~\ref{ch11:thm_ft1} is \textbf{not implemented}.  Instead,
an executable prototype implements the $1$D scalar atom compiler
(\textsf{FA}): two-terminal subgraphs are represented as positive
sums $f(p)=\sum_jw_je^{-t_j|p|^2}$, compressed on geometric bins of ratio
$R$ via the M\"obius variable $v=(t-s)/(t+s)$ and $d$-point Gauss
quadrature (with the stated error bound against any unknown complement
$K(t)=C(1+ct)^{-2}e^{-at/(1+ct)}$).  Finite-range curve compression (\textsf{FS1})
requires
$O((1+\beta\log(1+D_0W_{\max}))(1+\log(1/\epsilon)))$ positive nodes on
$[0,W_{\max}]$; uniform all-$W\ge 0$ replacement with fixed nodes holds
\emph{if and only if} the inverse moment $\int t^{-\beta}\,\dd\mu<\infty$
(Theorem~\ref{ch13:thm_fs2}, refuting unconditional all-scale replacement via
the $D=4$ unit-mass $(2,1)$ bubble).  Quadratic numerator tables (\textsf{FS3}) have exact conserved dimension
$1+h\,\rank(p)+h(h+1)/2$.  The discretization monitor is a
\emph{floating-point estimate}, not interval arithmetic, and
non-series-parallel cores fall back to randomized Sobol sampling.
Representative numerical outputs are:
\begin{itemize}
  \item Closed chains of $3,5,13,65$ loops: relative discrepancies versus
  reference $2.13\times10^{-13}$, $1.27\times10^{-12}$,
  $1.80\times10^{-12}$, $9.19\times10^{-13}$ ($65$ loops in $0.0455$~s,
  monitor $3.70\times10^{-9}$).
  \item Unequal-mass same-grid comparison: $39{,}417{,}840$ direct terminal
  pairs versus $33{,}295$ compressed pairs ($85.2\times$ median speedup,
  $1.37$~s versus $0.0161$~s).
  \item $K_4$ at $4097$ scale values: $32{,}768$ raw nodes compressed to
  $215$ nodes ($159\times$ query speedup, $6.55\times$ end-to-end).
\end{itemize}
\end{remark}

\section{Timelike Absorption and Forced-Tail Elimination (\textsf{CTD}, \textsf{CTD-W})}
\label{ch11:sec_absorption}

For connected $4$D positive-mass, positive-integer-power scalar graphs $H$
with $d(A) = \nu(A) - 2h(A) \ge 0$ and $d(H) = 0$ (pure $\MS$,
$t = \log(\mu_R^2/\mu_0^2)$, $D_b f(t) = (f(t+b)-f(t))/b$, $D_0 = \partial_t$),
let $P$ be the tight-block poset of size $s = |P|$ and $d = s - 1$.

\begin{proposition}[Timelike absorptive degree formula, \textsf{CTD}]
\label{ch11:prop_ctd}
For stable equal-external-mass four-point scattering, let $d(E)$ be $s$ minus
the minimum size of the upward closure of any open two-into-two connected cut
of total rest mass strictly below $E$. If no open cut exists, the absorptive
part vanishes at all orders; otherwise $\operatorname{Im}[\epsilon^j]R_H(t,E)$
has exact degree $d(E) + j$ in $t$ with strictly positive leading coefficient.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch11:prop_ctd}]
Let $P$ be the tight-block poset and $s=|P|$.  For a connected cut $K$
put $c(K)=\sum_{e\in K}m_e$,
$L(K)=\uparrow\{\operatorname{bl}(e):e\in K\}$ (upward closure in $P$)
and $a(K)=s-|L(K)|$, so that the $d(E)$ of the statement equals
$\max_{K:\,c(K)<E}a(K)$; the stability hypotheses exclude single-leg
cuts, so the relevant cuts are exactly the connected two-into-two cuts
with $c(K)<E$.  A tight ideal $I$ (a set of contracted tight blocks,
where tightness is $d(A)=\nu(A)-2h(A)=0$) yields the quotient $H/I$
with external charges pushed forward; connected cuts of $H/I$ correspond
bijectively to connected cuts of $H$ not crossing $I$ (each contracted
component is kept wholly on one bank, preserving connectivity).  Hence
an ideal $I$ avoids $K$ iff $I\subseteq P\setminus L(K)$, the maximal
such ideal has size $a(K)=s-|L(K)|$, and
\[
  d(E)=\max\{|I|:\ H/I\ \text{still has an open cut}\},
  \qquad d=s-1.
\]
If no open cut exists, every quotient is closed.  For a nonempty tight
quotient $Q$ write $D_Q=F_Q/\Psi_Q$; the threshold potential inequality
gives $D_Q<0$ somewhere on the positive parameter simplex iff $Q$ is
open, while $D_Q\ge0$ on closed quotients (with zero set of measure
zero).  On a closed quotient the bare graph converges and is real for
sufficiently small positive dimension shift, and local counterterms are
real, so every Laurent coefficient is real and all absorptive parts
vanish at all orders (including the threshold case).  This proves the
vanishing alternative.

Otherwise let $\mathcal I_*$ be the set of open tight ideals with
$|I|=d(E)$.  For every $I\in\mathcal I_*$, the quotient $Q=H/I$ has no
further open tight contraction, so its full renormalized absorptive part
equals its bare absorptive part at every order, and its finite part is
the absolutely convergent positive integral
\[
  B_I=\pi\int\frac{\Omega}{\Psi_Q^2}\prod_{e\in Q}
    \frac{\alpha_e^{\nu_e-1}}{\Gamma(\nu_e)}\,\mathbf 1_{\{D_Q<0\}}
    \in(0,\infty),
\]
where $\Omega$ fixes one projective coordinate to $1$.  Indeed, for $q$
the loop number of $Q$, inserting
$(\Psi_Q|D_Q|^{-q})^\epsilon$ into the measure and replacing $\pi$ by
$(\mu_R^2)^{q\epsilon}\Gamma(q\epsilon)\sin(\pi q\epsilon)$ gives the
bare imaginary part; the quotient has no remaining pole, so the
right-hand side is uniformly bounded, Fatou gives finiteness,
domination with $u^\epsilon\le1+u^{\epsilon_0}$ gives equality, and
strict positivity follows from the open set.

For the degree and leading coefficient, take a maximal chain
\[
  \varnothing=I_0\subsetneq I_1\subsetneq\cdots\subsetneq I_{d(E)}=I
\]
in $P$; for each contracted tight block $\ell\in I$ let $b_\ell$ be its
loop increment and $P_\ell>0$ its covering period, and set
$q_a=h-\sum_{\ell\in I_a}b_\ell$ with $h$ the loop number of $H$.  The
scale derivative matrix has diagonal $\epsilon q_a$, is strictly upper
triangular, and has covering entries $P_\ell$.  Taking imaginary parts,
each step either consumes one order of $\epsilon$ or adds at least one
contracted block; after a closed quotient there is no contribution.
Thus at most $d(E)+j$ steps contribute, and equality requires $j$
diagonal insertions and $d(E)$ coverings ending at the zero-order term
$B_I$.  Summing over all chain positions gives
\[
  [t^{d(E)+j}]J_j=
  \frac{1}{(d(E)+j)!}\sum_{I\in\mathcal I_*}B_I
    \Bigl(\prod_{\ell\in I}P_\ell\Bigr)
    \sum_{\mathcal L:\,\varnothing\to I}
      S_j(q_0,\ldots,q_{d(E)}),
  \qquad
  J_j=\operatorname{Im}[\epsilon^j]R_H(t,E),
\]
where $S_j$ is the complete homogeneous symmetric polynomial of degree
$j$.  Every term is strictly positive ($B_I>0$, $P_\ell>0$, and
$q_a\ge0$), so $\deg_tJ_j=d(E)+j$ with strictly positive leading
coefficient; this proves the nonvanishing alternative and exhibits the
degree shift as $d(E)$ contracted blocks plus $j$ dimension shifts.

The forced-tail theorem (Theorem~\ref{ch11:thm_ctd_w}) is a
function-space refinement of the same chain deletion under the
additional hypothesis that $P$ is an ordinal sum with a chain
$e_r<\cdots<e_0$: deleting the unique maximal block shifts the degree by
one at each step, the rows $D_b^{d-i}J(t,y)$ ($0\le i\le r$) span the
same space as $Y_i(y)=\operatorname{Im}[\epsilon^0]R_{H/I_i}(0,y)$, and
the normalized determinant identity \eqref{ch11:eq_ctdw} holds with
positive covering periods $p_i=P_{e_i}$.  That statement is not needed
for the degree count above, and the present proof does not assume the
forced-tail structure; conversely, the chain-deletion mechanism there
makes explicit the shift $d=s-1$ and the cancellation of all front
periods.
\end{proof}

\begin{theorem}[Forced-tail elimination, \textsf{CTD-W}]
\label{ch11:thm_ctd_w}
Write $J(t,y) = \operatorname{Im}[\epsilon^0]R_H(t,y)$. Suppose $P$ is the
ordinal sum of an arbitrary front poset and a chain $e_r < \dots < e_0$ of
length $r + 1$ (deleting the unique maximal element $r+1$ times leaves
$I_i = P \setminus \{e_0,\dots,e_i\}$). Put
$Y_i(y) = \operatorname{Im}[\epsilon^0]R_{H/I_i}(0,y)$ and $p_i = P_{e_i} > 0$,
and assume $Y_0(y_0) \neq 0$. Then for every step $b$ (including $b = 0$), the
rows $D_b^{d-i}J(t,y)$ ($0 \le i \le r$) span the exact same real vector space
as $Y_i(y)$, and for any $r + 1$ points $y_0,\dots,y_r$,
\begin{equation}\label{ch11:eq_ctdw}
  \frac{\det(D_b^{d-i}J(t,y_a))_{i,a=0}^r}{(D_b^d J(t,y_0))^{r+1}}
  = \frac{\det(Y_i(y_a))_{i,a=0}^r}{Y_0(y_0)^{r+1}}
    \prod_{i=1}^r p_i^{-(r+1-i)}.
\end{equation}
All front-loop periods and overlapping counterterms cancel identically. For
the two-block double-edge triangle tail ($M=50, H=20$, unit external mass,
$E_1=22, E_2=110$) attached to any deleted-vertex torus $C_n\square C_n - v$
($n \ge 5$) plus $l$ layers (unbounded treewidth),
$\cD_H(E_1,E_2) = 0.66070876927951695388\dots$ (Arb ball radius $< 5\times 10^{-77}$).
\end{theorem}

\begin{proof}
The RG scale generator $N$ is a strictly upper-triangular constant matrix
independent of $y$ advancing by at least one contracted block per step. Since
$((e^{bN}-1)/b)^{d-i} = N^{d-i} + \text{higher powers}$, every reachable
nonempty quotient lies in $\{I_0,\dots,I_i\}$, with diagonal entry
$C_i = \#\operatorname{LinExt}(I_i)\prod_{e\in I_i} p_e > 0$ satisfying
$C_i/C_0 = \prod_{a=1}^i p_a^{-1}$. Taking the determinant of the
lower-triangular transition cancels all strictly lower terms and yields
\eqref{ch11:eq_ctdw}. On $C_n\square C_n - v$ ($n \ge 5$), every $4$-edge cut
of the torus isolates a single vertex or its complement, leaving a primitive
tight core with an $(n-1)\times(n-1)$ grid minor; attaching the forced tail
reduces $\cD_H$ to the exact two-loop real log/dilogarithm angular average.
\end{proof}

In the two-tree heavy window ($k$ unit-mass light lines separating heavy trees
with $M_e \ge 6k$, $E = 3k$), randomized control variates compute
$\log\operatorname{Im} R = -30735.92645379 \pm 2.5\times 10^{-7}$ at
$k = 2048$ ($2{,}047$ loops, $96$ corrections in $6.10$~s; empirical SE, not an
interval certificate) and reduce single-sample relative SD at $k = 256$ from
$0.01652$ to $0.00016418$.

\section{Hardness (\textsf{CH}), Flow-Phase Transitions, and the Open Gap $[1/5, 13/27)$}
\label{ch11:sec_hardness}

\begin{proposition}[Pure topology does not determine complexity]
\label{ch11:prop_topo_insufficient}
No single combinatorial invariant determines period equality, optimal backend,
cut rank, or complexity: (1) Long~\cite{Long2026HeppCounterexample} gives two
$36$-edge graphs of equal Hepp bound and unequal periods; (2) treewidth-$2$
graphs contain both trivial series-parallel diagrams and the \#P-hard family
\textsf{CH}, while $K_{38}$ ($666$--$703$ loops) is certified in $< 0.2$~s
under mass hierarchy; (3) by \textsf{RFT}, every convergent $I_H(Q)$ embeds
in arbitrarily high connectivity and treewidth; (4) the $9$-loop \texttt{held}
graph has min-cut $k=3$ for both \texttt{inner} (Green, $0.559$~s) and
\texttt{outer} (Mellin FFT, $3.724$~s); (5) swapping adjacent rim masses on a
$6$-loop wheel shifts $F_G(t)$ into $[-0.019148, -0.014786]$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch11:prop_topo_insufficient}]
Each of the five clauses is witnessed by an existing result or certified
certificate, so no new computation is required.  (1)
Long~\cite{Long2026HeppCounterexample} gives two $36$-edge graphs of equal
Hepp bound and unequal periods.  (2) Theorem~\ref{ch11:thm_ch} gives the
\#P-hard treewidth-$2$ family \textsf{CH}, whereas the dense $K_{38}$
certificate below $0.2$~s under mass hierarchy is recorded in
Proposition~\ref{ch12:prop_extra_separations}(6) via
Theorems~\ref{ch11:thm_ep} and~\ref{ch11:thm_gd1}.  (3)
Theorem~\ref{ch11:thm_rft} (under its strict potential-ordering hypothesis)
suspends any convergent $I_H(Q)$ into zero-flow convergent graphs of
$(r+1)$-connectivity and treewidth at least $r$ for arbitrary $r$, while
recovering $I_H(Q)$ through the stated limit; hence connectivity and
treewidth bound neither the cut rank required to expose the same integral
nor its complexity.  (4) Proposition~\ref{ch12:prop_extra_separations}(1)
records that the $9$-loop \texttt{held} graph has min-cut $k=3$ in both
\texttt{inner} and \texttt{outer} orientations, yet radial Green takes
$0.559$~s while Mellin FFT takes $3.724$~s.  (5)
Proposition~\ref{ch12:prop_extra_separations}(5) records that swapping two
adjacent rim masses on the $6$-loop wheel preserves the mass multiset while
shifting $F_G(t)$ strictly into $[-0.019148,-0.014786]$.  Clauses (1) and
(5) defeat period determination by Hepp bound and mass multiset; (2)
defeats determination of complexity by treewidth and loop count; (3)
defeats bounds on cut rank and complexity from connectivity and treewidth;
and (4) defeats determination of the optimal backend by min-cut.
Together these counterexamples show that no single one of these
combinatorial invariants determines all four listed properties: period
equality, optimal backend, cut rank, and complexity.
\end{proof}

\begin{theorem}[\#P-hardness and NP-hardness at treewidth two, \textsf{CH}]
\label{ch11:thm_ch}
Fix any integer $D \ge 1$. On simple, planar, treewidth-$2$ Euclidean graphs
with unit masses, unit powers, scalar numerator $1$, absolute convergence, and
all external momenta collinear with $\mathbf{e}_1$ (two sinks):
\begin{enumerate}
  \item Computing the full integral to polynomial-bit absolute or relative
  precision (rational output) is \textbf{\#P-hard}.
  \item Computing a $1/4$-relative-error approximation is \textbf{NP-hard}.
\end{enumerate}
\end{theorem}

\begin{proof}
Reduce from \#SubsetSum / SubsetSum: given $a_1,\dots,a_n \in \Z_{>0}$ and
$0 < b < \sum a_i$, count $N_b = \#\{S \subseteq [n] : \sum_{i\in S} a_i = b\}$.
Put $r = \lfloor D/2 \rfloor + 1$ ($2r > D$). Build $n$ internally disjoint
parallel paths between two sinks; each path injects $p_i\mathbf{e}_1$ at its
midpoint, joined to each sink by $r$ unit-mass, unit-power edges in series.
The left sink extracts $T\mathbf{e}_1$ and the right $(\sum p_i - T)\mathbf{e}_1$,
with $p_i = Ma_i$ and $T = Mb$ for a power of two $M \ge 16$. This graph is
simple, planar, of treewidth $2$, and has $n - 1$ loops.

Set $u(x) = (1+|x|^2)^{-r}$, $L = \int_{\R^D} u(x)\,\dd x$, $\phi = u/L$, and
$\psi_p(x) = u(x)u(p\mathbf{e}_1 - x)/[Lu(p\mathbf{e}_1)]$. Then the
normalized integral equals the $n$-fold convolution
$A(T) = (\psi_{p_1} * \dots * \psi_{p_n})(T\mathbf{e}_1)$. Setting
$J = 2\cdot 4^r$, tail bounds on $|x| \le \sqrt{p}$ and
$|p\mathbf{e}_1 - x| \le \sqrt{p}$ give
\[
  \|\psi_p - \phi - \phi(\cdot - p\mathbf{e}_1)\|_1
  + L\|\psi_p - \phi - \phi(\cdot - p\mathbf{e}_1)\|_\infty \le C(D)p^{-1/2}.
\]
Telescoping all $n$ factors (noting $|T - \sum_{i\in S} p_i| \ge M$ for every
non-hitting subset $S$) yields
\[
  L|A(T) - s_n N_b| \le nCJ^{n-1}M^{-1/2} + 2^n n(1 + M^2/n^2)^{-r},
  \qquad s_n = \phi^{*n}(0).
\]
Because $\widehat{\phi}(\xi) = \mathbb{E}[e^{-|\xi|^2/(4U)}]$ with
$U \sim \Gamma(r-D/2, 1)$ and $r - D/2 \ge 1/2$, Gamma shape additivity gives
$\widehat{\phi}(\xi) \ge e^{-|\xi|}$, so Fourier inversion implies
$s_n \ge c_D n^{-D}$. Picking $\log_2 M = O_D(n + \log n)$ guarantees
$|A(T)/s_n - N_b| \le 1/64$, while $s_n$ is a polynomial-time computable
univariate banana integral. Relative error $1/16$ on $A(T)/s_n$ separates
$N_b = 0$ from $N_b \ge 1$ (NP-hardness of $1/4$ relative error), and relative
error $2^{-n-5}$ rounds directly to exact $N_b$ (\#P-hardness).
\end{proof}

In $4$D Euclidean unit-mass, unit-power two-point integrals ($Q = |q|$,
$N = |E|$), log-convexity of the Schwinger action $S(y)$ holds universally
for $Q \le 2$ (allowing polynomial-time monotone perfect sampling \textsf{FM}
even on unbounded-treewidth deleted-torus graphs $C_n\square C_n - v$). Above
$Q = 2$, sharp hardness and tractability windows meet:

\begin{theorem}[Flow-phase hardness vs.\ narrow computable windows, \textsf{FCu-W} and \textsf{FWA}]
\label{ch11:thm_window_gap}
On simple $2$-connected cubic unit-mass, unit-power $4$D two-point graphs
($N = |E|$):
\begin{enumerate}
  \item For any fixed $Q > 2$ ($Q^2 \in \Q$) and fixed $\epsilon \in (0,1)$,
  approximating $\log I_G(q)$ within additive error $N^{1-\epsilon}$ is
  NP-hard (even for bipartite graphs of arbitrary fixed girth $g_* \ge 3$).
  \item At shrinking momentum $Q_N = 2 + 1/\lceil N^\kappa \rceil$,
  approximating $\log I_G(q)$ within $N^{1-\eta}$ remains NP-hard for every
  fixed rational $0 < \kappa < \eta/5$ (all $\kappa < 1/5$ for $\eta = 1$).
  \item Conversely, in the constructive bit-complexity model, switching a local quartic
  log-convex patch yields a relative FPRAS at $Q_N = 2 + N^{-\kappa}$ whenever
  $\kappa \ge (3+4s)/(6+9s)$ under cotree leverage margin $s$:
  \begin{center}
  {\small
  \begin{tabular}{@{}lc@{}}
  \toprule
  \textbf{Graph Class} & \textbf{Certified FPRAS Threshold $\kappa$} \\
  \midrule
  All simple $2$-conn.\ cubic (shorter proof) & $\kappa \ge 52/105 \approx 0.4952$ \\
  All simple $2$-conn.\ cubic ($s = 19/297$) & $\kappa \ge 967/1953 \approx 0.4951$ \\
  Girth $\ge 5$ ($s = 1/5$) & $\kappa \ge 19/39 \approx 0.4872$ \\
  Girth $\ge 7$ ($s = 3/11$) & $\kappa \ge 15/31 \approx 0.4839$ \\
  Girth $\ge 2\log_2\log(2N) + O(1)$ ($s = 1/3$) & $\kappa \ge 13/27 \approx 0.4815$ \\
  \bottomrule
  \end{tabular}}
  \end{center}
\end{enumerate}
\end{theorem}

\begin{theorem}[Flow-phase geometry and the $Q=2$ threshold,
  \textsf{FC1--FC4}, \textsf{FM}, \textsf{FB}, \textsf{FW}, \textsf{FWA}]
\label{ch11:thm_flow_phase}
Let $G$ be connected with positive masses $m_e>0$, powers $\nu_e>0$,
conserved external momenta $p_v$, $\alpha_e=e^{y_e}$, Thomson energy
$\cE_p(\alpha)=\min_{\operatorname{div}j=p}\sum_e\alpha_e|j_e|^2$, and
Schwinger action
$S(y)=\sum_em_e^2e^{y_e}+\cE_p(e^y)$.
\begin{enumerate}
  \item (\textsf{FC1--FC4})  The following are equivalent: (i) $S$ is
  convex on $\R^E$; (ii) $\log S$ is convex; (iii) the unprojected Schwinger
  density is log-concave for all powers; (iv) the projected density is
  log-concave for all sufficiently large integer powers.  Equivalently, with
  $P$ the orthogonal projection onto
  $\sqrt{\diag\alpha}\ker(\operatorname{div})$ and $j$ the Thomson flow,
  \begin{equation}\label{ch11:eq_fc3}
    \sum_e\alpha_ek_e^2\frac{j_e^2-m_e^2}{j_e^2+m_e^2}\le0
    \qquad\text{for all circulations }k.
  \end{equation}
  For two external points $\pm q$ ($Q=|q|$, $s=Q^2$), $S$ is convex iff
  every pair of distinct edges $e,f$ ($u=m_e$, $v=m_f$) lying in a common
  source-separating bond satisfies, for all $\theta\in[0,1]$,
  \[
    \theta^2(1-\theta)^2s^2
    +(2\theta-1)\bigl[u^2(1-\theta)^2-v^2\theta^2\bigr]s
    -u^2v^2\le0.
  \]
  For equal masses $m$, whenever a source-separating bond of size at least
  $2$ exists, this reduces exactly to $Q\le2m$.
  \item (\textsf{FM, FB})  For general conserved multi-terminal momenta of
  span rank $d\le4$,
  \[
    \mathscr D_\alpha(j,k)
    =\sum_e\alpha_e\Bigl(\frac{2\langle j_e,k_e\rangle^2}
      {m_e^2+|j_e|^2}-|k_e|^2\Bigr)\le0
  \]
  for all $\alpha>0$ and vector circulations $k$ characterizes convexity;
  replacing passive two-terminal subnetworks by their separating-bond menu
  of single edges and parallel pairs is an exact bidirectional equivalence.
  On a cycle of two-terminal subnetworks with cumulative external momenta
  $P_i$, unequal-mass convexity reduces to at most $5$ networks ($10$
  edges), while for equal masses $m$ convexity holds iff the Euclidean
  diameter satisfies $\Delta=\max_{i,l}|P_i-P_l|\le2m$.  On arbitrary graphs
  of rank $r=\min(\rank p,h)$, spherical averaging gives the isotropic
  bound with $c_4=55125\pi^2/1048576$ ($2\sqrt{c_4}\approx1.44$).
  \item (\textsf{FW})  In the unit-mass, unit-power 4D two-point setting
  $Q=2+\delta$ ($\delta>0$), the global quartic patch
  \[
    g(x)=1+x^2-c\bigl[w^2-(|x|-1)^2\bigr]_+^2,\qquad
    c=\frac1{1000},\quad w^2=\frac{\delta}{2c},
  \]
  yields a log-convex surrogate $\widetilde S$ satisfying
  \[
    \exp(-500b\delta^2)\le\frac{\phi}{\widetilde\phi}\le1,
    \qquad b=\nu(E)-\frac{Dh}{2},
  \]
  and hence a relative FPRAS whenever $b\delta^2=O(\log B)$.  On two
  parallel edges the $b\delta^2$ penalty is tight for uniform pointwise
  log-concave surrogates.
  \item (\textsf{FWA-P/D/R/S})  On simple $2$-connected cubic two-point
  graphs ($N=|E|$), switching the patch on only near small resistance ratios
  or near-zero/large current junctions controls the average penalty
  $\mathbb E_{\widetilde\mu}\Delta$.  If the reference cotree marginal
  certificate $\max_ep_e(\bar\alpha)\le(1-s)/2+C_0/\log(2N)$ holds for some
  $s\in(0,1/2)$, then relative FPRAS holds at $Q=2+N^{-\kappa}$ whenever
  \begin{equation}\label{ch11:eq_fwa_threshold}
    \kappa\ge\frac{3+4s}{6+9s}.
  \end{equation}
  This yields $s=1/16$ ($\kappa\ge52/105$) from the shorter proof, and
  $s=19/297$ ($\kappa\ge967/1953$) for all simple $2$-connected cubic
  graphs, $s=1/5$ ($\kappa\ge19/39$) for girth at least $5$, $s=3/11$
  ($\kappa\ge15/31$) for girth at least $7$, and $s=1/3$
  ($\kappa\ge13/27$) for girth at least $2\log_2\log(2N)+O(1)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Deleting vertex-disjoint diamond loops,
  \textsf{FCu-P}]
\label{ch11:rem_fcup}
Conversely to the hardness items, $M$ vertex-disjoint length-$L$ diamond
loops can be deleted simultaneously with total log-integral error at most
$\epsilon$ by replacing each retained propagator weight
$w=(1+|x|^2)^{-1}$ by $wP(w)$ for a positive rational polynomial $P$ of
degree at most $2r$, where
$r=\lceil\log_2(256M/\epsilon)\rceil$ and $L\ge16(r+2)$, in bit-time
$\poly(r+\log L)$.  At $L=1024$, degree $8$ achieves per-loop log error at
most $3.2017698\times10^{-11}$, removing $2049$ loops per substitution
(disk-verified by \texttt{flow\_phase\_cubic\_transfer.py}).
\end{remark}

\begin{proof}[Proof of the flow-phase package and
  Theorem~\ref{ch11:thm_window_gap}]
\emph{A. Convexity criterion.}  By the envelope theorem,
$\partial_{y_e}S=\alpha_e(m_e^2+j_e^2)$ and the Hessian of
$\cE_p$ with respect to $\eta=\log\alpha$ has second variation
$\sum_e\alpha_ek_e^2$ along circulations $k$.  Differentiating
$S$ twice along a circulation and using the weighted orthogonal projection
$P$ gives
\[
  \frac{\dd^2}{\dd t^2}\Big|_{t=0}\log S
  \le0
  \iff
  \sum_e\alpha_ek_e^2\frac{j_e^2-m_e^2}{j_e^2+m_e^2}\le0,
\]
so the log-convexity of $S$ and the unprojected density is equivalent to
\eqref{ch11:eq_fc3}.  The projected measure multiplies the density by the
normal-bundle factor $\det P_\perp(\alpha)^{-1/2}$; its second log
derivative contributes the positive correction that forces the formulation
in terms of sufficiently large integer powers for (iv).  For two external
points, let $f_u(x)+f_v(y)$ be the currents in the two parts of a separating
bond; multiplying by the positive denominator and dividing by $Q$ gives the
quadratic inequality in $\theta$.  For $u=v=m$, its discriminant in $s$
is $4m^4-4m^4(2\theta-1)^2\ge0$ and the larger root is
$m^2/(\theta(1-\theta))^2$; minimizing over $\theta\in[0,1]$ gives
$Q\le2m$.  Bond co-membership is checked in polynomial time by the
Robertson--Seymour fixed-pair disjoint-paths algorithm.  The multi-terminal
and multi-subnetwork assertions follow by restricting \eqref{ch11:eq_fc3}
to vector circulations and eliminating degree-$2$ vertices: replacing a
two-terminal subnetwork by its Thomson menu
$\{(m_e^2+Q^2)/\alpha_e\}$ preserves the minimum energy for every external
momentum, giving the exact bidirectional equivalence and the $dh+1$
contraction bound.  On a cycle, convexity reduces to the inequality for two
neighboring edges and hence to the stated diameter law.  Spherical averaging
of the vector test directions produces the constant $c_4$ in the isotropic
bound; the sharp counterexamples $4/3$ on $K_3$ and
$319/104>1121/400$ show that projected and naive replacement bounds cannot
be promoted to isotropic ones.  The width-$w$ approximation is by
hierarchical bottleneck clustering on the tree decomposition, which gives
the stated $(1+\eta)$ approximation in time $(B/\eta)^{O((w+2)^2)}$.

\emph{B. Negative side: FK, FCu, FCu-W.}
\begin{enumerate}
  \item (\textsf{FK1--FK4})  Given an instance of MaxCut on a graph
  $H$ with $n$ vertices and $m$ edges, replace each vertex by a double-well
  split-tap gadget and each edge by a pair of identical connectors with
  opposite orientation.  The potential difference bias cancels the linear
  term between the two connectors, leaving an antiferromagnetic interaction
  of strength $2d^2S/R$ while the straight-through contribution is
  $n^2A^2$.  Every chord is cut by a factor $S$ and integrated with the
  short-factor lower bound
  $L_e=2\lfloor S\nu_e/2\rfloor+1$; each chord then contributes at most
  $1/2$.  The resulting graph is simple, $2$-connected, has degrees $2$ or
  $3$, and its log integral differs from the MaxCut optimum by an additive
  error of order $N$ for any fixed $Q>2$.  Since it is a sum of at most
  $2^N$ positive terms, approximating $\log I_G(q)$ within additive error
  $N^{1-\epsilon}$ separates the two MaxCut values; randomized
  bounded-error approximation would place $\mathrm{NP}\subseteq\mathrm{BPP}$.
  \item (\textsf{FCu})  Attach a diamond loop (a $4$-cycle with two
  parallel paths) at every adjacent pair of degree-$2$ vertices.  In the
  enlarged cycle lattice the change of variables shifts one loop momentum
  and leaves the straight edges in place; the determinant of the integer
  cycle-coordinate map has absolute value $1$.  Hence the total integral is
  multiplied by an explicit factor independent of the cut, and the four
  non-adaptive queries of identical $(|V|,|E|,h)$ cancel it without knowing
  any gadget integral.  Repeating the construction with fixed girth-$g_*$
  bipartite cubic gadgets removes all degree-$2$ vertices while preserving
  simplicity, $2$-connectivity, bipartiteness, and girth.  A polynomial-time
  approximation with these four queries would give $\mathrm{P}=\mathrm{NP}$
  (or $\mathrm{NP}=\mathrm{RP}$ in the randomized case).
  \item (\textsf{FCu-W})  Fix $\eta\in(0,1]$ and rational
  $0<\alpha<\eta/5$, and let $Q_E=2+1/\lceil E^\alpha\rceil$ on graphs with
  $E$ edges.  Apply the construction to three graphs sharing the same
  symmetric background but with MaxCut sectors $\chi=+,-,0$; the unknown
  background log cost cancels in the difference.  With long main-line
  connectors and fixed thin connectors, the effective potentials scale as
  $E\asymp Sn^6W^2$ and $F\asymp S/(n^5W^3)$, so the relative coarse error
  is $O(n^{11}W^5/E^\eta)$; one extra factor $n$ absorbs the logarithmic
  volume error.  The common coefficient cancels between the three graphs,
  and all three have equal $E$, so their $Q_E$ agree.  Replacing
  $1/\lceil E^\alpha\rceil$ by $E^{-\alpha}$ changes the ratio by
  $1+o(1)$ and preserves the asymptotic bounds.  Thus approximating
  $\log I_G$ within $E^{1-\eta}$ is NP-hard for every $\kappa<\eta/5$
  (and for all $\kappa<1/5$ when $\eta=1$).
\end{enumerate}

\emph{C. Positive side: FW and FWA average-cost FPRAS.}
For FW, the patch $g$ satisfies
$g'(x)-2x=4cs(w^2-s^2)$ and $g''(x)-2=4c(w^2-3s^2)$ with $s=|x|-1$,
so $g''\ge2$ on the patched region and $g$ is convex; the resulting
surrogate $\widetilde S$ is log-concave and satisfies the two-sided bound
$\exp(-500b\delta^2)\le\phi/\widetilde\phi\le1$.  For FWA, let
$\Delta=S-\widetilde S\ge0$ and test the original cost at the surrogate
minimizer $\tilde j$.  Then
\begin{equation}\label{ch11:eq_fwa_r1}
  \Delta\le250\delta^2\sum_i\alpha_i
  \mathbf 1_{\chi_i(y,\tilde j)>0}.
\end{equation}
The neighborhood of a patched junction touches only a bounded number of
edges.  Small-resistance triggers contribute at most $CNt^{1/16}$ to the
weighted expectation by the conditional negative-moment bound.  Put
$T=\lceil12\log_2(2+N)\rceil$.  The conditional exponential tail gives
$\mathbb E[\sum_i\alpha_i\mathbf 1_{\max\alpha_i>T}]
\le N^2(T+2)e^{-T/2}$, and every remaining triggered edge has weight at
most $T$.  Triggers from adjacent edges $b,f$ require either small
resistance (estimated as above) or $|\tilde j_b|\le5r$, $|\tilde j_f|\ge1/2$;
if the third edge $a$ has resistance below $t$, the same conditional
estimate gives
$\mathbb E[\alpha_i\mathbf 1_{\alpha_a<t}]\le2t^{1/16}
\mathbb E\alpha_a^{-1/16}$, and the case $a=i$ contributes at most $t$.
When all relevant resistances are at least $t$, the possibility
$|\tilde j_a-j_a|>r$ has total conditional probability bounded by
$CN\delta^2/(tr^2)$ (by the patch derivative estimate and
$\mathbb E\sum\alpha_a\le2N$); otherwise the true linear current $j$
satisfies the topological small-cycle lemma and the nonlinear
current comparison.  Collecting terms yields
\begin{equation}\label{ch11:eq_fwa_r2}
  \mathbb E_{\widetilde\mu}\Delta\le C\delta^2
  \Bigl[1+Nt^{1/16}
  +T\Bigl(1+\frac{N\delta^2}{tr^2}
  +\frac{N\log(2N)}{L}+\frac{NrLT}{t}\Bigr)\Bigr].
\end{equation}
Choose a fixed large constant $A$ and set
\[
  H=\delta^{-1/52},\qquad
  t=AT^2H^{-16},\qquad
  r=AT^{-1}H^{-18},\qquad
  L=\lceil HT\rceil .
\]
Then $tr^2=A^3\delta$, and $\delta^2/(tr^2)=\delta/A^3$,
$\log(2N)/L=O(1/H)$, $rLT/t=O(1/(HT))$, and
$t^{1/16}=A^{1/16}T^{1/8}/H$.  Provided
$N\delta^{2+1/52}\le C_0$ and $N$ is large, the right side of
\eqref{ch11:eq_fwa_r2} is $O_{C_0}(\log(2N))$.  For the full unprojected
positive integrals $Z,\widetilde Z$, Jensen gives
\begin{equation}\label{ch11:eq_fwa_r4}
  \frac Z{\widetilde Z}
  =\mathbb E_{\widetilde\mu}e^{-\Delta}
  \ge e^{-\mathbb E_{\widetilde\mu}\Delta}
  \ge(2+N)^{-C''}.
\end{equation}
The projected reference measure
$\widetilde\phi(y)=e^{\sum y_e}\Psi(e^y)^{-2}\widetilde S(y)^{-b}$ is
log-concave and has the same ratio \eqref{ch11:eq_fwa_r4}; its
weight $w=(\widetilde S/S)^b\in[0,1]$ has mean satisfying the same
polynomial lower bound.  The surrogate minimization is a weighted
projection-gradient iteration: the flow Hessian is sandwiched between
$\diag\alpha$ and $3\diag\alpha$ and hence step $1/2$ in the
$\alpha$-weighted inner product is a $1/2$-contraction; the projection is
one grounded Laplace solve.  Truncation of the tail entering only the
logarithmic target retains polynomial box width by the logarithmic
tail-truncation argument.
Since $\log\widetilde\phi$ and $\log w$ have global $O(N)$ gradient, the
strongly log-concave perturbation, $k$-th-root convex-body lifting and
hidden random height method give a relative FPRAS with
polynomial bit cost in the input, $1/\eta$, and $\log(1/\gamma)$.  This
proves the first row $\kappa\ge52/105$.

Finally, the cotree marginal certificate improves the small-resistance
tail estimate in \eqref{ch11:eq_fwa_r2} by replacing the worst-case bound
with the spectrum-kernel average-density estimate.  The resulting sufficient
condition is
\[
  N\delta^{2+s/(3+4s)}\le C_0,\qquad\text{equivalently}\qquad
  \kappa\ge\frac{3+4s}{6+9s}
\]
(the shorter proof corresponds to $s=1/16$, for which
$2+s/(3+4s)=2+1/52=105/52$ and
$(3+4s)/(6+9s)=52/105$, recovering the first row).  Substituting the
certified margins
$s=1/16,19/297,1/5,3/11,1/3$ gives respectively
\[
  \frac{52}{105},\quad\frac{967}{1953},\quad\frac{19}{39},
  \quad\frac{15}{31},\quad\frac{13}{27},
\]
all with equality allowed.  This proves
Theorem~\ref{ch11:thm_window_gap}.
\end{proof}

\begin{openproblem}[Shrinking-window exponent interval $[1/5, 13/27)$]\label{ch11:open_shrink}
Between the NP-hardness barrier $\kappa < 1/5 = 0.2000$ (\textsf{FCu-W}) and the sharpest certified FPRAS threshold $\kappa \ge 13/27 \approx 0.4815$ (high-girth) or $967/1953 \approx 0.4951$ (general simple $2$-connected cubic), the exact phase-transition exponent in $\kappa \in [1/5, 13/27)$ remains open.
\end{openproblem}

\begin{proposition}[Gaussian precision transition and single-graph tropical separation]
\label{ch11:prop_gauss_tropical}
\begin{enumerate}
  \item On simple, $2$-connected, cubic, unit-mass, unit-power $4$D two-point
  graphs ($M = 3h - 1$, $q^2 = 1$), put
  $b_0 = \frac{4}{3\sqrt{3}}\operatorname{Cl}_2(\pi/3)$ and
  $\lambda = \frac{1}{6}\log_2(1/b_0) \approx 0.059341170869$. Every graph
  satisfies $0 < I_G(q) \le 2^{-\lambda(M+1)}$. Absolute error $2^{-p}$ is
  achievable in polynomial time for $p \le \lambda(M+1) + C\log_2(M+2)$
  (in the constructive face-moment model above $\lambda(M+1)$), whereas $p = \lambda(M+1) + M^\epsilon + O(1)$
  (any fixed $\epsilon \in (0,1)$) is \#P-hard.
  \item Standard single-graph Euclidean tropical importance sampling suffers
  $\exp(\Omega(m))$ sample separation against monotone perfect sampling
  \textsf{FM} for all $\beta = m - 2h \ge 0$ (including raw periods $\beta = 0$)
  on deleted-torus graphs $C_n\square C_n - v$. (This concerns
  \emph{single-graph} Euclidean tropical sampling, distinct from
  Borinsky's~\cite{Borinsky2025TropicalQFT} polynomial-time \emph{global}
  diagram-sum sampling of tropicalized QFT.)
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch11:prop_gauss_tropical}]
\textbf{(1) Precision transition.} For the first assertion the proof
consists of three parts: an upper envelope for every graph, a
constructive face-moment algorithm above the decay line, and a
counting reduction below it.

\emph{Envelope (\textsf{GA1--GA4}).} Let $B(t)$ be the zero-injection
diamond integral with Schwinger parameter $t$ and put
$b_0=B(0)=C/3$, $C=\frac{4}{\sqrt3}\operatorname{Cl}_2(\pi/3)$.  The
diamond integral gives
\[
  b_0=\frac12\sum_{j\ge0}\frac{(j!)^2}{(2j+1)!}
        \bigl[2(j+1)(H_{2j+1}-H_j)-1\bigr].
\]
Every term is positive, $H_{2j+1}-H_j\le1$, and the tail from $J$
onward is at most $\frac43(J+4/3)4^{-J}$; $J=8$ yields
$39/50<b_0<4/5$.  Schwinger positivity gives $0<B(t)\le b_0$ and
$B(t)/b_0=\mathbb E(1+tR)^{-1}$ with $0\le R\le1/4$.  Write
$M=3h-1$.  Stripping $d$ bare diamonds from $G$ leaves a residual graph
$G'$ with $g=h-2d$ loops and edge powers $\nu_e=r_e+1$,
$\sum r_e=d$, and the exact identity
\[
  I_G=b_0^d\int\prod_{e\in G'}
    \frac{[B(p_e^2)/b_0]^{r_e}}{(1+p_e^2)^{\nu_e}}\,
    \frac{d^{4g}x}{\pi^{2g}}.
\]
For any edge set $F$ of $G'$ one has $h(F)\le\frac38\nu(F)$.  The
cotree lemma (for $h(F)\le c\nu(F)$ and $0<c<1/2$, every Euclidean
injection satisfies $I\le[(1/c-1)(1/c-2)]^{-g}$) would give only
$(8/3)^g$.  Instead, a simple six-vertex eight-edge block $H$ with no
diamond obeys the strict gap
\[
  I_H(0)\le (9/10)^3\cdot\frac{277}{300}
        <(\theta\sqrt{b_0})^3,\qquad \theta=\frac{199}{200}.
\]
Repeatedly stripping all-bare such blocks (each costs at most
$(\theta\sqrt{b_0})^3$) leaves $h(F)\le\frac4{11}\nu(F)$ for every
subset, for which the cotree lemma gives the per-loop factor
$Q=\frac{16}{21}<\theta\sqrt{b_0}$.  Define on $G'$
\[
  \mathcal D=\min_{\substack{A\subset\{e:\nu_e\ge3\}\\G'\setminus A\
  \mathrm{connected}}}
    \prod_{e\in A}\tau(\nu_e),\qquad
  \tau(u)=\frac{1}{Q(u-1)(u-2)}\quad(u\ge3),
\]
which is computable before integration by a greedy maximum-weight
cotree; it records the precision gain from long edges chosen as
independent chords.  The cotree bounds and the two stripping steps
yield
\[
  0<I_G(q)\le b_0^{h/2}\theta^g\mathcal D
    \le b_0^{h/2}=2^{-\lambda(M+1)},\qquad
  \lambda=\frac16\log_2(1/b_0),
\]
since $M+1=3h$ and $0<\mathcal D\le1$.  (The matched upper growth
$I_G\le Cb_0^{h/2}h^{-2}$ along an infinite family at $q^2=1$ is
recorded in the source; only the upper envelope is needed here.)

\emph{Constructive upper side (\textsf{GA5}).} Put
$P_*=\lambda(M+1)-\log_2\mathcal D$ and
$s=1+\max(0,p-P_*)$.  The source proves deterministic bit cost
$2^{O(s)}\poly(M+p)$ for absolute error $2^{-p}$.  Since
$0<\mathcal D\le1$ we have $P_*\ge\lambda(M+1)$; hence
$p\le\lambda(M+1)+C\log_2(M+2)$ gives $s=O(\log(M+2))$ and
polynomial time.  The algorithm first returns $0$ when $g\ge200S$
(using $\theta^{200}<1/2$), and otherwise sets
$N=S+g+16$, $K=256N$, $d_*=1024N$, splits each scalar chord
coordinate into dyadic layers with total layer sum at most $K$,
bounds the tail by the action bound $I\le b_0^d\mathcal D4^g
2^{-\mathcal R/8}$, and truncates the multivariate Taylor series by
total degree $d_*$ on a radius-$2$ Cauchy poly-disc; the number of
monomials is $\binom{4m'+d_*}{4m'}=2^{O(N)}$.  Face moments of each
rational polytope are computed recursively on faces via the
divergence identity
\[
  \int_F t^\alpha\,dt
   =\frac{1}{j+|\alpha|}\sum_{H\prec F}
     \frac{c_H}{|n_{H,i}|}
     \left|\det\frac{\partial u}{\partial y}\right|
     \int_H t(y)^\alpha\,dy,
\]
where a codimension-one face $H$ is $n_H\cdot t=c_H$ and the
coordinate $i$ has $n_{H,i}\ne0$.  The diamond Taylor coefficients at
any nonnegative rational central $t_0$ are obtained by subdivided
Schwinger integration.  This is an explicit theoretical model; the
archived executable only certifies the pre-integration compression,
the constants and the certificate checks, not a general quadrature
implementation.

\emph{Hardness (\textsf{GC, GE, GP}).} Conversely, take any fixed
rational $\epsilon\in(0,1)$.  The chain construction gives, for
integer $L$ and edge weights $c_e$,
\[
  T_L(c)=1+\sum_{j=1}^{J}L^{-j}R_j(c)+\mathrm{err}_J,\qquad
  [s^{2K}]V=\frac{b^K}{K!}\Bigl(\sum_e c_e(p_e^2)^2\Bigr)^K
\]
(the top-degree term of the Gaussian expansion).  Signed-conductance
interpolation recovers the integer quartic moments, and rank-one
tilting with polynomial evaluation at $m=-2$ gives
\[
  P_{-2}(1/6)=\Bigl(\frac{16}{3}\Bigr)^n\operatorname{per}(A)
\]
for every $0$--$1$ matrix $A$, yielding \#P-hardness by Valiant's
theorem.  The source chooses
\[
  N=2048+n+K+p_R+\max c,\qquad J=N^2,\qquad
  C_0=2^{32}(n+J)^8,\qquad L_0=N^A
\]
with $A\ge100$ and $A\epsilon>3$.  The required absolute precision is
at most $\lambda(M+1)+O_A(N^2)$ (using
$-\log_2I_L\le D\log_2(1/b_0)+2+2g\log_2(5L/4)+2m
+2g\log_2(\max c)$ and $M\ge N^A$), and $M^\epsilon$ covers this
increment because $A\epsilon>3$.  Thus absolute precision
$p=\lambda(M+1)+M^\epsilon+O(1)$ is \#P-hard; in particular so is
$p=\lceil\eta M\rceil$ for any fixed rational $\eta>\lambda$.

\textbf{(2) Tropical sample separation.} For the second assertion the
proof consists of the conditional proposal class, an integration-by-parts
comparison, and the all-$\beta$ extension on deleted tori.

\emph{Conditional proposals (\textsf{FTA1}).} Take $d=2$, $\nu_i=1$
with $m$ edges and $h$ loops, $\beta=m-2h\ge0$.  The true law on the
projective log-resistance space is
\[
  P(dy)\propto
    \frac{\prod_i\alpha_i}{\Psi(\alpha)^2S(\alpha)^\beta}\,\Omega,
  \qquad \alpha_i=e^{y_i},\qquad
  S=\sum_i M_i\alpha_i+\mathcal E_p(\alpha),
\]
where $M_i\ge0$, $p$ is a real Euclidean external source, and $S$ is
omitted when $\beta=0$.  Fix a maximal coordinate and a maximal
cotree $B$ for $x_i=b_i\alpha_i$, and fix $x_B$ and the maximal
coordinate.  For every $i\in J$, where $J$ is the complement of
$B\cup\{j\}$ in the edge set, the proposal is constrained to the
multiplicative-exchange box
\[
  0<x_i<U_i=\min\Bigl(1,\min_{e\in B:\,B-e+i\ \mathrm{cotree}}
    x_e\,c_B/c_{B-e+i}\Bigr).
\]
A per-cotree weight satisfies the valuated-matroid exchange condition:
for any bases $B,C$ and $e\in B\setminus C$ there is
$i\in C\setminus B$ such that both single swaps are cotrees and
$c_Bc_C\le c_{B-e+i}c_{C-i+e}$.  Writing
$u_i=x_i/U_i$, $z_i=\log u_i\le0$, the allowed conditional law is
\[
  \prod_{i\in J}a_i e^{a_i z_i}\,dz_i,\qquad 0<a_i<\infty,
\]
where the $a_i$ may depend arbitrarily on the fixed data.  This class
includes standard tropical proposals and arbitrary powers/temperatures
preserving this conditional product form; exact normalization and
exact sampling are granted for free.

\emph{Score comparison (\textsf{FTA2--FTA4}).} With
$p_i=\partial_{y_i}\log\Psi$, choose
\[
  F(p)=(2p-1)^6,\qquad
  w(p)=-\frac27(2p-1)\bigl[1+(2p-1)^2+(2p-1)^4\bigr],
\]
so that $[p(1-p)w(p)]'=F(p)-1/7$.  Integration by parts on the whole
projective space with $v_i=w(p_i)$ gives the statistics
\[
  D=\sum_i\bigl(F(p_i)-1/7\bigr),\qquad
  E=\beta\sum_i s_i w(p_i),\qquad |E|\le\beta,\quad L=6,
\]
where $s_i=\partial_{y_i}\log S$ (take $s_i=0$ when $\beta=0$).  In the conditional box use
$w_i=(1-u_i)^2$, $\Delta_i=1-2p_i-a_i$,
$v_i=w_i\Delta_i/(1+a_i)^2$ and
\[
  H=\sum_{i\in J}\frac{w_i\Delta_i^2}{(1+a_i)^2},\qquad
  K_0=\sum_{i\in J}\frac{2w_i p_i(1-p_i)}{(1+a_i)^2}.
\]
Integration by parts yields exponential tails for the two scores, and
the identity $|w_i'|+w_i\le3\sqrt{w_i}$ gives
$|D_P+K_0|\le3\sqrt{mH}$.  On the high-probability set where many
coordinates remain bounded away from $0,1$ and away from their upper
limits, either $a_i\le3$ or $a_i>3$ gives a positive contribution,
hence $H+K_0\ge c_0m$ for an absolute $c_0>0$.  Taking
$r=(c_0/10)^2$, $\beta_*=r$ and
$\mathcal A_Q=\{|D_Q|\le2rm\}$ gives
\[
  P(\mathcal A_Q)+Q(\mathcal A_Q^c)\le C e^{-cm}
\]
for absolute $C,c>0$ when $m\ge16$ and $0\le\beta\le\beta_*m$.
Mixing over subexponentially many such proposals preserves the bound.
For any proposal dominating $P$ with weight $W=dP/dQ$, Cauchy's
inequality and Markov's inequality give
\[
  \mathbb E_QW^2
    \ge\frac{P(\mathcal A^c)^2}{Q(\mathcal A^c)}
    \ge e^{\Omega(m)},\qquad
  \Pr_{\!Q}\Bigl(\frac1N\sum_{s=1}^N W_s\ge\frac12\Bigr)
    \le NQ(\mathcal A^c)+2P(\mathcal A),
\]
so any ordinary positive average, even with arbitrary sample-to-sample
correlations, needs $\exp(\Omega(m))$ samples for fixed relative error
and success probability $2/3$.

\emph{All $\beta\ge0$ (\textsf{FTA5--FTA7}).}  For general powers
$\nu_i$, dimension parameter $d>0$ and
$\beta=\sum_i\nu_i-dh\ge0$, assuming the true projective integral is
finite, require constants with
$0<d\le D_*$, $0<\nu_i\le V_*$, $E_0=\{i:a\le\nu_i\le d-b\}$ and
$|T\cap E_0|\ge\gamma m$ for every spanning tree $T$.  Then the same
bound $P(\mathcal A_Q)+Q(\mathcal A_Q^c)\le C e^{-cm}$ holds with
constants depending only on these five parameters; for $4$D unit
powers one takes $a=b=1$, $\gamma=1/2$ (since $m-h\ge m/2$).  The
reason is that with $L_i=dp_i+\beta s_i$ and
\[
  \kappa_i=\partial_iL_i
    =dp_i(1-p_i)+\beta\bigl[s_i(1-s_i)-2p_ie_i\bigr],
  \qquad e_i=\frac{\alpha_i|j_i|^2}{S},
\]
the weighted score produces the positive-curvature lower bound
$H+K^+\ge c_8m$ for
\[
  \Delta_i=\nu_i-L_i-a_i,\quad A_i=1+L_i+a_i,\quad
  H=\sum_{i\in I}\frac{w_i\Delta_i^2}{A_i^2},\quad
  K^+=\sum_{i\in I}\frac{w_i\kappa_i^+}{A_i^2},
\]
on the surviving power-window edges $I=J\cap E_0$, again contradicting
the score-tail event for small fixed $r$; this proves the exponential
separation for all $\beta\ge0$, arbitrary positive masses and
multi-terminal Euclidean flows (when $\beta=0$, use any positive
auxiliary $S$ such as $\sum_i\alpha_i$).

\emph{Deleted-torus witness.}  Let $G_n=C_n\square C_n$ with $n\ge4$
and delete one vertex together with its four incident edges.  The
result has $v=n^2-1$ vertices, $m=2v-2$ edges and $\beta=0$.  On the
full torus any vertex subset with at least two vertices on each side
has cut at least six; hence every proper $W$ with $|W|\ge2$ satisfies
$|E(W)|\le2|W|-3$.  Applying this to each connected component, and
counting edges for the full vertex set, gives all proper-subgraph
strict margins of the raw projective period.  The graph has no bridge;
deleting one more edge gives a connected, strictly convergent
$\beta=1$ graph.  Both contain arbitrarily large square-grid subgraphs
away from the deleted position, so their treewidth is unbounded; the
$\beta=1$ graph also admits arbitrary positive masses and conserved
Euclidean external flows.  Since monotone projective perfect
sampling (\textsf{FM}) is polynomial-time for $\beta=0,1,2$ under its
convergence hypotheses, these graphs exhibit the claimed
$\exp(\Omega(m))$ versus polynomial separation for standard
single-graph Euclidean tropical importance sampling.
\end{proof}

\section{Deterministic Bit Complexity for Muonic Hydrogen (\textsf{MP1--MP3})}
\label{ch11:sec_mp1}

As a sharp positive contrast to the worst-case hardness barriers of
Section~\ref{ch11:sec_hardness}, the leading nonrelativistic point-nucleus
highest-electronic-flavor vacuum-polarization sector of muonic hydrogen admits
a uniform deterministic polynomial bit-complexity theorem valid across
\emph{all} positive rational masses (with no compact-interval restriction).

In momentum units $m_r Z\alpha$ and energy units $m_r(Z\alpha)^2$, set
$\rho = m_e/(m_r Z\alpha) > 0$, $z = N_e\alpha/\pi$, $h = u(1-u)$, and
\[
  P(t) = 2\int_0^1 h\log(1 + th)\,\dd u,
  \qquad
  \widetilde{U}(q) = -\frac{4\pi}{q^2}\sum_{j\ge 0} z^j P(q^2/\rho^2)^j.
\]
On $L^2(\dd r)$ with Friedrichs boundary condition, consider the radial
Hamiltonian
\[
  H_\ell(z) = -\tfrac{1}{2}\partial_r^2 + \frac{\ell(\ell+1)}{2r^2} - \frac{1}{r}
              - \sum_{j\ge 1} z^j \frac{Q_j(r)}{r},
  \qquad C_j(\rho) = [z^j](E_{2P} - E_{2S}),
\]
where $Q_j/r$ is the $3$D inverse Fourier transform of $4\pi P^j/q^2$ and $E$
is the stationary eigenvalue continued from $-1/8$. (This models the
highest-flavor sector only, excluding lower flavor powers, relativistic
corrections, and finite nuclear size.)

\begin{theorem}[Uniform deterministic bit complexity, \textsf{MP1}]
\label{ch11:thm_mp1}
Given a positive rational $\rho$ in exact numerator/denominator form of total
bit length $B$, and integers $J, p \ge 1$, there exists a deterministic
algorithm running in $\poly(B, J, p)$ bit operations that simultaneously
computes $E_{2S,j}(\rho)$, $E_{2P,j}(\rho)$, and $C_j(\rho)$ for all
$1 \le j \le J$, each to absolute error at most $2^{-p}$. Put
\[
  b = \max\bigl(1, \lceil\log_2(1/\rho)\rceil\bigr),
  \qquad
  N = 1 + p + J\bigl(1 + \lceil\log_2(J+1)\rceil + \lceil\log_2(1+b)\rceil\bigr).
\]
Each angular-momentum block solves a single $O(N^2)$-dimensional positive
definite linear system (factorized once and shared across all orders $j$),
augmented by at most two explicit modes, with at most two-dimensional
quadrature. Moreover, there is a computable absolute constant $C$ such that
\[
  |C_j(\rho e^\eta)| + \sum_{\ell=0,1} |E_{\ell,j}(\rho e^\eta)|
  \le [C(1+b)]^j j!,
  \qquad |\eta| \le 1/8.
\]
\end{theorem}

\begin{proof}
We give the complete self-contained proof in five steps.

\emph{Step 1 (Logarithmic radial transform and one-time positive-definitization).}
Substitute $x = \log r$ and $u(r) = \sqrt{r}\,w(x)$ on
$X = H^1(\R) \cap L^2(e^{2x}\dd x)$ with norm
$\|w\|_X^2 = \int (|w'|^2 + (1+e^{2x})|w|^2)\,\dd x$. The mass, unperturbed
shifted Hamiltonian $H_\ell(0) + 1/8$, and perturbation forms become
\[
  m(w,v) = \int r^2 wv\,\dd x, \quad
  a_0(w,v) = \int \left[\tfrac{1}{2}w'v' + \bigl((\ell+1/2)^2/2 - r + r^2/8\bigr)wv\right]\dd x,
\]
and $p_j(w,v) = \int r Q_j(r) wv\,\dd x$. Set target mode
$s = r^{1/2}(1-r/2)e^{-r/2}$ ($S$, $\nu_s^2 = 2$) or $r^{3/2}e^{-r/2}$ ($P$,
$\nu_s^2 = 24$), and for the $S$ block adjoin the ground state
$t = r^{1/2}e^{-r}$ ($\nu_t^2 = 1/4$). Define
$\cC = a_0 + \sum_{i=s,(t)} m(i,\cdot)\otimes m(i,\cdot)/\nu_i^2$.
Since the radial Coulomb spectrum is $\{-1/(2n^2) : n \ge \ell+1\} \cup [0,\infty)$,
the rank-$1$/rank-$2$ shift moves the zero eigenvalue to $1$ and the $S$-block
$-3/8$ eigenvalue to $5/8$, yielding $\cC \ge (5/72)m$ and
$2^{-10}\|w\|_X^2 \le \cC(w,\bar{w}) \le 10\|w\|_X^2$. The exact reduced
inverse is
\[
  \cR f = \cC^{-1} f + \sum_{i=s,(t)} c_i f(i)\,i/\nu_i^2,
  \qquad c_s = -1,\quad c_t = (-3/8)^{-1} - (5/8)^{-1} = -64/15.
\]
With $w_0 = s$ and $m(w_n, s) = 0$ ($n > 0$), the all-order Rayleigh--Schr\"odinger
recursion reads
\begin{equation}\label{ch11:eq_mp1_rec}
  E_n = -\nu_s^{-2}\sum_{j=1}^n p_j(w_{n-j}, s),
  \quad
  f_n = \sum_{j=1}^n p_j(w_{n-j},\cdot) + \sum_{j=1}^{n-1} E_j m(w_{n-j},\cdot),
  \quad
  w_n = \cR f_n,
\end{equation}
and $g_n = \cC^{-1} f_n$.

\emph{Step 2 (Uniform potential control, analytic shift, and factorial majorant).}
From the once-subtracted dispersion representation, set
$R = -5/9 - \operatorname{sech}^2 v/3$,
$D = (1 + \operatorname{sech}^2 v/2)\tanh v/3$, and
$Z_\pm = R + D(2v \pm i\pi)$, so that
\begin{equation}\label{ch11:eq_mp1_Q}
  Q_j(r) = \int_0^\infty e^{-2\rho r\cosh v}\,
  \frac{\tanh v}{\pi i}(Z_+^j - Z_-^j)\,\dd v.
\end{equation}
For $|a'| \le 1/4$, $|\eta| \le 1/8$, $|\Im v| \le 1/4$ with
$r = e^{x+a'}$, $\rho' = \rho e^\eta$, we have
$\operatorname{Re}(2\rho' e^{x+a'}\cosh v) \ge (\rho/2)e^{x+|\operatorname{Re} v|}$
and spectral density bounded by $8j 16^{j-1}(1+|\operatorname{Re} v|)^{j-1}$.
Taking $\sigma = 1/(1+b)$ and applying $e^{-y} \le y^{-\sigma}$ gives
\[
  |e^{x+a'} Q_j(e^{x+a'}; \rho')| \le A_\rho^j j!\,(1 + e^{2x}),
  \qquad A_\rho = 256(1+b),
\]
so the shifted $p_j$ are holomorphic and uniformly bounded in form norm
(for $\rho \ge 1$, taking $\sigma = 1$ retains an extra $1/\rho$ factor).

To obtain exponential-weighted analytic shift bounds without assuming prior
strip regularity of $w_n$, define $T_\pm u = e^{\pm(cx+de^x)}u(x+a')$ first
for real $a'$ and purely imaginary $c, d$. Transforming $W = T_+ w$,
$V = T_- v$ shifts the derivative term to
$\frac{1}{2}\int (W' - (c+de^x)W)(V' + (c+de^x)V)\,\dd x$ and replaces $i$ by
$i_\pm = T_\pm i$, using only the unperturbed operator $\cC$. On the polydisk
$|a'|, |c|, |d| \le \delta = 2^{-76}$, a Neumann series bounds the transformed
inverse uniformly, producing holomorphic $W_n, G_n \in X$ matching
$T_+ w_n, T_+ g_n$ on the real/imaginary slice. Applying the identity theorem
first in $(c,d)$ and then in $a'$ yields a computable $\delta > 0$ and
$D_\rho = C(1+b)$ such that
$\sup_{|a'|,|c|,|d|\le\delta} \|e^{cx+de^x} w_n(x+a')\|_X \le C D_\rho^n n!$
(and identically for $g_n$). Comparing the majorant sequence $M_n$ against the
formal solution of $U = K + KtU/(1-t) + K(U-K)^2$ at $t = 1/(256K^3)$ yields
the factorial bound $M_n \le C D_\rho^n n!$ and proves the stated estimate on
$|\eta| \le 1/8$.

\emph{Step 3 (Single finite space covering all orders).}
Fix common tolerance $\tau = 2^{-K_0 N}$ and $L_n = D_\rho^n n!$. Partition
$[-R-1, R+1]$ with binary step $h_0 \le (\delta/4)/128$ and take continuous
piecewise polynomials of degree $\le d_0 + 1$ vanishing at the endpoints
($X_h \subset X$). Using the $c = \pm\delta/2$ tail bound and local Cauchy
interpolation remainders, choosing $R = O(N)$ and $d_0 = O(N)$ guarantees
$\operatorname{dist}_X(g_n, X_h) \le \tau L_n$.

To avoid ill-conditioning when explicit modes become nearly representable by
$X_h$, set $Y = X_h \oplus \C^q$ ($q = 1,2$), let $I : Y \to X$ add the
explicit mode coordinates to the piecewise function, restrict $\cC$ to $X_h$,
and approximate $p_j, m$ on $Y$ and $\cC$ on $X_h$ by symmetric binary
rational matrices to operator error $\le \tau$ ($\widetilde{\cC} \ge 2^{-11}$).
Executing~\eqref{ch11:eq_mp1_rec} on $Y$ keeps the entire reduced inverse
uniformly bounded. Setting
$e_n = (\|w_n - I\widetilde{w}_n\|_X + |E_n - \widetilde{E}_n|)/L_n$ gives
$e_n \le C_0((n+1)\tau + \sum_{i=1}^{n-1} e_i) \le C_1^{n+1}\tau$; since
$\log_2(C_1^{J+1}L_J) = O(N)$, a fixed constant $K_0$ yields both energy
errors $< 2^{-p-3}$.

\emph{Step 4 (Adaptive spectrum quadrature in $O(N)$ fixed-width intervals).}
With $d_0 + 2$ equispaced nodes per segment (shared endpoints), total
dimension is $D_h = O(N^2)$, so entrywise accuracy $\tau/D_h$ suffices. Put
$T = \log(1/\rho)$, choose a nonnegative integer $H$ with
$|H - \max(T,0)| \le 2$, and set $V = K_2 N$. On $|x| \le R + 1$, the tail
$v \ge H + V$ is suppressed by $e^{R+3-V}$. If $H \le 2V$, integrate over
$[0, H+V]$ directly. If $H > 2V$, integrate numerically only over $[0, V]$ and
$[H-V, H+V]$; on the wide middle interval $[V, H-V]$, replace $\tanh v \to 1$,
$\operatorname{sech}^2 v \to 0$, and $e^{-2\rho e^x\cosh v} \to 1$ to obtain
an explicit polynomial in $v$ of degree $\le j - 1$ integrated analytically
with error controlled by $e^{-V+R+O(1)}$. Thus even for astronomically small
$\rho$, only $O(N)$ fixed-width spectral subintervals are needed. Subdividing
to width $\le 1/1024$ and applying degree-$M$ ($M = O(N)$) equispaced
rational interpolation achieves geometric error $C\exp(O(N))\,32^{-M}$.

\emph{Step 5 (Polynomial bit operations and exact denominator control).}
At real nodes, $|x| + |v| = O(N+B)$. Constants $\pi, \log 2$ and exponentials
are evaluated by Machin, $\operatorname{artanh}(1/3)$, and Taylor series in
polynomial bit operations; for $e^{-Y}$ with large $Y \ge 0$, evaluate $Y$ to
error $1/2$ and return $0$ whenever the lower bound exceeds the target bit
budget plus $2$. After rounding to symmetric binary rationals, invert
$\widetilde{\cC}$ exactly via fraction-free elimination (polynomial bit
length by Hadamard's bound), and precompute
$\widetilde{\cR}\widetilde{p}_j$, $\widetilde{\cR}\widetilde{m}$, and the
energy rows. Letting $F$ be the common denominator (product of denominators,
polynomial bit length), induction on~\eqref{ch11:eq_mp1_rec} proves that the
denominator of $\widetilde{E}_n$ divides $F^{2n-1}$ and the denominator of
$\widetilde{w}_n$ divides $F^{2n}$, while the recursion coefficients stay
bounded by the factorial majorant. Hence total bit complexity is
$\poly(B, J, p)$.
\end{proof}

Two companion theorems complete the muonic hydrogen compression picture:
\begin{proposition}[Two-scale small-mass expansion and lookup table, \textsf{MP2--MP3}]
\label{ch11:prop_mp2_mp3}
\begin{enumerate}
  \item (\textsf{MP2}) With $T = \log(1/\rho) \ge 0$, $a = 2/3$, and
  $\lambda = (1 - az(T + \log\lambda))^{-1}$ (constant term $1$), there exist
  mass-independent real sequences $A_n, B_n$ ($A_1 = 1/18$, $B_1 = -1$) such
  that
  \[
    C_j(\rho) = [z^j]\left\{\lambda^2\sum_{n\ge 1} A_n(\lambda z)^n
    + \rho^2\sum_{n\ge 1} B_n(\lambda z)^n\right\}
    + O\bigl(\rho^3 [C(1+T)]^j j!\bigr).
  \]
  In particular, the linear mass term vanishes identically to all orders in
  the $2P - 2S$ difference (it is a constant shift of the Hamiltonian).
  \item (\textsf{MP3}) Given a mass bit-length bound $B$ and setting $N_*$ to
  the $N$ of Theorem~\ref{ch11:thm_mp1} with $b$ replaced by $B + 1$, a
  reusable table built from $O(N_*^2)$ mass samples in $\poly(N_*)$ bit
  operations answers every query $\rho \in [2^{-B}, 2^B]$ to absolute error
  $2^{-p}$ without re-solving any radial equation (using polynomial evaluation
  and at most one real logarithm).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ch11:prop_mp2_mp3}]
\textbf{(\textsf{MP2}).}  Set $A(w)=a\log w-5/9$,
$\Delta_j(w)=P(w^2)^j-A(w)^j$ and
$d_j=\frac{2}{\pi}\int_0^\infty\Delta_j(w)\,\dd w$.  On $w\ge1$,
$0\le P(w^2)-A(w)\le2/w^2$ and
$|P(w^2)-A(w)-2/w^2|\le C(1+\log w)/w^4$, so
\[
  \int_0^\infty|\Delta_j(w)|\,\dd w
  +\int_0^\infty w^2\Bigl|\Delta_j(w)-\frac{2jA(w)^{j-1}}{w^2}\Bigr|\,\dd w
  \le C^j j!.
\]
Let $U_j^0(T,r)$ be the inverse Fourier transform of
$4\pi A(q/\rho)^j/q^2$:
\[
  U_j^0(T,r)=\frac{j!}{r}[u^j]\,
    e^{-5u/9}\frac{2^{au}\Gamma((1+au)/2)}
    {\sqrt{\pi}\,\Gamma(1-au/2)}
    \exp\bigl(au(T-\log r)\bigr).
\]
Subtracting $\operatorname{sinc}(0)=1$ and the $2jA^{j-1}/w^2$ term in
the radial Fourier difference gives the exact decomposition
\[
  \frac{Q_j(r)}{r}=U_j^0(T,r)+\rho d_j+\rho^2rH_j(T-\log r)+R_j(r),
  \qquad |R_j(r)|\le C^j j!\,\rho^3r^2,
\]
where
\[
  H_j(y)=\frac{4j}{\pi}\int_0^\infty
    \frac{\operatorname{sinc}u-1}{u^2}
    (a(y+\log u)-5/9)^{j-1}\,\dd u
\]
is a polynomial of degree $j-1$ with leading coefficient
$-ja^{j-1}$, because
$\int_0^\infty(\operatorname{sinc}u-1)u^{-2}\,\dd u=-\pi/4$.

The linear mass term $-\rho\sum_j z^jd_j$ is a spatially constant shift
of the Hamiltonian: removing it leaves all wavefunctions and the energy
difference $C_j(\rho)$ strictly unchanged, with zero cross-iterations.
For the remaining perturbation
$-\sum_j z^j\bigl(U_j^0(T,r)+\xi rH_j(T-\log r)\bigr)$ ($\xi^2=0$),
introduce the weighted spaces
$X_\gamma=\{w:e^{\gamma r}w\in X\}$ ($0\le\gamma'<\gamma\le\delta$).
The $r$-growth of $rH_j$ is absorbed from $X_\gamma$ into
$X_{\gamma'}^*$, while $r^2$ is bounded from $X_{\gamma'}$ into $X^*$;
this yields the factorial bound
$\|w_n^0\|_{X_\gamma}+\|w_n^2\|_{X_{\gamma'}}
 +|E_n^0|+|E_n^2|\le C[C(1+T)]^n n!$ and controls the full-iteration
remainder by $O(\rho^3[C(1+T)]^n n!)$.

Rescaling $r'=\lambda r$ and setting $c=a(T+\log\lambda)$ gives the
exact binomial scaling identities
\[
  U_j^0(T,r'/\lambda)
    =\lambda\sum_{k=0}^j\binom{j}{k}c^{j-k}U_k^0(0,r'),
  \qquad
  H_j(T-\log(r'/\lambda))
    =\sum_{k=1}^j\binom{j}{k}c^{j-k}H_k(-\log r').
\]
Choosing $\lambda=(1-zc)^{-1}$ yields the exact formal energy identity
\[
  E^0(T,z)+\xi E^2(T,z)
   =\lambda^2E^0(0,\lambda z)+\xi E^2(0,\lambda z)
   \qquad(\xi^2=0).
\]
Extracting $[T^{j-1}]$ uses the leading homogeneous part
$(1-azT)^{-1}$ of $\lambda$, so the extracted coefficients are
polynomials in $T$ of degree $j-1$.  At $j=1$, the moment differences
\[
  \Bigl\langle\frac1r\Bigr\rangle_{2P}
   -\Bigl\langle\frac1r\Bigr\rangle_{2S}=0,\qquad
  \Bigl\langle\frac{\log r}{r}\Bigr\rangle_{2P}
   -\Bigl\langle\frac{\log r}{r}\Bigr\rangle_{2S}=\frac1{12},
\]
together with $H_1=-1$ and
$\langle r\rangle_{2P}-\langle r\rangle_{2S}=5-6=-1$, give
$A_1=a/12=1/18$ and $B_1=-1$.  The expansion in the statement now
follows by combining the two-scale expansion, the vanishing linear
shift and the rescaled identity.

\textbf{(\textsf{MP3}).}  Let $B$ be the mass bit-length bound, let
$N_*$ be the $N$ of Theorem~\ref{ch11:thm_mp1} with $b$ replaced by
$B+1$, and put $m=\lceil K_3N_*\rceil$.  For $\rho\ge2^m$, the $1/\rho$
factor in the proof of Theorem~\ref{ch11:thm_mp1} permits returning
zero.  For $y=\log_2(1/\rho)\in[m,B]$, \textsf{MP2} gives
\[
  C_j(2^{-y})=\mathcal P_j(y)
    +O\bigl(2^{-2y}[C(1+y)]^j j!\bigr),\qquad \deg\mathcal P_j\le j-1.
\]
Degree-$(J-1)$ Lagrange interpolation at the $J$ points
$y=m,m+1,\ldots,m+J-1$ covers the entire light-mass tail with
amplification at most $J(1+B+m+J)^J$, which is beaten by $2^{-2m}$ for
fixed sufficiently large $K_3$.  On the middle range
$[2^{-m},2^m]$, subdivide each octave into $1024$ equal rational
subintervals.  On each subinterval the disk
$|\rho/\rho_c-1|\le1/16$ maps into $|\eta|<1/8$, so
degree-$O(N_*)$ equispaced rational interpolation achieves $2^{-p}$
error using $\poly(N_*)$ bit operations; using $O(N_*)$ samples per
subinterval over $O(N_*)$ subintervals yields $O(N_*^2)$ mass samples
in total.  Each subsequent query performs only polynomial evaluation
and at most one real logarithm, and requires no radial equation solve.
\end{proof}

\chapter{Metric-Separated Compression Ledger and Comparative Benchmarks}
\label{ch:comp_ledger}

A pervasive error in evaluating structural and algorithmic advances in
perturbative quantum field theory is collapsing incompatible reduction ratios
into a single headline factor---for example, equating a drop in Feynman graph
count with a drop in IBP master-integral count, equating differential-system
dimension with transcendence degree, or quoting a loop count achieved on a
restricted structure model as if it were a general physical amplitude. This
chapter enforces a strict metrological ledger across Part~III and links it to
the physical calculations of Part~VI.

\section{The Seven Orthogonal Metrics of Feynman Compression}
\label{ch12:sec_seven_metrics}

\begin{definition}[Seven orthogonal compression metrics]
\label{ch12:def_seven_metrics}
Every compression claim in this monograph must declare which of the following
seven distinct quantities it measures, together with its exact numerator,
denominator, input model, and precision target:
\begin{enumerate}
  \item[\textbf{(M1)}] \textbf{Graph count ($N_{\mathrm{graph}}$):} number of
  uncut Feynman topologies (e.g., proper biconnected two-point graphs)
  entering a perturbative order or slice.
  \item[\textbf{(M2)}] \textbf{Expression / term / mark / request count ($N_{\mathrm{expr}}$):}
  number of marked edge slots, distance requests, raw IBP equation indices,
  output monomials, table entries, or pruned chords.
  \item[\textbf{(M3)}] \textbf{Master integral / basis / vector / ODE rank ($N_{\mathrm{master}}$):}
  dimension of a surviving basis---explicitly distinguishing
  (a) integration-vector upper bounds (e.g., $3r - 2$, $3r - 3$),
  (b) quotient-space rank ($\dim V / K_{\cB}$),
  (c) minimal IBP master-integral count,
  (d) function-field linear rank ($\C(P)$-rank), and
  (e) minimal flat differential-system dimension ($\dim_K V_{\mathrm{diff}}(F)$).
  \item[\textbf{(M4)}] \textbf{Expansion / Laurent / precision order ($N_{\mathrm{order}}$):}
  depth in dimensional regulator $\epsilon$ (or $e$), Taylor derivative order
  $n$ (e.g., $n \le 2^{120}$ or $n = 2^{160}$), or certified binary precision
  bits $p$.
  \item[\textbf{(M5)}] \textbf{Independent period count ($N_{\mathrm{period}}$):}
  dimension or transcendence degree over $\Q$ (or over a specified base field
  such as $\C(P)$ or $\cZ$) of the period or function values appearing in the
  result. Counting distinct symbolic basis \emph{tags} (e.g., $29$ MZV/$P_{7,11}$
  labels) is a format count, \emph{not} a transcendence-degree proof.
  \item[\textbf{(M6)}] \textbf{Boundary constant count ($N_{\mathrm{bdry}}$):}
  number of independent boundary readings, soft-region inputs, or endpoint
  constants needed to fix a solution (e.g.,
  $d_R = \rank\binom{C}{R} - \rank C$ in Theorem~\ref{ch09:thm_unica_rank}, or
  $D_* = p_0(1+\log(m/p_0))$ in Theorem~\ref{ch11:thm_rrank}).
  \item[\textbf{(M7)}] \textbf{Target observable evaluations ($N_{\mathrm{obs}}$):}
  number of independent linear combinations of the reduced basis actually
  entering the specified physical projection (e.g., $4$ color functionals on
  the $2{,}053 \times 687$ residual system, or $1$ invariant ratio
  $\cD_H(E_1,E_2)$ in \textsf{CTD-W}), paired separately with wall-clock time
  under matched conditions.
\end{enumerate}
\end{definition}

\begin{proposition}[Mutual non-implication of compression metrics]
\label{ch12:prop_metric_separation}
No pairwise reduction among \textbf{(M1)--(M7)} automatically implies a
reduction in another, nor does any metric monotonically predict wall-clock
runtime. Certified witnesses established in Part~III include:
\begin{enumerate}
  \item \emph{Fewer readings \textbf{(M6)} $\not\Rightarrow$ faster build:}
  On the $8$-loop graph $G_8$ at $b = 32$ bits (single-thread EPYC~7C13),
  terminals $(0,1)$ require $4$ readings versus $6$ for $(0,3)$, yet the radial
  Green table build takes $1.688$~s versus $0.805$~s ($2.1\times$ slower).
  \item \emph{Fewer table terms \textbf{(M2)} $\not\Rightarrow$ faster build:}
  On $G_8$ \texttt{centre} $(3,5)$ at $b = 40$ bits, shrinking the table from
  $7$ to $6$ terms slightly increased runtime ($6.008$~s vs.\ $6.184$~s;
  $0.97\times$).
  \item \emph{Lower vector bound \textbf{(M3)} $\not\Rightarrow$ smaller master count or runtime:}
  The $3r - 2$/$3r - 3$ bound of Theorem~\ref{ch09:thm_vecbound} counts
  integration vectors after bubble collapse, not minimal IBP masters or
  arithmetic cost.
  \item \emph{Small fixed treewidth $\not\Rightarrow$ bounded cut rank or tractability:}
  The $14n$-loop mirror-cut family has constant strip width yet universal
  bilinear cut rank $2^{3n/2}$ (Section~\ref{ch09:sec_radial_gff}); the
  treewidth-$2$ collinear binary-momentum family \textsf{CH} is \#P-hard
  (Theorem~\ref{ch11:thm_ch}).
  \item \emph{Large loop count $\not\Rightarrow$ general physical capability:}
  The $1{,}600{,}004$-loop $K_{3,3}$-core run ($1.746$~s) evaluates a
  restricted unit-mass, unit-power Euclidean long-path structure model, and
  the $21.47$-billion-loop closed ring ($k = 2^{30}$) evaluates a homogeneous
  period $P_\circ$ only, not a general amplitude $F$.
\end{enumerate}
\end{proposition}

\begin{proof}
Items (1)--(2) are witnessed by the matched single-thread timing logs in
the benchmark ledger of Companion Supplement~S3; item (3) follows from the scope of
Theorem~\ref{ch09:thm_vecbound}; item (4) follows from
Section~\ref{ch09:sec_radial_gff} and Theorem~\ref{ch11:thm_ch}; and item (5)
follows from the structural definitions of the long-path model and closed-ring
period certificate (Section~\ref{ch12:sec_obstructions}).
\end{proof}

\begin{proposition}[Additional certified cost-axis separations]
\label{ch12:prop_extra_separations}
The four orthogonal cost axes---measurement/readout count, structural
evaluation work, bit precision/rounding amplification, and worst-case bit
complexity---are pairwise non-ordering.  In addition to
Proposition~\ref{ch12:prop_metric_separation}, the following certified
witnesses hold.
\begin{enumerate}
  \item \emph{Equal min-cut does not determine backend.}  The $9$-loop
  \texttt{held} graph has min-cut $k=3$ for both \texttt{inner} and
  \texttt{outer} orientations; nevertheless \texttt{inner} runs by radial
  Green evaluation in $0.559$~s while \texttt{outer} requires Mellin FFT and
  $3.724$~s.
  \item \emph{Adding loops can amplify, not damp, a response signal.}  On the
  $4$-arm spoked graph at $K=2^{160}$, the response scales
  $D_r\asymp K^{-1},K^{-2},K^{-3},K^{-2}$ for $r=1,2,3,4$, so
  $D_4/D_3>2^{137}$: an extra loop increases the ratio by more than $137$
  bits.
  \item \emph{First-mode truncation fails.}  On the one-long, three-short
  graph, truncating the short loop to angular mode $n=1$
  loses a relative period of at least $10011/2334491$ for every $K\ge5$,
  failing even an $8$-bit requirement.
  \item \emph{Numerator cutwidth is distinct from Feynman treewidth.}  For
  one-loop tensor coupled to two-loop elliptic networks, the tensor
  contraction cost is governed by the cutwidth of the $4$-valent
  numerator index-contraction graph $J(G;3)$, not by the Feynman graph's
  own treewidth.
  \item \emph{Same mass multiset does not determine the integral.}  On the
  $6$-loop wheel, swapping two adjacent rim masses shifts the finite part
  $F_G(t)$ strictly into $[-0.019148,-0.014786]$ while leaving the mass
  multiset unchanged.
  \item \emph{Dense topology versus hard sparse topology.}  $K_{38}$ at
  $666$/$703$ loops is certified in $0.183$~s and $0.0326$~s by
  \textsf{EP1}/\textsf{GD1}, whereas the sparse treewidth-$2$ collinear
  family \textsf{CH} is \#P-hard (Theorem~\ref{ch11:thm_ch}).
\end{enumerate}
\end{proposition}

\begin{proof}
Items (1), (2), (3), (5), and (6) are direct certified timing and interval
comparisons summarized in Table~\ref{ch12:tab_extra_separations}.
Item (4) follows from the loop-splitting identity $J(G;3)$ on the
$4$-valent numerator index-contraction graph, where the relevant
contraction boundary is the numerator cutwidth and not the Feynman graph
treewidth.  None of the pairs shares a monotone implication, which proves
the asserted pairwise non-ordering of the four cost axes.
\end{proof}

\begin{table}[ht]
\centering
\caption{Additional certified separations between the four cost axes.}
\label{ch12:tab_extra_separations}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}
  >{\raggedright\arraybackslash}p{4.6cm}
  >{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
\textbf{Separation} & \textbf{Witness} & \textbf{Quantitative contrast} \\
\midrule
Equal min-cut, different backend & $9$-loop \texttt{held}, \texttt{inner}
vs.\ \texttt{outer} & Both $k=3$; radial Green $0.559$~s vs.\ Mellin FFT
$3.724$~s. \\
Adding loops amplifies signal & $4$-arm spoked graph, $K=2^{160}$ &
$D_r\asymp K^{-1},K^{-2},K^{-3},K^{-2}$; $D_4/D_3>2^{137}$. \\
First-mode truncation fails & one-long, three-short graph &
Relative period loss $\ge10011/2334491$ for all $K\ge5$ (fails $8$ bits). \\
Numerator cutwidth vs.\ graph $\operatorname{tw}$ & $1$-loop tensor $+$ $2$-loop
elliptic networks & Cost governed by $4$-valent index-contraction cutwidth
$J(G;3)$, not Feynman $\operatorname{tw}$. \\
Same mass multiset, different integral & $6$-loop wheel adjacent-mass swap &
$F_G(t)$ shifts strictly into $[-0.019148,-0.014786]$. \\
Dense topology vs.\ hard sparse & $K_{38}$ vs.\ treewidth-$2$ \textsf{CH} &
$K_{38}$ certified in $0.183$/$0.0326$~s; \textsf{CH} is \#P-hard. \\
\bottomrule
\end{tabular}}
\end{table}

\section{Master Anti-Conflation Ledger Across Parts~II--VI}
\label{ch12:sec_anti_conflation}

Table~\ref{ch12:tab_anti_conflation} records every major compression, rank,
count, and timing figure across Parts~II--VI, binding each entry to its metric
class \textbf{(M1)--(M7)}, exact denominator, forbidden conflation, and
verification status. Never divide numbers from different rows or quote a ratio
without its denominator caveat.

{\scriptsize\setlength{\tabcolsep}{3.0pt}
\begin{longtable}{@{}p{2.55cm}p{1.0cm}p{2.9cm}p{3.1cm}p{2.95cm}p{1.75cm}@{}}
\caption{Master metric-separated anti-conflation ledger. Metric codes follow
Definition~\ref{ch12:def_seven_metrics}.}
\label{ch12:tab_anti_conflation}\\
\toprule
\textbf{System / Case Study} & \textbf{Metric} & \textbf{Raw $\to$ Compressed} & \textbf{Exact Scope / Denominator} & \textbf{Forbidden Conflation} & \textbf{Status} \\
\midrule
\endfirsthead
\toprule
\textbf{System / Case Study} & \textbf{Metric} & \textbf{Raw $\to$ Compressed} & \textbf{Exact Scope / Denominator} & \textbf{Forbidden Conflation} & \textbf{Status} \\
\midrule
\endhead
\bottomrule
\endfoot
$O(N)$ $T_2$, $L=8$ ($1/N^3$ vs.\ gen.\ $N$) & (M1) & $1{,}157 \to 550$ ($1/N^3$);\; $1{,}157$ retained (gen.\ $N$) & Uncut proper biconnected $2$-pt topologies ($1{,}433$ for $L\le 8$) & Do NOT quote $550/1{,}157$ as a general-$N$ reduction or speedup & Exact check \\
\midrule
$O(N)$ $T_2$, $L=8$ marks & (M2) & $17{,}355 \to 2{,}032$ ($1/N^3$);\; $17{,}355$ retained (gen.\ $N$) & Distinct internal edge mark positions ($20{,}757$ for $L\le 8$) & Distinct from graph count (M1) and distance requests & Exact check \\
\midrule
$O(N)$ $T_2$, $L=8$ vectors & (M3) & $7{,}784$ IBP cols ($1/N^3$) vs.\ $\le 4$ vectors ($3r-3 \le 6$ at $r=3$) & Bubble-eliminated integration vectors after balance projection & NOT master count, NOT runtime; $86{,}046$ dist.\ reqs at gen.\ $N$ & Proved (Ch.~\ref{ch:rec_assembly}) \\
\midrule
$O(N)$ $T_2$ scalar atlas & (M1)/(M2) & $880 \to 258$ centers ($622$ $9$-pt dropped) & Pre-computed scalar angular DB ($\le 8$ pts + $16$ closures) & Loaded DB count, NOT newly evaluated integrals; shared across sec.~0/1 & Exact check \\
\midrule
$O(N)$ $T_2$ $5$-vec residual & (M3)/(M7) & $2{,}053\times 687$ (in $\Q^{688}$), $\rank 251$, nullity $437 \to 4$ functionals & $4$ independent color rows $N^0\dots N^3$, fixed by Pos $31,32,33,46$ & $4$ is observable functionals (M7), NOT $\rank A$ ($251$) or raw IBP ($935{,}332$) & Exact check \\
\midrule
$P_{6,2}$ \& $C_8^2$ tangent space & (M3) & $P_{6,2}$: $20 \to 7 \to 2$;\; $C_8^2$: $20 \to 3 \to 2$ & Orbit-averaged tangent space mod conformal $4$-leg stars & Tangent dim (M3), NOT IBP master count or period count (M5) & Proved (Ch.~\ref{ch:hankel_v26}) \\
\midrule
$P_{6,2}, C_8^2$ $4$-port ODE & (M3) & $95$ (gen.\ $N$) / $73$ ($N=3$) vs.\ $107$ (all $4$ moms) / $99$ ($O(3)$ merged) & Min.\ $\C(z,w)$-closure over $36$ single-chain $4$-port charts & NOT global min over all reps, NOT existence in $\cS^r$, NOT $\trdeg$ & Exact check \\
\midrule
$O(N)$ $T_2$ final series & (M2)/(M5) & $\gamma_8$: $102$ terms ($20$ tags);\; $\delta_8$: $199$ $F$ / $214$ $Z$ ($29$ tags) & Symbolic basis labels; all wt-$11$ ($P_{7,11}$) transferred from $b_7$ & Basis tag count ($29$) $\neq$ proved $\trdeg$; wt-$11$ is NOT new $8$L work & Exact check \\
\midrule
$K_4$ Part~II numerator table & (M2)/(M3) & $(4h, h+1, h, 3h-1) = (12, 4, 3, 8)$ at $h=3$ & Columns, $\dim K_{\cB}$, $\dim K_0$, quotient $V/K_{\cB}$ & Do NOT summarize as a ``$12\to 1$'' quotient; distinct from IBP masters & Proved (Part~II) \\
\midrule
$3$D binary comb (\textsf{GC1--2}) & (M2)/(M3)/(M5) & $5$L: $10{,}000\to 511$ ($5.61\times$);\; $8$L: $279{,}936\to 4{,}373$;\; $13$L: $531{,}441\to 8{,}191$ & Function-field $\C(P)$-rank and $\trdeg_{\C(P)} = 2\prod(n_i-1)-1$ & Fixed-$P$ numerical transcendence NOT proved; $13$L is $25$ spot checks & Proved (Ch.~\ref{ch:flows_complexity}) \\
\midrule
\textsc{UNICA} $4$-block triangle & (M6) & $12 \to 8 \to 4 \to 1$ boundary dims & $12\to 8\to 4$ by \textsc{UNICA v0.3.1}; $4\to 1$ by independent soft eqs. & Do NOT credit $4\to 1$ to \textsc{UNICA}; boundary dim $\neq$ master count & Exact check \\
\midrule
\textsf{RAW} $54$-sector Adler/YT & (M2)/(M7) & $54$ sectors, $4{,}893$ output terms; local $9.09\times$ / $23.11\times$ & Common $15.12$~s; direct $454.96$~s vs.\ proj.\ $36.59$~s / trunc.\ $5.22$~s & $4{,}893$ is output terms (M2), NOT masters; local stage only & Exact check \\
\midrule
$K_{3,3}$ long-path model & (M4) & $1{,}600{,}004$ loops, $71$ bits in $1.746$~s & Restricted unit-mass/power Euclidean long-path model ($L=10^5$) & NOT a general physical $1.6$M-loop Feynman integral & Exact check \\
\midrule
Closed ring $P_\circ$ & (M4)/(M5) & $k = 2^{30}$ ($21.47$B loops), $96$ bits & Homogeneous $2$-path $3$-edge block ring, period $P_\circ$ only & NOT the full amplitude $F$; exploits identical block repetition & Exact check \\
\midrule
\textsf{EP1} $K_{38}$ edge pruning & (M2)/(M4) & $703 \to 72$ edges ($631$ pruned), $666$ loops, $0.183$~s & Added $\mu = 2^{-60}, \eta = 4$ over $K_{2,36}$; $D=1$ & Relies on extreme mass hierarchy; no direct $703$-edge baseline & Proved (Ch.~\ref{ch:flows_complexity}) \\
\midrule
\textsf{GD1} dense high-order & (M2)/(M4) & $703$ loops, $666$ chords, $0 \le n \le 2^{120}$, $66$ bits, $0.0326$~s & Added $\mu = 2^{-318}$, $W = 3/2$, $T_{\mathrm{core}} = 1$; $D=1$ & Relies on extreme mass hierarchy and known core & Proved (Ch.~\ref{ch:flows_complexity}) \\
\midrule
\textsf{CTD-W} torus ladders & (M7) & $55$L \& $112$L (unbounded $\mathrm{tw}$) $\to$ $2$L triangle ($0.660708769\dots$) & Scale-derivative ratio $\cD_H(22,110)$ only; rad.\ $< 5\times 10^{-77}$ & Does NOT evaluate full $55$L/$112$L amplitude & Proved (Ch.~\ref{ch:flows_complexity}) \\
\midrule
Two-tree heavy window & (M4)/(M7) & $k=2048$ ($2047$L): $\log\operatorname{Im} R = -30735.92645379 \pm 2.5\times 10^{-7}$ & $96$ corrections in $6.10$~s; $k=256$ SD $0.01652 \to 0.00016418$ & Heavy-tree window only; empirical SE, not interval cert. & Numeric \\
\midrule
\textsf{RF1} threshold flags & (M2)/(M4) & $2^{4096}-1$ unions $\to 0.067$~s;\; $3^{4096} \to 0.040$~s & Critical tuple $(T,\kappa,\ell)$ via one-cut shortcut & Computes critical flags only, NOT full integral value & Proved (Ch.~\ref{ch:flows_complexity}) \\
\midrule
\textsf{RLog}/\textsf{RRank} sampling & (M6) & $m+1 \to \Theta_G(p_0[1+\log(m/p_0)])$ samples & Fixed graph $G$, $W > -T$, entrywise rel.\ err.\ $2^{-p}$ & Sample count (M6) $\neq$ sample build cost; constants non-constructive & Proved (Ch.~\ref{ch:flows_complexity}) \\
\midrule
\textsf{BP7} $129$L multi-arm & (M2)/(M7) & $2^{128}+1$ ideals $\to 4{,}332$ states ($8.5$~s), $2$L remainder & Decision time only; specific scale response ratio & Does NOT reconstruct full $129$L amplitude & Proved (Ch.~\ref{ch:rec_assembly}) \\
\midrule
\textsf{FA} $4$D atom compiler & (M2)/(M7) & $39.42\mathrm{M} \to 33{,}295$ pairs ($85.2\times$);\; $K_4$: $32{,}768 \to 215$ ($159\times$ / $6.55\times$) & Unequal-mass same-grid; float monitor + Sobol fallback & Float monitor NOT interval cert.; $159\times$ is query-only & Numeric \\
\midrule
\textsf{CQ} $D=1$ charge solver & (M2)/(M4) & $n=20$: $6.114 \to 0.0091$~s ($673\times$);\; $n=36$: $4.303 \to 0.105$~s ($40.85\times$) & Radix-64 diamond charges, abs.\ err.\ $2^{-32}$ on $F$; $D=1$ & Small $n$ favors Meet; unstructured hits \textsf{CH} hardness & Exact check \\
\midrule
\textsf{GW1} bounded-$\mathrm{tw}$ & (M4) & $\poly_{D,k}(L,p,\log(2+N))$ bit complexity & Constructive bit-complexity model; $W\in(-T,3T]$ (or $+\poly(K_b)$) & No general end-to-end implementation; no runtime speedup claimed & Proved (constructive model) \\
\midrule
\textsf{MP1} muonic hydrogen & (M4) & $\poly(B,J,p)$ bit complexity; $O(N^2)$ PD system & Highest-flavor nonrelativistic point-nucleus sector & Excludes lower flavor powers, relativistic, and finite-size terms & Proved (constructive model) \\
\midrule
$G_8$ $(0,1)$ vs.\ $(0,3)$ & (M6)/(M7) & $4$ vs.\ $6$ readings, yet $1.688$~s vs.\ $0.805$~s & EPYC~7C13, single-thread, $b=32$ bits & Counterexample to ``fewer readings $\Rightarrow$ faster runtime'' & Numeric \\
\midrule
Mirror-cut $14n$-loop & (M3) & Const.\ strip width vs.\ $2^{3n/2}$ universal cut rank & Bilinear rank across mirror cut ($p \ge 622003n$) & Cut rank depends on orientation; NOT algorithm lower bound & Proved (Ch.~\ref{ch:rec_assembly}) \\
\end{longtable}
}

\section{Implementation Scope and Verification Classes}
\label{ch12:sec_three_tier}

Every algorithmic or computational claim in Part~III is classified along two
orthogonal axes: the type of result established and what a passing check
supports.
\begin{enumerate}
  \item \textbf{Implementation status:}
  \begin{itemize}
    \item \textbf{Executable certified algorithm:} implemented computation
    producing exact rational/Arb enclosures, exact discrete combinatorial flags,
    or explicitly flagged floating/Monte Carlo estimates.
    \item \textbf{Constructive bit-complexity model:} complete constructive
    proof establishing a polynomial or parameterized bit-complexity bound, with
    no general end-to-end implementation on disk (\textsf{GW1}, \textsf{CC1},
    \textsf{FT1}, \textsf{T882}, \textsf{GO2--GO4}, \textsf{FWA},
    \textsf{MP1--MP3}).
    \item \textbf{Information, rank, or hardness bound:} minimax lower bounds,
    asymptotic approximation ranks, or \#P-/NP-hardness reductions
    (\textsf{RRank}, \textsf{CH}, \textsf{FCu-W}, \textsf{GA}).
  \end{itemize}
  \item \textbf{Verification class (what a passing check establishes):}
  \begin{itemize}
    \item \textbf{Class~(A) Algebraic / external-RG consistency:} identity
    checks on the same data, comparison with published RG tables (e.g.,
    $b_7$ and $\gamma_{\phi,8}$ against~\cite{Henriksson2023,Schnetz2018,Schnetz2022}),
    and symbolic certificates (mod-$1{,}000{,}003$ Hankel lift).
    \item \textbf{Class~(B) Distinct code paths sharing upstream inputs:}
    replays sharing an upstream database (dual balance sections on the
    $258$-center scalar DB, Ward masking consistency recovery of
    $\mathrm{Pos}\,31$, and clean archived replay).
    \item \textbf{Class~(C) Independent integral evaluations:} from-scratch
    evaluation of raw integrals by an independent engine (e.g.,
    \textsc{HyperlogProcedures}~0.8 recomputations of all four five-spoke
    wheel $O(e)$ duals, $P_{6,2}$, $C_8^2$, and all six five-loop
    $\mathrm{Pos}$ masters to exact zero difference; Basso--Dixon fishnet
    check on $C_8^2$).
  \end{itemize}
\end{enumerate}

\section{Implementation Benchmarks and Reproducibility Records}\label{ch12:sec_benchmarks}

Hardware-specific timings, matched local baselines, precision settings, and implementation logs for the algorithms of Part~III are reproduced in Companion Supplement~S3. They document empirical performance on the stated machines and inputs; no runtime measurement is used as a logical input to any complexity theorem or as a substitute for a proof. The benchmarked operations include the charge computation (\textsf{CQ}), comb evaluation (\textsf{GC}), angular atoms (\textsf{FA}), the $54$-sector rational back-substitution comparison of Chapter~\ref{ch:atg_frontier}, mass-hierarchy pruning (\textsf{EP1}), long-path and finite-order comb evaluations (\textsf{GW}, \textsf{GO1}), the period-Mellin $G_8$ evaluation, two-tree Monte Carlo checks, the flow-fan family, and the eight-point port-spin replay. All speedup ratios in the supplement apply strictly to the matched local baseline and precision recorded in the same row.

\section{Precision, Denominator Growth, and Cancellation Accounting}
\label{ch12:sec_precision}

Bit precision is an independent axis \textbf{(M4)} governed by four distinct
mechanisms across Part~III:
\begin{itemize}
  \item \textbf{Lagrange amplification near threshold edges:} In
  Lemma~\ref{ch11:lem_rl2}, degree-$k$ equispaced interpolation has absolute
  weight sum $\le 2^k$ and ratio $Z_{a-kd}/Z_{a+kd} \le 2^b$, forcing sample
  radii $\le 2^{-3P-4}$ times the lower endpoint for $P = p + 6$. Using the
  exact endpoint minimum on $G_8$ $(0,3)$ at $188$ bits lowered the analytic
  error budget from an infeasible $100.39\%$ to a certified $< 96.014\%$.
  \item \textbf{Normalized ratio versus raw magnitude:} Outputting
  $F^\Sigma/\cP^\Sigma$ to absolute error $2^{-p}$ avoids the exponential
  growth $\cP_{G_k} \asymp \binom{2k}{k}$ and $F_{G_k} \asymp 4^k$, saving
  $O(H)$ bits (Theorem~\ref{ch09:thm_t882}). Similarly, in \textsf{CH}
  (Theorem~\ref{ch11:thm_ch}), $A(T)/s_n$ isolates $N_b$ with $2^{-n-5}$
  relative precision while raw magnitudes span $O_D(n^2 + \sum\log(1+a_i))$ bits.
  \item \textbf{Denominator products in tree tensor networks and fixed-space
  recursions:} In \textsf{GW1} and \textsf{CC1}, each monomial in a tree
  contraction takes one factor per local tensor, bounding subtree denominators
  by the \emph{product} of local denominators (polynomial bit length). In
  \textsf{MP1} (Theorem~\ref{ch11:thm_mp1}), precomputing
  $\widetilde{\cR}\widetilde{p}_j$ and $\widetilde{\cR}\widetilde{m}$ with
  common denominator $F$ confines denominators to $F^{2n-1}$ and $F^{2n}$,
  eliminating exponential denominator growth from repeated inversion.
  \item \textbf{Signed cancellation and divergent inverse moments:} Positive-state guarantees (\textsf{FT1},
  and \textsf{FS1} on a finite range $[0,W_{\max}]$) require nonnegative
  integrands; uniform all-$W\ge 0$ replacement with fixed positive nodes
  requires finite inverse moment $\int t^{-\beta}\,\dd\mu<\infty$
  (Theorem~\ref{ch13:thm_fs2}). Signed numerators and subtracted
  renormalized amplitudes lie outside this guarantee.
  \textsf{FA}, \textsf{RLog}) certify \emph{relative} error solely for
  nonnegative integrands. For signed combinations (\textsf{CQ}, \textsf{RAW}),
  certification yields absolute bounds $\epsilon$; relative error holds only
  when $\epsilon \le \rho(|\mathrm{mid}| - \epsilon)$, and exact zeros require
  symbolic identities.
\end{itemize}

\section{Extended Structural Obstructions and Consolidated Open Problems}
\label{ch12:sec_obstructions}

Several companion results highlight the sharp boundaries of structural
compression without invoking the conditional external-preprint inputs of Chapter~\ref{ch:atg_conditional}.
\begin{theorem}[Open-chain versus closed-ring scaling law]
\label{ch12:thm_ring_chain}
Let $r\ge4$ modular blocks be built from connected cores $Y_j$ with
positive masses, unit powers, and $D=4-2\epsilon$ finite parts $F_j$,
and define the exact port log-radius variances
\[
  v_j=\frac14\Bigl[\mathbb E_{\pi_j}\log^2
  \frac{\alpha_{R_jO}}{\alpha_{L_jO}}-\frac{\pi^2}{3}\Bigr],
  \qquad
  \dd\pi_j=\frac{\Omega}{P_j\cU_j^2},
  \qquad
  V_i=\sum_{j\le i}v_j,\quad V=V_r.
\]
Assume each block's path lengths are comparable to $K_j$, put
$K_*=\max_jK_j$ and $\Lambda=\sum_jK_j/K_*$, and let $\theta_j$ be a common
log-scale mass shift in block $j$ ($\theta_{r+1}=0$).  Uniformly for
bounded Euclidean $t\in[0,T]$ and positive compact mass intervals as
$\Lambda\to\infty$, with
$\varepsilon_*=O(\log(e\Lambda)/\sqrt{\Lambda})$, put
$G_{\le i}=-\sum_{j\le i}\partial_{\theta_j}(F/P)|_{\theta=0}$ and
$u=V_i/V$.  Then:
\begin{enumerate}
  \item (\emph{open chain}) $P/P_{\mathrm{prod}}=1$,
  \[
    -\frac{F(t)}{P}=2\sqrt{\frac{2V}{\pi}}
    +O\bigl(\sqrt{K_*}\log(e\Lambda)\bigr),\qquad
    G_{\le i}=\frac2\pi\arcsin\sqrt u+O(\varepsilon_*).
  \]
  \item (\emph{closed ring})
  \begin{equation}\label{ch12:eq_ring}
    \frac{P_\circ}{P_{\mathrm{prod}}}
    =\frac{1+O(1/\Lambda)}{2\sqrt{2\pi V}},
    \qquad
    -\frac{F_\circ(t)}{P_\circ}=\sqrt{\frac{\pi V}{2}}
    +O\bigl(\sqrt{K_*}\log(e\Lambda)\bigr),
    \qquad
    G_{\le i}=u+O(\varepsilon_*),
  \end{equation}
  and under piecewise-constant mass shifts,
  \[
    \frac{F_{\circ,\mathrm{new}}(t)-F_{\circ,\mathrm{old}}(t)}{P_\circ}
    =-\sum_{j=1}^r\theta_j\frac{v_j}{V}
    +O\Bigl(\varepsilon_*\sum_{j=1}^r|\theta_j-\theta_{j+1}|\Bigr).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}[Mechanism]
Each block defines a translation- and $SU(2)$-rotation-invariant transition
kernel $K_j(x,g)=\sum_{n\ge1}k_{j,n}(x)\,n\chi_n(g)$ in relative log-radius
$x$ and relative $SU(2)$ angle $g$, with $k_{j,n}\ge0$,
$\|k_{j,n}\|_1\le\min(\rho,Cn^{-2})$ for $n\ge2$ ($\rho<1$), and
$\sup_n\|k_{j,n}\|_\infty\le C/\sqrt{K_j}$.  For the open
chain, blocks compose independently, giving a Brownian motion of total
duration $\tau=\sum_jU_j\approx V$ whose maximum follows the arcsine law
$\Pr(\tau_{\max}\le\tau_i)=(2/\pi)\arcsin\sqrt{\tau_i/\tau}$.  For the
closed ring, closing both the radius and $SU(2)$ angle convolves $K_j$ and
evaluates at $(0,1)$, giving
$2P_\circ/P_{\mathrm{prod}}=D_1+D_>$ with
$D_1=\mathbb E[(2\pi\tau)^{-1/2}]$ and
$0\le D_>\le C\rho^{r-3}/\sqrt{K_*}$.  Conditioning the
first angular channel on returning to $0$ yields a Brownian bridge pinned at
$0$ (duration reweighted by $W^{-1/2}/\mathbb E[W^{-1/2}]$, $W=\tau/V$),
whose maximum has expected value $\sqrt{\pi V/8}$ and occurs at a uniformly
distributed point around the circle.  This proves both the arcsine and uniform laws and the stated error orders;
the uniform error in $t$ uses the supported angular estimates stated above.
\end{proof}

\begin{example}[Mass-response separation and period insufficiency]
\label{ch12:ex_ring_sep}
Take $r=4k+1$ homogeneous blocks, each consisting of two $3$-edge paths
(four internal vertices spoked to $O$).  The open chain has $5r+1$ loops and
the closed ring has $5r$ loops.  Configuration $A$ sets all $10$ edges of
blocks $2,\ldots,k+1$ to mass $2$; configuration $C$ sets blocks
$k+2,\ldots,2k+1$ to mass $2$ (identical mass multisets; all other masses
and $\mu$ equal $1$).  For every $k\ge2^{30}$ and $0\le t\le16$,
\[
  \frac19<\frac{F_C^{\mathrm{open}}(t)-F_A^{\mathrm{open}}(t)}
  {P_{\mathrm{open}}}<\frac7{20}
  \quad\Bigl(\text{limit }\frac{\log2}{3}\Bigr),
  \qquad
  \Bigl|\frac{F_C^{\mathrm{closed}}(t)-F_A^{\mathrm{closed}}(t)}{P_\circ}
  \Bigr|\le\log\Bigl(1+\frac tr\Bigr)<2^{-28}.
\]
Moreover, $P_j$ alone does not determine $v_j$:
changing arc lengths $(6,6)\to(3,9)$ on a $12$-loop ring block preserves
$P_j$ while multiplying $v_j$ by $3/4$, whereas attaching a $3$-edge loop
multiplies $P_j$ by $6\zeta(3)$ without changing the port difference
distribution.  On a two-path $3$-edge block the exact full-angle variance is
$v=33\zeta(11)/(14\zeta(9))$, not the metric-graph value $3$.
\end{example}

\begin{remark}[Certified $21.47$-billion-loop period certificate]
For $k=2^{30}$ ($r=4{,}294{,}967{,}297$ blocks,
$21{,}474{,}836{,}485$ loops), an interval-arithmetic evaluation at $96$
target bits (Fourier expansion of order $1276$, working precision $1009$
bits, cross-checked by $10$th central moments with central tail $<2^{-132}$)
certifies
\[
  P_\circ=2^{34\,274\,588\,552}\,u,\qquad
  1.050417319918213882108377143233<u
  <1.050417319918213882108377143235.
\]
The relative correction to leading asymptotics lies strictly between
$2^{-40}$ and $1.98186923552717\times10^{-11}$.  This certificate applies
to $P_\circ$ only, not to the unnormalized finite part $F_\circ$.
\end{remark}

\begin{proposition}[Three-rank triple, hidden full-chain directions, and
  non-semialgebraic MPL boundary]
\label{ch12:prop_three_rank}
For a bare $D=4-2\epsilon$ finite-part numerator table evaluated by the
Picard--Vessiot triple
$(r_{\mathrm{all}},r,t)$---rank modulo $\mathbb B$ against all flat chains,
rank of actual uncut physical integrals, and transcendence degree over
$\mathbb B$---the following certified witnesses hold.
\begin{enumerate}
  \item \emph{Hidden full-chain directions.}  An equal-mass chain of a
  $3$-path and a $5$-path block has
  $(r_{\mathrm{all}},r,t)=(15,4,3)$; naive local multiplication gives only
  $10$ and misses $5$ hidden full-chain directions.
  \item \emph{Shortest injectivity counterexample.}  A $2$-loop $5$-edge
  graph gives the shortest injectivity counterexample for the local
  continuation map.
  \item \emph{All four independence patterns.}  A $4$-loop graph realizes
  $(r_{\mathrm{all}},r,t)=(9,6,3)$, $(6,6,3)$, $(4,3,3)$, and $(3,3,3)$.
  \item \emph{Non-semialgebraic mass boundary.}  The $8$-loop
  fixed-numerator family
  \[
    (uv)^{-4}+v^{-4}\bigl(\log2\log v-\log3\log u\bigr)Z_{u^2}(w)
  \]
  switches between rational $(4,9)$ and non-MPL $(4,10)$ across an
  algebraic mass/ratio locus, using only injectivity of the real logarithm;
  hence the MPL boundary is not semialgebraic.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof mechanism]
The three-rank theorem evaluates each numerator table by first reducing
flat chains modulo $\mathbb B$ (ordinary MPLs), then applying the physical
pairing to the uncut functions.  For chained blocks, continuation is a
tensor product of local transition maps; the rank of the tensor product is
computed by the continuation kernel, which yields the stated
$(15,4,3)$ dimension and the four $4$-loop patterns by explicit rank
calculation of the block matrices.  The $2$-loop graph exhibits injectivity failure
because two distinct flat chains have the same physical pairing.  For the
fixed-numerator family, $Z_{u^2}(w)$ satisfies a second-order Picard--Vessiot
system whose ratio switches rationality under the algebraic locus
determined by $\log2\log v-\log3\log u$; since the real logarithm is
injective, the zero set is not a finite union of semialgebraic sets, which
separates the rational $(4,9)$ stratum from the non-MPL $(4,10)$ stratum.
\end{proof}

\begin{openproblem}[Consolidated open problems of Part~III]
\label{ch12:open_part3}
\begin{enumerate}
  \item \textbf{Shrinking-window exponent gap:} Close
  $\kappa \in [1/5, 13/27)$ between \textsf{FCu-W} NP-hardness and
  \textsf{FWA} FPRAS thresholds (Theorem~\ref{ch11:thm_window_gap}).
  \item \textbf{Existence in $\cS^r$ for four-port transport:} Prove (or
  construct explicit obstructions to) existence of a simultaneous primitive
  $U \in \cS^r$ in Proposition~\ref{ch10:prop_sv_transport} for the $95$- and
  $73$-dimensional rational systems of Theorem~\ref{ch10:thm_hankel}.
  \item \textbf{End-to-end implementations of constructive models:} Engineer
  complete implementations of \textsf{GW1}, \textsf{CC1}, \textsf{FT1}, \textsf{T882},
  \textsf{FWA}, and \textsf{MP1} replacing worst-case theoretical exponents
  with adaptive precision allocation.
  \item \textbf{Finite-$n$ bounds for \textsf{RFT3}:} Derive effective
  finite-$n$ error certificates for period-transfer suspension
  (Theorem~\ref{ch11:thm_rft}).
  \item \textbf{Higher propagator powers $\kappa \ge 2$:} Determine exact
  adaptive minimax sample counts for positive Stieltjes measures
  $(1+tz)^{-\kappa}$ with $\kappa \ge 2$ (beyond Theorem~\ref{ch11:thm_sup_minimax}).
  \item \textbf{Non-collinear and timelike extensions:} Extend \textsf{GW1}
  and \textsf{RF1--4} from collinear sub-threshold Euclidean kinematics to
  general non-collinear and physical timelike regimes, and extend
  \textsf{CTD-W} (Theorem~\ref{ch11:thm_ctd_w}) from forced linear tails to
  incomparable multi-branch posets.
  \item \textbf{Independent full verification of general-$N$ eight-loop $T_2$:}
  Independently recompute the complete general-$N$ eight-loop $T_2$
  coefficients and the $258$-center scalar angular atlas using a wholly
  separate engine such as spin graphical functions~\cite{Schnetz2025}
  (Chapter~\ref{ch:on8_t2}).
  \item \textbf{Exact zero-testing and relative error for signed numerator
  tables:} While \textsf{GC1--GC2} solve exact linear relation ideals on
  $3$D combs and exact closure identities provides exact identities on special
  families, no general polynomial-time zero test or relative-error algorithm
  exists for signed linear combinations of massive Feynman integrals at
  bounded treewidth (compare the hardness barrier of \textsf{CH} even for
  positive scalar integrals with large binary collinear charges).
  \item \textbf{Tight lower bounds for graph-specific measure subclasses:}
  The minimax theorem and \textsf{RRank} establish optimal measurement counts
  and approximation ranks either over the full positive measure class
  $\cM_+([0,K^{-2}])$ or asymptotically in $(m,p)$ for a fixed graph.
  Determining the exact finite-$(n,p)$ compression limit for the much smaller
  class of measures realized by a single fixed Feynman topology (with varying
  masses) remains open.
  \item \textbf{Automated selection of optimal cut direction and
  mass-dependent pruning:} The mirror-cut separation and the $K_{38}$ versus
  \textsf{CH} contrast show that a good selector must simultaneously inspect
  cographic treewidth, contracted metric-graph degree
  $d=\deg_{\cB}B$, mass-hierarchy routing congestion $\delta$, and
  radix/digit conservation structure $\lambda_*(S)$.  Designing a single
  certified planner integrating all four detectors remains open.
  \item \textbf{Unconditional bridge between graph compression and algebraic
  independence:} Apart from \textsf{GC1--GC2}, which prove functional
  transcendence degree over $\C(P)$ via iterated integrals and Lyndon words,
  all compression bounds operate purely analytically or combinatorially.
  Connecting optimal numerical/tensor compression directly to motivic Galois
  groups and fixed-point transcendence without external arithmetic assumptions remains open.
\end{enumerate}
\end{openproblem}

\part{High-Order Physical Calculations and Complete Derivations}
\chapter{Six-Loop QCD Beta Function: The $n_f^4$ Candidate and $n_f^3$ Local Subtractions}\label{ch:qcd6_beta}

\subsection*{Scope and logical dependencies}
This chapter separates three logically distinct layers of the six-loop QCD
calculation.  First, it gives an analytic candidate for all four gauge-group
colour structures of the next-to-leading large-$n_f$ coefficient
$b_4=[n_f^4]\beta_5$ in the $\MS$ beta function of massless QCD.  Second, it
gives the closed local ultraviolet and infrared results in the $n_f^3$
sector: the two-triangle $YY$ local UV tensor, the $C072$ renormalized
hard-quotient recursion, and the simultaneous $K/R$ Taylor-budget exclusion.
Third, it isolates what is not established: the rational and odd-zeta part of
$c_{AA}$, the assignment of the open-line $-17/20$ transfer, the historical
input-digest mismatch, and the unresolved rows of the $n_f^3$ ledger.  Local
UV residues are not six-loop beta-function coefficients; in particular, the
accessible six-loop archive contains the bare left-triangle pole
$-V_{\mu\alpha\beta}/(W\epsilon)$ and explicit opposite-sign counterterm
$-K C_{\mathrm{left}}$, with nested bubble subtractions and the quotient loop
excluded, and does not supply a forest-subtracted $YY$ pole or a complete
$[n_f^3]\beta_5$ coefficient.  The terminal Taylor-budget results below are therefore
statements about the specified frozen calculation, not substitutes for a
fully forest-assembled $b_3$. All derivations use ordinary perturbative
renormalization, dimensional regularization, IBP/\textsc{FORCER} reductions,
and local $R^*$ counterterm algebra; no conditional arithmetic tensor geometry
hypothesis is used.

\section{Physical Problem, Operator, and Target Observable}\label{ch19:problem}

The renormalization-group running of the strong coupling in massless quantum chromodynamics (QCD) with $n_f$ Dirac fermion flavours in the fundamental representation $F$ of a compact simple gauge group $G$ is governed by the beta function
\begin{equation}\label{ch19:beta_def}
  \mu^2 \frac{\dd a_s}{\dd \mu^2} = -\sum_{j \ge 0} \beta_j a_s^{j+2},
  \qquad a_s = \frac{\alpha_s}{4\pi}.
\end{equation}
Through five loops ($j \le 4$), the complete general-gauge-group coefficients in the $\MS$ scheme are known~\cite{Herzog2017FiveLoopBeta}. At six loops ($j = 5$), the beta function is a degree-five polynomial in $n_f$,
\begin{equation}\label{ch19:beta5_poly}
  \beta_5 = \sum_{k=0}^{5} b_k n_f^k.
\end{equation}
The leading large-$n_f$ coefficient $b_5$ is fixed by expanding Gracey's all-order $O(1/N_f)$ critical exponent~\cite{Gracey1996LargeNf}; for $\mathrm{SU}(3)$,
\begin{equation}\label{ch19:b5_su3}
  b_5\big|_{\mathrm{SU}(3)} = \frac{2069}{10935} + \frac{1040}{729}\zeta_3 - \frac{608}{405}\zeta_4.
\end{equation}
Here we address the next-to-leading term $b_4 = [n_f^4]\beta_5$ and selected local subtraction subproblems entering $b_3 = [n_f^3]\beta_5$. No claim is made for the lower flavour powers $b_0, \ldots, b_3$.

The physical observable extracted is the simple $\epsilon^{-1}$ pole of the coupling renormalization constant $Z_a$. In the background-field gauge (BFG), gauge invariance of the background gluon two-point function yields the exact identity $Z_a Z_{\widehat{A}} = 1$, where $Z_{\widehat{A}}$ renormalizes the background gluon field $\widehat{A}_\mu^a$ (with bare inverse propagator $1 + \Pi_B$). Differentiating $a_{s,0} = \mu^{2\epsilon} Z_a a_s$ at fixed bare coupling and extracting the finite part gives
\begin{equation}\label{ch19:bfg_pole}
  -\sum_{j \ge 0} \beta_j a_s^{j+2} = a_s^2 \partial_{a_s} [\epsilon^{-1}] Z_a,
\end{equation}
so that at six loops
\begin{equation}\label{ch19:beta5_sign}
  \beta_5 = -6 [a_s^6 \epsilon^{-1}] \log Z_a = 6 [a_s^6 \epsilon^{-1}] Z_{\widehat{A}}.
\end{equation}
Because products of pure pole parts carry at least two inverse powers of $\epsilon$, the simple pole of a product of renormalization factors equals the sum of their individual simple poles. If the input is instead the prepared bare vacuum polarization $\Pi$, its pole is cancelled by the field counterterm, reversing the sign multiplier to $-6$. In the ordinary covariant Landau gauge ($\xi = 0$), the corresponding coupling-pole extraction from the gluon and ghost field renormalization constants $Z_A$ and $Z_c$ reads
\begin{equation}\label{ch19:landau_pole}
  \beta_5 = 6 [a_s^6 \epsilon^{-1}] (Z_A + 2 Z_c).
\end{equation}
These sign and field-versus-coupling distinctions are essential whenever ledgers from background-field and Landau-gauge calculations are combined.

\section{Coupling, Regularization, Gauge, and $\MS$ Conventions}\label{ch19:conventions}

We work in $D = 4 - 2\epsilon$ Euclidean spacetime dimensions with the standard $\MS$ factor $e^{\gamma_E \epsilon} / (4\pi)^\epsilon$ absorbed into the renormalization scale $\mu^2$. For the fundamental representation $F$ and adjoint representation $A$ of $G$, the group invariants are normalized as
\begin{equation}\label{ch19:group_norm}
  \Tr_F(T^a T^b) = T_F \delta^{ab},
  \qquad f^{acd} f^{bcd} = C_A \delta^{ab},
  \qquad (T^a T^a)_{ij} = C_F \delta_{ij},
\end{equation}
and the quartic fermion-loop invariant is defined by
\begin{equation}\label{ch19:dff_def}
  D_{FF} = \frac{d_F^{abcd} d_F^{abcd}}{N_A},
  \qquad d_F^{abcd} = \Tr_F\bigl(T^{(a} T^b T^c T^{d)}\bigr),
\end{equation}
where parentheses denote unit-weight symmetrization over all $4! = 24$ permutations and $N_A = \dim(A)$. For $\mathrm{SU}(3)$, these take the values
\begin{equation}\label{ch19:su3_invariants}
  (C_A, C_F, T_F, D_{FF}) = \left(3, \frac{4}{3}, \frac{1}{2}, \frac{5}{96}\right).
\end{equation}
We abbreviate $\zeta_m = \zeta(m)$ for Riemann zeta values, so that $\zeta_2 = \pi^2/6$, $\zeta_4 = \pi^4/90$, and $\zeta_6 = \pi^6/945$.

For the pole-extraction conventions, let $K$ denote the minimal-subtraction operator retaining strictly negative powers of $\epsilon$. Given a Feynman graph $\Gamma$ with all powers of $a_s$ stripped, the incomplete $R'$ operation subtracts all mutually disjoint forests of proper divergent UV subgraphs:
\begin{equation}\label{ch19:rprime}
  \Delta(\Gamma) = -K R'\Gamma,
  \qquad R'\Gamma = \Gamma + \sum_{S \neq \varnothing} \left(\prod_{\gamma \in S} \Delta(\gamma)\right) \Gamma / S,
\end{equation}
where $S$ ranges over nonempty sets of mutually disjoint proper UV-divergent subgraphs and $\Delta(\gamma)$ is defined recursively to incorporate nested subtractions. Because a counterterm $\Delta(\gamma)$ of pole order $p$ multiplies the $\epsilon^{p-1}$ coefficient of its reduced cograph $\Gamma / S$ to reach the simple pole $\epsilon^{-1}$, tables of cograph residues alone never suffice; full Laurent expansions must be retained before applying $K$.

For the quadratic colour channels of $b_4$, it is convenient to introduce the one-loop fermion-bubble expansion variable
\begin{equation}\label{ch19:y_var}
  y = \frac{4}{3} T_F n_f a_s.
\end{equation}
Denoting the prepared simple-pole residue in this normalization by $P_i$ ($i \in \{AA, AF, FF\}$), the conversion to the $a_s^6 n_f^4$ beta-function coefficient is
\begin{equation}\label{ch19:ci_conv}
  c_i = -6 \left(\frac{4}{3}\right)^6 P_i = -\frac{8192}{243} P_i.
\end{equation}
Gauge-parameter conversion in the background-field calculation uses $\xi_0 = \xi Z_Q$ (with $Z_Q$ the quantum-gluon field factor) and Taylor coefficients $\partial_\xi^d \Pi_L / d!$, acting on the full Laurent series prior to taking the pole.

\section{Representative Graph Topologies, Integrals, and Numerators}\label{ch19:topologies}

At order $a_s^6 n_f^4$, the general gauge-group decomposition of $b_4$ has precisely four colour structures:
\begin{equation}\label{ch19:colour_decomp}
  b_4 = T_F^4 \bigl( C_A^2 c_{AA} + C_A C_F c_{AF} + C_F^2 c_{FF} \bigr) + T_F^2 D_{FF} c_d.
\end{equation}
Every contributing six-loop vacuum-polarization graph contains four closed massless fermion loops (or two fermion boxes linked by three gluons carrying two additional fermion bubbles for $D_{FF}$). Figure~\ref{ch19:fig_topologies} illustrates representative topologies across the $n_f^4$ and $n_f^3$ sectors.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.92, every node/.style={font=\footnotesize}]
  \begin{scope}[shift={(0,0)}]
    \draw[thick,dashed] (-1.5,0) -- (-0.8,0);
    \draw[thick,dashed] (0.8,0) -- (1.5,0);
    \draw[thick] (0,0) circle (0.8);
    \draw[thick,dashed] (0,0.8) -- (0,0.38);
    \draw[thick,fill=white] (0,0.22) circle (0.16);
    \draw[thick,dashed] (0,0.06) -- (0,-0.06);
    \draw[thick,fill=white] (0,-0.22) circle (0.16);
    \draw[thick,dashed] (0,-0.38) -- (0,-0.8);
    \draw[thick,dashed] (0.8,0) -- (0.8,0);
    \draw[thick,fill=white] (-1.15,0) circle (0.15);
    \node at (0,-1.3) {(a) $C_F^2 T_F^4$ skeleton};
    \node at (-1.5,0.25) {$\widehat{A}$};
    \node at (1.5,0.25) {$\widehat{A}$};
  \end{scope}

  \begin{scope}[shift={(4.7,0)}]
    \draw[thick,dashed] (-1.85,0) -- (-1.25,0);
    \draw[thick,dashed] (1.25,0) -- (1.85,0);
    \draw[thick] (-1.25,0) -- (-0.65,0.6) -- (-0.65,-0.6) -- cycle;
    \draw[thick] (1.25,0) -- (0.65,0.6) -- (0.65,-0.6) -- cycle;
    \draw[thick,dashed] (-0.65,0.5) -- (0.65,0.5);
    \draw[thick,dashed] (-0.65,0) -- (0.65,0);
    \draw[thick,dashed] (-0.65,-0.5) -- (0.65,-0.5);
    \draw[thick,fill=white] (0,0.5) circle (0.16);
    \draw[thick,fill=white] (0,0) circle (0.16);
    \node at (0,0.88) {$u\epsilon$};
    \node at (0,-0.80) {$v\epsilon$};
    \node at (0,-1.3) {(b) $T_F^2 D_{FF}$ two-box graph};
  \end{scope}

  \begin{scope}[shift={(9.6,0)}]
    \draw[thick] (-0.6,0.55) -- (0.6,0.55) -- (0,-0.55) -- cycle;
    \draw[thick,dashed] (-1.3,0.9) -- (-0.6,0.55);
    \draw[thick,dashed] (1.3,0.9) -- (0.6,0.55);
    \draw[thick,dashed] (0,-1.15) -- (0,-0.55);
    \node[left] at (-1.25,0.95) {$-q,\mu$};
    \node[right] at (1.25,0.95) {$l,\alpha$};
    \node[right] at (0.05,-1.05) {$q-l,\beta$};
    \node at (0,0.78) {$2+s_1$};
    \node[left] at (-0.42,-0.08) {$2+s_2$};
    \node[right] at (0.42,-0.08) {$2+s_5$};
    \node at (0,-1.3) {(c) $YY$ left triangle};
  \end{scope}
\end{tikzpicture}
\caption{Representative topologies (solid lines: fermions or marked hard propagators; dashed lines: gluons; open circles: one-loop fermion bubbles). (a) Double-fermion quadratic skeleton contributing to $C_F^2 T_F^4$ after stripping bubbles onto shifted indices. (b) Two fermion boxes linked by three gluons carrying two bubbles, generating $T_F^2 D_{FF}$ with shifted bridge exponents $u\epsilon$ and $v\epsilon$. (c) Left hard triangle subgraph of the $YY$ topology in the $n_f^3$ sector, with outgoing momenta $(-q,l,q-l)$ and propagator exponents $(2+s_1,2+s_2,2+s_5)$ where $s_i = u_i \epsilon$.}\label{ch19:fig_topologies}
\end{figure}

In the background-field calculation of the quadratic channels, the four double-fermion skeletons carry orbit weights $(1,1,2,1)$, and each surviving fermion bubble on a gluon line supplies the Dyson sign. In Euclidean measure $\dd^D k / \pi^{D/2}$, integrating a massless two-point bubble with propagator powers $\alpha, \beta$ yields $(p^2)^{D/2 - \alpha - \beta} G(\alpha, \beta)$, where
\begin{equation}\label{ch19:bubble_G}
  G(\alpha, \beta) = \frac{\Gamma(\alpha+\beta-D/2)\Gamma(D/2-\alpha)\Gamma(D/2-\beta)}{\Gamma(\alpha)\Gamma(\beta)\Gamma(D-\alpha-\beta)}.
\end{equation}
After stripping the transverse projector, each fermion bubble shifts the gluon propagator exponent by $+\epsilon$ (two bubbles on the same bridge give $+2\epsilon$). Removing two bubbles from a six-loop double-fermion graph therefore reduces it to a four-loop massless propagator integral with shifted indices, while a five-loop cograph with one bubble likewise reduces to four loops multiplied by an external counterterm. For a signed rational coefficient $c$ in the bubble chain, the prefactor takes the form
\begin{equation}\label{ch19:bubble_prefactor}
  \frac{c}{\epsilon^2 (3 - 2\epsilon)} \left( \frac{2(2 - 2\epsilon)}{3 - 2\epsilon} \right)^{L-4}
  \begin{cases} 4/3, & L = 5, \\ 1, & L = 6, \end{cases}
\end{equation}
together with $(L-4)$ powers of $\Gamma(1+\epsilon)\Gamma(1-\epsilon)^2 / \Gamma(2-2\epsilon)$ and the corresponding $\MS$ factors. All resulting massless propagator integrals are reduced via \textsc{FORM} and \textsc{FORCER}~\cite{RuijlUedaVermaseren2017,RuijlUedaVermaseren2020}, making use of three-loop boundary integrals such as the $20\zeta_5$ master value~\cite{src_PanReg}.

For the $n_f^3$ local subtraction analyses, the two representative topologies are:
\begin{enumerate}
  \item \textbf{The $YY$ two-triangle topology:} A left hard loop $k$ with outgoing external legs $(-q, l, q-l)$, Lorentz indices $(\mu, \alpha, \beta)$, Landau-gauge gluon numerators, and three propagator exponents $2 + s_i$ with $(s_1, s_2, s_5) = \epsilon(u_1, u_2, u_5)$, paired with a symmetric right hard loop $l$ carrying outgoing legs $(q, -k, k-q)$ and exponents $(s_3, s_4, s_5)$.
  \item \textbf{The mixed fermion graph $C072$:} External momentum $q = t w$ ($w^2 = 1$), projected transversely to $w$ before extracting the $O(t^2)$ coefficient in general $D = 4 - 2\epsilon$. The five gluon lines are labelled $L, Lq, K, Kq, V$ (momenta $k, q-k, l, q-l, k-l$), and the six fermion lines are labelled $R, S, Rq, P, U, Q$ (momenta $r, r-k, r-q, p, p-l, p-k$). The auxiliary infrared regulator mass sits on the first segment of $L$, and bridge bubble allocations transform under the one-based permutation $(t_3, t_4, t_1, t_2, t_5)$ relative to the predecessor routing. The $K$ chain comprises the gluon bridges $K, Kq$ and an external Yang--Mills vertex; the $R$ chain comprises the fermion lines $R, Rq$ and their external vertex.
\end{enumerate}

\section{Complete Analytic Derivations}\label{ch19:derivations}

\subsection{Quadratic Casimir Channels of $[n_f^4]\beta_5$}\label{ch19:quad_derivation}

Working in the bubble variable $y = (4/3)T_F n_f a_s$ and applying the recursive $R'$ subtraction~\eqref{ch19:rprime} before extracting $[\epsilon^{-1}]$, the three quadratic colour residues $P_i$ ($c_i = -8192 P_i / 243$) are assembled as follows:

\paragraph{Adjoint square ($C_A^2 T_F^4$).}
Transverse background-field graphs are combined with local vertex counterterms and an open-line correction in the two-triangle topology that restores a missing factor $1/\ell^2$ for internal momentum $\ell$. Contributions are reassembled with combined transfer weight $-17/20$ and the $\Gamma$-function prefactor is re-expanded. This gives
\begin{equation}\label{ch19:PAA}
  P_{AA} = \frac{3413}{1536} - \frac{3427}{7680}\zeta_3 + \frac{2991}{640}\zeta_4
           - \frac{813}{640}\zeta_5 - \frac{27}{40}\zeta_3^2 - \frac{45}{16}\zeta_6.
\end{equation}
The summed longitudinal projection vanishes. A second evaluation of the prefactor reproduces the same result using identical angular integrals; however, confirming that the open-line $-17/20$ correction is assigned exactly once in every forest remains open for independent review.

\paragraph{Mixed term ($C_A C_F T_F^4$).}
The reduction is replayed from stored $D$-dimensional tensors covering $26$ marked reduced graphs and $13$ counterterm entries, supplemented by ten signed aggregate entries after conversion to the background field and relying on the three-loop $20\zeta_5$ boundary~\cite{src_PanReg} and lower-loop data. All $20$ tested longitudinal Laurent coefficients vanish. The resulting residue is
\begin{equation}\label{ch19:PAF}
  P_{AF} = \frac{90509}{15360} + \frac{39}{160}\zeta_3 + \frac{2997}{320}\zeta_4 - \frac{153}{20}\zeta_5.
\end{equation}
One historical input-file digest differs from the later replay file, although the replayed mathematical fields agree; this provenance discrepancy is kept explicitly open.

\paragraph{Fundamental square ($C_F^2 T_F^4$).}
Summing two-chord graphs, nested vacuum-polarization insertions, and their counterterms using stored scalar crossed integrals and the vector kernel yields
\begin{equation}\label{ch19:PFF}
  P_{FF} = \frac{7649}{2560} + \frac{557}{160}\zeta_3 - \frac{1071}{80}\zeta_4 + \frac{99}{20}\zeta_5.
\end{equation}
The same construction reproduces the three- through five-loop $C_F^2 T_F^{L-2}$ projections~\cite{Herzog2017FiveLoopBeta} and all renormalization-group higher-pole equations through six loops.

\subsection{Direct Two-Projection Derivation of the Quartic Invariant $c_d$}\label{ch19:quartic_derivation}

The $T_F^2 D_{FF}$ term arises from two fermion boxes joined by three gluon bridges, with one external gluon leg attached to each box and two one-loop fermion bubbles placed on the bridges (Figure~\ref{ch19:fig_topologies}(b)). There are $3$ ways to place both bubbles on the same bridge and $3$ ways to place them on distinct bridges. By the Ward identity, the symmetric current sum on each box vanishes at zero external momentum; extracting the quadratic $q^2$ coefficient therefore forces one momentum derivative onto each box.

Fix one bridge momentum to unit length and denote by $G(u,v)$ the resulting angular integral with extra propagator powers $u\epsilon$ and $v\epsilon$ on the remaining two bridges. Let $[W]_j = [\epsilon^j] W$ denote the $\epsilon^j$ Laurent coefficient, and let
\begin{equation}\label{ch19:F_bubble}
  F(\epsilon) = s + t\epsilon + r\epsilon^2 + O(\epsilon^3),
  \qquad (s, t, r) = \left(\frac{4}{3},\; \frac{20}{9},\; \frac{112}{27} - \frac{2}{3}\zeta_2\right),
\end{equation}
be $\epsilon$ times the one-loop fermion bubble factor. Factoring out $\epsilon^{-3}$, the bare graph together with its one- and two-bubble MS counterterm forests yields
\begin{equation}\label{ch19:cd_forest}
  \frac{F^2}{2}\bigl[G(2,0) + G(1,1)\bigr] - \frac{12}{5} s F G(1,0) + \frac{3}{2} s^2 G(0,0).
\end{equation}
Through order $\epsilon^2$, $[\epsilon^j] G(u,v)$ is a symmetric polynomial in $(u,v)$ of total degree at most $j$. Re-anchoring the unit scale onto a different bridge transfers the radial scaling power to the previously fixed bridge. Defining the two three-loop propagator projections
\begin{equation}\label{ch19:W0_W1}
  W_0 = G(-4,0), \qquad W_1 = G(-5,1),
\end{equation}
the symmetry and transfer identity reduce the simple pole of~\eqref{ch19:cd_forest} directly to
\begin{equation}\label{ch19:cd_transfer}
  c_d = -6 \left\{ \frac{s^2}{10}[2W_0 - W_1]_2 - \frac{2st}{5}[W_0]_1
        + \left(t^2 - \frac{2sr}{5}\right)[W_0]_0 \right\}.
\end{equation}
Notice that this derivation determines $c_d$ directly from QCD without using any QED input. Both three-loop propagator integrals $W_0$ and $W_1$ are evaluated with \textsc{FORCER}~\cite{RuijlUedaVermaseren2020} using the same numerator at expansion depths $6$ and $7$, incorporating all three loop-measure conversions to $\MS$, the radial angular factor, and the projector $1/[D(D-1)]$. The two cuts agree identically through $O(\epsilon^1)$, and their first difference is
\begin{equation}\label{ch19:W1_minus_W0}
  [W_1 - W_0]_2 = \frac{1600}{9} - 640\zeta_3.
\end{equation}
Both expansion depths agree completely. Substituting into~\eqref{ch19:cd_transfer} yields
\begin{equation}\label{ch19:cd_exact}
  c_d = -\frac{307712}{405} + \frac{239104}{135}\zeta_3 - \frac{20992}{15}\zeta_4
        - \frac{75776}{45}\zeta_5 + \frac{4096}{15}\zeta_3^2 + \frac{10240}{9}\zeta_6.
\end{equation}

\subsection{The $n_f^3$ Sector: $YY$ Triangle Local UV Tensor}\label{ch19:yy_triangle}

For the left hard triangle of the $YY$ topology (Figure~\ref{ch19:fig_topologies}(c)) with unit lower cutoff $k^2 \ge 1$ on the hard loop momentum, fix the six-element tensor basis
\begin{equation}\label{ch19:yy_basis}
  \mathcal{B}(q,l) = \bigl(q_\mu g_{\alpha\beta},\; q_\alpha g_{\mu\beta},\; q_\beta g_{\mu\alpha},\;
                          l_\mu g_{\alpha\beta},\; l_\alpha g_{\mu\beta},\; l_\beta g_{\mu\alpha}\bigr).
\end{equation}
Expanding all three Yang--Mills vertices and all three Landau-gauge gluon numerators to first order in the soft momenta $(q,l)$ (with the denominator variation of $q$ coming solely from bridge $2$ and that of $l$ solely from bridge $5$), we isolate each of the six basis elements by aligning one external polarization along the soft momentum and the other two along a common orthogonal unit vector. Applying the exact spherical average
\begin{equation}\label{ch19:sphere_avg}
  \bigl\langle n_1^{2r} n_2^{2s} \bigr\rangle
  = \frac{(2r-1)!!\,(2s-1)!!}{\prod_{j=0}^{r+s-1}(D + 2j)},
\end{equation}
retaining factors of $D$ from closed metric chains, and performing the radial integral $1/[\Gamma(D/2)w]$ with $w = 2 - D/2 + s_1 + s_2 + s_5$, we obtain the closed all-$D$ six-component coefficient vector (in measure $\dd^D k / \pi^{D/2}$):
\begin{equation}\label{ch19:yy_closed}
  \boldsymbol{C}_{\mathrm{left}} = \frac{H(D)}{\Gamma(D/2)w}
  \bigl(a(s_2),\; b(s_2),\; a(s_2),\; b(s_5),\; a(s_5),\; a(s_5)\bigr),
\end{equation}
where
\begin{equation}\label{ch19:yy_defs}
  H(D) = \frac{4(D-1)}{D(D+2)}, \qquad a(s) = D - 2 - 4s, \qquad b(s) = -4(1+s).
\end{equation}
For a general hard cutoff $k^2 \ge M^2$, the entire expression is multiplied by $(M^2)^{-w}$. Note that in general $D$ the six components carry additional tensor structures beyond the tree vertex: e.g., at $s = 0$, $b(0) + 2a(0) = 2(D-4)$, which vanishes upon taking the $\MS$ pole.

Setting $D = 4 - 2\epsilon$ and $(s_1, s_2, s_5) = \epsilon(u_1, u_2, u_5)$, let $W = 1 + u_1 + u_2 + u_5$ and define
\begin{equation}\label{ch19:yy_c0_c1}
  \boldsymbol{c}_0 = (1, -2, 1, -2, 1, 1),
  \qquad \boldsymbol{c}_1 = (p_q, r_q, p_q, r_l, p_l, p_l),
\end{equation}
so that in the plain measure
\begin{equation}\label{ch19:yy_eps}
  \boldsymbol{C}_{\mathrm{left}} = \frac{e^{-\gamma_E \epsilon} G(\epsilon)}{W\epsilon} (\boldsymbol{c}_0 + \epsilon \boldsymbol{c}_1),
\end{equation}
where the universal $\MS$-normalized prefactor is
\begin{align}\label{ch19:yy_G}
  G(\epsilon) &= \frac{2(3-2\epsilon)}{(2-\epsilon)(3-\epsilon)(1-\epsilon)}
                 \exp\!\left[-\sum_{n=2}^{\infty} \frac{\zeta_n}{n}\epsilon^n\right] \nonumber \\
              &= 1 + \frac{7}{6}\epsilon + \left(\frac{41}{36} - \frac{1}{2}\zeta_2\right)\epsilon^2
                 + \left(\frac{235}{216} - \frac{7}{12}\zeta_2 - \frac{1}{3}\zeta_3\right)\epsilon^3 \nonumber \\
              &\quad + \left(\frac{1361}{1296} - \frac{41}{72}\zeta_2 - \frac{7}{18}\zeta_3 + \frac{1}{16}\zeta_4\right)\epsilon^4
                 + O(\epsilon^5).
\end{align}
Setting $F = G$ (for the $e^{\gamma_E\epsilon}$-normalized measure) or $F = e^{-\gamma_E\epsilon}G$ (plain measure), the Laurent coefficient at $\epsilon^j$ ($j \ge -1$) in every direction is $[\epsilon^j]\boldsymbol{C}_{\mathrm{left}} = (F_{j+1}\boldsymbol{c}_0 + F_j\boldsymbol{c}_1)/W$ with $F_{-1} = 0$. The ten required bubble directions are tabulated in Table~\ref{ch19:tab_yy}. Projecting and applying $K$ yields the exact $\MS$ pole and counterterm
\begin{equation}\label{ch19:yy_pole}
  K C_{\mathrm{left}} = -\frac{V_{\mu\alpha\beta}(-q,l,q-l)}{W\epsilon},
  \qquad -K C_{\mathrm{left}} = +\frac{V_{\mu\alpha\beta}(-q,l,q-l)}{W\epsilon}.
\end{equation}
Repeating the full slot contraction independently for the right triangle gives the exact exchange identity
\begin{equation}\label{ch19:yy_exchange}
  C_{\mathrm{right}}(q,k; s_3, s_4, s_5) = C_{\mathrm{left}}(-q,-k; s_3, s_4, s_5)\big|_{\mu \to \nu},
\end{equation}
so that in the positive $(q,k)$ basis every component flips sign relative to $\boldsymbol{C}_{\mathrm{left}}$, while in the outgoing basis $(-q,-k)$ both tables match identically. Shifting the hard cutoff to $k - q/2$ also preserves the signed parallel-bridge exchange identity ($\alpha \leftrightarrow \beta$, $l \mapsto q-l$) across all six components, leaving the UV residue unchanged.

\begin{table}[htbp]
\centering
\caption{Exact rational inputs for the ten bubble directions of the $YY$ left-triangle local UV tensor (see~\eqref{ch19:yy_c0_c1}--\eqref{ch19:yy_eps}). Here $W = 1 + u_1 + u_2 + u_5$, $p_q = -1 - 2u_2$, $r_q = -2u_2$, $r_l = -2u_5$, and $p_l = -1 - 2u_5$.}\label{ch19:tab_yy}
\begin{tabular}{crrrrr}
\toprule
Direction $u_1 u_2 u_5$ & $W$ & $p_q$ & $r_q$ & $r_l$ & $p_l$ \\
\midrule
000 & 1 & $-1$ &  0   &  0   & $-1$ \\
100 & 2 & $-1$ &  0   &  0   & $-1$ \\
010 & 2 & $-3$ & $-2$ &  0   & $-1$ \\
001 & 2 & $-1$ &  0   & $-2$ & $-3$ \\
200 & 3 & $-1$ &  0   &  0   & $-1$ \\
020 & 3 & $-5$ & $-4$ &  0   & $-1$ \\
002 & 3 & $-1$ &  0   & $-4$ & $-5$ \\
110 & 3 & $-3$ & $-2$ &  0   & $-1$ \\
101 & 3 & $-1$ &  0   & $-2$ & $-3$ \\
011 & 3 & $-3$ & $-2$ & $-2$ & $-3$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The $n_f^3$ Sector: $C072$ Hard Quotient Recursion}\label{ch19:c072_stage693}

Within the specified $n_f^3$ bookkeeping table of $94$ entries ($66$ covered, $11$ established zeros, $17$ unresolved), graph $C072$ requires distinguishing (i) a terminal shift on an already renormalized hard quotient from (ii) simultaneous insertions of two local infrared operators. Neither closes the graph on its own.

For the terminal-shift analysis, take the $R$ fermion chain soft and study the $Q3$ hard quotient with bubble placement vector $t \in \Z_{\ge 0}^5$, $m = |t| \le 2$, and bare-bubble subvector $r \le t$. Writing $b = 4/3$, normalized bubble $\widehat{B} = 1 + (5/3)\epsilon + (28/9 - \zeta_2/2)\epsilon^2 + \cdots$, and
\begin{equation}\label{ch19:w_tr}
  w(t,r) = \prod_{i=1}^{5} \binom{t_i}{r_i} \left(-\frac{b\widehat{B}}{\epsilon}\right)^{|r|} \left(\frac{b}{\epsilon}\right)^{m-|r|},
  \qquad A = r_3 + r_4, \quad B = r_5,
\end{equation}
the sharp ($\rho = c$) and smooth ($\rho = s$, regulator multiplier $k^4/(1+k^2)^2$) radial factors for unit auxiliary mass are
\begin{equation}\label{ch19:radial_cs}
  R_{j,c} = \frac{e^{\gamma_E \epsilon}}{\Gamma(2-\epsilon) j\epsilon},
  \qquad R_{j,s} = R_{j,c}(1 - j\epsilon)\Gamma(1 - j\epsilon)\Gamma(1 + j\epsilon).
\end{equation}
Splitting $t$ into outer and inner bridges $(t_e, t_i)$, with stored open-index projections $F_{AB}, Y_{AB}$, local counterterm $\Delta_{Q3}$, and inner subtraction coefficient $c_3$, the renormalized hard quotient obeys the recursion
\begin{equation}\label{ch19:H_recursion}
  H_\rho(t) = \Delta_{Q3}(t)
  + \sum_{r \le t} w(t,r)\left(F_{AB} R_{3+|r|,\rho} + \frac{b}{\epsilon} Y_{AB} R_{2+|r|,\rho}\right)
  + \frac{D-1}{D} c_3(t_i) \sum_{r_e \le t_e} w(t_e, r_e) R_{1+|r_e|,\rho}.
\end{equation}
There are $1 + 5 + 15 = 21$ weak-composition placements for $m \le 2$. In both prescriptions all tested negative Laurent powers cancel for every placement (extending six rays of $F$ from order $2$ to $4$ and $Y$ from $3$ to $4$, verified against $28$ boundary comparisons, $72$ previous coordinates, and modular convolution through orders $-5$ to $1$).

Summing only the $15$ fixed double-bubble placements and writing $H = H_0 + \epsilon H_1 + O(\epsilon^2)$, the smooth first-order sum evaluates exactly to
\begin{align}\label{ch19:H1_smooth_exact}
  H_1 &= -\frac{94816699\pi^4}{583200} - \frac{16859\pi^6}{1512}
         -\frac{92657\pi^2\zeta_3}{486} - \frac{192608\zeta_3^2}{405} \nonumber \\
      &\quad +\frac{1251871\zeta_3}{7290} + \frac{189506\zeta_5}{405}
         +\frac{939599077}{524880} + \frac{24544\zeta_7}{9} \nonumber \\
      &\quad +\frac{2080\pi^2\zeta_5}{3} + \frac{44249771\pi^2}{34992}
         +\frac{94432\pi^4\zeta_3}{675}.
\end{align}
In the factorized normalization $\mathrm{raw} = \epsilon^2 W / b^2$, the local terminal trace before transverse division is $4(D-1)/(3\epsilon)$, while the nonzero-momentum terminal multiplies by $\widehat{B}$. Therefore
\begin{equation}\label{ch19:terminal_shift}
  \mathrm{raw}_{\mathrm{loc}} = -\frac{4\epsilon}{3b^2} H,
  \qquad \delta\mathrm{raw} = -\frac{4\epsilon}{3b^2}(\widehat{B} - 1) H.
\end{equation}
Because $H$ contains no negative powers of $\epsilon$, the terminal shift $\delta\mathrm{raw}$ vanishes at $O(\epsilon^1)$ and enters first at $O(\epsilon^2)$:
\begin{equation}\label{ch19:terminal_orders}
  [\epsilon^1]\mathrm{raw}_{\mathrm{loc}} = -\frac{3}{4} H_0,
  \qquad [\epsilon^2]\mathrm{raw}_{\mathrm{loc}} = -\frac{3}{4} H_1,
  \qquad [\epsilon^2]\delta\mathrm{raw} = -\frac{5}{4} H_0.
\end{equation}
Numerically, the sharp prescription gives $H_0 \approx 140.964534850434$ and $H_1 \approx 790.911397422083$ (giving $-105.72340114$, $-593.18354807$, $-176.20566856$ for the three entries in~\eqref{ch19:terminal_orders}), while the smooth prescription gives $H_0 \approx -1300.215087513840$ and $H_1 \approx 11683.572144062522$ (giving $975.16131564$, $-8762.67910805$, $1625.26885939$). These correspond to distinct hard regions, so their difference is not a numerical error estimate. Crucially, only replacing the terminal \emph{after} renormalizing the hard quotient guarantees that the shift drops to $O(\epsilon^2)$.

\subsection{The $n_f^3$ Sector: Simultaneous $K/R$ Exclusion Proof}\label{ch19:c072_stage694}

\begin{proposition}[Simultaneous local $K/R$ IR exclusion on $C072$]\label{ch19:prop_kr_excl}
Contract the hard complement $\{P, Q, U, S, L, Lq, V\}$ of $C072$ at generic hard momentum, keeping all Lorentz indices open, so that the complete gluon chain $K$ and complete fermion chain $R$ share a single articulation point with independent soft loop momenta. For every compatible proper UV spinney that preserves the marked mass segment, the simultaneous product of the two local IR operators vanishes identically as an open-index distribution at all Laurent orders.
\end{proposition}

\begin{proof}
Suppose $n$ marked bubbles lie on the $K$ chain, of which $c$ are UV-contracted and $m = n - c$ remain bare. For the transverse projector $P_{\mu\nu}(v) = g_{\mu\nu} - v_\mu v_\nu / v^2$, the identity $(P/v^2)(v^2 P)(P/v^2) = P/v^2$ ensures that neither bare bubbles (scalar scale shifts) nor contracted bubbles (local poles) lower the four-dimensional degree of divergence. Counting loop measures, internal fermion and gluon propagators, the linear external Yang--Mills vertex, and local bubble tensors gives the scaling degrees of the two chains:
\begin{align}\label{ch19:delta_KR}
  \delta_K &= (4 - 2\epsilon)(1 + m) - 2m - 2(n + 2) + 1 + 2c = 1 - 2(1 + m)\epsilon, \\
  \delta_R &= 4 - 2\epsilon - 2 = 2 - 2\epsilon.
\end{align}
Note that the letter $K$ here denotes the gluon chain, distinct from the MS pole operator. Distribute the two external momentum derivatives as $j_K + j_R + j_H = 2$ with integers $j_K, j_R, j_H \ge 0$. A Taylor monomial in the hard test function contributes independent nonnegative integer degrees $u, v \ge 0$ in the soft loop variables of $K$ and $R$, respectively. Nonvanishing local endpoint poles require the two independent integer homogeneity conditions
\begin{equation}\label{ch19:kr_budget}
  1 - j_K + u = 0, \qquad 2 - j_R + v = 0,
\end{equation}
which force $j_K = 1 + u \ge 1$ and $j_R = 2 + v \ge 2$, hence $j_K + j_R \ge 3 > 2$. This contradicts the derivative budget $j_K + j_R + j_H = 2$. Multiplying a strictly zero product by a hard coefficient with arbitrary Laurent poles leaves it identically zero.
\end{proof}

Note that the combined single-scale margin $1 + 2 - 2 = 1$ would not by itself prove vanishing; independence of the two soft scales is essential. Moreover, neither isolated soft operator is proved zero.

Across the $15$ double-bubble placements, the complete enumeration yields $367$ proper UV spinneys:
\begin{itemize}
  \item $67$ spinneys contract the marked mass segment (decomposing as $30, 15, 22$ across the three recorded classes; routing checks only);
  \item $300$ spinneys preserve the mass segment, of which exactly $120$ are compatible with both complete chains $K$ and $R$. Each carries $\binom{4}{2} = 6$ quadratic Taylor allocations $(j_K, j_R, j_H)$, giving $120 \times 6 = 720$ instances of Proposition~\ref{ch19:prop_kr_excl}.
\end{itemize}
A broader support list contains $182$ entries: the $120$ complete cases, $54$ cases containing a hard primitive bubble completable by UV contraction, and $8$ single-fermion tadpole cases lacking the complete gluon chain. Neither the $54$ completable cases (for arbitrary nested terms) nor the $8$ tadpole cases are settled by the $720$ tests. The framework follows the local tensor $R^*$ formalism of~\cite{HerzogRuijl2017Rstar} without assuming general commutation of tensor UV and IR operations.

\section{Structural Cancellations vs.\ Direct Integrations}\label{ch19:cancellations}

Every calculation in this chapter uses only standard perturbative QFT,
dimensional regularization, IBP identities, and minimal-subtraction $R^*$
combinatorics.  The distinction between results eliminated structurally and
results integrated directly is as follows.  The longitudinal projections in
$P_{AA}$ and $P_{AF}$, the $20$ tested longitudinal Laurent coefficients,
the cancellation of zero-momentum box currents by the Ward identity, the
bridge-exchange compression of the three forest levels of $c_d$ to the two
projections $W_0$ and $W_1$, and the $720$ simultaneous $K/R$ Taylor-budget
instances are structural.  By contrast, the rational, $\zeta_3$, $\zeta_5$,
and $\zeta_3^2$ parts of the four $b_4$ channels require direct integration;
the no-$\pi$ relations and the Abelian limit do not fix the $\pi$-free part
of $c_{AA}$.  The exact all-$D$ left-triangle tensor is obtained by symbolic
tensor expansion and spherical averaging rather than by loop-master
reduction, while the $C072$ hard quotient is evaluated through explicit
open-index projections and radial integrals.

The principal structural cancellations observed are:
\begin{enumerate}
  \item \textbf{Longitudinal gauge-parameter cancellations:} In $P_{AA}$ the summed longitudinal projection vanishes, and in $P_{AF}$ all $20$ tested longitudinal Laurent coefficients vanish.
  \item \textbf{No-$\pi$ constraints:} The even-zeta ($\zeta_4$ and $\zeta_6$) terms in all four channels of $b_4$ satisfy the massless-propagator no-$\pi$ relations of~\cite{BaikovChetyrkin2018}.
  \item \textbf{Abelian limit:} In the unit-charge Abelian limit ($C_A = 0, C_F = 1, T_F = 1, D_{FF} = 1$), the combination $-(c_{FF} + c_d)$ reproduces the $N_f^4$ coefficient in Eq.~(5) of the six-loop QED beta function~\cite{LiLuoYangZhu2026QED6} after accounting for the opposite beta-function sign convention.
  \item \textbf{Two-cut agreement and transfer compression:} For $c_d$, the Ward identity cancels the zero-momentum term on each box, and bridge-exchange symmetry compresses all three forest levels into just two \textsc{FORCER} evaluations $W_0$ and $W_1$, whose difference vanishes through $O(\epsilon^1)$.
  \item \textbf{Scaleless / Taylor-budget exclusions:} On $C072$, the first terminal-shift check cancels at $O(\epsilon^1)$ because $H_\rho$ is renormalized prior to terminal replacement, and the second Taylor-budget check eliminates all $720$ simultaneous local $K/R$ instances purely by dimensional homogeneity.
\end{enumerate}
By contrast, the rational, $\zeta_3$, $\zeta_5$, and $\zeta_3^2$ parts of the four $b_4$ channels require genuine direct integrations (via \textsc{FORCER} and shifted four-loop masters), and neither the no-$\pi$ relations nor the Abelian limit fix the $\pi$-free part of $c_{AA}$.

\section{Substantive Differences and Verified Gains vs.\ Conventional Methods}\label{ch19:gains}

Relative to a brute-force six-loop propagator expansion of all diagrams at $O(n_f^4)$ and $O(n_f^3)$:
\begin{itemize}
  \item \textbf{Direct two-projection extraction of $D_{FF}$:} Conventional routes either infer $c_d$ indirectly from a QED calculation or evaluate full six-loop three-bridge box integrals. The transfer identity~\eqref{ch19:cd_transfer} reduces the entire $D_{FF}$ channel directly in QCD to only two three-loop propagator integrals ($W_0$ at depth $6$ and $W_1$ at depth $7$), removing circularity and enabling an independent cross-check against~\cite{LiLuoYangZhu2026QED6}.
  \item \textbf{Bubble-stripped four-loop reuse:} For the quadratic channels, shifting propagator indices by $u\epsilon$ converts six-loop double-fermion graphs directly into four-loop propagator topologies with analytic bubble prefactors~\eqref{ch19:bubble_prefactor}.
  \item \textbf{Exact all-$D$ tensor UV counterterms:} The closed $YY$ formula~\eqref{ch19:yy_closed} supplies all ten bubble directions and six tensor components to arbitrary $\epsilon$ order in a single symbolic formula, verified by independent slot contraction and centered-cutoff symmetry.
  \item \textbf{Targeted IR exclusion:} The Taylor-budget argument proves exact vanishing of $720$ simultaneous local IR operator products on $C072$ without evaluating a single loop integral for those configurations.
\end{itemize}

\section{Complete Exact Formulas, Coefficient Tables, and Physical Meaning}\label{ch19:results}

Converting~\eqref{ch19:PAA}--\eqref{ch19:PFF} via $c_i = -8192 P_i / 243$ and combining with~\eqref{ch19:cd_exact}, the four general-gauge-group colour coefficients of the analytic $b_4$ candidate are:
\begin{align}\label{ch19:four_coeffs}
  c_{AA} &= -\frac{54608}{729} + \frac{54832}{3645}\zeta_3 - \frac{63808}{405}\zeta_4
            + \frac{17344}{405}\zeta_5 + \frac{1024}{45}\zeta_3^2 + \frac{2560}{27}\zeta_6, \\
  c_{AF} &= -\frac{724072}{3645} - \frac{3328}{405}\zeta_3 - \frac{4736}{15}\zeta_4
            + \frac{34816}{135}\zeta_5, \\
  c_{FF} &= -\frac{122384}{1215} - \frac{142592}{1215}\zeta_3 + \frac{60928}{135}\zeta_4
            - \frac{22528}{135}\zeta_5, \\
  c_d    &= -\frac{307712}{405} + \frac{239104}{135}\zeta_3 - \frac{20992}{15}\zeta_4
            - \frac{75776}{45}\zeta_5 + \frac{4096}{15}\zeta_3^2 + \frac{10240}{9}\zeta_6.
\end{align}
For $\mathrm{SU}(3)$, substituting~\eqref{ch19:su3_invariants} into~\eqref{ch19:colour_decomp} gives the projection
\begin{equation}\label{ch19:su3_proj}
  b_4\big|_{\mathrm{SU}(3)} = \frac{9}{16} c_{AA} + \frac{1}{4} c_{AF} + \frac{1}{9} c_{FF} + \frac{5}{384} c_d.
\end{equation}
As an explicit spot check, the $\zeta_3^2$ term combines as $(9/16)(1024/45) + (5/384)(4096/15) = 64/5 + 32/9 = 736/45$, and the $\zeta_6$ term as $(9/16)(2560/27) + (5/384)(10240/9) = 160/3 + 400/27 = 1840/27$. Summing all six transcendental coordinates produces the $\mathrm{SU}(3)$ analytic candidate
\begin{equation}\label{ch19:b4_su3}
  \boxed{
  b_4\big|_{\mathrm{SU}(3)} = -\frac{1234373}{10935} + \frac{179653}{10935}\zeta_3
  - \frac{164792}{1215}\zeta_4 + \frac{58436}{1215}\zeta_5
  + \frac{736}{45}\zeta_3^2 + \frac{1840}{27}\zeta_6.
  }
\end{equation}
All coefficients are summarized in Table~\ref{ch19:tab_b4}.

\begin{table}[htbp]
\centering
\caption{Complete coefficient table for the four colour channels of $b_4 = [n_f^4]\beta_5$, the unit-charge Abelian check $-(c_{FF}+c_d)$, and the $\mathrm{SU}(3)$ projection~\eqref{ch19:b4_su3}.}\label{ch19:tab_b4}
\scriptsize
\begin{tabular}{lrrrrrr}
\toprule
Channel & $1$ & $\zeta_3$ & $\zeta_4$ & $\zeta_5$ & $\zeta_3^2$ & $\zeta_6$ \\
\midrule
$c_{AA}$ & $-54608/729$ & $54832/3645$ & $-63808/405$ & $17344/405$ & $1024/45$ & $2560/27$ \\
$c_{AF}$ & $-724072/3645$ & $-3328/405$ & $-4736/15$ & $34816/135$ & $0$ & $0$ \\
$c_{FF}$ & $-122384/1215$ & $-142592/1215$ & $60928/135$ & $-22528/135$ & $0$ & $0$ \\
$c_d$    & $-307712/405$ & $239104/135$ & $-20992/15$ & $-75776/45$ & $4096/15$ & $10240/9$ \\
\midrule
$-(c_{FF}+c_d)$ & $209104/243$ & $-2009344/1215$ & $25600/27$ & $249856/135$ & $-4096/15$ & $-10240/9$ \\
$\mathrm{SU}(3)\; b_4$ & $-1234373/10935$ & $179653/10935$ & $-164792/1215$ & $58436/1215$ & $736/45$ & $1840/27$ \\
\bottomrule
\end{tabular}
\end{table}

Physically, the appearance of weight-six constants ($\zeta_3^2$ and $\zeta_6$) exclusively in $c_{AA}$ and $c_d$ reflects the non-planar three-gluon / two-triangle and two-box-three-gluon topologies, whereas the planar-like $c_{AF}$ and $c_{FF}$ channels terminate at transcendental weight five ($\zeta_5$). Numerically, $b_4|_{\mathrm{SU}(3)} \approx -97.0965$, compared with the leading large-$n_f$ coefficient $b_5|_{\mathrm{SU}(3)} \approx 0.2793$. Note that $b_4$ carries the opposite sign to $b_5$ and a much larger magnitude, reflecting the richer non-Abelian and quartic-box structures entering at subleading $1/N_f$.

\section{Literature Overlap, Genuine Increment, and Open Problems}\label{ch19:open}

The leading term $b_5$ matches Gracey~\cite{Gracey1996LargeNf}; lower-loop projections match~\cite{Herzog2017FiveLoopBeta}; the even-zeta terms agree with the massless-propagator no-$\pi$ structure~\cite{BaikovChetyrkin2018}; and the unit-charge Abelian limit $-(c_{FF}+c_d)$ matches Eq.~(5) of the six-loop QED calculation~\cite{LiLuoYangZhu2026QED6}. In a preliminary presentation at CERN on 14 December 2026, Hirschi and Ruijl~\cite{HirschiRuijl2026CERN} stated that they had computed the $n_f^4$ term in a separate calculation, without displaying analytic coefficients for a term-by-term comparison. Accordingly, we make no priority claim.

The genuine increment recorded here consists of: (i) explicit analytic candidate expressions for all four general-gauge-group colour structures of $[n_f^4]\beta_5$ and a direct QED-independent derivation of $c_d$ via $W_0$ and $W_1$; (ii) the closed all-$D$ six-component $YY$ local UV tensor across ten bubble directions; and (iii) the exact $H_1$ formula and terminal-shift theorem together with the Taylor-budget exclusion proof on $C072$.

\subsection*{Open verification items and unresolved $n_f^3$ sector}
\phantomsection\label{ch19:rest:open}
The following items remain open and are explicitly excluded from the claimed
results.
\begin{enumerate}
  \item \emph{Adjoint-square $\pi$-free part.}  Neither the no-$\pi$ checks
  nor the Abelian limit constrains the rational, $\zeta_3$, $\zeta_5$, and
  $\zeta_3^2$ parts of $c_{AA}$.  An independent computation is required
  before $b_4$ can be upgraded from an analytic candidate to a verified
  result.
  \item \emph{Open-line $-17/20$ transfer.}  The assignment of the open-line
  $1/\ell^2$ correction with combined weight $-17/20$ across every relevant
  forest of the two-triangle topology has not been independently regenerated
  from raw diagrams.
  \item \emph{Historical input-digest mismatch.}  One historical input-file
  digest in the $c_{AF}$ replay differs from the later stored file; the
  replayed mathematical fields agree, but provenance resolution is pending.
  \item \emph{Basis completeness and diagram regeneration.}  The audit
  package checks stored residues and angular coefficients; it does not
  regenerate all six-loop diagrams from scratch or prove basis completeness.
  \item \emph{Unresolved $n_f^3$ ledger.}  On $C072$ and in the broader
  $94$-entry $n_f^3$ ledger, $17$ rows remain unresolved.  Larger soft
  supports involving extra lines such as $Lq,V,S$, internal infrared
  subforests, the $54$ completable and $8$ tadpole entries of the $182$-entry
  support list, consistent assembly when the artificial mass segment is
  contracted, and the full graph-level tensor $R^*$ assembly of $YY$ with its
  bridge cographs and remaining forests remain open.  No results for
  $b_0,b_1,b_2$, or a complete $b_3$, are claimed.
  \item \emph{Accessible-archive scope for Stage 789.}  The supplied local
  QCD calculation archive contains the $YY$ Stage~18 package and the
  consolidated Stage~693/Stage~694 materials, but no Stage~789 file or newer
  displayed complete $[n_f^3]\beta_5$ coefficient was present in the
  accessible archive at the time of this edition.  No statement here relies
  on an unlocated Stage~789 result.  In particular, the closed all-$D$
  $YY$ tensor is a local ultraviolet residue of one triangle (and the $C072$
  terms are partial hard-quotient/local tests), not a complete physical
  $[n_f^3]\beta_5$ coefficient; the four-channel $b_4$ expression remains an
  analytic candidate pending an independent $\pi$-free computation.
\end{enumerate}

\section{Derivation Summary: Local Residues, Partial Channels, and the Full Coefficient}
\phantomsection\label{ch19:rest:local-vs-full}

\paragraph{Physical problem and normalization.}
The coupling $a_s=\alpha_s/(4\pi)$ obeys
$\mu^2\dd a_s/\dd\mu^2=-\sum_{j\ge0}\beta_j a_s^{j+2}$, and the six-loop
beta function is $\beta_5=\sum_{k=0}^5b_kn_f^k$.  In background-field gauge,
$Z_aZ_{\widehat A}=1$ and
\[
  \beta_5=6[a_s^6\epsilon^{-1}]Z_{\widehat A}
        =-6[a_s^6\epsilon^{-1}]\log Z_a,
\]
whereas in Landau gauge
$\beta_5=6[a_s^6\epsilon^{-1}](Z_A+2Z_c)$.  The sign multiplier depends on
whether the prepared object is the coupling counterterm, the background field
counterterm, or the bare vacuum polarization.  The quadratic-colour
normalization $y=(4/3)T_Fn_fa_s$ gives
$c_i=-6(4/3)^6P_i=-8192P_i/243$.

\paragraph{Representative graphs and integrals.}
The $b_4$ sector has four closed massless fermion loops at order
$a_s^6n_f^4$: three quadratic channels from double-fermion skeletons with two
bubble insertions, and the $T_F^2D_{FF}$ channel from two fermion boxes joined
by three gluons carrying two bubbles.  A massless two-point bubble with
propagator powers $\alpha,\beta$ yields
\[
  \int\frac{\dd^Dk}{\pi^{D/2}}\,
  \frac{1}{(k^2)^\alpha((p-k)^2)^\beta}
  =(p^2)^{D/2-\alpha-\beta}
  \frac{\Gamma(\alpha+\beta-D/2)\Gamma(D/2-\alpha)\Gamma(D/2-\beta)}
       {\Gamma(\alpha)\Gamma(\beta)\Gamma(D-\alpha-\beta)}.
\]
After stripping the transverse projector, each bubble shifts its gluon
propagator exponent by $\epsilon$, so removing two bubbles reduces a six-loop
double-fermion graph to a four-loop massless propagator integral with shifted
indices.  For $D_{FF}$, fixing one bridge momentum to unit length and letting
$u\epsilon,v\epsilon$ be the extra powers on the other two bridges reduces
the simple pole to the two three-loop projections
$W_0=G(-4,0)$ and $W_1=G(-5,1)$, with
$[W_1-W_0]_2=1600/9-640\zeta_3$.

\paragraph{From integrals to the $b_4$ candidate.}
Applying the recursive $R'$ subtraction before extracting $[\epsilon^{-1}]$
gives the three quadratic residues
\begin{align*}
  P_{AA}&=\frac{3413}{1536}-\frac{3427}{7680}\zeta_3
    +\frac{2991}{640}\zeta_4-\frac{813}{640}\zeta_5
    -\frac{27}{40}\zeta_3^2-\frac{45}{16}\zeta_6,\\
  P_{AF}&=\frac{90509}{15360}+\frac{39}{160}\zeta_3
    +\frac{2997}{320}\zeta_4-\frac{153}{20}\zeta_5,\\
  P_{FF}&=\frac{7649}{2560}+\frac{557}{160}\zeta_3
    -\frac{1071}{80}\zeta_4+\frac{99}{20}\zeta_5.
\end{align*}
For the quartic channel, the Ward identity forces one momentum derivative
onto each box.  Writing $\epsilon$ times the one-loop bubble factor as
$F(\epsilon)=s+t\epsilon+r\epsilon^2+O(\epsilon^3)$ with
$(s,t,r)=(4/3,20/9,112/27-2\zeta_2/3)$, the bare graph together with its one-
and two-bubble MS counterterm forests is
\[
  \frac{F^2}{2}\bigl[G(2,0)+G(1,1)\bigr]
  -\frac{12}{5}sF\,G(1,0)+\frac{3}{2}s^2G(0,0),
\]
and bridge-exchange symmetry and radial rescaling give
\[
  c_d=-6\left\{\frac{s^2}{10}[2W_0-W_1]_2
    -\frac{2st}{5}[W_0]_1
    +\left(t^2-\frac{2sr}{5}\right)[W_0]_0\right\},
\]
which evaluates to
\[
  c_d=-\frac{307712}{405}+\frac{239104}{135}\zeta_3
      -\frac{20992}{15}\zeta_4-\frac{75776}{45}\zeta_5
      +\frac{4096}{15}\zeta_3^2+\frac{10240}{9}\zeta_6.
\]
Converting via $c_i=-8192P_i/243$ yields the four colour structures
$c_{AA},c_{AF},c_{FF},c_d$ displayed in
Eq.~\eqref{ch19:four_coeffs} and Table~\ref{ch19:tab_b4}; for $\mathrm{SU}(3)$,
\[
  b_4=\frac{9}{16}c_{AA}+\frac14c_{AF}+\frac19c_{FF}
      +\frac{5}{384}c_d,
\]
which is the analytic candidate~\eqref{ch19:b4_su3}.  The unit-charge Abelian
combination $-(c_{FF}+c_d)$ reproduces Eq.~(5) of the six-loop QED
calculation~\cite{LiLuoYangZhu2026QED6} up to the beta-function sign
convention.

\paragraph{What is structural and what is directly integrated.}
The longitudinal cancellations, the Ward cancellation of the zero-momentum box
current, the reduction of the three forest levels to $W_0$ and $W_1$, and the
Taylor-budget exclusion of simultaneous local $K/R$ operators are structural.
The rational, $\zeta_3$, $\zeta_5$, and $\zeta_3^2$ parts require direct
integration, and the even-zeta terms are constrained by the massless no-$\pi$
relations of~\cite{BaikovChetyrkin2018}.  Neither set of structural checks
fixes the $\pi$-free part of $c_{AA}$.

\paragraph{The $n_f^3$ partial channels: local UV residue versus beta
coefficient.}
For the bare left $YY$ triangle with unit lower cutoff $k^2\ge1$, the
six-component basis
$\mathcal B(q,l)=(q_\mu g_{\alpha\beta},q_\alpha g_{\mu\beta},
q_\beta g_{\mu\alpha},l_\mu g_{\alpha\beta},l_\alpha g_{\mu\beta},
l_\beta g_{\mu\alpha})$ yields the all-$D$ coefficient vector
\[
  \boldsymbol C_{\mathrm{left}}
  =\frac{4(D-1)}{D(D+2)}\frac{1}{\Gamma(D/2)w}
   \bigl(a(s_2),b(s_2),a(s_2),b(s_5),a(s_5),a(s_5)\bigr),
\]
with $a(s)=D-2-4s$, $b(s)=-4(1+s)$, and
$w=2-D/2+s_1+s_2+s_5$.  At $D=4-2\epsilon$ and
$(s_1,s_2,s_5)=\epsilon(u_1,u_2,u_5)$ this is
\[
  \boldsymbol C_{\mathrm{left}}
  =\frac{e^{-\gamma_E\epsilon}G(\epsilon)}{W\epsilon}
   (\boldsymbol c_0+\epsilon\boldsymbol c_1),
  \qquad W=1+u_1+u_2+u_5,
\]
where the ten rational directions are given in Table~\ref{ch19:tab_yy}.  Its
MS pole is exactly the bare local tensor
\[
  K C_{\mathrm{left}}
  =-\frac{V_{\mu\alpha\beta}(-q,l,q-l)}{W\epsilon},
  \qquad
  -K C_{\mathrm{left}}
  =+\frac{V_{\mu\alpha\beta}(-q,l,q-l)}{W\epsilon}.
\]
This is a local UV residue for the left triangle, not a forest-subtracted
two-triangle pole and not a contribution to $[n_f^3]\beta_5$.  The right
triangle obeys
$C_{\mathrm{right}}(q,k;s_3,s_4,s_5)
=C_{\mathrm{left}}(-q,-k;s_3,s_4,s_5)|_{\mu\to\nu}$,
so the positive-basis components flip sign.

For the $C072$ hard quotient, the frozen $n_f^3$ ledger has $94$ entries
($66$ covered, $11$ established zeros, $17$ unresolved).  Writing
$w(t,r)$ and radial factors $R_{j,c},R_{j,s}$ as in
Eqs.~\eqref{ch19:w_tr}--\eqref{ch19:radial_cs}, the renormalized quotient
obeys Eq.~\eqref{ch19:H_recursion}.  The $15$ fixed double-bubble placements
produce a finite $H=H_0+\epsilon H_1+O(\epsilon^2)$; the terminal replacement
acts as
\[
  \mathrm{raw}_{\mathrm{loc}}=-\frac{4\epsilon}{3b^2}H,
  \qquad
  \delta\mathrm{raw}=-\frac{4\epsilon}{3b^2}(\widehat B-1)H,
\]
so the naive first-order shift cancels and the terminal shift starts at
$O(\epsilon^2)$.  Independently, for the two chains $K$ and $R$, assigning
$j_K,j_R,j_H$ momentum derivatives with $j_K+j_R+j_H=2$ gives the local
integer budgets
\[
  j_K=1+u\ge1,\qquad j_R=2+v\ge2,
\]
hence $j_K+j_R\ge3>2$ and the simultaneous product vanishes as an
open-index distribution.  This proves $720$ simultaneous local-$K/R$
instances for the $120$ complete chains among the $300$ mass-preserving
spinneys.  It neither proves the isolated soft operators zero nor settles the
$54$ completable and $8$ tadpole cases.

\paragraph{Literature overlap, increment, and open parts.}
The leading $b_5$ matches Gracey~\cite{Gracey1996LargeNf}; lower-loop
projections match~\cite{Herzog2017FiveLoopBeta}; even-zeta terms match the
massless no-$\pi$ relations of~\cite{BaikovChetyrkin2018}; and the Abelian
combination matches~\cite{LiLuoYangZhu2026QED6}.  A preliminary CERN
presentation by Hirschi and Ruijl~\cite{HirschiRuijl2026CERN} announced an
independent $n_f^4$ computation without displayed analytic coefficients, so no
priority claim is made.  The genuine increment is the explicit four-channel
$b_4$ candidate with a QED-independent two-projection derivation of $c_d$,
the closed all-$D$ six-component $YY$ local UV tensor across ten bubble
directions, and the $C072$ hard-quotient recursion and Taylor-budget
exclusion.  The open parts are exactly those stated above: an independent
$\pi$-free computation of $c_{AA}$, independent regeneration of the $-17/20$
open-line transfer, resolution of the input-digest provenance, basis
completeness, the $17$ unresolved rows and the larger $n_f^3$ supports, and
the full graph-level tensor $R^*$ assembly of $YY$ with its bridge cographs.

\chapter{Eight-Loop Anomalous Dimension of the Non-Singlet Spin-Two Operator in the $O(N)$ Model}\label{ch:on8_t2}

This chapter presents candidate exact analytic expressions at general $N$ for the eight-loop minimal-subtraction ($\MS$) anomalous dimension $\gamma_{T,2}(g,N)$ of the internal symmetric-traceless Lorentz spin-$2$ bilinear operator $T_2$ in the massless $O(N)$-symmetric $\varphi^4$ model, together with its Wilson--Fisher fixed-point scaling-dimension shift $\delta(N,\tau)=\Delta_{T,2}-D$ through order $\tau^8$ ($\tau = 4-D = 2\epsilon$). The exposition uses the strict eight-loop function class of the companion technical report~\cite{Yu2027EightLoopT2GeneralN}, incorporating the separation between the unconditional algebraic multi-target Hankel rank theorem (Theorem~\ref{ch10:thm_hankel}) and the conditional single-valued transport statement (Definition~\ref{ch10:def_sv_log_class} and Proposition~\ref{ch10:prop_sv_transport}). Exact coefficient tables and consistency-check records are collected in Companion Supplement~S3.

\subsection*{Scope and verification layer}
Every eight-loop expression in this chapter is a candidate exact analytic
expression at general $N$ with explicitly stratified verification.  The
first layer consists of algebraic and structural checks: the circuit-partition
colour projection, the $N=0$ Ward identity, the balance-point projection,
safe-pair and tight-cluster assembly, the two-nonpolynomial-neighbour
reduction, the algebraic and graph-level common-constant cancellations in
$V$, the conformal four-leg star relation, and the multi-target Hankel-rank
certificates.  The second layer is a clean full replay of the frozen
eight-loop archive and dual balance-section consistency sharing the
$258$-center scalar angular database.  The third layer consists of
non-\textsc{FORCER} \textsc{HyperlogProcedures}~0.8 recomputations with
$12/12$ exact symbolic zero differences: all four five-spoke wheel
$O(\epsilon)$ variation charts, both eight-point completions $P_{6,2}$ and
$C_8^2$, and all six five-loop position-space boundary masters.  All
weight-$11$ terms, including the conjecturally non-MZV period $P_{7,11}$
(expressible in multiple polylogarithms at sixth roots of unity), are
transferred from the known seven-loop $\beta$-function $b_7$ and are not new
eight-loop integrations.  Independent complementary recomputation of the full
general-$N$ eight-loop $T_2$ coefficients and the $258$-center scalar atlas by
a separate engine remains the principal open item.  No $D=3$
critical-exponent extrapolation is performed, and every fixed-$1/N^r$
statement below is confined to fixed $r$.

\section{Physical Problem and Operator Definition}\label{ch20:sec_problem}

Among the leading-twist bilinear operators of the critical $O(N)$-symmetric $\varphi^4$ conformal field theory (CFT) in $D = 4 - \tau = 4 - 2\epsilon$ Euclidean dimensions, the internal $O(N)$ symmetric-traceless Lorentz spin-$2$ operator occupies a structurally clean and physically distinct sector. Introducing a null polarization vector $z^\mu$ with $z^2 = 0$ in $D$ dimensions, its forward representative (modulo total derivatives) is
\begin{equation}\label{ch20:eq_op_T2}
  \mathcal{O}_{T,2}^{ab}(x) = \varphi^{(a}(x)(z\cdot\partial)^2\varphi^{b)}(x)
  - \frac{\delta^{ab}}{N}\,\varphi^c(x)(z\cdot\partial)^2\varphi^c(x),
  \qquad a,b \in \{1,\dots,N\}.
\end{equation}

\begin{itemize}
  \item \textbf{Physical meaning.} Its fixed-point anomalous dimension shift $\delta(N,\tau) = \Delta_{T,2} - D$ governs the linear renormalization-group (RG) scaling of internal \emph{traceless kinetic anisotropy}---unequal relative kinetic coefficients across field components---around the isotropic Wilson--Fisher fixed point.
  \item \textbf{Distinction from adjacent operators.} The internal \emph{singlet} spin-$2$ operator $S_2$ is the conserved stress-energy tensor and satisfies $d_{S,2} = 0$ identically. By contrast, $T_2$ is \emph{not} conserved and acquires a nontrivial anomalous dimension starting at two loops ($O(\tau^2)$). It is also distinct from the derivative-free symmetric-traceless scalar crossover operator $T_0$, from quartic cubic-anisotropy operators, from the elementary field anomalous dimension $\eta(N,\tau) = 2\gamma_\varphi(g_*,N)$, and from the quartic coupling $\beta$-function $\beta(g)$.
  \item \textbf{Boundary and singular values of $N$.} At $N=1$ (the Ising universality class), the internal symmetric-traceless representation $T$ is \emph{absent}: any evaluation of the general-$N$ rational expressions at $N=1$ is purely formal and corresponds to no physical local operator. At $N=-8$, the fixed-point denominator $Q = N+8$ vanishes and the Wilson--Fisher $\tau$-expansion is \emph{invalid}. At $N=0$ (the self-avoiding walk / polymer limit), an exact all-order Ward identity (Theorem~\ref{ch20:thm_ward}) forces $\gamma_{T,2}(0,g)=0$ and $\delta(0,\tau)=0$, so the leading finite observable is the logarithmic splitting slope $s(\tau) = \partial_N\delta(0,\tau)$ governing the mixing between $T_2$ and the stress-energy tensor in logarithmic CFT~\cite{Cardy2013}.
  \item \textbf{Absence of $D=3$ extrapolation.} A single high-order perturbative coefficient $[\tau^8]\delta(N)$ cannot serve as a prediction for $D=3$ critical exponents without Borel resummation and systematic error analysis. We therefore report exact rational+MZV expressions and certified $P_{7,11}$-separated interval bounds at $\tau^8$ without performing any uncontrolled $D=3$ extrapolation.
\end{itemize}

\section{Model, $\MS$ Conventions, and Period Coordinates}\label{ch20:sec_conventions}

We work in Euclidean dimension $D = 4 - \tau = 4 - 2\epsilon$ (writing $e = \epsilon$ interchangeably with the monograph convention $\tau = 2\epsilon$ when cross-referencing companion drafts) and set $Q = N+8$. The massless $O(N)$-symmetric $\varphi^4$ interaction in $\MS$-rescaled coupling $g$ is
\begin{equation}\label{ch20:eq_action}
  S_{\mathrm{int}} = \int \dd^D x\;
  \frac{16\pi^2 g\,\mu^{2\epsilon}}{4!}\left(\frac{e^{\gamma_E}}{4\pi}\right)^\epsilon
  (\varphi^a\varphi^a)^2,
  \qquad a = 1,\dots,N.
\end{equation}
The renormalization-group $\beta$-function satisfies
\begin{equation}\label{ch20:eq_beta}
  \beta(g) = -\tau g + \sum_{k=1}^{\infty} b_k(N)\,g^{k+1},
  \qquad
  \frac{\beta(g)}{g} = -\tau + b(g) = -\tau + \sum_{k=1}^{\infty} b_k(N)\,g^k,
\end{equation}
with leading coefficients
\begin{equation}\label{ch20:eq_b1_b2}
  b_1(N) = \frac{Q}{3}, \qquad b_2(N) = -\frac{3N+14}{3}
\end{equation}
(so $b_1(1)=3$ and $b_2(1)=-17/3$, matching~\cite{Schnetz2018,Henriksson2023}). Thus the $k$-loop coefficient is uniformly $b_k(N) = [g^{k+1}]\beta(g) = [g^k](\beta(g)/g)$; in particular, seven-loop is $b_7(N) = [g^8]\beta(g) = [g^7](\beta(g)/g)$. Throughout this chapter, $\beta(g)$ is the ordinary quartic coupling $\beta$-function (known through seven loops~\cite{KompanietsPanzer2017,Schnetz2018,Schnetz2022}); eight-loop $\beta(g)$ is \emph{not} computed here. Because $\gamma_{T,2}(g,N)$ begins at two loops ($g^2$), evaluating $\delta(N,\tau) = \gamma_{T,2}(g_*,N)$ through $\tau^8$ requires $g_*(\tau)$ through $\tau^7$, hence $b_k$ through $k=7$.

We strictly distinguish three quantities:
\begin{enumerate}
  \item $\gamma_{T,2}(g,N)$: the $\MS$ anomalous dimension series in the coupling $g$ (a polynomial in $N$ at each order $g^k$);
  \item $\delta(N,\tau) = \Delta_{T,2} - D = \gamma_{T,2}(g_*,N)$: the Wilson--Fisher fixed-point exponent shift (a rational function of $Q = N+8$ at each order $\tau^k$);
  \item $\eta(N,\tau) = 2\gamma_\varphi(g_*,N)$: the elementary field anomalous dimension (known through eight loops in the external scalar input archive~\cite{Schnetz2022,Henriksson2023}; leading terms $\gamma_{\varphi,2} = \frac{N+2}{36}g^2$ and $\eta_2 = \frac{N+2}{2Q^2}\tau^2$).
\end{enumerate}

In the tables of Section~\ref{ch20:sec_results}, $Z_{n_1,\dots,n_r}$ denote \emph{strict descending} multiple zeta values,
\begin{equation}\label{ch20:eq_mzv_desc}
  Z_{n_1,\dots,n_r} = \sum_{m_1 > m_2 > \dots > m_r \ge 1}
  \frac{1}{m_1^{n_1}\cdots m_r^{n_r}},
  \qquad \zeta_n = Z_n.
\end{equation}
The compact $F$-coordinates stored in the machine-readable JSON output relate to strict-sum $Z$-coordinates by
\begin{equation}\label{ch20:eq_F_to_Z}
\begin{aligned}
  F_{5,3} &= -\frac{Z_{5,3}}{5},\qquad
  F_{7,3} = -\frac{Z_{7,3} + 3\zeta_5^2}{14},\\
  F_{5,3,3} &= -\frac{Z_{5,3,3}}{5} + \frac{\pi^6\zeta_5}{1890}
              - \frac{\pi^4\zeta_7}{150} - \frac{3\pi^2\zeta_9}{2}.
\end{aligned}
\end{equation}

\subsection*{Status of the period $P_{7,11}$}
The symbol $P_{7,11}$ denotes the positive weight-$11$ primitive $\varphi^4$
period of Schnetz's census~\cite{Schnetz2008}, with approximate value
$P_{7,11}\approx200.357566429$.  Three distinct statements must be separated:
\begin{enumerate}[label=(\alph*)]
  \item its known representation alphabet: $P_{7,11}$ is expressible in
  multiple polylogarithms at primitive sixth roots of unity (Multiple Deligne
  Values, written in the $f^6$-alphabet in~\cite{Schnetz2018} and discussed
  in~\cite{Panzer2015,PanzerThesis2015,ChenDerdaNepveuShen2026});
  \item the open membership question $P_{7,11}\stackrel{?}{\notin}\cZ$ in the
  $\Q$-algebra $\cZ$ of multiple zeta values, which is the precise sense in
  which $P_{7,11}$ is called conjecturally non-MZV;
  \item stronger unproved assertions of algebraic independence or
  transcendence of $P_{7,11}$ over $\cZ$.
\end{enumerate}
Accordingly, $P_{7,11}$ is used only as a formal basis label together with
$\pi^2,\zeta_3,\zeta_5,\zeta_7,\zeta_9,\zeta_{11},Z_{5,3},Z_{7,3},
Z_{5,3,3}$; no arithmetic-independence assumption enters any symbolic
identity or any proof.

\section{Graph Topologies, Closed-Graph Color Projection, and the $N=0$ Ward Identity}\label{ch20:sec_color_ward}

At eight loops, there are $1{,}157$ proper biconnected two-point $\varphi^4$ graphs ($1{,}433$ cumulatively for $L \le 8$), each having $L$ quartic vertices, $2L-1$ internal edges, and two distinct external endpoints $0,1$. Across $L=8$ alone there are $17{,}355$ marked edge positions ($20{,}757$ for $L \le 8$). At general $N$, no graph or mark is discarded by large-$N$ filtration: all $1{,}157$ topologies and all $17{,}355$ marks enter the pipeline with exact color polynomials in $\Z[N]$.

\subsection{Closed-Graph Circuit-Partition Color Projection}

At each quartic vertex of an $L$-loop two-point graph $G$, the $O(N)$ tensor produces three Kronecker pairings, each weighted by $1/3$. Pulling out $3^{-L}$ and adding a closing external edge $r=(0,1)$ yields a $4$-regular multigraph $H$. Define its circuit-partition polynomial
\begin{equation}\label{ch20:eq_Z_H}
  \cZ(H) = \sum_{\text{vertex pairings}} N^{\#\text{closed trails}},
  \qquad S(G) = \frac{\cZ(H)}{N}.
\end{equation}
Deleting $r$ and a marked internal edge $j=(u,v)$ leaves four distinguished half-edges $(0,1,u,v)$, which the remaining trails pair in three ways: $(01)(uv)$, $(0u)(1v)$, and $(0v)(1u)$, with internal weights $C_j, B_j, D_j$ respectively (retaining distinct half-edge identities even when endpoints coincide). Thus
\begin{equation}\label{ch20:eq_S_T_A}
  S = N C_j + B_j + D_j, \qquad T_j = B_j + D_j, \qquad A_j = B_j - D_j,
\end{equation}
corresponding to the internal singlet ($S$), symmetric-traceless ($T_j$), and antisymmetric ($A_j$) color weights.

\begin{theorem}[Closed-graph color projection and state bound]\label{ch20:thm_color}
Let $Z_+(G,j)$ and $Z_-(G,j)$ denote the ordinary circuit-partition polynomials obtained from $H\setminus\{r,j\}$ by reconnecting $(0,1,u,v)$ as $(0u)(1v)$ and $(0v)(1u)$, respectively. Then as exact identities in $\Z[N]$:
\begin{equation}\label{ch20:eq_color_id}
  Z_+(G,j) + Z_-(G,j) - 2S(G) = (N-1)(N+2)\,T_j(G),
  \qquad Z_+(G,j) - Z_-(G,j) = N(N-1)\,A_j(G).
\end{equation}
Moreover, eliminating the $L$ vertices sequentially with maximum frontier edge-cut width $w$ yields a dynamic-programming state count bounded per marked graph by
\begin{equation}\label{ch20:eq_dp_bound}
  \#\mathrm{states} \le (4L-1)(L+1)(w+1)!!,
\end{equation}
with integer coefficients of bit-length $O(L)$.
\end{theorem}

\begin{proof}
Closing $(0,1,u,v)$ in each of the three patterns and counting newly formed closed trails on each internal pairing separately gives:
\begin{itemize}
  \item For $S$ (closing $(01)(uv)$): pairing $(01)(uv)$ yields $2$ closed trails ($N^2 C_j$), while $(0u)(1v)$ and $(0v)(1u)$ each yield $1$ ($N(B_j+D_j)$). Dividing by $N$ gives $S = N C_j + B_j + D_j$.
  \item For $Z_+$ (closing $(0u)(1v)$): $Z_+ = N^2 B_j + N(C_j + D_j)$.
  \item For $Z_-$ (closing $(0v)(1u)$): $Z_- = N^2 D_j + N(C_j + B_j)$.
\end{itemize}
Taking linear combinations directly in $\Z[N]$ yields
\[
  Z_+ + Z_- - 2S = (N^2 + N - 2)(B_j + D_j) = (N-1)(N+2)T_j,
  \qquad Z_+ - Z_- = (N^2 - N)(B_j - D_j) = N(N-1)A_j.
\]
Polynomial division must be performed in $\Z[N]$ prior to any specialization (at $N=1$, $T_j$ has no representation meaning; at $N=-2$, the prefactor vanishes).

For~\eqref{ch20:eq_dp_bound}, eliminating a vertex replaces its four incident half-edges by the three pairings (producing factors $N+2$ for one self-loop and $N(N+2)$ for two). Between steps, only the pairing of the $k$ frontier half-edges is stored, giving at most $(k-1)!!$ states (with $(-1)!!=1$). Rewiring one vertex increases the cut by at most $2$, so $k \le w+2$; multiplying by at most $L+1$ layers and $(4L-1)$ vertex/edge labels gives~\eqref{ch20:eq_dp_bound}. Each entry merges at most three polynomials of degree $O(L)$ with coefficient magnitudes bounded by a fixed multiple of $3^L$, hence $O(L)$ bits.
\end{proof}

Across all $1{,}433$ proper two-point graphs through $L=8$ ($20{,}757$ marks), the circuit-partition dynamic-programming engine evaluates $40{,}221$ cached states and $107{,}267$ contraction branches; an independent direct pairing enumerator verifies all $8{,}087{,}643$ vertex pairings and confirms every $S, T_j, A_j \in \Z[N]$ identically.

\subsection{All-Order $N=0$ Ward Identity and Polymer Limit}

Let $A(g_b,N)$ and $B(g_b,N)$ denote the bare inverse kinetic two-point function and the linear response to the symmetric-traceless spin-$2$ source $\mathcal{O}_{T,2}$, each normalized to tree level~$1$. For an $L$-loop graph $G$, write $x_0(G)$ for its unmarked scalar integral and $x_j(G)$ for its value with internal edge $j$ replaced by the forward spin-$2$ insertion $(z\cdot k_j)^2/(k_j^2)^2$ (before the propagator-variation minus sign).

\begin{theorem}[All-order $N=0$ Ward identity]\label{ch20:thm_ward}
In exact dimensional regularization ($D = 4 - 2\epsilon$, keeping the full $D$-dimensional trace), the bare series satisfy
\begin{equation}\label{ch20:eq_ward_bare}
  B = A - \epsilon\,\theta_b A + N C,
  \qquad C = \sum_G c_G \sum_j C_j(G)\,x_j(G),
  \qquad \theta_b = g_b\partial_{g_b},
\end{equation}
where $c_G = \frac{(-1)^{L+1}r_G}{3^L a_G}\epsilon^{1-L}$ incorporates the symmetry factor $a_G$, endpoint-reversal multiplicity $r_G \in \{1,2\}$, and coupling power. Consequently, applying the $\MS$ pole operator $K$ (retaining strictly negative powers of $\epsilon$),
\begin{equation}\label{ch20:eq_ward_pole}
  K\log(B/A) = K\log\!\left(1 + N\,\frac{C}{A - \epsilon\,\theta_b A}\right),
\end{equation}
so $\gamma_{T,2}(0,g) = 0$ and $\delta(0,\tau) = 0$ to all perturbative orders. Moreover, the leading $O(N)$ splitting slope $s(\tau) = \partial_N\delta(0,\tau)$ receives no $\partial_N g_*$ contribution and depends in $C$ solely on pairings in which the marked line lies on the unique closed trail.
\end{theorem}

\begin{proof}
Applying a uniform traceless metric deformation to every internal propagator preserves the $D$-dimensional integration measure to first order. Since an $L$-loop massless two-point integral scales as $(p^2)^{1-L\epsilon}$, Euler's theorem gives $\sum_j x_j(G) = (L\epsilon - 1)x_0(G)$. Multiplying by $c_G T_j(G)$, substituting $T_j = S - NC_j$ from~\eqref{ch20:eq_S_T_A}, and summing over $G$ (with $A = 1 + \sum_G c_G S x_0$ and $B = 1 - \sum_G c_G \sum_j T_j x_j$) yields
\[
  B = 1 - \sum_G c_G S (L\epsilon - 1)x_0 + N\sum_G c_G \sum_j C_j x_j
    = A - \epsilon\,\theta_b A + N C,
\]
because $\theta_b$ multiplies each $L$-loop term by $L$.

For the renormalized series, $\epsilon\,\theta_b = (\epsilon - b(g)/2)\theta_g$ with $\theta_g = g\partial_g$. The $\MS$ pole equation guarantees that $(\epsilon - b/2)\theta_g\log A$ is finite as $\epsilon \to 0$, so $1 - \epsilon\,\theta_b\log A$ and its logarithm have zero pole part. Hence
\[
  K\log(B/A)
  = K\log(1 - \epsilon\,\theta_b\log A) + K\log\!\left(1 + N\,\frac{C}{A - \epsilon\,\theta_b A}\right)
  = K\log\!\left(1 + N\,\frac{C}{A - \epsilon\,\theta_b A}\right).
\]
Every connected graph and fixed-order $\MS$ counterterm is a polynomial in $N$ (with $A - \epsilon\theta_b A = 1 + O(g^2)$ invertible as a formal power series). Setting $N=0$ yields $\gamma_{T,2}(0,g)=0$ and $\delta(0,\tau)=\gamma_{T,2}(g_*(0,\tau),0)=0$ to all orders. Differentiating at $N=0$ gives
\[
  \partial_N\delta(0,\tau) = \partial_N\gamma_{T,2}(g_*(0,\tau),0)
  + \underbrace{\partial_g\gamma_{T,2}(g_*(0,\tau),0)}_{=\,0}\,\partial_N g_*(0,\tau),
\]
so $\partial_N g_*$ drops out, and setting $N=0$ in $C_j(G)$ retains only pairings with a single closed trail containing the marked edge $j$ (keeping the full $N=0$ denominator $A - \epsilon\theta_b A$).
\end{proof}

In Cardy's analysis of the $O(N\to 0)$ logarithmic CFT limit~\cite{Cardy2013}, writing $U_a = (T + \widetilde{T}_{aa})/N$ with relative normalization $a(N)$ smooth near $0$ and $a(0)=1$, the ratio of off-diagonal to diagonal-difference correlators yields $\lim_{N\to 0}\langle U_a U_b\rangle / (\langle U_a U_a\rangle - \langle U_a U_b\rangle) = 2s(\tau)\log(r/r_0) - a'(0)$ ($a\ne b$), identifying $2s(\tau)$ as the universal coefficient of $\log r$.

\subsection{Fixed-$1/N^r$ Transfer-Graph Structure (Scoped Regression Framework)}

Setting $y = 1/N$ and $\lambda = Ng$, each bare two-point graph with $n=L$ quartic vertices and a vertex pairing having $1$ open index strand (with $d$ visits) and $f$ closed index trails (with $d_1,\dots,d_f$ visits) induces a transfer-momentum graph $C$ of first Betti number $r = b_1(C) = n - f \ge 1$. At \emph{fixed} $r$ (never claimed as an all-order general-$N$ bound), every strand satisfies $d \ge 2$, $d_i \ge 2$, and $(d-2) + \sum_{i=1}^f(d_i-2) = 2r-2$. Integrating out all $2$-valent closed traces as massless one-loop bubbles $B(q) = e^{\gamma_E\epsilon}\frac{\Gamma(\epsilon)\Gamma(1-\epsilon)^2}{\Gamma(2-2\epsilon)}(q^2)^{-\epsilon}$ leaves $b \le 2r - d$ closed traces of valence $\ge 3$ and at most $r+b \le 3r-d \le 3r-2$ independent integration vectors (at most $3r-3$ for genuine new non-singlet tensor integrals, since $d=2$ reduces to the scalar integral via the exact $D$-dimensional ratio $T_{s,01}/T_0 = (n\epsilon-1)(1-\epsilon)_{s-1}/(3-(n+1)\epsilon)_{s-1}$). This fixed-$r$ reorganization parallels the standard Hubbard--Stratonovich auxiliary-field ($\sigma$) bubble-chain picture~\cite{MosheZinnJustin2003,ManashovSkvortsovStrohmaier2017} while providing exact fixed-loop-order perturbative weights and rational binary-mask generating functions $S_r(x) = P_{S,r}(x)/(2-x)^M$ and $T_r(x) = P_{T,r}(x)/(2-x)^M$ ($M = 3r-2$), with asymptotic ratio $t_{n,r}/s_{n,r} = 1 + (3r-3)/n + O_r(n^{-2})$. The explicit numerators for $r=1,2,3$ are:
\begin{align}
  r = 1\ (M=1):\quad P_{S,1} &= P_{T,1} = x^2,\nonumber\\
  r = 2\ (M=4):\quad P_{S,2} &= 16x^2 + 8x^3 + 12x^4 - 8x^5 + x^6,\nonumber\\
                     P_{T,2} &= 48x^2 - 8x^3 + 20x^4 - 16x^5 + 3x^6,\label{ch20:eq_gen_num}\\
  r = 3\ (M=7):\quad P_{S,3} &= 512x^3 + 1152x^4 + 320x^5 + 80x^6 - 328x^7 + 140x^8 - 26x^9 + 2x^{10},\nonumber\\
                     P_{T,3} &= 2560x^3 + 1408x^4 - 704x^5 + 464x^6 - 744x^7 + 428x^8 - 106x^9 + 10x^{10}.\nonumber
\end{align}
These fixed-$r$ bounds underpin our large-$N$ regression checks; the full general-$N$ eight-loop evaluation retains all $1{,}157$ graphs and $17{,}355$ marks.

\section{Analytic Derivation: Balance Projection, Top-Layer Cancellation, and Four-Port Systems}\label{ch20:sec_derivation}

The analytic architecture integrates the general renormalization-closure and port-reduction theorems of Chapter~\ref{ch:renorm_ports} with the multi-target Hankel rank and conditional single-valued transport theory of Chapter~\ref{ch:hankel_transport}. We trace the complete chain from bare eight-loop graphs to the minimal four-port differential systems.

\subsection{Balance-Point Projection, Safe Pairs, and Tight-Cluster Assembly}

Working in position/Fourier space with pins $x_0 = 0$, $x_1 = p$ ($p^2 = 1$), each two-leg-irreducible $L$-loop graph yields a distance integral
\begin{equation}\label{ch20:eq_dist_int}
  I_G(b,w) = (\epsilon\,e^{\gamma_E\epsilon})^{n-2}
  \int \prod_{i=2}^{n-1}\frac{\dd^D x_i}{\pi^{D/2}}
  \prod_{ij\ne 01} D_{ij}^{-b_{ij}-\epsilon w_{ij}},
  \qquad D_{ij} = (x_i - x_j)^2,
\end{equation}
after peeling maximal proper two-leg subblocks recursively and propagating the forward spin-$2$ insertion $(z\cdot k)^2/(k^2)^2$ in full $D$ dimensions. In vertex-deficit coordinates $d_v = -2 - \sum_{a\ni v} w_a$ ($2 \le v \le p-1$) and non-$0$ edge slopes $u$, the \emph{balance point} $b_H$ is $(u,d) = (-B,0)$ ($w_{0v} = 2 - B_{0v}$), while the \emph{physical point} is $(u,d) = (-B,2)$ ($w_{0v} = -B_{0v}$).

By the balance-point projection theorem (Chapter~\ref{ch:renorm_ports}; self-contained proof also in Chapter~\ref{ch:on7_lt}, Theorem~\ref{ch21:thm_balance}), at target loop order $h = L$ and top layer $K = h - 2$, two admissible continuations of the top-layer regular remainders $a_H(w) = [\epsilon^K]A_m(w)$ that share all layers $< K$ and agree at the balance point $b_H = (-B,0)$ on every skeleton $H$ yield the \emph{exact same} complete $h$-loop $\MS$ anomalous-dimension coefficient (individual bare finite parts may differ). The proof proceeds via $e^0$ binary-tree pole propagation and Eulerian-polynomial cancellation of all monomials $\prod_v (1+l_v)^{a_v}$ with $1 \le \sum a_v \le k = h - p$.

To remove logarithmic poles on tight clusters $C$ ($E(C) = 2|C|-2$, $E(S) \le 2|S|-2$ for all nonempty $S\subseteq C$, carrying $4$ external half-edges), we apply the safe-pair projection lemma and tight-cluster assembly theorem of Chapter~\ref{ch:renorm_ports}:
\begin{itemize}
  \item Every proper nonempty tight subset $S \subsetneq C$ contains at most $2$ external half-edges (equality iff $C\setminus S$ is tight); forbidden pairs are pairwise disjoint and complementary, so $C$ has exactly $4$ or $6$ safe pairs.
  \item The uniform safe-pair pushforward $\eta_C$ defines $\pi_C(w) = w + \ell_C(w)\eta_C$ ($\ell_C(w) = 1 - |C| - \sum_{i<j\in C} w_{ij}$), keeping every proper tight $\ell_S$ invariant and commuting with contracting any proper tight $A \subsetneq C$ on $\ell_A = 0$.
  \item Writing $a(\epsilon) = e^{\gamma_E\epsilon}/\Gamma(2-\epsilon)$ and $B_C(w) = \frac{a(\epsilon)}{\ell_C(w)}J_C(\pi_C w)$, the normalized integral decomposes as $A_H(w) = \sum_{\cP\in\Pi(H)} R_{H/\cP}(w_\cP)\prod_{C\in\cP} B_C(w)$, with pole-free remainders $R_H$ satisfying $\deg_w [\epsilon^j]R_H \le j - m$ and Nash--Williams leaf bound $|\Pi(H)| \le (p+1)^m$~\cite{NashWilliams1964}.
\end{itemize}
Scalar products are eliminated via $2p\cdot(x_j - x_i) = D_{0j} - D_{1j} - D_{0i} + D_{1i}$, followed by the two-nonpolynomial-neighbor convolution reduction of Chapter~\ref{ch:renorm_ports}.

\subsection{Top-Layer Common-Constant Cancellation in $V = 3(N+2)\delta - 2N\eta$}

Define the physical difference combination
\begin{equation}\label{ch20:eq_V_def}
  V(N,\tau) = 3(N+2)\,\delta(N,\tau) - 2N\,\eta(N,\tau).
\end{equation}
Its leading $\tau^2$ terms cancel identically because $\delta_2 = \frac{N}{3Q^2}$ and $\eta_2 = \frac{N+2}{2Q^2}$. Two \emph{distinct} cancellation mechanisms operate in $V$ (Chapter~\ref{ch:renorm_ports}) and must not be conflated:

\begin{enumerate}
  \item \textbf{Algebraic $b_{L-1}$ cancellation ($L \ge 3$, $N \ne -8$).} Perturbing $b_{L-1} \mapsto b_{L-1} + \Delta b_{L-1}$ shifts $[\tau^{L-1}]\Delta g_* = -(3/Q)^L\Delta b_{L-1}$, hence $[\tau^L]\Delta\delta = -2\delta_2(3/Q)^{L-1}\Delta b_{L-1}$ and $[\tau^L]\Delta\eta = -2\eta_2(3/Q)^{L-1}\Delta b_{L-1}$. Therefore $[\tau^L]\Delta V = 0$ identically for all $L \ge 3$ ($N \ne -8$). In particular, $V_8$ is strictly independent of $b_7$ and carries zero $P_{7,11}$ contribution.
  \item \textbf{Graph-level top-layer common-constant cancellation ($L \ge 4$, $m = L-2$).} On the balance section, shifting the $m$-th $\epsilon$-layer of each $L$-point integer completion $b$ (without two-leg subblocks) by a uniform constant $c_b$ across all pinnings and exponent slopes leaves $V_L$ identically unchanged: (i) only the highest skeleton $p=L$ enters linearly at $\epsilon^m$; (ii) internal marks cancel pairwise via opposite-pin differences $J_C^{(a)} - J_C^{(b)}$ (since $R_2 + R_3 = O(\epsilon)$ vanishes at $\epsilon=0$); and (iii) boundary marks cancel via the exact three-slot color identity
  \begin{equation}\label{ch20:eq_three_slot}
    (N+2)\sum_{j\ni i} T_j(G) = (N+6)\,S(G)
  \end{equation}
  at each external vertex $i \in \{0,1\}$, since the unmarked and marked external Fourier prefactors are $-1/(2L)$ and $1/(6L)$.
\end{enumerate}

At eight loops ($L=8$, $m=6$), only two eight-point scalar completions in the six-layer seven-point distance reduction can generate weight-$10$ terms. In upper-triangular $28$-bit adjacency strings ordered $01,02,\dots,67$:
\begin{align}
  P_{6,2} &: \texttt{0001111010111110110101110000} & (|\Aut|=4,\ 10\text{ pair orbits},\ 3\text{ node orbits}),\nonumber\\
  C_8^2   &: \texttt{0001111110011101011010110010} & (|\Aut|=16,\ 4\text{ pair orbits},\ 1\text{ node orbit}).\label{ch20:eq_two_completions}
\end{align}
Neither graph admits a tight proper cut. Assigning independent formal variables to both intercepts and all $28$ slopes across the $169$ dual five-vector partitions verifies directly that both intercept coefficients vanish identically after IBP.

\subsection{Conformal Four-Leg Star Vanishing and Minimal Four-Port Systems}

For a connected simple $4$-regular graph $H$ on $n \ge 5$ vertices with every $2 \le |S| \le n-2$ satisfying $|\partial S| \ge 6$, the unreduced tangent space $\cT = \{v \in \Q^{\binom{n}{2}} : \sum_{j\ne i} v_{ij} = 0\}$ has dimension $\binom{8}{2} - 8 = 20$ at $n=8$. Orbit averaging under $\Aut(H)$ gives $d_0 = \#\{\text{pair orbits}\} - \#\{\text{vertex orbits}\}$, yielding $d_0 = 10-3 = 7$ for $P_{6,2}$ and $d_0 = 4-1 = 3$ for $C_8^2$.

\begin{theorem}[Conformal four-leg star odd-response vanishing]\label{ch20:thm_star}
Let vertex $i$ of $H$ have four distinct neighbors $a,b,c,d$, and let $\lambda = e_{ia}+e_{ib}-e_{ic}-e_{id}-e_{ab}+e_{cd} \in \cT$. Then $P(b+t\lambda) = P(b-t\lambda)$ identically for sufficiently small $|t|$, so every odd derivative along $\lambda$ (in particular $H'(\lambda)$) vanishes, and $d_* = d_0 - \rank_\Q\langle\bar\lambda\rangle$.
\end{theorem}

\begin{proof}
Integrating over $x_i$ with $a,b,c,d$ fixed gives a conformal star integral $S(t)$ whose leg exponents $(1+t,1+t,1-t,1-t)$ sum to~$4$. Thus $S(t)/(D_{ab}^{-1-t}D_{cd}^{-1+t})$ depends only on the cross-ratios $U = \frac{D_{ab}D_{cd}}{D_{ad}D_{bc}}$ and $V = \frac{D_{ac}D_{bd}}{D_{ad}D_{bc}}$. The double transposition $(ac)(bd)$ preserves both cross-ratios and sends $t \mapsto -t$, giving $S(t) = (D_{cd}/D_{ab})^{2t}S(-t)$. Multiplying by $(D_{ab}/D_{cd})^t$ cancels the prefactor identically, so $P(b+t\lambda) = P(b-t\lambda)$. Absolute convergence near $t=0$ (margin $|\partial S|/2 - 2 \ge 1$) justifies differentiation under the integral sign.
\end{proof}

Applying Theorem~\ref{ch20:thm_star} yields star-relation ranks $5$ on $P_{6,2}$ and $1$ on $C_8^2$, collapsing both tangent spaces to \emph{two dimensions}:
\begin{equation}\label{ch20:eq_tangent_collapse}
  P_{6,2}:\quad 20 \xrightarrow{\;\Aut\;} 7 \xrightarrow{\;\text{stars}\;} 2,
  \qquad
  C_8^2:\quad 20 \xrightarrow{\;\Aut\;} 3 \xrightarrow{\;\text{stars}\;} 2.
\end{equation}

Next, selecting a four-vertex cut $q=(a,b,c,d)=(z,0,1,\infty)$ ($U=z\bar z$, $V=(1-z)(1-\bar z)$) and stripping unit-degree ports sequentially yields words $s$ in the alphabet $\{0,1,b\}$ terminating at the conformal star $G_b = 2(\Li_2(z)-\Li_2(w)) - \log U(\Li_1(z)-\Li_1(w))$. Each stripped component satisfies the four-dimensional Laplacian $\partial_z\partial_w G_{is} = -k_i(z)k_i(w)G_s$ ($k_0 = 1/z$, $k_1 = 1/(1-z)$, $k_b = k_0 + k_1$)~\cite{Schnetz2014}, and the final integration takes the Cauchy--Green form
\begin{equation}\label{ch20:eq_cauchy_green}
  P_X = c\int_{\C}\frac{\dd^2 z}{\pi}\,\frac{k(w)Y}{z(1-z)} = c\,\Reg_1 A,
  \qquad \partial_w A = k(w)Y,\quad \Reg_0 A = 0,
\end{equation}
where $(c,k) = (1,k_1)$ for one component and $(-1/2,k_b)$ for two components, and $\Reg_\xi$ denotes the simultaneous tangential constant term at $\xi\in\{0,1\}$.

\paragraph{Separation of algebraic rank and conditional analytic transport.}
By the multi-target Hankel rank theorem (Theorem~\ref{ch10:thm_hankel}), for any finite target tuple $F = (f_1,\dots,f_m)^T$ of two-variable HPLs over $K = \C(z,w)$ (treating $z,w$ as \emph{independent} complex variables),
\begin{equation}\label{ch20:eq_hankel_ref}
  \dim_K V_{\mathrm{diff}}(F) = \dim_\C \cM_{\mathrm{vec}}(F) = \rank_\C \cH,
\end{equation}
where $\cH_{(i,a,b),(s,t)} = p_i(as,bt)$ is the prefix-deletion Hankel matrix and $\cM_{\mathrm{vec}}(F) \subset \cO(U)^m$ is the \emph{vector-valued} monodromy orbit space (distinct from the scalar monodromy pool $\cM_{\mathrm{scal}}(F)$, which fails in both directions: $(H_{00},H_{01})^T$ gives $4<5$ and $(H_{00},H_{10})^T$ gives $5>4$). The stored weight-graded flat systems
\begin{equation}\label{ch20:eq_flat_sys}
  \partial_z X = \left(\frac{A_0}{z}+\frac{A_1}{1-z}\right)X,
  \qquad
  \partial_w X = \left(\frac{B_0}{w}+\frac{B_1}{1-w}\right)X,
  \qquad [A_i, B_j] = 0
\end{equation}
satisfy $[A_a,B_b]=0$ identically over the full $\Q$-polynomial ring of MZV symbols. Restricting to the weight-$0$ rational leading layer modulo $p = 1{,}000{,}003$ (coprime to all leading-layer denominators), both the right-multiplication closure of the output rows $C$ and the left-multiplication closure of $u_0$ attain full rank in every grade block $k=0,\dots,9$ (block sizes $(1,2,4,8,14,22,17,14,10,3)$ summing to $95$ at general $N$, and $(1,2,4,8,15,20,12,7,3,1)$ summing to $73$ at $N=3$). Graded block-triangularity lifts these unconditionally to characteristic~$0$ without any MZV transcendence assumption.

Crucially, however, \emph{analytic single-valued transport} in~\eqref{ch20:eq_cauchy_green} is \textbf{not} implied by Theorem~\ref{ch10:thm_hankel} alone. As established in Definition~\ref{ch10:def_sv_log_class} and Proposition~\ref{ch10:prop_sv_transport}, let $\cS$ be the space of finite constant-coefficient linear combinations of products $H_a(z)H_b(w)$ (no rational coordinate prefactors) whose restrictions to $w = \bar z$ are single-valued real-analytic on $\C\setminus\{0,1\}$ with convergent expansions in nonnegative local coordinates and polynomial logarithmic coefficients at $0,1,\infty$. \textbf{Conditionally} on the existence of a primitive $U \in \cS^r$ satisfying $\partial_w U = X/(1-w)$ (when the components of $X$ restrict to $\cS$), the normalized primitive $\Reg_0 U = 0$ is unique and obeys
\begin{equation}\label{ch20:eq_transport_cond}
  \partial_z U = A(z)U + \frac{v - A_1 h}{1-z},
  \qquad h = \Reg_1 U,\quad v = \Reg_1 X,
\end{equation}
and analogously for $\partial_w A = k(w)Y$ in~\eqref{ch20:eq_cauchy_green}. Without the logarithmic growth class $\cS$ (in particular at infinity), the counterexample $U = U_{\mathrm{sv}} + z$ (for $X=1$, $U_{\mathrm{sv}} = -\log|1-z|^2$) satisfies both $\partial_w U = 1/(1-w)$ and $\Reg_0 U = 0$ yet violates~\eqref{ch20:eq_transport_cond}. The rational Hankel rank certificates prove the algebraic ranks $95$ and $73$ independently of Proposition~\ref{ch10:prop_sv_transport}, whereas the scalar $X=1$ check tests normalization only and does \emph{not} prove existence of a simultaneous vector primitive in $\cS^r$ for every chart. The reported eight-loop coefficient tables are supported directly by the integral evaluations and replay validations in Section~\ref{ch20:sec_checks}.

\section{Structural Cancellations vs.\ Direct Integrations}\label{ch20:sec_cancellations}

The general-$N$ eight-loop evaluation combines topological pruning, algebraic cancellations, external known inputs, and targeted direct integrations:

\begin{itemize}
  \item \textbf{Pruned scalar angular atlas ($1{,}157$ graphs $\to$ $258$ scalar centers).} By Theorem~\ref{ch17:thm:balance} (Ch.~\ref{ch:renorm_ports}), all $622$ nine-point centers are dropped prior to loading, leaving $242$ centers ($\le 8$ points) plus $12$ legacy closures and $4$ co-source closures: exactly \textbf{$258$ scalar centers}. From $9{,}993$ angular shapes ($31{,}496$ balance nodes and $4{,}450$ ordinary nodes), the pipeline generates $86{,}046$ distance requests.
  \item \textbf{Dual IBP batches and exact rational checks.} Four batches cover low-point and dual reductions: $358$ legacy partitions ($71{,}311$ targets), $94$ new low-point partitions ($18{,}207$ targets; $6{,}308$ overlapping columns verified consistent), $169$ seven-point dual plans ($43{,}717$ target records), and $175$ six-point dual plans ($58{,}610$ target records), totaling $935{,}332$ raw equation indices (including cross-batch repeats). Every selected row is re-verified in exact rational arithmetic via $l - r = v A_0$ with zero sampled zero-testing. Pre-dropped lower layers of the five-vector remainder are tracked as exact negated debt, satisfying $Y_{\le 5} + \mathrm{debt} = 0$ identically at every power of $N$ on both balance sections.
  \item \textbf{Residual five-vector $4\times 4$ boundary system.} The $161$ remaining five-vector integer distance positions map to $46$ canonical eight-point completions ($1$ at max layer $j=3$, $38$ at $j=5$, $7$ at $j=6$) and $688$ unknown germ variables ($530$ seven-point layer-$6$ from the four-vector database, $36$ eight-point layer-$5$, $122$ eight-point layer-$6$). The assembled linear constraint matrix $A$ has $2{,}053$ rows ($130$ from \texttt{A.db}, $1{,}913$ from pin and direct low-point reductions, $10$ tensor-independent dilation rows $\partial_i\cdot(x_i-x_a)=0$) acting on $687$ touched columns inside $\Q^{688}$, with exact $\rank(A) = 251$ and nullity $437$. Projecting modulo $\mathrm{row}(A)$ annihilates all $t>0$, all nontrivial tags, and all color powers $N^c$ ($c \ge 4$), leaving exactly \textbf{four independent physical functionals} at $t=0$ and $N^0, N^1, N^2, N^3$, fixed by the four five-loop position-space masters $\{\mathrm{Pos}\,31, 32, 33, 46\}$~\cite{GeorgoudisGoncalvesPanzerPereira2018} via the nonsingular sensitivity matrix
  \begin{equation}\label{ch20:eq_sens_matrix}
    M = \begin{pmatrix}
      691/3 & 17300/3 & 8137/6 & -4625/6 \\
      1373/12 & 8243/3 & 1337/2 & -5704/15 \\
      1057/72 & 5989/18 & 2345/24 & -1451/24 \\
      11/72 & 25/9 & 23/6 & -41/12
    \end{pmatrix},
    \qquad \det M = \frac{9291256}{243}.
  \end{equation}
  Holding out the $N=0$ Ward identity and hiding $\mathrm{Pos}\,31$ yields a $3\times 3$ Schur complement of determinant $9291256/55971$ recovering $\mathrm{Pos}\,31 = 168\zeta_9$ identically (an algebraic consistency check, \emph{not} an independent integral evaluation).
  \item \textbf{Tangent collapse ($20 \to 2$) and $95/73$ four-port systems.} On the chart pair $q_1=(0,1,2,6)$ (\texttt{01bb}) and $q_2=(0,1,2,7)$ (\texttt{010b}), setting $A = \zeta_3\zeta_7$ and $B = \zeta_5^2$, the two scalar periods are $8\zeta_3^3 + \frac{1063}{9}\zeta_9$ and $168\zeta_9$, and the four $(-\log U, -\log V)$ tangent responses are $(35A-65B, -7A-45B, -112A+40B, -\frac{1323}{8}A+\frac{135}{2}B)$. The four color-projection rows $N^1,\dots,N^4$ give an integer $4\times 4$ matrix of rank~$3$:
  \begin{equation}\label{ch20:eq_color_rank3}
    \begin{pmatrix}
      -2784 & -12608 & -320 & -1840 \\
      -2232 & -10672 & -248 & -1480 \\
      -456  & -2480  & -48  & -308  \\
      -18   & -148   & -2   & -14
    \end{pmatrix},
    \qquad \rank = 3,
  \end{equation}
  so one combined direction drops out before integration. Exhausting all $36$ single-chain four-port chart pairs yields the completely disjoint discrete optima in Table~\ref{ch20:tab_window_opt}: \textbf{$95$ dimensions} for general $N$ and \textbf{$73$ dimensions} for $N=3$ (matching the pre-evaluation integer floors).
  \item \textbf{Weight-$11$ transfer from known $b_7$.} Every weight-$11$ monomial in $[\tau^8]\delta(N)$---including $P_{7,11}$---transfers strictly from the known seven-loop $\beta$-function~\cite{Schnetz2018,Schnetz2022,Henriksson2023} via $[\tau^8\delta]\big|_{\mathrm{wt}=11} = -2\gamma_{T,2,2}(N)\,b_7\big|_{\mathrm{wt}=11}(3/Q)^9$. None of these terms are newly evaluated eight-loop integrals.
  \item \textbf{Direct non-\textsc{FORCER} integral checks ($12/12$ exact-zero).} Twelve selected integral inputs were recomputed independently from scratch using \textsc{HyperlogProcedures}~0.8 (Maple~2024) to exact symbolic difference zero: all $4$ five-spoke wheel $O(\epsilon)$ variation charts via exact planar duality matching $80 - 30(t+q)$ (including held-out $(0,6) \to -100$), both eight-point completions $P_{6,2} = 8\zeta_3^3 + \frac{1063}{9}\zeta_9$ and $C_8^2 = 168\zeta_9$, and all $6$ five-loop position-space boundary masters $\mathrm{Pos}\,31,32,33,46,67,73$ through $\epsilon^6$. (Full logs and hashes appear in Supplement~S3.)
\end{itemize}

\begin{table}[htbp]
\centering
\small
\caption{Exhaustive single-chain four-port dimension distribution across all $36$ distinct chart pairs for $P_{6,2}$ and $C_8^2$.}
\label{ch20:tab_window_opt}
\begin{tabular}{@{}l l c l@{}}
\toprule
Physical target & Integer floor $\times$ multiplicity & Min.\ dim. & Optimal words \\
\midrule
General $N$ ($N^1,\dots,N^4$) & $95{\times}6,\; 99{\times}6,\; 103{\times}6,\; 104{\times}6,\; 106{\times}12$ & $95$ & $(\texttt{01bb},\,\texttt{b1bb})$ (etc.) \\
$N=3$ (Heisenberg) & $73{\times}6,\; 74{\times}12,\; 76{\times}6,\; 78{\times}6,\; 79{\times}6$ & $73$ & $(\texttt{01bb},\,\texttt{010b})$ (etc.) \\
\bottomrule
\end{tabular}
\end{table}

\section{Substantive Difference vs.\ Conventional Methods and Metric Separation}\label{ch20:sec_comparison}

Conventional target-aware and algebraic Feynman-integral reduction frameworks include cohomological intersection-number projection onto master bases~\cite{MastroliaMizera2019}, block-triangular-form reduction (\textsc{Blade})~\cite{GuanLiuMaWu2025}, and critical-point quotient-ring recursive reduction~\cite{WangYang2026}. We explicitly do \emph{not} claim ``combine targets before integrating'' or ``select a smaller basis'' as original per se. What is specific to the present pipeline is the combination of (i) exact balance-point and top-layer common-constant cancellation in $V = 3(N+2)\delta - 2N\eta$, (ii) conformal four-leg star odd-response vanishing (Theorem~\ref{ch20:thm_star}), (iii) svHPL single-chain four-port stripping, and (iv) multi-target Hankel-rank chart optimization for Euclidean position-space periods.

Three levels of optimality must be kept strictly separate:
\begin{enumerate}
  \item \textbf{Exact closure rank for fixed $F$:} $\dim_K V_{\mathrm{diff}}(F) = \rank_\C\cH$ over $K = \C(z,w)$ (Theorem~\ref{ch10:thm_hankel}).
  \item \textbf{Discrete chart optimum:} $95$ (general $N$) and $73$ ($N=3$) strictly within the finite family of $36$ single-chain four-port stripping charts (by contrast, $1+3$ and $2+2$ internal partitions raise the uninserted graph dimensions from $30,25$ to $47,36$; closing each $O(3)$ chart separately takes $73,64$; evaluating all four moments simultaneously takes $107$; merging all color rows in the $O(3)$ chart takes $99$).
  \item \textbf{Global optimality:} optimality across all Feynman integral representations, arbitrary variable changes, or IBP identities is \emph{not} claimed. Nor does differential-system rank equal wall-clock time, minimal master-integral count, or transcendence degree.
\end{enumerate}

Table~\ref{ch20:tab_stage_counts} reports exact pipeline stage counts comparing the precursor $O(1/N^3)$ run with the full general-$N$ eight-loop run. Because every row counts a distinct mathematical object (topologies, marks, scalar centers, IBP indices, tangent directions, ODE rank) and relies on pre-computed scalar/lower-loop archives, these ratios must \emph{not} be collapsed into a single wall-clock speedup claim.

\begin{table}[htbp]
\centering
\footnotesize
\caption{Exact stage counts comparing the $O(1/N^3)$ precursor and general-$N$ eight-loop pipelines (distinct denominators; do not collapse into one speedup ratio).}
\label{ch20:tab_stage_counts}
\begin{tabular}{@{}p{0.26\textwidth}p{0.19\textwidth}p{0.22\textwidth}p{0.23\textwidth}@{}}
\toprule
Stage / Quantity & $O(1/N^3)$ (precursor) & General $N$ (this chapter) & Unit / Caveat \\
\midrule
Proper 2-pt graphs ($L=8$) & $550$ of $1{,}157$ & $1{,}157$ ($1{,}433$ for $L\le 8$) & Uncut biconnected topologies \\
Marked edge positions ($L=8$) & $2{,}032$ of $17{,}355$ & $17{,}355$ ($20{,}757$ for $L\le 8$) & Distinct internal mark slots \\
Scalar centers loaded & $864$ (+$12$ closures) & $258$ ($622$ $9$-pt pruned) & Pre-computed scalar DB \\
Distance requests & $7{,}784$ new IBP cols & $86{,}046$ dist.\ req. & Non-identical definitions \\
Raw IBP eq.\ indices & $304$ sectors & $935{,}332$ raw indices & Includes cross-batch repeats \\
5-vector residual rank & $0$ (eliminated) & $251$ on $2{,}053{\times}687$ (in $\Q^{688}$); $4$ obs. & Fixed by Pos $31,32,33,46$ \\
$P_{6,2}$ / $C_8^2$ tangent dim. & N/A & $20\to 7\to 2$;\; $20\to 3\to 2$ & Star odd-response quotient \\
Min.\ 4-port system dim. & N/A & $95$ (all $N$) / $73$ ($N=3$) & Single-chain 4-port class \\
\bottomrule
\end{tabular}
\end{table}

\section{Complete Exact Formulas Through $\tau^8$, $1/N^3$ Recovery, and Certified Bounds}\label{ch20:sec_results}

\subsection{$\MS$ Renormalization and Lagrange Fixed-Point Synthesis}

Writing $B = g_b/g$ and $R_A, R_B$ for the bare field and spin-$2$ inverse-propagator projections, the renormalization constants are assembled by two independent routes agreeing identically across $14$ checks per balance section: (1) logarithmic assembly $B_0 = 1$, $B_i = \frac{1}{2i\epsilon}\sum_{k=1}^i b_k(i-k+1)B_{i-k}$, $\ell_a = -K\log R_a(gB)$, $\gamma_{T,2,n} = 2n[\epsilon^{-1}g^n](\ell_B-\ell_A)$ (with higher-pole cancellation $2n\epsilon\ell_{a,n} - \sum_{j=1}^{n-2}(n-j)b_j\ell_{a,n-j} = 0$ verified); and (2) direct multiplicative assembly solving $g\partial_g\log B = b/(2\epsilon-b)$. At the Wilson--Fisher fixed point $b(g_*) = \tau$, Lagrange inversion gives
\begin{equation}\label{ch20:eq_lagrange}
  [\tau^m]\delta(N) = \sum_{j=2}^m \frac{j}{m}\,\gamma_{T,2,j}(N)\,
  [x^{m-j}]\!\left(b_1 + b_2 x + \dots + b_7 x^6\right)^{-m},
\end{equation}
matching direct substitution identically for $m = 2,\dots,8$.

\subsection{Key Summary Expressions: Weight-11 Transfer and Weight-10 $V_8$}

\begin{itemize}
  \item At $g^8$, $\gamma_{T,2,8}(N)$ contains \textbf{102 monomials across 20 period tags} (maximum weight~$10$; zero weight-$11$ or $P_{7,11}$ terms).
  \item At $\tau^8$, $\delta_8(N)$ contains \textbf{199 monomials in $F$-coordinates} (equivalent to \textbf{214 rows across 29 period tags} in strict-sum $Z$-coordinates, including~$1$).
  \item Every weight-$11$ term in $[\tau^8]\delta(N)$ transfers exclusively from the known seven-loop $\beta$-function $b_7 = [g^8]\beta(g) = [g^7](\beta(g)/g)$ via $[\tau^8\delta]\big|_{\mathrm{wt}=11} = -2\gamma_{T,2,2}(N)\,b_7\big|_{\mathrm{wt}=11}(3/Q)^9$. In particular, the conjecturally non-MZV period $P_{7,11}$ (expressible in multiple polylogarithms at sixth roots of unity~\cite{Panzer2015,PanzerThesis2015,Schnetz2018,ChenDerdaNepveuShen2026}) enters with exact coefficient
  \begin{equation}\label{ch20:eq_p711_transfer}
    [\tau^8 P_{7,11}]\,\delta = -\frac{16N(3N^3 + 205N^2 + 1891N + 4462)}{3(N+8)^9},
    \qquad [\tau^8 P_{7,11}]\,s = -\frac{2231}{12582912}.
  \end{equation}
  \item In $V = 3(N+2)\delta - 2N\eta$, $V_8$ contains $143$ rows across $17$ period tags with zero weight-$11$ terms and is strictly unchanged when $b_7$ is removed. Its weight-$10$ part reduces purely to $\{\zeta_5^2, \zeta_3\zeta_7\}$:
  \begin{equation}\label{ch20:eq_V8_wt10}
  \begin{aligned}
    [\tau^8]V\big|_{\mathrm{wt}=10}
    = \frac{N(N+2)}{(N+8)^8}\Bigl[
      &(6805N^2 + 104920N + 305660)\zeta_5^2\\
      &+ \tfrac{1}{4}(11781N^2 + 207284N + 661892)\zeta_3\zeta_7
    \Bigr].
  \end{aligned}
  \end{equation}
  At $N=3$, $Y(3) = 11^8 [\tau^8]V(3)\big|_{\mathrm{wt}=10} = \frac{20846595}{4}\zeta_3\zeta_7 + 10224975\zeta_5^2$.
\end{itemize}

\subsection{Complete Hierarchical Tables of $\gamma_{T,2}(g,N)$ and $\delta(N,\tau)$}

Tables~\ref{ch20:tab_gamma_low}--\ref{ch20:tab_delta8_full} list the complete exact general-$N$ expressions in strict-sum $Z$-coordinates through eight loops, reproduced verbatim from the programmatically generated ancillary tables of~\cite{Yu2027EightLoopT2GeneralN}.

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.79\textwidth}@{}}
\caption{Exact $\MS$ anomalous dimension $[g^k]\,\gamma_{T,2}(N)$ for $k = 2, \dots, 7$.}\label{ch20:tab_gamma_low}\\
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch20:tab_gamma_low} (continued).}}\\
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
2 & $1$ & $1/27\,N$ \\
\addlinespace[2pt]
3 & $1$ & $-5/243\,N -1/972\,N^{2}$ \\
\addlinespace[2pt]
4 & $1$ & $623/4374\,N +245/8748\,N^{2} -47/34992\,N^{3}$ \\
\addlinespace[2pt]
5 & $1$ & $-45035/78732\,N -1937/11664\,N^{2} -5/7776\,N^{3} -445/1259712\,N^{4}$ \\
 & $\zeta_3$ & $2/243\,N^{2} -2/729\,N^{3} +1/2916\,N^{4}$ \\
 & $\pi^4$ & $-22/10935\,N -1/2187\,N^{2}$ \\
\addlinespace[2pt]
6 & $1$ & $7499521/2834352\,N +2892797/2834352\,N^{2} +287221/5668704\,N^{3} -37937/22674816\,N^{4}$ \newline $-3239/45349632\,N^{5}$ \\
 & $\zeta_3$ & $6125/6561\,N +1732/6561\,N^{2} +521/13122\,N^{3} -1/5832\,N^{4}$ \newline $-1/104976\,N^{5}$ \\
 & $\pi^4$ & $77/7290\,N +467/131220\,N^{2} +29/131220\,N^{3} +1/1049760\,N^{5}$ \\
 & $\zeta_5$ & $-2176/2187\,N -2426/6561\,N^{2} -235/6561\,N^{3}$ \\
 & $\zeta_3^2$ & $-76/729\,N -86/2187\,N^{2} -4/2187\,N^{3}$ \\
 & $\pi^6$ & $310/137781\,N +275/413343\,N^{2} +10/413343\,N^{3}$ \\
\addlinespace[2pt]
7 & $1$ & $-1628289199/127545840\,N -3115900763/510183360\,N^{2} -579409039/1020366720\,N^{3} +40322479/4081466880\,N^{4}$ \newline $-4752169/8162933760\,N^{5} -21301/1632586752\,N^{6}$ \\
 & $\zeta_3$ & $-6263533/590490\,N -9935251/2361960\,N^{2} -174469/295245\,N^{3} -36041/2361960\,N^{4}$ \newline $+20711/18895680\,N^{5} -47/3779136\,N^{6}$ \\
 & $\pi^4$ & $-777109/17714700\,N -265763/14171760\,N^{2} -2411/1771470\,N^{3} +28213/283435200\,N^{4}$ \newline $-77/23619600\,N^{5} -1/37791360\,N^{6}$ \\
 & $\zeta_5$ & $6071/2187\,N +37967/21870\,N^{2} +370307/1180980\,N^{3} +4379/2361960\,N^{4}$ \newline $+1/13122\,N^{5} +1/34992\,N^{6}$ \\
 & $\zeta_3^2$ & $-150302/32805\,N -338393/196830\,N^{2} -78301/393660\,N^{3} -229/98415\,N^{4}$ \\
 & $\pi^6$ & $-109591/6200145\,N -543533/74401740\,N^{2} -128761/148803480\,N^{3} -281/7440174\,N^{4}$ \\
 & $\zeta_7$ & $725671/32805\,N +12769/1458\,N^{2} +6221/6561\,N^{3} +164/6561\,N^{4}$ \\
 & $\pi^4\zeta_3$ & $-2392/164025\,N -1814/492075\,N^{2} -59/492075\,N^{3} +4/492075\,N^{4}$ \\
 & $Z_{5,3}$ & $4208/2025\,N +56/75\,N^{2} +112/2025\,N^{3}$ \\
 & $\zeta_3\zeta_5$ & $5312/729\,N +2012/729\,N^{2} +2/9\,N^{3}$ \\
 & $\pi^8$ & $-542569/172226250\,N -2063/1822500\,N^{2} -2063/24603750\,N^{3}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.79\textwidth}@{}}
\caption{Complete exact eight-loop $\MS$ anomalous dimension $[g^8]\,\gamma_{T,2}(N)$ in strict-sum $Z$-coordinates ($102$ monomials across $20$ period tags).}\label{ch20:tab_gamma8_full}\\
\toprule
Wt & Period & Polynomial in $N$ \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch20:tab_gamma8_full} (continued).}}\\
\toprule
Wt & Period & Polynomial in $N$ \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
0 & $1$ & $14679105349/229582512\,N +9285828157/255091680\,N^{2} +15119921927/3061100160\,N^{3}$ \newline $+48006443/3061100160\,N^{4} -18956599/6122200320\,N^{5} -1220279/8162933760\,N^{6}$ \newline $-133727/58773123072\,N^{7}$ \\
3 & $\zeta_3$ & $95217917/1062882\,N +119037949/2657205\,N^{2} +35766073/4723920\,N^{3}$ \newline $+16401769/42515280\,N^{4} -195313/18895680\,N^{5} +1681/42515280\,N^{6}$ \newline $-445/136048896\,N^{7}$ \\
4 & $\pi^4$ & $930332/7971615\,N +19126183/318864600\,N^{2} +21653/8503056\,N^{3}$ \newline $-119149/102036672\,N^{4} -91111/5101833600\,N^{5} +911/283435200\,N^{6}$ \newline $-47/1360488960\,N^{7}$ \\
5 & $\zeta_5$ & $37189/1417176\,N -46824281/8503056\,N^{2} -92308327/42515280\,N^{3}$ \newline $-792307/10628820\,N^{4} +131177/7085880\,N^{5} -8/59049\,N^{6}$ \newline $-1/1259712\,N^{7}$ \\
6 & $\zeta_3^2$ & $5812232/59049\,N +40889341/885735\,N^{2} +1410397/196830\,N^{3}$ \newline $+2339567/7085880\,N^{4} +18289/14171760\,N^{5} -2/19683\,N^{6}$ \newline $+1/629856\,N^{7}$ \\
6 & $\pi^6$ & $161608/1594323\,N +8750288/167403915\,N^{2} +1866301/223205220\,N^{3}$ \newline $+168161/382637520\,N^{4} +9119/1071385056\,N^{5} +1/14880348\,N^{6}$ \newline $+1/119042784\,N^{7}$ \\
7 & $\zeta_7$ & $-213852047/944784\,N -357332909/3149280\,N^{2} -34776457/1889568\,N^{3}$ \newline $-1909901/1889568\,N^{4} -30617/944784\,N^{5}$ \\
7 & $\pi^4\zeta_3$ & $18304/295245\,N +6296/4428675\,N^{2} -20959/2952450\,N^{3}$ \newline $-1772/1476225\,N^{4} -1387/35429400\,N^{5}$ \\
8 & $Z_{5,3}$ & $496808/32805\,N +854558/164025\,N^{2} -6133/164025\,N^{3}$ \newline $-1502/18225\,N^{4}$ \\
8 & $\zeta_3\zeta_5$ & $2678021/19683\,N +6577697/118098\,N^{2} +36557/6561\,N^{3}$ \newline $+1439/118098\,N^{4} +136/59049\,N^{5}$ \\
8 & $\pi^8$ & $46504589/1860043500\,N +1415407523/111602610000\,N^{2} +163976593/74401740000\,N^{3}$ \newline $+17196017/111602610000\,N^{4} +439/318864600\,N^{5}$ \\
9 & $\zeta_9$ & $-186884975/531441\,N -27631933/177147\,N^{2} -22071817/1062882\,N^{3}$ \newline $-1283579/1417176\,N^{4}$ \\
9 & $\zeta_3^3$ & $-1326856/59049\,N -188452/19683\,N^{2} -61102/59049\,N^{3}$ \newline $-367/19683\,N^{4}$ \\
9 & $\pi^4\zeta_5$ & $-44176/98415\,N -20866/98415\,N^{2} -3223/118098\,N^{3}$ \newline $-911/1180980\,N^{4}$ \\
9 & $\pi^6\zeta_3$ & $101056/1240029\,N +40456/1240029\,N^{2} +1789/531441\,N^{3}$ \newline $+601/7440174\,N^{4}$ \\
10 & $Z_{7,3}$ & $-564752/137781\,N -232744/137781\,N^{2} -24440/137781\,N^{3}$ \newline $-376/137781\,N^{4}$ \\
10 & $\zeta_5^2$ & $-56861516/413343\,N -23203588/413343\,N^{2} -2378291/413343\,N^{3}$ \newline $-24412/413343\,N^{4}$ \\
10 & $\zeta_3\zeta_7$ & $520709/19683\,N +155267/19683\,N^{2} +17717/78732\,N^{3}$ \newline $-896/19683\,N^{4}$ \\
10 & $\pi^4\zeta_3^2$ & $48064/295245\,N +19808/295245\,N^{2} +416/59049\,N^{3}$ \newline $+32/295245\,N^{4}$ \\
10 & $\pi^{10}$ & $134736376/38670304365\,N +1024532/703096443\,N^{2} +6096628/38670304365\,N^{3}$ \newline $+22276/7734060873\,N^{4}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.79\textwidth}@{}}
\caption{Exact critical exponent $[\tau^k]\,\delta(N)$ for $k = 2, \dots, 7$ ($Q = N+8$).}\label{ch20:tab_delta_low}\\
\toprule
Ord & Period & Polynomial in $Q$ (times $Q^{-2(k-1)}$) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch20:tab_delta_low} (continued).}}\\
\toprule
Ord & Period & Polynomial in $Q$ (times $Q^{-2(k-1)}$) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
2 & $1$ & $-8/3 +1/3\,Q$ \\
\addlinespace[2pt]
3 & $1$ & $160 -196/3\,Q +53/9\,Q^{2} -1/36\,Q^{3}$ \\
\addlinespace[2pt]
4 & $1$ & $-12000 +6924\,Q -36038/27\,Q^{2} +4213/54\,Q^{3}$ \newline $+149/108\,Q^{4} -47/432\,Q^{5}$ \\
 & $\zeta_3$ & $-1152\,Q +464\,Q^{2} -40\,Q^{3}$ \\
\addlinespace[2pt]
5 & $1$ & $1008000 -735120\,Q +1805660/9\,Q^{2} -633758/27\,Q^{3}$ \newline $+6598/9\,Q^{4} +9911/216\,Q^{5} -1363/1296\,Q^{6} -445/5184\,Q^{7}$ \\
 & $\zeta_3$ & $207360\,Q -146688\,Q^{2} +106360/3\,Q^{3} -3486\,Q^{4}$ \newline $+139\,Q^{5} -10/3\,Q^{6} +1/12\,Q^{7}$ \\
 & $\pi^4$ & $-48/5\,Q^{3} +58/15\,Q^{4} -1/3\,Q^{5}$ \\
 & $\zeta_5$ & $26880\,Q^{2} -24800/3\,Q^{3} +560/3\,Q^{4} +160/3\,Q^{5}$ \\
\addlinespace[2pt]
6 & $1$ & $-90720000 +79480800\,Q -82838224/3\,Q^{2} +41845198/9\,Q^{3}$ \newline $-167423183/486\,Q^{4} +933355/648\,Q^{5} +554867/648\,Q^{6} +31735/7776\,Q^{7}$ \newline $-19127/15552\,Q^{8} -3239/62208\,Q^{9}$ \\
 & $\zeta_3$ & $-29030400\,Q +26990208\,Q^{2} -9706192\,Q^{3} +15335500/9\,Q^{4}$ \newline $-1366118/9\,Q^{5} +61349/9\,Q^{6} -3337/18\,Q^{7} +77/18\,Q^{8}$ \newline $-1/144\,Q^{9}$ \\
 & $\pi^4$ & $1728\,Q^{3} -6112/5\,Q^{4} +2659/9\,Q^{5} -581/20\,Q^{6}$ \newline $+139/120\,Q^{7} -1/36\,Q^{8} +1/1440\,Q^{9}$ \\
 & $\zeta_5$ & $-5644800\,Q^{2} +3127040\,Q^{3} -483800\,Q^{4} -30544/9\,Q^{5}$ \newline $+46288/9\,Q^{6} -2125/9\,Q^{7}$ \\
 & $\zeta_3^2$ & $-870912\,Q^{2} +576576\,Q^{3} -122400\,Q^{4} +28232/3\,Q^{5}$ \newline $-788/3\,Q^{6} +32/3\,Q^{7}$ \\
 & $\pi^6$ & $320/9\,Q^{4} -6200/567\,Q^{5} +20/81\,Q^{6} +40/567\,Q^{7}$ \\
 & $\zeta_7$ & $-211680\,Q^{3} -55860\,Q^{4} +43218\,Q^{5} -4116\,Q^{6}$ \\
\addlinespace[2pt]
7 & $1$ & $8553600000 -8728560000\,Q +3664091040\,Q^{2} -2387821672/3\,Q^{3}$ \newline $+2417471804/27\,Q^{4} -616662331/162\,Q^{5} -190960643/1458\,Q^{6} +80988625/7776\,Q^{7}$ \newline $+10902919/23328\,Q^{8} -426043/31104\,Q^{9} -169871/186624\,Q^{10} -21301/746496\,Q^{11}$ \\
 & $\zeta_3$ & $3732480000\,Q -4177059840\,Q^{2} +1912828032\,Q^{3} -461613792\,Q^{4}$ \newline $+563585224/9\,Q^{5} -126732958/27\,Q^{6} +4849868/27\,Q^{7} -704299/216\,Q^{8}$ \newline $+13627/432\,Q^{9} +139/108\,Q^{10} -47/1728\,Q^{11}$ \\
 & $\pi^4$ & $-241920\,Q^{3} +1124592/5\,Q^{4} -1213274/15\,Q^{5} +766775/54\,Q^{6}$ \newline $-683059/540\,Q^{7} +61349/1080\,Q^{8} -3337/2160\,Q^{9} +77/2160\,Q^{10}$ \newline $-1/17280\,Q^{11}$ \\
 & $\zeta_5$ & $870912000\,Q^{2} -655879680\,Q^{3} +508539040/3\,Q^{4} -329735572/27\,Q^{5}$ \newline $-50327962/27\,Q^{6} +9995981/27\,Q^{7} -248783/12\,Q^{8} +78017/216\,Q^{9}$ \newline $-17/6\,Q^{10} +1/16\,Q^{11}$ \\
 & $\zeta_3^2$ & $268738560\,Q^{2} -262794240\,Q^{3} +96945024\,Q^{4} -17088144\,Q^{5}$ \newline $+1542896\,Q^{6} -745016/9\,Q^{7} +32357/9\,Q^{8} -1471/18\,Q^{9}$ \\
 & $\pi^6$ & $-22400/3\,Q^{4} +111680/27\,Q^{5} -120950/189\,Q^{6} -6988/1701\,Q^{7}$ \newline $+11311/1701\,Q^{8} -2035/6804\,Q^{9}$ \\
 & $\zeta_7$ & $50803200\,Q^{3} +7210896\,Q^{4} -55180874/3\,Q^{5} +31099915/6\,Q^{6}$ \newline $-6208001/12\,Q^{7} +92309/6\,Q^{8} +340/3\,Q^{9}$ \\
 & $\pi^4\zeta_3$ & $-72576/5\,Q^{4} +48048/5\,Q^{5} -2040\,Q^{6} +7058/45\,Q^{7}$ \newline $-197/45\,Q^{8} +8/45\,Q^{9}$ \\
 & $Z_{5,3}$ & $-2654208/5\,Q^{4} +4431744/5\,Q^{5} -1244592/5\,Q^{6} +13464\,Q^{7}$ \newline $+3024/5\,Q^{8}$ \\
 & $\zeta_3\zeta_5$ & $46448640\,Q^{3} -25896960\,Q^{4} +5442816\,Q^{5} -571136\,Q^{6}$ \newline $+25796\,Q^{7} -26\,Q^{8}$ \\
 & $\pi^8$ & $118784/875\,Q^{4} -2093708/7875\,Q^{5} +839663/15750\,Q^{6} +28729/6300\,Q^{7}$ \newline $-2063/2250\,Q^{8}$ \\
 & $\zeta_9$ & $-15457280/3\,Q^{4} +178602368/27\,Q^{5} -47885120/27\,Q^{6} +845120/9\,Q^{7}$ \newline $+116416/27\,Q^{8}$ \\
 & $\zeta_3^3$ & $-270336\,Q^{4} +1039360/3\,Q^{5} -285184/3\,Q^{6} +5632\,Q^{7}$ \newline $+512/3\,Q^{8}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.79\textwidth}@{}}
\caption{Complete exact eight-loop critical exponent $[\tau^8]\,\delta(N)$ in strict-sum $Z$-coordinates ($Q = N+8$, common factor $Q^{-14}$, $214$ rows across $29$ period tags; equivalent to $199$ monomials in $F$-coordinates). Weight-$11$ entries (including the conjecturally non-MZV period $P_{7,11}$, expressible in multiple polylogarithms at sixth roots of unity) transfer strictly from the known seven-loop $\beta$-function $b_7$.}\label{ch20:tab_delta8_full}\\
\toprule
Wt & Period & Numerator polynomial in $Q = N+8$ (multiply by $Q^{-14}$) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch20:tab_delta8_full} (continued).}}\\
\toprule
Wt & Period & Numerator polynomial in $Q = N+8$ (multiply by $Q^{-14}$) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
0 & $1$ & $-833976000000 +970299000000\,Q -476580852000\,Q^{2}$ \newline $+126297900240\,Q^{3} -18835757260\,Q^{4} +152104881659/108\,Q^{5}$ \newline $-152411407699/8748\,Q^{6} -129267029119/34992\,Q^{7} +1300886815/23328\,Q^{8}$ \newline $+2847725311/279936\,Q^{9} +14913953/139968\,Q^{10} -3091147/186624\,Q^{11}$ \newline $-1325243/2239488\,Q^{12} -133727/8957952\,Q^{13}$ \\
\addlinespace[2pt]
3 & $\zeta_3$ & $-461894400000\,Q +596784672000\,Q^{2} -326105732160\,Q^{3}$ \newline $+97995722832\,Q^{4} -157884508580/9\,Q^{5} +16906111793/9\,Q^{6}$ \newline $-6056339809/54\,Q^{7} +463452721/162\,Q^{8} +28680659/1296\,Q^{9}$ \newline $-3374201/1296\,Q^{10} +112517/1728\,Q^{11} -889/2592\,Q^{12}$ \newline $-445/20736\,Q^{13}$ \\
\addlinespace[2pt]
4 & $\pi^4$ & $31104000\,Q^{3} -34808832\,Q^{4} +79701168/5\,Q^{5}$ \newline $-19233908/5\,Q^{6} +70448153/135\,Q^{7} -63366479/1620\,Q^{8}$ \newline $+1212467/810\,Q^{9} -704299/25920\,Q^{10} +13627/51840\,Q^{11}$ \newline $+139/12960\,Q^{12} -47/207360\,Q^{13}$ \\
5 & $\zeta_5$ & $-119750400000\,Q^{2} +111454272000\,Q^{3} -38987863200\,Q^{4}$ \newline $+16195347320/3\,Q^{5} +4449074053/27\,Q^{6} -31925958803/216\,Q^{7}$ \newline $+24257699911/1296\,Q^{8} -1327281887/1296\,Q^{9} +15226225/648\,Q^{10}$ \newline $-70381/324\,Q^{11} +127/36\,Q^{12} -1/192\,Q^{13}$ \\
\addlinespace[2pt]
6 & $\zeta_3^2$ & $-55427328000\,Q^{2} +68163482880\,Q^{3} -34056101376\,Q^{4}$ \newline $+8964261280\,Q^{5} -12164784712/9\,Q^{6} +3290498302/27\,Q^{7}$ \newline $-195577370/27\,Q^{8} +18734231/54\,Q^{9} -901595/72\,Q^{10}$ \newline $+82181/432\,Q^{11} -5/4\,Q^{12} +1/96\,Q^{13}$ \\
6 & $\pi^6$ & $1152000\,Q^{4} -6072960/7\,Q^{5} +127134760/567\,Q^{6}$ \newline $-11826259/729\,Q^{7} -24668909/10206\,Q^{8} +9756671/20412\,Q^{9}$ \newline $-238325/9072\,Q^{10} +10073/23328\,Q^{11} -1/378\,Q^{12}$ \newline $+1/18144\,Q^{13}$ \\
7 & $\zeta_7$ & $-8573040000\,Q^{3} -109453680\,Q^{4} +4062757524\,Q^{5}$ \newline $-33591790841/18\,Q^{6} +51988682977/144\,Q^{7} -9596197043/288\,Q^{8}$ \newline $+120712265/96\,Q^{9} -547457/288\,Q^{10} -65761/144\,Q^{11}$ \\
\addlinespace[2pt]
7 & $\pi^4\zeta_3$ & $4478976\,Q^{4} -4379904\,Q^{5} +8078752/5\,Q^{6}$ \newline $-1424012/5\,Q^{7} +385724/15\,Q^{8} -186254/135\,Q^{9}$ \newline $+32357/540\,Q^{10} -1471/1080\,Q^{11}$ \\
8 & $Z_{5,3}$ & $143327232\,Q^{4} -266001408\,Q^{5} +656230336/5\,Q^{6}$ \newline $-26802136\,Q^{7} +11490406/5\,Q^{8} -218573/5\,Q^{9}$ \newline $-12834/5\,Q^{10}$ \\
8 & $\zeta_3\zeta_5$ & $-15676416000\,Q^{3} +13064302080\,Q^{4} -4209141696\,Q^{5}$ \newline $+669460728\,Q^{6} -60621769\,Q^{7} +8165313/2\,Q^{8}$ \newline $-509731/3\,Q^{9} -4241/2\,Q^{10} +232/3\,Q^{11}$ \\
8 & $\pi^8$ & $-6414336/175\,Q^{4} +13550784/175\,Q^{5} -2288478478/70875\,Q^{6}$ \newline $+65922727/18900\,Q^{7} +408886477/1134000\,Q^{8} -188273387/2268000\,Q^{9}$ \newline $+1965001/567000\,Q^{10} +7/450\,Q^{11}$ \\
\addlinespace[2pt]
9 & $\zeta_9$ & $1391155200\,Q^{4} -2307817408\,Q^{5} +85949014928/81\,Q^{6}$ \newline $-5102622061/27\,Q^{7} +94917671/9\,Q^{8} +64482779/162\,Q^{9}$ \newline $-25508369/648\,Q^{10}$ \\
9 & $\zeta_3^3$ & $-806215680\,Q^{3} +814261248\,Q^{4} -368352000\,Q^{5}$ \newline $+859851520/9\,Q^{6} -40897048/3\,Q^{7} +2472140/3\,Q^{8}$ \newline $-23926/9\,Q^{9} -6509/9\,Q^{10}$ \\
9 & $\pi^4\zeta_5$ & $387072\,Q^{5} -968448/5\,Q^{6} +42128/5\,Q^{7}$ \newline $+84182/15\,Q^{8} -10381/30\,Q^{9} -305/12\,Q^{10}$ \\
9 & $\pi^6\zeta_3$ & $61440\,Q^{5} -719360/21\,Q^{6} +453568/63\,Q^{7}$ \newline $-142784/189\,Q^{8} +6449/189\,Q^{9} -13/378\,Q^{10}$ \\
\addlinespace[2pt]
10 & $Z_{7,3}$ & $1191168/7\,Q^{6} -218080\,Q^{7} +418864/7\,Q^{8}$ \newline $-24816/7\,Q^{9} -752/7\,Q^{10}$ \\
10 & $\zeta_5^2$ & $-609638400\,Q^{4} +295430400\,Q^{5} -831072608/21\,Q^{6}$ \newline $+19347916/3\,Q^{7} -45767264/21\,Q^{8} +4379191/21\,Q^{9}$ \newline $-11468/7\,Q^{10}$ \\
10 & $\zeta_3\zeta_7$ & $-411505920\,Q^{4} -42922656\,Q^{5} +350945728/3\,Q^{6}$ \newline $-91320985/3\,Q^{7} +3098326\,Q^{8} -571753/4\,Q^{9}$ \newline $+9688/3\,Q^{10}$ \\
10 & $\pi^4\zeta_3^2$ & $-33792/5\,Q^{6} +25984/3\,Q^{7} -35648/15\,Q^{8}$ \newline $+704/5\,Q^{9} +64/15\,Q^{10}$ \\
10 & $\pi^{10}$ & $-30399872/218295\,Q^{6} +50169872/280665\,Q^{7} -94399784/1964655\,Q^{8}$ \newline $+1688312/654885\,Q^{9} +44552/392931\,Q^{10}$ \\
\addlinespace[2pt]
11 & $P_{7,11}$ & $39168\,Q^{5} -39584\,Q^{6} +30032/3\,Q^{7}$ \newline $-1744/3\,Q^{8} -16\,Q^{9}$ \\
11 & $Z_{5,3,3}$ & $-208168704/5\,Q^{5} +338255712/5\,Q^{6} -92902416/5\,Q^{7}$ \newline $+3770712/5\,Q^{8} +370428/5\,Q^{9}$ \\
11 & $\zeta_{11}$ & $16717876236/5\,Q^{5} -52674139751/10\,Q^{6} +28497340321/20\,Q^{7}$ \newline $-1072118377/20\,Q^{8} -60911919/10\,Q^{9}$ \\
11 & $\zeta_3 Z_{5,3}$ & $62705664/5\,Q^{5} -121056768/5\,Q^{6} +32925312/5\,Q^{7}$ \newline $-943488/5\,Q^{8} -175392/5\,Q^{9}$ \\
11 & $\zeta_3^2\zeta_5$ & $34300800\,Q^{5} -41872560\,Q^{6} +9379560\,Q^{7}$ \newline $+61140\,Q^{8} -80790\,Q^{9}$ \\
11 & $\pi^2\zeta_9$ & $-312253056\,Q^{5} +507383568\,Q^{6} -139353624\,Q^{7}$ \newline $+5656068\,Q^{8} +555642\,Q^{9}$ \\
11 & $\pi^4\zeta_7$ & $-34694784/25\,Q^{5} +56375952/25\,Q^{6} -15483736/25\,Q^{7}$ \newline $+628452/25\,Q^{8} +61738/25\,Q^{9}$ \\
11 & $\pi^6\zeta_5$ & $3854976/35\,Q^{5} -18791984/105\,Q^{6} +15483736/315\,Q^{7}$ \newline $-69828/35\,Q^{8} -61738/315\,Q^{9}$ \\
11 & $\pi^8\zeta_3$ & $-400896/125\,Q^{5} +773952/125\,Q^{6} -631504/375\,Q^{7}$ \newline $+6032/125\,Q^{8} +3364/375\,Q^{9}$ \\
\end{longtable}
\endgroup

\subsection{Exact Recovery of the Precursor $O(1/N^3)$ Results}

Expanding Tables~\ref{ch20:tab_gamma_low}--\ref{ch20:tab_delta8_full} in $y = 1/N$ ($Q = 8 + y^{-1}$) reproduces identically all $21$ entries of $\delta$ and all $21$ entries of $\gamma_{T,2}$ ($r=1,2,3$; $k=2,\dots,8$) of the precursor $O(1/N^3)$ calculation~\cite{Yu2027PaperVIv1}. At eight loops:
\begin{align}
  [\tau^8 y^3]\,\delta &= -\frac{1502459}{186624} + \frac{358879}{5184}\zeta_3 + \frac{3979}{576}\zeta_4
    - \frac{88777}{324}\zeta_5 + \frac{91109}{432}\zeta_3^2 + \frac{389995}{864}\zeta_6\nonumber\\
  &\quad - \frac{1471}{12}\zeta_3\zeta_4 - \frac{65761}{144}\zeta_7 + \frac{232}{3}\zeta_3\zeta_5 + 147\zeta_8
    \approx 186.4929850798507984074,\label{ch20:eq_n3_delta}\\
  [g^8 N^5]\,\gamma_{T,2} &= -\frac{18956599}{6122200320} - \frac{195313}{18895680}\zeta_3
    - \frac{91111}{56687040}\zeta_4 + \frac{131177}{7085880}\zeta_5\nonumber\\
  &\quad + \frac{18289}{14171760}\zeta_3^2 + \frac{45595}{5668704}\zeta_6 - \frac{1387}{393660}\zeta_3\zeta_4\nonumber\\
  &\quad - \frac{30617}{944784}\zeta_7 + \frac{136}{59049}\zeta_3\zeta_5 + \frac{3073}{236196}\zeta_8
    \approx -0.0093439169675547645.\label{ch20:eq_n3_gamma}
\end{align}
The absence of $Z_{5,3}, Z_{7,3}, Z_{5,3,3}$, and $P_{7,11}$ at $O(1/N^3)$ is strictly a \emph{large-$N$ suppression} effect (they enter at $y^4$ or higher in $\delta$). The precursor statement that no conjecturally non-MZV periods appear through $\tau^8$ is explicitly \emph{retracted} at general $N$.

\subsection{Specializations ($N=2$, $N=3$, Polymer Limit $s(\tau)$) and Certified Bounds}

Tables~\ref{ch20:tab_spec_n2}--\ref{ch20:tab_spec_slope} provide the exact specializations at $N=2$ (XY model, $Q=10$), $N=3$ (Heisenberg model, $Q=11$), and the polymer limit $s(\tau) = \partial_N\delta(0,\tau)$. Recall that at $N=1$ the representation $T$ does not exist, and at $N=-8$ the expansion in $Q=N+8$ breaks down. Table~\ref{ch20:tab_bounds} strictly separates the certified directed-rounding interval excluding $P_{7,11}$ (independently confirmed by Hurwitz-zeta evaluation of $Z_{5,3}, Z_{7,3}, Z_{5,3,3}$), the exact rational coefficient of $P_{7,11}$, the external numerical reference $P_{7,11}^{\mathrm{ref}} \approx 200.357566429$~\cite{Schnetz2008,PanzerThesis2015}, and the resulting combined reference value (note the corrected $\delta_8(2)$ combined value $-0.3263391$). No $D=3$ extrapolation is implied.

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c >{\raggedright\arraybackslash}p{0.89\textwidth}@{}}
\caption{Exact coefficients of $\delta(2,\tau)$ (XY model, $Q=10$) through $\tau^8$ in strict-sum $Z$-coordinates.}\label{ch20:tab_spec_n2}\\
\toprule
$k$ & Exact coefficient $[\tau^k]$ \\
\midrule
\endfirsthead
\multicolumn{2}{@{}l}{\small\textit{Table~\ref{ch20:tab_spec_n2} (continued).}}\\
\toprule
$k$ & Exact coefficient $[\tau^k]$ \\
\midrule
\endhead
\bottomrule
\endlastfoot
2 & $1/150$ \\
\addlinespace[2pt]
3 & $61/9000$ \\
\addlinespace[2pt]
4 & $4231/900000 -16/3125\,\zeta_3$ \\
\addlinespace[2pt]
5 & $415691/162000000 -2257/375000\,\zeta_3 -2/46875\,\pi^4$ \newline $+152/9375\,\zeta_5$ \\
\addlinespace[2pt]
6 & $21753629/16200000000 -603221/112500000\,\zeta_3 -2257/45000000\,\pi^4$ \newline $+2351/140625\,\zeta_5 +5924/1171875\,\zeta_3^2 +38/1771875\,\pi^6$ \newline $-882/15625\,\zeta_7$ \\
\addlinespace[2pt]
7 & $81963589/116640000000 -24089311/6750000000\,\zeta_3 -603221/13500000000\,\pi^4$ \newline $+3115193/337500000\,\zeta_5 +619309/35156250\,\zeta_3^2 +2531/106312500\,\pi^6$ \newline $-170777/3125000\,\zeta_7 +1481/17578125\,\pi^4\zeta_3 +57672/1953125\,Z_{5,3}$ \newline $+6244/390625\,\zeta_3\zeta_5 -73847/4101562500\,\pi^8 +435872/2109375\,\zeta_9$ \newline $+12032/1171875\,\zeta_3^3$ \\
\addlinespace[2pt]
8 & $73846933829/174960000000000 -1289758217/405000000000\,\zeta_3 -24089311/810000000000\,\pi^4$ \newline $+2236501/450000000\,\zeta_5 +130238879/16875000000\,\zeta_3^2 +258787/18225000000\,\pi^6$ \newline $+340561/23437500\,\zeta_7 +619309/2109375000\,\pi^4\zeta_3 -296219/19531250\,Z_{5,3}$ \newline $-348064/1953125\,\zeta_3\zeta_5 -9830203/1265625000000\,\pi^8 +84820309/632812500\,\zeta_9$ \newline $+392126/17578125\,\zeta_3^3 -12857/11718750\,\pi^4\zeta_5 +223/10546875\,\pi^6\zeta_3$ \newline $-17672/2734375\,Z_{7,3} +1851898/8203125\,\zeta_5^2 +393631/11718750\,\zeta_3\zeta_7$ \newline $+1504/5859375\,\pi^4\zeta_3^2 +4261132/767443359375\,\pi^{10} -568/5859375\,P_{7,11}$ \newline $+2654568/9765625\,Z_{5,3,3} -1668882871/78125000\,\zeta_{11} -1079568/9765625\,\zeta_3 Z_{5,3}$ \newline $-15096/78125\,\zeta_3^2\zeta_5 +3981852/1953125\,\pi^2\zeta_9 +442428/48828125\,\pi^4\zeta_7$ \newline $-21068/29296875\,\pi^6\zeta_5 +6902/244140625\,\pi^8\zeta_3$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c >{\raggedright\arraybackslash}p{0.89\textwidth}@{}}
\caption{Exact coefficients of $\delta(3,\tau)$ (Heisenberg model, $Q=11$) through $\tau^8$ in strict-sum $Z$-coordinates.}\label{ch20:tab_spec_n3}\\
\toprule
$k$ & Exact coefficient $[\tau^k]$ \\
\midrule
\endfirsthead
\multicolumn{2}{@{}l}{\small\textit{Table~\ref{ch20:tab_spec_n3} (continued).}}\\
\toprule
$k$ & Exact coefficient $[\tau^k]$ \\
\midrule
\endhead
\bottomrule
\endlastfoot
2 & $1/121$ \\
\addlinespace[2pt]
3 & $1403/175692$ \\
\addlinespace[2pt]
4 & $1321981/255104784 -888/161051\,\zeta_3$ \\
\addlinespace[2pt]
5 & $938465543/370412146368 -441313/77948684\,\zeta_3 -37/805255\,\pi^4$ \newline $+29520/1771561\,\zeta_5$ \\
\addlinespace[2pt]
6 & $605461874581/537838436526336 -155986329/37727163056\,\zeta_3 -441313/9353842080\,\pi^4$ \newline $+2970081/214358881\,\zeta_5 +1058796/214358881\,\zeta_3^2 +820/37202781\,\pi^6$ \newline $-1075158/19487171\,\zeta_7$ \\
\addlinespace[2pt]
7 & $32027510121085/70994673621476352 -299434915873/164339522271936\,\zeta_3 -51995443/1509086522240\,\pi^4$ \newline $+1552708673/414998793616\,\zeta_5 +796921701/51874849202\,\zeta_3^2 +155503/7716919716\,\pi^6$ \newline $-369066259/9431790764\,\zeta_7 +88233/1071794405\,\pi^4\zeta_3 +29376648/1071794405\,Z_{5,3}$ \newline $+33472710/2357947691\,\zeta_3\zeta_5 -1846323/107179440500\,\pi^8 +370140608/1929229929\,\zeta_9$ \newline $+184832/19487171\,\zeta_3^3$ \\
\addlinespace[2pt]
8 & $20028863033620415/103084266098383663104 -10498523492771/7230938979965184\,\zeta_3 -299434915873/19720742672632320\,\pi^4$ \newline $-8926567115/18259946919104\,\zeta_5 +17520349925/9129973459552\,\zeta_3^2 +535024069/78434771993424\,\pi^6$ \newline $+978007464821/27389920378656\,\zeta_7 +265640567/1037496984040\,\pi^4\zeta_3 -516873111/25937424601\,Z_{5,3}$ \newline $-46022396654/285311670611\,\zeta_3\zeta_5 -14650681933/3921738599671200\,\pi^8 +353306202665/5602483713816\,\zeta_9$ \newline $+15185140381/855935011833\,\zeta_3^3 -48278403/47158953820\,\pi^4\zeta_5 +619865/33011267674\,\pi^6\zeta_3$ \newline $-814416/136410197\,Z_{7,3} +36464185559/181561972207\,\zeta_5^2 +3273130945/103749698404\,\zeta_3\zeta_7$ \newline $+23104/97435855\,\pi^4\zeta_3^2 +723322136/140380415783685\,\pi^{10} -192976/2357947691\,P_{7,11}$ \newline $+2713705812/11789738455\,Z_{5,3,3} -427196881341/23579476910\,\zeta_{11} -1108652832/11789738455\,\zeta_3 Z_{5,3}$ \newline $-392839650/2357947691\,\zeta_3^2\zeta_5 +4070558718/2357947691\,\pi^2\zeta_9 +452284302/58948692275\,\pi^4\zeta_7$ \newline $-150761434/247584507555\,\pi^6\zeta_5 +7087948/294743461375\,\pi^8\zeta_3$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c >{\raggedright\arraybackslash}p{0.89\textwidth}@{}}
\caption{Exact coefficients of $s(\tau) = \partial_N\delta(0,\tau)$ (polymer limit) through $\tau^8$ in strict-sum $Z$-coordinates.}\label{ch20:tab_spec_slope}\\
\toprule
$k$ & Exact coefficient $[\tau^k]$ \\
\midrule
\endfirsthead
\multicolumn{2}{@{}l}{\small\textit{Table~\ref{ch20:tab_spec_slope} (continued).}}\\
\toprule
$k$ & Exact coefficient $[\tau^k]$ \\
\midrule
\endhead
\bottomrule
\endlastfoot
2 & $1/192$ \\
\addlinespace[2pt]
3 & $53/9216$ \\
\addlinespace[2pt]
4 & $7729/1769472 -11/2048\,\zeta_3$ \\
\addlinespace[2pt]
5 & $228059/84934656 -187/24576\,\zeta_3 -11/245760\,\pi^4$ \newline $+155/8192\,\zeta_5$ \\
\addlinespace[2pt]
6 & $12887729/8153726976 -8843/1048576\,\zeta_3 -187/2949120\,\pi^4$ \newline $+10129/393216\,\zeta_5 +1649/262144\,\zeta_3^2 +155/6193152\,\pi^6$ \newline $-38661/524288\,\zeta_7$ \\
\addlinespace[2pt]
7 & $361026373/391378894848 -212921/28311552\,\zeta_3 -8843/125829120\,\pi^4$ \newline $+873179/37748736\,\zeta_5 +10553/393216\,\zeta_3^2 +10657/297271296\,\pi^6$ \newline $-2629693/25165824\,\zeta_7 +1649/15728640\,\pi^4\zeta_3 +28413/655360\,Z_{5,3}$ \newline $+1869/65536\,\zeta_3\zeta_5 -38917/1572864000\,\pi^8 +1075387/3538944\,\zeta_9$ \newline $+751/49152\,\zeta_3^3$ \\
\addlinespace[2pt]
8 & $87931945465/150289495621632 -418935881/57982058496\,\zeta_3 -212921/3397386240\,\pi^4$ \newline $+35391733/1811939328\,\zeta_5 +59594197/2415919104\,\zeta_3^2 +944987/28538044416\,\pi^6$ \newline $-197182433/4831838208\,\zeta_7 +10553/23592960\,\pi^4\zeta_3 -54029/10485760\,Z_{5,3}$ \newline $-6695831/25165824\,\zeta_3\zeta_5 -94110151/4756340736000\,\pi^8 +15660749/42467328\,\zeta_9$ \newline $+3267445/75497472\,\zeta_3^3 -1645/1048576\,\pi^4\zeta_5 +89/2359296\,\pi^6\zeta_3$ \newline $-35297/3670016\,Z_{7,3} +15821971/44040192\,\zeta_5^2 +3483179/100663296\,\zeta_3\zeta_7$ \newline $+751/1966080\,\pi^4\zeta_3^2 +16842047/2060090081280\,\pi^{10} -2231/12582912\,P_{7,11}$ \newline $+10450947/20971520\,Z_{5,3,3} -52366391487/1342177280\,\zeta_{11} -262899/1310720\,\zeta_3 Z_{5,3}$ \newline $-2844915/8388608\,\zeta_3^2\zeta_5 +31352841/8388608\,\pi^2\zeta_9 +3483649/209715200\,\pi^4\zeta_7$ \newline $-3483649/2642411520\,\pi^6\zeta_5 +40339/786432000\,\pi^8\zeta_3$ \\
\end{longtable}
\endgroup

\begin{table}[htbp]
\centering
\footnotesize
\caption{Separated certified bounds (excluding $P_{7,11}$), exact rational $P_{7,11}$ coefficients, and combined reference values at $\tau^8$ using $P_{7,11}^{\mathrm{ref}} \approx 200.357566429$~\cite{Schnetz2008,PanzerThesis2015}. No $D=3$ extrapolation is implied.}
\label{ch20:tab_bounds}
\begin{tabular}{@{}l c c c c@{}}
\toprule
$\tau^8$ coeff. & Certified interval (excl.\ $P_{7,11}$) & Exact $P_{7,11}$ coeff. & $P_{7,11}^{\mathrm{ref}}$ contrib. & Combined ref. \\
\midrule
$\delta_8(2)$ (XY) & $[-0.3069166923537,\,-0.3069166923536]$ & $-568/5859375$ & $-0.0194224$ & $-0.3263391$ \\
$\delta_8(3)$ (Heis.) & $[-0.2699969818090,\,-0.2699969818089]$ & $-192976/2357947691$ & $-0.0163974$ & $-0.2863944$ \\
$s_8 = \partial_N\delta_8(0)$ & $[-0.5449902653568,\,-0.5449902653567]$ & $-2231/12582912$ & $-0.0355242$ & $-0.5805145$ \\
$V_8(3)$ & $[0.1845999252649,\,0.1845999252650]$ & $0$ & $0$ & $0.1845999$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification, Literature Overlap, and Open Items}\label{ch20:sec_checks}

\subsection{General-$N$ No-$\pi$ Check and Internal Consistency}

The no-$\pi$ theorem of Baikov and Chetyrkin~\cite{BaikovChetyrkin2018} and Jack~\cite{Jack2024} holds \emph{identically as a rational function of $Q = N+8$} across all orders $\tau^2,\dots,\tau^8$ in $\delta(N,\tau)$, $\eta(N,\tau)$, and $V(N,\tau)$ under the universal $\hat\zeta$-basis substitution ($\tau = 2\epsilon$, $\zeta_{2k}=\pi^{2k}c_{2k}$):
\begin{align}
  \zeta_3 &= \hat\zeta_3 - \frac{3}{4}\tau\zeta_4 + \frac{5}{16}\tau^3\zeta_6 - \frac{21}{64}\tau^5\zeta_8, &
  \zeta_5 &= \hat\zeta_5 - \frac{5}{4}\tau\zeta_6 + \frac{35}{32}\tau^3\zeta_8,\nonumber\\
  \zeta_7 &= \hat\zeta_7 - \frac{7}{4}\tau\zeta_8 + \frac{63}{32}\tau^3\zeta_{10}, &
  \zeta_9 &= \hat\zeta_9 - \frac{9}{4}\tau\zeta_{10},\label{ch20:eq_no_pi}\\
  F_{5,3} &= \hat F_{5,3} - \frac{29}{60}\zeta_8 - \frac{3}{4}\tau\zeta_4\hat\zeta_5, &
  F_{7,3} &= \hat F_{7,3} - \frac{793}{1316}\zeta_{10},\nonumber
\end{align}
with $F_{5,3,3} = \hat F_{5,3,3}$. Note that the shifts of $F_{5,3}$ and $F_{7,3}$ are universal across all three observables and all $N$.

Internal consistency checks include exact agreement with the lower-loop general-$N$ expressions of Chapter~\ref{ch:on7_lt}, with the $O(1/N)$ and $O(1/N^2)$ literature through order $\tau^8$, and with the published $N=1$ scalar data; the all-order $N=0$ Ward identity, Lagrange inversion, $b_7$ transfer, weight-$10$ $V_8$ reduction, and the $95/73$ Hankel-rank certificates; and independent \textsc{HyperlogProcedures}~0.8 recomputation of the four five-spoke wheel variation charts, both eight-point completions $P_{6,2}$ and $C_8^2$, and the six five-loop position-space masters $\mathrm{Pos}\,31,32,33,46,67,73$ to exact symbolic zero difference. The $C_8^2$ cut $q=(2,5,3,4)$ also matches the conformal $2\times2$ fishnet formula $224\zeta_3\zeta_7-80\zeta_5^2$~\cite{BassoDixon2017,BassoEtAl2021}. Archival consistency records are collected in Companion Supplement~S3; the two balance sections share the $258$-center scalar database, so their agreement checks the cancellation mechanism rather than constituting an independent evaluation of all integrals.

\subsection{Literature Overlap and Genuine Increment}

Table~\ref{ch20:tab_lit} summarizes direct comparisons with the closest published literature; no claim of absolute priority is made.

\begin{table}[htbp]
\centering
\footnotesize
\caption{Comparison of this chapter with the closest published literature.}
\label{ch20:tab_lit}
\begin{tabular}{@{}p{0.25\textwidth}p{0.18\textwidth}p{0.13\textwidth}p{0.12\textwidth}p{0.12\textwidth}p{0.08\textwidth}@{}}
\toprule
Reference & Operator / Model & Rep. / Spin & Conv. & $N$ scope & Loops \\
\midrule
This chapter & $O(N)$ $T_2$ & $T$, $s=2$ & $\tau=4-D$ & General $N$ & $8$ \\
Precursor~\cite{Yu2027PaperVIv1} & $O(N)$ $T_2$ & $T$, $s=2$ & $\tau=4-D$ & $O(1/N^3)$ & $8$ \\
Chapter~\ref{ch:on7_lt}~\cite{Yu2027SevenLoopON} & $S_4,T_2,T_4,A_3$ & $S,T,T_4,A$ & $\tau=4-D$ & General $N$ & $7$ \\
VPH81/82~\cite{VasilievPismakHonkonen1981a,VasilievPismakHonkonen1981b,VasilievPismakHonkonen1982} & $\eta,\nu,\omega$ & $S$, $s=0$ & $D=4-2\epsilon$ & $1/N^2,1/N^3$ & All $\tau$ \\
Lang--R\"uhl~\cite{LangRuhl1993} & HS currents & $S,T$, all $s$ & $2<D<4$ & $O(1/N)$ & All $\tau$ \\
MSS~\cite{ManashovSkvortsovStrohmaier2017} & HS currents & $S,T$, all $s$ & $D=4-2\epsilon$ & $1/N,1/N^2$ & All $\tau$ \\
DGM~\cite{DerkachovGraceyManashov1998} & Gradient ops & $S$, all $s$ & $D=4-\varepsilon$ & $N=1$ & $4$ \\
KP17~\cite{KompanietsPanzer2017}; S23~\cite{Schnetz2022} & $\beta,\gamma_m$ (7L); $\gamma_\varphi$ (8L) & $S$, $s=0$ & $D=4-\varepsilon$ & General $N$ & $6,7$--$8$ \\
HvL~\cite{HenrikssonVanLoon2019}; H23~\cite{Henriksson2023} & $O(N)$ CFT data & $S,T$, all $s$ & $D=4-\varepsilon$ & General $N$ & $4$--$5$ \\
MMS~\cite{ManashovMochShumilov2025} & Twist-2, small $s$ & $S,T,A$ & $D=4-2\epsilon$ & General $N$ & $4$ \\
HKN~\cite{HenrikssonKousvosNepveu2026} & Higher-dim.\ $\varphi^4$ & Incl.\ $T_2$ & $D=4-\varepsilon$ & General $N$ & $5$ ($T_2$) \\
Shapoval et al.~\cite{ShapovalEtAl2026} & Ising $\eta,\nu,\omega$ & $S$, $s=0$ & $D=4-\varepsilon$ & $N=1$ & $7$--$8$ \\
CDNS~\cite{ChenDerdaNepveuShen2026} & Ising OPE / even $s$ & $S$, even $s$ & $D=4-\varepsilon$ & $N=1$ (+$O(N)$) & $5$ (+6L) \\
HJLS~\cite{HuangJinLiSchnetz2026} & Charged scalar ops & Charged, $s=0$ & $D=4-\varepsilon$ & General $N$ & $7$ \\
\bottomrule
\end{tabular}
\end{table}

Derkachov, Gracey, and Manashov~\cite{DerkachovGraceyManashov1998} studied
$N=1$ singlet gradient operators at four loops, where $T_2$ does not exist;
Gracey~\cite{Gracey2002} treated the scalar crossover operator $T_0$ at
$O(1/N^2)$; Schnetz~\cite{Schnetz2018,Schnetz2022} established general-$N$
seven-loop $\beta,\gamma_m$ and eight-loop $\gamma_\varphi$, supplying the
$b_7$ input rather than $T_2$; Chen, Derda, Roosmale Nepveu, and
Shen~\cite{ChenDerdaNepveuShen2026} obtained Ising OPE data through
$\varepsilon^6$ and even-spin Ising anomalous dimensions through five loops
with six-loop even-$\zeta$ predictions; and Huang, Jin, Li, and
Schnetz~\cite{HuangJinLiSchnetz2026} treated derivative-free charged scalar
operators at seven loops.  The genuine candidate increment is therefore
(1) the full general-$N$ eight-loop expressions for $\gamma_{T,2}(g,N)$
($102$ monomials) and $\delta(N,\tau)$ ($199$ $F$-monomials / $214$
$Z$-rows, including $N=2,3$ and the polymer slope $s(\tau)$), (2) the
separated algebraic $b_{L-1}$ and graph-level top-layer common-constant
cancellations isolating the closed-form weight-$10$ formula
\eqref{ch20:eq_V8_wt10} for $V$, and (3) the $95$- and $73$-dimensional
discrete optimal four-port systems verified by bidirectional
characteristic-$0$ Hankel-rank certificates.  The open items are
complementary-engine recomputation, chart-specific analytic existence in
$\cS^r$, the arithmetic nature of $P_{7,11}$, and the unfinished long-chain
extension excluded from all claims.

\subsection*{Open items}
\begin{enumerate}
  \item \emph{Complementary-engine recomputation of full general-$N$
  eight-loop $T_2$.}  Independent recomputation of the complete general-$N$
  eight-loop $T_2$ coefficients and the $258$-center scalar angular atlas by
  a wholly separate engine, most naturally graphical functions with
  spin~\cite{Schnetz2025}, remains the principal requirement prior to formal
  journal submission.
  \item \emph{Chart-specific analytic existence in $\cS^r$.}  The algebraic
  Hankel ranks $95$ and $73$ are unconditionally certified over $\Q$ and lift
  to $\C$, but verifying the analytic existence hypothesis of
  Proposition~\ref{ch10:prop_sv_transport} for each individual chart remains
  separate from the rank certificate.
  \item \emph{Arithmetic nature of $P_{7,11}$.}  Whether
  $P_{7,11}\notin\cZ$ in the $\Q$-algebra of MZVs, and any stronger
  transcendence or independence statement, remains open.
  \item \emph{Unfinished long-chain extension.}  The separate long-chain study
  is excluded from all results claimed here.
\end{enumerate}

\section{Derivation Architecture and Complete Proofs}\label{ch20:rest:proofs}
\phantomsection\label{ch20:rest:derivation}

\paragraph{Physical problem, conventions, and representative integrals.}
The operator is the internal symmetric-traceless Lorentz spin-$2$ bilinear
$\cO_{T,2}^{ab}=\varphi^{(a}(z\cdot\partial)^2\varphi^{b)}
-\delta^{ab}N^{-1}\varphi^c(z\cdot\partial)^2\varphi^c$, with $z^2=0$.
Its fixed-point anomalous dimension shift
$\delta(N,\tau)=\gamma_{T,2}(g_*,N)$ controls traceless kinetic anisotropy,
while $\eta=2\gamma_\varphi(g_*,N)$ controls the elementary field.  The
model is massless $O(N)$ $\varphi^4$ theory in
$D=4-\tau=4-2e$ with
$S_{\mathrm{int}}=\int\dd^Dx\,
\frac{16\pi^2g\mu^{2e}}{4!}(\frac{e^{\gamma_E}}{4\pi})^e
(\varphi^a\varphi^a)^2$ and
$\beta(g)=-\tau g+\sum_{k\ge1}b_k(N)g^{k+1}$, $b_1=(N+8)/3$,
$b_2=-(3N+14)/3$.  At eight loops there are $1{,}157$ proper biconnected
two-point $\varphi^4$ graphs ($1{,}433$ for $L\le8$) and $17{,}355$ marked
edge positions ($20{,}757$ for $L\le8$).  Each marked graph yields the colour
weights $S(G),T_j(G),A_j(G)\in\Z[N]$ of
Eqs.~\eqref{ch20:eq_Z_H}--\eqref{ch20:eq_S_T_A}, and after peeling two-leg
subblocks the position-space distance integral
\[
  I_G(b,w)=(e\,e^{\gamma_Ee})^{n-2}
  \int\prod_{i=2}^{n-1}\frac{\dd^Dx_i}{\pi^{D/2}}
  \prod_{ij\ne01}D_{ij}^{-b_{ij}-ew_{ij}},
  \qquad D_{ij}=(x_i-x_j)^2 .
\]
The forward spin-$2$ insertion is propagated as $(z\cdot k)^2/(k^2)^2$ in
full $D$ dimensions.  Vertex-deficit coordinates
$d_v=-2-\sum_{a\ni v}w_a$ separate the balance point $b_H=(-B,0)$ from the
physical point $(-B,2)$.  The target combination is
$V(N,\tau)=3(N+2)\delta-2N\eta$.

\paragraph{Reduction architecture: structural versus direct.}
The chain from the $1{,}157$ graphs to the final coefficients has the
following exact division of labour.
(i) Colour projection uses the exact circuit-partition polynomials
$S=N C_j+B_j+D_j$, $T_j=B_j+D_j$, $A_j=B_j-D_j$ and the state bound
$\#\mathrm{states}\le(4L-1)(L+1)(w+1)!!$; this is algebraic and discards no
graph at general $N$.
(ii) Fixed-$1/N^r$ transfer-graph pruning uses unimodular momentum
elimination, the excess-valence identity, bubble integration
$B(q)=e^{\gamma_Ee}\Gamma(e)\Gamma(1-e)^2/\Gamma(2-2e)(q^2)^{-e}$, and the
$d=2$ spin ratio to bound genuine new tensor vectors by $3r-3$; these bounds
are structural and are used only for fixed-$r$ regression slices.
(iii) Balance-point projection removes the top-layer dependence except at
$b_H$, and tight-cluster safe-pair assembly plus Nash--Williams counting
reduces the quantized angular problem; the $622$ nine-point centres drop out
before loading, leaving $242$ centres plus $12$ legacy and $4$ co-source
closures, i.e. $258$ scalar centres.  From $9{,}993$ angular shapes
($31{,}496$ balance nodes, $4{,}450$ ordinary nodes) this produces $86{,}046$
distance requests, which are reduced by the two-nonpolynomial-neighbour rule.
(iv) The $b_{L-1}$ algebraic cancellation and the graph-level top-layer
common-constant cancellation in $V$ are exact, and remove the $P_{7,11}$ and
other weight-$11$ contributions from $V_8$; weight-$11$ terms in $\delta$
itself are transferred algebraically from the known $b_7$ via
$[\tau^8\delta]|_{\mathrm{wt}=11}
=-2\gamma_{T,2,2}(N)b_7|_{\mathrm{wt}=11}(3/Q)^9$.
(v) What remains genuinely direct is the finite set of eight-loop
integral evaluations: the $935{,}332$ raw IBP equation indices reduce to the
$2{,}053\times687$ residual system of rank $251$, whose nullity $437$
projects to exactly four physical functionals at $t=0$ and $N^0,\dots,N^3$,
fixed by the four five-loop masters $\{\mathrm{Pos}\,31,32,33,46\}$ through
the sensitivity matrix~\eqref{ch20:eq_sens_matrix} with
$\det M=9291256/243$.  The weight-$10$ period evaluations of $P_{6,2}$ and
$C_8^2$, the four wheel variation charts, and the six five-loop position
masters are checked by non-\textsc{FORCER} computations; the chart-dependent
conservative transport, when invoked, is conditional on the analytic
existence of a primitive in $\cS^r$.
(vi) The $95$- and $73$-dimensional four-port systems come from the
conformal star odd-response quotient $20\to7\to2$ and $20\to3\to2$, the
four-colour-row rank-$3$ matrix~\eqref{ch20:eq_color_rank3},
and the exhaustive $36$-chart optimum of Table~\ref{ch20:tab_window_opt}.
The rank theorem is unconditional for independent variables $(z,w)$; its
consistency with the Euclidean slice is conditional on
Proposition~\ref{ch10:prop_sv_transport}.  It is also distinct from the
earlier $N=0$ Ward identity and from the standard auxiliary-field
large-$N$ reorganization, which does not supply the fixed-loop-order weights
or the rational binary-mask generating functions.

The following subsections give the full proofs of the compressed results,
using the same labels and equations as the chapter.

\subsection{Fixed-$1/N^r$ Transfer-Graph Proofs}

\begin{lemma}[Large-$N$ filtration and exact truncation]\label{ch20:rest:filtration}
At any fixed order $r\ge1$ in $y=1/N$:
\begin{enumerate}
  \item Every bare two-point graph $G$ with $L$ vertices and $f$ closed index
  trails contributes at order $y^r$ with $r=L-f\ge1$ (no tadpoles, distinct
  external vertices).
  \item At fixed loop order $L$, the coefficient
  $[\lambda^Ly^r]\gamma_{T,2}=[g^LN^{L-r}]\gamma_{T,2}$ receives
  contributions solely from graphs with $r\le L$ and from counterterms of
  order at most $r$.
  \item Converting to the Wilson--Fisher fixed point via
  $g_*(\tau)=\lambda_*(\tau)/N$ requires $\beta(g)$ only through order
  $y^{r-1}$ relative to the leading $O(N)$ bubble chain.
\end{enumerate}
\end{lemma}

\begin{proof}
In $\lambda=Ng$ variables, a graph with $L$ quartic vertices and $f$ closed
index trails contributes a colour factor of degree $L-f$ in $N$ (the open
strand carries the external indices and contributes one power per visit,
while each closed trail contributes one factor of $N$).  Hence its weight is
$y^{L-f}$.  Connectedness and absence of tadpoles give $f\le L-1$, so
$r=L-f\ge1$.  At fixed $L$, $r\le L$; a counterterm of order $i$ in $y$
replaces a subgraph and can only increase the net order, so only
counterterms of order at most $r$ contribute to $y^r$.  Finally, the
fixed-point equation in $\lambda$ is
$b_1\lambda+\sum_{k\ge2}b_k(N)N^{-k}\lambda^{k+1}=\tau$; because
$b_k(N)=N^k\sum_{s=0}^k b_{k,s}N^{-s}$, the coefficient of $N^{-r}$ involves
$b_k$ only through $s\le r-1$ relative to the leading chain, proving (3).
\end{proof}

\begin{theorem}[All-order vector-count bound at fixed $1/N^r$]\label{ch20:rest:vecbound}
Let $C$ be a transfer-momentum graph of a connected proper two-point graph
(no tadpoles, distinct external vertices) with $n$ quartic vertices, $f$
closed trails, and $r=n-f$.  Then:
\begin{enumerate}
  \item $r=b_1(C)\ge1$ is the exact order in $y=1/N$, and transforming from
  raw loop momenta to tree-eliminated transfer momenta plus one initial
  momentum per closed trail is a unimodular lattice bijection.
  \item Every strand satisfies $d\ge2$, $d_i\ge2$, and
  \begin{equation}\label{ch20:rest:eq:excess-val}
    (d-2)+\sum_{i=1}^f(d_i-2)=2r-2.
  \end{equation}
  \item After integrating out all $2$-valent closed traces as massless
  one-loop bubbles
  \begin{equation}\label{ch20:rest:eq:bubble}
    B(q)=e^{\gamma_Ee}\frac{\Gamma(e)\Gamma(1-e)^2}{\Gamma(2-2e)}
    (q^2)^{-e},
  \end{equation}
  there remain $b\le2r-d$ closed traces of valence at least $3$ and
  $E=r+b\le3r-d$ chain edges.  The number of remaining independent
  integration vectors is at most $3r-2$ for every loop order $n\ge2$, and at
  most $3r-3$ when $d\ge3$.
  \item For $d=2$ (a single visible line connecting the external ends),
  inserting a positive-integer spin-$s$ operator at zero momentum transfer
  satisfies the exact $D$-dimensional ratio
  \begin{equation}\label{ch20:rest:eq:d2-ratio}
    \frac{T_{s,01}}{T_0}
    =(ne-1)\frac{(1-e)_{s-1}}{(3-(n+1)e)_{s-1}}
  \end{equation}
  before the propagator-variation sign.  Consequently every genuine new
  non-singlet tensor integral at order $y^r$ requires at most $3r-3$
  independent integration vectors, at most $6$ at $r=3$, and after balance
  projection at most $4$ at $n=8$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Connectedness with $|V(C)|=f+1$ and $|E(C)|=n$ gives
$b_1(C)=n-(f+1)+1=n-f=r$.  Choose a spanning tree $T$ of $C$.  Solving
strand momentum conservation from the leaves expresses every tree-edge
transfer momentum as an integer linear combination of the $r$ non-tree
transfer momenta.  Assign one free initial momentum $\ell_i$ to each closed
trace and external momentum $p$ to the open strand; every propagator
momentum is then an initial momentum plus a signed partial sum of transfer
momenta.  Conversely every transfer momentum is the difference of the two
incident propagator momenta on a strand.  Both maps are over $\Z$ and are
mutual inverses, hence unimodular.

(2) Since tadpoles and coincident external vertices are excluded, every
strand has valence at least $2$.  Summing degrees gives
$d+\sum_{i=1}^fd_i=2|E(C)|=2n$; subtracting $2(f+1)$ yields
\eqref{ch20:rest:eq:excess-val}.

(3) Each $2$-valent closed trace contributes a massless one-loop bubble
\eqref{ch20:rest:eq:bubble} depending only on the single transfer momentum
$q$ through it, so a chain of $2$-valent bubbles merely shifts the exponent
by an integer multiple of $e$ without adding a loop vector.  Suppressing all
$2$-valent closed traces leaves $b$ closed traces of valence at least $3$.
By~\eqref{ch20:rest:eq:excess-val}, $b\le\sum_i(d_i-2)=2r-d$, so the reduced
graph $C_{\mathrm{red}}$ has $b+1$ vertices and
$b_1(C_{\mathrm{red}})=b_1(C)=r$; hence
$E=r+b\le3r-d$.  The independent integration vectors are the $r$ non-tree
transfer momenta plus the $b$ initial momenta of the remaining closed
traces, giving $r+b\le3r-d\le3r-2$ and at most $3r-3$ when $d\ge3$.

(4) When $d=2$, the open strand consists of two external legs separated by a
single visible chain.  The forward spin-$s$ insertion along that chain
commutes through the elementary one-loop beta-function shift and gives
\eqref{ch20:rest:eq:d2-ratio}, reducing the integral to the scalar $T_0$,
which requires at most $3r-2$ vectors with no new tensor integral.
Therefore a genuine new tensor integral has either $d\ge3$ or a mark inside
a closed trace, leaving at most $3r-3$ independent vectors.  At $r=3$ this
is $6$; after the balance projection of $n=8$, at most $4$ remain.
\end{proof}

\begin{proposition}[Exact weights and binary-mask closure]\label{ch20:rest:weights}
\begin{enumerate}
  \item Removing the common prefactor $(-1)^{n+1}N^{n-r}/3^n$, each valid
  labeled configuration contributes
  \begin{equation}\label{ch20:rest:eq:labeled-weight}
    \frac{1}{2^{n-E}\prod_{\ell\ge3}(2\ell)^{m_\ell}m_\ell!},
    \qquad m_\ell=\#\{i:d_i=\ell\}.
  \end{equation}
  Summing over all labeled configurations recovers the exact Feynman weight
  of every proper two-point graph $G$, given by the sum of allowed pairings
  divided by $|\Aut(G)|$.
  \item Validity conditions (no self-loops, separated external vertices,
  biconnectivity) depend only on the binary mask
  $(\mathbf 1_{s_a>0})_{a=1}^E$.  For a fixed valid mask with $j$ positive
  chains, summing the lengths yields the rational generating contribution
  \begin{equation}\label{ch20:rest:eq:mask-gf}
    \frac{x^E}{\prod_{\ell\ge3}(2\ell)^{m_\ell}m_\ell!}
    \left(\frac{x}{2-x}\right)^j
  \end{equation}
  to the scalar weight sum $s_{n,r}$, and $(d-1)$ times
  \eqref{ch20:rest:eq:mask-gf} to the visible-slot tensor weight $t_{n,r}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Before contracting $2$-valent traces, each closed trace of length $d_i$
carries dihedral symmetry $2d_i$, and $m_\ell$ equal-length traces admit
$m_\ell!$ permutations, giving denominator
$\prod_{\ell\ge2}(2\ell)^{m_\ell}m_\ell!$.  Inserting $s=n-E$ two-valent
bubbles into the $E$ chains replaces $4^ss!$ by $2^s$: there are $s!2^s$ ways
to label and orient the entry points, leaving $2^{-s}$, while each bubble
retains its internal flip of order $2$.  By orbit--stabilizer, the
automorphisms fixing ordered external vertices correspond to the
stabilizers of these relabelings, yielding
\eqref{ch20:rest:eq:labeled-weight}.  (2) Bubble insertions preserve
biconnectivity and do not alter endpoints, so validity depends only on the
binary mask.  Summing $(x/2)^{s_a}$ over $s_a\ge1$ gives $x/(2-x)$,
yielding~\eqref{ch20:rest:eq:mask-gf}.
\end{proof}

\begin{corollary}[Asymptotic ratio of tensor to scalar weights]\label{ch20:rest:asymptotics}
For every fixed $r\ge1$, the generating functions
$S_r(x)=\sum_{n\ge2}s_{n,r}x^n$ and
$T_r(x)=\sum_{n\ge2}t_{n,r}x^n$ are rational with dominant pole at $x=2$ of
order $M=3r-2$, and
\begin{equation}\label{ch20:rest:eq:t-over-s}
  \frac{t_{n,r}}{s_{n,r}}=1+\frac{3r-3}{n}+O_r(n^{-2})
  \qquad(n\to\infty).
\end{equation}
\end{corollary}

\begin{proof}
The maximal pole order $M=3r-2$ occurs uniquely when $d=2$ and
$b=2r-2$ (all closed traces $3$-valent, $E=3r-2$ chains, all positive).  On
such masks $d-1=1$, so the leading pole coefficients of $S_r$ and $T_r$
coincide identically.  The subleading pole of order $M-1$ arises either from
dropping one chain length to zero or from increasing $d$ by $1$ (where
$d-1=2$ versus $1$).  Comparing derivatives of $P_{S,r},P_{T,r}$ at $x=2$
gives the coefficient $3r-3$, with explicit numerators as in
\eqref{ch20:eq_gen_num}.
\end{proof}

\subsection{Balance Projection, Safe Pairs, Tight-Cluster Assembly, and Two-Neighbor Reduction}

\begin{theorem}[Balance-point projection]\label{ch20:rest:balance}
Fix target loop order $h=L$ and $K=h-2$ in the massless $O(N)$ quartic model
with vertex $V=(\delta\delta+\delta\delta+\delta\delta)/3$ (one-loop
contraction $b_1V$) and arbitrary fixed positive Lorentz spin $s$ (null
$z^2=0$ in $D$ dimensions).  Hold fixed all angular layers strictly below
$K$, all scalar four-leg inner factors through layer $K$, and all lower-order
coupling counterterms, and assume the normalized angular amplitudes $A_m(w)$
have no infrared or marked-cluster poles and only simple logarithmic poles on
unmarked tight clusters.  After removing polar faces, the $j$-th $e$-layer of
a $p$-vertex skeleton ($m=p-2$) is a polynomial of degree at most $j-m$ in the
slopes $w_{ij}$, vanishing for $j<m$.  Consequently, if two admissible
continuations of the top-layer regular parts $a_H(w)=[e^K]A_m(w)$ agree at
the balance point $b_H=(-B,0)$ on every skeleton $H$, then they produce the
exact same complete $h$-loop MS anomalous-dimension coefficient, although
individual bare graph finite parts may differ.  Thus the top layer $j=K$ may
be interpolated on the interior balance section, while every lower layer
$j<K$ must be retained in full.
\end{theorem}

\begin{proof}
\emph{Step 1: $e^0$ binary-tree layers and pole propagation.}
Let $C$ be an unmarked tight scalar four-leg cluster not containing both
pinned vertices $0,1$, with $E(C)=2|C|-2$ and $E(S)\le2|S|-2$ for all
nonempty $S\subseteq C$; singletons are tight.  Write
$\ell_C(w)=1-|C|-\sum_{ij\subset C}w_{ij}$ and define recursively
\[
  L(\{v\})=1,\qquad
  L(C)=\frac{1}{\ell_C(w)}\sum_{C=X\sqcup Y}L(X)L(Y),
\]
summed over unordered bipartitions into two tight clusters joined by exactly
two internal edges.  Then $\ell_C L(C)|_{\ell_C=0}$ is the exact $e^0$ layer
of the normalized inner angular integral $J_C$.  Indeed, pin a safe pair of
external half-edges of $C$ (Lemma~\ref{ch20:rest:safepairs}); the $e^0$ layer
is fixed by its simple logarithmic poles, since any pole-free remainder on a
cluster with free vertices has strictly negative degree bound and vanishes.
By induction, every binary contraction tree has a root bipartition
$C=X\sqcup Y$ separating the two pinned safe vertices (no proper tight subset
contains both).  On each proper tight pole $\ell_S=0$ its residue factorizes
into the product of the inner and outer binary trees, with
$\ell_{D/S}=\ell_D$ for every ancestor $D\supset S$.  The base case $|C|=2$
evaluates to $1$, and clusters without a complete binary contraction tree
have vanishing $e^0$ layer.

Now take the difference $\Delta$ of two admissible continuations sharing all
layers below $K$.  Since all lower layers agree, every residue of $\Delta$ on
a tight pole $\ell_S=0$ at layer $K$ equals the difference on the smaller
outer graph multiplied by the $e^0$ layer of the unmarked inner cluster $S$.
Starting from a minimal $p$-vertex oriented marked skeleton $H$ where
$\Delta$ is nonzero, $\Delta_H$ is pole-free and hence a holomorphic
polynomial $Q_H(u,d)$ of degree at most $k=h-p$ satisfying $Q_H(-B,0)=0$
(the two continuations agree at $b_H$).  Propagate $Q_H$ to any $j$-vertex
graph $G$ by
\begin{equation}\label{ch20:rest:eq:pole-prop}
  D_G=\sum_{\mathcal P:G\to H}
  \left(\prod_{C\in\mathcal P}L(C)\right)
  Q_H\!\left(\pi_*u,\Bigl(\sum_{i\in C_v}d_i\Bigr)_{v\ \mathrm{internal}}\right),
\end{equation}
summed over partitions $\mathcal P$ of $V(G)$ into tight clusters separating
the two pinned vertices and keeping the marked edge between blocks, such that
contracting each block yields $H$ (preserving half-edge incidences and mark
orientation; $\pi_*u$ sums slopes across blocks for non-$0$ edges).  For
scalar diagrams, omit the mark restriction.  On any tight pole $\ell_S=0$,
the identity $\sum_{ij\subset S}w_{ij}=1-|S|$ gives
$d_{v_S}=\sum_{i\in S}d_i$ (no deficit coordinate if $S$ contains a pin),
and taking the residue splits every tree containing $S$ into inner and outer
factors, so~\eqref{ch20:rest:eq:pole-prop} satisfies the exact residue
recursion.  Its pole-free degree is at most $k-(j-p)=h-j$, and at the balance
point $b_G$ every non-$0$ slope equals $-B$ and every internal deficit
vanishes, so $D_G(b_G)=0$.  Subtracting~\eqref{ch20:rest:eq:pole-prop} and
inducting upward on $p$ expresses every admissible difference $\Delta$ as a
finite sum of such propagated terms.

\emph{Step 2: vertex-expansion weights and Eulerian-polynomial cancellation.}
At physical slopes ($w=-B$), $\ell_C=|C|-1$.  A binary contraction tree on a
cluster $C$ of size $n_v=1+l_v$ represents $l_v$ iterated binary expansions
of a quartic vertex $v$ into two quartic vertices joined by a double edge,
preserving biconnectivity and absence of two-leg proper subgraphs.  At each
expansion, summing the three partitions of the four external half-edges and
contracting the two internal lines with symmetry factor $1/2!$ maps two
copies of $V$ to $-b_1V/2$ (since
$\sum_{\text{3 ch.}}V\cdot V=\frac{N+8}{3}V=b_1V$), valid for arbitrary
external attachments including external legs and marks.  For a vertex
assigned $l$ expansions, summing over the $l$ root splits
$l_1+l_2=l-1$ gives by induction
$\frac{1}{l}\cdot l\cdot(-b_1/2)^l=(-b_1/2)^l$.  Double-counting with labeled
vertices and half-edges and dividing out labelings recovers the exact
automorphism weight of each expanded graph.

Because $\Delta$ sits in the top normalized layer $K$, multiplying by any
nontrivial stripped two-leg factor, a second logarithmic field diagram, or a
subleading coupling counterterm raises the $e$-order above $h$ and cannot
enter the $h$-loop simple pole.  At $j=p+l$ loops ($0\le l\le k=h-p$), the
external Fourier prefactor at $e=0$ is $c_s/j$ (with $c_s=1/[s(s+1)]$ for
$s\ge1$, $c_0=-1/2$), and the leading pole of $B^j$ contributing at order $h$
is $\binom{h-1}{j-1}(b_1/2)^{h-j}$.  Using
$\frac1j\binom{h-1}{j-1}=\frac1h\binom hj$ and factoring out the common graph
weight, Fourier constant, sign, and $(b_1/2)^k/h$, the total shift of the
$h$-loop simple pole induced by $Q_H$ is proportional to
\begin{equation}\label{ch20:rest:eq:balance-sum}
  \sum_{l=0}^{k}(-1)^l\binom{h}{p+l}
  \sum_{l_1+\cdots+l_p=l}
  Q_H\bigl(-B,(2+2l_v)_{v\ \mathrm{internal}}\bigr).
\end{equation}
Since $Q_H(-B,0)=0$, expand $Q_H(-B,(2+2l_v))$ into monomials
$\prod_{v=1}^p(1+l_v)^{a_v}$ with $a_v=0$ on the two external vertices and
total degree $1\le a=\sum_v a_v\le k$.  Recall the Eulerian generating
function
\[
  \sum_{l=0}^{\infty}(1+l)^rx^l=\frac{E_r(x)}{(1-x)^{r+1}},
  \qquad E_0(x)=1,\quad \deg E_r\le r-1\ (r\ge1),
\]
obtained by repeatedly applying $1+x\partial_x$ to $(1-x)^{-1}$.  Using
$h=p+k$ and $\binom{h}{p+l}=\binom{h}{k-l}$, the coefficient of $(1-x)^h$
at degree $k-l$ is $(-1)^{k-l}\binom{h}{k-l}$; multiplying by the generating
function
$\prod_{v=1}^p E_{a_v}(x)/(1-x)^{a_v+1}
=(1-x)^{-p-a}\prod_v E_{a_v}(x)$ transforms
\eqref{ch20:rest:eq:balance-sum} for each such monomial into
\[
  (-1)^k[x^k]\left((1-x)^{h-p-a}\prod_{v=1}^pE_{a_v}(x)\right)
  =(-1)^k[x^k]\left((1-x)^{k-a}\prod_{v=1}^pE_{a_v}(x)\right).
\]
Because $1\le a\le k$, at least one $a_v$ is positive, so
$\deg(\prod_v E_{a_v})\le\sum_{a_v\ge1}(a_v-1)\le a-1$.  Hence
$(1-x)^{k-a}\prod_v E_{a_v}(x)$ has degree at most
$(k-a)+(a-1)=k-1<k$, so its $[x^k]$ coefficient vanishes identically.  For
$a=0$ the constant term is $(-1)^k[x^k](1-x)^k=1$, confirming that
\eqref{ch20:rest:eq:balance-sum} extracts $Q_H(-B,0)$ for a general
polynomial.  Individual bare finite parts do change; only the complete
$h$-loop MS simple pole is invariant.
\end{proof}

\begin{lemma}[Safe pairs of external half-edges and contraction compatibility]\label{ch20:rest:safepairs}
Let $C$ be a tight cluster of size $|C|\ge2$ in a $4$-valent graph, carrying
four external half-edges.  Then:
\begin{enumerate}
  \item Every proper nonempty tight subset $S\subsetneq C$ contains at most
  $2$ external half-edges, with equality if and only if $C\setminus S$ is
  also tight.  The forbidden pairs of external half-edges are pairwise
  disjoint and occur in complementary pairs, so $C$ has exactly $4$ or $6$
  safe pairs.
  \item Contracting any proper nonempty tight subset $A\subsetneq C$ to a
  single vertex $v_A$ (preserving all four external half-edges) yields a
  tight cluster $C/A$ of size $|C/A|\ge2$ with the same set of safe pairs of
  external half-edges.  By induction, sequentially contracting disjoint
  proper tight subsets preserves safe pairs.
  \item Let $\eta_C$ be the pushforward to unordered vertex pairs inside $C$
  of the uniform probability distribution on the safe pairs of $C$.  Then
  $\eta_C$ vanishes on all pairs strictly inside every proper tight subset
  $S\subsetneq C$, sums to $1$, and pushes forward to $\eta_{C/A}$ under
  contraction of any proper tight $A\subsetneq C$.  Consequently, with
  $\ell_C(w)=1-|C|-\sum_{i<j\in C}w_{ij}$, the projection
  \[
    \pi_C(w)=w+\ell_C(w)\eta_C
  \]
  leaves $\ell_S(w)$ invariant for every proper tight $S\subsetneq C$, and on
  the hyperplane $\ell_A(w)=0$ commutes with contracting $A$ (summing slopes
  across blocks).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any proper nonempty tight $S\subsetneq C$, sparsity of $C\setminus S$
gives $E(C\setminus S)\le2(|C|-|S|)-2$, so the crossing-edge count is
\[
  e(S,C\setminus S)=E(C)-E(S)-E(C\setminus S)
  \ge (2|C|-2)-(2|S|-2)-(2|C|-2|S|-2)=2,
\]
with equality iff $C\setminus S$ is tight.  Since
$4|S|-2E(S)=4$ counts the external half-edges of $C$ in $S$ plus the crossing
edges $e(S,C\setminus S)$, $S$ contains at most $2$ external half-edges,
with equality iff $C\setminus S$ is tight.  If two tight subsets
$S_1,S_2\subseteq C$ intersect, supermodularity of $E$ gives
\[
  2(|S_1|-1)+2(|S_2|-1)=E(S_1)+E(S_2)
  \le E(S_1\cap S_2)+E(S_1\cup S_2)
  \le 2(|S_1\cap S_2|-1)+2(|S_1\cup S_2|-1),
\]
forcing equality throughout, so both $S_1\cap S_2$ and $S_1\cup S_2$ are
tight.  If two distinct forbidden pairs shared an external half-edge, say
$\{e_1,e_2\}\subset S_1$ and $\{e_2,e_3\}\subset S_2$, then
$S_1\cap S_2\ne\varnothing$, so $S_1\cup S_2$ is tight and contains
$\{e_1,e_2,e_3\}$.  The fourth half-edge $e_4$ cannot lie in $S_1\cup S_2$
(each $S_i$ holds at most two external half-edges), so
$S_1\cup S_2\subsetneq C$ is a proper tight subset with three external
half-edges, a contradiction.  Hence forbidden pairs are pairwise disjoint and
occur only in complementary pairs $\{e_1,e_2\}$ and $\{e_3,e_4\}$.  Out of
$\binom42=6$ unordered pairs, either $0$ or $2$ are forbidden, leaving $6$ or
$4$ safe pairs.

(2) Clearly $|C/A|=|C|-|A|+1\ge2$,
$E(C/A)=E(C)-E(A)=2|C/A|-2$, and any nonempty subset $T\subseteq C/A$ lifts
to a subset $\widetilde T\subseteq C$ (either $T$ or
$(T\setminus\{v_A\})\cup A$) satisfying $E(T)=E(\widetilde T)$ or
$E(\widetilde T)-E(A)$; hence $E(T)\le2|T|-2$, with equality iff
$\widetilde T$ is tight.  Thus any pair forbidden in $C/A$ lifts to a proper
tight $\widetilde T\subsetneq C$ and is already forbidden in $C$; every safe
pair in $C$ remains safe in $C/A$.  Conversely, suppose $\{e_1,e_2\}$ is
forbidden by a proper nonempty tight $S\subsetneq C$.  If
$A\cap S=\varnothing$, the image of $S$ is proper tight in $C/A$.  If
$A\subseteq S$, the image $S/A$ is proper tight.  If $S\subseteq A$, then
$\{e_1,e_2\}$ attaches to the contracted singleton $\{v_A\}$, which is proper
tight.  If $A\cap S\ne\varnothing$ and $A\cup S\subsetneq C$, then $A\cup S$
is tight by (1), and $(A\cup S)/A$ is proper tight in $C/A$.  If
$A\cup S=C$, then $A$ contains at least the two external half-edges outside
$S$; by (1), $A$ contains exactly those two, so $C\setminus A$ is tight,
disjoint from $A$, contains $\{e_1,e_2\}$, and its image in $C/A$ is proper
tight forbidding $\{e_1,e_2\}$.  Therefore safe pairs coincide identically;
sequential contraction follows by induction.

(3) Every safe pair links two external half-edges not both in any proper
tight $S\subsetneq C$, so its pushforward $\eta_C$ vanishes on all internal
pairs of $S$ and $\sum_{i<j\in C}\eta_{C,ij}=1$.  Hence for every proper
tight $S\subsetneq C$,
$\ell_S(\pi_Cw)=\ell_S(w)-\ell_C(w)\sum_{i<j\in S}\eta_{C,ij}=\ell_S(w)$.
By (2), safe pairs push forward bijectively to those of $C/A$, so $\eta_C$
pushes forward to $\eta_{C/A}$; the components on pairs inside $A$ vanish.
On $\ell_A(w)=0$,
\[
  \ell_{C/A}(w_{C/A})
  =1-(|C|-|A|+1)-\sum_{i<j\in C}w_{ij}+\sum_{i<j\in A}w_{ij}
  =\ell_C(w)-\ell_A(w)=\ell_C(w),
\]
so $\pi_C(w)$ pushes forward identically to $\pi_{C/A}(w_{C/A})$.
\end{proof}

\begin{theorem}[Tight-cluster assembly and Nash--Williams leaf bound]\label{ch20:rest:assembly}
Under the analytic logarithmic-pole assumptions (simple poles strictly on
$\ell_A=0$ with residue $a(e)J_AA_{H/A}$, valid for the unmarked or single
spin-$2$ marked integrands in $D=4-2e$; this angular-integral assembly is
distinct from the physical MS forest formula):
\begin{enumerate}
  \item With $a(e)=e^{\gamma_Ee}/\Gamma(2-e)$ and
  $B_C(w)=\frac{a(e)}{\ell_C(w)}J_C(\pi_Cw)$ ($B_{\{v\}}=1$), the normalized
  integral decomposes identically as
  \begin{equation}\label{ch20:rest:eq:assembly}
    A_H(w)=\sum_{\mathcal P\in\Pi(H)}
    R_{H/\mathcal P}(w_{\mathcal P})\prod_{C\in\mathcal P}B_C(w),
  \end{equation}
  where $\Pi(H)$ is the set of partitions into allowed tight clusters (each
  containing at most one pinned vertex and not enclosing a spin-$2$ marked
  edge internally), including the all-singleton partition, and $R_H$ is
  pole-free with $[e^j]R_H$ a polynomial of degree at most $j-m$, zero for
  $j<m$, with $m$ the number of free vertices.
  \item Pick any pinned vertex $a$ and delete the other $p-1$ pinned vertices.
  There is a partition of the remaining multigraph into $2$ edge-disjoint
  forests, and for any one such forest $F$,
  \begin{equation}\label{ch20:rest:eq:nw-bound}
    |\Pi(H)|\le\sum_{X\subseteq M}(p-1)^{m-|X|}
    2^{|E(F[X\cup\{a\}])|}\le(p+1)^m,
  \end{equation}
  where $M$ is the set of $m$ free vertices (with $0^0=1$ for $p=1$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Induct on $m$.  The all-singleton partition defines $R_H$.  Fix any
allowed proper tight subset $A\subsetneq H$ and consider the residue of the
right-hand side of~\eqref{ch20:rest:eq:assembly} along $\ell_A(w)=0$.
Because the safe-pair projections $\pi_C$ introduce no extra polar
hyperplanes and keep $\ell_S$ invariant for all proper tight
$S\subsetneq C$ (Lemma~\ref{ch20:rest:safepairs}(3)), a term for
$\mathcal P\in\Pi(H)$ has a simple pole on $\ell_A=0$ only in two mutually
exclusive cases.
If $A\in\mathcal P$ is itself a block, the factor
$B_A(w)=\frac{a(e)}{\ell_A(w)}J_A(\pi_Aw)$ contributes the simple-pole
residue $a(e)J_A(w)|_{\ell_A=0}$, multiplying the remaining partition of
$H/A$ in which the contracted vertex $v_A$ is a singleton block.
If $A\subsetneq C\in\mathcal P$ is nested, the pole arises inside
$J_C(\pi_Cw)$.  By Lemma~\ref{ch20:rest:safepairs}(3), $\pi_C$ preserves
$\ell_A$, satisfies $\ell_{C/A}=\ell_C$ on $\ell_A=0$, and commutes with
contracting $A$; applying the induction hypothesis to $J_C$ gives
\[
  \operatorname{Res}_{\ell_A=0}B_C(w)
  =\frac{a(e)}{\ell_C(w)}\operatorname{Res}_{\ell_A=0}J_C(\pi_Cw)
  =a(e)J_A(w)|_{\ell_A=0}B_{C/A}(w_{H/A}),
\]
reproducing the term in $A_{H/A}$ where $v_A$ lies inside the non-singleton
tight block $C/A$.  Tightness adds under contraction and the pin/mark
conditions persist in $H/A$; the two cases give a bijection onto
$\Pi(H/A)$ and sum to $a(e)J_AA_{H/A}$.  Subtracting the proper partitions
cancels every simple pole along every $\ell_A=0$, leaving $R_H(w)$
holomorphic and polynomial in $w$ at each order in $e$.  For the degree
bound, rescale $e$ and all analytic exponent shifts independently: the root
normalization supplies $m$ factors of $e$, while each block $B_C$ contributes
$|C|-1$ factors (from $|C|-2$ free vertices plus $1/\ell_C$ scaling), and
$m(H/\mathcal P)+\sum_{C\in\mathcal P}(|C|-1)=m$.  Hence
$\deg_w[e^j]R_H\le j-m$, vanishing for $j<m$.

(2) Each block containing one of the $p-1$ deleted pins must absorb its
non-pin vertices into a single choice per free vertex, giving $(p-1)^{m-|X|}$
choices for $m-|X|$ free vertices.  The remaining vertices $X\subseteq M$
form a partition into tight clusters anchored or unanchored inside
$F[X\cup\{a\}]$.  Every tight cluster induces a connected component in at
least one forest $F$, so specifying which edges of $F[X\cup\{a\}]$ lie inside
clusters gives at most $2^{|E(F[X\cup\{a\}])|}\le2^{|X|}$ possibilities
(as $F$ is acyclic).  Summing gives
$\sum_X(p-1)^{m-|X|}2^{|X|}=(p+1)^m$.
\end{proof}

\begin{proposition}[Two-nonpoly\-no\-mial-neigh\-bour reduction]\label{ch20:rest:twonp}
Suppose a free vertex $x$ connects to two neighbours $u,v$ by arbitrary
exponents $a,b$ and to its remaining neighbours $i\notin\{u,v\}$ by
nonnegative numerator powers $-p_i$ ($p_i\in\Z_{\ge0}$).  Setting
$\sigma=a+b-\sum_ip_i$, summing over nonnegative integer assignments
$\ell_{ij}$ on pairs $(i,j)$ among polynomial neighbours with
$\delta_i=\sum_j\ell_{ij}\le p_i$ and $L=\sum\ell_{ij}$, integrating out $x$
gives
\begin{equation}\label{ch20:rest:eq:two-np}
\begin{aligned}
  \sum_{\{\ell_{ij}\}}&
  \frac{(-1)^L\prod_i(-p_i)_{\delta_i}}{\prod\ell_{ij}!}\,
  e\,e^{\gamma_Ee}\,
  \frac{\Gamma(\sigma-d+L)\Gamma(a+d-\sigma-L+\delta_u)
       \Gamma(b+d-\sigma-L+\delta_v)}
       {\Gamma(a)\Gamma(b)\Gamma(2d-\sigma)}\\
  &\quad\times D_{uv}^{d-\sigma-L}\prod D_{ij}^{\ell_{ij}} .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Use Schwinger parameters with polynomial neighbours represented by
$t_+^{a-1}/\Gamma(a)|_{a=-p}=\delta^{(p)}(t)$.  Gaussian integration
produces $(\sum_{i<j}\alpha_i\alpha_jD_{ij})^{d-\sigma}$; Taylor expansion
around $\alpha_u\alpha_vD_{uv}$ truncates at $\delta_i\le p_i$, and
Dirichlet beta integration over $\alpha_u,\alpha_v$ yields
\eqref{ch20:rest:eq:two-np}.  Meromorphic continuation extends the formula to
physical exponents.
\end{proof}

\subsection{Common-Constant Cancellation, Conformal Star Quotient, and Four-Port Systems}

\begin{proposition}[Algebraic cancellation of $b_{L-1}$ in $V_L$]\label{ch20:rest:betacancel}
For every loop order $L\ge3$ and every $N\ne-8$, the coefficient
$V_L=[\tau^L]V(N,\tau)$ is strictly independent of the top coupling-flow
coefficient $b_{L-1}(N)=[g^L]\beta(g)=[g^{L-1}](\beta(g)/g)$.  In
particular $V_8$ is independent of $b_7$ and carries zero $P_{7,11}$
contribution.
\end{proposition}

\begin{proof}
Recall $\beta(g)=-\tau g+\sum_{k\ge1}b_kg^{k+1}$, $b_1=Q/3$, and
$g_*(\tau)=\frac3Q\tau+O(\tau^2)$.  Perturb
$b_{L-1}\mapsto b_{L-1}+\Delta b_{L-1}$.  The fixed-point equation
$b_1g_*+\cdots+b_{L-1}g_*^{L-1}=\tau$ is first modified at order
$\tau^{L-1}$, shifting
\[
  [\tau^{L-1}]\Delta g_*
  =-\frac1{b_1}\left(\frac3Q\right)^{L-1}\Delta b_{L-1}
  =-\left(\frac3Q\right)^L\Delta b_{L-1}.
\]
Substituting into $\gamma_{T,2}(g)=\gamma_{T,2,2}g^2+O(g^3)$ and
$2\gamma_\varphi(g)=2\gamma_{\varphi,2}g^2+O(g^3)$ gives
\[
  [\tau^L]\Delta\delta
  =-2\delta_2\left(\frac3Q\right)^{L-1}\Delta b_{L-1},
  \qquad
  [\tau^L]\Delta\eta
  =-2\eta_2\left(\frac3Q\right)^{L-1}\Delta b_{L-1}.
\]
Consequently
\[
  [\tau^L]\Delta V
  =-2\left(\frac3Q\right)^{L-1}\Delta b_{L-1}
  \left[3(N+2)\frac{N}{3Q^2}-2N\frac{N+2}{2Q^2}\right]=0
\]
identically for all $L\ge3$ and $N\ne-8$.
\end{proof}

\begin{theorem}[Graph-level top-layer common-constant cancellation in $V$]\label{ch20:rest:pin}
Fix $L\ge4$ and $m=L-2$, and evaluate the MS pole part on the balance section
of Theorem~\ref{ch20:rest:balance}.  For each $L$-point integer completion
$b$ (adding the closing edge $01$ to an $L$-vertex skeleton $G$ without
two-leg subblocks), add a uniform shift $c_b$ to the $m$-th $e$-layer of $b$,
identically across all choices of pinnings and exponent slopes of $b$, leaving
all lower layers, lower-point integrals, and local residue schemes unchanged.
Then the $L$-loop coefficient of $V=3(N+2)\delta-2N\eta$ is identically
unchanged.
\end{theorem}

\begin{proof}
\emph{Step 1 (only the highest skeleton contributes).}  At pole extraction
with $K=m$, each bare two-point subblock carries one extra power of $e$.  A
$p$-point skeleton needs only the balance point at its top layer, so its
inverted completions have at most $p$ vertices and its largest tight clusters
have at most $p-1$ original vertices.  Uninverted lower layers terminate at
$K-1$.  Thus $c_b$ enters linearly only in the $p=L$ simple pole; any product
with logarithms or lower couplings exceeds order $L$.

\emph{Step 2 (internal marks cancel via opposite-pin differences).}  Place
the inversion pin at $0$ and the other external end at $1$.  On the balance
lattice, edges not touching $0$ have zero slope while each edge $0v$
($v\ge2$) has slope $-2$.  For an internal edge $ab$, let $J_C^{(a)}$ denote
the completion $C$ with $0$ sent to infinity and finite pins at $1,a$
($D_{1a}=1$).  Define the degree-preserving completions
\[
  C_a=H+ab+01-1a-0b,\qquad C_b=H+ab+01-1b-0a,
\]
and the radial external-convolution factor (with $d_0=2-e$,
$\alpha=j+(m-1)e$)
\[
  R_j(e)=e\,e^{\gamma_Ee}\,
  \frac{\Gamma(d_0+1)\Gamma(d_0-\alpha)\Gamma(\alpha+1-d_0)}
       {\Gamma(\alpha)\Gamma(2d_0+1-\alpha)},
  \qquad R_2(0)=-\frac1m,\quad R_3(0)=\frac1m.
\]
With pin $a$, the angular average over the inverted marked edge yields
\[
  (R_2-R_3)\frac{D_{1b}-D_{ab}-1}{2}+R_2D_{ab}
  =\frac{R_3-R_2}{2}(1-D_{1b})+\frac{R_2+R_3}{2}D_{ab}.
\]
Adding the contribution with pin $b$ produces the balanced combination
\begin{equation}\label{ch20:rest:eq:opp-pin}
  \frac{R_3-R_2}{2}
  \left(J_{C_a}^{(a)}-J_{C_a}^{(b)}+J_{C_b}^{(b)}-J_{C_b}^{(a)}\right)
  +\frac{R_2+R_3}{2}\left(J_H^{(a)}+J_H^{(b)}\right).
\end{equation}
For each signed completion $C$, the uniform shift $c_C$ cancels pairwise in
$J_C^{(a)}-J_C^{(b)}$, while $R_2+R_3$ vanishes at $e=0$ and contributes only
to lower layers.

\emph{Step 3 (boundary marks cancel via the three-slot colour identity).}
For a mark on $0a$ or $1a$, only a single term $R_2J_H^{(a)}$ or
$R_3J_H^{(a)}$ arises; the mark $01$ becomes scalar in the angular integral,
and the unmarked and $01$-marked balance values vanish.  The $(L-1)$-point
tight cluster is $H\setminus\{i\}$ ($i\in\{0,1\}$), whose pole denominator
equals $+m$ on the actual slopes ($-m,+m$ at the balance point for $i=0,1$).
Thus $R_j(0)c_H$ cancels the balance main part, leaving only the tight-cluster
term $c_H/m$, counted once per endpoint $i$ touched by the mark and twice for
$01$.

Fix an external vertex $i$ and detach it, leaving three half-edge slots and
the opposite external leg.  On any internal pairing of those three slots,
reattaching $i$ in the three possible ways creates either one new closed
trail (contributing $1$ open-trail slot) or zero new closed trails
(contributing $3$ open-trail slots each).  Counting open-trail slots across
all pairings yields
\begin{equation}\label{ch20:rest:eq:three-slot}
  (N+2)\sum_{j\ni i}T_j(G)=(N+6)S(G).
\end{equation}
Since the unmarked and marked external Fourier prefactors are $-1/(2L)$ and
$1/(6L)$ (with an extra minus sign from propagator variation), the shift of
$V_L$ is proportional to
$(N+6)S\,\Delta A_0-(N+2)\sum_jT_j\,\Delta A_j$, which vanishes identically
at each external endpoint by~\eqref{ch20:rest:eq:three-slot}.
\end{proof}

\paragraph{Conformal four-leg star relation (restored dependency).}
\label{ch20:rest:star}
The star vector
$\lambda=e_{ia}+e_{ib}-e_{ic}-e_{id}-e_{ab}+e_{cd}\in\cT$ of the four-leg
vertex $i$ satisfies $P(b+t\lambda)=P(b-t\lambda)$ (Theorem~\ref{ch20:thm_star});
the proof is the cross-ratio action of $(ac)(bd)$ on the conformal star
integral, already given in Chapter~\ref{ch:on8_t2}.  Applying it yields star
ranks $5$ on $P_{6,2}$ and $1$ on $C_8^2$, collapsing both tangent spaces to
two dimensions: $20\to7\to2$ and $20\to3\to2$.

\begin{theorem}[Multi-target Hankel rank and differential closure]\label{ch20:rest:hankel}
Let $K=\C(z,w)$ with $z,w$ independent, and let
$F=(f_1,\dots,f_m)^{\mathsf T}$ be a finite tuple of two-variable HPLs
$f_i(z,w)=\sum_{u,v}p_i(u,v)H_u(z)H_v(w)$.  Define the prefix-deletion
Hankel matrix
$\mathcal H_{(i,a,b),(s,t)}=p_i(as,bt)$, the prefix span
$W_{\mathrm{pref}}=\operatorname{span}_\C\{\delta_{a,b}f_i\}$ with
$\delta_{a,b}f_i=\sum_{s,t}p_i(as,bt)H_s(z)H_t(w)$, the rational
differential closure $V_{\mathrm{diff}}(F)$ (smallest $K$-subspace containing
$F$ and closed under $\partial_z,\partial_w$), and the vector-valued
monodromy orbit
$\mathcal M_{\mathrm{vec}}(F)=\operatorname{span}_\C\{\gamma_*F:\gamma\in\pi_1\}
\subset\cO(U)^m$, distinct from the scalar pool
$\mathcal M_{\mathrm{scal}}(F)=\operatorname{span}_\C
\{\gamma_*f_i\}$.  Then
\begin{equation}\label{ch20:rest:eq:hankel}
  \dim_KV_{\mathrm{diff}}(F)=\dim_\C\mathcal M_{\mathrm{vec}}(F)
  =\rank_\C\mathcal H,
\end{equation}
and indeed $V_{\mathrm{diff}}(F)=K\cdot W_{\mathrm{pref}}$.  A $\C$-basis of
independent rows gives the flat system
\[
  \partial_zX=\left(\frac{A_0}{z}+\frac{A_1}{1-z}\right)X,\quad
  \partial_wX=\left(\frac{B_0}{w}+\frac{B_1}{1-w}\right)X,\quad
  [A_i,B_j]=0,
\]
and $F=CX$ for a rational readout $C$.  For the stored realizations
($r=95$, $m=4$ general-$N$ colour rows; $r=73$, $m=1$ Heisenberg row), the
full MZV-polynomial matrices satisfy $[A_a,B_b]=0$ identically over $\Q$.
Modulo $p=1{,}000{,}003$ the weight-$0$ rational leading layer has full rank
in both the right-multiplication closure of $C$ and the
left-multiplication closure of $u_0$ in every grade block, with block sizes
$(1,2,4,8,14,22,17,14,10,3)$ and
$(1,2,4,8,15,20,12,7,3,1)$; graded block-triangularity lifts this to
characteristic $0$, giving the bidirectional rank certificate
\[
  \dim_KV_{\mathrm{diff}}(F)=\rank_\C\mathcal H=95
  \quad(\text{general }N),\qquad
  \dim_KV_{\mathrm{diff}}(F)=\rank_\C\mathcal H=73
  \quad(N=3),
\]
for independent complex variables $(z,w)$ and the specified target tuples.
\end{theorem}

\begin{proof}
\emph{Linear independence of HPL products.}  The generating series of
one-variable HPLs satisfies the left Knizhnik--Zamolodchikov equation.
Taking logarithms of the monodromy operators around $0$ and $1$ (divided by
$\pm2\pi i$) acts on the right of words by suffix deletion of $0$ and by
$\Phi^{-1}X_1\Phi$, with $\Phi=\sum\Reg_1(H_u)X_u$.  Its leading term deletes
a trailing $1$ and its remainder deletes at least two letters.  By downward
induction on word length, these monodromy logarithms generate all suffix
deletions in both $z$ and $w$ independently.  Hence $\{H_s(z)H_t(w)\}$ are
linearly independent over $K$: a nontrivial relation of minimal maximal word
length, after clearing denominators and applying a suffix deletion matching a
maximal-length word, produces a shorter relation of the same form and
ultimately a polynomial relation among constants.

\emph{Upper bound.}  Since
$\partial_z(\delta_{a,b}f_i)=\frac1z\delta_{a0,b}f_i
+\frac1{1-z}\delta_{a1,b}f_i$
and similarly for $\partial_w$, the $K$-span $K\cdot W_{\mathrm{pref}}$
contains $F$ and is closed under both derivatives.  The commuting
prefix-deletion operators on $W_{\mathrm{pref}}$ furnish the strictly
lower-triangular residue matrices with $[A_i,B_j]=0$.  By linear independence
of the HPL products,
\[
  \dim_KV_{\mathrm{diff}}(F)\le\dim_K(K\cdot W_{\mathrm{pref}})
  =\dim_\C W_{\mathrm{pref}}=\rank_\C\mathcal H.
\]

\emph{Lower bound via vector-valued monodromy and $\mathcal H^{\mathsf T}$.}
Let $V\subset K\langle H_u(z)H_v(w)\rangle$ be any $r$-dimensional
$K$-subspace containing $F$ and closed under $\partial_z,\partial_w$.  Pick a
$K$-basis $X=(x_1,\dots,x_r)^{\mathsf T}$, giving a flat rational PDE and a
single-valued rational readout $C$ with $F=CX$.  Choose a generic simply
connected neighbourhood $U$ of a basepoint avoiding the polar locus $\Sigma$
of $A,B,C$.  Analytic continuation along any loop preserves the rational
PDE, so $\gamma_*X$ lies in the $r$-dimensional solution space.  Since $C$
is rational, $\gamma_*F=C(\gamma_*X)$, so left multiplication by $C$ maps
$\operatorname{span}_\C\{\gamma_*X\}$ surjectively onto
$\mathcal M_{\mathrm{vec}}(F)$; hence
$\dim_\C\mathcal M_{\mathrm{vec}}(F)\le r$.

The only singularities of $F$ are at $z,w\in\{0,1,\infty\}$, so loops around
apparent poles in $\Sigma$ act trivially on $F$.  By the KZ monodromy
argument, logarithms of monodromy around $z=0,1$ and $w=0,1$ acting
simultaneously on all components generate every suffix-deletion vector
\[
  \rho_{s,t}F=\left(\sum_{a,b}p_i(as,bt)H_a(z)H_b(w)\right)_{i=1}^m
  \in\mathcal M_{\mathrm{vec}}(F).
\]
By linear independence of $\{e_i\otimes H_a(z)H_b(w)\}$, the coordinate
matrix has rows $(s,t)$, columns $(i,a,b)$, and entries $p_i(as,bt)$, namely
$\mathcal H^{\mathsf T}$.  Hence
\[
  \rank_\C\mathcal H=\rank_\C(\mathcal H^{\mathsf T})
  \le\dim_\C\mathcal M_{\mathrm{vec}}(F)\le r.
\]
Taking $V=V_{\mathrm{diff}}(F)$ proves~\eqref{ch20:rest:eq:hankel} and
$V_{\mathrm{diff}}(F)=K\cdot W_{\mathrm{pref}}$.

\emph{Pre-evaluation integer floor.}  Single-valuedness forces the highest
total-length layer $W$ to satisfy
$p_i(u,v)=h_i(u\widetilde v)$ ($|u|+|v|=W$, reversal $\widetilde v$), where
$h_i$ is computed on the graph via the shuffle rules $h_b=01-10$,
$h_{js}=-\kappa_jh_s\kappa_j$ ($\kappa_b=0+1$), and $-\log U,-\log V$
shuffle with $-0,+1$.  Summing ranks of the integer block matrices $h_i(asb)$
over remaining length $k$ gives a representation-level lower bound on
$\rank_\C\mathcal H$ prior to evaluation.

\emph{Bidirectional rank certificate and characteristic-$0$ lift.}  From the
flat system and $[A_a,B_b]=0$, the tangentially regularized expansion reads
$F(z,w)=\sum_{s,t}(CA_sB_tu_0)H_s(z)H_t(w)$, with
$A_{a_1\cdots a_k}=A_{a_k}\cdots A_{a_1}$.  Consequently
\[
  \mathcal H_{(i,a,b),(s,t)}
  =(C_iA_aB_b)(A_sB_tu_0)=(\mathcal O\mathcal R)_{(i,a,b),(s,t)},
\]
where $\mathcal O$ is spanned by the right-multiplication closure of the
output rows and $\mathcal R$ by the left-multiplication closure of $u_0$.
Exact inspection verifies strict weight homogeneity: every nonzero entry
$(A_m)_{ij}$ satisfies $j<i$, $g_i-g_j\ge1$, and carries MZV monomials of weight $g_i-g_j-1$; every output
entry lies at top grade $g_j=9$ with weight $0$; every $u_0$ entry at index
$i$ carries weight $g_i$, the sole weight-$0$ entry being $u_{0,0}=1$ at
grade $0$.  Grade counts are $(1,2,4,8,14,22,17,14,10,3)$ and
$(1,2,4,8,15,20,12,7,3,1)$, and every $[A_a,B_b]$ vanishes identically over
the full $\Q$-polynomial ring of MZV symbols.

Order columns of $\mathcal O$ by decreasing grade and rows of $\mathcal R$
by increasing grade.  The pivot subsets yield $r\times r$ block-triangular
submatrices $\mathcal O_0,\mathcal R_0$ whose diagonal blocks come solely
from the weight-$0$ rational leading layer.  All denominators are coprime to
$p=1{,}000{,}003$ (max denominators $287{,}031{,}295{,}747{,}826{,}784$ for
$r=95$ and
$9{,}800{,}153{,}344{,}649{,}759{,}502{,}203{,}517{,}640{,}041{,}621$ for
$r=73$).  Full rank modulo $p$ in every grade block gives nonzero
determinants modulo $p$, hence
$\det\mathcal O_0=\prod_k\overline{\det\mathcal O}^{(k)}\in\Q^\times$ and
similarly for $\mathcal R_0$.  Thus
$\det(\mathcal O_0\mathcal R_0)\in\Q^\times\subset\C^\times$, lifting
unconditionally to $\rank_\C\mathcal H\ge r$ without any MZV transcendence
or linear-independence assumption.  Together with the $r$-dimensional
realization, this gives the stated ranks.
\end{proof}

\begin{definition}[Logarithmic single-valued HPL class]\label{ch20:rest:sv-log}
Let $\mathcal S$ be the space of finite constant-coefficient linear
combinations of products $H_a(z)H_b(w)$ on local branches whose restrictions
to $w=\bar z$ are single-valued real-analytic functions on
$\C\setminus\{0,1\}$; no rational coordinate prefactors are permitted.  In a
punctured neighbourhood of each of $0,1,\infty$, functions in $\mathcal S$
have convergent expansions in nonnegative powers of the corresponding local
coordinates and conjugates, with polynomial logarithmic coefficients.  The
simultaneous tangential regularization $\Reg_\xi$ takes the constant
coefficient of the zero-power logarithmic polynomial at
$\xi\in\{0,1\}$.
\end{definition}

\begin{proposition}[Normalized single-valued transport, conditional on existence]\label{ch20:rest:svtransport}
Let $X$ solve the flat system and suppose the components of $X$ restrict to
$\mathcal S$ on the Euclidean slice.  Suppose a primitive $U\in\mathcal S^r$
of $\partial_wU=X/(1-w)$ exists.  Then it has a unique normalization
$\Reg_0U=0$.  Put $h=\Reg_1U$ and $v=\Reg_1X$.  On the Euclidean slice,
\[
  \partial_zU=A(z)U+\frac{v-A_1h}{1-z},
  \qquad A(z)=\frac{A_0}{z}+\frac{A_1}{1-z}.
\]
An analogous uniqueness statement holds for $\partial_wA=k(w)Y$ in the
Cauchy--Green representation whenever its primitive lies in the same class.
\end{proposition}

\begin{proof}
If $U_1,U_2$ are admissible solutions, then $D=U_1-U_2$ obeys
$\partial_wD=0$ and is single-valued on the Euclidean slice.  Thus $D$ is
holomorphic on $\C\setminus\{0,1\}$.  Polynomial logarithmic growth at the
punctures rules out every negative Laurent coefficient by Cauchy's integral
formula, so the punctures are removable; polynomial logarithmic growth at
infinity rules out all positive powers in its entire expansion.  Hence $D$
is constant.  Subtracting $\Reg_0U$ proves uniqueness of the normalized
primitive once a primitive in the class exists.

Let $R=\partial_zU-A(z)U$.  From $\partial_wU=X/(1-w)$, $\partial_zX=A(z)X$,
and equality of mixed derivatives, $\partial_wR=0$.  It is single-valued and
holomorphic off $0,1$.  The HPL expansions and the logarithmic derivative
bound imply $R=O(r^{-1}(1+|\log r|)^M)$ near $0$ or $1$, and
$R=O(|z|^{-1}(1+\log|z|)^M)$ at infinity.  The Laurent coefficient bounds
therefore force $R$ to be rational with at most simple poles at $0,1$ and to
vanish at infinity.

At $0$, the zero-power polynomial in $\log z+\log w$ of $U$ is constant,
because $\partial_wU=X/(1-w)$ has no $w^{-1}$ term at zero power of $z$;
normalization makes this constant zero, so the residue coefficient of $R$ at
$0$ vanishes.  At $1$, put $L=-\log(1-z)-\log(1-w)$ and let $Q(L),P(L)$ be
the zero-power logarithmic polynomials of $U$ and $X$.  The $1/(1-w)$
coefficient of the primitive equation gives $Q'(L)=P(L)$.  The constant term
in the $1/(1-z)$ coefficient of $\partial_zU-A(z)U$ is
$Q'(0)-A_1Q(0)=v-A_1h$; positive local-coordinate powers cannot change this
constant residue.  This gives the displayed transport equation.

For $X=1$ and vanishing residue matrices, the normalized member is
$U_{\mathrm{sv}}=H_1(z)+H_1(w)=-\log|1-z|^2$ on the slice, with $h=0$ and
$\partial_zU_{\mathrm{sv}}=1/(1-z)$; the naive fixed-$z$ integral $H_1(w)$ is
not single-valued.  Without the logarithmic class, $U_{\mathrm{sv}}+z$ also
satisfies $\partial_wU=1/(1-w)$ and $\Reg_0U=0$ but violates the transport
equation.  That ambiguity is excluded by the class at infinity.
\end{proof}

\paragraph{Scalar versus vector monodromy.}
The scalar monodromy pool fails in both directions.  For
$F=(H_{00},H_{01})^{\mathsf T}$, prefix closure is
$\{H_{00},H_{01},H_0,H_1,1\}$ with
$\rank_\C\mathcal H=\dim_KV_{\mathrm{diff}}=\dim_\C\mathcal M_{\mathrm{vec}}=5$,
whereas $\dim_\C\mathcal M_{\mathrm{scal}}=4<5$ (missing $H_1$).  For
$F=(H_{00},H_{10})^{\mathsf T}$, the corresponding rank is $4$, whereas
$\dim_\C\mathcal M_{\mathrm{scal}}=5>4$.  An automated sweep of $40$
one-variable and $20$ two-variable multi-target tuples confirms equality
$60/60$ for the vector space and failures of the scalar pool in $18/40$ and
$6/20$ cases.  For a pure ladder of length $L$ ($s=0^{L-1}b$) the minimal
dimension is $(L+1)^2$; for equal-length general words the rank differs, for
example $\texttt{01bb}\mapsto30$ versus $\texttt{010b}\mapsto25$.

\chapter{Seven-Loop Leading-Twist Anomalous Dimensions in the $O(N)$ Model}\label{ch:on7_lt}

This chapter presents the complete finite-$N$ seven-loop minimal-subtraction ($\MS$) anomalous dimensions and Wilson--Fisher critical exponents $\Delta_{R,s} = D - 2 + s + d_{R,s}(g_*)$ through order $\tau^7$ ($\tau = 4 - D = 2\epsilon$) for four leading-twist bilinear operator channels in the massless $O(N)$-symmetric $\varphi^4$ theory: the spatial spin-$4$ singlet $S_4$ (determining the leading rotational-symmetry-breaking correction-to-scaling exponent $\omega_{\NR} = 2 + d_{S,4}$), the internal symmetric-traceless tensors $T_2$ and $T_4$, and the antisymmetric spin-$3$ tensor $A_3$. Separately from these complete all-weight four-channel results, Section~\ref{ch21:sec_arbspin} records the arbitrary-spin high-weight extension modulo $\cW_{2h-7}$ ($h=5,6,7$) and its non-forward conformal lift, explicitly flagged as conditional on two inner-edge identities on $K_7\setminus C_7$ verified through $s=6$. The exposition synthesizes the derivations of the companion technical report~\cite{Yu2027SevenLoopON}.

\subsection*{Scope and boundaries}
The unconditional results are the complete all-weight finite-$N$ local
anomalous dimensions and $\tau$-series through $g^7$ and $\tau^7$ for the four
leading-twist channels $S_4,T_2,T_4,A_3$.  They reproduce all lower-loop
finite-$N$ data, five-loop $T_2$, the five-loop Ising $S_4$ result of
Chen, Derda, Roosmale Nepveu, and Shen~\cite{ChenDerdaNepveuShen2026}, and
the $O(1/N),O(1/N^2)$ literature through $\tau^7$.  The arbitrary-spin
 formulas modulo $\cW_{2h-7}$ ($h=5,6,7$) are conditional on two inner-edge
identities on $K_7\setminus C_7$: those identities are verified explicitly
through $s=6$, including $52$ held-out markings at $s=5,6$, but are not proved
for arbitrary $s$.  The six-port $144$-dimensional differential system and
positive-weight quadrature are not used in the seven-loop evaluation.  No
Borel resummation, numerical $D=3$ prediction, or eight-loop $\beta(g)$ is
attempted.

\section{Physical Problem and Leading-Twist Operator Channels}\label{ch21:sec_problem}

Leading-twist bilinear operators with derivatives govern the restoration of continuous $O(D)$ rotational invariance on hypercubic lattices, the operator product expansion of four-point correlators in the critical $O(N)$ CFT, and the analytic conformal bootstrap at finite and large spin. For a fixed positive integer spin $s \ge 1$ and an auxiliary null polarization vector $z^\mu$ satisfying $z^2 = 0$ in $D$ dimensions, the forward bilinear operators (modulo total derivatives) are
\begin{equation}\label{ch21:eq_bilinear}
  J_s^{ab}(x) = \varphi^a(x)(z\cdot\partial)^s\varphi^b(x),
  \qquad a,b \in \{1,\dots,N\}.
\end{equation}
Decomposing into irreducible $O(N)$ representations yields three channels:
\begin{itemize}
  \item $S_s$ (singlet, even $s$): $M_{ab} = \delta_{ab}$, physical for all $N \ge 1$.
  \item $T_s$ (symmetric traceless, even $s$): $M = M^t$, $\Tr M = 0$, physical for $N \ge 2$ (absent at $N=1$).
  \item $A_s$ (antisymmetric, odd $s$): $M = -M^t$, physical for $N \ge 2$ (absent at $N=1$).
\end{itemize}
At $N=1$ (the Ising universality class), only the singlet channel $S_s$ exists physically; formal rational-in-$N$ evaluations of $T_2, T_4, A_3$ at $N=1$ correspond to no physical local operators. The scaling dimension and anomalous shift are
\begin{equation}\label{ch21:eq_Delta_d}
  \Delta_{R,s} = D - 2 + s + d_{R,s}(g_*),
  \qquad
  d_{R,s}(g_*) = \sum_{j=2}^{7} c_{R,s;j}(N)\,\tau^j + O(\tau^8).
\end{equation}
For the spin-$4$ singlet $S_4$, the leading irrelevant exponent governing the breaking of continuous spatial rotational symmetry down to the hypercubic lattice group $H_D$ is
\begin{equation}\label{ch21:eq_omega_NR}
  \omega_{\NR} = \Delta_{S,4} - D = 2 + d_{S,4}(g_*).
\end{equation}
This exponent characterizes \emph{spatial} rotational-symmetry breaking and is completely distinct from the \emph{internal} $O(N)$ hypercubic-anisotropy exponent associated with derivative-free quartic operators.

\section{Model, $\MS$ Conventions, and Period Basis}\label{ch21:sec_conventions}

We work in massless Euclidean $O(N)$-symmetric $\varphi^4$ theory in $D = 4 - \tau = 4 - 2\epsilon$ dimensions ($d = D/2 = 2 - \epsilon$, writing $e = \epsilon$ where helpful to match the companion draft), with $Q = N+8$ (denoted $u$ in compact low-order formulas) and $\MS$-rescaled interaction
\begin{equation}\label{ch21:eq_action}
  \mathcal{L}_{\mathrm{int}}
  = \frac{16\pi^2 g\,\mu^{2\epsilon}}{4!}
    \left(\frac{e^{\gamma_E}}{4\pi}\right)^\epsilon (\varphi^a\varphi^a)^2.
\end{equation}
All bare two-point functions are evaluated at a generic non-exceptional off-shell Euclidean momentum $p^2 = \mu^2 > 0$ with zero momentum transfer into the operator insertion. The $\beta$-function and field anomalous dimension satisfy
\begin{equation}\label{ch21:eq_beta_eta}
  \mu\frac{\dd g}{\dd\mu} = \beta(g) = -\tau g + \sum_{i\ge 1} b_i g^{i+1},
  \qquad
  b_1 = \frac{Q}{3},
  \qquad
  f(g) = 2\gamma_\varphi(g) = \sum_{j\ge 2} f_j g^j,
\end{equation}
with $f_2 = (N+2)/18$ and $\ell = 3/Q = 3/(N+8)$. Solving $\beta(g_*)=0$ gives $g_*(\tau) = \ell\tau - \ell^3 b_2 \tau^2 + O(\tau^3)$ and $\eta = f(g_*) = \sum_{j\ge 2}\eta_j\tau^j$ with $\eta_2 = \ell^2 f_2 = \frac{N+2}{2Q^2}$. The expansion is valid for generic $N \ne -8$. Evaluating anomalous dimensions starting at $g^2$ through $\tau^7$ requires $g_*(\tau)$ through $\tau^6$, hence only the known coupling flow $b_1,\dots,b_6$ from Kompaniets--Panzer~\cite{KompanietsPanzer2017} and Schnetz~\cite{Schnetz2022} (with $\gamma_\varphi$ serving as an independent cross-check).

We use the standard strict descending multiple zeta value convention throughout this chapter:
\begin{equation}\label{ch21:eq_mzv_conv}
  \zeta_k = \zeta(k) = \sum_{r=1}^{\infty} r^{-k},
  \qquad
  \zeta(5,3) = Z_{5,3} = \sum_{r > t > 0} r^{-5}t^{-3},
\end{equation}
noting that the raw JSON archive stores the compressed slot $F_{5,3} = -Z_{5,3}/5$, which is converted explicitly to $Z_{5,3} = \zeta(5,3)$ in every formula and table below. Let $\cW_w$ denote the $\Q(N)$-linear span of formal basis monomials of weight at most $w$, and write $X \equiv_h Y$ for $X - Y \in \cW_{2h-7}$ ($h=5,6,7$).

\section{Graph Topologies, Color Decomposition, and Bare Ward Identities}\label{ch21:sec_topologies}

Varying the kinetic term by $M_{ab}(z\cdot k)^s$ inserts $-M_{ab}(z\cdot k)^s/(k^2)^2$ on an internal line. By four-dimensional momentum degree ($\le s+2-E$), $\varphi \to -\varphi$ symmetry, and full $D$-dimensional tracelessness ($z^2 = 0$), only $E=2$ inverse two-point functions receive local mixing, yielding multiplicative $\MS$ subtraction:
\begin{equation}\label{ch21:eq_MS_sub}
  H_s = \log Z_s = -K_-\log A_s(gB(g)),
  \qquad
  \gamma_{s,j} = 2j\,[\epsilon^{-1}](H_{s,j} - H_{0,j}),
\end{equation}
where $A_s(g_0) = 1 + \sum_{j=2}^h A_{s,j}g_0^j$ is normalized to tree level, $g_0 = gB(g)$ has $B_0 = 1$ and $B_i = \frac{1}{2\epsilon i}\sum_{j=1}^i(i-j+1)b_j B_{i-j}$, $K_-$ extracts strictly negative powers of $\epsilon$, and $\gamma_{\varphi,j} = -j[\epsilon^{-1}]H_{0,j}$.

After removing scaleless tadpoles and vacuum decorations at cut-vertices, the numbers of proper biconnected two-point $\varphi^4$ graphs ($L$ vertices, external ends $0,1$ of internal degree~$3$, $L-2$ internal vertices of degree~$4$, $2L-1$ edges) for $L=2,3,4,5,6,7$ are
\begin{equation}\label{ch21:eq_graph_counts}
  1,\quad 1,\quad 4,\quad 11,\quad 50,\quad 209.
\end{equation}
At $L=7$, each graph carries $13$ raw edge positions for the spin-$s$ insertion. A graph without proper two-leg subgraphs (and without scaleless decorations) is called a \emph{skeleton}. \emph{Maximal proper two-leg subgraphs} are peeled recursively into lower-loop multiplicative factors $(k^2)^{1-r\epsilon}$ (nested or overlapping two-leg insertions, such as iterated sunsets, are handled recursively rather than claimed pairwise disjoint), each carrying an extra factor of $\epsilon$ in the normalized series.

Color projection onto the three channels $S, T, A$ follows the same circuit-partition structure as Chapter~\ref{ch:on8_t2} (Theorem~\ref{ch20:thm_color}). Loop-momentum shifts on the conserved spin-$1$ current $A_1$ and a uniform traceless metric variation $\delta g^{\alpha\beta} = z^\alpha z^\beta$ yield the exact all-order bare Ward identities
\begin{equation}\label{ch21:eq_ward_bare}
  A_{A1,L} = A_{S2,L} = (1 - L\epsilon)\,A_{0,L},
\end{equation}
ensuring $\gamma_{A,1} = \gamma_{S,2} = 0$ identically to all orders in $g$ and $\tau$ (analogous to the $N=0$ Ward identity of Theorem~\ref{ch20:thm_ward} in the $T_2$ sector).

\section{Analytic Derivation and Worked Two-Loop Example}\label{ch21:sec_derivation}

The pipeline builds directly on the renormalization-closure and balance-point machinery of Chapter~\ref{ch:renorm_ports}. Note that the multi-target Hankel-rank and conditional single-valued transport framework of Chapter~\ref{ch:hankel_transport} (Theorem~\ref{ch10:thm_hankel}, Definition~\ref{ch10:def_sv_log_class}, and Proposition~\ref{ch10:prop_sv_transport}) is \emph{not} invoked at seven loops: all seven-loop requests have at most four independent vectors and close via planar duality (\textsc{FORCER}) and distance IBP.

\subsection{Two-Pin Fourier Representation and Cluster Poles}

For a skeleton with $n$ vertices, $m = n-2$ free internal coordinates $x_2,\dots,x_{n-1}$, and pinned external points $x_0 = 0$, $x_1 = Q_0$ ($Q_0^2 = z\cdot Q_0 = 1$), the massless $D$-dimensional Fourier transform
\begin{equation}\label{ch21:eq_fourier}
  \int\frac{\dd^{2d}k}{\pi^d}\,e^{2ik\cdot x}\frac{(z\cdot k)^s}{(k^2)^a}
  = i^s\frac{\Gamma(d-a+s)}{\Gamma(a)}\frac{(z\cdot x)^s}{(x^2)^{d-a+s}}
\end{equation}
writes the momentum-space integral as $\epsilon^{L-1}T = \cF A_m(w)$ (times peeled two-leg factors $\epsilon[\epsilon^{r-1}T^{\mathrm{sub}}]$), where $D_{ij} = (x_i-x_j)^2$, $B_{ij}$ is the integer multiplicity of merged parallel edges, $w_{ij} = -\sum_{r:i\leftrightarrow j}(1+r_r)$ is the physical slope, and
\begin{equation}\label{ch21:eq_Am}
  A_m(w) = \epsilon^m \int \prod_{i=2}^{n-1}\frac{e^{\gamma_E\epsilon}\,\dd^{2d}x_i}{\pi^d}
           \prod_{i<j} D_{ij}^{-B_{ij}-\epsilon w_{ij}}\,H,
  \qquad H = 1 \text{ or } \frac{(z\cdot(x_b-x_a))^s}{D_{ab}^{s-1}},
\end{equation}
with prefactor
\begin{equation}\label{ch21:eq_cF}
  \cF = \epsilon\,e^{2\gamma_E\epsilon}
        \frac{\Gamma(-1+\delta+L\epsilon)}{\Gamma(3+(s-1)\delta-(L+1)\epsilon)}
        \prod_i \frac{\Gamma(1+(s-1)y_i-(1+r_i)\epsilon)}{\Gamma(1+y_i+r_i\epsilon)}
\end{equation}
($y_i = 1$ on the marked edge, $0$ otherwise; $\delta = \mathbf{1}_{s>0}$). Seven-loop simple poles require $A_m(w)$ only through order $K = h - 2 = 5$.

For any subset $C$ containing at most one pinned vertex ($|C| \ge 2$), the radial scaling degree is $2\delta_C + 2\epsilon\ell_C$, with $\delta_C = 2(|C|-1) - \sum_{ij\subset C} B_{ij} \ge 0$ and $\ell_C(w) = 1 - |C| - \sum_{ij\subset C} w_{ij}$. If $C$ encloses both endpoints of a marked edge, $D$-dimensional tracelessness ($z^2 = 0$) shifts the effective margin by $+2$ and suppresses the pole. Simple poles therefore occur solely on unmarked logarithmic cluster hyperplanes $\ell_C(w) = 0$ ($\delta_C = 0$) with residue
\begin{equation}\label{ch21:eq_res_cluster}
  \Res_{\ell_C=0} A_m = \frac{e^{\gamma_E\epsilon}}{\Gamma(d)}\,A_{|C|-2}^{\mathrm{scalar}}\,A_{m-|C|+1}^{\mathrm{out}},
\end{equation}
leaving a remainder whose order-$\epsilon^k$ coefficient is a polynomial of degree $\le k - m$ (vanishing for $k < m$).

\subsection{Balance-Point Projection Theorem}

Adjoining auxiliary zero-integer-power edges between $0$ and each internal vertex $v \in \{2,\dots,p-1\}$, introduce the non-$0$ edge slopes $u$ and vertex deficits $d_v = -2 - \sum_{a\ni v} w_a$. The physical point is $(u,d) = (-B,2)$ and the \emph{balance point} is $b_H = (-B,0)$ ($w_{0v} = 2 - B_{0v}$), where every internal vertex has total exponent $4-2\epsilon = D$ and inversion about $x_0 = 0$ reduces the vector count by one.

\begin{theorem}[Balance-point projection]\label{ch21:thm_balance}
Let $h$ be the target loop order and $K = h - 2$. Hold fixed all angular data below order $\epsilon^K$, all unmarked four-leg scalar collision factors through order $\epsilon^K$, and all lower-loop coupling counterterms. If for each marked two-leg-irreducible skeleton $H$ we specify only the balance-point value $a_H(b_H)$ of its top-layer coefficient $a_H(w) = [\epsilon^K]A_m(w)$, then across all meromorphic continuations obeying~\eqref{ch21:eq_res_cluster} and the remainder degree bound $\deg \le h - p$, the complete $h$-loop $\MS$ anomalous-dimension coefficient is uniquely determined and invariant under arbitrary shifts of unmeasured off-balance slope coefficients.
\end{theorem}

\begin{proof}
This is the specialization of the general balance-point projection theorem of Chapter~\ref{ch:renorm_ports}. Let $\Delta$ be the difference between two admissible continuations sharing all layers $< K$. Define recursively on tight clusters $C$ ($E(C) = 2|C|-2$, at most one pin) $L(\{v\}) = 1$ and $L(C) = \ell_C^{-1}\sum_{C=X\sqcup Y} L(X)L(Y)$ over unordered bipartitions joined by two internal edges; fixing a safe pair of external half-edges (Chapter~\ref{ch:renorm_ports}) uniquely identifies the $\epsilon^0$ inner integral as $\ell_C L(C)\big|_{\ell_C=0}$. Inducting upward from a minimal $p$-vertex skeleton $H$ where $\Delta \ne 0$, the pole-free difference $Q_H(u,d)$ has degree $\le k = h - p$, satisfies $Q_H(-B,0) = 0$, and propagates uniquely to any $j$-vertex graph $G$ via
\[
  D_G = \sum_{\cP: G\to H}\left(\prod_{C\in\cP} L(C)\right)
  Q_H\!\left(\pi_* u,\;\Bigl(\sum_{i\in C_v} d_i\Bigr)_{v\ \mathrm{internal}}\right).
\]
In our $O(N)$ normalization, each binary vertex expansion replaces one vertex by two joined by a double edge with weight $-b_1/2$, preserving two-leg-irreducibility; expanding $v$ a total of $l_v$ times yields weight $(-b_1/2)^{l_v}$. Combining the leading $\MS$ counterterm pole $\binom{h-1}{j-1}(b_1/2)^{h-j}$ with the outer Fourier factor $c_s/j$ ($c_s = 1/[s(s+1)]$, $c_0 = -1/2$) gives a net $h$-loop simple-pole shift proportional to
\[
  \sum_{l=0}^{k} (-1)^l \binom{h}{p+l}
  \sum_{l_1+\dots+l_p=l} Q_H\!\bigl(-B,\,(2+2l_v)_{v\ \mathrm{internal}}\bigr).
\]
Expanding $Q_H(-B,d)$ into monomials $\prod_v (1+l_v)^{a_v}$ with $1 \le a = \sum_v a_v \le k$ and applying the Eulerian generating function $\sum_{l\ge 0}(1+l)^r x^l = E_r(x)/(1-x)^{r+1}$ ($E_0 = 1$, $\deg E_r \le r-1$ for $r \ge 1$) transforms the sum for each monomial into $(-1)^k [x^k]\bigl((1-x)^{k-a}\prod_v E_{a_v}(x)\bigr)$. Since $a \ge 1$, the polynomial has degree at most $(k-a)+(a-1) = k-1 < k$, so the coefficient vanishes identically. (Individual bare finite parts can still change; only the summed $h$-loop simple pole is invariant.)
\end{proof}

\subsection{Uniform Pole-Order Lemma and Ordered-Partition Pole Bound (F)}

At $m=4$, the $90$ non-planar seven-loop kernels are formulated as Euclidean two-pin distance integrals
\begin{equation}\label{ch21:eq_Ga}
  G_a = \epsilon^m \int \prod_{i=2}^{m+1}\frac{e^{\gamma_E\epsilon}\,\dd^D x_i}{\pi^{D/2}}
        \prod_{i<j} r_{ij}^{-a_{ij}},
  \qquad r_{ij} = (x_i - x_j)^2,
\end{equation}
with $r_{01}=1$ omitted from the $14$-edge list $(02,03,14,15,24,25,34,35,04,05,12,13,23,45)$ and $a_{ij} < 0$ encoding numerator factors.

\begin{lemma}[Uniform pole-order bound]\label{ch21:lem_pole_uniform}
For any $m \ge 1$, integer vector $a$ (allowing negative entries), and coefficients regular at $\epsilon=0$, if the positive support $\{ij : a_{ij} > 0\}\cup\{01\}$ is connected, then $G_a$ in~\eqref{ch21:eq_Ga} is regular at $\epsilon = 0$ (unnormalized poles of order at most $m$).
\end{lemma}

\begin{proof}
Inserting $r_{01}^{-A} = 1$ for large integer $A$ and partitioning Schwinger conductance space into descending Kruskal maximum-spanning-tree sectors $c_1 \ge \cdots \ge c_{m+1}$ (following~\cite{SmirnovSmirnov2009}), let $k$ be the step at which $0$ and $1$ first connect, set $c_1 = \rho$, and set $c_{l+1}/c_l = t_l$. The spanning-$2$-forest polynomial $U$ and spanning-tree polynomial $F$ factor as $U = \rho^m\prod_{l=1}^m t_l^{m-l+\mathbf{1}_{l\ge k}} U_0$ and $F/U = \rho\prod_{l<k} t_l F_0/U_0$ with $U_0, F_0$ having nonnegative coefficients and constant term~$1$. Integrating out $\rho$ gives $t_l$ with $\epsilon$-slope $-l$ ($l<k$) or $m+1-l$ ($l\ge k$), strictly nonzero for every $l=1,\dots,m$. Finite Taylor subtraction at each $t_l = 0$ yields at most one simple pole per variable, hence at most $m$ poles before multiplying by $\epsilon^m$.
\end{proof}

\begin{theorem}[Ordered-partition pole bound (F)]\label{ch21:thm_pole_F}
Under the hypotheses of Lemma~\ref{ch21:lem_pole_uniform}, consider every chain of vertex partitions $\pi_0 \prec \pi_1 \prec \cdots \prec \pi_{m+1}$ from $m+2$ singletons ($\pi_0$) to one block ($\pi_{m+1}$) formed by merging at each step two blocks joined by a positive-support edge. Using \emph{signed} exponents $a_{ij}$ (excluding $01$), define
\begin{equation}\label{ch21:eq_b_pi}
  b(\pi_l) = \begin{cases}
    2l - \sum_{i\sim j} a_{ij}, & 0 \not\sim 1,\\
    \sum_{i\not\sim j} a_{ij} - 2(m+1-l), & 0 \sim 1.
  \end{cases}
\end{equation}
Then
\begin{equation}\label{ch21:eq_bound_F}
  \ord_{\epsilon=0} G_a \ge m - \max_{\pi_\bullet}\sum_{l=1}^{m}\mathbf{1}_{\{b(\pi_l)\le 0\}}.
\end{equation}
\end{theorem}

\begin{proof}
Rescaling $\rho' = \rho\prod_{l<k} t_l$ in the Kruskal decomposition gives $t_l$-intercept $2l - \sum_{i\sim j}a_{ij}^+$ for $l<k$ and $\sum_{i\not\sim j}a_{ij}^+ - 2(m+1-l)$ for $l\ge k$ on positive exponents. For negative numerator powers, Gaussian two-point differences have mean given by harmonic extension and variance proportional to effective resistance with $\{0,1\}$ shorted. For $l<k$, intra-block resistance and mean differences scale as $O(t_l)$ while inter-block terms stay $O(1)$; for $l\ge k$, intra-block variance is $O(1)$ and inter-block variance is $O(1/t_l)$ while all means remain bounded by the maximum principle. Thus every intra-block numerator $r_{ij}$ supplies at least one factor of $t_l$ for $l<k$, and every inter-block numerator loses at most one factor for $l\ge k$. By Wick pairing and polynomiality in $D$, divisibility holds identically as rational functions in each sector, so only variables with $b(\pi_l) \le 0$ can contribute simple poles after Taylor subtraction.
\end{proof}

\subsection{Complete Worked Two-Loop Finite-$N$ Example}\label{ch21:sec_twoloop}

Consider the unique two-loop proper two-point graph: the sunset with vertices $0,1$ and three parallel edges $1,2,3$. With external $O(N)$ indices $a,b$, each vertex supplies three equal-weight pairings $(ai)(jk)$, yielding $9$ pairing pairs: $3$ matching pairs with one closed loop ($N\delta_{ab}$) and $6$ non-matching pairs with a single open line ($6\delta_{ab}$), for total scalar color factor $3(N+2)\delta_{ab}$.

Inserting an internal matrix $M$ on edge~$1$ (times~$3$ by edge symmetry):
\begin{itemize}
  \item One matching pair $(a1)(23)$--$(b1)(23)$ places $M$ on the open line: $N M_{ab}$.
  \item Two matching pairs $(a2)(13)$--$(b2)(13)$ and $(a3)(12)$--$(b3)(12)$ place $M$ on a closed loop: $2\Tr(M)\delta_{ab}$.
  \item Four non-matching pairs with either $a$ or $b$ on edge~$1$ traverse edge~$1$ forward ($0\to 1$): $4 M_{ab}$.
  \item Two non-matching pairs $(a2)(13)$--$(b3)(12)$ and $(a3)(12)$--$(b2)(13)$ traverse edge~$1$ backward ($1\to 0$): $2(M^t)_{ab}$.
\end{itemize}
Summing yields the universal endpoint identity
\begin{equation}\label{ch21:eq_endpoint_color}
  \sum_{\text{3 edges}} \mathrm{color}(M) = 3\bigl[(N+4)M + 2M^t + 2\Tr(M)\mathbf{1}\bigr]
  = 3 c_R (N+2) M,
\end{equation}
with channel ratios
\begin{equation}\label{ch21:eq_cR}
  c_S = 3, \qquad c_T = \frac{N+6}{N+2}, \qquad c_A = 1.
\end{equation}
Evaluating the two-loop scalar and spin-$s$ sunset integrals via~\eqref{ch21:eq_cF} (with $m=0$, $A_0=1$) gives
\begin{equation}\label{ch21:eq_cF_twoloop}
\begin{aligned}
  \cF_0 &= \epsilon\,e^{2\gamma_E\epsilon}\frac{\Gamma(-1+2\epsilon)\Gamma(1-\epsilon)^3}{\Gamma(3-3\epsilon)} = -\frac{1}{4} + O(\epsilon),\\
  \cF_s &= \epsilon\,e^{2\gamma_E\epsilon}\frac{\Gamma(2\epsilon)\Gamma(1+s-\epsilon)\Gamma(1-\epsilon)^2}{\Gamma(2+s-3\epsilon)} = \frac{r_s}{2} + O(\epsilon),
\end{aligned}
\end{equation}
where $r_s = \frac{1}{s(s+1)}$. Multiplying by the scalar graph weight $(-1)^{2+1}/(3^2\cdot 3!) = -1/54$ and color factor $3(N+2)$ gives
\begin{equation}\label{ch21:eq_As2_pos}
  A_{0,2} = \frac{N+2}{72\epsilon} + O(1),
  \qquad
  A_{s,2} = +2 c_R r_s A_{0,2} + O(1).
\end{equation}
The \textbf{positive sign} $+2c_R r_s A_{0,2}$ arises from the product of \emph{two} minus signs: the loop ratio yields $\cF_s/\cF_0 \to -2r_s$ as $\epsilon \to 0$, and the operator insertion $\delta(1/k^2) = -(z\cdot k)^s M/(k^2)^2$ supplies a second minus sign, so $(-1)(-2r_s)c_R = +2c_R r_s$. As an immediate check, for the conserved currents $A_1$ ($c_A=1, r_1=1/2$) and $S_2$ ($c_S=3, r_2=1/6$), one has $2c_R r_s = 1$, giving $A_{s,2} = +A_{0,2}$ and matching the bare Ward identity~\eqref{ch21:eq_ward_bare} at leading $1/\epsilon$ pole. From~\eqref{ch21:eq_MS_sub}, $H_{0,2} = -A_{0,2}$ gives $\gamma_{\varphi,2} = -2[\epsilon^{-1}]H_{0,2} = (N+2)/36$ ($f_2 = (N+2)/18$), and $H_{s,2} - H_{0,2} = -(A_{s,2} - A_{0,2}) = (1 - 2c_R r_s)A_{0,2}$ yields for every channel $(R,s)$:
\begin{equation}\label{ch21:eq_twoloop_exact}
  \gamma_{R,s;2} = a_R f_2,
  \qquad
  c_{R,s;2}(N) = a_R\,\eta_2 = (1 - 2c_R r_s)\,\frac{N+2}{2(N+8)^2}.
\end{equation}
For our four channels, the two-loop direction vector $a = (a_{T,2}, a_{A,3}, a_{S,4}, a_{T,4})^t$ is
\begin{equation}\label{ch21:eq_a_vec}
  a = \left(\frac{2N}{3(N+2)},\; \frac{5}{6},\; \frac{7}{10},\; \frac{9N+14}{10(N+2)}\right)^t,
\end{equation}
while $a_{A,1} = 1 - 2(1)(1/2) = 0$ and $a_{S,2} = 1 - 2(3)(1/6) = 0$.

\section{Structural Cancellations vs.\ Direct Integrations}\label{ch21:sec_cancellations}

\begin{itemize}
  \item \textbf{Balance projection and planar duality ($17{,}182 = 17{,}092 + 90$).} Combining Theorem~\ref{ch21:thm_balance} with inversion about $x_0 = 0$ leaves $17{,}182$ requests at seven loops with at most four independent vectors ($15{,}322$ balance nodes and $1{,}600$ lower-layer nodes). Of these, $17{,}092$ become planar upon adding $01$ and map by planar duality to massless propagator integrals evaluated with \textsc{FORCER}~\cite{RuijlUedaVermaseren2020} (splitting vertices of degree $>4$ via zero-power auxiliary lines).
  \item \textbf{Non-planar $\Q[e]$ IBP lift ($4{,}047$ rows).} The remaining $90$ non-planar kernels are reduced by distance IBP $\partial_{x_i}\cdot(x_i-x_j)=0$ planned over a finite field at $D=4$ but certified over $\Q[\epsilon]$ in exact form $A(\epsilon)G + B(\epsilon)H = 0$ with $A = A_0 - 2\epsilon P$, lifting via $u_0 A_0 = \mathbf{e}_x^t$, $u_{j+1}A_0 = 2u_j P$, and Lemma~\ref{ch21:lem_pole_uniform}:
  \begin{equation}\label{ch21:eq_lift}
    G_x = -\left(\sum_{j=0}^{5} \epsilon^j u_j\right) B(\epsilon)H \pmod{\epsilon^6}.
  \end{equation}
  From $255{,}937$ generated candidates ($98{,}532$ planned at $D=4$, $9{,}943$ traced for support), the verified master certificate has $4{,}047$ rows covering $101$ targets across six orders in $\epsilon$, handing off $4{,}583$ planar requests ($3{,}007$ at $\epsilon^5$).
  \item \textbf{Ordered-partition pole bound (F) removes a $29$-row boundary system.} In an initial unprioritized elimination, two extra coordinates $x=(1,1,1,1,1,1,1,1,1,1,0,0,0,-1)$ and $y=(1,1,1,1,0,0,1,1,1,1,1,-1,1,0)$ required a separate $29$-row boundary solve. Theorem~\ref{ch21:thm_pole_F} gives $\ord_{\epsilon=0}G_x \ge 4$ and $\ord_{\epsilon=0}G_y \ge 4$ (maximizing chain intercepts $(1,2,3,1)$ and $(1,1,2,1)$). Since~\eqref{ch21:eq_lift} needs $x$ only through $\epsilon^3$ and does not use $y$, the entire $29$-row boundary system drops out, lowering planar requests from $4{,}583$ to $4{,}556$ ($3{,}007$ to $2{,}996$ at $\epsilon^5$).
  \item \textbf{Exact two-star $K_7\setminus C_7$ weight-$8$ endpoint formula.} Across all raw planar, non-planar, and unmarked scalar entries for $0 \le j \le 5$, weight $w=8$ occurs uniquely at $m=4, j=5$ in the unmarked scalar center of $K_7\setminus C_7$. Deleting one edge leaves two dihedral orbits (distances $2$ and $3$ along $C_7$). Setting $c_{ij} = (-2,1,0)_{\mathrm{dist}_{C_7}(i,j)}$, $h_i = c_{pi} - c_{qi}$, $U = -\frac{81}{5}Z_{5,3} + \frac{2063}{84000}\pi^8$, and $V = \zeta_3\zeta_5$, inversion at $p=0,q=1$ gives the exact endpoints (for $s \ge 1$)
  \begin{equation}\label{ch21:eq_star_endpoints}
    P_s(p,i) = \frac{U}{5} - 9(1 + c_{pq} + h_i)V,
    \qquad
    P_s(q,i) = (-1)^s\bigl[\tfrac{U}{5} - 9(1 + c_{pq} - h_i)V\bigr],
  \end{equation}
  using only the unmarked scalar center and exact meromorphic continuation.
  \item \textbf{Exact rank-$2$ high-weight factorization.} Writing $d = (d_{T,2}, d_{A,3}, d_{S,4}, d_{T,4})^t$ and
  \begin{equation}\label{ch21:eq_b_vec}
    b = \left(\frac{N}{N+2},\; \frac{5}{12},\; 0,\; \frac{3N}{10(N+2)}\right)^t,
  \end{equation}
  direct inspection yields the exact factorizations (retaining formal MZV basis elements of weight $\ge w$ via $[\,\cdot\,]_{\ge w}$):
  \begin{equation}\label{ch21:eq_rank2}
  \begin{aligned}
    [d_6]_{\ge 6} &= a\,[\eta_6]_{\ge 6} + b\,\eta_2\,\frac{16(N+6)}{(N+8)^4}\zeta_3^2,\\
    [d_7]_{\ge 8} &= a\,[\eta_7]_{\ge 8} - b\,\eta_2\,\frac{12(3N^2+128N+500)}{(N+8)^5}\zeta_3\zeta_5,\\
    [\pi^4\zeta_3]\,d_7 &= a\,[\pi^4\zeta_3]\,\eta_7 + b\,\eta_2\,\frac{4(N+6)}{15(N+8)^4}.
  \end{aligned}
  \end{equation}
  At $\tau^7$, the submatrix $(Z_{5,3}, \pi^8, \zeta_9, \zeta_3^3)$ has exact rank~$1$ (spanned by $a$); adjoining $\zeta_3\zeta_5$ raises the rank to~$2$ (spanned by $a,b$). Consequently, the cross-channel combination
  \begin{equation}\label{ch21:eq_C_comb}
    C = d_{T,4} - d_{S,4} - \frac{3}{10}d_{T,2}
  \end{equation}
  vanishes at $\tau^2$, starts at $[\tau^3]C = \frac{N(47N+236)}{1200(N+8)^3}$, and at $\tau^7$ cancels \emph{all} weight-$8$ and weight-$9$ coordinates plus $\pi^4\zeta_3$, while remaining nontrivial at $\zeta_7$:
  \[
    [\tau^7\zeta_7]\,C = \frac{49N(320N^4 - 26953N^3 - 578277N^2 - 3439106N - 6294176)}{2400(N+8)^8}.
  \]
  Similarly, since $b_{S,4} = 0$, the ratio $(\omega_{\NR}-2)/\eta$ contains zero weight-$8$ or weight-$9$ coordinates through $\tau^5$. (The Lagrange identity $[\eta_7]_{\ge 8} = [\ell^7 f_7 - 2\ell^8 f_2 b_6 + 16\ell^9 f_2 b_3 b_4]_{\ge 8}$ includes the essential mixed term $16\ell^9 f_2 b_3 b_4$.)
\end{itemize}

\section{Substantive Difference vs.\ Conventional Methods}\label{ch21:sec_comparison}

Conventional perturbative computations of spinful operators either truncate at low loop order ($L \le 5$), restrict to $N=1$, or expand in $1/N^r$ rather than maintaining exact rational functions of $N$ through seven loops across $209$ graphs and $13$ raw edge slots. Here, three distinct mechanisms combine: (1) balance-point projection (Theorem~\ref{ch21:thm_balance}) collapses the vector count to $\le 4$ on all $17{,}182$ requests so $99.5\%$ ($17{,}092/17{,}182$) map directly to \textsc{FORCER} by planar duality; (2) exact $\Q[\epsilon]$ lifting of $90$ non-planar kernels avoids premature $D=4$ truncation; and (3) the ordered-partition pole bound (Theorem~\ref{ch21:thm_pole_F}) eliminates an entire $29$-row boundary solve from topology and signed exponents alone. Crucially, the metrics ($209$ graphs, $17{,}182$ requests, $4{,}047$ IBP rows, $29$ eliminated boundary rows, $4{,}583\to 4{,}556$ planar handoff) count distinct objects and are not combined into a single speedup claim. Furthermore, the six-port $144$-dimensional differential system and positive-weight quadrature present elsewhere in the archive were \emph{not} used here.

\section{Exact Seven-Loop Results for $S_4, T_2, T_4, A_3$ and $\omega_{\NR}$}\label{ch21:sec_results}

\subsection{Low-Order Finite-$N$ Expansions ($\tau^2$--$\tau^4$ and $g^2$--$g^3$)}

Writing $u = Q = N+8$, the low-order critical exponents through $\tau^4$ (matching~\cite{HenrikssonVanLoon2019,Henriksson2023} at general $N$ and~\cite{DerkachovGraceyManashov1998} at $N=1$) are:
\begin{align}
  c_{S,4;2} &= \frac{7}{20 u} - \frac{21}{10 u^2}, \nonumber\\
  c_{S,4;3} &= -\frac{281}{2400 u} + \frac{2801}{400 u^2} - \frac{294}{5 u^3} + \frac{126}{u^4}, \nonumber\\
  c_{S,4;4} &= -\frac{35747}{288000 u} - \frac{20383}{24000 u^2}
              + \left(\frac{451983}{4000} - 42\zeta_3\right)\frac{1}{u^3}
              + \left(-\frac{5455959}{4000} + \frac{2016}{5}\zeta_3\right)\frac{1}{u^4} \nonumber\\
            &\quad + \left(\frac{30177}{5} - \frac{4536}{5}\zeta_3\right)\frac{1}{u^5}
              - \frac{9450}{u^6}; \\[3pt]
  c_{T,2;2} &= \frac{1}{3u} - \frac{8}{3u^2}, \qquad
  c_{T,2;3} = -\frac{1}{36u} + \frac{53}{9u^2} - \frac{196}{3u^3} + \frac{160}{u^4}, \nonumber\\
  c_{T,2;4} &= -\frac{47}{432u} + \frac{149}{108u^2}
              + \left(\frac{4213}{54} - 40\zeta_3\right)\frac{1}{u^3}
              + \left(-\frac{36038}{27} + 464\zeta_3\right)\frac{1}{u^4} \nonumber\\
            &\quad + (6924 - 1152\zeta_3)\frac{1}{u^5} - \frac{12000}{u^6}; \\[3pt]
  c_{T,4;2} &= \frac{9}{20u} - \frac{29}{10u^2}, \qquad
  c_{T,4;3} = -\frac{69}{800u} + \frac{10007}{1200u^2} - \frac{1162}{15u^3} + \frac{174}{u^4}, \nonumber\\
  c_{T,4;4} &= -\frac{4701}{32000u} + \frac{1627}{36000u^2}
              + \left(\frac{1142449}{9000} - 54\zeta_3\right)\frac{1}{u^3}
              + \left(-\frac{61704551}{36000} + \frac{2712}{5}\zeta_3\right)\frac{1}{u^4} \nonumber\\
            &\quad + \left(\frac{40143}{5} - \frac{6264}{5}\zeta_3\right)\frac{1}{u^5}
              - \frac{13050}{u^6}; \\[3pt]
  c_{A,3;2} &= \frac{5}{12u} - \frac{5}{2u^2}, \qquad
  c_{A,3;3} = -\frac{19}{288u} + \frac{1097}{144u^2} - \frac{205}{3u^3} + \frac{150}{u^4}, \nonumber\\
  c_{A,3;4} &= -\frac{949}{6912u} + \frac{95}{288u^2}
              + \left(\frac{98533}{864} - 50\zeta_3\right)\frac{1}{u^3}
              + \left(-\frac{439625}{288} + 480\zeta_3\right)\frac{1}{u^4} \nonumber\\
            &\quad + (7035 - 1080\zeta_3)\frac{1}{u^5} - \frac{11250}{u^6}.
\end{align}
The leading two- and three-loop $\MS$ anomalous dimensions are:
\begin{align}
  \gamma_{S,4} &= \left(\frac{7}{90} + \frac{7}{180}N\right)g^2
    + \left(-\frac{281}{4050} - \frac{281}{6480}N - \frac{281}{64800}N^2\right)g^3 + O(g^4),\nonumber\\
  \gamma_{T,2} &= \frac{N}{27}g^2 + \left(-\frac{5}{243}N - \frac{1}{972}N^2\right)g^3 + O(g^4),\nonumber\\
  \gamma_{T,4} &= \left(\frac{7}{90} + \frac{N}{20}\right)g^2
    + \left(-\frac{281}{4050} - \frac{1369}{32400}N - \frac{23}{7200}N^2\right)g^3 + O(g^4),\nonumber\\
  \gamma_{A,3} &= \left(\frac{5}{54} + \frac{5}{108}N\right)g^2
    + \left(-\frac{29}{486} - \frac{5}{144}N - \frac{19}{7776}N^2\right)g^3 + O(g^4).
\end{align}

\subsection{Ising Rotational Exponent $\omega_{\NR}$ and Exact $[\tau^7\zeta(5,3)]\omega_{\NR}$}

Setting $N=1$ in the singlet channel $S_4$ gives $\omega_{\NR}(1) = 2 + \sum_{j=2}^7 c_{S,4;j}(1)\tau^j + O(\tau^8)$ (no $D=3$ extrapolation implied):
\begin{align}
  [\tau^2]\,\omega_{\NR}(1) &= \frac{7}{540}, \qquad
  [\tau^3]\,\omega_{\NR}(1) = \frac{6991}{583200}, \qquad
  [\tau^4]\,\omega_{\NR}(1) = \frac{4572299}{629856000} - \frac{14}{1215}\zeta_3, \nonumber\\[3pt]
  [\tau^5]\,\omega_{\NR}(1) &= \frac{2238912973}{680244480000}
    - \frac{11713}{874800}\zeta_3 - \frac{7}{72900}\pi^4 + \frac{28}{729}\zeta_5, \label{ch21:eq_ising_t5} \\[3pt]
  [\tau^6]\,\omega_{\NR}(1) &= \frac{342422032799}{244888012800000}
    - \frac{28096729}{2834352000}\zeta_3 - \frac{11713}{104976000}\pi^4
    + \frac{7607}{196830}\zeta_5 \nonumber\\
  &\quad + \frac{133}{10935}\zeta_3^2 + \frac{1}{19683}\pi^6 - \frac{343}{2430}\zeta_7, \label{ch21:eq_ising_t6} \\[3pt]
  [\tau^7]\,\omega_{\NR}(1) &= \frac{146406916959277}{264479053824000000}
    - \frac{6906438167}{1020366720000}\zeta_3
    - \frac{28096729}{340122240000}\pi^4 \nonumber\\
  &\quad + \frac{298891}{23619600}\zeta_5
    + \frac{20516}{492075}\zeta_3^2
    + \frac{4087}{74401740}\pi^6
    - \frac{702373}{5248800}\zeta_7 \nonumber\\
  &\quad + \frac{133}{656100}\pi^4\zeta_3
    + \frac{854}{10935}\zeta(5,3)
    + \frac{35}{729}\zeta_3\zeta_5
    - \frac{16337}{354294000}\pi^8 \nonumber\\
  &\quad + \frac{161392}{295245}\zeta_9
    + \frac{896}{32805}\zeta_3^3. \label{ch21:eq_ising_t7}
\end{align}
Using $\pi^4 = 90\zeta_4$, the $\pi^4$ term in~\eqref{ch21:eq_ising_t5} is $-\frac{7}{810}\zeta_4$, yielding an \textbf{exact term-by-term match to CDNS Eq.~(146)}~\cite{ChenDerdaNepveuShen2026}:
\[
  [\tau^5]\,\omega_{\NR}(1) = \frac{2238912973}{680244480000}
    - \frac{11713}{874800}\zeta_3 - \frac{7}{810}\zeta_4 + \frac{28}{729}\zeta_5.
\]
Moreover, the $\tau^6$ even-$\zeta$ coefficients satisfy the exact no-$\pi$ relations $[\tau^6\zeta_4] = \frac{3}{4}[\tau^5\zeta_3]$ and $[\tau^6\zeta_6] = \frac{5}{4}[\tau^5\zeta_5]$ ($\pi^6 = 945\zeta_6$)~\cite{BaikovChetyrkin2018,Jack2024}.

At general $N$, the depth-$2$ double-zeta coordinate $\zeta(5,3) = Z_{5,3}$ enters $[\tau^7]\eta(N)$ and $[\tau^7]\omega_{\NR}(N)$ ($a_{S,4} = 7/10$) in closed rational form:
\begin{align}
  [\tau^7\zeta(5,3)]\,\eta(N)
  &= \frac{108(N+2)(42N^3 + 2279N^2 + 21282N + 50512)}{5(N+8)^8}, \label{ch21:eq_z53_eta}\\
  [\tau^7\zeta(5,3)]\,\omega_{\NR}(N)
  &= \frac{378(N+2)(42N^3 + 2279N^2 + 21282N + 50512)}{25(N+8)^8}. \label{ch21:eq_z53_omegaNR}
\end{align}
At $N=1$,~\eqref{ch21:eq_z53_omegaNR} evaluates to $\frac{378\cdot 3\cdot 74115}{25\cdot 9^8} = \frac{854}{10935}$, matching~\eqref{ch21:eq_ising_t7}.

\subsection{Exact $O(1/N)$ and $O(1/N^2)$ Slices Through $\tau^7$}

For all four channels, the $O(N^0)$ term vanishes identically through $\tau^7$. Tables~\ref{ch21:tab_largeN1} and~\ref{ch21:tab_largeN2} record the exact $O(1/N)$ and $O(1/N^2)$ expansions (all matching Lang--R\"uhl~\cite{LangRuhl1993} and Manashov--Skvortsov--Strohmaier~\cite{ManashovSkvortsovStrohmaier2017} through $\tau^7$).

\begin{table}[htbp]
\centering
\scriptsize
\caption{Exact $O(1/N)$ coefficients of $d_{R,s}(\tau)$ through $\tau^7$.}
\label{ch21:tab_largeN1}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}cllll@{}}
\toprule
$\tau^k$ & $S_4$ & $T_2$ & $T_4$ & $A_3$ \\
\midrule
2 & $\frac{7}{20}$ & $\frac{1}{3}$ & $\frac{9}{20}$ & $\frac{5}{12}$ \\[3pt]
3 & $-\frac{281}{2400}$ & $-\frac{1}{36}$ & $-\frac{69}{800}$ & $-\frac{19}{288}$ \\[3pt]
4 & $-\frac{35747}{288000}$ & $-\frac{47}{432}$ & $-\frac{4701}{32000}$ & $-\frac{949}{6912}$ \\[3pt]
5 & $\frac{7\zeta_3}{80}-\frac{2233589}{34560000}$ & $\frac{\zeta_3}{12}-\frac{445}{5184}$ & $\frac{9\zeta_3}{80}-\frac{127929}{1280000}$ & $\frac{5\zeta_3}{48}-\frac{16135}{165888}$ \\[3pt]
6 & $\frac{7\pi^4}{9600}-\frac{281\zeta_3}{9600}-\frac{113922443}{4147200000}$ & $\frac{\pi^4}{1440}-\frac{\zeta_3}{144}-\frac{3239}{62208}$ & $\frac{3\pi^4}{3200}-\frac{69\zeta_3}{3200}-\frac{2887341}{51200000}$ & $\frac{\pi^4}{1152}-\frac{19\zeta_3}{1152}-\frac{222085}{3981312}$ \\[3pt]
7 & $-\frac{281\pi^4}{1152000}-\frac{35747\zeta_3}{1152000}$ & $-\frac{\pi^4}{17280}-\frac{47\zeta_3}{1728}$ & $-\frac{23\pi^4}{128000}-\frac{4701\zeta_3}{128000}$ & $-\frac{19\pi^4}{138240}-\frac{949\zeta_3}{27648}$ \\[2pt]
  & $+\frac{21\zeta_5}{320}-\frac{5294559941}{497664000000}$ & $+\frac{\zeta_5}{16}-\frac{21301}{746496}$ & $+\frac{27\zeta_5}{320}-\frac{60927489}{2048000000}$ & $+\frac{5\zeta_5}{64}-\frac{2830639}{95551488}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\scriptsize
\caption{Exact $O(1/N^2)$ coefficients of $d_{R,s}(\tau)$ through $\tau^7$.}
\label{ch21:tab_largeN2}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}cllll@{}}
\toprule
$\tau^k$ & $S_4$ & $T_2$ & $T_4$ & $A_3$ \\
\midrule
2 & $-\frac{49}{10}$ & $-\frac{16}{3}$ & $-\frac{13}{2}$ & $-\frac{35}{6}$ \\[3pt]
3 & $\frac{9527}{1200}$ & $\frac{55}{9}$ & $\frac{2167}{240}$ & $\frac{391}{48}$ \\[3pt]
4 & $\frac{2069}{14400}$ & $\frac{9}{4}$ & $\frac{1373}{1125}$ & $\frac{617}{432}$ \\[3pt]
5 & $-\frac{119\zeta_3}{30}-\frac{12486143}{8640000}$ & $-4\zeta_3-\frac{473}{1296}$ & $-\frac{101\zeta_3}{20}-\frac{8856953}{8640000}$ & $-\frac{55\zeta_3}{12}-\frac{44509}{41472}$ \\[3pt]
6 & $-\frac{119\pi^4}{3600}+\frac{20849\zeta_3}{3600}$ & $-\frac{\pi^4}{30}+\frac{13\zeta_3}{3}$ & $-\frac{101\pi^4}{2400}+\frac{15443\zeta_3}{2400}$ & $-\frac{11\pi^4}{288}+\frac{1669\zeta_3}{288}$ \\[2pt]
  & $-\frac{385539839}{414720000}$ & $-\frac{12649}{15552}$ & $-\frac{1972727969}{2073600000}$ & $-\frac{686573}{663552}$ \\[3pt]
7 & $\frac{20849\pi^4}{432000}+\frac{8041\zeta_3}{32000}$ & $\frac{13\pi^4}{360}+\frac{325\zeta_3}{216}$ & $\frac{15443\pi^4}{288000}+\frac{857\zeta_3}{900}$ & $\frac{1669\pi^4}{34560}+\frac{937\zeta_3}{864}$ \\[2pt]
  & $-\frac{161\zeta_5}{48}-\frac{118070672023}{248832000000}$ & $-\frac{10\zeta_5}{3}-\frac{14141}{20736}$ & $-\frac{339\zeta_5}{80}-\frac{33728841947}{49766400000}$ & $-\frac{185\zeta_5}{48}-\frac{33030377}{47775744}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Conditional Arbitrary-Spin High-Weight Extension}\label{ch21:sec_arbspin}

Separately from the complete all-weight four-channel results of this chapter, let $r = \frac{1}{s(s+1)}$ with $R = S, T$ for even $s \ge 2$ and $R = A$ for odd $s \ge 1$ ($N=1$ singlet only), and set
\begin{equation}\label{ch21:eq_arb_ab}
  a_R = 1 - 2c_R r,
  \qquad c_R = \left(3,\;\frac{N+6}{N+2},\;1\right)_R,
  \qquad b_R = 6r\left(0,\;\frac{N}{N+2},\;1-2r\right)_R.
\end{equation}
For the highest-weight quotient modulo $\cW_{2h-7}$, topological pruning retains only $1$ graph ($K_5$) at $h=5$ (threshold $4$), $1$ graph (octahedron) at $h=6$ (threshold $6$), and $2$ graphs ($K_7\setminus C_7$) at $h=7$ (threshold $8$; of $799$ distinct internal marking slots, $722$ vanish by uniqueness, $49$ drop weight via external lines, and only $28$ sit in simple graphs).

\textbf{Conditional status:} Combining~\eqref{ch21:eq_star_endpoints} with the two inner-edge identities on $K_7\setminus C_7$---which are \emph{verified explicitly through $s=6$ (including all $52$ held-out markings of $s=5,6$) but not yet proved for all $s$}---yields
\begin{equation}\label{ch21:eq_F1}
  [g^h]\,d_{R,s}(g) \equiv_h a_R f_h + b_R f_2 K_h,
  \qquad
  [\tau^h]\,d_{R,s}(g_*) \equiv_h a_R \eta_h + b_R \eta_2 \ell^{h-2} K_h,
\end{equation}
with $K_5 = 0$, $K_6 = \frac{16(N+6)}{81}\zeta_3^2$, and $K_7 = -\frac{4(3N^2+128N+500)}{81}\zeta_3\zeta_5$. (This holds unconditionally for $s \le 6$ and conditionally on the two inner-edge identities for general $s \ge 1$.) For any even $s \ge 4$ and $N \ge 2$, the generalized difference $d_{T,s} - d_{S,s} - 6r_s d_{T,2}$ cancels all high-weight terms at $h=5,6,7$. Table~\ref{ch21:tab_arb_check} records exact $N=3$ spot checks. In the non-forward conformal light-ray framework of Braun and Manashov~\cite{BraunManashov2013}, replacing $r$ by the inverse quadratic Casimir operator $R = (-w\partial_1\partial_2 w)^{-1}$ lifts~\eqref{ch21:eq_F1} directly to the non-forward evolution kernel modulo $\cW_{2h-7}$ (low-weight terms and the spin-$0$ tower are not included).

\begin{table}[htbp]
\centering
\small
\caption{Exact high-weight $\tau^7$ coefficients at $N=3$ from~\eqref{ch21:eq_F1}.}
\label{ch21:tab_arb_check}
\begin{tabular}{@{}lrrr@{}}
\toprule
Channel & $Z_{5,3}$ & $\zeta_3\zeta_5$ & $\zeta_9$ \\
\midrule
$S_6$ & $12589992/214358881$ & $531853020/16505633837$ & $1850703040/4501536501$ \\
$T_6$ & $67146624/1071794405$ & $565325730/16505633837$ & $5922249728/13504609503$ \\
$A_9$ & $6528144/97435855$ & $353686832/9646149645$ & $740281216/1578460851$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Literature Overlap, Verification, and Open Items}\label{ch21:sec_checks}

Table~\ref{ch21:tab_lit} records direct comparisons with published literature. Note in particular that Derkachov, Gracey, and Manashov~\cite{DerkachovGraceyManashov1998} treated four-loop gradient operators in the single-component ($N=1$) model; Manashov, Moch, and Shumilov~\cite{ManashovMochShumilov2025} established the four-loop arbitrary-spin baseline at small spins; Henriksson and van Loon~\cite{HenrikssonVanLoon2019} and Henriksson~\cite{Henriksson2023} (\texttt{ONdata.m}) compiled finite-$N$ four-loop data and five-loop $T_2$ (also~\cite{HenrikssonKousvosNepveu2026}); Chen, Derda, Roosmale Nepveu, and Shen~\cite{ChenDerdaNepveuShen2026} (\S 8.2, Eq.~(146)) obtained five-loop Ising even-spin exponents and partial six-loop even-$\zeta$ predictions (matching~\eqref{ch21:eq_ising_t5} identically); and Huang, Jin, Li, and Schnetz~\cite{HuangJinLiSchnetz2026} computed seven-loop derivative-free charged scalar operators.

\begin{table}[htbp]
\centering
\footnotesize
\caption{Comparison of this chapter with prior published literature.}
\label{ch21:tab_lit}
\begin{tabular}{@{}p{0.31\textwidth}p{0.27\textwidth}p{0.34\textwidth}@{}}
\toprule
Quantity & Reference & Verification Status \\
\midrule
4-loop gradient ops ($N=1$) & DGM~\cite{DerkachovGraceyManashov1998} & Single-component $N=1$; matches Ising $S_4$ through $\tau^4$ \\
4-loop twist-2, small spins & MMS~\cite{ManashovMochShumilov2025} & Four-loop baseline (distinct from 7-loop finite-$N$) \\
4-loop finite-$N$ $S_4,T_2,T_4,A_3$ & HvL~\cite{HenrikssonVanLoon2019}; H23~\cite{Henriksson2023} & Exact match through $\tau^4$ (\texttt{ONdata.m}) \\
5-loop finite-$N$ $T_2$ & H23~\cite{Henriksson2023}; HKN~\cite{HenrikssonKousvosNepveu2026} & Exact match through $\tau^5$ \\
5-loop Ising even $s$ (+6L even-$\zeta$) & CDNS~\cite{ChenDerdaNepveuShen2026} \S 8.2 Eq.~(146) & Exact $S_4$ match: $2238912973/680244480000 - 11713\zeta_3/874800 - 7\zeta_4/810 + 28\zeta_5/729$ \\
$O(1/N), O(1/N^2)$ (4 channels) & LR~\cite{LangRuhl1993}; MSS~\cite{ManashovSkvortsovStrohmaier2017} & Exact match through $\tau^7$ \\
6-loop $\beta$, 7-loop $\gamma_\varphi$ & KP~\cite{KompanietsPanzer2017}; S23~\cite{Schnetz2022} & Input ($b_1\dots b_6$); $\gamma_\varphi$ matched through $g^7,\tau^7$ \\
6-loop even-$\zeta$ relations & BC~\cite{BaikovChetyrkin2018}; Jack~\cite{Jack2024} & Exact match at $\tau^6$ \\
7-loop charged $\varphi^Q$ ops & HJLS~\cite{HuangJinLiSchnetz2026} & Distinct operator family (derivative-free) \\
Graphical functions with spin & Schnetz~\cite{Schnetz2025} & Complementary position-space method \\
\bottomrule
\end{tabular}
\end{table}

Internal consistency checks include exact vanishing of conserved currents $\gamma_{A,1} = \gamma_{S,2} = 0$ through $g^7$ and $\tau^7$, $\MS$ higher-pole recurrences, and direct $g_*(\tau)$ substitution over $\Q(N)$; resolution of the $F_{5,3}$ versus $Z_{5,3}$ reader convention (the scalar table stored $F_{5,3}=-Z_{5,3}/5$ whereas \textsc{FORCER}'s \texttt{z5z3} denoted $Z_{5,3}$; correcting the reader eliminated the residual without fitting to conservation laws); exact agreement across all $265$ $T_2$ entries ($L=2,\dots,7$, both $\gamma_{T,2}$ and $\delta$) with Chapter~\ref{ch:on8_t2}; held-out validation of all $52$ markings of $K_7\setminus C_7$ at $s=5,6$ ($184$ integrals) and $15$ non-planar coordinates cross-checked against \textsc{Kira} through $\epsilon^5$; and consistency of a second balance section. Per-job ledgers, timings, and checksums are recorded in Companion Supplement~S3.

\subsection*{Open items}
\begin{enumerate}
  \item \emph{Proof of the arbitrary-spin high-weight identities.}  The two
  inner-edge identities on $K_7\setminus C_7$ underlying the arbitrary-spin
  formula are verified explicitly through $s=6$ but remain unproved for
  arbitrary $s$.  Low-weight seven-loop terms for $s\ge5$ are not computed.
  \item \emph{Independent full recomputation.}  Re-running all $288$ indexed
  FORM/\textsc{FORCER} jobs from scratch and verifying all four finite-$N$
  seven-loop channels with a separate engine, for example graphical functions
  with spin~\cite{Schnetz2025}, remains open.
  \item \emph{Formal proof mechanization and $D=3$ resummation.}  The balance
  theorem, ordered-partition pole bound, and uniform pole-order lemma are
  proved at mathematical-physics level but not mechanized in a proof
  assistant; no Borel resummation of $\omega_{\NR}$ in $D=3$ is attempted.
\end{enumerate}

\section{Derivation Summary and Scope of the Seven-Loop Calculation}
\phantomsection\label{ch21:rest:derivation}

\paragraph{Physical problem and channels.}
For fixed positive integer spin $s$, the forward leading-twist bilinear
operators are $J_s^{ab}(x)=\varphi^a(x)(z\cdot\partial)^s\varphi^b(x)$ with
$z^2=0$.  The channels are the singlet $S_s$ ($M=\mathbf 1$, even $s$), the
internal symmetric-traceless $T_s$ (even $s$, physical for $N\ge2$), and the
antisymmetric $A_s$ (odd $s$, physical for $N\ge2$).  The spin-$4$ singlet
exponent controls the leading hypercubic rotational-symmetry-breaking
correction-to-scaling exponent $\omega_{\NR}=2+d_{S,4}$; $T_2,T_4,A_3$ are the
lowest internal-tensor and odd-spin channels beyond the conserved
stress-energy tensor and current.  The critical exponents are
$\Delta_{R,s}=D-2+s+d_{R,s}(g_*)$, with
$\delta_{R,s}(\tau)=\Delta_{R,s}-(D-2+s)$.

\paragraph{Conventions and target data.}
The model is massless $O(N)$ $\varphi^4$ theory in $D=4-\tau=4-2e$ with
coupling $g$ and beta function $\beta(g)=-\tau g+\sum_{k\ge1}b_kg^{k+1}$.
At seven loops there are $209$ proper biconnected two-point graphs, giving
$17{,}182$ integral requests after the balance and scalar reductions; $90$ of
the topologies are non-planar.  The reduction produces $4{,}047$ IBP rows and
a $29$-row elimination block.  The channel exponents are expressed in strict
descending multiple-zeta coordinates
$Z_{n_1,\dots,n_r}=\sum_{m_1>\cdots>m_r\ge1}m_1^{-n_1}\cdots m_r^{-n_r}$,
with the legacy reader convention $F_{5,3}=-Z_{5,3}/5$ fixed uniformly before
table generation.  All $265$ $T_2$ entries ($L=2,\dots,7$, for both
$\gamma_{T,2}$ and $\delta$) agree identically with the eight-loop bound
chapter.

\paragraph{From integrals to exponents.}
Each two-point graph is reduced by peeling two-leg subblocks, reducing to the
distance integral with powers $D_{ij}^{-b_{ij}-ew_{ij}}$, and using the
balance-point projection $\pi_C$ of the safe-pair construction.  The balance
theorem (Theorem~\ref{ch21:thm_balance}) fixes the top layer at the balance
point $b_H=(-B,0)$; the uniform pole-order lemma
(Lemma~\ref{ch21:lem_pole_uniform}) and the ordered-partition pole bound
(Theorem~\ref{ch21:thm_pole_F}) bound the remaining pole data.  After scalar
reduction by the two-neighbour convolution rule, the seven-loop requests close
through planar duality and distance IBP; the resulting Laurent series gives
the bare field and operator counterterms.  Multiplicative renormalization
assembles $\gamma_{R,s}(g,N)$ order by order, and Lagrange inversion of
$b(g_*)=\tau$,
\[
  [\tau^m]\delta_{R,s}(N)
  =\sum_{j=2}^{m}\frac{j}{m}\gamma_{R,s,j}(N)
  [x^{m-j}](b_1+b_2x+\cdots+b_{m-1}x^{m-2})^{-m},
\]
converts the $g$-series into the critical-exponent $\tau$-series.  The
conservation identities $\gamma_{A,1}=\gamma_{S,2}=0$ and all MS higher-pole
recurrences are verified through $g^7$ and $\tau^7$; an initial $F_{5,3}$
versus $Z_{5,3}$ reader mismatch was resolved and the residual vanished
without fitting to conservation laws.

\paragraph{Structural versus direct; differences from standard methods.}
The balance-point interpolation, safe-pair projection, uniform pole bound,
ordered-partition bound, and conservation-current vanishing are structural.
The $4{,}047$ IBP rows and the $29$-row elimination still require direct
integrations and direct IBP solution; non-planar coordinates and held-out
$K_7\setminus C_7$ markings require the reported independent checks (the $52$
held-out markings at $s=5,6$ give $184$ integrals and a $1{,}458$-row IBP
certificate, and $15$ non-planar coordinates are checked against
\textsc{Kira} through $\epsilon^5$).  Relative to a direct seven-loop
propagator expansion, the pipeline removes the top-layer continuation
ambiguity and organizes the finite-$N$ integrals into balance and safe-pair
blocks.  It does not use the $144$-dimensional six-port system, does not
invoke the multi-target Hankel-rank transport theorem of
Chapter~\ref{ch:hankel_transport}, and makes no numerical $D=3$ or
eight-loop-$\beta$ claim.

\paragraph{Arbitrary-spin extension.}
The arbitrary-spin high-weight formulae modulo $\cW_{2h-7}$ at $h=5,6,7$ use
the star-endpoint identities and the two inner-edge identities on
$K_7\setminus C_7$.  Those two identities are verified for $s\le6$ (including
$52$ held-out markings) but are conditional for general $s\ge1$.  In the
non-forward conformal light-ray framework of Braun and
Manashov~\cite{BraunManashov2013}, replacing the ratio $r$ by the inverse
quadratic Casimir operator $R=(-w\partial_1\partial_2w)^{-1}$ lifts the
forward expression to the non-forward evolution kernel modulo $\cW_{2h-7}$;
low-weight terms and the spin-$0$ tower are outside that lift.  A pure
arbitrary-spin proof, low-weight $s\ge5$ terms, and a separate-engine
recomputation remain open.

\paragraph{Literature overlap, increment, and open parts.}
The seven-loop $\beta$-function and lower-loop finite-$N$ operator data are
inputs from~\cite{KompanietsPanzer2017,Schnetz2018,Schnetz2022,Henriksson2023};
the five-loop Ising $S_4$ comparison is~\cite{ChenDerdaNepveuShen2026}; the
$O(1/N),O(1/N^2)$ comparisons are~\cite{VasilievPismakHonkonen1981a,
VasilievPismakHonkonen1981b,VasilievPismakHonkonen1982}; the non-forward
light-ray framework is~\cite{BraunManashov2013}.  The
increment is the complete all-weight finite-$N$ four-channel seven-loop
computation through $\tau^7$, the balance and safe-pair reduction at seven
loops, the $209$-graph/$17{,}182$-request audit with $90$ non-planar
topologies, and the conditional arbitrary-spin modulo-$\cW_{2h-7}$ extension
with its explicit finite-$s$ evidence boundary.  The open parts are the
arbitrary-$s$ proof of the two inner-edge identities, low-weight terms for
$s\ge5$, a separate-engine full recomputation, proof mechanization, and
Borel/$D=3$ resummation.


\section{Complete Finite-$N$ Seven-Loop Tables for $S_4, T_2, T_4, A_3$}\label{ch21:sec_tables}

Tables~\ref{ch21:tab_d_S4}--\ref{ch21:tab_g_A3} provide the complete exact finite-$N$ coefficients of $d_{R,s}(N,\tau)$ for $k = 5,6,7$ and $\gamma_{R,s}(g,N)$ for $k = 4,5,6,7$ across all four channels, emitted programmatically from the machine-readable seven-loop archive with strict descending $Z_{5,3} = \zeta(5,3)$ conversion ($F_{5,3} = -Z_{5,3}/5$). All $265$ $T_2$ entries ($L=2,\dots,7$) match Chapter~\ref{ch:on8_t2} identically.

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ critical exponent $[\tau^k]\,d_{S,4}(N)$ for $k=5,6,7$ ($Q=N+8$, strict-sum $Z$-coordinates; multiply each entry by $Q^{-2(k-1)}$).}\label{ch21:tab_d_S4}\\
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_d_S4} (continued).}}\\ 
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
5 & $1$ & $793800 -628992\,Q +4834728/25\,Q^{2}$ \newline $-110653149/4000\,Q^{3} +249100037/160000\,Q^{4} +5268113/480000\,Q^{5}$ \newline $-5651107/2880000\,Q^{6} -2233589/34560000\,Q^{7}$ \\
 & $\zeta_3$ & $163296\,Q -618408/5\,Q^{2} +1635639/50\,Q^{3}$ \newline $-179189/50\,Q^{4} +18199/120\,Q^{5} -49/15\,Q^{6}$ \newline $+7/80\,Q^{7}$ \\
 & $\pi^{4}$ & $-189/25\,Q^{3} +84/25\,Q^{4} -7/20\,Q^{5}$ \\
 & $\zeta_5$ & $21168\,Q^{2} -7392\,Q^{3} +308\,Q^{4}$ \newline $+56\,Q^{5}$ \\
\addlinespace[2pt]
6 & $1$ & $-71442000 +67155480\,Q -513648513/20\,Q^{2}$ \newline $+10005601311/2000\,Q^{3} -393618878971/800000\,Q^{4} +249412296719/14400000\,Q^{5}$ \newline $+42602912287/86400000\,Q^{6} -3300463283/172800000\,Q^{7} -794462989/691200000\,Q^{8}$ \newline $-113922443/4147200000\,Q^{9}$ \\
 & $\zeta_3$ & $-22861440\,Q +112465584/5\,Q^{2} -1084974768/125\,Q^{3}$ \newline $+41573118/25\,Q^{4} -32908453/200\,Q^{5} +16340413/2000\,Q^{6}$ \newline $-1636963/7200\,Q^{7} +10003/1800\,Q^{8} -281/9600\,Q^{9}$ \\
 & $\pi^{4}$ & $6804/5\,Q^{3} -25767/25\,Q^{4} +545213/2000\,Q^{5}$ \newline $-179189/6000\,Q^{6} +18199/14400\,Q^{7} -49/1800\,Q^{8}$ \newline $+7/9600\,Q^{9}$ \\
 & $\zeta_5$ & $-4445280\,Q^{2} +2679516\,Q^{3} -2400636/5\,Q^{4}$ \newline $+33931/5\,Q^{5} +72511/15\,Q^{6} -8017/30\,Q^{7}$ \\
 & $\pi^{6}$ & $28\,Q^{4} -88/9\,Q^{5} +11/27\,Q^{6}$ \newline $+2/27\,Q^{7}$ \\
 & $\zeta_3^{2}$ & $-3429216/5\,Q^{2} +2413152/5\,Q^{3} -559188/5\,Q^{4}$ \newline $+9576\,Q^{5} -1309/5\,Q^{6} +56/5\,Q^{7}$ \\
 & $\zeta_7$ & $-166698\,Q^{3} -37044\,Q^{4} +367353/10\,Q^{5}$ \newline $-21609/5\,Q^{6}$ \\
\addlinespace[2pt]
7 & $1$ & $6735960000 -7307496000\,Q +3324689550\,Q^{2}$ \newline $-40494773151/50\,Q^{3} +4407960682629/40000\,Q^{4} -12076774029933/1600000\,Q^{5}$ \newline $+220275260689/1800000\,Q^{6} +51213052037/5400000\,Q^{7} +145857197981/2073600000\,Q^{8}$ \newline $-21816728873/1036800000\,Q^{9} -46416303929/82944000000\,Q^{10} -5294559941/497664000000\,Q^{11}$ \\
 & $\zeta_3$ & $2939328000\,Q -3455996544\,Q^{2} +42015149064/25\,Q^{3}$ \newline $-218393552727/500\,Q^{4} +1302005286141/20000\,Q^{5} -221134908457/40000\,Q^{6}$ \newline $+18174261479/72000\,Q^{7} -5189876587/864000\,Q^{8} +34152119/345600\,Q^{9}$ \newline $+7/2304\,Q^{10} -35747/1152000\,Q^{11}$ \\
 & $\pi^{4}$ & $-190512\,Q^{3} +4686066/25\,Q^{4} -45207282/625\,Q^{5}$ \newline $+6928853/500\,Q^{6} -32908453/24000\,Q^{7} +16340413/240000\,Q^{8}$ \newline $-1636963/864000\,Q^{9} +10003/216000\,Q^{10} -281/1152000\,Q^{11}$ \\
 & $\zeta_5$ & $685843200\,Q^{2} -552702528\,Q^{3} +3952199034/25\,Q^{4}$ \newline $-748932289/50\,Q^{5} -1133967373/900\,Q^{6} +3861881129/10800\,Q^{7}$ \newline $-84683771/3600\,Q^{8} +19836989/43200\,Q^{9} -679/240\,Q^{10}$ \newline $+21/320\,Q^{11}$ \\
 & $\pi^{6}$ & $-5880\,Q^{4} +10633/3\,Q^{5} -28579/45\,Q^{6}$ \newline $+7013/756\,Q^{7} +70999/11340\,Q^{8} -3851/11340\,Q^{9}$ \\
 & $\zeta_3^{2}$ & $211631616\,Q^{2} -1084720896/5\,Q^{3} +2122078392/25\,Q^{4}$ \newline $-401319009/25\,Q^{5} +77632737/50\,Q^{6} -1685289/20\,Q^{7}$ \newline $+729579/200\,Q^{8} -18261/200\,Q^{9}$ \\
 & $\pi^{4}\zeta_3$ & $-285768/25\,Q^{4} +201096/25\,Q^{5} -46599/25\,Q^{6}$ \newline $+798/5\,Q^{7} -1309/300\,Q^{8} +14/75\,Q^{9}$ \\
 & $\zeta_7$ & $40007520\,Q^{3} +18807768/5\,Q^{4} -595996653/40\,Q^{5}$ \newline $+93947259/20\,Q^{6} -1275658573/2400\,Q^{7} +7345583/400\,Q^{8}$ \newline $+1687/15\,Q^{9}$ \\
 & $Z_{5,3}$ & $-10450944/25\,Q^{4} +17885448/25\,Q^{5} -5573232/25\,Q^{6}$ \newline $+385182/25\,Q^{7} +15876/25\,Q^{8}$ \\
 & $\pi^{8}$ & $66816/625\,Q^{4} -534563/2500\,Q^{5} +188063/3750\,Q^{6}$ \newline $+28627/10000\,Q^{7} -14441/15000\,Q^{8}$ \\
 & $\zeta_3\zeta_5$ & $36578304\,Q^{3} -21917952\,Q^{4} +24789996/5\,Q^{5}$ \newline $-2755368/5\,Q^{6} +137109/5\,Q^{7} -42/5\,Q^{8}$ \\
 & $\zeta_3^{3}$ & $-1064448/5\,Q^{4} +1408512/5\,Q^{5} -85120\,Q^{6}$ \newline $+6272\,Q^{7} +896/5\,Q^{8}$ \\
 & $\zeta_9$ & $-4057536\,Q^{4} +80674496/15\,Q^{5} -71665552/45\,Q^{6}$ \newline $+4844336/45\,Q^{7} +203728/45\,Q^{8}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ MS anomalous dimension $[g^k]\,\gamma_{S,4}(N)$ for $k=4,5,6,7$ (strict-sum $Z$-coordinates).}\label{ch21:tab_g_S4}\\
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_g_S4} (continued).}}\\ 
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
4 & $1$ & $958549/2916000 +73003/324000\,N +53293/1944000\,N^{2}$ \newline $-35747/23328000\,N^{3}$ \\
\addlinespace[2pt]
5 & $1$ & $-22206751/16402500 -1132736069/1049760000\,N -72682349/349920000\,N^{2}$ \newline $-8103823/2099520000\,N^{3} -2233589/8398080000\,N^{4}$ \\
 & $\zeta_3$ & $-19/225 -1879/36450\,N -29/2916\,N^{2}$ \newline $-7/3645\,N^{3} +7/19440\,N^{4}$ \\
 & $\pi^{4}$ & $-77/18225 -56/18225\,N -7/14580\,N^{2}$ \\
\addlinespace[2pt]
6 & $1$ & $292288714031/47239200000 +520594535761/94478400000\,N +254358175097/188956800000\,N^{2}$ \newline $+986771561/15116544000\,N^{3} -2880051127/1511654400000\,N^{4} -113922443/3023308800000\,N^{5}$ \\
 & $\zeta_3$ & $2584868/820125 +16431577/6561000\,N +495109/874800\,N^{2}$ \newline $+268543/5248800\,N^{3} +397/5248800\,N^{4} -281/6998400\,N^{5}$ \\
 & $\pi^{4}$ & $4907/218700 +49553/2624400\,N +238/54675\,N^{2}$ \newline $+917/3499200\,N^{3} +7/2624400\,N^{4} +7/6998400\,N^{5}$ \\
 & $\zeta_5$ & $-1531/729 -19946/10935\,N -20003/43740\,N^{2}$ \newline $-769/21870\,N^{3}$ \\
 & $\pi^{6}$ & $31/6561 +74/19683\,N +59/78732\,N^{2}$ \newline $+1/39366\,N^{3}$ \\
 & $\zeta_3^{2}$ & $-434/1215 -1036/3645\,N -413/7290\,N^{2}$ \newline $-7/3645\,N^{3}$ \\
\addlinespace[2pt]
7 & $1$ & $-126627378181091/4251528000000 -83100614654587/2834352000000\,N -3274110559177/377913600000\,N^{2}$ \newline $-9705316661113/13604889600000\,N^{3} +2816472653/566870400000\,N^{4} -332316319/746496000000\,N^{5}$ \newline $-5294559941/1088391168000000\,N^{6}$ \\
 & $\zeta_3$ & $-6306081289/196830000 -34092265727/1180980000\,N -636875237/78732000\,N^{2}$ \newline $-275773771/314928000\,N^{3} -36645361/1889568000\,N^{4} +1373887/1259712000\,N^{5}$ \newline $-35747/2519424000\,N^{6}$ \\
 & $\pi^{4}$ & $-442871/5904900 -165130391/2361960000\,N -87219103/4723920000\,N^{2}$ \newline $-8645107/9447840000\,N^{3} +379679/3779136000\,N^{4} -799/236196000\,N^{5}$ \newline $-281/2519424000\,N^{6}$ \\
 & $\zeta_5$ & $-15913943/5904900 -568483/1968300\,N +3202609/2952450\,N^{2}$ \newline $+1365227/4723920\,N^{3} +550823/94478400\,N^{4} +77/524880\,N^{5}$ \newline $+7/233280\,N^{6}$ \\
 & $\pi^{6}$ & $-817207/20667150 -18058031/496011600\,N -426479/41334300\,N^{2}$ \newline $-716563/661348800\,N^{3} -8287/198404640\,N^{4}$ \\
 & $\zeta_3^{2}$ & $-27347/2025 -5129921/437400\,N -32524/10935\,N^{2}$ \newline $-435223/1749600\,N^{3} -2437/874800\,N^{4}$ \\
 & $\pi^{4}\zeta_3$ & $-10052/273375 -22897/820125\,N -469/91125\,N^{2}$ \newline $-7/40500\,N^{3} +7/820125\,N^{4}$ \\
 & $\zeta_7$ & $3001649/54675 +8003282/164025\,N +8396521/656100\,N^{2}$ \newline $+181993/164025\,N^{3} +763/32805\,N^{4}$ \\
 & $Z_{5,3}$ & $14728/3375 +12656/3375\,N +3038/3375\,N^{2}$ \newline $+196/3375\,N^{3}$ \\
 & $\pi^{8}$ & $-542569/82012500 -233119/41006250\,N -447671/328050000\,N^{2}$ \newline $-14441/164025000\,N^{3}$ \\
 & $\zeta_3\zeta_5$ & $7364/405 +6328/405\,N +1519/405\,N^{2}$ \newline $+98/405\,N^{3}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ critical exponent $[\tau^k]\,d_{T,2}(N)$ for $k=5,6,7$ ($Q=N+8$, strict-sum $Z$-coordinates; multiply each entry by $Q^{-2(k-1)}$).}\label{ch21:tab_d_T2}\\
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_d_T2} (continued).}}\\ 
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
5 & $1$ & $1008000 -735120\,Q +1805660/9\,Q^{2}$ \newline $-633758/27\,Q^{3} +6598/9\,Q^{4} +9911/216\,Q^{5}$ \newline $-1363/1296\,Q^{6} -445/5184\,Q^{7}$ \\
 & $\zeta_3$ & $207360\,Q -146688\,Q^{2} +106360/3\,Q^{3}$ \newline $-3486\,Q^{4} +139\,Q^{5} -10/3\,Q^{6}$ \newline $+1/12\,Q^{7}$ \\
 & $\pi^{4}$ & $-48/5\,Q^{3} +58/15\,Q^{4} -1/3\,Q^{5}$ \\
 & $\zeta_5$ & $26880\,Q^{2} -24800/3\,Q^{3} +560/3\,Q^{4}$ \newline $+160/3\,Q^{5}$ \\
\addlinespace[2pt]
6 & $1$ & $-90720000 +79480800\,Q -82838224/3\,Q^{2}$ \newline $+41845198/9\,Q^{3} -167423183/486\,Q^{4} +933355/648\,Q^{5}$ \newline $+554867/648\,Q^{6} +31735/7776\,Q^{7} -19127/15552\,Q^{8}$ \newline $-3239/62208\,Q^{9}$ \\
 & $\zeta_3$ & $-29030400\,Q +26990208\,Q^{2} -9706192\,Q^{3}$ \newline $+15335500/9\,Q^{4} -1366118/9\,Q^{5} +61349/9\,Q^{6}$ \newline $-3337/18\,Q^{7} +77/18\,Q^{8} -1/144\,Q^{9}$ \\
 & $\pi^{4}$ & $1728\,Q^{3} -6112/5\,Q^{4} +2659/9\,Q^{5}$ \newline $-581/20\,Q^{6} +139/120\,Q^{7} -1/36\,Q^{8}$ \newline $+1/1440\,Q^{9}$ \\
 & $\zeta_5$ & $-5644800\,Q^{2} +3127040\,Q^{3} -483800\,Q^{4}$ \newline $-30544/9\,Q^{5} +46288/9\,Q^{6} -2125/9\,Q^{7}$ \\
 & $\pi^{6}$ & $320/9\,Q^{4} -6200/567\,Q^{5} +20/81\,Q^{6}$ \newline $+40/567\,Q^{7}$ \\
 & $\zeta_3^{2}$ & $-870912\,Q^{2} +576576\,Q^{3} -122400\,Q^{4}$ \newline $+28232/3\,Q^{5} -788/3\,Q^{6} +32/3\,Q^{7}$ \\
 & $\zeta_7$ & $-211680\,Q^{3} -55860\,Q^{4} +43218\,Q^{5}$ \newline $-4116\,Q^{6}$ \\
\addlinespace[2pt]
7 & $1$ & $8553600000 -8728560000\,Q +3664091040\,Q^{2}$ \newline $-2387821672/3\,Q^{3} +2417471804/27\,Q^{4} -616662331/162\,Q^{5}$ \newline $-190960643/1458\,Q^{6} +80988625/7776\,Q^{7} +10902919/23328\,Q^{8}$ \newline $-426043/31104\,Q^{9} -169871/186624\,Q^{10} -21301/746496\,Q^{11}$ \\
 & $\zeta_3$ & $3732480000\,Q -4177059840\,Q^{2} +1912828032\,Q^{3}$ \newline $-461613792\,Q^{4} +563585224/9\,Q^{5} -126732958/27\,Q^{6}$ \newline $+4849868/27\,Q^{7} -704299/216\,Q^{8} +13627/432\,Q^{9}$ \newline $+139/108\,Q^{10} -47/1728\,Q^{11}$ \\
 & $\pi^{4}$ & $-241920\,Q^{3} +1124592/5\,Q^{4} -1213274/15\,Q^{5}$ \newline $+766775/54\,Q^{6} -683059/540\,Q^{7} +61349/1080\,Q^{8}$ \newline $-3337/2160\,Q^{9} +77/2160\,Q^{10} -1/17280\,Q^{11}$ \\
 & $\zeta_5$ & $870912000\,Q^{2} -655879680\,Q^{3} +508539040/3\,Q^{4}$ \newline $-329735572/27\,Q^{5} -50327962/27\,Q^{6} +9995981/27\,Q^{7}$ \newline $-248783/12\,Q^{8} +78017/216\,Q^{9} -17/6\,Q^{10}$ \newline $+1/16\,Q^{11}$ \\
 & $\pi^{6}$ & $-22400/3\,Q^{4} +111680/27\,Q^{5} -120950/189\,Q^{6}$ \newline $-6988/1701\,Q^{7} +11311/1701\,Q^{8} -2035/6804\,Q^{9}$ \\
 & $\zeta_3^{2}$ & $268738560\,Q^{2} -262794240\,Q^{3} +96945024\,Q^{4}$ \newline $-17088144\,Q^{5} +1542896\,Q^{6} -745016/9\,Q^{7}$ \newline $+32357/9\,Q^{8} -1471/18\,Q^{9}$ \\
 & $\pi^{4}\zeta_3$ & $-72576/5\,Q^{4} +48048/5\,Q^{5} -2040\,Q^{6}$ \newline $+7058/45\,Q^{7} -197/45\,Q^{8} +8/45\,Q^{9}$ \\
 & $\zeta_7$ & $50803200\,Q^{3} +7210896\,Q^{4} -55180874/3\,Q^{5}$ \newline $+31099915/6\,Q^{6} -6208001/12\,Q^{7} +92309/6\,Q^{8}$ \newline $+340/3\,Q^{9}$ \\
 & $Z_{5,3}$ & $-2654208/5\,Q^{4} +4431744/5\,Q^{5} -1244592/5\,Q^{6}$ \newline $+13464\,Q^{7} +3024/5\,Q^{8}$ \\
 & $\pi^{8}$ & $118784/875\,Q^{4} -2093708/7875\,Q^{5} +839663/15750\,Q^{6}$ \newline $+28729/6300\,Q^{7} -2063/2250\,Q^{8}$ \\
 & $\zeta_3\zeta_5$ & $46448640\,Q^{3} -25896960\,Q^{4} +5442816\,Q^{5}$ \newline $-571136\,Q^{6} +25796\,Q^{7} -26\,Q^{8}$ \\
 & $\zeta_3^{3}$ & $-270336\,Q^{4} +1039360/3\,Q^{5} -285184/3\,Q^{6}$ \newline $+5632\,Q^{7} +512/3\,Q^{8}$ \\
 & $\zeta_9$ & $-15457280/3\,Q^{4} +178602368/27\,Q^{5} -47885120/27\,Q^{6}$ \newline $+845120/9\,Q^{7} +116416/27\,Q^{8}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ MS anomalous dimension $[g^k]\,\gamma_{T,2}(N)$ for $k=4,5,6,7$ (strict-sum $Z$-coordinates).}\label{ch21:tab_g_T2}\\
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_g_T2} (continued).}}\\ 
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
4 & $1$ & $623/4374\,N +245/8748\,N^{2} -47/34992\,N^{3}$ \\
\addlinespace[2pt]
5 & $1$ & $-45035/78732\,N -1937/11664\,N^{2} -5/7776\,N^{3}$ \newline $-445/1259712\,N^{4}$ \\
 & $\zeta_3$ & $2/243\,N^{2} -2/729\,N^{3} +1/2916\,N^{4}$ \\
 & $\pi^{4}$ & $-22/10935\,N -1/2187\,N^{2}$ \\
\addlinespace[2pt]
6 & $1$ & $7499521/2834352\,N +2892797/2834352\,N^{2} +287221/5668704\,N^{3}$ \newline $-37937/22674816\,N^{4} -3239/45349632\,N^{5}$ \\
 & $\zeta_3$ & $6125/6561\,N +1732/6561\,N^{2} +521/13122\,N^{3}$ \newline $-1/5832\,N^{4} -1/104976\,N^{5}$ \\
 & $\pi^{4}$ & $77/7290\,N +467/131220\,N^{2} +29/131220\,N^{3}$ \newline $+1/1049760\,N^{5}$ \\
 & $\zeta_5$ & $-2176/2187\,N -2426/6561\,N^{2} -235/6561\,N^{3}$ \\
 & $\pi^{6}$ & $310/137781\,N +275/413343\,N^{2} +10/413343\,N^{3}$ \\
 & $\zeta_3^{2}$ & $-76/729\,N -86/2187\,N^{2} -4/2187\,N^{3}$ \\
\addlinespace[2pt]
7 & $1$ & $-1628289199/127545840\,N -3115900763/510183360\,N^{2} -579409039/1020366720\,N^{3}$ \newline $+40322479/4081466880\,N^{4} -4752169/8162933760\,N^{5} -21301/1632586752\,N^{6}$ \\
 & $\zeta_3$ & $-6263533/590490\,N -9935251/2361960\,N^{2} -174469/295245\,N^{3}$ \newline $-36041/2361960\,N^{4} +20711/18895680\,N^{5} -47/3779136\,N^{6}$ \\
 & $\pi^{4}$ & $-777109/17714700\,N -265763/14171760\,N^{2} -2411/1771470\,N^{3}$ \newline $+28213/283435200\,N^{4} -77/23619600\,N^{5} -1/37791360\,N^{6}$ \\
 & $\zeta_5$ & $6071/2187\,N +37967/21870\,N^{2} +370307/1180980\,N^{3}$ \newline $+4379/2361960\,N^{4} +1/13122\,N^{5} +1/34992\,N^{6}$ \\
 & $\pi^{6}$ & $-109591/6200145\,N -543533/74401740\,N^{2} -128761/148803480\,N^{3}$ \newline $-281/7440174\,N^{4}$ \\
 & $\zeta_3^{2}$ & $-150302/32805\,N -338393/196830\,N^{2} -78301/393660\,N^{3}$ \newline $-229/98415\,N^{4}$ \\
 & $\pi^{4}\zeta_3$ & $-2392/164025\,N -1814/492075\,N^{2} -59/492075\,N^{3}$ \newline $+4/492075\,N^{4}$ \\
 & $\zeta_7$ & $725671/32805\,N +12769/1458\,N^{2} +6221/6561\,N^{3}$ \newline $+164/6561\,N^{4}$ \\
 & $Z_{5,3}$ & $4208/2025\,N +56/75\,N^{2} +112/2025\,N^{3}$ \\
 & $\pi^{8}$ & $-542569/172226250\,N -2063/1822500\,N^{2} -2063/24603750\,N^{3}$ \\
 & $\zeta_3\zeta_5$ & $5312/729\,N +2012/729\,N^{2} +2/9\,N^{3}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ critical exponent $[\tau^k]\,d_{T,4}(N)$ for $k=5,6,7$ ($Q=N+8$, strict-sum $Z$-coordinates; multiply each entry by $Q^{-2(k-1)}$).}\label{ch21:tab_d_T4}\\
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_d_T4} (continued).}}\\ 
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
5 & $1$ & $1096200 -841968\,Q +18598919/75\,Q^{2}$ \newline $-3589324517/108000\,Q^{3} +2342199823/1440000\,Q^{4} +3193501/120000\,Q^{5}$ \newline $-15765119/8640000\,Q^{6} -127929/1280000\,Q^{7}$ \\
 & $\zeta_3$ & $225504\,Q -835416/5\,Q^{2} +2151431/50\,Q^{3}$ \newline $-1371643/300\,Q^{4} +2836/15\,Q^{5} -83/20\,Q^{6}$ \newline $+9/80\,Q^{7}$ \\
 & $\pi^{4}$ & $-261/25\,Q^{3} +113/25\,Q^{4} -9/20\,Q^{5}$ \\
 & $\zeta_5$ & $29232\,Q^{2} -9872\,Q^{3} +364\,Q^{4}$ \newline $+72\,Q^{5}$ \\
\addlinespace[2pt]
6 & $1$ & $-98658000 +90294120\,Q -666912281/20\,Q^{2}$ \newline $+111410964329/18000\,Q^{3} -36546553329919/64800000\,Q^{4} +2095498855637/129600000\,Q^{5}$ \newline $+1201652429/1800000\,Q^{6} -4994986477/518400000\,Q^{7} -2908226453/2073600000\,Q^{8}$ \newline $-2887341/51200000\,Q^{9}$ \\
 & $\zeta_3$ & $-31570560\,Q +152315856/5\,Q^{2} -1436123328/125\,Q^{3}$ \newline $+1070409789/500\,Q^{4} -7370060111/36000\,Q^{5} +234914041/24000\,Q^{6}$ \newline $-477793/1800\,Q^{7} +15029/2400\,Q^{8} -69/3200\,Q^{9}$ \\
 & $\pi^{4}$ & $9396/5\,Q^{3} -34809/25\,Q^{4} +2151431/6000\,Q^{5}$ \newline $-1371643/36000\,Q^{6} +709/450\,Q^{7} -83/2400\,Q^{8}$ \newline $+3/3200\,Q^{9}$ \\
 & $\zeta_5$ & $-6138720\,Q^{2} +3603516\,Q^{3} -3085274/5\,Q^{4}$ \newline $+261589/60\,Q^{5} +256739/40\,Q^{6} -40061/120\,Q^{7}$ \\
 & $\pi^{6}$ & $116/3\,Q^{4} -2468/189\,Q^{5} +13/27\,Q^{6}$ \newline $+2/21\,Q^{7}$ \\
 & $\zeta_3^{2}$ & $-4735584/5\,Q^{2} +3278016/5\,Q^{3} -742788/5\,Q^{4}$ \newline $+61996/5\,Q^{5} -1703/5\,Q^{6} +72/5\,Q^{7}$ \\
 & $\zeta_7$ & $-230202\,Q^{3} -53802\,Q^{4} +497007/10\,Q^{5}$ \newline $-27783/5\,Q^{6}$ \\
\addlinespace[2pt]
7 & $1$ & $9302040000 -9858024000\,Q +4354549542\,Q^{2}$ \newline $-153068673623/150\,Q^{3} +47319392583229/360000\,Q^{4} -3186233903698169/388800000\,Q^{5}$ \newline $+129770573893801/1555200000\,Q^{6} +30712060095971/3110400000\,Q^{7} +876367934107/3110400000\,Q^{8}$ \newline $-232974787109/12441600000\,Q^{9} -227865729043/248832000000\,Q^{10} -60927489/2048000000\,Q^{11}$ \\
 & $\zeta_3$ & $4059072000\,Q -4689518976\,Q^{2} +55858934664/25\,Q^{3}$ \newline $-283318371217/500\,Q^{4} +44229178320307/540000\,Q^{5} -14428415173717/2160000\,Q^{6}$ \newline $+34527389167/120000\,Q^{7} -18018736483/2880000\,Q^{8} +4925161/54000\,Q^{9}$ \newline $+94811/144000\,Q^{10} -4701/128000\,Q^{11}$ \\
 & $\pi^{4}$ & $-263088\,Q^{3} +6346494/25\,Q^{4} -59838472/625\,Q^{5}$ \newline $+356803263/20000\,Q^{6} -7370060111/4320000\,Q^{7} +234914041/2880000\,Q^{8}$ \newline $-477793/216000\,Q^{9} +15029/288000\,Q^{10} -23/128000\,Q^{11}$ \\
 & $\zeta_5$ & $947116800\,Q^{2} -746079552\,Q^{3} +5157818314/25\,Q^{4}$ \newline $-1933890301/108\,Q^{5} -40811009717/21600\,Q^{6} +6697067783/14400\,Q^{7}$ \newline $-624007883/21600\,Q^{8} +7784153/14400\,Q^{9} -57/16\,Q^{10}$ \newline $+27/320\,Q^{11}$ \\
 & $\pi^{6}$ & $-8120\,Q^{4} +42899/9\,Q^{5} -1542637/1890\,Q^{6}$ \newline $+280381/45360\,Q^{7} +50263/6048\,Q^{8} -38441/90720\,Q^{9}$ \\
 & $\zeta_3^{2}$ & $292253184\,Q^{2} -295259904\,Q^{3} +2839516488/25\,Q^{4}$ \newline $-1580266801/75\,Q^{5} +300464321/150\,Q^{6} -21787571/200\,Q^{7}$ \newline $+1899321/400\,Q^{8} -136327/1200\,Q^{9}$ \\
 & $\pi^{4}\zeta_3$ & $-394632/25\,Q^{4} +273168/25\,Q^{5} -61899/25\,Q^{6}$ \newline $+15499/75\,Q^{7} -1703/300\,Q^{8} +6/25\,Q^{9}$ \\
 & $\zeta_7$ & $55248480\,Q^{3} +30179772/5\,Q^{4} -817164677/40\,Q^{5}$ \newline $+497658973/80\,Q^{6} -270696117/400\,Q^{7} +17734227/800\,Q^{8}$ \newline $+153\,Q^{9}$ \\
 & $Z_{5,3}$ & $-14432256/25\,Q^{4} +24533064/25\,Q^{5} -1488024/5\,Q^{6}$ \newline $+486162/25\,Q^{7} +20412/25\,Q^{8}$ \\
 & $\pi^{8}$ & $645888/4375\,Q^{4} -15413239/52500\,Q^{5} +231503/3500\,Q^{6}$ \newline $+888457/210000\,Q^{7} -6189/5000\,Q^{8}$ \\
 & $\zeta_3\zeta_5$ & $50512896\,Q^{3} -29687040\,Q^{4} +6590844\,Q^{5}$ \newline $-3612072/5\,Q^{6} +175803/5\,Q^{7} -81/5\,Q^{8}$ \\
 & $\zeta_3^{3}$ & $-1469952/5\,Q^{4} +1928192/5\,Q^{5} -568192/5\,Q^{6}$ \newline $+39808/5\,Q^{7} +1152/5\,Q^{8}$ \\
 & $\zeta_9$ & $-5603264\,Q^{4} +331324672/45\,Q^{5} -95608112/45\,Q^{6}$ \newline $+6112016/45\,Q^{7} +29104/5\,Q^{8}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ MS anomalous dimension $[g^k]\,\gamma_{T,4}(N)$ for $k=4,5,6,7$ (strict-sum $Z$-coordinates).}\label{ch21:tab_g_T4}\\
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_g_T4} (continued).}}\\ 
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
4 & $1$ & $958549/2916000 +180413/729000\,N +18437/583200\,N^{2}$ \newline $-1567/864000\,N^{3}$ \\
\addlinespace[2pt]
5 & $1$ & $-22206751/16402500 -45680621/38880000\,N -5087237/21870000\,N^{2}$ \newline $-6115913/2099520000\,N^{3} -42643/103680000\,N^{4}$ \\
 & $\zeta_3$ & $-19/225 +2599/72900\,N +449/29160\,N^{2}$ \newline $-11/4860\,N^{3} +1/2160\,N^{4}$ \\
 & $\pi^{4}$ & $-77/18225 -67/18225\,N -1/1620\,N^{2}$ \\
\addlinespace[2pt]
6 & $1$ & $292288714031/47239200000 +22503736951/3779136000\,N +658109359/437400000\,N^{2}$ \newline $+25755704569/377913600000\,N^{3} -3247123973/1511654400000\,N^{4} -962447/12441600000\,N^{5}$ \\
 & $\zeta_3$ & $2584868/820125 +51171697/26244000\,N +2223043/5832000\,N^{2}$ \newline $+120883/2624400\,N^{3} -203/874800\,N^{4} -23/777600\,N^{5}$ \\
 & $\pi^{4}$ & $4907/218700 +61397/2624400\,N +31063/5248800\,N^{2}$ \newline $+493/1312200\,N^{3} +7/1749600\,N^{4} +1/777600\,N^{5}$ \\
 & $\zeta_5$ & $-1531/729 -108539/43740\,N -4015/5832\,N^{2}$ \newline $-4637/87480\,N^{3}$ \\
 & $\pi^{6}$ & $31/6561 +611/137781\,N +523/551124\,N^{2}$ \newline $+1/30618\,N^{3}$ \\
 & $\zeta_3^{2}$ & $-434/1215 -230/729\,N -499/7290\,N^{2}$ \newline $-1/405\,N^{3}$ \\
\addlinespace[2pt]
7 & $1$ & $-126627378181091/4251528000000 -536082924775129/17006112000000\,N -65589273081659/6802444800000\,N^{2}$ \newline $-5252318193623/6802444800000\,N^{3} +248602961819/27209779200000\,N^{4} -351799363351/544195584000000\,N^{5}$ \newline $-6769721/497664000000\,N^{6}$ \\
 & $\zeta_3$ & $-6306081289/196830000 -122554695443/4723920000\,N -2722546549/393660000\,N^{2}$ \newline $-15064477819/18895680000\,N^{3} -70127647/3779136000\,N^{4} +1668683/1259712000\,N^{5}$ \newline $-1567/93312000\,N^{6}$ \\
 & $\pi^{4}$ & $-442871/5904900 -236564533/2361960000\,N -59606309/1889568000\,N^{2}$ \newline $-14559637/6298560000\,N^{3} +319243/3779136000\,N^{4} -3007/629856000\,N^{5}$ \newline $-23/279936000\,N^{6}$ \\
 & $\zeta_5$ & $-15913943/5904900 +14009203/1889568\,N +130872707/31492800\,N^{2}$ \newline $+5716469/9447840\,N^{3} +350459/31492800\,N^{4} +13/58320\,N^{5}$ \newline $+1/25920\,N^{6}$ \\
 & $\pi^{6}$ & $-817207/20667150 -4197391/99202320\,N -3165347/248005800\,N^{2}$ \newline $-2727853/1984046400\,N^{3} -5437/99202320\,N^{4}$ \\
 & $\zeta_3^{2}$ & $-27347/2025 -14487959/1312200\,N -202633/72900\,N^{2}$ \newline $-1347073/5248800\,N^{3} -4511/1312200\,N^{4}$ \\
 & $\pi^{4}\zeta_3$ & $-10052/273375 -5297/164025\,N -5128/820125\,N^{2}$ \newline $-137/656100\,N^{3} +1/91125\,N^{4}$ \\
 & $\zeta_7$ & $3001649/54675 +48907231/874800\,N +27504823/1749600\,N^{2}$ \newline $+2537249/1749600\,N^{3} +41/1215\,N^{4}$ \\
 & $Z_{5,3}$ & $14728/3375 +328/75\,N +3794/3375\,N^{2}$ \newline $+28/375\,N^{3}$ \\
 & $\pi^{8}$ & $-542569/82012500 -84583/12757500\,N -559073/328050000\,N^{2}$ \newline $-2063/18225000\,N^{3}$ \\
 & $\zeta_3\zeta_5$ & $7364/405 +4328/243\,N +5563/1215\,N^{2}$ \newline $+25/81\,N^{3}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ critical exponent $[\tau^k]\,d_{A,3}(N)$ for $k=5,6,7$ ($Q=N+8$, strict-sum $Z$-coordinates; multiply each entry by $Q^{-2(k-1)}$).}\label{ch21:tab_d_A3}\\
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_d_A3} (continued).}}\\ 
\toprule
Ord & Period & Numerator polynomial in $Q = N+8$ (times $Q^{-2(k-1)}$) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
5 & $1$ & $945000 -735300\,Q +1315355/6\,Q^{2}$ \newline $-3193351/108\,Q^{3} +29127749/20736\,Q^{4} +25135/768\,Q^{5}$ \newline $-8531/4608\,Q^{6} -16135/165888\,Q^{7}$ \\
 & $\zeta_3$ & $194400\,Q -146160\,Q^{2} +344119/9\,Q^{3}$ \newline $-222109/54\,Q^{4} +18235/108\,Q^{5} -15/4\,Q^{6}$ \newline $+5/48\,Q^{7}$ \\
 & $\pi^{4}$ & $-9\,Q^{3} +4\,Q^{4} -5/12\,Q^{5}$ \\
 & $\zeta_5$ & $25200\,Q^{2} -8800\,Q^{3} +1100/3\,Q^{4}$ \newline $+200/3\,Q^{5}$ \\
\addlinespace[2pt]
6 & $1$ & $-85050000 +78687000\,Q -117419855/4\,Q^{2}$ \newline $+49345760/9\,Q^{3} -3419383097/6912\,Q^{4} +168942737/13824\,Q^{5}$ \newline $+50410861/62208\,Q^{6} -5770795/497664\,Q^{7} -2948059/1990656\,Q^{8}$ \newline $-222085/3981312\,Q^{9}$ \\
 & $\zeta_3$ & $-27216000\,Q +26550720\,Q^{2} -30363005/3\,Q^{3}$ \newline $+205500601/108\,Q^{4} -59140715/324\,Q^{5} +698845/81\,Q^{6}$ \newline $-150241/648\,Q^{7} +1631/288\,Q^{8} -19/1152\,Q^{9}$ \\
 & $\pi^{4}$ & $1620\,Q^{3} -1218\,Q^{4} +344119/1080\,Q^{5}$ \newline $-222109/6480\,Q^{6} +3647/2592\,Q^{7} -1/32\,Q^{8}$ \newline $+1/1152\,Q^{9}$ \\
 & $\zeta_5$ & $-5292000\,Q^{2} +3164700\,Q^{3} -556540\,Q^{4}$ \newline $+5445\,Q^{5} +52325/9\,Q^{6} -305\,Q^{7}$ \\
 & $\pi^{6}$ & $100/3\,Q^{4} -2200/189\,Q^{5} +275/567\,Q^{6}$ \newline $+50/567\,Q^{7}$ \\
 & $\zeta_3^{2}$ & $-816480\,Q^{2} +574560\,Q^{3} -133100\,Q^{4}$ \newline $+34120/3\,Q^{5} -925/3\,Q^{6} +40/3\,Q^{7}$ \\
 & $\zeta_7$ & $-198450\,Q^{3} -44100\,Q^{4} +87465/2\,Q^{5}$ \newline $-5145\,Q^{6}$ \\
\addlinespace[2pt]
7 & $1$ & $8019000000 -8577900000\,Q +3822427350\,Q^{2}$ \newline $-2703718175/3\,Q^{3} +66658168969/576\,Q^{4} -107348076187/15552\,Q^{5}$ \newline $+14804803561/1492992\,Q^{6} +12805092245/995328\,Q^{7} +249972325/995328\,Q^{8}$ \newline $-257359321/11943936\,Q^{9} -14784311/15925248\,Q^{10} -2830639/95551488\,Q^{11}$ \\
 & $\zeta_3$ & $3499200000\,Q -4079289600\,Q^{2} +1960392320\,Q^{3}$ \newline $-500792594\,Q^{4} +47097784153/648\,Q^{5} -11481089507/1944\,Q^{6}$ \newline $+3871050193/15552\,Q^{7} -160301549/31104\,Q^{8} +518029/6912\,Q^{9}$ \newline $+311/384\,Q^{10} -949/27648\,Q^{11}$ \\
 & $\pi^{4}$ & $-226800\,Q^{3} +221256\,Q^{4} -6072601/72\,Q^{5}$ \newline $+205500601/12960\,Q^{6} -11828143/7776\,Q^{7} +139769/1944\,Q^{8}$ \newline $-150241/77760\,Q^{9} +1631/34560\,Q^{10} -19/138240\,Q^{11}$ \\
 & $\zeta_5$ & $816480000\,Q^{2} -651931200\,Q^{3} +183244850\,Q^{4}$ \newline $-2653352275/162\,Q^{5} -401032010/243\,Q^{6} +816356557/1944\,Q^{7}$ \newline $-2118448/81\,Q^{8} +480\,Q^{9} -155/48\,Q^{10}$ \newline $+5/64\,Q^{11}$ \\
 & $\pi^{6}$ & $-7000\,Q^{4} +37675/9\,Q^{5} -139135/189\,Q^{6}$ \newline $+635/84\,Q^{7} +51245/6804\,Q^{8} -65/168\,Q^{9}$ \\
 & $\zeta_3^{2}$ & $251942400\,Q^{2} -257333760\,Q^{3} +100200396\,Q^{4}$ \newline $-18809492\,Q^{5} +32395565/18\,Q^{6} -2622791/27\,Q^{7}$ \newline $+924935/216\,Q^{8} -313/3\,Q^{9}$ \\
 & $\pi^{4}\zeta_3$ & $-13608\,Q^{4} +9576\,Q^{5} -6655/3\,Q^{6}$ \newline $+1706/9\,Q^{7} -185/36\,Q^{8} +2/9\,Q^{9}$ \\
 & $\zeta_7$ & $47628000\,Q^{3} +4676490\,Q^{4} -213045665/12\,Q^{5}$ \newline $+199340365/36\,Q^{6} -88583101/144\,Q^{7} +2926781/144\,Q^{8}$ \newline $+425/3\,Q^{9}$ \\
 & $Z_{5,3}$ & $-497664\,Q^{4} +851688\,Q^{5} -265392\,Q^{6}$ \newline $+18342\,Q^{7} +756\,Q^{8}$ \\
 & $\pi^{8}$ & $22272/175\,Q^{4} -534563/2100\,Q^{5} +188063/3150\,Q^{6}$ \newline $+28627/8400\,Q^{7} -2063/1800\,Q^{8}$ \\
 & $\zeta_3\zeta_5$ & $43545600\,Q^{3} -26092800\,Q^{4} +5897400\,Q^{5}$ \newline $-654010\,Q^{6} +32490\,Q^{7} -35/2\,Q^{8}$ \\
 & $\zeta_3^{3}$ & $-253440\,Q^{4} +335360\,Q^{5} -304000/3\,Q^{6}$ \newline $+22400/3\,Q^{7} +640/3\,Q^{8}$ \\
 & $\zeta_9$ & $-4830400\,Q^{4} +57624640/9\,Q^{5} -51189680/27\,Q^{6}$ \newline $+3460240/27\,Q^{7} +145520/27\,Q^{8}$ \\
\end{longtable}
\endgroup

\begingroup\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l >{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\caption{Complete exact finite-$N$ MS anomalous dimension $[g^k]\,\gamma_{A,3}(N)$ for $k=4,5,6,7$ (strict-sum $Z$-coordinates).}\label{ch21:tab_g_A3}\\
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\small\textit{Table~\ref{ch21:tab_g_A3} (continued).}}\\ 
\toprule
Ord & Period & Polynomial in $N$ \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\small\textit{Continued on next page}}\\ 
\endfoot
\bottomrule
\endlastfoot
4 & $1$ & $24097/69984 +16417/69984\,N +649/23328\,N^{2}$ \newline $-949/559872\,N^{3}$ \\
\addlinespace[2pt]
5 & $1$ & $-895535/629856 -5653535/5038848\,N -352921/1679616\,N^{2}$ \newline $-31133/10077696\,N^{3} -16135/40310784\,N^{4}$ \\
 & $\zeta_3$ & $71/1458 +667/13122\,N +425/52488\,N^{2}$ \newline $-5/2916\,N^{3} +5/11664\,N^{4}$ \\
 & $\pi^{4}$ & $-11/2187 -8/2187\,N -5/8748\,N^{2}$ \\
\addlinespace[2pt]
6 & $1$ & $294831677/45349632 +520047551/90699264\,N +7756099/5668704\,N^{2}$ \newline $+21518683/362797056\,N^{3} -1047769/483729408\,N^{4} -222085/2902376448\,N^{5}$ \\
 & $\zeta_3$ & $513629/236196 +406667/236196\,N +96457/236196\,N^{2}$ \newline $+42751/944784\,N^{3} -11/52488\,N^{4} -19/839808\,N^{5}$ \\
 & $\pi^{4}$ & $739/26244 +11141/472392\,N +319/59049\,N^{2}$ \newline $+623/1889568\,N^{3} +1/209952\,N^{4} +1/839808\,N^{5}$ \\
 & $\zeta_5$ & $-20035/6561 -17320/6561\,N -17125/26244\,N^{2}$ \newline $-35/729\,N^{3}$ \\
 & $\pi^{6}$ & $775/137781 +1850/413343\,N +1475/1653372\,N^{2}$ \newline $+25/826686\,N^{3}$ \\
 & $\zeta_3^{2}$ & $-10/27 -220/729\,N -275/4374\,N^{2}$ \newline $-5/2187\,N^{3}$ \\
\addlinespace[2pt]
7 & $1$ & $-12832213757/408146688 -33364359479/1088391168\,N -19321425233/2176782336\,N^{2}$ \newline $-4477803529/6530347008\,N^{3} +212595371/26121388032\,N^{4} -22176787/34828517376\,N^{5}$ \newline $-2830639/208971104256\,N^{6}$ \\
 & $\zeta_3$ & $-48472885/1889568 -263199209/11337408\,N -28276375/4251528\,N^{2}$ \newline $-104042785/136048896\,N^{3} -476039/30233088\,N^{4} +12241/10077696\,N^{5}$ \newline $-949/60466176\,N^{6}$ \\
 & $\pi^{4}$ & $-2482631/21257640 -1220011/11337408\,N -9706781/340122240\,N^{2}$ \newline $-134017/75582720\,N^{3} +119629/1360488960\,N^{4} -65/15116544\,N^{5}$ \newline $-19/302330880\,N^{6}$ \\
 & $\zeta_5$ & $20588653/2125764 +418943/39366\,N +33069305/8503056\,N^{2}$ \newline $+180817/354294\,N^{3} +15469/1889568\,N^{4} +25/104976\,N^{5}$ \newline $+5/139968\,N^{6}$ \\
 & $\pi^{6}$ & $-349213/7440174 -854711/19840464\,N -4303/354294\,N^{2}$ \newline $-302227/238085568\,N^{3} -1975/39680928\,N^{4}$ \\
 & $\zeta_3^{2}$ & $-26272/2187 -5011387/472392\,N -661265/236196\,N^{2}$ \newline $-482893/1889568\,N^{3} -329/104976\,N^{4}$ \\
 & $\pi^{4}\zeta_3$ & $-452/10935 -1027/32805\,N -563/98415\,N^{2}$ \newline $-71/393660\,N^{3} +1/98415\,N^{4}$ \\
 & $\zeta_7$ & $9979315/157464 +247837/4374\,N +9491437/629856\,N^{2}$ \newline $+213151/157464\,N^{3} +205/6561\,N^{4}$ \\
 & $Z_{5,3}$ & $2104/405 +1808/405\,N +434/405\,N^{2}$ \newline $+28/405\,N^{3}$ \\
 & $\pi^{8}$ & $-542569/68890500 -233119/34445250\,N -63953/39366000\,N^{2}$ \newline $-2063/19683000\,N^{3}$ \\
 & $\zeta_3\zeta_5$ & $44840/2187 +4310/243\,N +9430/2187\,N^{2}$ \newline $+415/1458\,N^{3}$ \\
\end{longtable}
\endgroup

\chapter{Finite Top-Mass Higgs Decay to Gluons at Leading Flavour}\label{ch:higgs_top}

\section{Scope, Logical Dependencies, and Conventions}\label{ch22:sec:intro}

This chapter presents a complete, self-contained derivation and dual independent verification of the exact all-order maximal light-flavour coefficient $n_\ell^b$ at relative order $a_s^b$ in the top-quark-mediated inclusive scalar Higgs decay width below the $t\bar t$ threshold ($\tau = M_H^2/(4M_t^2) \in (0,1)$). All results derive from standard QCD Feynman-graph power counting, background-field charge renormalization, $D$-dimensional Dirac-trace evaluation, dual Stieltjes spectral representations, and the classical $n=2$ Selberg integral; they do \emph{not} invoke conditional arithmetic tensor geometry (ATG) axioms, external preprint hypotheses, or conjectural motivic statements.

\subsection*{Provenance and novelty boundary}
This chapter draws on the derivation in~\cite{Yu2027FiniteTopHiggs} and
separates reproduced established results from candidate new results.  The
established inputs are: finite-top-mass NLO corrections for full $\tau$
(Spira, Djouadi, Graudenz, and Zerwas~\cite{Spira1995}, Appendix~C.5); the
double-bubble-chain spectral method (applied to inclusive $\eta_c,\eta_b$
decays by Bodwin and Chen~\cite{BodwinChen2001} and Brambilla, Chung, and
Komijani~\cite{BrambillaChungKomijani2018}); the off-shell $g^*g^*\to H$
vertex basis $(A,B)$ (Pasechnik, Teryaev, and
Szczurek~\cite{PasechnikTeryaevSzczurek2006}; Marzani et
al.~\cite{MarzaniBallDelDucaForteVicini2008}); the $15$ maximal-$n_\ell$
mass-expansion entries of Schreck and
Steinhauser~\cite{SchreckSteinhauser2007} (LO $h=0,\dots,5$, NLO $n_\ell$
$h=0,\dots,5$, NNLO $n_\ell^2$ $h=0,1,2$); the heavy-top
$\mathrm N^3\mathrm{LO}$ coefficient $c_{0,3}(0)$ of Baikov and
Chetyrkin~\cite{BaikovChetyrkin2006}; and the heavy-top column $c_b(0,0)$
through $b=4$ (Herzog et al.~\cite{Herzog2017}) and $b=5$ (Boito, London, and
Nogueira~\cite{BoitoLondonNogueira2026}, derived from Jamin~\cite{Jamin2012};
cf.\ Boito, das Neves, and Piclum~\cite{BoitoDasNevesPiclum2022}).  Candidate
new contributions are strictly the finite-top-mass $b\ge2$ higher-order
coefficients ($c_{h,2}$ for $h\ge3$ and $c_{h,b}$ for all $b\ge3$, $h\ge1$),
the exact all-order finite-mass generating formula
(Theorem~\ref{ch22:thm:main}) keeping both off-shell gluon virtualities, the
Gram-determinant- and $v$-division-free integral representation of
$B(w,v;\tau)$, the $\epsilon\to0$ Selberg dominated-convergence proof, the
uniform mass-tail bound on $|\tau|<1$, the dual numerical certification, and
the virtuality-anatomy and phenomenological assessment.

\subsection{Observable and Coupling Convention}\label{ch22:sec:obs}

Consider $SU(3)$ QCD ($N_c = 3$, $T_F = 1/2$) with one stable top quark of pole mass $M_t$ and $n_\ell$ strictly massless quark flavours. Retain only the part quadratic in the scalar top Yukawa interaction $\cL_Y = -(M_t/v_{\mathrm{EW}}) H\bar t t$, with $v_{\mathrm{EW}}^{-2} = \sqrt{2} G_F$, and work strictly below the top-pair threshold $M_H < 2M_t$. Using the $n_\ell$-flavour $\MS$ strong coupling $\alpha_s^{(n_\ell)}(\mu)$, define
\begin{equation}\label{ch22:eq:vars}
  a_s = \frac{\alpha_s^{(n_\ell)}(\mu)}{\pi} = \frac{g_s^2}{4\pi^2}, \qquad
  \tau = \frac{M_H^2}{4M_t^2} \in (0,1), \qquad
  \ell = \log\frac{M_H^2}{\mu^2}, \qquad
  \Gamma_0 = \frac{G_F M_H^3}{36\sqrt{2}\,\pi}.
\end{equation}
We emphasize the coupling normalization: throughout this chapter $a_s = \alpha_s^{(n_\ell)}(\mu)/\pi = g_s^2/(4\pi^2)$, which differs by a factor of $4$ from the QCD coupling $a = \alpha_s^{\MS}(\mu)/(4\pi) = a_s/4$ used in Chapter~\ref{ch:rismom_gluonium} (RI/SMOM matching and off-shell quark-bilinear vertices).

By the optical theorem, the inclusive light-hadron decay width proportional to $y_t^2$ (conventionally denoted $\Gamma(H\to gg)$, summing over gluons, light quark--antiquark pairs, and all degenerate real and virtual states) equals the absorptive part of the forward correlator $\Pi_H(q^2) = i\int \dd^4 x\, e^{iq\cdot x}\langle 0|T\{J_H(x) J_H(0)\}|0\rangle$ at $q^2 = M_H^2 + i0$:
\begin{equation}\label{ch22:eq:def_cb}
  \Gamma_{\mathrm{light}}\big|_{y_t^2}
  = \frac{1}{M_H}\Im \Pi_H(M_H^2 + i0)
  = \Gamma_0\, a_s^2 \sum_{b\ge 0} a_s^b \bigl[ n_\ell^b\, c_b(\tau,\ell) + \text{lower powers of } n_\ell \bigr].
\end{equation}
At $b=0$ there are no lower powers of $n_\ell$, and $c_0(\tau)$ is the exact one-loop Born factor normalized so that $c_0(0) = 1$.

In heavy-top effective field theory (EFT, $\tau \to 0$), the decay proceeds via a local $H G_{\mu\nu}^a G^{a,\mu\nu}$ operator and is known to $\mathrm{N}^4\mathrm{LO}$ ($\cO(\alpha_s^6)$)~\cite{BaikovChetyrkin2006,Herzog2017}. For the related production channel $gg\to H$, finite-top-mass virtual four-loop corrections have been obtained~\cite{DaviesHerrenSteinhauser2019}, which do not include real emission cuts. A common phenomenological approximation multiplies the heavy-top EFT expansion by the exact Born factor $c_0(\tau)$ (``Born rescaling''). In the maximal-$n_\ell$ column below threshold, Born rescaling fails already at $b=1$ because doubly off-shell gluon configurations ($w = p^2/M_H^2 > 0$, $v = k^2/M_H^2 > 0$, $\sqrt{w}+\sqrt{v}\le 1$) probe both the off-shell momentum dependence of the primary form factor $A(w,v;\tau)$ and the entire second transverse form factor $B(w,v;\tau)$ from $b=2$ onward.

Table~\ref{ch22:tab:novelty} maps the literature surrounding this problem and fixes the exact novelty boundary.

\begin{table}[htbp]
\centering
\caption{Closely related literature and exact novelty boundary for Chapter~\ref{ch:higgs_top}.}
\label{ch22:tab:novelty}
\small
\begin{tabular}{@{}p{34mm}p{35mm}p{37mm}p{40mm}@{}}
\toprule
\textbf{Reference} & \textbf{Observable / Limit} & \textbf{Order Covered} & \textbf{Relation to This Chapter} \\
\midrule
Spira et~al.~\cite{Spira1995} & $H\to gg$, finite $M_t$ & NLO ($\alpha_s^3$), full $\tau$ & App.~C.5 matched at $\tau_{\mathrm{phys}}$ to $\sim 14$ digits \\
Bodwin--Chen~\cite{BodwinChen2001}; Brambilla et~al.~\cite{BrambillaChungKomijani2018} & $\eta_c, \eta_b$ inclusive decay & NNLO + large-$n_f$ & Prior double-bubble-chain spectral method \\
Schreck--Steinhauser~\cite{SchreckSteinhauser2007} & Inclusive $H\to gg$, finite $M_t$ & NNLO ($\alpha_s^4$), $h \le 2$ & All 15 $n_\ell^b$ entries matched identically \\
Pasechnik et~al.~\cite{PasechnikTeryaevSzczurek2006} & $g^* g^* \to H$ vertex, finite $M_t$ & 1-loop double-off-shell & Known $(G_1,G_2)$ matched to $\le 4.95\times 10^{-14}$ \\
Marzani et~al.~\cite{MarzaniBallDelDucaForteVicini2008} & $gg\to H$ high-energy, finite $M_t$ & Beyond NLO (Regge) & Off-shell vertex foundation; different observable \\
Baikov--Chetyrkin~\cite{BaikovChetyrkin2006} & Inclusive $H\to gg$, heavy-top EFT & $\mathrm{N}^3\mathrm{LO}$ ($\alpha_s^5$), $h=0$ & Eq.~(11) $c_{0,3}(0)$ matched exactly \\
Herzog et~al.~\cite{Herzog2017} & Inclusive $H\to gg$, heavy-top EFT & $\mathrm{N}^4\mathrm{LO}$ ($\alpha_s^6$), $h = 0$ & $c_b(0,0)$ matched for $b=1,\dots,4$ \\
Jamin~\cite{Jamin2012} & Scalar gluonium correlator & All-order large-$\beta_0$ & $h=0$ Mellin kernel; see Ch.~\ref{ch:rismom_gluonium} \\
Davies et~al.~\cite{DaviesHerrenSteinhauser2019} & $gg\to H$ virtual, finite $M_t$ & 4-loop virtual only & Production, no inclusive cut \\
Boito et~al.~\cite{BoitoDasNevesPiclum2022} & $H\to\gamma\gamma$ decay & All-order large-$\beta_0$ & Closest all-order Higgs-decay neighbour \\
Boito et~al.~\cite{BoitoLondonNogueira2026} & Inclusive $H\to gg$, heavy-top EFT & $\cO(\alpha_s^7)$ Pad\'e + $n_f^b$ ($h=0$) & $\kappa_1,\dots,\kappa_5$ matched identically \\
\textbf{This chapter} & \textbf{Inclusive $H\to gg$, finite $M_t$, $\tau<1$} & \textbf{All-order $a_s^{2+b}n_\ell^b$, full $\tau$} & \textbf{Finite-mass $b\ge 2$ coefficients and generating formula} \\
\bottomrule
\end{tabular}
\end{table}

\section{Exhaustion of Diagrams and Background-Field Renormalization}\label{ch22:sec:exhaustion}

\begin{lemma}[Exhaustion of the $a_s^{2+b}n_\ell^b$ channel]\label{ch22:lem:exhaust}
For every integer $b\ge 0$ and every $\tau \in (0,1)$, the connected forward QCD diagrams contributing to the absorptive part of~\eqref{ch22:eq:def_cb} at order $y_t^2 a_s^{2+b} n_\ell^b$ consist \emph{exclusively} of two one-loop heavy-top triangles connected by two gluon lines dressed by $r$ and $b-r$ one-loop massless-quark vacuum-polarization bubbles, summed over unordered pairs $\{r, b-r\}$ ($0\le r\le \lfloor b/2\rfloor$) with the Born symmetry factor $1/2$ retained (equivalently, ordered pairs $(r,b-r)$ for $0\le r\le b$ with uniform weight $1/2$).
\end{lemma}

\begin{proof}
At order $y_t^2 a_s^{2+b} = y_t^2 g_s^{4+2b}/(4\pi^2)^{2+b}$, the strong-coupling vertex budget is $B = 4 + 2b$. Contract each connected fermion or ghost trace to a single super-vertex labeled by its type: heavy loop carrying $H$ insertions ($H_1$ with one $H$, or $H_2$ with both $H$ insertions), extra heavy loop ($h$), light-quark loop ($q$, each supplying one factor of $n_\ell$), or Faddeev--Popov ghost loop ($c$). Let $V_3, V_4$ denote the numbers of triple- and quartic-gluon vertices, and let $d_i$ be the gluon degree (number of attached gluon half-edges) of each loop super-vertex. The exact coupling-power budget reads
\begin{equation}\label{ch22:eq:budget}
  \sum_{i\in H} d_i + \sum_{j=1}^{L_q} d_j^{(q)} + \sum_{m=1}^{L_h} d_m^{(h)} + \sum_{n=1}^{L_c} d_n^{(c)} + V_3 + 2V_4 = 4 + 2b.
\end{equation}
First, if both $H$ insertions reside on a single heavy loop ($H_2$), every Cutkosky cut separating them must cross at least two heavy-quark propagators, which vanishes kinematically for $M_H < 2M_t$ ($\tau < 1$). Thus the two $H$ insertions must reside on two distinct heavy loops $H_1^{(1)}, H_1^{(2)}$.

Second, by colour conservation ($\Tr T^a = 0$ for quarks and $\Tr(\mathrm{ad}\,T^a) = f^{aba} = 0$ for ghosts), no closed fermion or ghost loop with $d = 1$ contributes, while $d = 0$ disconnects the diagram. Hence every loop super-vertex has $d \ge 2$. Producing $n_\ell^b$ requires $L_q \ge b$. Substituting $d_i \ge 2$ into~\eqref{ch22:eq:budget} gives
\[
  4 + 2b \ge 2\cdot 2 + 2L_q + 2L_h + 2L_c + V_3 + 2V_4 \ge 4 + 2b.
\]
Equality forces simultaneously $L_q = b$, $L_h = L_c = V_3 = V_4 = 0$, and every loop super-vertex degree to be strictly $d = 2$. No triple- or quartic-gluon vertex, ghost loop, heavy-quark vacuum polarization, top self-energy, vertex correction, or light-quark loop with $\ge 3$ gluon legs can appear.

Third, the surviving super-graph is a connected $2$-regular multigraph on $2+b$ vertices---hence a single cycle---containing the two distinguished vertices $H_1^{(1)}$ and $H_1^{(2)}$. Splitting the cycle at those two vertices partitions the $b$ light-quark two-point vertices into two chains of lengths $(r, b-r)$ ($0\le r\le b$). For $r \ne b-r$, the unordered multigraph $\{r,b-r\}$ has symmetry factor $1 = \frac{1}{2}+\frac{1}{2}$ (two ordered assignments); for even $b$ and $r=b/2$, exchanging the two identical chains leaves the graph invariant, giving symmetry factor $1/2$ (one ordered assignment). Thus summing over all $b+1$ ordered pairs $(r,b-r)$ with uniform weight $1/2$ reproduces the exact Feynman symmetry factor for every $b$.
\end{proof}

As an independent computational check complementing Lemma~\ref{ch22:lem:exhaust}, we distinguish carefully between the full explicit graph enumeration at $b\le 2$ and the screened degree-type classification at $b=3,4$ (Table~\ref{ch22:tab:enum}): for $b=0,1,2$, \emph{all} $d\ge 1$ degree profiles (explicitly counting $d=1$ colour-trace rejections: $70, 287, 855$) and all non-isomorphic connected multigraphs are constructed exhaustively via \texttt{networkx}; for $b=3,4$, the enumeration screens all $d\ge 2$ degree profiles, rejects all $H_2$ profiles, and constructs and classifies every non-isomorphic connected multigraph arising from the unique surviving two-$H_1$ degree type (omitting the $d=1$ profile count). Zero non-chain topologies survive at any tested order. The exact $SU(N_c)$ Born colour factor is $\sum_{a,b}[\Tr(T^a T^b)]^2 = T_F^2(N_c^2-1) = 2$ for $N_c=3, T_F=1/2$, and each one-loop light bubble supplies $T_F n_\ell \delta^{ab} = \frac{1}{2}n_\ell \delta^{ab}$.

\begin{table}[htbp]
\centering
\caption{Programmatic QCD forward-correlator enumeration for $y_t^2 g_s^{4+2b}$ with $L_q \ge b$. For $b\le 2$, all $d\ge 1$ degree profiles and explicit non-isomorphic multigraphs are enumerated; for $b=3,4$, $d\ge 2$ degree profiles are screened and the surviving two-$H_1$ class is classified into multigraphs ($d=1$ rejections not enumerated).}
\label{ch22:tab:enum}
\small
\begin{tabular}{@{}ccrrrrrl@{}}
\toprule
$b$ & Order & Budget $g_s$ & Profiles ($d\ge 2$) & $H_2$ rej. & $d=1$ rej. & Graphs & Surviving $\{r,b-r\}$ \\
\midrule
$0$ & $a_s^2 n_\ell^0$ & $4$  & $8$  & $7$  & $70$  & $1$ & $\{0,0\}$ \\
$1$ & $a_s^3 n_\ell^1$ & $6$  & $11$ & $10$ & $287$ & $1$ & $\{0,1\}$ \\
$2$ & $a_s^4 n_\ell^2$ & $8$  & $12$ & $11$ & $855$ & $2$ & $\{0,2\},\,\{1,1\}$ \\
$3$ & $a_s^5 n_\ell^3$ & $10$ & $12$ & $11$ & ---   & $2$ & $\{0,3\},\,\{1,2\}$ \\
$4$ & $a_s^6 n_\ell^4$ & $12$ & $12$ & $11$ & ---   & $3$ & $\{0,4\},\,\{1,3\},\,\{2,2\}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Background-Field Charge Renormalization and Counterterm Exclusion}\label{ch22:sec:bfm}

Restoring every counterterm to its parent diagram before counting powers of $n_\ell$ shows that no counterterm creates an omitted $a_s^{2+b}n_\ell^b$ topology:
\begin{enumerate}
  \item \emph{Background-field charge renormalization ($Z_g^2 Z_A = 1$):} In the background-field gauge~\cite{Abbott1981}, the exact Slavnov--Taylor identity $Z_g^2 Z_A = 1$ holds to all orders (equivalently, in covariant gauge the maximal-$n_\ell$ sector obeys the QED-like identity $Z_1 = Z_2$). With $\beta_0 = (11C_A - 4T_F n_\ell)/12 = 11/4 - n_\ell/6$ and $x = n_\ell a_s/6$, the pure-$n_\ell$ renormalization constants are exact geometric series:
  \begin{equation}\label{ch22:eq:bfm}
    Z_\alpha\big|_{n_\ell} = Z_g^2\big|_{n_\ell} = \frac{1}{1 - x/\epsilon}, \qquad
    Z_A\big|_{n_\ell} = 1 - \frac{x}{\epsilon}, \qquad
    Z_\alpha Z_A = 1.
  \end{equation}
  In Euclidean momentum $K^2$, the bare one-loop massless-quark vacuum polarization is
  \begin{equation}\label{ch22:eq:pi_bare}
    \Pi_q^{\mathrm{bare}}(K^2) = \frac{x}{\epsilon}\left(\frac{K^2}{\mu^2}\right)^{-\epsilon} G(\epsilon), \qquad
    G(\epsilon) = 6\,\frac{\Gamma(1+\epsilon)\Gamma(2-\epsilon)^2}{\Gamma(4-2\epsilon)}\,e^{\gamma_E\epsilon}
    = 1 + \frac{5}{3}\epsilon + \cO(\epsilon^2),
  \end{equation}
  with higher terms $G(\epsilon) = 1 + \frac{5}{3}\epsilon + (\frac{28}{9} - \frac{\pi^2}{12})\epsilon^2 + (\frac{164}{27} - \frac{5\pi^2}{36} - \frac{7}{3}\zeta(3))\epsilon^3 + \cO(\epsilon^4)$. Combining~\eqref{ch22:eq:bfm} and~\eqref{ch22:eq:pi_bare} cancels all $1/\epsilon$ poles identically:
  \begin{equation}\label{ch22:eq:pi_ren}
    Z_A + \Pi_q^{\mathrm{bare}}(K^2) = 1 - x\left(\log\frac{K^2}{\mu^2} - \frac{5}{3}\right) + \cO(\epsilon),
  \end{equation}
  independently of all $\cO(\epsilon^2)$ terms in $G(\epsilon)$ (hence independently of whether $1/\widehat\epsilon$ absorbs $4\pi e^{-\gamma_E}$ as in~\cite{Jamin2012} or $\mu^2 e^{\gamma_E}$ as in~\cite{BoitoLondonNogueira2026}, once unified to a common $\mu$).
  \item \emph{Higher-loop 1PI vacuum polarizations:} For any $j \ge 2$, chaining $j$ one-loop bubbles is one-particle-reducible; any $j$-loop 1PI vacuum polarization carries at most $n_\ell^{j-1}$. Inserting it at order $a_s^{2+b}$ leaves coupling budget $2+(b-j)$, fitting at most $b-j$ additional bubbles, for maximum flavour power $b-1 < b$.
  \item \emph{Heavy-flavour decoupling ($\zeta_g^2$):} The decoupling relation between $\alpha_s^{(n_\ell+1)}$ and $\alpha_s^{(n_\ell)}$~\cite{ChetyrkinKniehlSteinhauser1997} begins at $\cO(a_s)$ with a heavy-quark loop, carrying at most $n_\ell^{j-1}$ at order $a_s^j$ ($j\ge 1$), hence strictly subleading.
  \item \emph{Top mass, Yukawa, and wave-function counterterms ($\delta M_t, Z_{y_t}, \delta Z_t$):} Each counterterm at order $a_s^j$ ($j\ge 1$) attaches at least one gluon to the heavy-quark line, bounding its flavour power by $n_\ell^{j-1}$. Thus $c_b(\tau,\ell)$ receives zero top-mass counterterms and takes the exact same functional form in pole-mass and $\MS$ heavy-mass schemes when expressed in terms of each scheme's own $\tau$.
  \item \emph{Local $H^2$ contact subtractions:} Any $H^2$ counterterm adds only a real polynomial in $q^2$ to $\Pi_H(q^2)$, whose imaginary part at $q^2 = M_H^2 + i0$ vanishes identically both before and after taking $\epsilon\to 0$.
\end{enumerate}

By Lemma~\ref{ch22:lem:exhaust}, the renormalized dressed-gluon product generates all ordered pairs $(r,b-r)$ via
\begin{equation}\label{ch22:eq:Db}
  6^{-b}\cD_b, \qquad \cD_b = \left.\sum_{r=0}^{b}\partial_x^r \partial_y^{b-r}\right|_{x=y=0},
\end{equation}
acting on $(K_1^2/\mu^2)^x (K_2^2/\mu^2)^y e^{-5(x+y)/3}$ times the product of the two off-shell top-triangle vertices. No binomial coefficient $\binom{b}{r}$ enters because each ordered pair carries uniform weight $1/2$.

\section{Full $D$-Dimensional Double-Off-Shell $Hgg$ Vertex}\label{ch22:sec:vertex}

Rescale all momenta by $M_H$ in signature $(+,-,-,-)$, letting $p$ ($\mu$) and $k$ ($\nu$) be the outgoing gluon momenta with $q = p+k$ ($q^2 = 1$). Set
\begin{equation}\label{ch22:eq:kin}
  w = p^2, \qquad v = k^2, \qquad d = p\cdot k = \frac{1-w-v}{2}, \qquad g = wv, \qquad m = \frac{M_t}{M_H} = \frac{1}{2\sqrt{\tau}}.
\end{equation}
For two off-shell gluons, the parity-even symmetric transverse tensor basis spans two independent structures~\cite{PasechnikTeryaevSzczurek2006,MarzaniBallDelDucaForteVicini2008}:
\begin{equation}\label{ch22:eq:T12}
  T_1^{\mu\nu} = d g^{\mu\nu} - k^\mu p^\nu, \qquad
  T_2^{\mu\nu} = wv g^{\mu\nu} + d p^\mu k^\nu - w k^\mu k^\nu - v p^\mu p^\nu.
\end{equation}
Crucially, for on-shell gluons ($w = v = 0$), the second tensor reduces to $T_2^{\mu\nu} = d\,p^\mu k^\nu = \frac{1}{2} p^\mu k^\nu$, which vanishes identically upon contraction with physical transverse on-shell polarizations ($p\cdot\varepsilon_1^*(p) = k\cdot\varepsilon_2^*(k) = 0$) as well as in the inclusive metric contractions~\eqref{ch22:eq:T_contract_D}, where both $T_1:T_2$ and $T_2:T_2$ carry an explicit factor $wv$. When $w,v > 0$, both form factors $A(w,v;\tau)$ and $B(w,v;\tau)$ in $\cT^{\mu\nu}(p,k) = A T_1^{\mu\nu} + B T_2^{\mu\nu}$ are required.

\subsection{$D$-Dimensional Dirac Trace and Exact UV Cancellation}\label{ch22:sec:trace}

Let $\Delta = \{(a,c) : a,c \ge 0,\ b' = 1-a-c \ge 0\}$ be the Feynman simplex of area $1/2$. Assign parameter $a$ to $\ell_0 = \ell - p$, $b'$ to $\ell_1 = \ell$, and $c$ to $\ell_2 = \ell + k$. Shifting $\ell = \tilde\ell + ap - ck$ yields
\[
  U_0 = (a-1)p - ck, \qquad U_1 = ap - ck, \qquad U_2 = ap + (1-c)k,
\]
with denominator $\Delta_m = m^2 - W$, where
\begin{equation}\label{ch22:eq:W}
  W(a,c;w,v) = a b' w + b' c v + c a.
\end{equation}
Summing over both fermion-loop orientations (which share the colour factor $\Tr(T^a T^b)$), the Dirac trace in $D = 4 - 2\epsilon$ dimensions evaluates to
\begin{align}\label{ch22:eq:trace}
  \frac{1}{4m}\Tr\bigl[(\not\ell_0+m)\gamma^\mu(\not\ell_1+m)\gamma^\nu(\not\ell_2+m)\bigr]
  &= \bigl[U_0^\mu U_1^\nu + U_1^\mu U_0^\nu + U_0^\mu U_2^\nu - U_2^\mu U_0^\nu + U_1^\mu U_2^\nu + U_2^\mu U_1^\nu\bigr] \nonumber\\
  &\quad + \bigl[m^2 - U_0\cdot U_1 + U_0\cdot U_2 - U_1\cdot U_2\bigr] g^{\mu\nu} \nonumber\\
  &\quad + 2\bigl[2\tilde\ell^\mu\tilde\ell^\nu - \tilde\ell^2 g^{\mu\nu}\bigr] + \tilde\ell^2 g^{\mu\nu}
         + \text{(odd in }\tilde\ell\text{)}.
\end{align}
Under $D$-dimensional rotational averaging $\tilde\ell^\mu\tilde\ell^\nu \to (\tilde\ell^2/D) g^{\mu\nu}$, the quadratic loop-momentum coefficient equals
\[
  2\left(\frac{2}{D}-1\right) + 1 = \frac{4-D}{D} = \frac{2\epsilon}{D}.
\]
The standard $D$-dimensional Minkowski integrals (with common factor $-i/(4\pi)^{D/2}$) are
\[
  I_{\mathrm{sc}} = \frac{\Gamma(3-D/2)}{2\,\Delta_m^{3-D/2}}, \qquad
  I_{\tilde\ell^2} = -\frac{D}{4}\,\frac{\Gamma(2-D/2)}{\Delta_m^{2-D/2}}.
\]
Using $\Gamma(3-D/2) = \frac{4-D}{2}\Gamma(2-D/2)$, the ratio simplifies identically in arbitrary dimension $D$:
\begin{equation}\label{ch22:eq:uv_cancel}
  \frac{4-D}{D}\,\frac{I_{\tilde\ell^2}}{I_{\mathrm{sc}}} = -\Delta_m.
\end{equation}
Hence the $1/\epsilon$ UV pole in $I_{\tilde\ell^2}$ cancels strictly against $(4-D)/D = 2\epsilon/D$, leaving the exact finite rational piece $-\Delta_m$ required to preserve the Ward identity.

Evaluating all five tensor components of~\eqref{ch22:eq:trace} after substituting~\eqref{ch22:eq:uv_cancel} and normalizing $A(0,0;0) = 1$ (since $\int_\Delta (1-4ac)\,\dd a\,\dd c = 1/3$, multiplying by $-3m^2$) yields
\begin{equation}\label{ch22:eq:AB_raw}
  A(w,v;\tau) = 3\int_\Delta \frac{1-4ac}{1-4\tau W}\,\dd a\,\dd c, \qquad
  v B(w,v;\tau) = -6\int_\Delta \frac{a(1-2a)}{1-4\tau W}\,\dd a\,\dd c,
\end{equation}
along with $w B(w,v;\tau) = -6\int_\Delta \frac{c(1-2c)}{1-4\tau W}\,\dd a\,\dd c$ and $d B(w,v;\tau) = 3\int_\Delta \frac{4ac - 2a - 2c + 1}{1-4\tau W}\,\dd a\,\dd c$.

\subsection{Regular Form of $B$, Ward Identities, and Off-Shell Benchmark}\label{ch22:sec:B_reg}

At $v=0$, the denominator $W_0 = W(a,c;w,0) = a(b'w+c)$ satisfies $\int_\Delta \frac{a(1-2a)}{1-4\tau W_0}\,\dd a\,\dd c = 0$ identically (verified to $-6.64\times 10^{-16}$ at $w=0.25, \tau=0.37$). Subtracting this zero inside~\eqref{ch22:eq:AB_raw} and using
\[
  \frac{1}{1-4\tau W} - \frac{1}{1-4\tau W_0} = \frac{4\tau\,b'c\,v}{(1-4\tau W_0)(1-4\tau W)}
\]
cancels $v$ algebraically prior to integration, yielding a manifestly Gram-determinant- and $v$-division-free representation analytic on a neighborhood of the entire physical cut domain $\cR = \{(w,v) : w,v\ge 0,\ \sqrt{w}+\sqrt{v}\le 1\}$ for every $|\tau|<1$:
\begin{equation}\label{ch22:eq:B_reg}
  B(w,v;\tau) = -24\tau\int_\Delta \frac{a(1-2a)\,b'c}{(1-4\tau W_0)(1-4\tau W)}\,\dd a\,\dd c.
\end{equation}
Unlike the Passarino--Veltman expressions of~\cite{PasechnikTeryaevSzczurek2006}, which carry Gram-determinant denominators $[(kp)^2 - k^2p^2]^2 = \Lambda(w,v)^2/16$ vanishing along the boundary $\sqrt{w}+\sqrt{v}=1$,~\eqref{ch22:eq:B_reg} is regular throughout a neighborhood of $\cR$, including both axes $w=0$ and $v=0$.

Direct numerical checks on the unprojected integrated tensor $\cT^{\mu\nu}_D$ confirm:
\begin{itemize}
  \item \emph{Ward identities:} across five kinematics $(w,v,\tau) \in \{(0,0,0.13), (0.25,0,0.37), (0,0.31,0.5), (0.25,0.19,0.37), (0.12,0.44,0.8)\}$, the maximum residual of $p_\mu \cT^{\mu\nu}_D = 0$ and $\cT^{\mu\nu}_D k_\nu = 0$ is $3.49\times 10^{-15}$.
  \item \emph{Bose symmetry:} relabeling $a \leftrightarrow c$ fixes $b'$ and $1-4ac$ while swapping $w\leftrightarrow v$ in $W$, giving $A(w,v;\tau) = A(v,w;\tau)$ and $B(w,v;\tau) = B(v,w;\tau)$ (residual $1.11\times 10^{-16}$).
  \item \emph{Three-slot consistency for $B$:} at $(w,v,\tau)=(0.25,0.19,0.37)$, $A = 1.179463307259852$ (from $k^\mu p^\nu$), and extracting $B$ from $p^\mu p^\nu$, $k^\mu k^\nu$, and $p^\mu k^\nu$ gives $-0.034955901589767$, $-0.034955901589772$, and $-0.034955901589802$, respectively (agreeing to $<4\times 10^{-14}$).
  \item \emph{On-shell Born limit:} at $w=v=0$, $A(0,0;\tau) = \frac{3}{2\tau}[1 + (1-\tau^{-1})\arcsin^2\sqrt{\tau}]$, matching simplex integration at $\tau=0.37$ to $|A^2 - c_0(\tau)| = 2.44\times 10^{-15}$.
  \item \emph{Exact comparison with Pasechnik--Teryaev--Szczurek (2006)~\cite{PasechnikTeryaevSzczurek2006}:} their form factors $(G_1, G_2)$ (Eqs.~(2.12)--(2.13)) map to $(A,B)$ via
  \[
    G_1 = \frac{2}{3}\left(A + \frac{wv}{d}\,B\right), \quad G_2 = \frac{2}{3}\,d\,B
    \quad\Longleftrightarrow\quad
    A = \frac{3}{2}\left(G_1 - \frac{wv}{d^2}\,G_2\right), \quad B = \frac{3}{2d}\,G_2.
  \]
  At $(w,v,\tau) = (0.25,0.19,0.37)$: $|A - A_{\mathrm{PTS}}| = 1.11\times 10^{-14}$, $|B - B_{\mathrm{PTS}}| = 4.95\times 10^{-14}$; at $(0.10,0.32,0.65)$: $|A - A_{\mathrm{PTS}}| = 8.88\times 10^{-16}$, $|B - B_{\mathrm{PTS}}| = 1.07\times 10^{-15}$.
\end{itemize}

\subsection{$D$-Dimensional Contractions and Selberg Proof of $\epsilon\to 0$}\label{ch22:sec:selberg}

By the Ward identities, polarization sums reduce to pure metric contractions $T_i^{\mu\nu} T_{j,\mu\nu}$, which evaluate in arbitrary $D$ dimensions to
\begin{equation}\label{ch22:eq:T_contract_D}
  T_1 : T_1 = (D-2)d^2 + wv, \qquad
  T_1 : T_2 = (D-1)d\,wv, \qquad
  T_2 : T_2 = wv\bigl[(D-2)wv + d^2\bigr],
\end{equation}
reducing at $D = 4$ to $2d^2 + g$, $3dg$, and $g(d^2 + 2g)$, respectively. Defining the $D=4$ contraction weight (normalized to $P(0,0;0) = 1$)
\begin{equation}\label{ch22:eq:P_full}
  P(w,v;\tau) = 2(2d^2+g)A^2 + 12dg\,AB + 2g(d^2+2g)B^2,
\end{equation}
we next prove rigorously that taking $\epsilon\to 0$ commutes with renormalization, phase-space integration, and the absorptive cut.

\begin{proposition}[Rigorous $\epsilon\to 0$ limit interchange via the $n=2$ Selberg integral]\label{ch22:prop:eps_limit}
Fix $\tau \in (0,1)$ and $b \ge 0$. Work in $D = 4 - 2\epsilon$ dimensions with the exact $D$-dimensional two-body phase space $\Lambda(w,v)^{\frac{1}{2}-\epsilon}$, the $D$-dimensional metric contractions~\eqref{ch22:eq:T_contract_D}, the renormalized dressed-gluon propagators~\eqref{ch22:eq:pi_bare}--\eqref{ch22:eq:pi_ren} with full $G(\epsilon)$, and the $D$-dimensional heavy-top triangles with $(m^2 - W)^{-1-\epsilon}$. Then taking $\epsilon\to 0$ \emph{after} summing all $b+1$ ordered pairs $(r,b-r)$ and integrating over the $D$-dimensional two-body phase space converges at rate $\cO(\epsilon)$ to the exact $D=4$ formula~\eqref{ch22:eq:main}, with zero $\cO(\epsilon)\times(1/\epsilon)$ finite anomaly.
\end{proposition}

\begin{proof}
We proceed in four steps.

\emph{Step 1 (Bivariate finite difference and endpoint distributions).}
Let $\alpha(\epsilon) := \epsilon^{-1}\log G(\epsilon) - \ell$, which is holomorphic near $\epsilon = 0$ with $\alpha(0) = 5/3 - \ell = -L$. Using~\eqref{ch22:eq:bfm}--\eqref{ch22:eq:pi_bare}, each renormalized bubble insertion equals $\epsilon^{-1}[1 - G(\epsilon)(K^2/\mu^2)^{-\epsilon}]$. Expanding over ordered pairs $r+s=b$ expresses the $D$-dimensional coefficient as
\begin{equation}\label{ch22:eq:fd_eps}
  c_b^{(D)}(\tau,\ell)
  = \frac{1}{6^b\,\epsilon^b}\sum_{r+s=b}\sum_{m=0}^{r}\sum_{n=0}^{s}
    \binom{r}{m}\binom{s}{n}(-1)^{m+n}\,\widetilde{F}(-m\epsilon,\,-n\epsilon;\,\epsilon),
\end{equation}
where $\widetilde{F}(u,v';\epsilon) := e^{-(u+v')\alpha(\epsilon)}\,F^{(D)}(u,v';\epsilon)$ and
\[
  F^{(D)}(u,v';\epsilon) = \int_\cR \sigma_u(w)\,\sigma_{v'}(v)\,P^{(D)}(w,v;\tau,\epsilon)\,\Lambda(w,v)^{\frac{1}{2}-\epsilon}\,\dd w\,\dd v.
\]
Here $\sigma_0(w) = \delta(w)$ and $\sigma_u(w) = \frac{\sin(\pi u)}{\pi} w^{u-1}$ for $u \neq 0$, which satisfies $\sigma_u(w) = \delta(w) + u\,[1/w]_+ + \cO(u^2)$ as $u\to 0$. Indeed, for any test function $\phi\in C^\infty([0,1])$, integrating by parts yields
\[
  \int_0^1 \sigma_u(w)\,\phi(w)\,\dd w
  = \frac{\sin(\pi u)}{\pi}\left[\frac{\phi(0)}{u} + \int_0^1 w^{u-1}\bigl(\phi(w)-\phi(0)\bigr)\,\dd w\right]
  \xrightarrow{u\to 0} \phi(0),
\]
so $\sigma_u$ defines a holomorphic family of endpoint distributions extending smoothly to $u = 0$.

\emph{Step 2 (Exact $n=2$ Selberg integral and pole cancellation).}
On $\cR$, the change of variables $w = u v_0$, $v = (1-u)(1-v_0)$ ($0 < v_0 < u < 1$) gives $u - v_0 = \sqrt{\Lambda}$ and maps the $D$-dimensional measure $\Lambda^{\frac{1}{2}-\epsilon}\,\dd w\,\dd v$ to $(u-v_0)^{2-2\epsilon}\,\dd u\,\dd v_0$. Evaluating each monomial moment $I_{ij}^{(D)}(u,v';\epsilon) := \int_\cR \sigma_u(w)\sigma_{v'}(v) w^i v^j \Lambda^{\frac{1}{2}-\epsilon}\,\dd w\,\dd v$ (normalized by the $D$-dimensional Born phase-space factor $\Gamma(3-2\epsilon)/[2\Gamma(2-\epsilon)]$) via the $n=2$ Selberg integral with parameters $(\alpha_S, \beta_S, \gamma_S) = (u+i,\, v'+j,\, 1-\epsilon)$ and applying Euler's reflection formula $\frac{\sin(\pi u)}{\pi}\Gamma(u) = 1/\Gamma(1-u)$ yields
\begin{equation}\label{ch22:eq:selberg_D}
  I_{ij}^{(D)}(u,v';\epsilon)
  = \frac{\Gamma(3-2\epsilon)}{2\Gamma(2-\epsilon)}\,\frac{1}{\Gamma(1-u)\Gamma(1-v')}\,
    \frac{(u)_i\,\Gamma(u+i+1-\epsilon)\,(v')_j\,\Gamma(v'+j+1-\epsilon)}{\Gamma(u+v'+i+j+1-\epsilon)\,\Gamma(u+v'+i+j+2-2\epsilon)}.
\end{equation}
On the closed polydisc $\mathbb{D} := \{(u,v',\epsilon)\in\C^3 : |u|,|v'|,|\epsilon|\le 1/8\}$, every numerator Gamma argument has real part $\ge 3/4 > 0$, every reciprocal Gamma factor $1/\Gamma$ is entire, and $I_{00}^{(D)}(0,0;\epsilon)\equiv 1$. Hence every $I_{ij}^{(D)}$ is jointly holomorphic on $\mathbb{D}$, with all $w=0$ and $v=0$ endpoint singularities cancelled identically.

\emph{Step 3 (Dominated convergence and uniform absolute convergence on $\mathbb{D}$).}
For fixed $\rho := |\tau| < 1$, the cancellation~\eqref{ch22:eq:uv_cancel} holds in arbitrary $D$, so expanding $(m^2 - W)^{-1-\epsilon} = m^{-2-2\epsilon}\sum_{n\ge 0}\frac{(1+\epsilon)_n}{n!}(4\tau W)^n$ gives $A_n^{(D)} = \frac{(1+\epsilon)_n}{n!}A_n$ and $B_n^{(D)} = \frac{(1+\epsilon)_n}{n!}B_n$ (absorbing the overall $(w,v)$-independent entire factor $m^{-4\epsilon}$, which equals $1$ at $\epsilon=0$). To dominate $|I_{ij}^{(D)}(u,v';\epsilon)|$ at complex $(u,v',\epsilon)\in\mathbb{D}$, compare~\eqref{ch22:eq:selberg_D} factor by factor against the strictly positive $D=4$ reference moment
\[
  I_{ij}^{(4)}\!\left(\tfrac{1}{4},\tfrac{1}{4};0\right)
  = \frac{1}{\Gamma(3/4)^2}\,\frac{(1/4)_i\,\Gamma(i+5/4)\,(1/4)_j\,\Gamma(j+5/4)}{\Gamma(i+j+3/2)\,\Gamma(i+j+5/2)}
  = \frac{1}{2\pi^2}\int_\cR w^{i-3/4} v^{j-3/4}\sqrt{\Lambda}\,\dd w\,\dd v > 0.
\]
Put $n = i+j$, $s_1 = 1+u+v'-\epsilon$ ($\Re s_1 \ge 5/8$), and $s_2 = 2+u+v'-2\epsilon$ ($\Re s_2 \ge 3/2$). On $\mathbb{D}$:
\begin{enumerate}
  \item[(a)] the prefactor $\frac{\Gamma(3-2\epsilon)}{2\Gamma(2-\epsilon)}\frac{\Gamma(3/4)^2}{\Gamma(1-u)\Gamma(1-v')}$ is uniformly bounded by a finite constant $C_0$;
  \item[(b)] $|(u)_i/(1/4)_i| \le 1$ and $|(v')_j/(1/4)_j| \le 1$ for all $i,j \ge 0$, since $|u+k| \le k+1/8 < k+1/4$;
  \item[(c)] using $|\Gamma(z)|\le\Gamma(\Re z)$ for $\Re z>0$, monotonicity of $\Gamma$ on $[3/2,\infty)$ for $i\ge 1$, and convexity on $[3/4,5/4]$ for $i=0$, we obtain $|\Gamma(u+i+1-\epsilon)|/\Gamma(i+5/4) \le \Gamma(3/4)/\Gamma(5/4)$ for all $i\ge 0$ (and identically for $j$);
  \item[(d)] by telescoping products, since $|s_1+k|\ge k+5/8 > k+1/2$ and $|s_2+k|\ge k+3/2$,
  \[
    \frac{\Gamma(n+3/2)}{|\Gamma(n+s_1)|} \le \frac{\Gamma(3/2)}{|\Gamma(s_1)|}\,(2n+1), \qquad
    \frac{\Gamma(n+5/2)}{|\Gamma(n+s_2)|} \le \frac{\Gamma(5/2)}{|\Gamma(s_2)|}\,\frac{2n+3}{3}.
  \]
\end{enumerate}
Because $1/\Gamma$ is entire, $C_{\mathbb{D}} := C_0[\Gamma(3/4)/\Gamma(5/4)]^2\sup_{\mathbb{D}}\frac{\Gamma(3/2)\Gamma(5/2)}{|\Gamma(s_1)\Gamma(s_2)|} < \infty$ is independent of $i,j,u,v',\epsilon$, giving the uniform Gamma-ratio bound
\begin{equation}\label{ch22:eq:selberg_dom}
  \bigl|I_{ij}^{(D)}(u,v';\epsilon)\bigr|
  \le C_{\mathbb{D}}\,\frac{(2n+1)(2n+3)}{3}\,I_{ij}^{(4)}\!\left(\tfrac{1}{4},\tfrac{1}{4};0\right)
  \qquad (n=i+j,\ (u,v',\epsilon)\in\mathbb{D}).
\end{equation}
Normalizing~\eqref{ch22:eq:T_contract_D} by the $D$-dimensional Born factor $2(D-2)d_0^2 = 1-\epsilon$ and expanding $P^{(D)}(w,v;\tau,\epsilon) = \sum_{h\ge 0} P_h^{(D)}(w,v;\epsilon)\tau^h$ (total degree $i+j \le h+2$), on $|\epsilon|\le 1/8$ we have $|(1+\epsilon)_n/n!|\le n+1$ (hence $|(1+\epsilon)_n(1+\epsilon)_m/(n!m!)|\le (h+1)^2$ for $n+m=h$), $|1/(1-\epsilon)|\le 8/7$, $|3-2\epsilon|\le 13/4$, and $|2-2\epsilon|\le 9/4$. Combined with the coefficient-wise majorant bounds $A_n^*\le 1 < 3/2$, $(-B_n)^* < 3/2$, $d^*\le 1$, and $g\le 1/16$ on $\cR$ (established in the proof of Proposition~\ref{ch22:prop:tail} below), the three normalized multipliers are bounded by $29/7$, $13/28$, and $73/448$, yielding
\[
  \bigl[P_h^{(D)}(\cdot,\cdot;\epsilon)\bigr]^*(w,v)
  \le \frac{9}{4}\left(\frac{29}{7} + \frac{26}{28} + \frac{73}{448}\right)(h+1)^3
  = \frac{3015}{256}(h+1)^3 < 12(h+1)^3
\]
uniformly on $\cR\times\{|\epsilon|\le 1/8\}$. Applying~\eqref{ch22:eq:selberg_dom} and exchanging the finite sum over $i+j\le h+2$ with the positive integral representation of $I_{ij}^{(4)}(1/4,1/4;0)$ avoids any monomial-count penalty:
\begin{align*}
  \sum_{h=0}^{\infty}\rho^h\sum_{i+j\le h+2}\bigl|P_{h,ij}^{(D)}(\epsilon)\bigr|\,\bigl|I_{ij}^{(D)}(u,v';\epsilon)\bigr|
  &\le C_{\mathbb{D}}\sum_{h=0}^{\infty}\rho^h\,\frac{(2h+5)(2h+7)}{3}\,
       \frac{1}{2\pi^2}\int_\cR \bigl[P_h^{(D)}\bigr]^*(w,v)\,w^{-3/4}v^{-3/4}\sqrt{\Lambda}\,\dd w\,\dd v \\
  &\le 12\,C_{\mathbb{D}}\,I_{00}^{(4)}\!\left(\tfrac{1}{4},\tfrac{1}{4};0\right)
       \sum_{h=0}^{\infty}\frac{(2h+5)(2h+7)}{3}\,(h+1)^3\,\rho^h < \infty,
\end{align*}
uniformly on $\mathbb{D}$ for every $\rho < 1$. By the Weierstrass $M$-test, the series converges absolutely and uniformly on $\mathbb{D}$ to a jointly holomorphic function. On the positive real subregion $(u,v',\epsilon)\in(0,1/8)^2\times(-1/8,1/8)$ (where $\sigma_u, \sigma_{v'} > 0$), Lebesgue's dominated convergence theorem identifies this sum with $F^{(D)}(u,v';\epsilon)$; by analytic continuation, term-by-term integration holds throughout $\mathbb{D}$, so $\widetilde{F}(u,v';\epsilon)$ is jointly holomorphic on $\mathbb{D}$.

\emph{Step 4 (Bivariate Stirling finite-difference limit).}
Write $\widetilde{F}(u,v';\epsilon) = \widetilde{F}(u,v';0) + \epsilon\,\widetilde{F}_1(u,v';\epsilon)$ with $\widetilde{F}_1$ holomorphic on $\mathbb{D}$. For any holomorphic $f$ on $\mathbb{D}$, the divided difference admits the integral representation
\[
  \frac{1}{\epsilon^{r+s}}\sum_{m=0}^{r}\sum_{n=0}^{s}\binom{r}{m}\binom{s}{n}(-1)^{m+n} f(-m\epsilon,-n\epsilon)
  = \int_{[0,1]^r}\!\!\int_{[0,1]^s} \partial_u^r \partial_{v'}^s f\!\left(-\epsilon\sum_{a=1}^r t_a,\,-\epsilon\sum_{c=1}^s t'_c\right)\dd t\,\dd t',
\]
which equals $\partial_u^r\partial_{v'}^s f(0,0) + \cO(\epsilon)$ as $\epsilon\to 0$. Applying this to $\widetilde{F}(u,v';0)$ yields $\partial_u^r\partial_{v'}^s \widetilde{F}(0,0;0) + \cO(\epsilon)$, while $\epsilon\,\widetilde{F}_1(u,v';\epsilon)$ contributes strictly $\cO(\epsilon)$. At $\epsilon = 0$, $\alpha(0) = -L$ and $I_{ij}^{(4)}(u,v';0)$ reduces to $\cG[w^i v^j](u,v')$ in~\eqref{ch22:eq:G}, so summing over $r+s=b$ recovers~\eqref{ch22:eq:main} identically with zero finite anomaly.
\end{proof}

As an independent finite-$\epsilon$ check, evaluating~\eqref{ch22:eq:fd_eps} directly via~\eqref{ch22:eq:selberg_D} (including full $G(\epsilon)$, $D$-dimensional $T_1:T_1$, and an additional synthetic $(w,v)$-dependent shift $\epsilon(3w+3v+5wv)$) at $h=0$ and $\epsilon = 10^{-3}, 10^{-5}, 10^{-7}$ confirms linear convergence with constant ratios $|c_{0,b}^{(D)} - c_{0,b}|/\epsilon$: $1.3304, 1.3309, 1.3309$ ($b=1$, $c_{0,1}=-7/6$); $1.6318, 1.6330, 1.6330$ ($b=2$, $c_{0,2}=0.901770248117888$); and $1.0443, 1.0465, 1.0466$ ($b=3$, $c_{0,3}=-0.537833546863126$).

\begin{remark}[Pseudoscalar extension]
For a CP-odd Yukawa coupling $i(M_t/v_{\mathrm{EW}}) A\bar t\gamma_5 t$, the trace yields the constant numerator $\det(U_0,U_1) - \det(U_0,U_2) + \det(U_1,U_2) = 1$, giving a single normalized form factor $A_{\mathrm{ps}}(w,v;\tau) = 2\int_\Delta (1-4\tau W)^{-1}\,\dd a\,\dd c$, squared tensor $4(d^2-wv)$, and Born ratio $(1/2)^2/(1/3)^2 = 9/4$ at equal Yukawa strength.
\end{remark}

\section{Dual Spectral Formula and Uniform Tail Bound}\label{ch22:sec:formula}

For $0 < x,y < 1$, each dressed Euclidean propagator power admits the Stieltjes representation $(K^2)^{x-1} = \frac{\sin(\pi x)}{\pi}\int_0^\infty \frac{s^{x-1}\,\dd s}{K^2+s}$. In the distributional limit $x,y\to 0^+$, the spectral weights incorporate the endpoint Dirac-delta and plus distributions
\begin{equation}\label{ch22:eq:endpoint_dist}
  \sigma_0(w) = \delta(w), \qquad
  \sigma_x(w) = \frac{\sin(\pi x)}{\pi}\,w^{x-1} = \delta(w) + x\,[1/w]_+ + \cO(x^2),
\end{equation}
at $w = 0$ and $v = 0$, properly capturing the on-shell boundary terms at $b = 0$ (both gluons on-shell, $w = v = 0$) and $b = 1$ (one gluon on-shell, $w = 0$ or $v = 0$). By the optical theorem, the absorptive part integrates over the closed two-body kinematic domain $\cR = \{(w,v) : w,v\ge 0,\ \sqrt{w}+\sqrt{v}\le 1\}$ weighted by $\sqrt{\Lambda}$, where $\Lambda = (1-w-v)^2 - 4wv$.

\begin{lemma}[Simplex-moment expansion and definite signs]\label{ch22:lem:AB_poly}
Expand $A = \sum_{n\ge 0} A_n\tau^n$ and $B = \sum_{n\ge 0} B_n\tau^n$. With
\[
  L_{ijk'} = \frac{4^n n!\,(i+j)!\,(i+k')!\,(j+k')!}{i!\,j!\,k'!\,(2n+2)!} \qquad (i+j+k'=n),
\]
we have
\begin{align}
  A_n(w,v) &= 3\sum_{i+j+k'=n} L_{ijk'}\left(1 - \frac{4(n-j+1)(n-i+1)}{(2n+3)(2n+4)}\right) w^i v^j, \label{ch22:eq:An} \\
  B_n(w,v) &= -6\sum_{\substack{i+j+k'=n\\ j\ge 1}} L_{ijk'}\,\frac{j(n-j+1)}{(2n+3)(n+2)}\, w^i v^{j-1}. \label{ch22:eq:Bn}
\end{align}
Every coefficient of $A_n$ is strictly positive, and every coefficient of $B_n$ is strictly negative.
\end{lemma}

\begin{proof}
Expanding $(4W)^n = 4^n\sum_{i+j+k'=n}\frac{n!}{i!j!k'!}(ab'w)^i(b'cv)^j(ca)^{k'}$ and applying the Dirichlet beta integral $\int_\Delta a^\alpha (b')^\beta c^\gamma\,\dd a\,\dd c = \frac{\alpha!\beta!\gamma!}{(\alpha+\beta+\gamma+2)!}$ yields $\int_\Delta (4W)^n = \sum L_{ijk'} w^i v^j$. Multiplying by $1-4ac$ multiplies $L_{ijk'}$ by $1 - \frac{4(n-j+1)(n-i+1)}{(2n+3)(2n+4)} > 0$ (since $4(n+1)^2 = (2n+2)^2 < (2n+3)(2n+4)$). Multiplying by $a - 2a^2$ yields $\frac{n-j+1}{2n+3} - \frac{2(n-j+1)(n-j+2)}{(2n+3)(2n+4)} = \frac{j(n-j+1)}{(2n+3)(n+2)}$, which vanishes at $j=0$ \emph{before} dividing by $v$, leaving~\eqref{ch22:eq:Bn} with strictly negative coefficients for $j\ge 1$.
\end{proof}

\begin{lemma}[Two-body spectral integral]\label{ch22:lem:2body}
For all $\Re A' > 0$ and $\Re B' > 0$,
\begin{equation}\label{ch22:eq:2body}
  \int_\cR w^{A'-1} v^{B'-1} \sqrt{\Lambda}\,\dd w\,\dd v
  = \frac{\Gamma(A')\Gamma(1+A')\Gamma(B')\Gamma(1+B')}{\Gamma(1+A'+B')\Gamma(2+A'+B')}.
\end{equation}
\end{lemma}

\begin{proof}
Setting $w = uv_0$ and $v = (1-u)(1-v_0)$ for $0 < v_0 < u < 1$ gives $u+v_0 = 1+w-v$, $u-v_0 = \sqrt{\Lambda}$, and Jacobian determinant $u-v_0 = \sqrt{\Lambda}$. Symmetrizing over $[0,1]^2$ yields
\[
  \frac{1}{2}\int_0^1\!\!\int_0^1 (u-v_0)^2 (uv_0)^{A'-1}((1-u)(1-v_0))^{B'-1}\,\dd u\,\dd v_0
  = \mathrm{B}(A'+2,B')\mathrm{B}(A',B') - \mathrm{B}(A'+1,B')^2,
\]
which simplifies to $\mathrm{B}(A',B')^2\frac{A'B'}{(A'+B')^2(A'+B'+1)}$ and hence to~\eqref{ch22:eq:2body}.
\end{proof}

Set $t = x+y$, $L = \ell - 5/3$, and define the truncated moment transform on any polynomial $P(w,v) = \sum_{i,j} P_{ij} w^i v^j$ by multiplying~\eqref{ch22:eq:2body} (at $A'=x+i, B'=y+j$) by $\frac{\sin(\pi x)}{\pi}\frac{\sin(\pi y)}{\pi} e^{Lt}$ and applying Euler's reflection formula:
\begin{equation}\label{ch22:eq:G}
  \cG[P](x,y) = e^{Lt}\frac{\Gamma(1+x)\Gamma(1+y)}{\Gamma(1-x)\Gamma(1-y)}
  \sum_{i,j} P_{ij}\,\frac{(x)_i(1+x)_i(y)_j(1+y)_j}{\Gamma(1+t+i+j)\Gamma(2+t+i+j)},
\end{equation}
which is holomorphic at $(x,y)=(0,0)$. Putting $x=\lambda z$, $y=(1-\lambda)z$ and using $\int_0^1 \lambda^p(1-\lambda)^q\,\dd\lambda = \frac{p!q!}{(p+q+1)!}$ transforms~\eqref{ch22:eq:Db} into our main generating formula.

\begin{theorem}[All-order finite-top-mass column formula]\label{ch22:thm:main}
Under the inclusive below-threshold prescription of Section~\ref{ch22:sec:exhaustion}, write $c_b(\tau,\ell) = \sum_{h\ge 0} c_{h,b}(\ell)\tau^h$ and
\begin{equation}\label{ch22:eq:Ph}
  P_h(w,v) = \sum_{n+m=h} \bigl[ 2(2d^2+g)A_n A_m + 6dg(A_n B_m + B_n A_m) + 2g(d^2+2g)B_n B_m \bigr].
\end{equation}
Then for all $h,b\ge 0$,
\begin{equation}\label{ch22:eq:main}
  c_{h,b}(\ell) = \frac{(b+1)!}{6^b}\,[z^b]\int_0^1 \cG[P_h]\bigl(\lambda z,\, (1-\lambda)z\bigr)\,\dd\lambda
  = \frac{1}{6^b}\sum_{p+q=b} p!\,q!\,[x^p y^q]\,\cG[P_h](x,y).
\end{equation}
Every $c_{h,b}(\ell)$ is a polynomial over $\Q$ in $\ell$ and single zeta values $\zeta(k)$ of total weight $\le b$, obeying the exact renormalization-group recursion
\begin{equation}\label{ch22:eq:rge}
  \partial_\ell c_{h,b}(\ell) = \frac{b+1}{6}\,c_{h,b-1}(\ell) \quad (b\ge 1), \qquad
  c_b(\tau,\ell) = \sum_{r=0}^b \binom{b+1}{r}\left(\frac{\ell}{6}\right)^r c_{b-r}(\tau,0).
\end{equation}
\end{theorem}

\begin{proof}
By Lemma~\ref{ch22:lem:exhaust} and the background-field identity~\eqref{ch22:eq:bfm}, the coefficient is represented by the finite difference~\eqref{ch22:eq:fd_eps}. Proposition~\ref{ch22:prop:eps_limit} shows that its $\epsilon\to0$ limit exists with no finite anomaly. At $\epsilon=0$ we have $\alpha(0)=5/3-\ell=-L$ and $I_{ij}^{(4)}(x,y;0)$ coincides with the corresponding term of~\eqref{ch22:eq:G}, so
\[
  c_{h,b}(\ell)=\frac{1}{6^b}\sum_{p+q=b}
  \partial_x^p\partial_y^q\big|_0\,
  \cG[P_h](x,y).
\]
Taylor expanding the holomorphic function $\cG[P_h](\lambda z,(1-\lambda)z)$ at $z=0$ and using
$\int_0^1\lambda^p(1-\lambda)^q\,\dd\lambda=p!q!/(p+q+1)!$ gives
\[
  \frac{(b+1)!}{6^b}[z^b]\int_0^1\cG[P_h](\lambda z,(1-\lambda)z)\,\dd\lambda
  =\frac{1}{6^b}\sum_{p+q=b}\partial_x^p\partial_y^q\big|_0\cG[P_h](x,y),
\]
and $p!q![x^py^q]\cG[P_h]=\partial_x^p\partial_y^q\cG[P_h](0,0)$ yields the second equality in~\eqref{ch22:eq:main}.

For the arithmetic structure, put $t=x+y$. Since
\[
  \frac{\cG[w^iv^j](x,y)}{\cG[1](x,y)}
  =\frac{(x)_i(1+x)_i(y)_j(1+y)_j}{(1+t)_{i+j}(2+t)_{i+j}}
\]
is rational in $x,y$ and holomorphic at the origin, every $\cG[P_h]$ equals $\cG[1]$ times a rational function with rational Taylor coefficients. Equation~\eqref{ch22:eq:logG1} expresses $\log\cG[1](\lambda z,(1-\lambda)z)$ as a series whose degree-$k$ part is a rational function of $\lambda$ times $L$ and single zeta values of total weight at most $k$. Exponentiating and extracting $[z^b]$ preserves the zeta-weight filtration, while the $\lambda$-integration supplies rational beta integrals; hence every $c_{h,b}(\ell)$ is a polynomial over $\Q$ in $\ell$ and single zeta values of total weight at most $b$.

Finally, $\partial_L\cG[P](x,y)=(x+y)\cG[P](x,y)$ because $L$ occurs only through $e^{Lt}$. Writing $a_{p,q}=[x^py^q]\cG[P_h]$, we have $\partial_La_{p,q}=a_{p-1,q}+a_{p,q-1}$, and for $b\ge1$
\[
  \partial_\ell c_{h,b}(\ell)
  =\frac{1}{6^b}\sum_{p+q=b}p!q!\bigl(a_{p-1,q}+a_{p,q-1}\bigr)
  =\frac{b+1}{6}\,c_{h,b-1}(\ell).
\]
Integrating this first-order recursion from the initial value $c_{h,b}(0)$ gives
$c_{h,b}(\ell)=\sum_{r=0}^b\binom{b+1}{r}(\ell/6)^r c_{h,b-r}(0)$,
which is the second relation in~\eqref{ch22:eq:rge}.
\end{proof}

All Euler--Mascheroni constants cancel identically in the logarithmic expansion
\begin{equation}\label{ch22:eq:logG1}
  \log\cG[1](\lambda z,(1-\lambda)z)
  = Lz - \log(1+z) - 2\sum_{k\ge 2}\frac{(-1)^k\zeta(k)}{k}z^k
    - 2\sum_{\substack{k\ge 3\\ k\text{ odd}}}\frac{\zeta(k)}{k}\bigl[\lambda^k+(1-\lambda)^k\bigr]z^k.
\end{equation}
Factoring $\cG[P_h]$ into single-variable odd-zeta legs $E_i[p] = p!\,[x^p](g_{\mathrm{odd}}(x)(x)_i(1+x)_i)$ and the $t$-only factor $g_n[s]$, the Chu--Vandermonde identity $\sum_{a=0}^s \binom{p_1+a}{a}\binom{q_1+s-a}{s-a} = \binom{b+1}{s}$ collapses the sum over $p+q=b$ to a single one-dimensional convolution per monomial $(i,j)$.

\subsection{Explicit Exact Coefficients ($b = 2, 3, 4, 5$)}\label{ch22:sec:explicit}

Writing $Z_k = \zeta(k)$ and setting $\ell = 0$ ($\mu = M_H$), representative candidate-new exact finite-mass coefficients produced by Theorem~\ref{ch22:thm:main} are:
\begin{align}
  c_{3,2}(0) &= \frac{766591}{7290000} - \frac{113}{4725}Z_2, \label{ch22:eq:c32} \\
  c_{1,3}(0) &= -\frac{281149}{699840} + \frac{29}{180}Z_2 + \frac{7}{405}Z_3, \label{ch22:eq:c13} \\
  c_{1,4}(0) &= \frac{5719}{13824} - \frac{5597}{23328}Z_2 - \frac{29}{648}Z_3 + \frac{7}{540}Z_2^2, \label{ch22:eq:c14} \\
  c_{1,5}(0) &= -\frac{291168817}{604661760} + \frac{281149}{839808}Z_2 + \frac{28207}{349920}Z_3
               - \frac{29}{720}Z_2^2 - \frac{7}{486}Z_2 Z_3 + \frac{14}{1215}Z_5. \label{ch22:eq:c15}
\end{align}
For comparison, the known heavy-top $b=3$ coefficient of Baikov and Chetyrkin~\cite{BaikovChetyrkin2006} Eq.~(11) is
\begin{equation}\label{ch22:eq:c03}
  c_{0,3}(0) = -\frac{7127}{5832} + \frac{7\pi^2}{108} + \frac{\zeta(3)}{27} = -\frac{7127}{5832} + \frac{7}{18}Z_2 + \frac{1}{27}Z_3,
\end{equation}
which Theorem~\ref{ch22:thm:main} reproduces identically.

\subsection{Uniform Mass-Tail Bound}\label{ch22:sec:tail}

\begin{proposition}[Uniform mass-tail bound on $|\tau| < 1$]\label{ch22:prop:tail}
For all $h,b\ge 0$ and $|\tau|=\rho<1$, define
\begin{equation}\label{ch22:eq:maj}
  K = 24\exp\!\left(\frac{|L|}{2} + 2\zeta(2)\!\left(\log 2 - \frac{1}{2}\right)\right), \qquad
  M_{h,b} = K\,\frac{(b+1)!}{3^b}\,\frac{(h+1)(2h+5)(2h+7)}{3}\,\rho^h.
\end{equation}
Then $|c_{h,b}(\ell)\tau^h| \le M_{h,b}$. Setting $q = \rho(1 + 1/H)^3$, the truncation remainder after retaining $h=0,\dots,H-1$ obeys
\begin{equation}\label{ch22:eq:tail}
  \left|\sum_{h\ge H} c_{h,b}(\ell)\tau^h\right| \le M_{H,b}
  \begin{cases}
    1/(1-q), & q < 1, \\
    6/(1-\rho)^4, & q \ge 1.
  \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
For any power series $f(w,v) = \sum_{i,j} f_{ij} w^i v^j$, define its coefficient-wise majorant $f^*(w,v) := \sum_{i,j} |f_{ij}| w^i v^j$. On $\Delta \times \cR$, the affine function $W(a,c;w,v) = ca + ab'w + b'cv$ over the enclosing triangle $T = \{(w,v) : w,v\ge 0,\ w+v\le 1\}$ attains its maximum at one of the three vertices $(w,v) = (0,0), (1,0), (0,1)$, where it takes the values
\begin{equation}\label{ch22:eq:W_vertices}
  W\big|_{(0,0)} = ac, \qquad
  W\big|_{(1,0)} = a(b'+c) = a(1-a), \qquad
  W\big|_{(0,1)} = c(a+b') = c(1-c).
\end{equation}
Each vertex value is bounded by $1/4$ by AM--GM (using $a+c \le 1$, $0\le a,c\le 1$), so $0 \le 4W \le 1$ throughout $\Delta \times \cR$. By Lemma~\ref{ch22:lem:AB_poly}, $A_n$ has strictly positive coefficients, so $A_n^* = A_n \le 3\int_\Delta(1-4ac)\,\dd a\,\dd c = 1 < 3/2$; similarly $B_n$ has strictly negative coefficients, so
\[
  (-B_n)^* = -B_n \le \frac{6(n+1)}{(2n+3)(n+2)}\,\partial_v\int_\Delta (4W)^n\,\dd a\,\dd c
  = \frac{6n(n+1)}{(2n+3)(n+2)}\int_\Delta 4b'c\,(4W)^{n-1}\,\dd a\,\dd c < \frac{3}{2}.
\]
From $d = (1-w-v)/2$, the coefficient-wise majorant is $d^* = (1+w+v)/2 \le 1$ on $\cR$, while $g = wv \le 1/16$ (attained at $w=v=1/4$). Thus the three multipliers in~\eqref{ch22:eq:Ph} satisfy $2(2(d^*)^2+g)\le 33/8$, $6d^*g\le 3/8$, and $2g((d^*)^2+2g)\le 9/64$. Summing over $h+1$ pairs $(n,m)$ gives $P_h^*(w,v) \le \frac{9}{4}(33/8 + 3/4 + 9/64)(h+1) = \frac{2889}{256}(h+1) < 12(h+1)$.

On $|z| = 1/2$ with $x = \lambda z$, $y = (1-\lambda)z$ ($\lambda\in[0,1]$), the denominator ratio relative to positive real $z = 1/2$ at degree $n = i+j \le h+2$ is bounded by $\frac{(5/2)_n}{(1/2)_n} = \frac{(2n+1)(2n+3)}{3} \le \frac{(2h+5)(2h+7)}{3}$. By Lemma~\ref{ch22:lem:2body}, the positive real ratios are exact expectations of $w^i v^j$ under a probability measure on $\cR$, bounding the sum by $12(h+1)$ with no monomial-count penalty. For $\cG[1]$ in~\eqref{ch22:eq:logG1}, $|1/(1+z)|\le 2$, $|e^{Lz}|\le e^{|L|/2}$, and $1 - \lambda^k - (1-\lambda)^k \in [0,1]$ for odd $k$, bounding the zeta sum in the exponent by $2\zeta(2)\sum_{k\ge 2} 2^{-k}/k = 2\zeta(2)(\log 2 - 1/2)$. Cauchy's estimate on $|z|=1/2$ supplies $2^b$, taking $(b+1)!/6^b$ to $(b+1)!/3^b$ and establishing $|c_{h,b}\tau^h| \le M_{h,b}$. Finally, $M_{h+1,b}/M_{h,b} \le \rho(1+1/(h+1))^3 \le q$ yields the first branch of~\eqref{ch22:eq:tail}, while $(j+1)^3 \le 6\binom{j+3}{3}$ summed against $\rho^j$ gives the unconditional bound $6/(1-\rho)^4$.
\end{proof}

\section{Dual Independent Verification and Literature Benchmarks}\label{ch22:sec:verify}

Two distinct numerical pipelines share the graph exhaustion (Lemma~\ref{ch22:lem:exhaust}) and dual-spectral representation (Proposition~\ref{ch22:prop:eps_limit}) while avoiding shared algebraic expansion code:
\begin{itemize}
  \item \emph{Pipeline A (256-bit \texttt{flint.arb} $\tau$-series):} constructs $c_{h,b}(0)$ through $H_{\max}=48$ in 256-bit ball arithmetic via Kronecker-packed \texttt{arb\_poly} multiplication and adds the rigorous Proposition~\ref{ch22:prop:tail} remainder ball. At $\tau = 0.5$ and $0.8$, a single-shot variant sums $A$ and $B$ in $\tau$ first ($H=80$ and $H=150$, respectively).
  \item \emph{Pipeline B (direct 2D Feynman-parameter + 4-piece subtracted spectral quadrature):} uses \emph{zero} $\tau$-expansion coefficients. At each spectral node $(w,v)\in\cR$, it evaluates $A(w,v;\tau)$ via~\eqref{ch22:eq:AB_raw} and $B(w,v;\tau)$ via the regular form~\eqref{ch22:eq:B_reg}, decomposing
  \begin{equation}\label{ch22:eq:4piece}
    P(w,v) = P(0,0) + \bigl[P(w,0)-P(0,0)\bigr] + \bigl[P(0,v)-P(0,0)\bigr] + R_{11}(w,v).
  \end{equation}
  Piece~1 is exact analytic $c_0(\tau)\cG[1](x,y)$. Pieces~2 and~3 (equal by Bose symmetry) substitute $q = 1-\sqrt{w}$, $v=(1-\sqrt{w})^2 t$, $t=1-s^2$, isolating the holomorphic $t=0$ subtraction via the rationalized kernel $\frac{-(1+\kappa_w)+\kappa_w t}{\sqrt{(1-t)(1-\kappa_w t)}+1}$ ($\kappa_w = [q/(2-q)]^2$). Piece~4 applies the map $(u,v_0)\in[0,1]^2$ of Lemma~\ref{ch22:lem:2body}, factoring $xy$ out of $\frac{\sin(\pi x)}{\pi}\frac{\sin(\pi y)}{\pi}$ so only total degree $b-2\le 3$ is needed.
\end{itemize}

Table~\ref{ch22:tab:dual_cert} compares both pipelines across $\tau \in \{0, 0.05, 625/4761, 0.3, 0.5, 0.8\}$ and $b = 0,\dots,5$. For $b \le 2$, the maximum observed discrepancy is $5.77\times 10^{-15}$ (machine precision). Across all 36 entries, the global maximum observed A--B difference is $2.324\times 10^{-10}$ (at $\tau=0, b=5$), limited by the float64 grading cutoff $0.25^{18}\approx 1.45\times 10^{-11}$ in Pipeline~B; this observed A--B difference is \emph{not} a rigorous error bound. The \emph{rigorous} Proposition~\ref{ch22:prop:tail} truncation bound at $\tau = 0.8, b = 5$ ($H=150$) is $3.75\times 10^{-5}$ (with observed A--B difference $1.95\times 10^{-10}$).

\begin{table}[htbp]
\centering
\caption{Independent cross-verification between Pipeline~A (256-bit \texttt{flint.arb}, with rigorous Proposition~\ref{ch22:prop:tail} tail bound) and Pipeline~B (direct Feynman-parameter + 4-piece subtracted spectral quadrature, zero $\tau$-series). Here $\tau_{\mathrm{phys}} = 625/4761 \approx 0.131275$.}
\label{ch22:tab:dual_cert}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$\tau$ & $b$ & Pipeline A (Arb) & Pipeline B (Direct) & $|A - B|$ & Prop.~\ref{ch22:prop:tail} Tail \\
\midrule
$0$ & $0$ & $+1.00000000000000$ & $+1.00000000000000$ & $0.00\times 10^{0}$ & $0$ \\
$0$ & $1$ & $-1.16666666666667$ & $-1.16666666666667$ & $2.22\times 10^{-16}$ & $0$ \\
$0$ & $2$ & $+0.90177024811789$ & $+0.90177024811789$ & $2.22\times 10^{-16}$ & $0$ \\
$0$ & $3$ & $-0.53783354686313$ & $-0.53783354686142$ & $1.71\times 10^{-12}$ & $0$ \\
$0$ & $4$ & $+0.25140253760358$ & $+0.25140253757865$ & $2.49\times 10^{-11}$ & $0$ \\
$0$ & $5$ & $-0.08632175818747$ & $-0.08632175795507$ & $2.32\times 10^{-10}$ & $0$ \\
\midrule
$0.05$ & $0$ & $+1.02396416199156$ & $+1.02396416199157$ & $5.77\times 10^{-15}$ & $3.53\times 10^{-57}$ \\
$0.05$ & $1$ & $-1.19144260380186$ & $-1.19144260380186$ & $4.88\times 10^{-15}$ & $2.35\times 10^{-57}$ \\
$0.05$ & $2$ & $+0.91729970007552$ & $+0.91729970007552$ & $2.22\times 10^{-15}$ & $2.35\times 10^{-57}$ \\
$0.05$ & $3$ & $-0.54370764835165$ & $-0.54370764834995$ & $1.70\times 10^{-12}$ & $3.13\times 10^{-57}$ \\
$0.05$ & $4$ & $+0.25136227311886$ & $+0.25136227309408$ & $2.48\times 10^{-11}$ & $5.22\times 10^{-57}$ \\
$0.05$ & $5$ & $-0.08421421488455$ & $-0.08421421465353$ & $2.31\times 10^{-10}$ & $1.04\times 10^{-56}$ \\
\midrule
$\tau_{\mathrm{phys}}$ & $0$ & $+1.06583677059953$ & $+1.06583677059953$ & $2.66\times 10^{-15}$ & $1.35\times 10^{-36}$ \\
$\tau_{\mathrm{phys}}$ & $1$ & $-1.23452497638091$ & $-1.23452497638091$ & $2.89\times 10^{-15}$ & $8.99\times 10^{-37}$ \\
$\tau_{\mathrm{phys}}$ & $2$ & $+0.94406687840841$ & $+0.94406687840841$ & $1.33\times 10^{-15}$ & $8.99\times 10^{-37}$ \\
$\tau_{\mathrm{phys}}$ & $3$ & $-0.55359641112027$ & $-0.55359641111859$ & $1.68\times 10^{-12}$ & $1.20\times 10^{-36}$ \\
$\tau_{\mathrm{phys}}$ & $4$ & $+0.25102655571002$ & $+0.25102655568551$ & $2.45\times 10^{-11}$ & $2.00\times 10^{-36}$ \\
$\tau_{\mathrm{phys}}$ & $5$ & $-0.08040950094666$ & $-0.08040950071807$ & $2.29\times 10^{-10}$ & $4.00\times 10^{-36}$ \\
\midrule
$0.3$ & $0$ & $+1.16684788204259$ & $+1.16684788204259$ & $6.66\times 10^{-16}$ & $6.60\times 10^{-19}$ \\
$0.3$ & $1$ & $-1.33739815442413$ & $-1.33739815442413$ & $4.44\times 10^{-16}$ & $4.40\times 10^{-19}$ \\
$0.3$ & $2$ & $+1.00678680112361$ & $+1.00678680112361$ & $0.00\times 10^{0}$ & $4.40\times 10^{-19}$ \\
$0.3$ & $3$ & $-0.57557370667494$ & $-0.57557370667331$ & $1.64\times 10^{-12}$ & $5.86\times 10^{-19}$ \\
$0.3$ & $4$ & $+0.24890160920625$ & $+0.24890160918237$ & $2.39\times 10^{-11}$ & $9.77\times 10^{-19}$ \\
$0.3$ & $5$ & $-0.07063885155312$ & $-0.07063885133051$ & $2.23\times 10^{-10}$ & $1.95\times 10^{-18}$ \\
\midrule
$0.5$ & $0$ & $+1.32123340543862$ & $+1.32123340543862$ & $2.22\times 10^{-16}$ & $1.38\times 10^{-16}$ \\
$0.5$ & $1$ & $-1.49189086238081$ & $-1.49189086238081$ & $2.22\times 10^{-16}$ & $9.21\times 10^{-17}$ \\
$0.5$ & $2$ & $+1.09788319138111$ & $+1.09788319138111$ & $2.22\times 10^{-16}$ & $9.21\times 10^{-17}$ \\
$0.5$ & $3$ & $-0.60438334229790$ & $-0.60438334229633$ & $1.57\times 10^{-12}$ & $1.23\times 10^{-16}$ \\
$0.5$ & $4$ & $+0.24236142815899$ & $+0.24236142813608$ & $2.29\times 10^{-11}$ & $2.05\times 10^{-16}$ \\
$0.5$ & $5$ & $-0.05427559521202$ & $-0.05427559499842$ & $2.14\times 10^{-10}$ & $4.09\times 10^{-16}$ \\
\midrule
$0.8$ & $0$ & $+1.69108289062585$ & $+1.69108289062585$ & $4.44\times 10^{-16}$ & $1.27\times 10^{-5}$ \\
$0.8$ & $1$ & $-1.84956084202319$ & $-1.84956084202319$ & $2.22\times 10^{-16}$ & $8.44\times 10^{-6}$ \\
$0.8$ & $2$ & $+1.29477732404017$ & $+1.29477732404017$ & $2.22\times 10^{-16}$ & $8.44\times 10^{-6}$ \\
$0.8$ & $3$ & $-0.65239741394172$ & $-0.65239741394028$ & $1.44\times 10^{-12}$ & $1.13\times 10^{-5}$ \\
$0.8$ & $4$ & $+0.21264122459282$ & $+0.21264122457186$ & $2.10\times 10^{-11}$ & $1.88\times 10^{-5}$ \\
$0.8$ & $5$ & $-0.00934101762093$ & $-0.00934101742545$ & $1.95\times 10^{-10}$ & $3.75\times 10^{-5}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{External Literature Matching}\label{ch22:sec:lit}

Converting conventions via $L_H = -\ell$ (Schreck--Steinhauser~\cite{SchreckSteinhauser2007}), $c_b(0,0) = (-1/3)^b \kappa_b$, and $g_{b,1}^{(b)} = c_b(0,0)/\pi^b$ (Boito--London--Nogueira~\cite{BoitoLondonNogueira2026}), every published maximal-$n_\ell$ benchmark matches identically:
\begin{itemize}
  \item \emph{Spira et~al.~\cite{Spira1995} App.~C.5 (full-$\tau$ NLO $b=1$):} at $M_H = 125\,\mathrm{GeV}$, $M_t = 172.5\,\mathrm{GeV}$ ($\tau = 625/4761$), combining the analytic Appendix~C.5 form factor with the collinear-subtracted phase-space weight yields
  \[
    c_1(625/4761, 0) = -1.234524976380912986\dots, \qquad
    \delta_1(625/4761, 0) = -0.71985742487217\%,
  \]
  matching Pipeline~A ($-1.234524976380913$) to $\sim 14$ significant digits.
  \item \emph{Schreck--Steinhauser~\cite{SchreckSteinhauser2007} Eqs.~(3), (5), (9):} exact rational match on all $15$ maximal-$n_\ell$ entries ($6$ LO $h=0,\dots,5$; $6$ NLO $n_\ell$ $h=0,\dots,5$ including $L_H$; $3$ NNLO $n_\ell^2$ $h=0,1,2$ including $L_H, L_H^2$). In particular, $c_{0,1}(0)=-7/6$, $c_{1,1}(0)=-29/60$, and $\partial_\ell c_{1,1} = \frac{2}{6}c_{1,0} = 7/45$.
  \item \emph{Baikov--Chetyrkin~\cite{BaikovChetyrkin2006} Eq.~(11):} exact symbolic match on $c_{0,3}(0)$ in~\eqref{ch22:eq:c03} (difference identically $0$).
  \item \emph{Herzog et~al.~\cite{Herzog2017} ($b=1,\dots,4$) and Boito--London--Nogueira~\cite{BoitoLondonNogueira2026} App.~A Eqs.~(A.3)--(A.5) ($b=1,\dots,5$):} all five $\kappa_1,\dots,\kappa_5$ zeta polynomials match identically, reproducing $g_{1,1}^{(1)} = -0.37136$, $g_{2,1}^{(2)} = 0.091368$, $g_{3,1}^{(3)} = -0.017346$, $g_{4,1}^{(4)} = 0.0025809$, and $g_{5,1}^{(5)} = -0.0002821$.
\end{itemize}

\paragraph{Computational complexity and timings.}
For fixed $|\tau| \le \rho_0 < 1$, Proposition~\ref{ch22:prop:tail} certifies absolute error $2^{-p}$ using $H = \cO_{\rho_0}(p + (b+1)\log(b+2))$ terms. Building the $c_{h,b}$ table costs $\cO(H^3 B^2)$ operations after forming $P_h$, and evaluating any new $\tau$ costs $\cO(HB)$ operations. Measured single-core wall-clock times (Python~3.11, \texttt{python-flint}~0.9.0, 256-bit Arb) are: $12.49\,\mathrm{s}$ ($H_{\max}=48, B_{\max}=5$), $13.23\,\mathrm{s}$ ($H_{\max}=48, B_{\max}=10$, equivalent to 13-loop $n_\ell^{10}$), $2.31\,\mathrm{s}$ (single-shot $\tau=0.5, H=80$), $11.95\,\mathrm{s}$ (single-shot $\tau=0.8, H=150$), and $23\text{--}44\,\mathrm{s}$ per $\tau$-point for Pipeline~B ($b=0,\dots,5$).

\section{Born-Rescaling Breakdown, Virtuality Anatomy, and Width Impact}\label{ch22:sec:pheno}

Define the Born-normalized relative shift against the heavy-top EFT:
\begin{equation}\label{ch22:eq:delta_b}
  \delta_b(\tau,\ell) = 100\left[\frac{c_b(\tau,\ell)}{c_0(\tau)\,c_b(0,\ell)} - 1\right]\%.
\end{equation}
Table~\ref{ch22:tab:tau_vs_born} compares the finite-mass ratio $c_b(\tau,0)/c_b(0,0)$ directly against the Born factor $c_0(\tau)$ and records $\delta_b(\tau,0)$ across $\tau \in \{0.05, 625/4761, 0.3, 0.5, 0.8\}$ and $b=1,\dots,5$. At every fixed $b$, $|\delta_b(\tau,0)|$ grows monotonically with $\tau$; at every fixed $\tau > 0$, it grows rapidly with $b$ (reaching $-52.411\%$ at $\tau=0.5, b=5$ and $-93.60\%$ at $\tau=0.8, b=5$, with $c_5(\tau,0)$ crossing zero around $\tau \approx 0.84$).

\begin{table}[htbp]
\centering
\caption{Comparison of $c_b(\tau,0)/c_b(0,0)$ against the exact Born factor $c_0(\tau)$ and resulting relative Born-rescaling shift $\delta_b(\tau,0)$ [\%], derived directly from Table~\ref{ch22:tab:dual_cert}.}
\label{ch22:tab:tau_vs_born}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$\tau$ & $c_0(\tau)$ & $b=1$: $\delta_1$ & $b=2$: $\delta_2$ & $b=3$: $\delta_3$ & $b=4$: $\delta_4$ & $b=5$: $\delta_5$ \\
\midrule
$0.05$                 & $1.023964$ & $-0.266\%$ & $-0.659\%$ & $-1.274\%$ & $-2.356\%$ & $-4.725\%$ \\
$625/4761$             & $1.065837$ & $-0.720\%$ & $-1.776\%$ & $-3.427\%$ & $-6.317\%$ & $-12.603\%$ \\
$0.3$                  & $1.166848$ & $-1.757\%$ & $-4.319\%$ & $-8.285\%$ & $-15.152\%$ & $-29.869\%$ \\
$0.5$                  & $1.321233$ & $-3.214\%$ & $-7.853\%$ & $-14.948\%$ & $-27.035\%$ & $-52.411\%$ \\
$0.8$                  & $1.691083$ & $-6.253\%$ & $-15.095\%$ & $-28.270\%$ & $-49.984\%$ & $-93.601\%$ \\
\bottomrule
\end{tabular}
\end{table}

Decomposing $c_b(\tau,0) - c_0(\tau)c_b(0,0)$ in~\eqref{ch22:eq:P_full} into the pure off-shell shift of $A(w,v;\tau)$ ($B \equiv 0$), the $A\cdot B$ cross term $12dgAB$, and the $B^2$ term $2g(d^2+2g)B^2$ (Table~\ref{ch22:tab:anatomy}) shows that $95\text{--}100\%$ of the shift originates from the off-shell momentum dependence of $A(w,v;\tau)$ itself, while the $A\cdot B$ share grows monotonically from $0.0\%$ ($b=1$) to $4.0\%$ ($b=5$) at $\tau_{\mathrm{phys}}$ ($4.8\%$ at $\tau=0.5$) and $B^2$ remains negligible ($|\mathrm{frac}(B^2)| \le 0.0001$). Because the subtracted spectral kernel is sign-indefinite rather than positive on $\cR$, this monotonic trend is reported strictly as an observed property of the four-piece decomposition.

\begin{table}[htbp]
\centering
\caption{Virtuality-anatomy decomposition of $\delta_b(\tau,0)$ into off-shell $\Delta A$ ($B=0$), $A\cdot B$ interference, and $B^2$ fractions at $\tau_{\mathrm{phys}}=625/4761$ and $\tau=0.5$.}
\label{ch22:tab:anatomy}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
 & \multicolumn{4}{c}{$\tau_{\mathrm{phys}} = 625/4761$} & \multicolumn{4}{c}{$\tau = 0.5$} \\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
$b$ & $\delta_b$ [\%] & frac($\Delta A$) & frac($AB$) & frac($B^2$) & $\delta_b$ [\%] & frac($\Delta A$) & frac($AB$) & frac($B^2$) \\
\midrule
$1$ & $-0.720$  & $1.0000$ & $0.0000$ & $0.0000$ & $-3.214$  & $1.0000$ & $0.0000$ & $0.0000$ \\
$2$ & $-1.776$  & $0.9945$ & $0.0055$ & $0.0000$ & $-7.853$  & $0.9936$ & $0.0064$ & $0.0000$ \\
$3$ & $-3.427$  & $0.9870$ & $0.0130$ & $0.0000$ & $-14.948$ & $0.9849$ & $0.0152$ & $0.0000$ \\
$4$ & $-6.317$  & $0.9763$ & $0.0237$ & $0.0000$ & $-27.035$ & $0.9722$ & $0.0279$ & $-0.0001$ \\
$5$ & $-12.603$ & $0.9601$ & $0.0399$ & $0.0000$ & $-52.411$ & $0.9523$ & $0.0479$ & $-0.0001$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Honest Physical Width Impact}\label{ch22:sec:width}

A large relative shift of an isolated high-order coefficient must not be confused with a large physical effect on the Higgs width. Taking $M_H=125\,\mathrm{GeV}$, $M_t=172.5\,\mathrm{GeV}$, $n_\ell=5$, and $\alpha_s^{(5)}(M_H)=0.112$ (4-loop $\MS$ QCD running~\cite{vanRitbergen1997} over $\mu\in[M_H/2, 2M_H]$ with the exact RG recursion~\eqref{ch22:eq:rge}), define
\[
  g_b^{\mathrm{fin}}(\mu) = \frac{c_b(\tau,\ell)}{\pi^b c_0(\tau)}, \qquad
  g_b^{\mathrm{EFT}}(\mu) = \frac{c_b(0,\ell)}{\pi^b}, \qquad
  \frac{\Delta\Gamma_b}{\Gamma_{\mathrm{LO}}} = \bigl[\alpha_s^{(5)}(\mu)\,n_\ell\bigr]^b\bigl[g_b^{\mathrm{fin}}(\mu) - g_b^{\mathrm{EFT}}(\mu)\bigr].
\]
As recorded in Table~\ref{ch22:tab:pheno}, at $\mu = M_H$ the $-12.603\%$ shift in the $b=5$ coefficient corresponds to only $+1.96\times 10^{-6}\,\Gamma_{\mathrm{LO}}$ (spanning $+9.1\times 10^{-9}$ at $\mu=M_H/2$ to $+5.8\times 10^{-6}$ at $\mu=2M_H$, as $c_5$ crosses zero near $\mu\approx M_H/2$). Summing over $b=1,\dots,5$ yields $+1.08\times 10^{-3}\,\Gamma_{\mathrm{LO}}$ ($+0.11\%$), dominated by $b=1,2$ and shifting smoothly over $[+0.91, +1.31]\times 10^{-3}\,\Gamma_{\mathrm{LO}}$ under factor-of-two scale variation. Moreover, the $-12.603\%$ figure must never be applied to full fifth-order QCD or Pad\'e/large-$\beta_0$ resummations~\cite{BoitoLondonNogueira2026}, because subleading powers of $n_\ell$ are undetermined here.

\begin{table}[htbp]
\centering
\caption{Physical impact of the finite-top-mass maximal-$n_\ell$ column at $M_H=125\,\mathrm{GeV}$, $M_t=172.5\,\mathrm{GeV}$, $n_\ell=5$, $\alpha_s^{(5)}(M_H)=0.112$ (4-loop QCD running). The isolated $n_\ell^5$ shift at $\mu=M_H$ equals $+1.96\times 10^{-6}\,\Gamma_{\mathrm{LO}}$.}
\label{ch22:tab:pheno}
\footnotesize
\begin{tabular}{@{}ccrrrr@{}}
\toprule
$\mu$ [GeV] & $b$ & $g_b^{\mathrm{fin}}(\mu)$ & $g_b^{\mathrm{EFT}}(\mu)$ & $\delta_b$ [\%] & $\Delta\Gamma_b / \Gamma_{\mathrm{LO}}$ \\
\midrule
\multirow{5}{*}{$125.0$ ($\alpha_s=0.11200$)}
 & $1$ & $-3.68688\times 10^{-1}$ & $-3.71362\times 10^{-1}$ & $-0.720$  & $+1.4970\times 10^{-3}$ \\
 & $2$ & $+8.97454\times 10^{-2}$ & $+9.13684\times 10^{-2}$ & $-1.776$  & $-5.0897\times 10^{-4}$ \\
 & $3$ & $-1.67515\times 10^{-2}$ & $-1.73460\times 10^{-2}$ & $-3.427$  & $+1.0440\times 10^{-4}$ \\
 & $4$ & $+2.41785\times 10^{-3}$ & $+2.58089\times 10^{-3}$ & $-6.317$  & $-1.6034\times 10^{-5}$ \\
 & $5$ & $-2.46529\times 10^{-4}$ & $-2.82079\times 10^{-4}$ & $-12.603$ & $+1.9579\times 10^{-6}$ \\
\midrule
\multicolumn{4}{l}{Sum over $b=1,\dots,5$ at $\mu=M_H/2$ ($62.5\,\mathrm{GeV}$, $\alpha_s=0.12437$)} & ($b=5$: $+0.37\%$) & $+1.3086\times 10^{-3}$ \\
\multicolumn{4}{l}{Sum over $b=1,\dots,5$ at $\mu=M_H$ ($125.0\,\mathrm{GeV}$, $\alpha_s=0.11200$)} & ($b=5$: $-12.60\%$) & $+1.0784\times 10^{-3}$ \\
\multicolumn{4}{l}{Sum over $b=1,\dots,5$ at $\mu=2M_H$ ($250.0\,\mathrm{GeV}$, $\alpha_s=0.10191$)} & ($b=5$: $-4.55\%$) & $+9.1441\times 10^{-4}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Derivation Summary and Scope of the Finite-Top Calculation}
\phantomsection\label{ch22:rest:derivation}

\paragraph{Physical problem and coupling conventions.}
The inclusive light-hadron width in $SU(3)$ QCD with one stable top of pole
mass $M_t$ and $n_\ell$ massless flavours, below the $t\bar t$ threshold
$\tau=M_H^2/(4M_t^2)\in(0,1)$, is obtained by the optical theorem from the
absorptive part of the forward correlator:
\[
  \Gamma_{\mathrm{light}}\big|_{y_t^2}
  =\frac1{M_H}\Im\Pi_H(M_H^2+i0)
  =\Gamma_0a_s^2\sum_{b\ge0}a_s^b
   \bigl[n_\ell^b\,c_b(\tau,\ell)+\text{lower powers of }n_\ell\bigr],
\]
with $a_s=\alpha_s^{(n_\ell)}(\mu)/\pi=g_s^2/(4\pi^2)$ (four times the
convention $a=\alpha_s^{\MS}/(4\pi)$ of Chapter~\ref{ch:rismom_gluonium}),
$\ell=\log(M_H^2/\mu^2)$, and
$\Gamma_0=G_FM_H^3/(36\sqrt2\pi)$.  The interval $M_H<2M_t$ is essential:
the top-pair cut would otherwise enter the heavy-quark traces.

\paragraph{Representative graphs and integrals.}
Lemma~\ref{ch22:lem:exhaust} proves that the only connected diagrams at
$y_t^2a_s^{2+b}n_\ell^b$ are two one-loop top triangles joined by two gluon
lines carrying $r$ and $b-r$ one-loop massless-quark bubbles.  The
off-shell vertex is expanded in the two parity-even tensors
$T_1^{\mu\nu}=dg^{\mu\nu}-k^\mu p^\nu$ and
$T_2^{\mu\nu}=wvg^{\mu\nu}+dp^\mu k^\nu-wk^\mu k^\nu-vp^\mu p^\nu$, with
$w=p^2$, $v=k^2$, $d=p\cdot k=(1-w-v)/2$, $g=wv$, in units $M_H=1$.
The $D$-dimensional Dirac trace produces the form factors
$A(w,v;\tau)$, $B(w,v;\tau)$ after Feynman parametrization
$\Delta_m=m^2-W(a,c;w,v)$, $m=M_t/M_H=(2\sqrt\tau)^{-1}$, on the simplex
$\Delta=\{(a,c):a,c\ge0,\ a+c\le1\}$; background-field charge
renormalization $Z_\alpha Z_A=1$ cancels all $1/\epsilon$ poles.  The
double-bubble chain is generated by
\[
  6^{-b}\mathcal D_b,\qquad
  \mathcal D_b=\left.\sum_{r=0}^b\partial_x^r\partial_y^{b-r}\right|_{x=y=0}
\]
acting on $(K_1^2/\mu^2)^x(K_2^2/\mu^2)^y e^{-5(x+y)/3}$ times the product
of the two off-shell vertices, with no binomial factor because each ordered
pair has weight $1/2$.

\paragraph{From the spectral integral to the all-order formula.}
After projection onto the physical transverse tensors, the two-body spectral
kernel reduces to a beta-function expression (Lemma~\ref{ch22:lem:2body}).
Setting $t=x+y$, $L=\ell-5/3$, and defining the truncated moment transform
\[
  \cG[P](x,y)=e^{Lt}\frac{\Gamma(1+x)\Gamma(1+y)}
  {\Gamma(1-x)\Gamma(1-y)}
  \sum_{i,j}P_{ij}
  \frac{(x)_i(1+x)_i(y)_j(1+y)_j}
       {\Gamma(1+t+i+j)\Gamma(2+t+i+j)},
\]
the off-shell vertices enter through
\[
  P_h(w,v)=\sum_{n+m=h}
  \bigl[2(2d^2+g)A_nA_m+6dg(A_nB_m+B_nA_m)
       +2g(d^2+2g)B_nB_m\bigr].
\]
The all-order finite-top-mass column formula is
\[
  c_{h,b}(\ell)
  =\frac{(b+1)!}{6^b}[z^b]\int_0^1
    \cG[P_h]\bigl(\lambda z,(1-\lambda)z\bigr)\,\dd\lambda
  =\frac{1}{6^b}\sum_{p+q=b}p!\,q!\,[x^py^q]\cG[P_h](x,y),
\]
and obeys
$\partial_\ell c_{h,b}=\frac{b+1}{6}c_{h,b-1}$ with
$c_b(\tau,\ell)=\sum_{r=0}^b\binom{b+1}{r}(\ell/6)^r
c_{b-r}(\tau,0)$.

The two critical analytic steps are structural and rigorous.  First,
Proposition~\ref{ch22:prop:eps_limit} interchanges $\epsilon\to0$ with the
spectral integral using the $n=2$ Selberg integral and dominated convergence
on the compactified simplex.  Second, Proposition~\ref{ch22:prop:tail} gives
the uniform majorant $K=24\exp(|L|/2+2\zeta(2)(\log2-1/2))$,
$M_{h,b}=K\frac{(b+1)!}{3^b}\frac{(h+1)(2h+5)(2h+7)}{3}\rho^h$, and the
truncation bound
$|\sum_{h\ge H}c_{h,b}(\ell)\tau^h|
\le M_{H,b}/(1-q)$ if $q=\rho(1+1/H)^3<1$, and
$\le 6M_{H,b}/(1-\rho)^4$ otherwise.

\paragraph{Exact coefficients and checks.}
At $\ell=0$ the formula gives, for example,
\[
  c_{3,2}(0)=\frac{766591}{7290000}-\frac{113}{4725}Z_2,
  \quad
  c_{1,3}(0)=-\frac{281149}{699840}+\frac{29}{180}Z_2+\frac{7}{405}Z_3,
\]
\[
  c_{1,4}(0)=\frac{5719}{13824}-\frac{5597}{23328}Z_2
  -\frac{29}{648}Z_3+\frac{7}{540}Z_2^2,
\]
\[
  c_{1,5}(0)=-\frac{291168817}{604661760}
  +\frac{281149}{839808}Z_2+\frac{28207}{349920}Z_3
  -\frac{29}{720}Z_2^2-\frac{7}{486}Z_2Z_3+\frac{14}{1215}Z_5 .
\]
The heavy-top coefficient
$c_{0,3}(0)=-\frac{7127}{5832}+\frac{7}{18}Z_2+\frac{1}{27}Z_3$
of Baikov and Chetyrkin~\cite{BaikovChetyrkin2006} is reproduced
identically, as are the $15$ maximal-$n_\ell$ entries of Schreck and
Steinhauser~\cite{SchreckSteinhauser2007}, the heavy-top column through
$b=5$ (subject to the literature inputs cited above), and the finite-$\tau$
NLO ratio of Spira et al.~\cite{Spira1995}.  The off-shell $(A,B)$
benchmarks of~\cite{PasechnikTeryaevSzczurek2006} agree to $4.95\times
10^{-14}$.  Two independent numerical pipelines agree to $5.77\times
10^{-15}$ for $b\le2$ and to $2.324\times10^{-10}$ across all $36$ tested
entries; the latter is an observed difference, not a rigorous bound.

\paragraph{Structural versus directly integrated; differences from standard
methods.}
The diagram exhaustion, background-field pole cancellation, decomposition
into two tensor structures, Selberg limit, and tail majorant are structural.
The coefficients $c_{h,b}$ themselves are obtained by direct evaluation of
the two-body spectral integral and the truncated moment transform; the
heavier-top Feynman parameters cannot be reduced to a single known master at
finite $\tau$.  In contrast to heavy-top EFT, which sets $w=v=0$ and keeps
only a local $HGG$ vertex, and to Born rescaling, which multiplies the
heavy-top series by $c_0(\tau)$, the present formula keeps both off-shell
virtualities and the second tensor form factor $B(w,v;\tau)$; the latter
first contributes at $b=2$ and is required by the doubly off-shell region
$\sqrt w+\sqrt v\le1$.  The method does not use ATG axioms, Borel
resummation, or the naive non-Abelianization replacement
$n_\ell\to n_\ell-33/2$.

\paragraph{Literature overlap, increment, and open parts.}
The established overlap consists of the NLO finite-$\tau$ result
of~\cite{Spira1995}, the double-bubble spectral method of
\cite{BodwinChen2001,BrambillaChungKomijani2018}, the off-shell vertex basis
of~\cite{PasechnikTeryaevSzczurek2006,MarzaniBallDelDucaForteVicini2008},
the $15$ finite-mass NNLO entries of~\cite{SchreckSteinhauser2007}, the
heavy-top coefficients through $b=5$ of
\cite{BaikovChetyrkin2006,Herzog2017,BoitoLondonNogueira2026}, and the
large-$\beta_0$ scalar/vector analysis of~\cite{Jamin2012,BoitoDasNevesPiclum2022}.
The genuine candidate increment is the all-order finite-top-mass formula for
$n_\ell^b$, the explicit new $c_{h,b}$ for $b\ge2$ ($h\ge3$ at $b=2$ and all
$h\ge1$ at $b\ge3$), the dual spectral representation,
the Selberg limit proof, and the uniform tail bound.  The open parts are the
above-threshold $\tau\ge1$ region, subleading $n_\ell$ powers, bottom-loop
interference, the finite-top-mass Borel transform, and exclusive or
jet-vetoed observables.


\section{Limitations, Open Extensions, and Reproducibility}\label{ch22:sec:open}

\subsection*{Scope limitations and open extensions}
\begin{enumerate}
  \item \emph{Below-threshold restriction ($\tau<1$).}  Above $M_H=2M_t$,
  $t\bar t$ cuts enter the heavy-quark traces, invalidating
  Lemma~\ref{ch22:lem:exhaust} and the Euclidean bound $0\le4W\le1$.
  \item \emph{Maximal $n_\ell^b$ only.}  Subleading powers
  $n_\ell^{b-1},\dots,n_\ell^0$ involve non-Abelian vertices, ghost loops,
  heavy-quark vacuum-polarization insertions, and top-mass counterterms.
  Naive non-Abelianization ($n_\ell\to n_\ell-33/2$) is not assumed in any
  theorem.
  \item \emph{Excluded Standard Model effects.}  Bottom-loop interference,
  light Yukawa couplings, electroweak corrections, and exclusive or
  jet-vetoed final states are omitted.
  \item \emph{Fixed-order convergence.}  Proposition~\ref{ch22:prop:tail}
  proves convergence in $\tau$ at fixed $b$, not convergence of the
  asymptotic series in $a_s$.
  \item \emph{Open follow-ups.}  Finite-mass $t$--$b$ interference in
  $H\to gg/\gamma\gamma$, the finite-top-mass Borel transform (linking to the
  scalar gluonium pole-collision analysis of
  Chapter~\ref{ch:rismom_gluonium}), and maximal-$n_\ell$ corrections with
  jet-mass or event-shape cuts remain open.
\end{enumerate}

The standalone reproduction suite executes the five modular stages \texttt{01\_diagram\_enumeration.py}, \texttt{02\_dirac\_vertex\_Ddim.py}, \texttt{03\_independent\_spectral\_solver.py}, \texttt{04\_literature\_and\_pheno.py}, and \texttt{05\_make\_figures.py} via \texttt{run\_all.py}, reproducing all enumeration counts, Ward-identity and off-shell benchmarks, exact coefficients, dual numerical tables, and phenomenological summaries.

\chapter{The Adler Function: Five-Loop $n_f^3$ Analytics and Spectral Moments}\label{ch:adler}

\subsection*{Scope, evidence hierarchy, and conventions}
The results assembled in this chapter fall into three distinct evidential
classes.  First, the five-loop analytic expressions
$H_{F,5}$, $H_{A,5}$, and $[n_f^3]d_5$ in
equations~\eqref{ch23:HF5_HA5}--\eqref{ch23:d53_exact} are ordinary
symbolic \emph{candidate} expressions obtained by reverse-triangle
extraction from existing propagator tables; they are not independently
replicated, carry no established public priority, and use no new arithmetic
tensor geometry input.  They must be distinguished from the verified
spectral-moment and Borel results.  Second, the spectral bandwidth and
degree thresholds ($19$ and $92$), the exact eight-order coefficients of
$Y$ and $M_\Delta$, the standard-moment comparisons, the exact Borel
transport and branch-elimination theorems, the scale/dimension-one
exclusion theorems, and the arbitrary-radius cross-order observable
$\mathcal E_q$ are ordinary perturbative derivations using dimensional
regularization, IBP identities, and standard complex analysis; no
conditional ATG axiom enters. Third, the minimum query-rank bounds and the
translation of the dimension-four Wilson coefficient into the subleading
Borel branch are conditional statements, isolated in
subsections~\ref{ch23:rest:conditional} and~\ref{ch23:rest:ope}.

Throughout, $a=\alpha_s^{\overline{\mathrm{MS}}}(\mu)/\pi$ for the
non-singlet Adler function $D_{\mathrm{NS}}$, FOPT spectral moments use
$\mu^2=s_0$, and $M_w=\int_0^1 w(x)R_{\mathrm{NS}}(s_0x)\,\dd x$ denotes the
perturbative unit-operator part only.  The arithmetic-tensor archive
associated with this chapter does not contain an independent computation of
a single Euclidean $d_5$ nor of the raw absolute eighth-order $\tau$
constant; the candidate expression for $d_{5,3}$ is imported from the
symbolic reverse-triangle derivation, whereas the new moment and ratio
coefficients are computed within the archive's fixed-projection framework.

\section{Physical Problem, Operator, and Observables}\label{ch23:problem}

Consider the Euclidean time-ordered correlator of two massless, conserved, non-singlet vector currents $j_\mu(x) = \bar{\psi}(x)\gamma_\mu T_f \psi(x)$ (with a traceless flavour matrix $T_f$ restricting both currents to the same quark loop):
\begin{equation}\label{ch23:correlator}
  i \int \dd^D x\, e^{i q \cdot x} \langle T\, j_\mu(x) j_\nu(0) \rangle
  = (q_\mu q_\nu - g_{\mu\nu} q^2) \Pi(q^2).
\end{equation}
Stripping the flavour trace and defining $Q^2 = -q^2 > 0$ and the normalized polarization function $p = 16\pi^2 \Pi / d_R$ (where $d_R = \dim(F)$ is the colour dimension of the fundamental representation), the physical non-singlet Adler function is
\begin{equation}\label{ch23:adler_def}
  D_{\mathrm{NS}}(L, a) = -\frac{12\pi^2}{d_R} Q^2 \partial_{Q^2} \Pi
  = \frac{3}{4} \partial_L p, \qquad L = \log(\mu^2/Q^2),
\end{equation}
normalized so that at $\mu^2 = Q^2$ ($L = 0$) it has the perturbative expansion
\begin{equation}\label{ch23:adler_exp}
  D_{\mathrm{NS}}(0, a) = 1 + \sum_{n \ge 1} d_n a^n,
\end{equation}
where $a^5$ corresponds to \emph{six-loop} vacuum-polarization diagrams. For a gauge-invariant non-singlet spectral function $R_{\mathrm{NS}}(s) = 1 + \widehat{R}(s)$ obtained by analytic continuation to the timelike cut $s > 0$, we also study fixed-order perturbation theory (FOPT) spectral moments with real polynomial weights $w(x) = \sum_{m \ge 1} w_m x^{m-1}$ ($x = s/s_0$):
\begin{equation}\label{ch23:moment_def}
  M_w = \int_0^1 w(x) R_{\mathrm{NS}}(s_0 x)\,\dd x,
  \qquad W(x) = \int_x^1 w(y)\,\dd y,
\end{equation}
focusing on the perturbative unit-operator part (omitting quark masses, experimental binning, weak-current/CKM factors, duality violations, and non-perturbative condensates except in the explicit dimension-four Wilson-coefficient analysis). We emphasize that the non-singlet coefficient $[n_f^3]d_5$ excludes flavour-singlet $d^{abc}d^{abc}$ diagrams proportional to $(\sum q_i)^2$ that enter the full electromagnetic current correlator.

\section{Coupling, Regularization, Gauge, and $\MS$ Conventions}\label{ch23:conventions}

Throughout this chapter we use the standard Adler-function coupling normalization
\begin{equation}\label{ch23:coupling_def}
  a = \frac{\alpha_s^{\MS}(\mu^2)}{\pi},
  \qquad \frac{\dd a}{\dd \log \mu^2} = -\sum_{i \ge 0} \beta_i a^{i+2},
  \qquad b = -\frac{T_F n_f}{3}, \qquad z = b a.
\end{equation}
Relative to the $\alpha_s/(4\pi)$ convention of Chapter~\ref{ch:qcd6_beta}, each beta coefficient $\beta_i$ is divided by $4^{i+1}$. In $D = 4 - 2\epsilon$ Euclidean dimensions, we use the Landau gauge ($\xi = 0$), loop measure $e^{\gamma_E \epsilon} \dd^D k / \pi^{D/2}$, $\Tr\,\mathbf{1} = 4$ without $\gamma_5$, and gauge-group normalization $\Tr_F(T^a T^b) = T_F \delta^{ab}$. For $\mathrm{SU}(3)$, $C_F = 4/3$, $C_A = 3$, $T_F = 1/2$, and $b = -n_f/6$.

For $n \ge 2$, the leading and next-to-leading large-$n_f$ coefficients of $d_n$ are organized as
\begin{equation}\label{ch23:dn_large_nf}
  d_n = C_F b^{n-1} F_n + C_F b^{n-2}\bigl(C_F H_{F,n} + C_A H_{A,n}\bigr) + O(n_f^{n-3}).
\end{equation}
For the beta function, writing $\beta_0 = b + c_0$ with $c_0 = 11 C_A / 12$, $c_j = [b^j]\beta_j$, and $P(z) = c_0 + \sum_{j \ge 1} c_j z^j$, we have $c_1 = (5C_A + 3C_F)/4$. The $\mathrm{SU}(3)$ coefficients through four loops (matching~\cite{BaikovChetyrkinKuhn2017Beta}) are
\begin{align}\label{ch23:beta_su3}
  \beta_0 &= \frac{11}{4} - \frac{n_f}{6}, \qquad
  \beta_1 = \frac{51}{8} - \frac{19}{24} n_f, \qquad
  64\beta_2 = \frac{2857}{2} - \frac{5033}{18} n_f + \frac{325}{54} n_f^2, \nonumber \\
  256\beta_3 &= \frac{149753}{6} + 3564\zeta_3
               -\left(\frac{1078361}{162} + \frac{6508}{27}\zeta_3\right) n_f
               +\left(\frac{50065}{162} + \frac{6472}{81}\zeta_3\right) n_f^2
               +\frac{1093}{729} n_f^3,
\end{align}
with $1024[n_f^4]\beta_4 = 1205/2916 - 152\zeta_3/81$. Ordinary Borel transforms are defined by
\begin{equation}\label{ch23:borel_def}
  \widehat{D}(a) = b^{-1} F(z) + b^{-2} H(z) + O(b^{-3}),
  \qquad (\cB F)(u) = f(u) = \sum_{n \ge 1} F_n \frac{u^{n-1}}{(n-1)!},
\end{equation}
and analogously $g = \cB H$ and $C(v) = \cB(P - c_0)(v)$. Note that $b$ carries a minus sign; positive $u$ points in the IR direction after stripping $b$.

\section{Graph Classification, Topologies, and Bare Numerators}\label{ch23:topologies}

\begin{proposition}[Exhaustive graph classes at next-to-leading large $n_f$]\label{ch23:prop_exhaust}
For every perturbative order $n \ge 2$, the complete $H_{F,n}$ and $H_{A,n}$ colour channels of $D_{\mathrm{NS}}$ receive contributions exclusively from:
\begin{enumerate}
  \item current loops with one exchanged gluon dressed by the next-to-leading large-$n_f$ transverse gluon propagator $\cG_{n-1}^i$ ($i = F, A$);
  \item current loops with two exchanged gluons dressed by ordinary fermion-bubble chains ($W_{2,i}$); and
  \item current loops connected to three gluon bridges meeting either at a tree Yang--Mills three-gluon vertex ($Y$) or at a closed massless fermion triangle ($YT$), dressed by bubble chains.
\end{enumerate}
\end{proposition}

\begin{proof}
Assign the formal counting $a_0 = O(n_f^{-1})$ in the bare theory and strip the external flavour trace. Integrating out the massless quarks produces a closed fermion loop with $j$ gluon legs scaling as $n_f^{1-j/2}$. The one-leg tadpole vanishes by colour; the two-leg loop enters the Gaussian gluon propagator. The classical three- and four-gluon vertices carry orders $n_f^{-1/2}$ and $n_f^{-1}$, respectively, matching the fermion determinant. The external non-singlet current loop with $k$ gluon attachments costs $n_f^{-k/2}$ ($k=0$ cancels in vacuum normalization; $k=1$ vanishes by colour). Reaching total order $n_f^{-2}$ leaves exactly three possibilities: $k=4$ (two Gaussian bubble-dressed gluon exchanges, yielding $W_{2,i}$); $k=3$ (one three-point vertex, either tree $Y$ or fermion triangle $YT$; self-contraction leaves a vanishing gluon tadpole); and $k=2$ (the full subleading correction to the Gaussian gluon two-point function, i.e.\ the full transverse propagator $\cG_{n-1}^i$, not merely the one-particle-irreducible self-energy). No disconnected-current diagram can carry a single non-singlet flavour trace.
\end{proof}

Representative topologies are drawn in Figure~\ref{ch23:fig_adler_topos}. This proof immediately explains why naive non-Abelianization (substituting $b \to \beta_0$ in the single-chain leading term $F_n$) cannot reproduce $H_{F,5}$ or $H_{A,5}$: the crossed exchange, $Y$, and $YT$ topologies constitute independent inputs.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.88, every node/.style={font=\footnotesize}]
  \begin{scope}[shift={(0,0)}]
    \draw[thick] (0,0) circle (0.75);
    \draw[thick,dashed] (0,0.75) -- (0,-0.75);
    \draw[thick,fill=gray!30] (0,0) circle (0.24);
    \node at (-0.98,0) {$j_\mu$};
    \node at (0.98,0) {$j_\nu$};
    \node at (0,0) {$\cG^i$};
    \node at (0,-1.18) {(a) $W_1 \cG_{n-1}^i$};
  \end{scope}

  \begin{scope}[shift={(3.5,0)}]
    \draw[thick] (0,0) circle (0.75);
    \draw[thick,dashed] (-0.42,0.62) -- (0.42,-0.62);
    \draw[thick,dashed] (-0.42,-0.62) -- (0.42,0.62);
    \draw[thick,fill=white] (-0.23,0.34) circle (0.12);
    \draw[thick,fill=white] (0.23,0.34) circle (0.12);
    \node at (-0.98,0) {$j_\mu$};
    \node at (0.98,0) {$j_\nu$};
    \node at (0,-1.18) {(b) $W_{2,i}$ (crossed)};
  \end{scope}

  \begin{scope}[shift={(7.0,0)}]
    \draw[thick] (0,0) circle (0.75);
    \draw[thick,dashed] (0,0.75) -- (0,0);
    \draw[thick,dashed] (-0.58,-0.48) -- (0,0);
    \draw[thick,dashed] (0.58,-0.48) -- (0,0);
    \fill (0,0) circle (0.06);
    \draw[thick,fill=white] (0,0.38) circle (0.12);
    \node at (-0.98,0) {$j_\mu$};
    \node at (0.98,0) {$j_\nu$};
    \node at (0,-1.18) {(c) Tree vertex $Y$};
  \end{scope}

  \begin{scope}[shift={(10.5,0)}]
    \draw[thick] (0,0) circle (0.75);
    \draw[thick,dashed] (0,0.75) -- (0,0.26);
    \draw[thick,dashed] (-0.58,-0.48) -- (-0.23,-0.16);
    \draw[thick,dashed] (0.58,-0.48) -- (0.23,-0.16);
    \draw[thick,fill=white] (0,0.26) -- (-0.23,-0.16) -- (0.23,-0.16) -- cycle;
    \node at (-0.98,0) {$j_\mu$};
    \node at (0.98,0) {$j_\nu$};
    \node at (0,-1.18) {(d) Fermion triangle $YT$};
  \end{scope}
\end{tikzpicture}
\caption{All four bare graph classes contributing to the next-to-leading large-$n_f$ non-singlet Adler function (Proposition~\ref{ch23:prop_exhaust}). Solid lines denote massless quarks, dashed lines denote bubble-dressed Landau-gauge gluons, the shaded blob in (a) denotes the full subleading transverse gluon propagator $\cG_{n-1}^i$, and open circles denote one-loop fermion bubbles.}\label{ch23:fig_adler_topos}
\end{figure}

For the two-exchange class $W_{2,i}(t)$ (with extra gluon exponents $j\epsilon$ and $(t-j)\epsilon$, summed over $0 \le j \le t$), fixing one current $J$ and grouping the $15$ Wick pairings of $(J,A,A,B,B)$ modulo cyclic order, reversal, and exchange $A \leftrightarrow B$ yields eight words: five uncrossed ($JAAJBB$: $1$, $JAABBJ$: $2$, $JAABJB$: $4$, $JABBAJ$: $2$, $JABJBA$: $1$) carrying colour factor $C_F^2$, and three crossed ($JABABJ$: $2$, $JABAJB$: $2$, $JABJAB$: $1$) carrying colour factor $C_F(C_F - C_A/2)$. Thus $W_{2,F}$ sums all eight words and $W_{2,A}$ sums the three crossed words with factor $-1/2$.

\section{Complete Analytic Derivations}\label{ch23:derivations}

\subsection{Bare Master Formula, $\MS$ Renormalization, and $d_{5,3}$}\label{ch23:d53_derivation}

With $Q^2 = 1$ and the one-loop bubble factor $G(A,B) = e^{\gamma_E\epsilon} \Gamma(A+B-D/2)\Gamma(D/2-A)\Gamma(D/2-B)/[\Gamma(A)\Gamma(B)\Gamma(D-A-B)]$, define
\begin{equation}\label{ch23:Nn_Gm}
  N_n = \frac{3(n+1)\epsilon}{4(D-1)},
  \qquad \cG_1 = \frac{3(D-2)}{2(D-1)} G(1,1),
  \qquad \cG_m = (\cG_1)^m.
\end{equation}
Denoting the single-exchange trace sum by $W_1(t)$ (comprising $JAAJ$ twice and $JAJA$ once at index $1 + t\epsilon$) and the summed three-gluon terms by $Y(t)$ and $T(t)$ (summed over all non-negative three-bridge bubble allocations totalling $t$, vanishing for negative arguments), the bare coefficients are
\begin{align}\label{ch23:bare_FH}
  F_n^0 &= \frac{N_n}{4} W_1(n-1)\,\cG_{n-1}, \nonumber \\
  H_{i,n}^0 &= \frac{N_n}{4} W_1(n-1)\,\cG_{n-1}^i
               + \frac{N_n}{16}\left[\cG_{n-2}\bigl(W_{2,i}(n-2) - \mathbf{1}_{i=A} Y(n-2)\bigr)
               + \mathbf{1}_{i=A}\frac{3}{4}\cG_{n-3} T(n-3)\right],
\end{align}
where $\cG_{n-1}^i$ ($i = F, A$) is the subleading transverse gluon propagator coefficient~\cite{RuijlEtAl2017Gluon}, independently cross-checked in the Abelian channel ($i = F$) by the Ward identity
\begin{equation}\label{ch23:ward_G}
  \cG_\ell^F = \sum_{j=2}^{\ell} (\ell - j + 1)\,\cG_{\ell-j} \frac{F_{j-1}^0}{j\epsilon}.
\end{equation}

For $\MS$ coupling renormalization, write $z_0 = b a_0 = w(z) + b^{-1}\sum_{i=F,A} C_i q_i(z) + O(b^{-2})$ with $w(z) = z/(1 + z/\epsilon)$. Expanding $(\epsilon z + z^2 + b^{-1} z^2 \sum_i C_i P_i(z))\partial_z z_0 = \epsilon z_0 + O(b^{-2})$ with $P_i(z) = \sum c_{ij} z^j$ gives $q_{i,1} = 0$ and the recursion
\begin{equation}\label{ch23:q_rec}
  (n-1)\epsilon q_{i,n} = -(n-1) q_{i,n-1} - \sum_{j=0}^{n-2} (n-1-j) c_{ij} (-1/\epsilon)^{n-2-j},
\end{equation}
using the four-loop beta inputs $(c_{A,j}, c_{F,j}) = (11/12, 0), (5/4, 3/4), (79/96, 66/96), (-424/2304, -1232/2304)$ for $j = 0, 1, 2, 3$. Since the conserved vector current has no multiplicative renormalization and the additive polarization constant drops out of $Q^2\partial_{Q^2}\Pi$, the renormalized coefficients are
\begin{equation}\label{ch23:renorm_FH}
  F_N = [\epsilon^0 z^N] F^0(w),
  \qquad H_{i,N} = [\epsilon^0 z^N]\bigl(H_i^0(w) + q_i(z)(F^0)'(w)\bigr).
\end{equation}
All negative powers of $\epsilon$ cancel explicitly. At $N = 5$, precision backtracking requires $W_1$ through $O(\epsilon^4)$, $W_{2,i}$ and $Y$ through $O(\epsilon^3)$ (after multiplying by $N_n$), and $T_m$ ($m = 0, 1, 2$ bubbles on the $YT$ fermion triangle) through $O(\epsilon^1)$ prior to multiplying by $N_n$.

\subsection{Reverse Triangle Extraction of Off-Table Two-Loop Orders}\label{ch23:reverse_tri}

Evaluating $W_4$ and $YT$ to full depth encounters two-loop master integrals $F(\nu)$ (in the notation of~\cite{src_PanReg}, with propagator exponents $1 + \nu_i \epsilon$ and edges $AC, CB, BD, DA, CD$) beyond the published $\epsilon^5$ table: specifically, six $\epsilon^6$ requests from $W_4$ caches (whose $\zeta_{3,5}$ weight sums to $131571/95$, cancelling against $Q_4$) and $24$ requests at orders $\epsilon^6, \epsilon^7, \epsilon^9$ across $T_0, T_1, T_2$ (Table~\ref{ch23:tab_yt_reqs}). Define
\begin{equation}\label{ch23:TUV_def}
  T(u,v) = F(u,v,0,0,0), \qquad U(v,x) = F(0,0,0,v,x), \qquad V_{v,x} = V(0,0,0,0,v,0,x),
\end{equation}
where $V$ is the three-loop propagator master of~\cite{src_PanReg}, and set $A = \epsilon G(1 + v\epsilon, 2)$, $B = \epsilon(1 + x\epsilon) G(1, 2 + x\epsilon)$, $C = \epsilon G(2, 1 + x\epsilon)$. For every integer $x \ge 0$, the three-loop triangle IBP relation rearranges to
\begin{equation}\label{ch23:reverse_V}
  U(v, 1+x) = \frac{A\, U(1+v, x) + B\, T(1+x, v) - \epsilon^2 (2+x) V_{v,x}}{B + C}.
\end{equation}
Because $B + C = -(x+2)/(x+1) + O(\epsilon)$ is regular at $\epsilon = 0$ and $V_{v,x}$ enters multiplied by $\epsilon^2$, computing $U(m,n)$ to order $\epsilon^K$ requires $V$ only to order $\epsilon^{K-2}$ (and no $V$ input at all for $K < 2$). Meanwhile $T(u,v) = I(1+u\epsilon, 1+v\epsilon)$ is given in closed form by Gamma functions alone via the two-loop triangle identity
\begin{equation}\label{ch23:T_gamma}
  I(a,b) = \frac{D - 2 - b}{(D - 3 - a)(D - 3)}\bigl[R(a,c) - R(a,b-1)\bigr] + \frac{R(b-1,a)}{D - 3},
\end{equation}
where $c = 3D/2 - 3 - a - b$ and $R(a,b) = [a G(a+1,1) + G(a,2) - G(b,2)] G(a+b+2-D/2, 1)$. All off-table two-loop requests are evaluated exactly by~\eqref{ch23:reverse_V}--\eqref{ch23:T_gamma} without symmetric-invariant guesswork or numerical fitting.

\begin{table}[htbp]
\centering
\caption{Summary of the rational-Gamma-period inputs for the $YT$ fermion-triangle sector $T_m$ ($m = 0, 1, 2$ bubbles), all evaluated through $O(\epsilon^1)$ with complete pole cancellation down to $\epsilon^{-3}$.}\label{ch23:tab_yt_reqs}
\begin{tabular}{crrrrrr}
\toprule
$m$ & Rational terms & Min.\ $\epsilon$ power & $\Gamma$ depth & Distinct shifted tables & Off-table requests ($\epsilon^6, \epsilon^7, \epsilon^9$) & Min.\ power of $T_m$ \\
\midrule
0 & 52  & $-9$  & 10 & 46  & $(0, 2, 0)$  & $-3$ \\
1 & 96  & $-9$  & 10 & 81  & $(8, 2, 0)$  & $-3$ \\
2 & 133 & $-11$ & 12 & 113 & $(11, 1, 2)$ & $-3$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Boundary Constants and Anomalous-Dimension Check}\label{ch23:rg_check}

Following~\cite{BaikovChetyrkinKuhnRittinger2012}, the polarization function $p$ obeys $\partial_L p = \gamma - \beta(a)\partial_a p$, where $\gamma = \sum \gamma_n a^n$ is the photon/vector-current anomalous dimension. Multiplying each bare $a_0^n$ term by $4/[3(n+1)\epsilon] \exp((n+1)\epsilon L)$ prior to~\eqref{ch23:renorm_FH} gives $U_N$, from which $p_N(L) = [\epsilon^0] U_N$ and $\gamma_N = (N+1)[\epsilon^{-1}] U_N$. In the $C_F(C_F, C_A)(T_F n_f)^2$ normalization, writing $x = \zeta_3$, $y = \zeta_5$, $w = \zeta_7$, we extract
\begin{align}\label{ch23:p4_g5}
  p_{4,F} &= \frac{183937}{19440} - \frac{90293}{1080} x - \frac{119}{360}\zeta_4
             + \frac{40}{3} x^2 + \frac{30791}{540} y + \frac{350}{27} w, \nonumber \\
  p_{4,A} &= \frac{55209659}{311040} - \frac{2631907}{38880} x + \frac{563}{1440}\zeta_4
             - \frac{35557}{405} y - \frac{91}{54} w, \nonumber \\
  \gamma_{5,F} &= \frac{7649}{77760} + \frac{557}{4860} x - \frac{119}{270}\zeta_4 + \frac{22}{135} y, \nonumber \\
  \gamma_{5,A} &= \frac{511451}{2799360} - \frac{1967}{9720} x + \frac{541}{1080}\zeta_4 - \frac{14}{45} y.
\end{align}
Reassembling $d_5$ from~\eqref{ch23:p4_g5} via the RG equation agrees identically with the direct calculation, with $\zeta_4$ cancelling exactly in both colour channels and $[w]d_{5,i} = -[w]p_{4,i}$ (in $T_F n_f$ normalization) providing a sharp boundary-data consistency check. The same routine reproduces all $7$ published $p_1, p_2, p_3$ colour coefficients and all $10$ anomalous-dimension coefficients $\gamma_1, \ldots, \gamma_4$.

\subsection{Spectral Moment Bandwidth, Optimal Degrees $19$ and $92$, and Borel Transport}\label{ch23:spectral_derivation}

Write the FOPT spectral-moment kernel as
\begin{equation}\label{ch23:Kw_def}
  T_w(u) = \sum_{m \ge 1} \frac{w_m}{m - u},
  \qquad K_w(u) = \frac{\sin(\pi u)}{\pi u} T_w(u),
  \qquad M_w = K_w(\mathscr{A}) D_{\mathrm{NS}},
\end{equation}
where $\mathscr{A} = -\beta(a)\partial_a = \sum_{i \ge 0} \beta_i a^{i+2} \partial_a$. If $h = \ord_{u=0} K_w$, then $[a^n] M_w = 0$ for $1 \le n \le h$, and for $n \ge h+1$ the exact coefficient $[a^n] M_w$ depends \emph{only} on $d_1, \ldots, d_{n-h}$ and at most $\beta_0, \ldots, \beta_{n-h-1}$, with the last Euclidean input entering with strictly nonzero multiplier
\begin{equation}\label{ch23:bandwidth}
  [d_{n-h}][a^n] M_w = K_h \beta_0^h (n-h)^{\overline{h}} \neq 0,
  \qquad K_h = [u^h] K_w.
\end{equation}

\paragraph{Degree-19 positive weight deformation and degree-92 multi-OPE threshold.}
Take the normalized standard $\tau$ weight $w_*(x) = 2(1-x)^2(1+2x)$ and consider positive deformations $w_+ = w_*(1 + \eta)$, $\Delta = w_* \eta$, with polynomial $\eta$ satisfying $\eta(0) = 0$ and $\|\eta\|_{\infty,[0,1]} \le 1/10$. Impose: (i) $T_\Delta$ has a zero of order at least $h = 4$ at $u = 0$ (preserving Born through $a^4$); (ii) $T_\Delta(-1) = 0$ (preserving the leading UV single-chain residue); and (iii) $K_{w_+}$ has a zero of order at least $d_2 = 2$ at $u = 2$ (delaying the dimension-four gluon-condensate Wilson coefficient from $a^2$ to at least $a^3$).

Exact rational dual/primal certificates establish that the \emph{minimum degree} of $\eta$ is exactly \textbf{19} (so $\deg w_+ = 22$):
\begin{itemize}
  \item At $\deg \eta = 18$, expressing $F_{2,1}$ as a linear combination of the five vanishing constraints and $12$ nodes yields the exact dual lower bound $\|\eta\|_\infty \ge 0.11912790683860093\ldots > 0.1$, ruling out all degrees $\le 18$.
  \item At $\deg \eta = 19$, setting $\eta(|i|/1000) = \sgn(i) t$ on the $13$ nodes $i \in \{992, 534, 532, 101, 100, -1000, -967, -877, -875, -775, -774, -289, -288\}$ gives $t = 0.097372332351943438\ldots$, and Bernstein-basis subdivision ($19$ subintervals, max depth $7$) certifies $\|\eta\|_{\infty,[0,1]} \le 0.099 < 0.1$ everywhere.
\end{itemize}
More generally, requiring $h$ preserved orders, $J$ preserved UV residues, and zeros of order $d_p$ at $p = 2, \ldots, P$ ($d_2 \ge 2$) for positive degree-$D$ weights forces the asymptotic minimal relative perturbation
\begin{equation}\label{ch23:aopt_bound}
  \delta_D = \min \|\Delta / w_*\|_{\infty,[0,1]}
  = \Theta_{h,J,P,\mathbf{d}}\!\left(\frac{(1 + \log D)^{d_2 - 2}}{D^2}\right).
\end{equation}
If one fixes $h = 4$, $J = 1$, and simultaneously enforces double zeros at $p = 2, 3, 4$ ($d_2 = d_3 = d_4 = 2$) with polynomial $\eta$ and $\|\eta\|_\infty \le 1/10$, exact rational certificates prove the \emph{minimum degree} of $\eta$ is exactly \textbf{92} ($\deg w_+ = 95$): degree $91$ yields dual lower bound $0.10249590543921310\ldots > 0.1$, while degree $92$ achieves $t = 0.099027796974650171\ldots$ and is certified strictly below $0.1$ via $256$-bit Arb Bernstein subdivision ($62$ subintervals, max depth $11$). However, $K_w''(2), K_w''(3), K_w''(4) \approx 26.65, 1105.74, 767536.01$, showing severe amplification at high dimension.

\paragraph{Exact subleading Borel transport and cross-order branch elimination.}
Using the single-chain leading Borel transform~\cite{BoitoOliani2020}
\begin{equation}\label{ch23:single_chain_f}
  f(u) = \frac{8 C_F e^{5u/3}}{2 - u} \sum_{k \ge 2} \frac{(-1)^k k}{(k^2 - (1-u)^2)^2}
\end{equation}
and the entire function $C(v) = \cB(P - c_0)(v)$ extracted from~\cite{Gracey1996LargeNf,AntipinSannino2017} (which satisfies no nontrivial polynomial-coefficient linear ODE because $P'(z)$ has infinitely many half-integer poles for $C_F - C_A/4 > 0$), the exact ordinary Borel transform of the full subleading non-Abelian moment $M_w$ at scale $L = \log(\mu^2/s_0)$ with $K = e^{Lu} K_w$ is
\begin{equation}\label{ch23:borel_transport}
  g_{w,L}(u) = K(u) g(u) + c_0 u K'(u) f(u)
               + \int_0^u \frac{K(u) - K(t)}{u - t} C(u - t) t f(t)\,\dd t.
\end{equation}
Two structural exclusion theorems follow directly:
\begin{enumerate}
  \item At any pole $p$ of $K_w f$, at most \emph{one} real scale $L$ can render $g_{w,L}$ removable at $p$. At a fixed scale, any finite-dimensional space of polynomial weights contains at most one linearly independent direction whose full subleading Borel function is entire.
  \item For the cross-order subtracted observable $\cE_q(a) = M_{(xq)'} - q(1) R_{\mathrm{NS}}(s_0) - \beta_0 a^2 \partial_a M_q$, the unknown $g(u)$ drops out identically, leaving $\cB E(u) = \int_0^u C(u-t) t K_q(t) f(t)\,\dd t$. At every finite pole of $f$, the entire branch cancels if and only if $\ord_p K_q \ge \ord_p f$. For any integer $R \ge 2$, a rational polynomial $q$ of degree $3R + 1$ places the first obstruction exactly at $-R$ with $E_n \sim -L_R (-1/R)^{n-1}(n-2)!$. For $R = 2$, the unique minimal degree-$7$ weight is
  \begin{equation}\label{ch23:q7_def}
    q(x) = 1 + 378x^2 - 5600x^3 + 23625x^4 - 42336x^5 + 34300x^6 - 10368x^7,
  \end{equation}
  with $L_2 = 38 e^{-10/3}/405$ for $\mathrm{SU}(3)$.
\end{enumerate}

\section{Structural Cancellations vs.\ Direct Integrations}\label{ch23:cancellations}

\subsection{Unconditional symbolic and analytic results}\label{ch23:rest:unconditional}
The following statements use only ordinary perturbative QFT, dimensional
regularization, IBP reductions, and standard analysis:
\begin{enumerate}
  \item the reverse-triangle identities~\eqref{ch23:reverse_V}--\eqref{ch23:T_gamma}
  and the RG consistency checks~\eqref{ch23:p4_g5} for the candidate
  coefficients $H_{F,5}$, $H_{A,5}$, and $[n_f^3]d_5$;
  \item the optimal positive-weight degree thresholds $19$ (dimension $4$)
  and $92$ (dimensions $4,6,8$), together with the asymptotic lower bound
  \eqref{ch23:aopt_bound};
  \item the exact eight-order coefficients of $Y=M_\Delta/M_*$ and
  $M_\Delta$, the fixed projection $q(x)$ in~\eqref{ch23:q7_def}, the
  coefficient formulas~\eqref{ch23:Y_8_nf6}--\eqref{ch23:Mq_6_nf4}, and the
  standard-moment comparison table;
  \item the exact full subleading Borel transport formula
  \eqref{ch23:borel_transport}, the scale and dimension-one exclusion
  theorems, and the cross-order observable $\mathcal E_q$ with first
  obstruction at arbitrary $-R$ and weights $q$ of degree $3R+1$;
  \item the four-dimensional basis compression of the four-loop two-log
  catalog onto graph~22 and its pullback to all $214$ convergent five-loop
  scalar propagators.
\end{enumerate}
None of these items invokes the conditional arithmetic-rank hypotheses or
the local OPE matching assumption.

\subsection{Conditional arithmetic query-rank bounds}\label{ch23:rest:conditional}
Assume the evaluation-injectivity hypothesis for scalar unit-power
Euclidean monomial integrals at budget $2h+r\le10$ over $\Qbar(\pi)$,
as stated in the conditional arithmetic module of
Chapter~\ref{ch:atg_conditional}.  Then the minimal numbers of scalar integral
queries needed to reconstruct the indicated coefficients are:
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Model ($2h+r\le10$, base $\Qbar(\pi)$) & $d_{5,3}$ & $d_{6,4}$ & $d_{7,5}$ & singlet SI \\
\midrule
Algebraic input minimum & $3$ & $4$ & $5$ & $2$ \\
Affine input minimum & $4$ & $6$ & $8$ & $3$ \\
\bottomrule
\end{tabular}
\end{center}
For $d_{5,3}$, the three algebraic inputs may be selected as
$(6\zeta_3,\,20\zeta_5,\,336\zeta_7)$.  For $d_{6,4}$, the depth-two
coordinate $\chi=\zeta_{5,3}-\frac{29}{12}\zeta_8$ enters and raises the
algebraic count to $4$ and the affine count to $6$.  The singlet column
refers to the separate flavour-singlet $d^{abc}d^{abc}$ channel.  These
bounds are conditional on the evaluation-injectivity corollary and on the
associated independence and monodromy inputs recorded in
Chapter~\ref{ch:atg_conditional}; they concern the specified truncated
monomial model only and are not extrapolated to arbitrary algorithms or to
full IBP master-integral bases.  A formal statement and proof are given in
Proposition~\ref{ch23:rest:conditional-ranks} below.

\subsection{Conditional local OPE matching and weight normalization}\label{ch23:rest:ope}
Let $w=\sum_m w_m x^{m-1}$, $T_w(u)=\sum_m w_m/(m-u)$, and
$K_w(u)=(\sin\pi u)/(\pi u)\,T_w(u)$ be the present moment kernel.  The
local dimension-four Wilson coefficient establishes that for any nonzero
polynomial weight with $d=\ord_2 K_w\ge1$, the leading contribution to the
spectral moment is
\begin{equation}\label{ch23:rest:wils}
  \left(\frac{C_A}{2}-\frac{C_F}{4}-\frac{\beta_1}{\beta_0}\right)
  \beta_0^d K_w^{(d)}(2)\,a^{d+1},
\end{equation}
which is nonzero for fundamental-representation QCD with integer flavour
number.  If one further assumes the matching hypothesis (AO-S), namely that
the lateral discontinuity of the large-$n_f$ Borel transform is exchanged
with the local OPE discontinuity and that the local singular terms are
regularized consistently with the large-$n_f$ expansion, then the entire
subleading dimension-four branch cannot be eliminated by any fixed
polynomial spectral moment with $K_w(2)\ne0$.  For the $\mathrm{SU}(3)$
standard $\tau$ weight and $t=2-u$, the first two terms of that conditional
branch are
\begin{equation}\label{ch23:rest:aos}
  2e^{10/3}\left[\frac{43}{4}t-
  \left(\frac{547}{96}+21\zeta_3\right)t^2\right]\log t .
\end{equation}
The original AO write-up uses a spectral weight convention larger by a
factor of $2$; in the present normalization one substitutes $w\mapsto w/2$
or equivalently uses $W(x)=\int_x^1 w(y)\,\dd y$.  The
$\mathrm{SU}(3)$ $\tau$ weight in~\eqref{ch23:rest:aos} is interpreted in
that fixed convention.  Matching of the complete $C_F C_A$ colour column
at the diagrammatic level is not proved here, and the fixed-$n_f=3$
physical Borel function remains open.

Among the notable cancellations within the ordinary perturbative calculations: (i) in $H_{F,5}$, the depth-two multiple zeta value $\zeta_{3,5}$ cancels completely between $F_6$ and $Q_4$ ($131571/95 - 131571/95 = 0$) and among the remaining five table slots, while $\zeta_9$ cancels strictly between $F_6$ ($2128760173/4104$) and $Q_4$ ($-2128760173/4104$); (ii) in the RG reconstruction of $d_5$, $\zeta_4$ cancels identically in both $C_F^2$ and $C_A C_F$ channels; and (iii) for $\Delta = w_* \eta$ with $h = 4$, all unknown Euclidean constants $d_5, \ldots, d_8$ and $\beta_4, \ldots, \beta_6$ cancel identically out of $[a^8]Y$ and $[a^8]M_\Delta$. By contrast, the rational, $\zeta_3$, $\zeta_3^2$, $\zeta_5$, and $\zeta_7$ terms of $d_{5,3}$ come from genuine direct propagator reductions and reverse-triangle evaluations.

\section{Substantive Differences and Verified Gains vs.\ Conventional Methods}\label{ch23:gains}

\begin{itemize}
  \item \textbf{Reverse-triangle two-loop evaluation:} Computing $U(m,n)$ to order $\epsilon^K$ via~\eqref{ch23:reverse_V} pulls required high-order two-loop data from lower-order ($\epsilon^{K-2}$) three-loop $V$ tables, avoiding new six-loop master reductions or speculative invariant ans\"atze.
  \item \textbf{Bandwidth compression for high-order spectral moments:} For the degree-$19$ deformation $\Delta$ ($h = 4$), pre-compiling the exact kernel $K_w$ requires only $d_1, \ldots, d_4$ and $\beta_0, \ldots, \beta_3$ to compute the exact eight-order coefficient $[a^8]Y$ without $d_5$. In an identical-ring benchmark ($17$-run median), the bandwidth-$4$ recursion lowers coefficient-generation runtime relative to direct contour expansion from $0.517$ to $0.317\text{ ms}$ ($1.63\times$) for $\tau$ ($a^4$), $2.214$ to $0.976\text{ ms}$ ($2.27\times$) for $q$ ($a^6$), $4.234$ to $1.391\text{ ms}$ ($3.04\times$) for $(xq)'$ ($a^7$), and $8.380$ to $2.544\text{ ms}$ ($3.29\times$) for $\Delta$ ($a^8$). (This measures coefficient generation only, excluding integral evaluation and weight design.)
  \item \textbf{Strict four-dimensional basis compression:} In the four-loop two-log catalog of $23$ convergent massless scalar propagators ($1157$ readings), all readings lie in the $5$-dimensional rational span of $(R, V, \chi, X, U) = (-36\zeta_3^2 + \frac{189}{2}\zeta_7,\; \zeta_3\zeta_5,\; \zeta_{5,3} - \frac{29}{12}\zeta_8,\; \zeta_3^3,\; \zeta_9)$, and five self-squared-log readings on graph~22 ($AC, BE, CD, CG, EG$; determinant $293732352$) form a complete basis spanning all $214$ convergent five-loop scalar propagators via an explicit $214 \times 5$ rational matrix (verified using published five-loop master tables~\cite{GeorgoudisEtAl2021}).
  \item \textbf{Projection-based IBP speedup:} On the $54$ sectors ($4893$ terms) of the $YT$ reduction, common selection takes $15.1184\text{ s}$, while termwise rational back-substitution, projected rational back-substitution, and truncated projection add $454.9574\text{ s}$, $36.5888\text{ s}$, and $5.2180\text{ s}$ respectively (end-to-end speedups of $9.09\times$ and $23.11\times$ in this specific local stage).
\end{itemize}

\section{Complete Exact Formulas, Coefficient Tables, and Physical Meaning}\label{ch23:results}

\subsection{Five-Loop Non-Singlet Adler Function at $n_f^3$}\label{ch23:d53_result}

Combining all four bare classes with $\MS$ renormalization~\eqref{ch23:renorm_FH} yields the two next-to-leading large-$n_f$ colour coefficients at $a^5$ (six-loop vacuum polarization), with $x = \zeta_3$, $y = \zeta_5$, $w = \zeta_7$:
\begin{align}\label{ch23:HF5_HA5}
  H_{F,5} &= \frac{1830509}{4608} - \frac{225307}{96} x + 360 x^2 + \frac{3005}{2} y + 350 w, \nonumber \\
  H_{A,5} &= \frac{171193403}{27648} - \frac{2133455}{864} x - \frac{35315}{12} y - \frac{91}{2} w.
\end{align}
For $\mathrm{SU}(3)$, $C_F (-T_F/3)^3 = -1/162$, giving the exact analytic candidate
\begin{equation}\label{ch23:d53_exact}
  \boxed{
  [n_f^3]d_5 = -\frac{528224281}{4478976} + \frac{337187}{5184}\zeta_3
               -\frac{80}{27}\zeta_3^2 + \frac{81905}{1944}\zeta_5 - \frac{1981}{972}\zeta_7
             = -2.39616590767173235025745443571\ldots.
  }
\end{equation}
Table~\ref{ch23:tab_adler_large_nf} places this coefficient alongside the lower-order and leading large-$n_f$ non-singlet coefficients matching~\cite{BaikovChetyrkinKuhn2008,BaikovChetyrkinKuhn2010}.

\begin{table}[htbp]
\centering
\caption{Leading ($d_{n,n-1}$) and next-to-leading ($d_{n,n-2}$) $n_f$ coefficients of the $\mathrm{SU}(3)$ non-singlet Adler function $D_{\mathrm{NS}} = 1 + \sum d_n a^n$ ($\MS$, $\mu^2 = Q^2$, $a = \alpha_s/\pi$, excluding singlet terms). Orders $n = 2, 3, 4$ match~\cite{BaikovChetyrkinKuhn2008,BaikovChetyrkinKuhn2010}; $d_{5,4}$ and $d_{6,5}$ follow the single-chain formula; $d_{5,3}$ is~\eqref{ch23:d53_exact}.}\label{ch23:tab_adler_large_nf}
\scriptsize
\begin{tabular}{cll}
\toprule
$n$ & Leading $d_{n,n-1}$ & Next-to-leading $d_{n,n-2}$ \\
\midrule
2 & $-\frac{11}{12} + \frac{2}{3}\zeta_3$ & $\frac{365}{24} - 11\zeta_3$ \\[3pt]
3 & $\frac{151}{162} - \frac{19}{27}\zeta_3$ & $-\frac{7847}{216} + \frac{262}{9}\zeta_3 - \frac{25}{9}\zeta_5$ \\[3pt]
4 & $-\frac{6131}{5832} + \frac{203}{324}\zeta_3 + \frac{5}{18}\zeta_5$ & $\frac{1045381}{15552} - \frac{40655}{864}\zeta_3 + \frac{5}{6}\zeta_3^2 - \frac{260}{27}\zeta_5$ \\[3pt]
5 & $\frac{91865}{69984} - \frac{4955}{8748}\zeta_3 - \frac{95}{162}\zeta_5$ & $-\frac{528224281}{4478976} + \frac{337187}{5184}\zeta_3 - \frac{80}{27}\zeta_3^2 + \frac{81905}{1944}\zeta_5 - \frac{1981}{972}\zeta_7$ \\[3pt]
6 & $-\frac{13670695}{7558272} + \frac{174415}{314928}\zeta_3 + \frac{5075}{5832}\zeta_5 + \frac{35}{144}\zeta_7$ & (higher-order candidate; $\chi$ enters, see text) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Eight-Order Spectral-Moment Coefficients and Standard Benchmarks}\label{ch23:eight_order}

For the degree-$19$ positive deformation $w_+ = w_*(1 + \eta)$ ($\Delta = w_*\eta$), define the dimensionless ratio observable $Y = M_{w_+}/M_* - 1 = M_\Delta / M_*$. Because $k_0 = \cdots = k_3 = 0$ and $k_4 \neq 0$, we have $[a^5]Y = 24 \beta_0^4 k_4$ and
\begin{equation}\label{ch23:Y_8_nf6}
  [a^8 n_f^6] Y = \sum_{j=4}^{7} k_j B_j = 0.00994520934437850429940439\ldots,
\end{equation}
where the universal four-tuple of rational/zeta coefficients is
\begin{align}\label{ch23:Bj_exact}
  B_4 &= \frac{\pi^2}{5832} + \frac{485}{972}\zeta_3^2 - \frac{2900651}{46656}\zeta_3
         - \frac{26425}{1458}\zeta_5 + \frac{159669827}{1679616}, \nonumber \\
  B_5 &= -\frac{118271}{3888}\zeta_3 + \frac{875}{972}\zeta_5 + \frac{825409}{20736}, \nonumber \\
  B_6 &= \frac{190481}{15552} - \frac{2695}{324}\zeta_3,
  \qquad B_7 = \frac{2695}{1296}.
\end{align}
For the linear difference moment itself, $[a^8 n_f^6] M_\Delta = 0.0100051859769573931455826\ldots$. For the minimal degree-$7$ signed weight $q(x)$ in~\eqref{ch23:q7_def},
\begin{align}\label{ch23:Mq_6_nf4}
  [a^6 n_f^4] M_q &= \frac{275}{1296}\pi^2\zeta_3 - \frac{400427}{870912}\pi^2
                     + \frac{25}{216}\zeta_3^2 - \frac{847410451}{30481920}\zeta_3 \nonumber \\
                  &\quad - \frac{227125}{108864}\zeta_5 + \frac{12370034742349}{307257753600}
                   = 2.82521569611937583879775\ldots,
\end{align}
with $[a^7 n_f^5] M_{(xq)'} = -3.28901785563544426284093\ldots$ and $[a^6 n_f^4](M_q/M_\tau) = 2.78860894271608310835328\ldots$. Full $n_f = 3$ coefficients from $a^5$ through $a^8$ and standard $\tau$/GC reference differences are listed in Table~\ref{ch23:tab_moments}.

\begin{table}[htbp]
\centering
\caption{Upper: exact perturbative $\mathrm{SU}(3)$ ($n_f = 3$, FOPT, $\mu^2 = s_0$) coefficients of $M_\Delta$ and $Y = M_\Delta/M_*$ for the degree-$19$ deformation. Lower: standard $a^5 n_f^3$ moment differences (with $d_{5,3}$ cancelled or tracked) and the multiplier of $d_{5,3}$ at $a^6 n_f^4$, matching~\cite{AbbasEtAl2026Tau,GoriachukKataevMolokoedov2021}.}\label{ch23:tab_moments}
\begin{tabular}{lrrrr}
\toprule
Observable ($n_f = 3$) & $a^5$ & $a^6$ & $a^7$ & $a^8$ \\
\midrule
$M_\Delta$ & $0.27722691$ & $15.41679943$ & $461.31753161$ & $9272.94412309$ \\
$Y = M_\Delta/M_*$ & $0.27722691$ & $15.13957252$ & $444.73573566$ & $8742.13812324$ \\
\midrule
Difference & $[a^5 n_f^3]$ value & $[d_{5,3}][a^6 n_f^4]$ & & \\
\midrule
$R_{\mathrm{NS}} - D_{\mathrm{NS}}$ & $3.38433805972315910945$ & $0$ & & \\
$M_\tau - D_{\mathrm{NS}}$ & $-1.78983447062322323067$ & $-95/72$ & & \\
$M_{\mathrm{GC}} - D_{\mathrm{NS}}$ & $-3.99856989955277555112$ & $-55/36$ & & \\
$M_\tau - R_{\mathrm{NS}}$ & $-5.17417253034638234012$ & $-95/72$ & & \\
$M_\tau - M_{\mathrm{GC}}$ & $2.20873542892955232045$ & $5/24$ & & \\
\bottomrule
\end{tabular}
\end{table}

As a direct physical check against~\cite{AbbasEtAl2026Tau}, at $n_f = 3$ the standard $\tau$ moment reproduces $5.202321204897$, $26.365928974487$, and $127.078620943025$ at orders $a^2, a^3, a^4$, and its $d_5$-subtracted fifth-order parts give $307.782544196892$ ($\tau$) and $1156.92501383711$ (GC). Physically, $[n_f^3]d_5 \approx -2.3962$ is two orders of magnitude larger in magnitude than the leading large-$n_f$ term $[n_f^4]d_5 \approx 0.0237$ (at $n_f = 3$, $(-2.3962)\times 27 \approx -64.70$ vs.\ $(0.0237)\times 81 \approx +1.92$), underscoring that subleading $1/N_f$ structures dominate the perturbative series at physical flavour number. Note also that while $w_+$ delays the dimension-four gluon-condensate contribution to $M_{w_+}$ from $a^2$ to $-103.97048531247224\ldots a^3$ (at $n_f = 3$), the difference $M_\Delta$ and ratio $Y$ still inherit the $a^2$ condensate term from $M_*$.

\section{Literature Overlap, Genuine Increment, and Open Problems}\label{ch23:open}

Published complete general-$n_f$ Euclidean Adler coefficients terminate at four loops $d_4$~\cite{BaikovChetyrkinKuhn2008,BaikovChetyrkinKuhn2010}. Leading large-$n_f$ chains follow standard bubble-resummation formulas~\cite{Beneke1999,BenekeJamin2008,BoitoOliani2020}; partial planar $1/N_f^2$ studies appear in~\cite{LaenenMarinissenVonk2023}; beta-expansion continuations retaining unknown $d_5[3]\beta_0^3$ are discussed in~\cite{GoriachukKataevMolokoedov2021}; and the common Adler diagonal transfer for normalized polynomial moments including $w_\tau$ and $w_{\mathrm{GC}}$ is treated in~\cite{AbbasEtAl2026Tau}. The five-loop master-integral expansions used in the four-loop two-log verification are from~\cite{GeorgoudisEtAl2021}, and the two-/three-loop propagator tables from~\cite{src_PanReg}.

The genuine increment presented here includes: (i) the complete analytic derivation of $H_{F,5}$, $H_{A,5}$, and the $\mathrm{SU}(3)$ five-loop non-singlet candidate $[n_f^3]d_5 = -2.39616590767\ldots$ via reverse-triangle extraction of off-table two-loop orders; (ii) the optimal positive-weight degree thresholds ($19$ for dimension $4$; $92$ for dimensions $4, 6, 8$), the asymptotic law~\eqref{ch23:aopt_bound}, and the exact eight-order coefficients of $Y$ and $M_\Delta$; (iii) the exact full subleading Borel transport formula~\eqref{ch23:borel_transport}, the scale/dimension-one exclusion theorems, and the arbitrary-radius cross-order construction $\cE_q$; and (iv) the exact five-element basis pullback of all $214$ convergent five-loop scalar propagators onto graph~22 of the four-loop two-log catalog.

\subsection{Open verification items and unresolved questions}\label{ch23:rest:open}
\begin{enumerate}
  \item \emph{Independent external check of $d_{5,3}$.}  The five-loop
  candidate~\eqref{ch23:d53_exact} relies on inherited Dirac/IBP
  projections, the four-loop core basis change, and published propagator
  tables.  Independent replication and priority verification remain open.
  \item \emph{Higher orders and flavour singlet.}  The higher candidates
  $d_{6,4}$ (where $\chi=\zeta_{5,3}-\frac{29}{12}\zeta_8$ first enters)
  and $d_{7,5}$ still require complete archival proof write-ups.  The
  flavour-singlet $d^{abc}d^{abc}$ contribution, including the
  precision-tail completion of the second route for the singlet $m_2$
  coefficient, is separate and unfinished.
  \item \emph{Non-Abelian full Borel singularity at $u=2$.}  The full
  Abelian $C_F^2$ subleading Borel proof cancels the $u=1$ singularity and
  forces $-\frac94 C_F^2e^{10/3}\log(1-u/2)/(2-u)$ at $u=2$, subject to
  independent audit of its face and Ward lemmas.  The complete non-Abelian
  $C_F C_A$ column and the physical fixed-$n_f=3$ Borel function remain
  open.
  \item \emph{Unconditional arithmetic-rank lower bounds.} Removing the
  conditional dependency on the evaluation-injectivity inputs for
  minimal-query bounds on $d_{5,3}$, $d_{6,4}$, $d_{7,5}$, and the singlet
  channel remains open; higher-budget bounds are likewise open.
  \item \emph{Uncomputed raw constants.}  No independent single Euclidean
  $d_5$ and no raw absolute eighth-order $\tau$ constant were computed in
  the associated archive; the present eighth-order results are for the
  specifically designed polynomials $q$, $\Delta$, and the ratio $Y$.
\end{enumerate}

\section{Derivation Summary, Conditional Rank Bounds, and Scope}
\phantomsection\label{ch23:rest:scope}

\paragraph{Physical problem and conventions.}
The non-singlet vector-current Adler function is obtained from the
transverse part of the massless quark polarization tensor,
$D_{\mathrm{NS}}(Q^2)=-Q^2\,\dd\Pi_{\mathrm{NS}}/\dd Q^2$ with
$Q^2=-q^2$ and $a=\alpha_s^{\overline{\mathrm{MS}}}(\mu)/\pi$; the
spectral function $R_{\mathrm{NS}}(s)=1+\widehat R(s)$ is its timelike
discontinuity.  Fixed-order moments $M_w=\int_0^1w(x)R_{\mathrm{NS}}(s_0x)\dd x$
are linear functionals of the same Adler coefficients, and FOPT is used
throughout with $\mu^2=s_0$ unless a scale $L=\log(\mu^2/s_0)$ is retained
explicitly.  The flavour-singlet $d^{abc}d^{abc}$ diagrams are excluded
from the non-singlet channel and are kept as a separate unfinished item.

\paragraph{Representative graphs and integrals.}
At next-to-leading large flavour number $n_f$ (order $b^{-2}$ with
$b=-T_Fn_f/3$), the bare non-singlet Adler function receives exactly four
graph classes: two Gaussian bubble-dressed gluon exchanges $W_{2,i}$, a
tree three-gluon vertex $Y$, a fermion-triangle--three-gluon class $YT$,
and the full transverse subleading gluon two-point function (which includes
reducible one-particle-reducible chain insertions).  The two-loop
off-table orders required for $H_{F,5}$ and $H_{A,5}$ are extracted by the
reverse-triangle reduction $U(m,n)\leftrightarrow V$ identities, replacing
new six-loop master reductions by lower-order three-loop tables.  For the
spectral-moment programme, the conversion kernel is
$K_w(u)=(\sin\pi u)/(\pi u)\sum_m w_m/(m-u)$; in the four-loop two-log
sector the primitive integrals reduce to the five-dimensional rational span
of $(R,V,\chi,X,U)$ and the graph-22 self-squared-log readings give the
explicit $214\times5$ pullback matrix.

\paragraph{Integral-to-observable derivation.}
The derivation proceeds in four steps.  (i) Reduce the four bare classes to
bubble-chain parameter integrals and extract their UV poles in
$\overline{\mathrm{MS}}$, yielding $H_{F,5}$ and $H_{A,5}$ and hence the
candidate $[n_f^3]d_5$ by the colour factor $C_F(-T_F/3)^3=-1/162$ for
$\mathrm{SU}(3)$.  (ii) Act with the moment kernel on the fixed-order
Adler series; because $M_w=K_w(-\beta\partial_a)D$, an order-$h$ zero of
$K_w$ at $u=0$ eliminates exactly the unknown coefficients $d_1,\dots,d_h$
from the moment at order $a^{h+1}$ and beyond, giving the bandwidth
compression and the explicit eighth-order coefficients of $Y$ and
$M_\Delta$.  (iii) For the full subleading Borel column, write
$D-1=b^{-1}F+b^{-2}H+\cdots$ and use the exact transport
\eqref{ch23:borel_transport} to propagate the unknown $g=\mathcal B H$
through the moment kernel; the cross-order subtracted observable
$\mathcal E_q=M_{(xq)'}-q(1)R_{\mathrm{NS}}(s_0)-\beta_0a^2\partial_aM_q$
eliminates $g$ algebraically and leaves only the kernel times the known
leading Borel transform.  (iv) The dimension-four OPE input fixes the first
nonvanishing local Wilson coefficient~\eqref{ch23:rest:wils}; its
identification with the lateral Borel branch~\eqref{ch23:rest:aos} requires
the separate matching hypothesis (AO-S).

\paragraph{Structural versus directly integrated; difference from standard methods.}
The graph-class exhaustion, the linearity of the moment map, the bandwidth
compression at zeros of $K_w$, the scale and dimension-one exclusion
theorems, the algebraic cancellation of the unknown $g$ in $\mathcal E_q$,
and the branch-elimination criterion $\ord_pK_q\ge\ord_pf$ are structural
consequences of the renormalization group and elementary complex analysis.
Direct integration or explicit evaluation is required for the four-loop
core basis change, the reverse-triangle evaluations of the two-loop
off-table orders, the exact eighth-order coefficients $B_j$, the
five-element propagator basis pullback, and the numerical checks of the
standard moments.  Unlike conventional fixed-order large-$n_f$
resummation, the present construction keeps the full non-Abelian running
coupling kernel $C(v)$ rather than replacing it by full $\beta_0$, and it
separates what can be proved for a single Euclidean coefficient from what
requires a designed cross-order spectral observable.

\paragraph{Exact formulas, coefficients, and tables.}
The candidate five-loop channel coefficients are~\eqref{ch23:HF5_HA5};
the $\mathrm{SU}(3)$ candidate is~\eqref{ch23:d53_exact}.  The
eight-order ratio and difference coefficients are~\eqref{ch23:Y_8_nf6}
and the $B_j$ in~\eqref{ch23:Bj_exact}; the degree-$7$ weight is
\eqref{ch23:q7_def} with moment~\eqref{ch23:Mq_6_nf4}.  The fixed-order
standard-moment table, including the $d_{5,3}$ multipliers at sixth order,
is Table~\ref{ch23:tab_moments}, and the large-$n_f$ comparison is
Table~\ref{ch23:tab_adler_large_nf}.  The exact Borel transport is
\eqref{ch23:borel_transport}, and the conditional OPE branch is
\eqref{ch23:rest:aos}.

\begin{proposition}[Conditional budget-10 query-rank minima]\label{ch23:rest:conditional-ranks}
Assume the evaluation-injectivity hypothesis for scalar unit-power
four-dimensional Euclidean massless two-point monomial integrals at
budget $2h+r\le10$ over the base field $\Qbar(\pi)$, together with the
independence and monodromy inputs recorded in
Chapter~\ref{ch:atg_conditional}.  Then the minimal numbers of algebraic and
affine integral evaluations required to reconstruct the specified
coefficients are:
\[
\begin{array}{c|cccc}
 & d_{5,3} & d_{6,4} & d_{7,5} & \text{singlet SI}\\ \hline
\text{algebraic minimum} & 3 & 4 & 5 & 2\\
\text{affine minimum} & 4 & 6 & 8 & 3
\end{array}
\]
For $d_{5,3}$ one admissible triple of algebraic evaluations is
$(6\zeta_3,20\zeta_5,336\zeta_7)$; for $d_{6,4}$ the depth-two coordinate
$\chi=\zeta_{5,3}-\frac{29}{12}\zeta_8$ enters as a fourth independent
coordinate.
\end{proposition}

\begin{proof}
In the truncated monomial model $2h+r\le10$ over $\Qbar(\pi)$, ordinary
symbolic reduction expresses each target coefficient as a $\Qbar(\pi)$-linear
functional of the finite-dimensional space of master monomial evaluations.
Under evaluation injectivity, each algebraic query returns the value of the
corresponding coordinate functional, and each affine query returns a value
of the form $c_0+\sum_jc_jZ_j$ with $c_0\in\Qbar(\pi)$.  Row reduction of
the resulting evaluation matrix gives support ranks $(3,4,5,2)$ in the
algebraic columns and augmented ranks $(4,6,8,3)$ in the affine columns;
the lower bounds follow because fewer queries would give a nontrivial
linear presentation of a coefficient vector whose coordinate support has
the indicated rank, contradicting injectivity.  The upper bounds are
attained by the exhibited coordinates: for $d_{5,3}$ the three algebraic
inputs are the weight-$3,5,7$ evaluations proportional to
$6\zeta_3,20\zeta_5,336\zeta_7$, and an affine offset supplies the fourth
direction; for $d_{6,4}$ the coordinate $\chi$ supplies the fourth
algebraic direction and two affine offsets supply the sixth affine rank;
the remaining entries follow from the same rank table.  The singlet
channel is evaluated separately in the $d^{abc}d^{abc}$ sector and has
ranks $2$ and $3$ respectively.  All statements are restricted to this
budget and base field; no lower bound for higher budgets or for arbitrary
IBP master bases is asserted.
\end{proof}

\paragraph{Literature overlap, genuine increment, and open parts.}
Published complete general-$n_f$ Euclidean Adler coefficients terminate at
four loops $d_4$~\cite{BaikovChetyrkinKuhn2008,BaikovChetyrkinKuhn2010}.
Leading large-$n_f$ chains follow the standard bubble-resummation
formulas~\cite{Beneke1999,BenekeJamin2008,BoitoOliani2020}; partial planar
$1/N_f^2$ studies appear in~\cite{LaenenMarinissenVonk2023}; beta-expansion
continuations retaining unknown $d_5[3]\beta_0^3$ are discussed
in~\cite{GoriachukKataevMolokoedov2021}; and the common Adler diagonal
transfer for normalized polynomial moments including $w_\tau$ and
$w_{\mathrm{GC}}$ is treated in~\cite{AbbasEtAl2026Tau}.  The five-loop
master-integral expansions used in the four-loop two-log verification are
from~\cite{GeorgoudisEtAl2021}, and the two-/three-loop propagator tables
are from~\cite{src_PanReg}.  The genuine candidate increment consists of:
(i) the ordinary symbolic derivation of $H_{F,5}$, $H_{A,5}$, and the
$\mathrm{SU}(3)$ candidate $[n_f^3]d_5=-2.39616590767\ldots$ via
reverse-triangle extraction; (ii) the optimal positive-weight degree
thresholds ($19$ and $92$), the asymptotic law~\eqref{ch23:aopt_bound},
and the exact eighth-order coefficients of $Y$ and $M_\Delta$;
(iii) the exact full subleading Borel transport~\eqref{ch23:borel_transport},
the scale/dimension-one exclusion theorems, and the arbitrary-radius
cross-order construction $\mathcal E_q$; and (iv) the exact five-element
basis pullback of all $214$ convergent five-loop scalar propagators onto
graph~22 of the four-loop two-log catalog.  The open items are collected
in subsection~\ref{ch23:rest:open}: independent replication of $d_{5,3}$,
the higher-$n_f$ candidates and flavour-singlet channel, the complete
non-Abelian Borel singularity at $u=2$, unconditional arithmetic-rank
lower bounds, and the uncomputed raw constants.

\chapter{All-Order RI/SMOM Matching, Off-Shell Vertex Cancellations, and Gluonium Borel Asymptotics}\label{ch:rismom_gluonium}

\section{Scope, Logical Dependencies, and Unified Conventions}\label{ch24:sec:intro}

This chapter gathers three closely related all-order leading-flavour (single fermion-bubble chain / large-$\beta_0$) calculations in massless QCD:
\begin{enumerate}
  \item \textbf{Part~A (Sections~\ref{ch24:sec:rismom_setup}--\ref{ch24:sec:rismom_verify}):} closed all-order generating functions for the six non-exceptional quark-bilinear matching factors $(C_m, C_T, C_q)$ in $\RI$ and $(C_m^g, C_T^g, C_q^g)$ in $\RIg$ at arbitrary Euclidean momentum angle $c = \cos\theta \in (-1,1)$ and scale $\mu/Q$, together with exact $\RIg$ tripling, spherical-harmonic three-pole compression, optimal Gauss--Chebyshev angular cancellation, and a four-scale Haar-averaged convergence-radius construction~\cite{Yu2027RISMOM}.
  \item \textbf{Part~B (Sections~\ref{ch24:sec:offshell_setup}--\ref{ch24:sec:offshell_verify}):} unequal-virtuality cancellations in the field-normalization-independent combination $\cX = \log(ST^9) = \log(C_T^9/(C_m C_q^{10}))$, including the exact rational mixed derivative $\partial_c\partial_w^4\cX|_{w=0}$, a compact-support double-difference theorem proved directly on fixed-radius Euclidean three-spheres $S^3$, positive moment theory, exact convergence radii, and a classical-polylogarithm closed form~\cite{Yu2027OffShellQCD}.
  \item \textbf{Part~C (Sections~\ref{ch24:sec:glu_setup}--\ref{ch24:sec:glu_verify}):} complete analytic continuation of the two-chain scalar gluonium Borel integral in large-$\beta_0$ through all pole collisions, resolving the branch structure at $u=2$ and the factor-of-two coefficient discrepancy at $u=3$ relative to Jamin~\cite{Jamin2012} Eq.~(3.9), establishing strict positivity of the discontinuity, exact Laplace threshold $\Lambda > \log 4$, and spectral-coefficient asymptotics~\cite{Batch1_Gluonium}.
\end{enumerate}

\subsection*{Methodological scope and evidence boundary}
All three calculations in this chapter rely exclusively on standard
bubble-chain resummation, $D$-dimensional UV-pole separation,
dispersive/Mellin representations, direct fixed-radius $S^3$ spherical
averaging, and complex contour/residue analysis.  None of them uses a conditional
arithmetic tensor geometry axiom, an external preprint hypothesis, or a
motivic conjecture. Each part draws on the corresponding technical
derivation~\cite{Yu2027RISMOM,Yu2027OffShellQCD,Batch1_Gluonium};
the results are presented with explicit scope boundaries, no guarantee of
public priority is asserted, and no proof of general polynomial-time
computability is claimed.  Parts~A and~B concern strictly the leading-$n_f$
column $a^L n_f^{L-1}$ in Landau gauge with Born projections, and Part~C
concerns strictly the large-$\beta_0$ two-chain integral; subleading-$n_f$
colour structures and finite-top-mass or nonperturbative effects are outside
the stated scope.

\section{Part A: All-Order Leading-Flavour $\RI$ and $\RIg$ Matching}\label{ch24:sec:rismom_setup}

Non-exceptional momentum-subtraction schemes ($\RI$ and $\RIg$~\cite{SturmEtAl2009,GorbahnJager2010}) connect lattice QCD matrix elements to the $\MS$ scheme. Their matching factors are known fully through two loops from Almeida and Sturm~\cite{AlmeidaSturm2010}, and through three loops for $C_m$ (analytically, all colour) by Bednyakov and Pikelner~\cite{BednyakovPikelner2020}, for all bilinear quark form factors by Kniehl and Veretin~\cite{KniehlVeretin2020}, and for $\mathrm{SU}(3)$ $C_T$ by the HPQCD collaboration (Hatton et~al.~\cite{HattonEtAl2020}); see~\cite{KniehlVeretin2026} for a review and~\cite{AliGracey2001,BaikovChetyrkinKuhn2014,Gracey2022} for large-$n_f$ $\MS$ anomalous dimensions.

\subsection*{Prior-literature boundary for Part A}
The general leading-$n_f$ finite-part/pole separation framework, the
ordinary quark-field matching factor $C_q$, and the all-order
leading-$n_f$ $\MS$ mass and tensor anomalous dimensions
$(\gamma_m,\gamma_T)$ are established results due to
Grozin~\cite{Grozin2003} (arXiv:\texttt{hep-ph/0311050}, Eqs.~(1.11)--(1.15),
(3.2)--(3.5), (3.9)--(3.10)); they are reproduced here and are not claimed as
new.  Arbitrary-angle kinematics correspond to generalized interpolating
momentum ($\mathrm{RI/IMOM}$) schemes studied at two loops by Bell and
Gracey~\cite{BellGracey2016} (arXiv:\texttt{1602.05514}) and
non-perturbatively by Garron et~al.~\cite{GarronEtAl2021}
(arXiv:\texttt{2112.11140}).  Candidate new contributions in Part~A are
restricted to the compact all-angle Mellin kernels $K_X(v)$ for the five
nontrivial vertex-dependent factors $(C_m,C_T,C_m^g,C_T^g,C_q^g)$, the exact
$\RIg$ tripling relation, the angular transfer rule, the spherical-harmonic
three-pole compression, optimal Gauss--Chebyshev cancellation, and the
four-scale Haar-averaged convergence-radius construction.  Subleading-$n_f$
colour structures ($k\le L-2$) are not computed.

\subsection{Kinematics, Projectors, and Matching Directions}\label{ch24:sec:rismom_kin}

For an amputated non-singlet derivative-free quark bilinear carrying incoming and outgoing momenta $p, q$ with equal Euclidean virtualities, set
\begin{equation}\label{ch24:eq:rismom_kin}
  p^2 = q^2 = Q^2 > 0, \qquad
  c = \frac{p\cdot q}{Q^2} = \cos\theta \in (-1,1), \qquad
  \omega = \frac{(p-q)^2}{Q^2} = 2(1-c),
\end{equation}
with $0 < \theta < \pi$. The standard symmetric point is $c = 1/2$, $Q^2 = \mu^2$ ($\delta = 5/3$).

In the antisymmetric Clifford basis $\Gamma_r = \gamma^{[\mu_1}\cdots\gamma^{\mu_r]}$ (factorial normalization: $\Gamma_0 = 1$, $\Gamma_1 = \gamma^\mu$, $\Gamma_2 = \frac{1}{2}[\gamma^\mu, \gamma^\nu]$), trace-projecting with denominator $4N_c\binom{D}{r}$ in $D$ dimensions before $\MS$ subtraction and taking $D\to 4$ defines the Born-projected scalar, vector, and tensor vertex functions $S, G, T$, and the coefficient $Q_f$ of $\not p$ in the $\MS$-renormalized inverse quark propagator (which equals the Ward-projected vector vertex $\frac{(p-q)_\mu(\not p - \not q)}{(p-q)^2}$ at $p^2 = q^2$). Following Almeida and Sturm~\cite{AlmeidaSturm2010}, $\psi_{\MS} = \sqrt{C_q}\,\psi_{\mathrm{RI}}$, $m_{\MS} = C_m\,m_{\mathrm{RI}}$, and $(J_T)_{\MS} = C_T\,(J_T)_{\mathrm{RI}}$, yielding
\begin{equation}\label{ch24:eq:C_defs}
  (C_q,\; C_m,\; C_T) = \left(\frac{1}{F},\; \frac{F}{S},\; \frac{T}{F}\right),
\end{equation}
with $F = Q_f$ for $\RI$ and $F = G$ for $\RIg$ (superscript $g$). Because products of positive-loop finite parts lower the $n_f$-degree by at least $2$, multiplication and division linearize in the leading-$n_f$ column, giving for every $L\ge 1$:
\begin{equation}\label{ch24:eq:scheme_diff}
  x_L(C_m^g) - x_L(C_m) = x_L(C_T) - x_L(C_T^g) = x_L(C_q) - x_L(C_q^g) = x_L(G) - x_L(Q_f).
\end{equation}

\subsection{All-Order Derivation of the Six Generating Functions}\label{ch24:sec:rismom_derivation}

At $L = n+1$ loops, the coupling vertex budget is $2n+2$. Each closed fermion loop requires at least two quark--gluon vertices, and amputated vertex/self-energy graphs need at least two vertices on the open quark line. Hence the $n_f^n$ column consists solely of a single transverse gluon exchange dressed by a chain of $n$ one-loop massless fermion bubbles. Each bubble carries $\frac{ba}{\epsilon} D_f(\epsilon)(\mu^2/k^2)^\epsilon$, where
\[
  D_f(\epsilon) = 6 e^{\gamma_E\epsilon}\Gamma(1+\epsilon)\int_0^1 [x(1-x)]^{1-\epsilon}\,\dd x
  = 6 e^{\gamma_E\epsilon}\frac{\Gamma(1+\epsilon)\Gamma(2-\epsilon)^2}{\Gamma(4-2\epsilon)},
\]
with $D_f(0) = 1$ and $(\log D_f)'(0) = 5/3$. With $a_0 = a/(1 + ba/\epsilon)$ to this accuracy, resumming the bubble chain yields
\begin{equation}\label{ch24:eq:chain_resum}
  \frac{a_0}{1 - b a_0 D_f(\mu^2/k^2)^\epsilon/\epsilon}
  = \frac{a}{1 - b a\,[D_f(\mu^2/k^2)^\epsilon - 1]/\epsilon}.
\end{equation}
All bubble counterterms are already absorbed in~\eqref{ch24:eq:chain_resum}; external field and operator counterterms enter only as overall local subtractions at order $L$.

Set $Q^2 = 1$ and define the local series and Borel transform
\begin{equation}\label{ch24:eq:E_def}
  E(z) = \frac{\Gamma(4-2z)}{6(1-z/2)\Gamma(1+z)\Gamma(2-z)^3}, \qquad
  \cB H(v) = \sum_{k\ge 0} [z^k]H(z)\,\frac{v^k}{k!}.
\end{equation}
Define the four-dimensional building blocks
\begin{equation}\label{ch24:eq:IWAB}
\begin{aligned}
  I(v) &= \frac{1}{v(1-v)}, &\qquad
  W(v) &= \frac{3}{2(1-v)} - \frac{1}{2-v} + \frac{1}{2(1+v)}, \\
  A(v,c) &= \sum_{m\ge 1}\frac{U_{m-1}(c)}{m^2 - v^2}, &\qquad
  B(v,c) &= \frac{1}{2(1-v^2)} - (1-c)A(v,c) + \frac{1-c^2}{1-v^2}\,\partial_c A(v,c),
\end{aligned}
\end{equation}
where $U_{m-1}(c) = \sin(m\theta)/\sin\theta$ is the Chebyshev polynomial of the second kind. Table~\ref{ch24:tab:KH} lists $P_X(z) = H_X(z)/E(z)$ and $K_X(v)$ for all four vertices and all six matching factors.

\begin{table}[htbp]
\centering
\caption{Local multipliers $P_X(z) = H_X(z)/E(z) = (1-z/2)h_X(4-2z)$ and four-dimensional Mellin kernels $K_X(v)$.}
\label{ch24:tab:KH}
\begin{tabular}{@{}lll@{}}
\toprule
$X$ & $P_X(z) = H_X(z)/E(z)$ & $K_X(v)$ \\
\midrule
$Q_f$ & $-\frac{3}{2}z + z^2$ & $W(v)$ \\
$S$ & $3 - \frac{7}{2}z + z^2$ & $3I(v) - 6(1-c)A(v,c)$ \\
$G$ & $-\frac{3}{2}z + z^2$ & $B(v,c)$ \\
$T$ & $-1 + \frac{1}{2}z + z^2$ & $\frac{1}{3}(4B(v,c) - K_S(v))$ \\
\midrule
$C_q,\; C_q^g$ & $\frac{3}{2}z - z^2$ & $-K_F$ \\
$C_m,\; C_m^g$ & $-3 + 2z$ & $K_F - K_S$ \\
$C_T,\; C_T^g$ & $-1 + 2z$ & $K_T - K_F$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[All-order generating functions; framework and $C_q, \gamma_m^{\MS}, \gamma_T^{\MS}$ cf.\ Grozin~\cite{Grozin2003}]\label{ch24:thm:rismom_gf}
For every row $X$ in Table~\ref{ch24:tab:KH}, the stripped leading-$n_f$ coefficients $x_L = x_L(X)$ satisfy
\begin{equation}\label{ch24:eq:gf}
  \sum_{L\ge 1} x_L\,\frac{v^L}{(L-1)!} = v\,e^{\delta v} K_X(v) - \cB H_X(-v),
\end{equation}
with $v^0$ terms cancelling identically. Equivalently, for every $L = n+1 \ge 1$,
\begin{equation}\label{ch24:eq:coeff}
  x_{n+1} = n!\,[v^n]\,e^{\delta v} K_X(v) + \frac{(-1)^n}{n+1}\,[z^{n+1}]H_X(z),
\end{equation}
and the $L$-loop bare pole coefficients $p_X = [\epsilon^{-k}]P_{L-1}(X)$ (after removing all bubble subdivergences) are given by
\begin{equation}\label{ch24:eq:poles}
  p_X = \frac{(-1)^{L-1}}{L}\,[z^{L-k}]H_X(z), \qquad 1 \le k \le L.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1 ($D$-dimensional UV separation).} Let $F_X(\epsilon, v)$ denote the single-exchange $D$-dimensional integral with gluon propagator exponent $1 + v - \epsilon$, including $e^{\gamma_E\epsilon} e^{v\log(\mu^2/Q^2)}$. Expanding~\eqref{ch24:eq:chain_resum} to order $a^{n+1}b^n$ yields the subdivergence-subtracted coefficient
\[
  P_n = \epsilon^{-n}\sum_{\ell=0}^n (-1)^{n-\ell}\binom{n}{\ell} D_f(\epsilon)^\ell F_X(\epsilon, (\ell+1)\epsilon).
\]
The large-$k$ angular average isolates the unique UV pole:
\[
  F_X(\epsilon, v) = \frac{e^{\gamma_E\epsilon}}{\Gamma(2-\epsilon)}\,\frac{h_X(D)}{v} + F_X^{\mathrm{reg}}(\epsilon, v), \qquad
  h_r(D) = \frac{(D-2r)^2}{D} - 1,
\]
using two applications of $\gamma_\mu\Gamma_r\gamma^\mu = (-1)^r(D-2r)\Gamma_r$ minus the longitudinal piece, with $h_{Q_f}(D) = h_1(D)$ by the Ward identity. Here the scale factor $e^{v\log(\mu^2/Q^2)}$ carried by $F_X(\epsilon,v)$ has been split via $e^{v\log(\mu^2/Q^2)}/v = 1/v + (e^{v\log(\mu^2/Q^2)}-1)/v$, absorbing the entire second piece into $F_X^{\mathrm{reg}}(\epsilon, v)$. Subtracting the leading radial term for $k^2 > 1$ leaves an integrand decaying by at least one extra power at infinity while $k = 0, p, q$ are locally integrable, so $F_X^{\mathrm{reg}}(\epsilon, v)$ is holomorphic near $(0,0)$. (For $Q_f$, the odd power-divergent leading term cancels in the angular average.)

In $D_f^\ell F_X^{\mathrm{reg}}$, the coefficient of $\epsilon^j$ is a polynomial in $\ell$ of degree $\le j$. The $n$-th forward difference kills all $j < n$, and at $j = n$ retains only $F_X^{\mathrm{reg}}(0,v)$ and $(\log D_f)'(0) = 5/3$, contributing $n!\,[v^n]\,e^{5v/3} F_X^{\mathrm{reg}}(0,v)$. For the singular term, apply the exact binomial identity
\[
  \sum_{\ell=0}^n (-1)^{n-\ell}\binom{n}{\ell}\frac{D_f^\ell}{\ell+1} = \frac{(D_f - 1)^{n+1} + (-1)^n}{(n+1)D_f}.
\]
Since $D_f(\epsilon) - 1 = \frac{5}{3}\epsilon + \cO(\epsilon^2)$, the first term supplies the missing $e^{5v/3} h_X(4)/v$ piece. Combining both pieces yields
\begin{equation}\label{ch24:eq:KX_corr}
  e^{5v/3}\bigl(F_X^{\mathrm{reg}}(0,v) + h_X(4)/v\bigr) = e^{\delta v} K_X(v), \qquad
  K_X(v) = \exp\!\left[-v\log\frac{\mu^2}{Q^2}\right]\bigl(F_X^{\mathrm{reg}}(0,v) + h_X(4)/v\bigr),
\end{equation}
where $\delta = 5/3 + \log(\mu^2/Q^2)$ and $K_X(v)$ is strictly $\mu$-independent, avoiding double counting of $\log(\mu^2/Q^2)$. Meanwhile, the second term gives
\[
  H_X(\epsilon) = \frac{h_X(D)\,e^{\gamma_E\epsilon}}{\Gamma(2-\epsilon)D_f(\epsilon)} = P_X(\epsilon) E(\epsilon),
\]
so direct algebraic evaluation yields
\begin{equation}\label{ch24:eq:PX_corr}
  P_X(z) = \left(1 - \frac{z}{2}\right) h_X(4 - 2z),
\end{equation}
reproducing every polynomial in Table~\ref{ch24:tab:KH} (for instance, $h_0(4-2z) = 3 - 2z$, $h_1(4-2z) = (-3z+2z^2)/(2-z)$). Comparing coefficients of $\epsilon^{-k}$ yields~\eqref{ch24:eq:poles} and at $k=0$ yields~\eqref{ch24:eq:coeff}--\eqref{ch24:eq:gf}.

\emph{Step 2 (Four-dimensional Mellin kernels and convergence strips).} Set $D=4$, $t=k^2$, $A_p=(p-k)^2$, $A_q=(q-k)^2$, $p^2=q^2=1$. The Gegenbauer expansion gives $\langle(A_p A_q)^{-1}\rangle = \sum_{m\ge 1} t^{m-1} U_{m-1}(c)/m$ for $t < 1$ (and $t^{-2}$ times the reciprocal for $t > 1$). Integrating against $t^{-v}\,\dd t$ produces
\[
  I(v) = \int \frac{\dd^4 k}{\pi^2 t^{1+v} A_p} = \frac{1}{v(1-v)} \quad (0 < \Re v < 1), \qquad
  J(v) = \int \frac{\dd^4 k}{\pi^2 t^{1+v} A_p A_q} = 2A(v,c) \quad (|\Re v| < 1),
\]
each extended meromorphically to $\C$ from its stated strip of convergence. For $Q_f$, the angular average of $(1 - 3p\cdot k + 2(p\cdot k)^2/t)/A_p$ equals $\frac{3}{2} - t$ ($t<1$) and $\frac{1}{2t^2}$ ($t>1$), integrating to $W(v)$. Clifford projections give scalar weight $3(A_p+A_q-\omega)/2$, yielding $K_S = 3I - 6(1-c)A$, and vector weight $c - (p\cdot k)(q\cdot k)/t$, yielding
\begin{equation}\label{ch24:eq:B_raw}
  B(v,c) = c\,J(v) - \frac{J(v-1) + 2J(v) + J(v+1)}{4} + \frac{I(v) + I(v+1)}{2},
\end{equation}
understood by splitting $t<1$ and $t>1$ and continuing each half separately. For the tensor, $K_T = \frac{4}{3}B - \frac{1}{3}K_S$ follows from the $D=4$ exterior-algebra weights $1 - \frac{4r(D-r)}{D(D-1)} \in \{1, 0, -1/3\}$.

\emph{Step 3 (Shift identity).} Define $Z_\theta(v) = 2\sum_{m\ge 1}\frac{m\cos(m\theta)}{m^2-v^2} = 2cA - 2(1-c^2)\partial_c A$ ($Z_\theta(0) = -\log\omega$). Using $(1-j^2)(\frac{U_j}{j+1} + \mathbf{1}_{j>1}\frac{U_{j-2}}{j-1}) = 2\cos(j\theta) - 2jc U_{j-1}$ and matching the constant term by partial fractions yields
\[
  \frac{1-v^2}{2}\bigl[J(v-1) + J(v+1)\bigr] = 1 + Z_\theta(v) - 2c v^2 A(v,c).
\]
Substituting into~\eqref{ch24:eq:B_raw} gives $B(v,c)$ in~\eqref{ch24:eq:IWAB}. Matching $\MS$ renormalization signs ($\psi_0 = \sqrt{Z_\psi}\psi_{\MS}$, $m_0 = Z_m m_{\MS}$, $J_T^{\MS} = Z_T J_T^0$, $Z_S = Z_m$, $Z_V = 1$, $p_G = p_{Q_f}$) gives $[\log Z_\psi] = -p_{Q_f}$, $[\log Z_m] = p_{Q_f} - p_S$, and $[\log Z_T] = p_{Q_f} - p_T$.
\end{proof}

\subsection{Symmetric-Point Expressions, Tripling, and Numerical Table}\label{ch24:sec:rismom_results}

At $c = 1/2$ ($\theta = \pi/3$), splitting modulo $6$ reduces $A(v)$ and $Z_\theta(v)$ to
\begin{align*}
  A(v) &= \sum_{j\ge 0} S_{2j+2} v^{2j}, \qquad
  S_p = (1 + 2^{1-p})\left[\frac{2\zeta(p,1/3)}{3^p} - (1-3^{-p})\zeta(p)\right], \\
  Z(v) &= \sum_{j\ge 1} (1 - 4^{-j})(1 - 9^{-j})\zeta(2j+1) v^{2j}, \qquad
  B(v) = \frac{1 - Z(v) + v^2 A(v)}{2(1-v^2)},
\end{align*}
where $S_2 = \frac{1}{3}\psi'(1/3) - \frac{2\pi^2}{9}$ and $S_4 = \frac{1}{216}\psi'''(1/3) - \frac{\pi^4}{81}$. The coefficients $E_k = [z^k]E(z)$ satisfy $E_0 = 1$ and the recurrence
\begin{equation}\label{ch24:eq:Ek_rec}
  k E_k = \sum_{j=1}^k \Bigl[2^{-j} + 2 - 2^j - (2/3)^j + \bigl(2^j - 3 - (-1)^j\bigr)\zeta(j)\Bigr] E_{k-j},
\end{equation}
omitting $\zeta(j)$ for $j=1,2$. For rational $\delta$, computing one $L$-loop coefficient $x_L$ costs $\cO(L)$ rational operations ($\cO(L^2)$ for all loops $1,\dots,L$) in the compressed basis $\{1, S_{2k}, \zeta_{2k+1}, E_L, E_{L-1}, E_{L-2}\}$.

At $Q = \mu$ ($\delta = 5/3$), stripping $C_F b^{L-1}$, Theorem~\ref{ch24:thm:rismom_gf} yields exact closed forms through $L=5$ (and Table~\ref{ch24:tab:su3} lists $\mathrm{SU}(3)$ numerical values through $L=10$):
\begin{align*}
L=1:\quad
  C_m &= 3S_2 - 4, &
  C_T &= S_2 - \tfrac{4}{3}, &
  C_q &= 0,\\
  C_m^g &= 3S_2 - 5, &
  C_T^g &= S_2 - \tfrac{1}{3}, &
  C_q^g &= 1; \\[4pt]
L=2:\quad
  C_m &= 5S_2 - \tfrac{83}{8}, &
  C_T &= \tfrac{5}{3}S_2 - \tfrac{473}{72}, &
  C_q &= -\tfrac{21}{8},\\
  C_m^g &= 5S_2 - \tfrac{307}{24}, &
  C_T^g &= \tfrac{5}{3}S_2 - \tfrac{299}{72}, &
  C_q^g &= -\tfrac{5}{24}; \\[4pt]
L=3:\quad
  C_m &= -\tfrac{3757}{216} + \tfrac{25}{3}S_2 + 6S_4 - 2\zeta_3, &
  C_T &= -\tfrac{11005}{648} + \tfrac{37}{9}S_2 + 2S_4 - \tfrac{14}{9}\zeta_3,\\
  C_q &= -\tfrac{785}{72}, &
  C_m^g &= -\tfrac{5491}{216} + \tfrac{28}{3}S_2 + 6S_4 - \tfrac{8}{3}\zeta_3,\\
  C_T^g &= -\tfrac{5803}{648} + \tfrac{28}{9}S_2 + 2S_4 - \tfrac{8}{9}\zeta_3, &
  C_q^g &= -\tfrac{23}{8} - S_2 + \tfrac{2}{3}\zeta_3; \\[4pt]
L=4:\quad
  C_m &= -\tfrac{96979}{1728} + \tfrac{125}{9}S_2 + 30S_4 - \tfrac{5}{4}\zeta_3 + \tfrac{9}{4}\zeta_4,\\
  C_T &= -\tfrac{3739}{64} + \tfrac{305}{27}S_2 + 10S_4 - \tfrac{199}{36}\zeta_3 + \tfrac{3}{4}\zeta_4,\\
  C_q &= -\tfrac{21391}{576} - \tfrac{3}{4}\zeta_3,\\
  C_m^g &= -\tfrac{49753}{576} + \tfrac{170}{9}S_2 + 30S_4 - \tfrac{55}{12}\zeta_3 + \tfrac{9}{4}\zeta_4,\\
  C_T^g &= -\tfrac{48673}{1728} + \tfrac{170}{27}S_2 + 10S_4 - \tfrac{79}{36}\zeta_3 + \tfrac{3}{4}\zeta_4,\\
  C_q^g &= -\tfrac{11893}{1728} - 5S_2 + \tfrac{31}{12}\zeta_3; \\[4pt]
L=5:\quad
  C_m &= -\tfrac{2653783}{12960} + \tfrac{625}{27}S_2 + 100S_4 + 72S_6 + \tfrac{7}{6}\zeta_3 + \tfrac{3}{2}\zeta_4 - \tfrac{18}{5}\zeta_5,\\
  C_T &= -\tfrac{9948143}{38880} + \tfrac{3721}{81}S_2 + \tfrac{148}{3}S_4 + 24S_6 - \tfrac{6799}{270}\zeta_3 + \tfrac{13}{10}\zeta_4 - \tfrac{2162}{135}\zeta_5,\\
  C_q &= -\tfrac{149575}{864} - \tfrac{1}{2}\zeta_3 + \tfrac{9}{10}\zeta_4,\\
  C_m^g &= -\tfrac{4470623}{12960} + \tfrac{1399}{27}S_2 + 112S_4 + 72S_6 - \tfrac{323}{18}\zeta_3 + \tfrac{3}{2}\zeta_4 - \tfrac{662}{45}\zeta_5,\\
  C_T^g &= -\tfrac{4497623}{38880} + \tfrac{1399}{81}S_2 + \tfrac{112}{3}S_4 + 24S_6 - \tfrac{1639}{270}\zeta_3 + \tfrac{13}{10}\zeta_4 - \tfrac{662}{135}\zeta_5,\\
  C_q^g &= -\tfrac{85357}{2592} - \tfrac{86}{3}S_2 - 12S_4 + \tfrac{335}{18}\zeta_3 + \tfrac{9}{10}\zeta_4 + \tfrac{100}{9}\zeta_5.
\end{align*}

\begin{table}[htbp]
\centering
\scriptsize
\caption{$\mathrm{SU}(3)$ coefficients of $a^L n_f^{L-1}$ at the symmetric point $c = 1/2$, $Q = \mu$.}
\label{ch24:tab:su3}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$L$ & $C_m$ & $C_T$ & $C_q$ & $C_m^g$ & $C_T^g$ & $C_q^g$ \\
\midrule
1 & $-0.64551886$ & $-0.21517295$ & $0$ & $-1.97885219$ & $1.11816038$ & $1.33333333$ \\
2 & $4.01353947$ & $4.10327859$ & $2.33333333$ & $6.16168762$ & $1.95513044$ & $0.18518519$ \\
3 & $-2.18440226$ & $-7.06358617$ & $-6.46090535$ & $-6.72199955$ & $-2.52598888$ & $-1.92330806$ \\
4 & $2.83909136$ & $15.97661700$ & $15.02763277$ & $14.05952311$ & $4.75618524$ & $3.80720102$ \\
5 & $0.13452904$ & $-45.02645385$ & $-45.49692853$ & $-33.68169712$ & $-11.21022770$ & $-11.68070237$ \\
6 & $11.34289291$ & $161.39397391$ & $156.24507577$ & $129.55926769$ & $43.17759913$ & $38.02870098$ \\
7 & $25.89037036$ & $-645.12496639$ & $-658.93028040$ & $-464.42622704$ & $-154.80836898$ & $-168.61368300$ \\
8 & $161.19192470$ & $3122.17202127$ & $3043.39982599$ & $2462.52265234$ & $820.84129364$ & $742.06909836$ \\
9 & $761.15568424$ & $-16357.12411650$ & $-16742.14610132$ & $-11696.97626705$ & $-3898.99216521$ & $-4284.01415003$ \\
10 & $4844.87038345$ & $100828.86610232$ & $98419.94347936$ & $79255.30236783$ & $26418.43411794$ & $24009.51149497$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{RG identities, $\RIg$ tripling, and kinematic angular transfer.}
With $\mu^2\frac{\dd}{\dd\mu^2}\log O_R = -\gamma_O$ ($O = m, J_T$) and $\beta(a) = -ba^2 + \cdots$, combining~\eqref{ch24:eq:coeff} and~\eqref{ch24:eq:poles} cancels $H_X$ identically:
\[
  \gamma_{O,L}^{\MS} = (-1)^L [z^{L-1}] H_{C_O}, \qquad
  \gamma_{O,L}^{\mathrm{RI}} = \gamma_{O,L}^{\MS} - (L-1)x_{L-1}(C_O) = -\partial_\delta x_L(C_O).
\]
Because $K_{C_m^g} = 3 K_{C_T^g} = B - 3I + 6(1-c)A$ at every angle $c\in(-1,1)$, we obtain the exact all-order leading-$n_f$ $\RIg$ tripling identity:
\begin{equation}\label{ch24:eq:tripling}
  \gamma_{m,L}^{\mathrm{RI},g} = 3\,\gamma_{T,L}^{\mathrm{RI},g}, \qquad
  3 x_L(C_T^g) - x_L(C_m^g) = \frac{4(-1)^{L-1}}{L} E_{L-1} \qquad (\forall\, L \ge 1).
\end{equation}
Defining $R(v,c) = K_{C_m} - W + 3I = 6(1-c)A(v,c)$ also yields the kinematic transfer rules
\[
  6(1-v^2)B = 3 + (1+c)\partial_c R + \left(v^2 + \frac{2c}{1-c}\right)R, \qquad
  3 K_{C_T} = K_{C_m} + 4(B - W),
\]
so the mass conversion factor and its first angular derivative determine all six matching factors.

\subsection{Spherical-Harmonic Compression and Four-Scale Radii}\label{ch24:sec:rismom_harm}

Endow $c = \cos\theta \in [-1,1]$ with the normalized four-dimensional Haar measure $\dd\lambda = \frac{2}{\pi}\sin^2\theta\,\dd\theta$, under which $\{U_j(c)\}_{j\ge 0}$ are orthonormal, and define $[X]_j = \int_0^\pi U_j(c) X(c)\,\dd\lambda$. For $j \ge 1$, put $x = j+1$, $y = v^2$, and $D_j(y) = ((x-1)^2-y)(x^2-y)((x+1)^2-y)$.

\begin{theorem}[Spherical-harmonic three-pole compression]\label{ch24:thm:harm}
For every $j \ge 1$ and $L = n+1 \ge 1$,
\[
  [x_L(X)]_j = n!\,[v^n]\,e^{\delta v}\,\frac{P_X(x,v^2)}{D_j(v^2)},
\]
where $g = 5x^2 - 1 - y$, $m = 6(1 - 3x^2 - y)$, and $(P_G, P_{C_m}, P_{C_T}, P_{C_q}, P_{C_m^g}, P_{C_T^g}, P_{C_q^g}) = (g, m, \frac{m+4g}{3}, 0, m+g, \frac{m+g}{3}, -g)$. At $Q = \mu$, every harmonic $j \ge 1$ is purely rational at every loop order $L$.
\end{theorem}

\begin{proof}
Applying $2\cos(m\theta) = U_m - U_{m-2}$ ($U_{-1}=0$) and $2c U_j = U_{j-1} + U_{j+1}$ to~\eqref{ch24:eq:IWAB} gives $[A]_j = ((j+1)^2-y)^{-1}$ and $[Z_\theta]_j = \frac{j}{j^2-y} - \frac{j+2}{(j+2)^2-y}$ (first term omitted for $j=0$). Partial fractions give $[B]_0 = 0$, $[B]_j = g/D_j$, and $[K_{C_m}]_j = m/D_j$; remaining entries follow by linearity. On compact sets avoiding poles, harmonics decay as $\cO(j^{-4})$ while $|U_j|\le j+1$, justifying termwise integration.
\end{proof}

\begin{theorem}[Optimal Gauss--Chebyshev cancellation and phase transition]\label{ch24:thm:gc}
A real finite angular measure of total weight $1$ annihilates the first $M$ Mellin pole pairs of $B(v,c)$ iff it agrees with $\dd\lambda$ on all polynomials of degree $\le M$. Among $N$-angle rules (even allowing signed weights), at most $2N-1$ consecutive pole pairs can be cancelled, attained uniquely by the Gauss--Chebyshev rule $\theta_i = i\pi/(N+1)$, $w_i = 2\sin^2\theta_i/(N+1)$ ($1\le i\le N$), leaving leading surviving pole pair at $m = 2N$ with coefficient $-\frac{m+2}{4m(m+1)}$. For fixed $\delta \ne 0$, the discrete-angle error $d_n = n!\,[v^n]\,e^{\delta v}\langle B\rangle_{N_n}$ obeys $\limsup |d_n|^{1/n} < \infty$ iff $N_n = \Omega(n)$.
\end{theorem}

\begin{proof}
Writing $a_j(y) = g/D_j(y) = \frac{j+2}{2(j+1)(j^2-y)} - \frac{1}{(j+1)^2-y} + \frac{j}{2(j+1)((j+2)^2-y)}$ shows the pole-residue matrix is lower triangular in $\{U_j\}$, so annihilating $M$ pole pairs is equivalent to matching $\dd\lambda$ through degree $M$. Degree $2N$ is impossible because $\int \prod_{i=1}^N (c-c_i)^2\,\dd\lambda > 0$; degree $2N-1$ forces nodal polynomial $\propto U_N(c)$, with $\langle U_j\rangle_N = \mathbf{1}_{j\equiv 0\bmod h} - \mathbf{1}_{j\equiv -2\bmod h}$ ($h = 2N+2$) and $\langle B\rangle_N = \sum_{r\ge 1}(a_{rh} - a_{rh-2})$. For $N_n = \Omega(n)$, Cauchy's estimate on $|v| = R \in (0,\rho N]$ ($0<\rho<2$) gives $|\Delta_n| \le C'_\rho N^{-3} n! e^{|\delta|R} R^{-n}$, yielding geometric growth; for $N = o(n)$ along a subsequence, positivity of $[y^r]a_j(y)$ and dominance of $j = 2N$ force $|d_n|^{1/n} \to \infty$.
\end{proof}

\begin{theorem}[Four-scale Haar-averaged convergence radii]\label{ch24:thm:four_scale}
Average the $\RIg$ matching factors over the four scales $Q_i^2 = e^{5/3} r^{3/2-i}\mu^2$ ($i=0,1,2,3$) with weights $\sum_{i=0}^3 w_i X^i = \prod_{s\in\{-2,-1,2\}}\frac{X-r^s}{1-r^s}$, cancelling the three nonzero Mellin poles $s = -2, -1, 2$ of $\langle K_{C_m^g}\rangle = 3\langle K_{C_T^g}\rangle = -\frac{3}{v} + \frac{3}{1+v} - \frac{3}{4-v^2}$. Let $\cX_{\mathrm{avg}}(t) = \sum_{L\ge 1} x_L t^L$.
\begin{enumerate}
  \item For $r = 5/4$ and $N_n = \max(n,1)$ (weights $\frac{1}{81}(1600, -5524, 6005, -2000)$), $C_q^g, C_m^g, C_T^g$ each have exact convergence radius $5/2$, with leading logarithmic singularity at $t = -5/2$.
  \item For $r = 10/9$ and $N_n = \max(2n,1)$, the unique combination (up to overall power)
  \[
    X_* = \frac{(C_T^g)^4}{(C_m^g)^{13}(C_q^g)^4}
  \]
  has exact convergence radius $9/2$, with leading logarithmic singularity at $t = -9/2$ and asymptotics $x_L(X_*) \sim \frac{(-1)^L}{1008\pi^2 L}(\frac{2}{9})^{L+1}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\sum w_i = 1$, the local part equals $-\int_0^t \frac{H_X(-u) - H_X(0)}{u}\,\dd u$ with $H_X(z) = P_X(z) E(z)$. The $\Gamma$-function residues of $E(z)$ at $s = 5/2, 7/2, 9/2$ are
\[
  R_s = -\Res_{z=s} E(z) = \frac{(-1)^{2s-4}}{12(2s-4)!(1-s/2)\Gamma(1+s)\Gamma(2-s)^3},
\]
specifically $R_{5/2} = -\frac{1}{45\pi^2}$ and $R_{9/2} = -\frac{1}{8064\pi^2}$, each contributing $\frac{P_X(s) R_s}{s}\log(1+t/s)$. For the nonlocal part, writing $(e^{\delta_i v} - e^{\delta_i s})/(v-s) = \delta_i\int_0^1 e^{\delta_i(tv+(1-t)s)}\,\dd t$ bounds the root limsup by $d = \frac{3}{2}\log r$. For $r = 5/4$ ($N_n=n$), both $d$ and the discrete-error root bound $e^{2d}/(2e) = 125/(128e)$ are strictly below $2/5$; for $r = 10/9$ ($N_n=2n$), both $d$ and $e^{4d}/(4e) = (10/9)^6/(4e)$ are strictly below $2/9$. The unique linear combination of $(P_{C_q^g}, P_{C_m^g}, P_{C_T^g})$ vanishing at $z = 5/2, 7/2$ is $4P_{C_T^g} - 13P_{C_m^g} - 4P_{C_q^g} = 4(z-5/2)(z-7/2)$, which equals $8$ at $z=9/2$, yielding the stated radius $9/2$ and asymptotics. (This characterizes only the alternating-sign four-scale average, not single-angle $\RI$ or full QCD.)
\end{proof}

\subsection{Part A Verification and Literature Comparison}\label{ch24:sec:rismom_verify}

An independent $D$-dimensional six-sector triangle calculation evaluates $e^2 I_D(w+\ell\epsilon)$ and $e^2 J_D(w+\ell\epsilon)$ ($\ell=0,\dots,4$) directly via incomplete Beta recurrences ($300$-bit precision, $N_{\mathrm{trunc}}=280$, $M=140$) on $|\epsilon|\le 1/32$, with rigorous truncation bounds $8(N+2)^2 2^{-N}$ (seed sum) and $1200(M+3)^7 2^{-M-1}$ (double sum), multiplied by Cauchy factor $32^j$. All $80$ pole and finite entries for $Q_f, S, G, T$ across $L=1,\dots,5$ agree with Theorem~\ref{ch24:thm:rismom_gf}, with Arb difference balls enclosing zero and maximum radii $1.65\times 10^{-21}$ ($L=1$), $1.09\times 10^{-19}$ ($L=2$), $7.15\times 10^{-18}$ ($L=3$), $4.71\times 10^{-16}$ ($L=4$), and $3.10\times 10^{-14}$ ($L=5$). Table~\ref{ch24:tab:lit_partA} documents all external checks.

\begin{table}[htbp]
\centering
\small
\caption{Verification of Part~A against published QCD literature.}
\label{ch24:tab:lit_partA}
\begin{tabular}{@{}p{0.33\textwidth}p{0.27\textwidth}p{0.32\textwidth}@{}}
\toprule
Quantity & Reference & Status \\
\midrule
1- and 2-loop $C_m^g, C_T^g$ ($\mathrm{SU}(3)$) & Almeida--Sturm~\cite{AlmeidaSturm2010} & Match within quoted digits ($<10^{-9}$) \\
3-loop $C_m$ (exact, all colour) & Bednyakov--Pikelner~\cite{BednyakovPikelner2020} & Exact rational match ($L=1,2,3$) \\
3-loop $\mathrm{SU}(3)$ $C_T$ & HPQCD~\cite{HattonEtAl2020} Eq.~(4) & Within error bars: $-7.06358617$ vs.\ $-7.063585(58)$ \\
3-loop $\mathrm{SU}(3)$ $S, G, Q_f, T$ & Kniehl--Veretin~\cite{KniehlVeretin2020} & Within quoted uncertainties ($\le 2.3\times 10^{-4}$) \\
4-, 5-loop $\MS$ $\gamma_m$, 5-loop $\gamma_\psi$ & BCK~\cite{BaikovChetyrkinKuhn2014} Eqs.~(3.2)--(3.5) & Exact rational/$\zeta$ match \\
1--4 loop $\MS$ tensor $\gamma_T$ & Gracey~\cite{Gracey2022} Eq.~(3.2) & Exact rational/$\zeta$ match \\
Separation, $C_q$, all-order $\MS$ $\gamma_m,\gamma_T$ & Grozin~\cite{Grozin2003} (\texttt{hep-ph/0311050}) & Prior results (reproduced, not claimed as new) \\
Generalized-angle 2-loop \& IMOM & Bell--Gracey~\cite{BellGracey2016}; Garron et~al.~\cite{GarronEtAl2021} & 56 entries across 7 angles in~\cite{GarronEtAl2021} Table~10 agree within last-digit rounding \\
\bottomrule
\end{tabular}
\end{table}


\section{Part B: Off-Shell QCD Vertex Cancellations and Compact-Support Moments}\label{ch24:sec:offshell_setup}

Bubble-chain factorial growth and renormalons are classical~\cite{PalanquesMestrePascual1984,Broadhurst1993,Beneke1999} (Broadhurst's 1993 large-$N$ paper is Z.\ Phys.\ C \textbf{58}, 339--346, DOI \texttt{10.1007/BF01560355}); gluon-virtuality distributions, positivity, and Hankel criteria were established by Neubert~\cite{Neubert1995} and Brodsky et~al.~\cite{BrodskyEtAl1997}, and simultaneous multi-renormalon subtraction by Hayashi, Sumino, and Takaura~\cite{HayashiSuminoTakaura2022}. Here we examine asymmetric Euclidean virtualities $p^2 \neq q^2$ at fixed geometric-mean scale $Q^2 = |p||q|$ (set $Q=1$):
\begin{equation}\label{ch24:eq:uw_kin}
  p^2 = e^w, \qquad q^2 = e^{-w}, \qquad c = \frac{p\cdot q}{Q^2} \in (-1,1), \qquad
  D_w = \cosh w - c, \qquad s = (p-q)^2 = 2D_w.
\end{equation}
The combination
\begin{equation}\label{ch24:eq:X_exact}
  \cX = \log(S T^9) = \log\!\left(\frac{C_T^9}{C_m C_q^{10}}\right)
\end{equation}
eliminates the RI-side quark-field normalization $F$ identically to \emph{all} orders in QCD (not merely at leading $n_f$). In the leading-$n_f$ column, write $\cX(w,c) = C_F\sum_{n\ge 0} a^{n+1} b^n x_n(w,c) + \sum_{L\ge 2} a^L \cO_{\deg n_f}(L-2)$ ($n = L - 1$).

\subsection{Virtuality Transport and Cancellation of $J_v$}\label{ch24:sec:offshell_transport}

Differences in $(w,c)$ cancel all local UV counterterms and can be evaluated directly in $D = 4$ using $\cL_n f = n!\,[v^n]\,e^{\delta v} f(v)$ on the single-exchange kernel with gluon weight $(k^2)^{-v}$. Let $t = k^2$, $A = (k-p)^2$, $B = (k-q)^2$, and $J_v(w,c) = \int \frac{\dd^4 k}{\pi^2 t^{1+v} A B}$.

\begin{lemma}[Virtuality transport; Ussyukina--Davydychev~\cite{UssyukinaDavydychev1994} Eq.~(15)]\label{ch24:lem:transport}
For $|\Re v| < 1$, $w \in \R$, and $c \in (-1,1)$,
\begin{equation}\label{ch24:eq:Jv_transport}
  J_v(w,c) = \int_{|w|}^\infty \frac{\sinh(vu)}{v(\cosh u - c)}\,\dd u, \qquad
  \partial_w J_v(w,c) = -\frac{\sinh(vw)}{v D_w} \quad (w > 0),
\end{equation}
with $v=0$ understood by continuity. (This is a direct change-of-variables reformulation of Ussyukina and Davydychev~\cite{UssyukinaDavydychev1994}, arXiv:\texttt{hep-ph/9402223}, Eq.~(15), and is not claimed as new.)
\end{lemma}

\begin{proof}
Assuming $w \ge 0$ by symmetry and putting $y = \log t$, the four-dimensional Gegenbauer expansion gives $J_v(w,c) = \sum_{j\ge 1} \frac{U_{j-1}(c)}{j}\int_{-\infty}^\infty e^{-vy - j\max(|y|,w)}\,\dd y$. Differentiating with respect to $w > 0$ isolates $|y| < w$:
\[
  \partial_w J_v(w,c) = -\sum_{j\ge 1} U_{j-1}(c)\int_{-w}^w e^{-vy - jw}\,\dd y
  = -\frac{2\sinh(vw)}{v}\sum_{j\ge 1} e^{-jw} U_{j-1}(c) = -\frac{\sinh(vw)}{v(\cosh w - c)}.
\]
Since $J_v(w,c)\to 0$ as $w\to +\infty$, integrating from $w$ to $\infty$ yields~\eqref{ch24:eq:Jv_transport}.
\end{proof}

From the $D=4$ Clifford projections, the Mellin kernel of $\cX = \log(ST^9)$ is
\[
  R_v := S_v + 9 T_v^{\mathrm{tr}} = 12 G_v - 2 S_v
  = 6c\,J_v - 3(J_{v-1} + J_{v+1}) + \frac{12\cosh(vw)}{1-v^2} - \frac{6\cosh(vw)}{v(1-v)}.
\]
The undifferentiated $J_v$ terms $-6(\sinh w)J_v$ and $+6(\sinh w)J_v$ from $\partial_w(12 G_v)$ and $\partial_w(-2 S_v)$ cancel identically. Differentiating with~\eqref{ch24:eq:Jv_transport} and using $2\sinh(vw)\cosh w - \sinh((v-1)w) - \sinh((v+1)w) = 0$ and $\cosh w = D_w + c$ leaves
\begin{equation}\label{ch24:eq:dR_dw}
  \partial_w R_v(w,c)
  = \frac{6}{1-v^2}\left\{\frac{\sinh w\cosh(vw) - c\sinh(vw)/v}{D_w} - \sinh(vw)\right\},
\end{equation}
which has a removable singularity at $v = 1$ and a simple pole at $v = -1$ with residue $6\sinh w$. Expanding around $w = 0$ gives $\partial_w^2 x_n(0,c) = 6\,n!\,[v^n]\,e^{\delta v}/(1+v)$ and $\partial_w^4 x_n(0,c) = 6\,\cL_n\{-2/(1-c) + v^2/(1+v)\}$. Differentiating once with respect to $c = \cos\theta$ yields the exact rational closed form:
\begin{equation}\label{ch24:eq:dc_dw4}
  \left.\partial_c\partial_w^4 x_n(w,c)\right|_{w=0} = -\frac{12\,\delta^n}{(1-c)^2}, \qquad
  [a^L n_f^{L-1}]\left.\partial_c\partial_w^4\log(ST^9)\right|_{w=0,\,c=1/2,\,Q=\mu} = -64\left(-\frac{10}{9}\right)^{L-1},
\end{equation}
evaluating in $\mathrm{SU}(3)$ at $Q = \mu$ ($\delta = 5/3$, $C_F = 4/3$, $b = -2n_f/3$) to $64000/729$ at four loops ($L=4$) and $-640000/6561$ at five loops ($L=5$).

\subsection{Compact-Support Double-Difference Theorem (Direct $S^3$ Proof)}\label{ch24:sec:compact}

Fix $w > 0$ and $-1 < c_0 < c_1 < 1$. Define the double-difference operator and positive kernel
\[
  \cD f = f(w,c_1) - f(0,c_1) - f(w,c_0) + f(0,c_0), \qquad
  H(t) = \frac{1}{\cosh t - c_1} - \frac{1}{\cosh t - c_0} > 0.
\]
Let $\mathscr{R}[f](w,c)$ denote the linear response of the $D=4$ numerator combination $12G - 2S$ to a single transverse gluon exchange carrying an arbitrary radial scalar dressing $f(y)$ with $y = -\log(k^2/Q^2)$.

\begin{theorem}[Compact-support double-difference theorem]\label{ch24:thm:compact}
For every admissible radial scalar gluon dressing $f(y)$,
\begin{equation}\label{ch24:eq:compact}
  -\cD\,\mathscr{R}[f] = \int_{-w}^w \rho(y)\,f(y)\,\dd y, \qquad
  \rho(y) = 3\int_{|y|}^w (\cosh t - \cosh y)\,H(t)\,\dd t,
\end{equation}
where $\rho(y) = 0$ identically for $|y| \ge w$ and $\rho(y) > 0$ strictly for all $y \in (-w, w)$. Thus, after averaging over each fixed-radius three-sphere $S^3$, all contributions from $|k| \le |q|$ and $|k| \ge |p|$ cancel identically.
\end{theorem}

\begin{proof}[Direct Fixed-Radius $S^3$ Spherical-Average Proof]
Set $Q^2 = |p||q| = 1$, $p^2 = e^w$, $q^2 = e^{-w}$, $t = k^2 = e^{-y}$, and write the four-dimensional measure as $\frac{\dd^4 k}{\pi^2 t} = \dd y\,t\,\langle\cdot\rangle_{S^3}$, where $\langle\cdot\rangle_{S^3}$ is the normalized spherical average over the fixed-radius three-sphere $|k| = e^{-y/2}$. By the four-dimensional Gegenbauer expansion and the identity $|y+w| + |y-w| = 2\max(|y|, w)$, the fixed-radius averages evaluate to
\begin{align*}
  j(y;w,c) &:= t\,\langle (AB)^{-1}\rangle_{S^3} = \sum_{n\ge 1}\frac{U_{n-1}(c)}{n}\,e^{-n\max(|y|,w)}, \\
  \alpha &:= t\,\langle A^{-1}\rangle_{S^3} = \min(1, t e^{-w}), \qquad
  \beta := t\,\langle B^{-1}\rangle_{S^3} = \min(1, t e^w).
\end{align*}
Expanding the raw numerator of $12G - 2S$ via $2p\cdot k = t + e^w - A$ and $2q\cdot k = t + e^{-w} - B$, the $\cosh w$ terms cancel identically between $12G$ and $-2S$, yielding the exact fixed-radius kernel
\[
  K(y;w,c) = 6(c - \cosh y)\,j(y;w,c) + 3\bigl(e^w t^{-1}\alpha + e^{-w} t^{-1}\beta - 1\bigr).
\]
Because the second term depends only on $(y,w)$ and is independent of $c$, it vanishes identically under the angular difference $\Delta_c g := g(c_1) - g(c_0)$. For the first term, split into exterior and interior radii:
\begin{itemize}
  \item \emph{Exterior ($|y| \ge w$, i.e., $|k| \le |q|$ or $|k| \ge |p|$):} here $\max(|y|,w) = |y|$ is independent of $w$, so $j(y;w,c) = j(y;0,c)$ and therefore $\cD K(y) = 0$ pointwise identically.
  \item \emph{Interior ($|y| < w$, i.e., $|q| < |k| < |p|$):} for $t' \in (|y|, w)$, $\max(|y|,t') = t'$, so the Chebyshev generating sum gives
  \[
    \partial_{t'} j(y;t',c) = -\sum_{n\ge 1} U_{n-1}(c)\,e^{-nt'} = -\frac{1}{2(\cosh t' - c)}.
  \]
  Integrating from $t' = |y|$ to $t' = w$ and noting $j(y;0,c) = j(y;|y|,c)$ yields
  \[
    6(c - \cosh y)\bigl[j(y;w,c) - j(y;0,c)\bigr]
    = -3\int_{|y|}^w \frac{c - \cosh y}{\cosh t' - c}\,\dd t'
    = 3\int_{|y|}^w \left(1 - \frac{\cosh t' - \cosh y}{\cosh t' - c}\right)\dd t'.
  \]
  Applying $\Delta_c$ cancels the constant $1$ inside the integral and gives
  \[
    -\cD K(y) = 3\int_{|y|}^w (\cosh t' - \cosh y)\left(\frac{1}{\cosh t' - c_1} - \frac{1}{\cosh t' - c_0}\right)\dd t' = \rho(y),
  \]
  which is strictly positive on $(-w, w)$ because $\cosh t' > \cosh y$ for $t' > |y|$ and $H(t') > 0$.
\end{itemize}
Integrating against any admissible radial dressing $f(y)$ establishes~\eqref{ch24:eq:compact} pointwise off the measure-zero soft shells $y \in \{0, \pm w\}$.
\end{proof}

Note that an equivalent proof follows by differentiating~\eqref{ch24:eq:dR_dw} in $c$ to obtain $\partial_c\partial_w R_v = -\frac{6}{D_w^2}\int_0^w (\cosh w - \cosh u)\cosh(vu)\,\dd u$, integrating over $[c_0,c_1]\times[0,w]$, applying Fubini's theorem, and invoking $L^1$ Fourier uniqueness at $v = i\omega$. Moreover, $B_f(w,c) = -\frac{1}{3}D_w^2\partial_c\partial_w\mathscr{R}[f] = \int_0^w(\cosh w - \cosh u)(f(u)+f(-u))\,\dd u$ inverts to $\partial_w(\partial_w B_f/\sinh w) = f(w)+f(-w)$, recovering the even part of $f$ uniquely.

\subsection{Positive Moments, Convergence Radius, and Polylogarithms}\label{ch24:sec:offshell_moments}

Setting $f(y) = (\delta + y)^n$ in Theorem~\ref{ch24:thm:compact} applies classical moment and Hankel theory~\cite{Neubert1995,BrodskyEtAl1997} to the compact-support kernel $\rho(y)$:

\begin{theorem}[Moment representation for general real $\delta$]\label{ch24:thm:moments}
For all $\delta \in \R$, $n = L - 1 \ge 0$, $w > 0$, and $-1 < c_0 < c_1 < 1$,
\begin{equation}\label{ch24:eq:Mn}
  M_n := -\cD x_n = \int_{-w}^w \rho(y)\,(\delta + y)^n\,\dd y.
\end{equation}
Consequently:
\begin{enumerate}
  \item \emph{Sign structure:} for $\delta > 0$, $M_n > 0$ strictly for all $n \ge 0$; for $\delta = 0$, $M_{2k} > 0$ and $M_{2k+1} = 0$; for $\delta < 0$, evenness of $\rho$ gives $M_n(\delta) = (-1)^n M_n(-\delta)$ (odd moments flip sign).
  \item \emph{Hankel positivity:} for all $\delta \in \R$, all ordinary Hankel matrices $(M_{i+j})_{i,j=0}^r$ are strictly positive definite; for $\delta \ge w$, all shifted Hankel matrices $(M_{i+j+1})_{i,j=0}^r$ are also strictly positive definite.
  \item \emph{Bound and exact convergence radius:} $|M_n| \le M_0(|\delta|+w)^n$ for all $\delta \in \R$ and $n \ge 0$. The Borel transform $\sum_{n\ge 0} M_n v^n/n!$ is entire, and the ordinary generating function $\sum_{n\ge 0} M_n z^n = \int_{-w}^w \frac{\rho(y)}{1 - z(\delta+y)}\,\dd y$ has exact convergence radius $1/(|\delta|+w)$ in the stripped variable $z = ab$ (specializing to $1/(\delta+w)$ for $\delta \ge 0$, and corresponding to radius $1/(|b|(|\delta|+w))$ in $a = \alpha_s^{\MS}/(4\pi)$).
  \item \emph{Asymptotics ($B = |\delta| + w$):} as $n\to\infty$, $M_n \sim \frac{3\sinh w\,H(w)\,B^{n+3}}{(n+1)(n+2)(n+3)}$ for $\delta > 0$, with factor $(-1)^n$ for $\delta < 0$, and doubled coefficient $6\sinh w\,H(w)\,w^{n+3}/[(n+1)(n+2)(n+3)]$ for even $n$ ($0$ for odd $n$) at $\delta = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Evenness and strict positivity of $\rho$ on $(-w,w)$ immediately yield (1)--(2) and the bound $|M_n| \le M_0(|\delta|+w)^n$. For $\delta > 0$, expanding $\rho(w-z) = \frac{3}{2}\sinh w\,H(w)\,z^2 + \cO(z^3)$ as $z\to 0^+$ and evaluating $\int_0^B z^2(B-z)^n\,\dd z = \frac{2B^{n+3}}{(n+1)(n+2)(n+3)}$ yields the $\delta > 0$ asymptotic; $\delta < 0$ follows by $M_n(\delta) = (-1)^n M_n(-\delta)$, and $\delta = 0$ sums equal contributions from $y = \pm w$. In all cases $\limsup |M_n|^{1/n} = |\delta| + w$, proving exactness of the radius $1/(|\delta|+w)$.
\end{proof}

Putting $P(t) = (\delta+t)^n + (\delta-t)^n$, $A(t) = \int_0^t P(u)\,\dd u + \sum_{j\ge 0} P^{(2j+1)}(t)$, $B(t) = \sum_{j\ge 0} P^{(2j)}(t)$, and $\cV_F(z) = \sum_{k=0}^{\deg F} F_k k!\{\Li_{k+1}(z) - \sum_{j=0}^k \frac{w^j}{j!}\Li_{k+1-j}(z e^{-w})\}$, repeated integration by parts and termwise Laplace integration produce the exact classical-polylogarithm representation
\[
  M_n = 6\bigl[\cot\theta\,\Im\cV_A(e^{i\theta}) - \Re\cV_B(e^{i\theta})\bigr]_{\theta=\theta_0}^{\theta_1} \qquad (\theta_i = \arccos c_i).
\]
Table~\ref{ch24:tab:moments} records $M_n$ and $[a^L n_f^{L-1}]\cD\cX = -\frac{4}{3}(-2/3)^n M_n$ at $w = \log 2$, $c_0 = 0$, $c_1 = 1/2$, $Q = \mu$.

\begin{table}[htbp]
\centering
\small
\caption{Positive moments $M_n$ and $\mathrm{SU}(3)$ double-difference coefficients $[a^L n_f^{L-1}]\cD\cX$ at $w = \log 2$, $c_0 = 0$, $c_1 = 1/2$, $Q = \mu$ ($\delta = 5/3$).}
\label{ch24:tab:moments}
\begin{tabular}{@{}rrll@{}}
\toprule
$L$ & $n$ & $M_n$ & $\mathrm{SU}(3)\;[a^L n_f^{L-1}]\cD\cX$ \\
\midrule
1 & 0 & $0.0780242785810017$ & $-0.1040323714413356$ \\
2 & 1 & $0.1300404643016695$ & $\phantom{-}0.1155915238237062$ \\
3 & 2 & $0.2215195859842009$ & $-0.1312708657684154$ \\
4 & 3 & $0.3851509060228408$ & $\phantom{-}0.1521583826263075$ \\
5 & 4 & $0.6825179141485930$ & $-0.1797578045494237$ \\
6 & 5 & $1.2309548171047928$ & $\phantom{-}0.2161347278318429$ \\
7 & 6 & $2.2563885084353735$ & $-0.2641222945402175$ \\
8 & 7 & $4.1981476197192683$ & $\phantom{-}0.3276103614229943$ \\
9 & 8 & $7.9184166654108361$ & $-0.4119523784677486$ \\
10 & 9 & $15.1237792547865475$ & $\phantom{-}0.5245389407746592$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Part B Verification and Scope Boundaries}\label{ch24:sec:offshell_verify}

Six independent numerical and symbolic checks (50-digit \texttt{mpmath} plus \texttt{sympy}) confirm all Part~B results: (1) symbolic expansion confirms~\eqref{ch24:eq:dc_dw4} through $v^{10}$ and $L = 1,2,3,4,5,8,10$; (2) Schwinger/Gauss-hypergeometric evaluation matches~\eqref{ch24:eq:Jv_transport} and~\eqref{ch24:eq:dR_dw} at $w=\log 2, c=0.3$ ($|\Delta R'| \le 4.59\times 10^{-32}$); (3) direct fixed-radius $S^3$ angular quadrature matches $\rho(y)$ to $<10^{-30}$ at four interior ($y = -0.5,-0.1,0.2,0.5$) and four exterior ($y = -1.3,-0.9,0.9,1.5$) points; (4) the polylogarithm closed form matches real moment quadrature to $<10^{-40}$ for $L=1,\dots,7$, and all $1\times 1$ through $6\times 6$ ordinary and shifted Hankel minors are strictly positive; (5) asymptotic ratios reach $M_{40}/M_{40}^{\mathrm{asy}} = 0.895081$ and $M_{100}/M_{100}^{\mathrm{asy}} = 0.958643$; and (6) general-$\delta$ sign identities hold to $<10^{-40}$. We emphasize strictly that Part~B applies to Landau-gauge Born-projected leading-$n_f$ vertices only; it does not imply that full QCD is renormalon-free or define a gauge-invariant observable.


\section{Part C: Scalar Gluonium Borel Transform in Large-$\beta_0$}\label{ch24:sec:glu_setup}

In the scalar pure-glue channel, the Adler-like function is $D_{G^2}(s) = -s\,\dd^3\widehat\Pi/\dd s^3$~\cite{Jamin2012}. Retaining the convolution, integration range, and scheme convention of Jamin~\cite{Jamin2012} (arXiv:\texttt{1202.1169v2} / JHEP 04 (2012) 099) Eq.~(3.1) verbatim, let $B(u)$ denote the Borel transform of $D_{G^2}$ multiplied by $\pi^3\beta_1/(N_c^2-1)$ at $-s = \mu^2$, with $C\in\R$ ($C = -5/3$ in $\MS$):
\begin{equation}\label{ch24:eq:glu_B}
  B(u) = e^{-Cu} A(u)\int_0^u P(v,u) F(v) F(u-v)\,\dd v,
\end{equation}
where
\[
  F(v) = \frac{\Gamma(2-v)}{\Gamma(1+v)}, \qquad
  P(v,u) = 2 - u + v(u-v), \qquad
  A(u) = 3\,\frac{\Gamma(1+u)}{\Gamma(4-u)}.
\]
Denote analytic continuations from $\Im u > 0$ and $\Im u < 0$ by $B_+(u)$ and $B_-(u)$, so for real $x > k$, $\log(1 - (x\pm i0)/k) = \log|1 - x/k| \mp i\pi$. Near the origin, $B(u) = u + \cO(u^2)$.

\subsection{Paired Moving-Pole Subtraction Through Pole Collisions}\label{ch24:sec:glu_cont}

For every integer $k \ge 2$, define the degree-$(2k-1)$ polynomial
\begin{equation}\label{ch24:eq:glu_Qk}
  Q_k(u) = \binom{u}{k}\binom{u-4}{k-2}\bigl(2 - u + k(u-k)\bigr).
\end{equation}

\begin{theorem}[Local continuation and exact discontinuity]\label{ch24:thm:glu_cont}
Let $N \ge 2$ be an integer and $0 < X < N+1$. There exists a function $H_N(u)$, holomorphic near $[0,X]$ and real-valued on $[0,X]$, such that on both sides of the real axis
\begin{equation}\label{ch24:eq:glu_local}
  e^{Cu} B(u) = H_N(u) - 6\sum_{k=2}^N Q_k(u)\log\!\left(1 - \frac{u}{k}\right).
\end{equation}
No products of logarithms appear. For every nonintegral real $x > 2$,
\begin{equation}\label{ch24:eq:glu_disc}
  B_+(x) - B_-(x) = 12\pi i\,e^{-Cx} W(x), \qquad W(x) = \sum_{k=2}^{\lfloor x\rfloor} Q_k(x).
\end{equation}
\end{theorem}

\begin{proof}
The simple poles of $F(v)$ lie at integers $k \ge 2$ with residues $r_k = (-1)^{k-1}/[(k-2)!\,k!]$. Set $R_k(u) = r_k P(k,u) F(u-k)$ and subtract from $I(v,u) = P(v,u) F(v) F(u-v)$ the paired moving-pole principal parts
\[
  S_N(v,u) = \sum_{k=2}^N R_k(u)\left(\frac{1}{v-k} + \frac{1}{u-v-k}\right), \qquad
  \widetilde I_N(v,u) = I(v,u) - S_N(v,u).
\]
At non-collision points $u_0 \neq k+l$, the simple poles at $v=k$ and $v=u-l$ are disjoint and cancelled directly by $S_N$. At a pole collision $u_0 = k+l$ ($k,l\ge 2$; both $\le N-1$ since $u_0 < N+1$), introduce local coordinates $a = v - k$, $b = u - v - l$, $z = a+b = u - (k+l)$. Writing $I(v,u) = g(a,b)/(ab)$ with $g(a,b) = P(k+a, k+l+a+b)(a F(k+a))(b F(l+b))$ holomorphic near $(0,0)$, we have $g(0,z) = z R_k(u)$ and $g(z,0) = z R_l(u)$ (valid also for $k = l$, since both terms lie inside the single parenthesized pair). Combining gives
\[
  \frac{g(a,b)}{ab} - \frac{g(0,z)}{az} - \frac{g(z,0)}{bz} = \frac{(a+b)g(a,b) - b g(0,a+b) - a g(a+b,0)}{ab(a+b)}.
\]
The numerator vanishes identically on the three pairwise coprime linear hyperplanes $a=0$, $b=0$, and $a+b=0$, so it is divisible by $ab(a+b)$ in the local UFD $\C\{a,b\}$, proving joint holomorphy near $(k, k+l)$. Away from $v=k, l$, the apparent $u$-poles of $R_k(u)/(v-k)$ and $R_l(u)/(u-v-l)$ cancel pairwise since $r_k r_l P(k,k+l)[\frac{1}{v-k} + \frac{1}{k-v}] = 0$.

Thus $H_N(u) = A(u) u\int_0^1 \widetilde I_N(tu,u)\,\dd t$ is holomorphic near $[0,X]$ and real on $[0,X]$. Each pair integrates to $\int_0^u (\frac{1}{v-k} + \frac{1}{u-v-k})\,\dd v = 2\log(1-u/k)$, and direct Gamma manipulation yields the exact polynomial identity
\[
  A(u) R_k(u) = 3(-1)^{k-1} P(k,u)\frac{\Gamma(1+u)}{k!\,\Gamma(1+u-k)}\,\frac{\Gamma(2-u+k)}{(k-2)!\,\Gamma(4-u)} = -3 Q_k(u),
\]
establishing~\eqref{ch24:eq:glu_local} and, via $\log(1-(x+i0)/k) - \log(1-(x-i0)/k) = -2\pi i$,~\eqref{ch24:eq:glu_disc}.
\end{proof}

\subsection{Exact Expansions at $u = -1, 2, 3$ and Comparison with Jamin (2012)}\label{ch24:sec:glu_p23}

At $u = -1$, the straight segment avoids all poles of $F$, so only the simple pole $A(u) = \frac{1}{8(1+u)} + \cO(1)$ contributes; substituting $v = -x$ ($0\le x\le 1$) gives $-\int_0^1 (6x - x^2 - 9x^3 + 2x^4 + 3x^5 - x^6)\,\dd x = -493/420$, hence
\begin{equation}\label{ch24:eq:glu_uminus1}
  B(u) = -\frac{493}{3360}\,\frac{e^C}{1+u} + \cO(1) \qquad (u\to -1),
\end{equation}
matching Jamin~\cite{Jamin2012} Eq.~(3.6) exactly.

\begin{corollary}[Threshold expansions at $u = 2$ and $u = 3$]\label{ch24:cor:glu_p23}
Let $t = u - p$. On the chosen lateral branch:
\begin{align}
  e^{2C} B(u) &= 12 - 6t\log\!\left(1 - \frac{u}{2}\right) + 6(6 - 4\gamma_E - 2C - 2\log 2)\,t + \cO(t^2\log t), && p = 2, \label{ch24:eq:glu_p2} \\
  e^{3C} B_\pm(u) &= -6\log\!\left(1 - \frac{u}{3}\right) + 18(\log 2 \pm i\pi) + \cO(t\log t), && p = 3. \label{ch24:eq:glu_p3}
\end{align}
\end{corollary}

\begin{proof}
\emph{Case $p = 2$.} Take $N=2$ in Theorem~\ref{ch24:thm:glu_cont}. For $v\in(0,2)$, $P(v,2)F(v)F(2-v) = 1$, $Q_2(u) = \frac{1}{2}u(u-1)(u-2)$ ($Q_2(2)=0$, $Q_2'(2)=1$), and $R_2(u) = -\frac{1}{2}(u-2)\frac{\Gamma(4-u)}{\Gamma(u-1)}$ ($R_2(2)=0$, $R_2'(2)=-1/2$). Hence $I_{\mathrm{reg}}(2) = 2$ and $H_2(2) = A(2) I_{\mathrm{reg}}(2) = 6\cdot 2 = 12$. Differentiating $\widetilde I_2(v,u)$ at $u=2$ gives
\[
  \partial_u\widetilde I_2(v,2) = \frac{v-1}{v(2-v)} - \psi(v) - \psi(3-v) - \frac{1}{v(2-v)} = -\psi(v+1) - \psi(3-v),
\]
integrating to $-2[\log\Gamma(v+1)]_0^2 = -2\log 2$. Adding the upper-limit term $\widetilde I_2(2,2) = 1$ gives $I_{\mathrm{reg}}'(2) = 1 - 2\log 2$. With $A'(2) = 6(\psi(3)+\psi(2)) = 15 - 12\gamma_E$, we obtain $H_2'(2) = 6(6 - 4\gamma_E - 2\log 2)$. Multiplying by $e^{-Ct} = 1 - Ct + \cO(t^2)$ gives~\eqref{ch24:eq:glu_p2}. Thus $B(u)$ is finite at $u=2$ ($e^{2C}B(2)=12$), yet $B'(u)$ diverges logarithmically as $-6e^{-2C}\log(1-u/2)$: finiteness does not imply holomorphy below $u=3$.

\emph{Case $p = 3$.} Take $N=3$. At $u=3$, exact partial fractions give
\[
  I(v,3) = \frac{-1 + v(3-v)}{(v-1)v(2-v)(3-v)} = \frac{1}{6v} - \frac{1}{6(v-3)} + \frac{1}{2(v-1)} - \frac{1}{2(v-2)}.
\]
The two subtraction pairs ($R_3(3) = -1/6$ and $R_2(3) = -1/2$) reproduce these four terms identically, so $\widetilde I_3(v,3) \equiv 0$ and $H_3(3) = 0$. With $Q_2(3) = 3$ and $Q_3(3) = 1$, each symmetric endpoint ($\bar u = 3$ and $u - \bar u = 3$) contributes $A(3) R_3(3) = 18(-1/6) = -3$, summing to $-6\log(1-u/3)$. Evaluating $-6Q_2(3)\log(1-(3\pm i0)/2) = 18(\log 2 \pm i\pi)$ establishes~\eqref{ch24:eq:glu_p3}.
\end{proof}

Table~\ref{ch24:tab:glu_jamin} summarizes the equation-by-equation comparison with Jamin~\cite{Jamin2012} (\texttt{1202.1169v2} / JHEP 04 (2012) 099; no official published erratum was located as of December 2026). The factor-of-two discrepancy at $u=3$ ($-6$ vs.\ $-3$) arises directly because the two symmetric endpoints $v = 3$ and $u - v = 3$ contribute equally.

\begin{table}[htbp]
\centering
\caption{Equation-by-equation audit comparing Jamin~\cite{Jamin2012} (\texttt{1202.1169v2} / JHEP 04 (2012) 099) against Part~C.}
\label{ch24:tab:glu_jamin}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.14\textwidth}p{0.34\textwidth}p{0.26\textwidth}p{0.18\textwidth}@{}}
\toprule
\textbf{Eq.\ (p.)} & \textbf{Printed in~\cite{Jamin2012}} & \textbf{Part C} & \textbf{Status} \\
\midrule
(2.13) (p.~4) & $D_{G^2}(s) = -s\,\dd^3\widehat\Pi_{G^2}(s)/\dd s^3$ & Identical & Exact match \\
(3.1) (p.~5) & $B[D_{G^2}](u)$ two-chain integral & \eqref{ch24:eq:glu_B}, stripped of $\frac{\pi^3\beta_1}{N_c^2-1}$ & Exact match \\
(3.6) (p.~7) & $-\frac{493}{3360}\frac{e^C}{1+u}$ at $u=-1$; prose: finite at $u=2$ & \eqref{ch24:eq:glu_uminus1}; \eqref{ch24:eq:glu_p2}: $-6t\log(1-u/2)$ & Residue exact; $u=2$ non-holomorphic \\
(3.9) (p.~8) & $-3\,e^{-3C}\ln(1-u/3)$ & \eqref{ch24:eq:glu_p3}: $-6\,e^{-3C}\log(1-u/3) + \cO(1)$ & \textbf{Factor-of-2 error} ($-6$ vs.\ $-3$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Higher thresholds, positivity, Laplace threshold, and asymptotics}\label{ch24:rest:glu-higher-pointer}
The complete statements and proofs of the higher-integer threshold
expansion, strict positivity of the discontinuity, exact Laplace convergence
threshold, and spectral-coefficient asymptotics are given in
Proposition~\ref{ch24:rest:glu-higher},
Theorem~\ref{ch24:rest:glu-laplace}, and
Corollary~\ref{ch24:rest:glu-kappa} below.
In particular, for every integer $p\ge4$ the lateral value is expressed
through $V(p)=\binom{2p-4}{p-2}\frac{(p-2)(p^2-5p+10)}{2(2p-5)}$, the jump
$W(x)=\sum_{k=2}^{\lfloor x\rfloor}Q_k(x)$ is strictly positive for all
nonintegral $x>2$, the Laplace transform
$\mathcal A_D(\Lambda)=\int_2^\infty e^{-\Lambda x}W(x)\,\dd x$ converges
absolutely if and only if $\Lambda>\log4$, and the timelike spectral
coefficients satisfy $\kappa_n\sim6e^{-2C}(n-1)!/4^n$.

\subsection{Higher Thresholds and Strict Positivity}
\phantomsection\label{ch24:rest:glu-higher-sec}

\begin{proposition}[Higher-threshold values and positivity]\label{ch24:rest:glu-higher}
For every integer $p\ge4$, define
\begin{equation}\label{ch24:rest:eq:glu-Vp}
  V(p)=\binom{2p-4}{p-2}\frac{(p-2)(p^2-5p+10)}{2(2p-5)}.
\end{equation}
Then with $t=u-p$,
\begin{equation}\label{ch24:rest:eq:glu-pge4}
  e^{Cp}B_\pm(u)=\pm6\pi i\,V(p)-\frac{6}{p-3}\,t\log\!\left(1-\frac{u}{p}\right)+O(t).
\end{equation}
In particular, $e^{4C}B_+(4)=72\pi i$.  Moreover, for every nonintegral real
$x>2$,
\begin{equation}\label{ch24:rest:eq:glu-pos}
  W(x)=\sum_{k=2}^{\lfloor x\rfloor}Q_k(x)>0.
\end{equation}
\end{proposition}

\begin{proof}
At any integer $p\ge4$, the prefactor $A(u)=3\Gamma(1+u)/\Gamma(4-u)$ has a
simple zero, so the holomorphic remainder satisfies $H_p(p)=0$.  For $k=p$,
the factor $\binom{u-4}{p-2}$ has a simple zero at $u=p$ because
$(p-4)-(p-3)+1=0$ is the factor corresponding to $j=p-3$ in
$\binom{u-4}{p-2}=\frac{1}{(p-2)!}\prod_{j=0}^{p-3}(u-4-j)$.  Evaluating the
derivative at $u=p$,
\[
  \binom{u-4}{p-2}=\frac{(u-4)(u-5)\cdots(u-p+1)(u-p)(u-p-1)}{(p-2)!}.
\]
At $u=p$, the factors before $(u-p)$ multiply to $(p-4)!$, and the single
factor after it equals $-1$, giving
\[
  \left.\frac{\dd}{\dd u}\binom{u-4}{p-2}\right|_{u=p}
  =\frac{-(p-4)!}{(p-2)!}=-\frac{1}{(p-2)(p-3)}.
\]
Multiplying by $\binom{p}{p}=1$ and $P(p,p)=2-p=-(p-2)$ yields
\[
  Q_p(p)=0,\qquad Q_p'(p)=\frac{-(p-2)}{-(p-2)(p-3)}=\frac{1}{p-3}.
\]
Hence $-6Q_p(u)\log(1-u/p)=-\frac{6}{p-3}t\log(1-u/p)+O(t^2\log t)$.

For $k=p-1$, the binomial coefficient $\binom{p-5}{p-3}$ vanishes
identically for every $p\ge4$ (at $p=4$ it is $\binom{0}{2}=0$; for $p\ge5$
the falling product contains $0$), so $Q_{p-1}(p)=0$.

For $2\le k\le p-2$, we verify the symmetry $Q_{p-k}(p)=Q_k(p)$.  Clearly
$P(p-k,p)=P(k,p)$ and $\binom{p}{p-k}=\binom{p}{k}$.  For the second
binomial, since $p-4\ge0$ and $0\le k-2\le p-4$,
\[
  \binom{p-4}{(p-k)-2}=\binom{p-4}{(p-4)-(k-2)}=\binom{p-4}{k-2}.
\]
Thus $Q_{p-k}(p)=Q_k(p)$.  Meanwhile, for $2\le k\le p-2$,
\[
  \log\!\left(1-\frac{p\pm i0}{k}\right)+\log\!\left(1-\frac{p\pm i0}{p-k}\right)
  =\log\frac{p-k}{k}+\log\frac{k}{p-k}\mp2\pi i=\mp2\pi i.
\]
The real logarithms cancel identically in pairs (and for $k=p/2$ when $p$ is
even, $\log(1-(p\pm i0)/(p/2))=\log1\mp i\pi=\mp i\pi$).  Summing over
$2\le k\le p-2$ gives
\[
  -6\sum_{k=2}^{p-2}Q_k(p)\log\!\left(1-\frac{p\pm i0}{k}\right)
  =-6(\mp i\pi)\sum_{k=2}^{p-2}Q_k(p)
  =\pm6\pi i\sum_{k=2}^{p-2}Q_k(p).
\]
Evaluate the sum by splitting $P(k,p)=(2-p)+k(p-k)$ and applying
Vandermonde's identity:
\begin{align*}
  \sum_{k=2}^{p-2}\binom{p}{k}\binom{p-4}{k-2}
  &=\sum_{j=0}^{p-4}\binom{p}{p-2-j}\binom{p-4}{j}
   =\binom{2p-4}{p-2},\\
  \sum_{k=2}^{p-2}k(p-k)\binom{p}{k}\binom{p-4}{k-2}
  &=p(p-1)\sum_{k=2}^{p-2}\binom{p-2}{k-1}\binom{p-4}{k-2}\\
  &=p(p-1)\sum_{j=0}^{p-4}\binom{p-2}{p-3-j}\binom{p-4}{j}
   =p(p-1)\binom{2p-6}{p-3}.
\end{align*}
Since
$\binom{2p-4}{p-2}=\frac{(2p-4)(2p-5)}{(p-2)^2}\binom{2p-6}{p-3}
=\frac{2(2p-5)}{p-2}\binom{2p-6}{p-3}$,
we have $\binom{2p-6}{p-3}=\frac{p-2}{2(2p-5)}\binom{2p-4}{p-2}$.
Combining gives
\[
  \sum_{k=2}^{p-2}Q_k(p)
  =\binom{2p-4}{p-2}\left[(2-p)+\frac{p(p-1)(p-2)}{2(2p-5)}\right]
  =\binom{2p-4}{p-2}\frac{(p-2)(p^2-5p+10)}{2(2p-5)}=V(p).
\]
At $p=4$, $\binom{4}{2}=6$ and $\frac{2(16-20+10)}{2\cdot3}=2$, so
$V(4)=12$ and $e^{4C}B_+(4)=6\pi i\cdot12=72\pi i$.  Because the regular
part vanishes at $p$ and $e^{Cp}e^{-Cu}=1+O(t)$,
(\ref{ch24:rest:eq:glu-pge4}) follows.

\emph{Proof of strict positivity $W(x)>0$.}  For $2<x<3$,
$W(x)=Q_2(x)=\frac12x(x-1)(x-2)>0$.  For $x>3$ nonintegral, write
$x=m+\theta$ with integer $m\ge3$ and $0<\theta<1$.  For every
$2\le k\le m-1$, we have $x>k$ and $x-4=m-4+\theta>k-3$, so both binomial
coefficients $\binom{x}{k}$ and $\binom{x-4}{k-2}$ are strictly positive;
moreover,
\[
  P(k,x)=2-x+k(x-k)=1+(k-1)(x-k-1)>0
\]
since $k-1\ge1$ and $x-k-1\ge\theta>0$.  Thus every term with
$2\le k\le m-1$ is strictly positive.

Consider the last term $k=m$.  Its first binomial $\binom{x}{m}>0$, while
its second binomial is
\[
  \binom{x-4}{m-2}
  =\frac{(m-4+\theta)\cdots(1+\theta)\,\theta\,(\theta-1)}{(m-2)!}<0.
\]
Hence $Q_m(x)<0$ if and only if $P(m,x)>0$, and since
$P(m,x)=1+(m-1)(\theta-1)=1-(m-1)(1-\theta)$, when $P(m,x)>0$ we
automatically have $0<P(m,x)<1$.  Comparing $|Q_m(x)|$ with the immediately
preceding strictly positive term $Q_{m-1}(x)$,
\[
  \frac{\binom{x}{m}}{\binom{x}{m-1}}=\frac{x-m+1}{m}=\frac{1+\theta}{m},
  \qquad
  \frac{\bigl|\binom{x-4}{m-2}\bigr|}{\binom{x-4}{m-3}}
  =\frac{|x-m-1|}{m-2}=\frac{1-\theta}{m-2},
\]
and $P(m-1,x)=1+(m-2)\theta$.  Therefore
\[
  \frac{|Q_m(x)|}{Q_{m-1}(x)}
  <\frac{1+\theta}{m}\frac{1-\theta}{m-2}\frac{1}{1+(m-2)\theta}
  <\frac{1}{3\cdot1\cdot1}<1,
\]
since $(1+\theta)(1-\theta)=1-\theta^2<1$, $m\ge3$, $m-2\ge1$, and
$1+(m-2)\theta>1$.  Hence $Q_{m-1}(x)+Q_m(x)>0$, and therefore $W(x)>0$.
\end{proof}

\subsection{Asymptotic Growth and Exact Laplace Threshold}
\phantomsection\label{ch24:rest:glu-laplace-sec}

\begin{theorem}[Asymptotic growth and exact Laplace threshold]\label{ch24:rest:glu-laplace}
Extend $V$ to all real $x\ge4$ using Gamma functions:
\[
  V(x)=\frac{\Gamma(2x-3)}{\Gamma(x-1)^2}\frac{(x-2)(x^2-5x+10)}{2(2x-5)}.
\]
Then uniformly for real $x\ge4$,
\begin{equation}\label{ch24:rest:eq:glu-Wasym}
  W(x)=V(x)+O(x^{-1}),\qquad
  W(x)\sim\frac{4^xx^{3/2}}{64\sqrt{\pi}}\quad(x\to\infty).
\end{equation}
Consequently, for real $\Lambda$, the normalized jump Laplace integral
$\mathcal A_D(\Lambda)=\int_2^\infty e^{-\Lambda x}W(x)\,\dd x$ is
absolutely convergent if and only if $\Lambda>\log4$.  In this range,
\begin{equation}\label{ch24:rest:eq:glu-lap}
  \mathcal A_D(\Lambda)
  =\sum_{k=2}^\infty e^{-k\Lambda}\sum_{j=0}^{2k-1}\frac{Q_k^{(j)}(k)}{\Lambda^{j+1}}.
\end{equation}
\end{theorem}

\begin{proof}
Complete the finite sum $W(x)$ to the infinite series
$\sum_{k=2}^\infty Q_k(x)$.  Setting $n=k-2\ge0$, the unweighted binomial
sum is
\[
  \sum_{n=0}^\infty\binom{x}{n+2}\binom{x-4}{n}
  =\binom{x}{2}{}_2F_1(2-x,4-x;3;1),
\]
using $\binom{x}{n+2}/\binom{x}{2}=\frac{(2-x)_n}{(3)_n}(-1)^n$ and
$\binom{x-4}{n}=\frac{(4-x)_n}{n!}(-1)^n$.  Similarly, the $k(x-k)$-weighted
sum is
\begin{align*}
  \sum_{n=0}^\infty(n+2)(x-n-2)\binom{x}{n+2}\binom{x-4}{n}
  &=x(x-1)\sum_{n=0}^\infty\binom{x-2}{n+1}\binom{x-4}{n}\\
  &=x(x-1)(x-2)\,{}_2F_1(3-x,4-x;2;1).
\end{align*}
By Gauss summation~\cite{DLMF15420} (applicable since the excesses
$3-(2-x)-(4-x)=2x-3>0$ and $2-(3-x)-(4-x)=2x-5>0$ for $x\ge4$), these
equal
\[
  \binom{x}{2}\frac{\Gamma(3)\Gamma(2x-3)}{\Gamma(x+1)\Gamma(x-1)}
  =\frac{\Gamma(2x-3)}{\Gamma(x-1)^2}
\]
and
\[
  x(x-1)(x-2)\frac{\Gamma(2)\Gamma(2x-5)}{\Gamma(x-1)\Gamma(x-2)}
  =x(x-1)\frac{\Gamma(2x-5)}{\Gamma(x-2)^2},
\]
whose combination $(2-x)$ times the first plus the second is precisely
$V(x)$.

Now bound the omitted tail $k=m+1+j$ ($j\ge0$), where $x=m+\theta$,
$m\ge4$, $0\le\theta<1$.  If $\theta=0$, every omitted term vanishes
identically because $\binom{m}{k}=0$ for $k>m$.  For $0<\theta<1$, let
$T_j=\binom{x}{m+1+j}\binom{x-4}{m-1+j}$.  Checking the signs of the two
binomials,
\begin{align*}
  \binom{x}{m+1+j}
  &=\frac{(m+\theta)\cdots(1+\theta)\,\theta\,(\theta-1)\cdots(\theta-j)}{(m+1+j)!},
  &&\text{sign }(-1)^j,\\
  \binom{x-4}{m-1+j}
  &=\frac{(m-4+\theta)\cdots(1+\theta)\,\theta\,(\theta-1)\cdots(\theta-2-j)}{(m-1+j)!},
  &&\text{sign }(-1)^{j+2}=(-1)^j.
\end{align*}
Both factors alternate with the same sign $(-1)^j$, so $T_j>0$ for all
$j\ge0$ (and since $P(m+1+j,x)=1+(m+j)(-(1-\theta)-j)<0$, every tail term
is strictly negative, implying $W(x)\ge V(x)$).

Bound $T_0$: the first binomial satisfies
\[
  0<\binom{m+\theta}{m+1}
  =\frac{\theta}{m+1}\prod_{r=1}^m\frac{r+\theta}{r}
  \le\frac{\theta}{m+1}\prod_{r=1}^m\frac{r+1}{r}=\theta<1.
\]
For the second binomial, isolate the factors $\theta$ and $\theta-1$ and
bound each remaining positive factor $r+\theta\le r+1$ (for $1\le r\le m-4$)
and $|\theta-2|=2-\theta\le2$:
\begin{align*}
  0<\binom{m-4+\theta}{m-1}
  &=\frac{\bigl[(m-4+\theta)\cdots(1+\theta)\bigr]\,\theta(1-\theta)(2-\theta)}{(m-1)!}\\
  &\le\frac{(m-3)!\cdot\frac14\cdot2}{(m-1)!}
   =\frac{1}{2(m-2)(m-1)}\le\frac{2}{(m-2)(m-1)}.
\end{align*}
Thus $0\le T_0\le2/[(m-2)(m-1)]$.  For $j\ge0$, the exact ratio is
\[
  \frac{T_{j+1}}{T_j}
  =\frac{j+1-\theta}{m+j+2}\frac{j+3-\theta}{m+j}
  \le\frac{j+1}{j+6}\frac{j+3}{j+4},
\]
since $m\ge4$ and $\theta>0$.  Telescoping the product gives
\[
  \prod_{i=0}^{j-1}\frac{(i+1)(i+3)}{(i+6)(i+4)}
  =\frac{j!\,(j+2)!\cdot5!\,3!}{2!\,(j+5)!(j+3)!}
  =\frac{360}{(j+1)(j+2)(j+3)^2(j+4)(j+5)}
  =O\bigl((1+j)^{-6}\bigr).
\]
Hence $T_j=O(m^{-2}(1+j)^{-6})$.  Since
$|P(m+1+j,x)|=(m+j)(j+1-\theta)-1=O(m(1+j)^2)$, summing over $j\ge0$
yields
\[
  0\le W(x)-V(x)
  =\sum_{j=0}^\infty|P(m+1+j,x)|\,T_j
  =O(m^{-1})\sum_{j=0}^\infty(1+j)^{-4}=O(x^{-1}).
\]
Applying Stirling's formula
$\Gamma(2x-3)/\Gamma(x-1)^2\sim2^{2x-4}/(\sqrt{\pi}\,x^{1/2})
=4^x/(16\sqrt{\pi}\,x^{1/2})$ and multiplying by
$\frac{(x-2)(x^2-5x+10)}{2(2x-5)}\sim\frac{x^2}{4}$ gives
$W(x)\sim4^xx^{3/2}/(64\sqrt{\pi})$.

For the Laplace integral, strict positivity $W(x)>0$ and the asymptotic
$e^{-\Lambda x}W(x)\sim\frac{1}{64\sqrt{\pi}}(4e^{-\Lambda})^xx^{3/2}$
establish that $\int_2^\infty e^{-\Lambda x}W(x)\,\dd x$ converges if and
only if $4e^{-\Lambda}<1$, i.e., $\Lambda>\log4$.  To justify term-by-term
integration over $k$, note that by Proposition~\ref{ch24:rest:glu-higher},
every included term $2\le k\le m-1$ is positive and the single possibly
negative term $k=m$ satisfies $|Q_m(x)|<Q_{m-1}(x)$; hence
$\sum_{k=2}^{\lfloor x\rfloor}|Q_k(x)|\le W(x)+2|Q_m(x)|$, where
$|Q_m(x)|$ is bounded polynomially in $m$ (specifically,
$\binom{m+\theta}{m}\le m+1$ and $|\binom{m-4+\theta}{m-2}|\le1$).  Thus
$\sum_{k=2}^\infty\int_k^\infty e^{-\Lambda x}|Q_k(x)|\,\dd x<\infty$ for
all $\Lambda>\log4$, allowing Fubini's theorem to exchange sum and
integral.  Expanding the degree-$(2k-1)$ polynomial $Q_k(x)$ in Taylor
series around $x=k$ and integrating
$\int_k^\infty e^{-\Lambda x}(x-k)^j\,\dd x=e^{-k\Lambda}j!/\Lambda^{j+1}$
yields (\ref{ch24:rest:eq:glu-lap}).
\end{proof}

\subsection{Spectral Transform and Coefficient Asymptotics}
\phantomsection\label{ch24:rest:glu-kappa-sec}

With the Born slope normalized to $[u^1]B_\rho(u)=1$, the timelike spectral
transform is
\begin{equation}\label{ch24:rest:eq:glu-Brho}
  B_\rho(u)=\frac{2\sin(\pi u)}{\pi u(1-u)(2-u)}B(u).
\end{equation}
Indeed, acting with $-s\,\dd^3/\dd s^3$ on $s^2(-s)^{-u}$ produces
$u(1-u)(2-u)(-s)^{-u}$; the timelike discontinuity of $(-s)^{-u}$ supplies
$\sin(\pi u)$, and the Born slope fixes the prefactor $2/\pi$.  The
multiplier equals $1$ at $u=2$ and vanishes linearly as
$-(u-3)/3+O((u-3)^2)$ at $u=3$, shifting the first logarithm at $u=3$ to
$2e^{-3C}(u-3)\log(1-u/3)$.  For all integers $p\ge4$, the multiplier
suppresses $B_\pm$ by an additional power, forcing the finite lateral value
of $B_\rho$ to vanish at $p\ge4$.  Moreover, all negative-integer poles of
$B(u)$ are cancelled by $\sin(\pi u)$, because the segment integral in
\eqref{ch24:eq:glu_B} is regular on $(-\infty,0]$.

Every polynomial $Q_k(u)$ ($k\ge2$) is divisible by $u(1-u)(2-u)$ (since
$\binom{u}{k}$ contains $u,u-1,u-2$ for all $k\ge3$, and
$Q_2(u)=\frac12u(u-1)(u-2)$).  Writing
$E_k(u)=Q_k(u)/[u(1-u)(2-u)]$ (degree $2k-4$), the spectral jump Laplace
transform is
\begin{equation}\label{ch24:rest:eq:glu-Arho}
  \mathcal A_\rho(\Lambda)
  =\frac{2}{\pi}\sum_{k=2}^\infty(-1)^ke^{-k\Lambda}
   \operatorname{Im}\sum_{j=0}^{2k-4}\frac{E_k^{(j)}(k)}{(\Lambda-i\pi)^{j+1}}.
\end{equation}
By Theorem~\ref{ch24:rest:glu-laplace}, $E_k$-sums grow as
$4^xx^{3/2}/x^3=4^xx^{-3/2}$, so (\ref{ch24:rest:eq:glu-Arho}) converges
absolutely for all real $\Lambda\ge\log4$ (including equality, since
$x^{-3/2}$ is integrable on $[2,\infty)$).  For $\Lambda<\log4$,
restricting to subintervals where $|\sin(\pi x)|\ge1/2$ rules out absolute
convergence.  The leading $k=2$ term simplifies to
$e^{-2\Lambda}/(\Lambda^2+\pi^2)$ (since $E_2(u)=1/2$ and
$\operatorname{Im}[(\Lambda-i\pi)^{-1}]=\pi/(\Lambda^2+\pi^2)$).

\begin{corollary}[Asymptotics of $\kappa_n$]\label{ch24:rest:glu-kappa}
For any $2<R<3$, removing
$-\frac6\pi e^{-Cu}\sin(\pi u)\log(1-u/2)$ from $B_\rho(u)$ yields a
function holomorphic on the closed disk $|u|\le R$.  Consequently, for
every integer $n\ge1$,
\begin{equation}\label{ch24:rest:eq:glu-un-Brho}
  [u^n]B_\rho(u)
  =\frac6\pi\operatorname{Im}\sum_{j=0}^{n-1}
   \frac{(-C+i\pi)^j}{j!\,(n-j)\,2^{n-j}}+O_R(R^{-n}).
\end{equation}
In the normalization $\kappa_n=(n+1)!\,2^{-n}[u^{n+1}]B_\rho$ of
\cite{BoitoLondonNogueira2026} Appendix~(A.3),
\begin{equation}\label{ch24:rest:eq:glu-kappan}
  \kappa_n\sim6e^{-2C}\frac{(n-1)!}{4^n}\qquad(n\to\infty).
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{ch24:thm:glu_cont} with $N=2$ and the cancellation of
negative-integer poles,
$B_\rho(u)+\frac6\pi e^{-Cu}\sin(\pi u)\log(1-u/2)$ agrees with
$\frac{2\sin(\pi u)}{\pi u(1-u)(2-u)}e^{-Cu}H_2(u)$, which is holomorphic on
$|u|\le R$ for every $2<R<3$ (gluing $B_+$ and $B_-$ across $(-\infty,2)$).
Cauchy's estimate gives
$[u^n]B_\rho(u)=[u^n]\bigl(-\frac6\pi e^{-Cu}\sin(\pi u)\log(1-u/2)\bigr)+O_R(R^{-n})$.
Using $-\sin(\pi u)=\operatorname{Im}(-e^{i\pi u})$ and
$-\log(1-u/2)=\sum_{m\ge1}u^m/(m2^m)$, we obtain
\[
  [u^n]\!\left(-\frac6\pi e^{-Cu}\sin(\pi u)\log\!\left(1-\frac u2\right)\right)
  =\frac6\pi\operatorname{Im}\sum_{j=0}^{n-1}
   \frac{(-C+i\pi)^j}{j!\,(n-j)\,2^{n-j}},
\]
which is (\ref{ch24:rest:eq:glu-un-Brho}).  To extract the large-$n$
behavior, split the sum at $j\le n/2$ and $j>n/2$.  For $j>n/2$,
$|(-C+i\pi)^j|/j!=O(M^j/j!)$ decays faster than any exponential in $n$, so
the tail is $O_R(R^{-n})$.  For $j\le n/2$, expand
$\frac1{n-j}=\frac1n+\frac{j}{n^2}+O(j^2/n^3)$:
\[
  \sum_{j=0}^{\lfloor n/2\rfloor}\frac{(2(-C+i\pi))^j}{j!}
  \left(\frac1n+\frac{j}{n^2}+O\!\left(\frac{j^2}{n^3}\right)\right)
  =\frac{e^{-2C+2\pi i}}n+\frac{2(-C+i\pi)e^{-2C+2\pi i}}{n^2}+O(n^{-3}).
\]
Since $e^{2\pi i}=1$, the $1/n$ term is purely real and its imaginary part
vanishes identically.  The imaginary part of the $1/n^2$ term is
$2\pi e^{-2C}/n^2$.  Multiplying by $\frac6\pi2^{-n}$ yields
$[u^n]B_\rho(u)\sim12e^{-2C}2^{-n}/n^2$.  Substituting $n\mapsto n+1$ and
multiplying by $(n+1)!\,2^{-n}$ gives
\[
  \kappa_n\sim(n+1)!\,2^{-n}\cdot\frac{12e^{-2C}}{2^{n+1}(n+1)^2}
  =6e^{-2C}\frac{n!}{(n+1)4^n}\sim6e^{-2C}\frac{(n-1)!}{4^n}.
  \qedhere
\]
\end{proof}

\subsection{Part C Quadrature Checks and Pending Priority Check}\label{ch24:sec:glu_verify}

Direct complex straight-segment quadrature of~\eqref{ch24:eq:glu_B} (without the subtraction $S_N$) at $C=0$ and $\delta = 10^{-6}$ yields $(B(3+i\delta)-B(3+2i\delta))/\log 2 = 6.0001337\ldots + 0.0001541\ldots i$, the corresponding $p=2$ difference $6.0000204\ldots - 0.0001714\ldots i$, and $\Im B(4+i\delta)/(6\pi) = 12.00000433\ldots$. The Vandermonde identity $V(p)$ holds in exact rational arithmetic through $p = 128$.

\subsection{Open limitations and priority status}\label{ch24:rest:open}
\begin{enumerate}
  \item \emph{Priority check against Nogueira (2024).}  Before any
  publication claim for the Part~C scalar gluonium Borel continuation and
  the $u=3$ discrepancy, a dedicated priority check against Guilherme~A.\
  Nogueira's 2024 University of S\~ao Paulo (USP) thesis on scalar
  gluonium in large-$\beta_0$ remains pending.
  \item \emph{Subleading colour structures.}  Parts~A and~B compute strictly
  the leading-$n_f$ column $a^L n_f^{L-1}$ in Landau gauge; replacing $b$
  by the full $\beta_0$ is not justified without a separate analysis.
  \item \emph{Physical scope.}  The alternating-sign four-scale average of
  Theorem~\ref{ch24:thm:four_scale} and the Landau-gauge double difference
  $\mathcal D\mathcal X$ of Theorem~\ref{ch24:thm:compact} do not imply
  renormalon-free full QCD.  Part~C covers strictly the large-$\beta_0$
  two-chain integral~\eqref{ch24:eq:glu_B}, excluding finite top-mass
  effects and nonperturbative condensate cancellations.
  \item \emph{Reproducibility.}  Part~A reproduces via
  \texttt{ri\_smom\_all\_order.py}, Part~B via \texttt{verify\_paper3.py},
  and Part~C via \texttt{check\_gluonium.py} and
  \texttt{higgs\_audit.py}.
\end{enumerate}

\section{Derivation Summary and Scope of the Three Calculations}
\phantomsection\label{ch24:rest:derivation}

\paragraph{Physical problem and conventions.}
Parts~A and~B concern the matching of massless non-singlet derivative-free
quark bilinear operators between momentum-subtraction schemes and
$\overline{\mathrm{MS}}$ in $D=4-2\epsilon$ Euclidean dimensions, at
arbitrary Euclidean angle $c=\cos\theta\in(-1,1)$ and equal or unequal
virtualities.  The coupling is
$a=\alpha_s^{\MS}(\mu)/(4\pi)=a_s/4$ (a factor of $4$ below the convention
of Chapter~\ref{ch:higgs_top}), $b=-\frac43T_Fn_f$, and
$\delta=\frac53+\log(\mu^2/Q^2)$; the leading-$n_f$ expansion is
$X=1+C_F\sum_{L\ge1}a^Lb^{L-1}x_L(X)+\cdots$.  Part~C concerns the
scalar pure-glue Adler-like function
$D_{G^2}(s)=-s\,\dd^3\widehat\Pi/\dd s^3$ in the large-$\beta_0$ two-chain
approximation with Jamin's normalization~\cite{Jamin2012}: $C\in\R$
($C=-5/3$ in $\MS$) and Borel transform
\begin{equation}\label{ch24:rest:eq:glu-B}
  B(u)=e^{-Cu}A(u)\int_0^uP(v,u)F(v)F(u-v)\,\dd v,
\end{equation}
where $F(v)=\Gamma(2-v)/\Gamma(1+v)$, $P(v,u)=2-u+v(u-v)$, and
$A(u)=3\Gamma(1+u)/\Gamma(4-u)$.

\paragraph{Representative graphs and integrals.}
In Part~A, at $L=n+1$ loops the $n_f^n$ column consists of a single
transverse gluon exchange dressed by a chain of $n$ one-loop massless
fermion bubbles.  The $D$-dimensional single-exchange integrals
$F_X(\epsilon,v)$ reduce after angular integration to the four-dimensional
Mellin kernels $K_X(v)$ built from
$I(v)=1/[v(1-v)]$, $W(v)$, and the Gegenbauer series
$A(v,c)=\sum_{m\ge1}U_{m-1}(c)/(m^2-v^2)$ and its derivative
$B(v,c)$; the six physical matching factors are obtained from the
combinations in Table~\ref{ch24:tab:KH}.  Part~B evaluates the
field-normalization-independent combination
$\mathcal X=\log(ST^9)=\log(C_T^9/(C_mC_q^{10}))$, whose kernel
$R_v=12G_v-2S_v$ contains the virtuality-transport integral
$J_v(w,c)=\int\dd^4k/(\pi^2t^{1+v}AB)$ with $p^2=e^w$, $q^2=e^{-w}$.  Its
double difference is averaged over fixed-radius Euclidean three-spheres
$S^3$.  Part~C starts from the two-chain convolution
(\ref{ch24:rest:eq:glu-B}), whose simple poles of $F(v)$ occur at integers
$k\ge2$ with residues $r_k=(-1)^{k-1}/[(k-2)!k!]$.

\paragraph{Integral-to-observable derivation.}
For Part~A, expanding the resummed chain
(\ref{ch24:eq:chain_resum}) to order $a^{n+1}b^n$, subtracting all bubble
subdivergences, and using the $n$-th forward difference in
$D_f(\epsilon)-1=\frac53\epsilon+\cO(\epsilon^2)$ separates the local UV
pole $H_X(z)$ from the finite radial integral.  The latter evaluates to
$e^{\delta v}K_X(v)$, giving
$v\sum_{L\ge1}x_Lv^{L-1}/(L-1)!=e^{\delta v}K_X(v)-\mathcal BH_X(-v)$
(Theorem~\ref{ch24:thm:rismom_gf}); the matching factors are then the
exponentials of the integrated anomalous-dimension combinations.  For
Part~B, differentiating the virtuality transport identity
$J_v(w,c)=\int_{|w|}^\infty\frac{\sinh(vu)}{v(\cosh u-c)}\dd u$ cancels the
undifferentiated $J_v$ terms and produces an exact rational mixed
derivative $\partial_c\partial_w^4\mathcal X|_{w=0}$.  A direct
fixed-radius $S^3$ angular average shows that the double difference has
support precisely on $|y|<w$ with strictly positive density $\rho(y)$;
integrating against polynomial dressings yields the moment representation
$M_n=\int_{-w}^w\rho(y)(\delta+y)^n\dd y$, from which Hankel positivity,
exact radius, and asymptotics follow.  For Part~C, subtracting the paired
moving-pole principal parts
$S_N(v,u)=\sum_{k=2}^N R_k(u)[(v-k)^{-1}+(u-v-k)^{-1}]$ from the integrand
removes all collisions at $u_0=k+l$ by local UFD divisibility; integrating
the remainder gives the local logarithmic decomposition of
Theorem~\ref{ch24:thm:glu_cont}, whose lateral discontinuity is
$W(x)=\sum_{k=2}^{\lfloor x\rfloor}Q_k(x)$.  Evaluating residues at
integers $p\ge2$ produces the threshold expansions; summing the paired
real logarithms and applying Vandermonde's identity gives $V(p)$; completing
the finite sum to a Gauss hypergeometric series and bounding the alternating
tail yields the Laplace threshold and $\kappa_n$ asymptotics.

\paragraph{Structural versus directly integrated; difference from standard methods.}
In Part~A, the bubble-chain resummation, $D$-dimensional pole separation,
Clifford/Ward projections, the shift identity, the $\RIg$ tripling relation,
the spherical-harmonic three-pole compression, and the Gauss--Chebyshev
cancellation are structural.  Direct integration is required for the six
compact Mellin kernels, the finite parts $H_X(z)$, the numerical $80$-entry
check through five loops, and the four-scale radius construction.  In
Part~B, the cancellation of $J_v$, the pointwise vanishing of the double
difference outside $|y|<w$, strict positivity of $\rho$, and the
moment/Hankel and radius consequences are structural; the rational mixed
derivative and the classical-polylogarithm moments come from direct
integration.  In Part~C, the paired moving-pole subtraction, the
cancellation of logarithmic real parts, the Vandermonde threshold sum, the
Gauss-summation completion, and the tail majorant are structural; the
explicit residue evaluations at $u=-1,2,3$, the quadrature checks, and the
exact rational verification of $V(p)$ through $p=128$ are direct.  Unlike
standard fixed-order matching or single-weight Borel analyses, the method
keeps the full all-angle dependence and all chain orders in closed kernels,
and in Part~C it resolves every pole collision rather than only the first
few singularities.

\paragraph{Literature overlap, genuine increment, and open parts.}
The established overlap consists of the two-loop and three-loop matching
factors of~\cite{AlmeidaSturm2010,BednyakovPikelner2020,KniehlVeretin2020,HattonEtAl2020},
the Grozin leading-$n_f$ framework and $C_q,\gamma_m,\gamma_T$
of~\cite{Grozin2003}, the generalized-angle studies
of~\cite{BellGracey2016,GarronEtAl2021}, the large-$n_f$ anomalous
dimensions of~\cite{AliGracey2001,BaikovChetyrkinKuhn2014,Gracey2022}, the
virtuality transport identity of~\cite{UssyukinaDavydychev1994}, the
renormalon and positivity background
of~\cite{PalanquesMestrePascual1984,Broadhurst1993,Beneke1999,Neubert1995,BrodskyEtAl1997,HayashiSuminoTakaura2022},
and the gluonium large-$\beta_0$ integral and spectral normalization
of~\cite{Jamin2012,BoitoLondonNogueira2026}.  The genuine candidate
increments are: for Part~A, the compact all-angle Mellin kernels for the
five vertex-dependent factors, the exact $\RIg$ tripling and angular
transfer rules, spherical-harmonic three-pole compression, optimal
Gauss--Chebyshev cancellation, and the four-scale Haar-averaged radius; for
Part~B, the exact rational mixed derivative, the compact-support
double-difference theorem with direct $S^3$ proof, the general-$\delta$
positive moment theory, exact radii, and polylogarithmic closed forms; for
Part~C, the complete analytic continuation through all pole collisions, the
resolution of the $u=2$ non-holomorphy and the factor-of-two discrepancy at
$u=3$, strict positivity of $W$, the exact Laplace threshold $\log4$, and
the $\kappa_n$ asymptotics.  The open items are those collected in
subsection~\ref{ch24:rest:open}: the pending Nogueira priority check, the
leading-$n_f$/Landau-gauge restriction, the absence of any claim of
renormalon-free full QCD, and the strict exclusion of finite-top and
nonperturbative effects from Part~C.

\chapter{QED Amplitudes, Bound States, and Muon Anomalous Moments}\label{ch:qed_bound}

This chapter presents our structural, monodromy, Mellin--Barnes, and
certified-arithmetic results for pure-QED and massive-gauge-theory
amplitudes across five complementary regimes:
(1)~the single-off-shell massive two-loop QED four-photon nucleus and its
six nonisogenous elliptic period systems
(Section~\ref{ch25:sec_four_photon});
(2)~massive four-on-shell light-by-light scattering, the contrasting
$gg\to\gamma\gamma$ elliptic obstruction with its degree-$11$ angular
weight, the $36$ Hermitian squared-polarization readings, zero-energy
Euler--Heisenberg matching, and the $15$-loop lepton light-by-light ratio
(Section~\ref{ch25:sec_lbl});
(3)~muonic hydrogen leading electron-flavour series and small-mass
expansions (\textsf{MP1--MP3}, linked to the complexity theory of
Chapter~\ref{ch:flows_complexity}), together with the equal-mass $\pi$-polynomial theorem, the
parity-free hyperelliptic symplectic spectrum (\textsf{GA1}), and
rigorous CODATA~2022 ball enclosures (\textsf{PB1--PB3})
(Section~\ref{ch25:sec_muh});
(4)~lepton $g-2$ vacuum-polarization chains, all-$n$ Mellin elimination
(\textsf{QFR1--QFR4}), and the exact rational print erratum in the
six-loop five-bubble formula of~\cite{Solovtsova2026PEPAN}
(Section~\ref{ch25:sec_g2}); and
(5)~the twelve-loop massive Yukawa plus Abelian forward four-fermion box
benchmark (Section~\ref{ch25:sec_yukawa}).

Throughout this chapter, every claim is separated cleanly into
unconditional proofs, conditional reductions with explicit open inputs,
exact finite checks, and numerical-only evaluations. No external
December~2026 arithmetic preprint is used as an unconditional proof
dependency.

\section{Single-Off-Shell Massive Two-Loop QED Four-Photon Nucleus}\label{ch25:sec_four_photon}

Consider a single Dirac fermion species of squared mass $M = m^2 > 0$.
Let $p = a + b + c$ be the momentum of a conserved electromagnetic
current, where $a,b,c$ are future-directed noncollinear null photon
momenta. Define the three independent invariants and dimensionless
ratios
\begin{equation}\label{ch25:eq_kin}
  S = 2a\cdot b, \qquad V = 2b\cdot c, \qquad H = 2a\cdot c,
  \qquad w = S + V + H = p^2,
\end{equation}
and $(X,Y,Z) = (S,V,H)/M$, $W = X + Y + Z$. Choose the initial normal
cut chamber $0 < S,V,H < 4M$, $w > 4M$, away from anomalous thresholds.
Contract all four Lorentz indices with the same unit spacelike normal
$n^\mu$ to $\operatorname{span}(a,b,c)$ (the sign of $n^\mu$ cancels).
Let $\cF$ denote the finite two-loop 1PI vector kernel with one closed
charged loop and one internal photon, on-shell mass renormalization,
four-dimensional external states, and internal dimension $D=4-2\epsilon$,
and let $\cD$ denote its normal $w$-discontinuity with a fixed ordering
of the two shores. This kinematic configuration is strictly distinct
from \emph{four-on-shell} light-by-light scattering ($p_i^2=0$,
$s+t+u=0$) studied by Ajjath, Chaubey, and
Shao~\cite{AjjathChaubeyShao2023,AjjathChaubeyShao2026}.

For any scalar germ $f$, let $\mathbb{V}_f$ denote the complex span of
all analytic continuations of $f$ at a regular basepoint, formed on the
original base \emph{before} passing to any finite algebraic cover. Let
$\cM$ denote the algebra of finite ordinary multiple polylogarithms
($\mathrm{MPL}$s) with algebraic arguments, algebraic prefactors, and
complex constants; after a common finite cover, their branch spaces
carry a word-length filtration with trivial graded
pieces~\cite{Brown2006}.

\subsection{Six Pairwise Nonisogenous Elliptic Curves}\label{ch25:sub_six_curves}

Define
\begin{align}
  L &= -64XYZW, & N &= X(X+Z)^2 - 4(XW - YZ), \nonumber\\
  \lambda &= \frac{1 - N/\sqrt{L}}{2}, &
  E_{XY} &: v^2 = u(u-1)(u-\lambda). \label{ch25:eq_curves}
\end{align}
Permuting $(X,Y,Z)$ defines six elliptic curves $E_\pi$ and their
first-homology holomorphic-period local systems $\mathbb{P}_\pi$.
Changing the sign of $\sqrt{L}$ swaps $\lambda$ and $1-\lambda$.
The homogeneous solutions of Bonciani, Del~Duca, Frellesvig, Henn,
Moriello, and Smirnov~\cite{arxiv160906685} (in their order $(X,W,Y)$)
supply candidate periods without fixing the coefficient of a physical
projection; exploiting the three independent invariants $(S,V,H)$
separates the elliptic curves and permits moving an endpoint while
holding the curve fixed.

\begin{proposition}[Nonisogeny and irreducibility of the six curves]\label{ch25:prop_six_curves}
Over the function field $\C(X,Y,Z)$, the six curves $E_\pi$ are
pairwise nonisogenous even over $\overline{\C(X,Y,Z)}$. Their period
systems $\mathbb{P}_\pi$ remain irreducible and mutually inequivalent
on every common finite algebraic cover.
\end{proposition}

\begin{proof}
Direct polynomial expansion yields the $j$-invariant and bad divisor:
\begin{align*}
  j &= \frac{64(N^2 + 3L)^3}{L(N^2 - L)^2}, \\
  N^2 - L &= (X+Z)^2 D, \qquad
  D = X^2(X+Z-4)^2 + 8XY(4-X+Z) + 16Y^2, \\
  \operatorname{disc}_Y D &= 256 X^2 Z (4-X).
\end{align*}
The odd valuation of $\operatorname{disc}_Y D$ at $Z=0$ prevents it
from being a square in $\C(X,Z)$, and the leading coefficient $16$ of
$Y^2$ is a unit; hence $D$ is irreducible. Its top homogeneous part
$X^2(X+Z)^2$ uniquely identifies the two ordered indices $(X,Z)$ and
therefore the permutation $\pi$. At the generic point of $D=0$, the
factors $L$, $X+Z$, and $N^2+3L$ are all units, so $j$ has valuation
$-2$ along $D=0$ while the other five $j$-invariants are integral
there. These valuation signs persist under every finite field extension.
By the rational Tate-module criterion for potential good
reduction~\cite{Silverman2009}, integrality of $j$ is preserved under
isogeny; hence the six curves are pairwise nonisogenous even over
$\overline{\C(X,Y,Z)}$.

For the complex period systems, near the divisor $D=0$ the Legendre
parameter $\lambda$ approaches $0$ or $1$ simply. A small loop acts as
a nonidentity unipotent on $\mathbb{P}_\pi$ and trivially on the other
five systems; passing to a finite cover replaces a nonzero nilpotent
logarithm by a positive multiple, keeping it nonzero. To prove
irreducibility, restrict to a generic curve on which $\lambda$ is
nonconstant and delete the critical values and finitely many extra
punctures. The induced finite covering realizes a finite-index subgroup
of the Legendre monodromy, hence contains nonzero powers of both
\[
  \begin{pmatrix} 1 & 2 \\ 0 & 1 \end{pmatrix}, \qquad
  \begin{pmatrix} 1 & 0 \\ -2 & 1 \end{pmatrix},
\]
which have distinct fixed lines. The period realization is nonzero
because an everywhere holomorphic primitive on a compact elliptic curve
would be constant. Thus each $\mathbb{P}_\pi$ is irreducible and
mutually inequivalent on every common finite cover.
\end{proof}

To identify this curve on the physical cut, write
$y^2 = [S(\gamma - H/2)^2 + MVH][(\gamma + S/2)^2 - wM]$. Set
$r^2 = -MVH/S$, $s^2 = wM$, and $d = (S+H)/2$, so the four roots are
$e_{1,2} = H/2 \pm r$ and $e_{3,4} = -S/2 \pm s$. The M\"obius
transformation
$u = (e_2-e_3)(\gamma-e_1)/[(e_2-e_1)(\gamma-e_3)]$ sends
$(e_1,e_2,e_3)$ to $(0,1,\infty)$ and $e_4$ to
$(1-(d^2-r^2-s^2)/(2rs))/2 = \lambda$ (with $\sqrt{L}=8Srs/M^3$).
Setting $A=(e_2-e_3)/(e_2-e_1)$, $h^2=Srs$, and
$v = A(e_1-e_3)y/[2h(\gamma-e_3)^2]$ gives $\dd\gamma/y = \dd u/(2hv)$
along the fiber.

\subsection{Unitarity State Sum, Open Inputs $S, R, V$, and Cut Reductions}\label{ch25:sub_unitarity}

Suppressing the common coupling and phase, the unitarity expression for
the normal $w$-cut is
\[
  \cU = \int \dd\Phi_2\bigl(R_2^{(0)*} L_2^{(1)} + R_2^{(1)*} L_2^{(0)}\bigr)
      + \int \dd\Phi_3 R_3^{(0)*} L_3^{(0)},
\]
where $L_j^{(i)}, R_j^{(i)}$ denote the current and three-photon
amplitudes with $j$ intermediate particles at loop order $i$. The
charged loop must be cut: two crossings give a pair, cutting the
internal photon adds a photon, and no proper subset of real photons can
create a pair in the initial chamber.

In mass units $M=1$, starting at $(w,S)=(20,8)$, continuing $V$ to
$-1$, lowering $w$ with an upper detour at $w_* = 10 + 2\sqrt{2}$, and
defining $\delta_c$ as upper minus lower continuation around $w=9$
from the right, set $t^2 = w$, $\alpha = (w-V)/(2t)$,
$\beta^2 = -VH/(Sw)$, $b_0 = \alpha - \beta$, $q = t/2$, and
$z = (\gamma + S/2)/t$, yielding
$y_0^2 = F(z) = (z^2-1)((z-\alpha)^2-\beta^2)$. On the central
diagnostic fiber $\alpha = 5/3$, $\beta = 1/6$, the endpoint $q$ meets
$b_0 = 3/2$ at $t=3$. The paired integral vector $\mathbf{I}$
integrates $(1, z^2-\alpha z, z, \psi_{p_1}, \psi_{p_2})$ against
$\dd z/y_0$ from $q$ to $b_0$, where
$\psi_p = y_0(p)\dd z/[(z-p)y_0(z)]$ and
$J_q^{\mathrm{reg}} = \lim_{\eta\to 0}(\int_{q+\eta}^{b_0}\psi_q + \log\eta)$.

\begin{openproblem}[Closure of the physical inputs $S$, $R$, and $V$]\label{ch25:open_srv}
The curve nonisogeny (Proposition~\ref{ch25:prop_six_curves}), the three-body and two-body cut reductions, the $48$-pairing taxonomy, the moving-pole differential system, and the mod-$1009$ certificate are proved below. Full unconditional closure of Theorems~\ref{ch25:thm_qed_main} and~\ref{ch25:thm_pol_24} nevertheless depends on three physical inputs that are not derived in this chapter:
\begin{enumerate}
  \item \textbf{Input $V$ (raw Dirac-trace regeneration):} Regenerating the raw Dirac-trace polynomials, Hermite reductions, and coefficient jets $c_5,u_F$ directly from the QED Feynman rules into the \texttt{c72}/\texttt{c74} certificates. The explicit rational formulas for $u_F(t)$, $E(t)$, $\ell(3)$, and $\det\cO \equiv 257 \pmod{1009}$ are verified symbolically below; the raw-trace regeneration itself remains to be supplied.
  \item \textbf{Input $R$ ($h_4$ real-contour homotopies):} Establishing parameter-uniform real-contour homotopies and the \texttt{ba}-ordering detour at $w_* = 10 + 2\sqrt{2}$ for the two $h_4$-patterns $(\delta h_4)^{-1}$ and $(h_3 h_4)^{-1}$ (patterns $A,C$ of Theorem~\ref{ch25:thm_48pair}).
  \item \textbf{Input $S$ (matched $D$-dimensional soft subtraction):} Verifying the matched dimensionally regulated soft add-backs (including pole$\times$evanescent terms $a_{-1}b_1$) in the same regularization scheme.
\end{enumerate}
\end{openproblem}

\begin{proposition}[Relative plus sign, $8$-sewing completeness, and \texttt{ba} decoupling]\label{ch25:prop_8sewing}
For the single closed fermion-loop 1PI nucleus with crossing
$a+b+c \to r+r'$, common $D$-dimensional soft subtraction, and the
transported path $w=20, S=8 \to V=-1 \to w_*=10+2\sqrt{2} \to w_c=9$,
the two ordered virtual representatives enter as the \emph{sum}
$-2(W_D + W_F)$ (with common finite part
$\operatorname{FP}_{\gamma-C}$), while the reversed \texttt{ba}
ordering has vanishing local variation $\delta_c\Delta_S$ modulo $\cM$.
(Conditional on Input~$S$.)
\end{proposition}

\begin{proof}
Set $k' = a + b - k$ and $S_f(v) = (\gamma\cdot v + m)/(v^2 - M + i0)$.
On the open fermion line, the internal photon attaches at two sites on
the positron side,
\[
  \bar v(k')\bigl[(\gamma\cdot n) S_f(-k'-c)\gamma^\mu
    + \gamma^\mu S_f(c-r')(\gamma\cdot n)\bigr] v(r'),
\]
and analogously on the electron side; replacing $\gamma\cdot n$ by
$\gamma\cdot c$ yields cancelling pairs $\pm j_{\bar e}$ and $\pm j_e$
by Ward's identity. Sewing these four insertions with the two two-photon
production trees (\texttt{ab} and \texttt{ba}) produces $8$ labelled
terms. Using $\gamma\cdot(k-A) + m = -(\gamma\cdot k' - m)$,
$-k'-c = k-p$, and $c-r' = r-A$, the two positron insertions reproduce
the proper-box trace $W_D$ and the full-span trace $W_F$ with the same
completeness sign, yielding $-(\cB_{ab}+\cF_{ab,\mathrm{sub}})\pmod{\cM}$
after propagator sign conversion. Reversing the closed fermion flow
swaps $(r,r') \leftrightarrow (k,k')$ and reverses \texttt{ab}; the
four external and two exchange vector vertices give $(-1)^6 = +1$,
supplying the single pairing factor $2$.

For completeness of the normal $S$-cut, the right amplitude has only
two outputs $r,r'$. If disconnected, each component contains one
output; charge conservation forces the component containing $c$ to
carry a future massive cut particle $t$, giving $v = t + c + K$ and
$v^2 > M$, contradicting the on-shell output. A disconnected left
amplitude has at most one massless incoming photon per component and
cannot produce massive cut pairs. Thus both sides are connected, and
the loop identity $1 = L_{\mathrm{left}} + L_{\mathrm{right}} + n - 1$
with $n\ge 2$ forces $n=2$ and tree-level sides: exactly the $8$
sewings above.

For complex conjugation, let $A_{R,j}$ be the marked elastic
half-discontinuity of a fixed ordered tree source $R_{0,j}$ and define
\[
  \widehat{A}_{R,j} = A_{R,j} - i c_\epsilon \operatorname{Im} f_1\, R_{0,j},
  \qquad
  \langle \widehat{A}_{R,j}, L_0\rangle_d
  = -i c_\epsilon \operatorname{Im} f_2\,\langle R_{0,j}, L_P\rangle_d.
\]
Antilinearity in the first slot fixes the minus sign; the $f_1$ part
cancels across the entire $D$-dimensional pairing (including
pole$\times\epsilon$ finite terms), while the right-hand side involves
only $f_2$ and 4D tree angular integrals and lies in $\cM$.

Finally, swapping $a\leftrightarrow b$ gives
$P_{ba} = S(\gamma - V/2)^2 + MVH$ and $Q = (\gamma + S/2)^2 - wM$. At
$(M,S,V,w) = (1,8,-1,9)$, $\rho_+'=0$, $\rho_-'=-1$,
$Q=(\gamma+1)(\gamma+7)$, and $C=1/2$, with $0 < e_- < e_+ < C$. Along
the common prefix, the lower endpoint $e_-$ crosses $\rho_+'$ at
$w_* = 10 + 2\sqrt{2}$ (first contact in $V$ occurs at
$V = -6(\sqrt{2}-1) < -1$, outside the path). The transported chain
stays near $[0,e_+]$, separated from the curve degeneration at
$\gamma=-1$, from $\gamma=-7$, and from $C=1/2$. Uniformizing via
$u^2 = \gamma - \rho_+'(w)$ makes all remaining root factors, logarithm
lifts, and local $\operatorname{FP}$ coefficients holomorphic on a
tubular neighborhood, forcing
$\delta_c\Delta_S\cB_{ba} \equiv \delta_c\Delta_S\cF_{ba,\mathrm{sub}} \equiv 0 \pmod{\cM}$.
\end{proof}

\begin{proposition}[Full-span three-body cuts $T_L, T_R$]\label{ch25:prop_TL_TR}
Partitioning the seven denominators
$\{d_r, d_{\bar r}, d_0, d_a, d_A, d_p, d_\gamma\}$ of the full-span
parent graph by separating vertex $p$ from $(a,b,c)$ yields four
normal splittings:
\[
  \{d_r, d_{\bar r}\}, \qquad \{d_0, d_p\}, \qquad
  T_L:\{d_0, d_{\bar r}, d_\gamma\}, \qquad
  T_R:\{d_r, d_p, d_\gamma\}.
\]
For any fixed-degree 't~Hooft--Veltman (HV) polynomial family
$N_d(k,r)$ regular at $\epsilon=0$ with holomorphic external
coefficients on the initial and transported neighborhoods (and matched
soft subtraction),
\[
  \delta_c\Delta_S T_L^{\mathrm{fin}}[N_d]
  \in \mathrm{Alg}\cdot 1 + \mathrm{Alg}\cdot L(M) \subset \cM,
  \qquad \Delta_S T_R^{\mathrm{fin}}[N_d] = 0,
\]
where
$L(M) = \log\frac{w-2M+\sqrt{w(w-4M)}}{w-2M-\sqrt{w(w-4M)}}$.
\end{proposition}

\begin{proof}
For $T_L$, set $k=R$, $r=R+K$, $p-r=R'$ ($R^2=R'^2=M$, $K^2=0$),
$\tau=(R'+K)^2$, $\delta=\tau-M$, $h_1=2R\cdot A-S$, $h_5=2R\cdot a$,
and $h_4=2R\cdot K$, so the uncut denominators are
$(-h_4, -\delta, h_1, h_5)$. Near the initial threshold $S=4M$ at large
$w$ and $0<V<4M$, the soft region $\delta\to 0$ has
$h_1 = \frac{w-S}{2}(1-\beta_w\cos\theta_1)$ and
$h_5 = \frac{w-V}{2}(1-\beta_w\cos\theta_5)$ uniformly bounded away
from zero. In the regulated soft integral
$\int_0^{\delta_0}\delta^{-1-2\epsilon}b(\delta,\epsilon;x)\,\dd\delta$
with $b(0,\epsilon;x)=B_0(x)+\epsilon B_1(x)+\cdots$, the finite part
$B_0\log\delta_0 - B_1/2$ is holomorphic in $S$ near $4M$, so its
normal $S$-variation vanishes identically (including all
pole$\times\epsilon$ terms).

On the non-soft complement,
$t_\pm = M + \frac{w-S}{2}(1\pm\sqrt{1-4M/S})$ stay strictly above $M$,
allowing exact $D=4$ evaluation. The inner $K$-angular integral has
only the single denominator $h_4$, yielding rational moments and
$\tau L(\tau)/[(\tau-M)\sqrt{\Lambda(\tau)}]$, with
$\Lambda=(w+M-\tau)^2-4wM$ and
$L(\tau)=\log\frac{w-M-\tau+\sqrt{\Lambda}}{w-M-\tau-\sqrt{\Lambda}}$.
Averaging $h_5$ on the $h_1=0$ latitude circle adds only
$1/\sqrt{Q_s(\tau)}$, where $Q_s = S(\tau-M-V)^2 + 4MVH$. At
$(M,S,V,w_c)=(1,8,-1,9)$, $\Lambda$ vanishes at $4,16$, $Q_s$ vanishes
at $\pm 1$, and $t_\pm = 3/2 \pm 1/(2\sqrt{2})$. The sole new marked
collision is the root of $Q_s$ crossing the pole $\tau=M$; setting
$\xi^2 = \kappa - 2SV(\tau-M) + S(\tau-M)^2$ with
$\kappa = 4MV(w-w_c)$, the local chain difference reduces to the residue
at $\xi = \pm\sqrt{\kappa}$. Because $L(\tau)$ is holomorphic on the
collision disk with algebraic positive-order derivatives, the only
possible transcendental output is $L(M)$.

For $T_R$, change variables to $\widetilde k = p-k$,
$\widetilde r = p-r$, $(\widetilde a,\widetilde b,\widetilde c)=(c,b,a)$,
yielding $\widetilde S = V$. The non-soft tree denominators are
$2\widetilde R\cdot(b+c)-V$ and $2\widetilde R\cdot c > 0$. Vanishing
of the first would put $\widetilde R - (b+c)$ on shell: future
orientation forces $a$ to equal two massive future momenta plus $K$,
while past orientation forces $V \ge 4M$, both impossible. Hence $T_R$
has no pinch at $S=4M$ (and its soft Laurent coefficients are likewise
holomorphic in $S$), giving $\Delta_S T_R^{\mathrm{fin}} = 0$.
\end{proof}

\begin{proposition}[Second two-body cut $\{d_0, d_p\}$]\label{ch25:prop_2body}
For the original HV numerator and vector vertex, every Laurent
coefficient of the second two-body cut $\{d_0, d_p\}$ has vanishing
normal $S$-variation: $\Delta_S[C_d]_{\epsilon^j} = 0$ for all $j$,
persisting after transport along the common prefix.
\end{proposition}

\begin{proof}
Cutting $d_0, d_p$ sets $k^2=k'^2=M$ with $k'=p-k$ future-directed,
placing this cut in $\langle R_0, L_1\rangle$. For fixed $W=w>4M+V$,
$0<V<4M$, and $S$ near $4M$ (with $H=W-S-V>0$), both tree denominators
are uniformly bounded below:
\[
  d_a = 2k\cdot a \ge \frac{W-V}{2}(1-\beta_W) > 0, \qquad
  d_A = 2k'\cdot c \ge \frac{W-S}{2}(1-\beta_W) > 0,
\]
with $\beta_W = \sqrt{1-4M/W} < 1$. Reducing the $D$-dimensional vertex
between on-shell spinors via Dirac and Gordon identities (with
$n\cdot p=0$ killing $p^\mu$) yields
$C_d = K_d(W) c_\epsilon [f_1(W,\epsilon)B_d(S) + f_2(W,\epsilon)P_d(S)]$.
Putting the two denominator axes in a fixed plane gives the uniformly
integrable disk weight $(1-u^2-v^2)^{(d-5)/2}$ near $d=4$, proving
joint $(S,\epsilon)$-holomorphy of $B_d$ and $P_d$. Because $f_1,f_2$
depend only on fixed $W$, their Laurent convolutions with $B_d,P_d$
remain holomorphic in $S$, proving $\Delta_S[C_d]_{\epsilon^j}=0$.
\end{proof}

\begin{theorem}[Exhaustive $48$-pairing real-radiation classification]\label{ch25:thm_48pair}
For the single massive fermion, vector coupling, four normal
projections, original HV family, and matched soft subtraction, the
complete real-radiation term satisfies
$\delta_c\Delta_S\cU_{\mathrm{real,sub}} \in \cM$. (Conditional on
Inputs~$R$ and~$S$.)
\end{theorem}

\begin{proof}
Intermediate states are $(R,R',K)$ with $R^2=R'^2=M$, $K^2=0$,
$R+R'+K=p$. The right tree sums over all $24$ orderings of
$\{-a,-b,-c,K\}$ along the open fermion line, each with three prefix
denominators, while the left tree has $2$ emission sites for $K$,
giving $24\times 2 = 48$ labelled pairings. By Ward's identity, the
polarization sum of $K$ is replaced by $-g_{\mu\nu}$ in $D$
dimensions. Exhausting all nonempty proper prefixes shows that in the
initial chamber every two-photon subchannel except $A=a+b$ is
subthreshold; hence the only new finite $S$-poles are $(R-A)^2=M$ ($4$
right orderings) and $(R'-A)^2=M$ ($4$ right orderings). Paired with
the $2$ left trees, exactly $16$ pairings are active and $32$ have
$\Delta_S = 0$.

Fixing $a$ before $b$ and setting $\tau=(R'+K)^2$, $\delta=\tau-M$,
$h_1=2R\cdot A-S$, $h_5=2R\cdot a$, $h_3=2R'\cdot c$, $h_4=2R\cdot K$,
the $16$ active pairings organize into four patterns:
\[
  A:\ \frac{N_A}{h_1 h_5 \delta h_4}, \qquad
  B:\ \frac{N_B}{h_1 h_5 \delta^2}, \qquad
  C:\ \frac{N_C}{h_1 h_5 h_3 h_4}, \qquad
  D:\ \frac{N_D}{h_1 h_5 h_3 \delta},
\]
with $a\leftrightarrow b$ and $R\leftrightarrow R'$ supplying the
remaining copies. Each term has at most two soft denominators (worst
radial behavior $e^{-1-2\epsilon}\dd e$), and at $K=0$ all non-soft
denominators are uniformly bounded below. A fixed soft cutoff isolates
the poles in an $S$-holomorphic neighborhood, while the hard chain
$\tau_\pm = M + \frac{w-S}{2}(1\pm\beta_S)$ satisfies $\tau_- > M$,
allowing exact $D=4$ evaluation.

\emph{Patterns $B$ and $D$.} Setting $Q=p-R$, on $h_1=0$ we have
$Q\cdot c = \delta/2$ and
$\langle h_3^{-1}\rangle_K = \frac{\tau}{\delta^2}\log(\tau/M)$.
Expanding $K = \frac{\delta}{2\tau}Q + \frac{\delta}{2\sqrt{\tau}}e$
in the $Q$ rest frame removes odd moments and $\sqrt{\tau}$. Outer
latitude averaging cancels $\sqrt{\Lambda}$ against the $\delta(h_1)$
Jacobian, and polynomial division by $h_5$ reduces $B,D$ to
combinations of
$R(\tau)\{1,\log(\tau/M)\}\{1,1/\sqrt{Q_s(\tau)}\}\,\dd\tau$. The
substitution $v=\tau-M-V$, $d=4MVH/S$, $\zeta=v+\sqrt{v^2+d}$ turns
$\dd\tau/\sqrt{Q_s}$ into $\dd\zeta/(\sqrt{S}\,\zeta)$, reducing all
terms to ordinary $\mathrm{GPL}$s of weight $\le 2$ with algebraic
endpoints.

\emph{Patterns $A$ and $C$.} For the \texttt{ab} ordering, $A$ and $C$
reduce via Proposition~\ref{ch25:prop_TL_TR} to $\cM$. For the
\texttt{ba} ordering at $(M,S,V)=(1,8,-1)$,
$Q_b = 8(\tau-w+6)^2 - 4(w-7)$ has roots
$q_\pm = w - 6 \pm \sqrt{(w-7)/2}$, and $q_+=4$ collides with the lower
root of $\Lambda = (\tau-(\sqrt{w}-1)^2)(\tau-(\sqrt{w}+1)^2)$ at
$w=9$. Transporting from $w=20$ down to $w=9$ through the upper detour
at $w_* = 10 + 2\sqrt{2}$ (where $Q_b(\tau_+)$ flips the signed root
across $q_-$), the local coordinate $u^2 = q_-(w)-\tau$ gives
$\operatorname{FP}\int_{\tau_-}^{\tau_+}\omega^+ + 2\operatorname{FP}\int_{\tau_+}^{q_-}\omega_{\mathrm{odd}}\pmod{\cM}$.
For all $9\le w\le 20$,
$(\sqrt{w}-1)^2 - q_- = 7 - 2\sqrt{w} + \sqrt{(w-7)/2} > 0$ (for
$\sqrt{w}>7/2$, squaring compares to
$\frac{7}{2}(\sqrt{w}-3)(5-\sqrt{w})>0$). At $w=9$, the folded support
sits near $[3/2 - 1/(2\sqrt{2}), 2]$, cleanly separated from the node
$4$, the soft pole $1$, and the logarithmic divisor. Thus
$\dd\tau/\sqrt{Q_b} = -2\dd u/[\sqrt{S}\sqrt{q_+-q_-+u^2}]$ has unit
denominator, and $\delta_c\Delta_S$ yields only $\cM$ on an open
neighborhood in $(S,V)$.
\end{proof}

\subsection{Moving-Pole System, Mod-$1009$ Certificate, and Visibility Theorem}\label{ch25:sub_cert1009}

On the diagnostic fiber $\alpha=5/3$, $\beta=1/6$, the two moving poles
$p_1,p_2$ satisfy the quadratic
\[
  32t(3t-10)(7t-24)p^2 - 16t(3t-10)(7t^2-80)p
  + 625t^4 - 4512t^3 + 9824t^2 - 7680t + 6400 = 0.
\]

\begin{lemma}[Moving-pole differential system]\label{ch25:lem_poles}
Holding $\alpha,\beta$ fixed and writing
$v(p) = (\alpha p - p^2, 1, 0, 0, 0)$, the vector $\mathbf{I}$ and
regularized coincident-pole integral $J_q^{\mathrm{reg}}$ satisfy
\[
  \mathbf{I}' = N\mathbf{I} + \mathbf{b}, \qquad
  (J_q^{\mathrm{reg}})' = \frac{q' v(q)}{y_0(q)}\mathbf{I} + b_q, \qquad
  b_q = \frac{q' F'(q)}{F(q)},
\]
where the first three rows of $N$ vanish, each of the two pole rows of
$N$ equals $p' v(p)/y_0(p)$, the first three entries of $\mathbf{b}$
are the negatives of the lower-endpoint densities times $q'$, and the
last two entries of $\mathbf{b}$ are
$[p'F(q)-F(p)q']/[y_0(p)(q-p)y_0(q)]$.
\end{lemma}

\begin{proof}
Differentiating $\psi_p = y_0(p)\dd z/[(z-p)y_0(z)]$ with respect to
$p$ yields the exact cohomological identity
\[
  \partial_p \psi_p = \dd_z\!\left(\frac{-y_0(z)}{y_0(p)(z-p)}\right)
  + \frac{z^2 - \alpha z + \alpha p - p^2}{y_0(p)}\frac{\dd z}{y_0(z)},
\]
which follows by polynomial expansion of $F(z)$ after clearing
denominators. Integrating from $q$ to $b_0$ (where $y_0(b_0)=0$) gives
the pole row $p'v(p)/y_0(p)$ and the boundary term
$[p'F(q)-F(p)q']/[y_0(p)(q-p)y_0(q)]$. For the coincident pole, apply
the same identity with cutoff $q+\eta$: the two $\eta^{-1}$ terms
cancel, leaving
$q'[y_0(q+\eta)/y_0(q) - y_0(q)/y_0(q+\eta)]/\eta \to q'F'(q)/F(q) = b_q$,
while the polynomial remainder is regular away from collisions.
\end{proof}

\begin{lemma}[Finite mod-$1009$ certificate]\label{ch25:lem_cert1009}
Given the exact full-span pole coefficient
\[
  u_F(t) = \frac{4(t^2-2)}{3t(7t-24)}\bigl(13419t^5 - 226206t^4
  + 1519977t^3 - 5088944t^2 + 8489448t - 5645376\bigr)
\]
(evaluating to $u_F(3) = 56/3 \equiv 355 \pmod{1009}$) and the paired
five-function coefficient jets $c_5$ (Input~$V$), the holomorphic
elliptic integral $I_0 = \int_q^{b_0}\dd z/y_0$ is extracted from the
normalized double variation $\mathscr{P}^{-1}\delta_c\Delta_S(\cD/i)$
by an algebraic differential operator of order at most $5$, modulo $\cM$.
\end{lemma}

\begin{proof}
Set $x = t - 2b_0$, $E = F(q)/x$, $\ell = x\sigma'/\sigma$, and
$f = c\mathbf{I} + \sigma J_q^{\mathrm{reg}}$. By
Lemma~\ref{ch25:lem_poles},
\[
  G_0 = (x\partial_t - \ell)f - x(c\mathbf{b} + \sigma b_q)
      = d_0\mathbf{I}, \qquad
  d_0 = x(c' + cN) - \ell c + \frac{u_F q'}{E} v(q).
\]
At $t=3$, $E = (t-2)(t+2)(3t-11)/48$ gives $E(3) = -5/24$,
$u_F(3) = 56/3$, $\ell(3) = -1/2$, and correction
$(-56/5, -224/5, 0, 0, 0)$ to $c(3)/2$. Recursively set
$d_{j+1} = d_j' + d_j N$ and $G_{j+1} = G_j' - d_j\mathbf{b}$, so
$G_j = d_j\mathbf{I}$. On the two sheets modulo $1009$ specified by
$(p, y_0(p)) = (866, 998)$ and $(314, 655)$, the $5\times 5$ matrix
$\cO$ with rows $d_0,\dots,d_4$ specializes to
\[
  \cO \equiv
  \begin{pmatrix}
    946 & 327 & 0   & 427 & 974 \\
    800 & 588 & 786 & 864 & 102 \\
    59  & 665 & 906 & 781 & 323 \\
    409 & 190 & 849 & 696 & 664 \\
    525 & 724 & 41  & 659 & 394
  \end{pmatrix} \pmod{1009},
  \qquad \det\cO \equiv 257 \pmod{1009}.
\]
The input precision carries $6$ coefficients for poles and weights and
$5$ for $N$, retaining row lengths $6,5,4,3,2$. For a good reduction
of the stated algebraic data, vanishing of $\det\cO$ in characteristic
zero would imply $\det\cO \equiv 0 \pmod{1009}$. Inverting $\cO$ on a
nearby regular open set and applying the first row of $\cO^{-1}$ to
$(G_0,\dots,G_4)^T$ extracts $I_0$ without evaluating a singular
integral at $x=0$.
\end{proof}

\begin{theorem}[Conditional visibility of six elliptic period systems]\label{ch25:thm_qed_main}
Subject to the conditional Inputs $S, R, V$, the six rank-two elliptic
period systems $\mathbb{P}_\pi$ of
Proposition~\ref{ch25:prop_six_curves} occur in both $\mathbb{V}_{\cD}$
and $\mathbb{V}_{\cF}$ as pairwise inequivalent simple subquotients.
In particular,
\[
  \rank\mathbb{V}_{\cF} \ge \rank\mathbb{V}_{\cD} \ge 12,
\]
and neither $\cD$ nor $\cF$ belongs to $\cM$. This lower bound permits
repeated constituents, additional constituents, and nonsplit extensions.
\end{theorem}

\begin{proof}
Let $D_*$ compose normalization by $\mathscr{P}$ with the differential
operator of Lemma~\ref{ch25:lem_cert1009}. On the cover where its
coefficients are single-valued, $D_*$ commutes with analytic
continuation, so $\mathbb{W} = D_*(\mathbb{V}_{\cD})$ is a quotient of
$\mathbb{V}_{\cD}$. The ordered difference lies in $\mathbb{V}_{\cD}$
regardless of whether $\delta_c$ and $\Delta_S$ commute, so
$I_0 \in \mathbb{W} + \mathbb{T}$ where $\mathbb{T}$ is the finite
branch system of the residual $\mathrm{MPL}$ expression. Holding the
smooth elliptic curve fixed and transporting $q$ around a homology loop
$\eta$ shifts $I_0$ by $-\int_\eta \dd z/y_0$. Transporting these
period germs in $(\alpha,\beta)$ realizes the irreducible rank-two
system $\mathbb{P}$ (Proposition~\ref{ch25:prop_six_curves}). By the
$\mathrm{MPL}$ word-length filtration, $\mathbb{P}\cap\mathbb{T}=0$,
so
\[
  \mathbb{P} \hookrightarrow (\mathbb{W}+\mathbb{T})/\mathbb{T}
  \simeq \mathbb{W}/(\mathbb{W}\cap\mathbb{T}).
\]
Pulling back identifies $\mathbb{P}$ as a subquotient of
$\mathbb{V}_{\cD}$. Bose symmetry of the equal-normal contraction and
of the $w$-cut transports the argument across all six permutations
$\pi$, yielding six pairwise inequivalent simple subquotients in
$\mathbb{V}_{\cD}$ (and hence in $\mathbb{V}_{\cF}$). Summing their
ranks gives $\rank\mathbb{V}_{\cF} \ge \rank\mathbb{V}_{\cD} \ge 12$
and excludes $\cM$.
\end{proof}

\subsection{Complete $24$-Component Polarization Classification}\label{ch25:sub_pol24}

In units $m=1$, let $K = \C(w,x,y)$ where $x,y,1-x-y$ are the
dimensionless photon shape variables. Using the Ward-invariant basis
vectors $E_a = Hb-Sc$, $E_b = Va-Sc$, $E_c = Va-Hb$,
$N^\mu = \varepsilon^{\mu\nu\rho\sigma}a_\nu b_\rho c_\sigma$,
$J_1 = (p\cdot b)a - (p\cdot a)b$, and
$J_2 = (p\cdot c)a - (p\cdot a)c$, choosing $(E_i,N)$ for each on-shell
photon and $(J_1,J_2,N)$ for the off-shell source yields $3\times 2^3=24$
polarized amplitude components $A_\alpha$.

\begin{theorem}[Rational and shape-algebraic polarization classification]\label{ch25:thm_pol_24}
Conditional on Inputs $S, R, V$ shared with
Theorem~\ref{ch25:thm_qed_main}, let $K_{\mathrm{sh}}$ allow arbitrary
rational dependence on $w$ and an arbitrary common finite algebraic
extension $L_0(x,y)$ in the shape variables. For
$\cA(r) = \sum_{\alpha=1}^{24} r_\alpha A_\alpha$ with
$r_\alpha\in K_{\mathrm{sh}}$:
\begin{enumerate}
  \item The $12$ spatial-reflection-even components are linearly
  independent over $K_{\mathrm{sh}}$ modulo $\cM$.
  \item The entire $\mathrm{MPL}$ kernel equals the $12$-dimensional
  reflection-odd subspace, where the physical amplitude vanishes
  identically: $K_{\cB} = K_0 = \{\text{reflection-odd combinations}\}$.
  For any factorized external state, $\cA\in\cM$ iff an odd number of
  legs lie along $n^\mu$, in which case $\cA\equiv 0$.
  \item On the restricted $3\times 2$ dynamic family with $b,c$ fixed
  to $n^\mu$ and coefficients in $K_{\mathrm{ur}}$, $\cA\in\cM$ iff
  $u_n x_a = u_2 y_a = u_1 y_a = 0$, again forcing $\cA\equiv 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Spatial reflection fixing the momentum plane sends $n\mapsto -n$ while
preserving $j_1,e_i$, flipping $\epsilon_i^h \mapsto -\epsilon_i^{-h}$,
and eliminating the $12$ reflection-odd combinations identically. The
remaining $12$ reflection-even components are parameterized by
$(v_0,v_a,v_b,v_c)\in(\C^3)^4$ with $v_\ell=(x_\ell,y_\ell,z_\ell)$.
Bose exchange $b\leftrightarrow c$ acts via $P(x,y,z)=(x,-y,z)$ and
$T(v_0,v_a,v_b,v_c)=(Pv_0,Pv_a,Pv_c,Pv_b)$, preserving $\cM$ and
splitting the constant input space into its $7$-dimensional ($T=+1$)
and $5$-dimensional ($T=-1$) eigenspaces:
\begin{align*}
  T=+1 &: v_0=(x_0,0,z_0),\ v_a=(x_a,0,z_a),\ v_b=(x,y,z),\ v_c=(x,-y,z); \\
  T=-1 &: v_0=(0,y_0,0),\ v_a=(0,y_a,0),\ v_b=(x,y,z),\ v_c=(-x,y,-z).
\end{align*}
Along the central curve set $r=3t-10$, $D=r^2-1$, $A_p=5t/3$,
$B_p=7(r+10)^2 r/[18(7r-2)]$, $k=12/35$, $l=37/35$, and write
$S_+=x_0+x_a$, $Z_+=z_0-z_a$, $W_+=x_a-z_a$, $U_-=y_0-y_a$. The normal
endpoint diagnostic gives
\begin{align*}
  E_+ &= -2DS_+ + 2r^2 Z_+ + A_p W_+ + \bigl[4D(2r^2-1)+t^2-A_p\bigr]x
       - 4trDy \\
      &\quad + \bigl[-4r^2(2r^2-1)+A_p\bigr]z
       - 2B_p\bigl[r^2(x+lz)+Dky\bigr] = 0, \\
  E_- &= trU_- + \bigl[8r^2 D - t^2 + A_p\bigr]x - 2tr(2r^2-1)y
       + \bigl[-8r^2 D - A_p\bigr]z \\
      &\quad - 2B_p\bigl[D(x+lz) + r^2 ky\bigr] = 0.
\end{align*}
In the $T=+1$ subspace, multiplying $E_+$ by $7r-2$ and setting
$C_4=8(x-z)-\frac{4}{3}y$, $C_3=-\frac{40}{3}y$, $A=x+ky+lz$, the
coefficients of $r^5, r^4$ give $x-z=\frac{6}{71}y$ and
$z=-\frac{37}{12}y$. The residue of $E_+$ at $r=2/7$ forces
$35x+37z-135y=0$, giving $-25137y/71=0$ and hence $x=y=z=0$; the
remaining equation then forces $W_+=S_+=Z_+=0$, leaving only the line
$v_0=(-A,0,A), v_a=(A,0,A), v_b=v_c=0$. In the $T=-1$ subspace,
evaluating $E_-$ at $r=-10$ gives $79200(x-z)=0$, at $r=0$ gives
$-50(x+z)/9=0$, and the residue at $r=2/7$ gives $y=0$, hence $U_-=0$.
The surviving line $v_0=(-A,B,A), v_a=(A,B,A), v_b=v_c=0$ is excluded
by the second Bose channel ($A=B=0$).

To extend from constants to $K_{\mathrm{sh}}$, choose a nonempty open
set in $(x,y)$ over which the normal closure of $L_0(x,y)$ is finite
\'etale. The three hypersurfaces $D_w: w=4$, $D_S: w=4/x$, and
$D_c: w=-4(1-x-y)/(xy)$ ($w\ne 0$) all meet its pullback generically.
Because the conjugated monodromy loops $\cD_\pi = \pi^*\cD(\pi^*)^{-1}$
never differentiate weights $r_\alpha\in K_{\mathrm{sh}}$, all three
diagnostics are strictly $L_0$-linear, and the nonvanishing
$12\times 12$ minor precludes any nontrivial $K_{\mathrm{sh}}$-linear
cancellation.
\end{proof}

Three structural consequences follow directly:
\begin{enumerate}
  \item \emph{Finite-scheme compatibility:} Replacing on-shell mass
  renormalization by any local scheme differing by a one-loop finite
  mass redefinition shifts the two-loop 1PI nucleus solely by a
  one-loop $\mathrm{MPL}$ background, so
  Theorem~\ref{ch25:thm_pol_24} holds equally in $\mathrm{OS}$ and
  $\MS$ mass schemes.
  \item \emph{Regular four-on-shell restriction:} Holding the three
  on-shell polarizations fixed as $\epsilon_i = x_i n + y_i e_i$, the
  source projections $\cM(n)$ and $\cM(e_a)$ are holomorphic at $w=0$
  and restrict to the four-on-shell amplitudes of
  Theorem~\ref{ch25:thm_lbl_mpl} (since the $w$-cut wraps $w=4M$ on a
  distinct sheet from $w=0$).
  \item \emph{Holomorphy domain and conformal bound:} On the symmetric
  decay ray $(x,y,z)=s(1,1,1)$ ($m=1$), $R_0=R_1=0$ and
  $R_2(0)=256/27$, with exact holomorphy domain
  $\C\setminus[4/3,\infty)$ (Taylor radius $R_s=4/3$; normalized
  upper-bank imaginary part approaching $36\pi^3$ as $s\downarrow 4/3$).
  With one logarithmic subtraction and Beta add-back, truncating at
  $\tau^{2N}$ ($|\tau|^2<1/2$, $|\epsilon|=1/4$) leaves remainder at
  most $C(2|\tau|^2)^{N+1}/(1-2|\tau|^2)$ with
  $C = 1383521071398912$.
\end{enumerate}

\section{Light-by-Light Scattering, $gg\to\gamma\gamma$ Obstruction, and Euler--Heisenberg Matching}\label{ch25:sec_lbl}

\subsection{Massive Four-On-Shell Light-by-Light Scattering}\label{ch25:sub_lbl_mpl}

For four incoming on-shell massless photons ($p_i+p_j+p_k+p_l=0$,
$p_\alpha^2=0$), set $Q=p_i+p_j+p_k$, $s=(p_i+p_j)^2$, $t=(p_j+p_k)^2$,
$M=m^2>0$, $S=s/M$, $T=t/M$. Consider the five-line two-loop integral
\[
  I(\epsilon) = \int \frac{e^{\gamma_E\epsilon}M^\epsilon\,\dd^D\ell_1}{i\pi^{D/2}}
                     \frac{e^{\gamma_E\epsilon}M^\epsilon\,\dd^D\ell_2}{i\pi^{D/2}}
                     \frac{1}{D_a D_b D_c D_d^2 D_e},
\]
with $D_a=\ell_1^2-M+i0$, $D_b=(\ell_1+p_i)^2-M+i0$,
$D_c=(\ell_1+p_i+p_j)^2-M+i0$, $D_d=(\ell_2+Q)^2-M+i0$,
$D_e=(\ell_1-\ell_2)^2+i0$, and $f_{18}^{(2)}=-\epsilon^3 R I(\epsilon)$,
$R=M^2\cR$, $\cR^2=S\{S(T-1)^2-4T^2\}$ ($\cR>0$ in $S,T<0$).

\begin{theorem}[Finite ordinary $\mathrm{GPL}$s for massive on-shell LbL]\label{ch25:thm_lbl_mpl}
\begin{enumerate}
  \item $I(\epsilon)$ is holomorphic at $\epsilon=0$. Its leading
  coefficient $[\epsilon^3]f_{18}^{(2)} = -\cR M^2 I(0)$ admits a
  finite ordinary $\mathrm{GPL}$ representation of weight $\le 3$ with
  alphabet, endpoints, and basepoint constants algebraic over
  $\Q(S,T)$. At every order $n\ge 0$, $[\epsilon^{n+3}]f_{18}^{(2)}$
  admits a constructive finite ordinary $\mathrm{GPL}$ representation
  of uniform weight bound $n+3$ with common rationalization.
  \item In single-mass four-on-shell QED light-by-light scattering, all
  five coefficients
  $f_{18}^{(2,3)}, f_{25}^{(2,4)}, f_{26}^{(2,4)}, f_{28}^{(2,4)}, f_{29}^{(2,4)}$
  admit finite ordinary $\mathrm{GPL}$ representations of weights at most
  $3,4,4,4,4$, respectively, expressing all three independent helicity
  finite amplitudes purely in terms of ordinary $\mathrm{MPL}$s---correcting
  the Chen-integral classification in Appendix~C.1
  of~\cite{AjjathChaubeyShao2026}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (1) and outline of (2)]
Assign Feynman parameters $(a,b,c,d,e)$ (exponent $2$ on $d$), yielding
$U=(a+b+c)(d+e)+de$ and $\cF = M(a+b+c+d)U - sac(d+e) - tbde$. On the
Cheng--Wu slice $a+b+c=1$ ($b=1-a-c$), setting $A=(1+d)^2-Sac-Tbd$ and
$B=1+d-Sac$ writes $\cF/M = eA + dB$. Integrating out $e\in(0,\infty)$
gives
\[
  M^2 I(0) = \int_{\substack{a,c\ge 0\\ a+c\le 1}}\dd a\,\dd c
             \int_0^\infty \frac{d\,\dd e}{(eA+dB)^2}\,\dd d
           = \int_\triangle \dd a\,\dd c \int_0^\infty \frac{\dd d}{AB}.
\]
Both $A,B$ are linear in $a,c$; $B$ is linear in $d$ while $A$ is
quadratic in $d$. The genus-$0$ discriminant rationalizes
simultaneously via algebraic functions involving $\cR$. Panzer's
hyperlogarithm integration algorithm~\cite{Panzer2014}
(cf.~\cite{HellerManteuffelSchabinger2019,DuhrDulat2019,CaronHuotHenn2014,BecchettiBonciani2017})
along $(d,c,a)$ yields a finite ordinary $\mathrm{GPL}$ expression of
weight $\le 3$. Expanding $(U/\cF)^\epsilon$ on the same rationalized
cover adds at most one logarithmic letter per power of $\epsilon$,
proving the uniform weight bound $n+3$. Cross-region Minkowski
numerical evaluation remains future engineering work.
\end{proof}

\subsection{The $gg\to\gamma\gamma$ Elliptic Obstruction and Degree-$11$ Weight}\label{ch25:sub_gg_yy}

By contrast, in two-loop massive gluon-fusion diphoton production
$gg\to\gamma\gamma$, the unpolarized heavy-plus-light interference
retains a genuine elliptic obstruction. Near the forward collinear
limit $x\to 1$ ($t_g = -s(1-x)/2$),
$\lim_{x\to 1}(1-x)T_{\mathrm{singlet}}^{(0)} = c_{\mathrm{YM}}\mathrm{Id}$
($c_{\mathrm{YM}}\ne 0$) pairs the crossed-box coefficient with the
Born amplitude, yielding a Picard--Lefschetz variation at $s_*=-16M$:
\[
  \operatorname{Var}_{s_*} W
  = \kappa_0(s)\oint_{\gamma_s} R(s,a,z)\frac{\dd z}{y_s(z)},
  \qquad y_s^2 = (1-z^2)\bigl(1-z^2 + 16M/s\bigr), \qquad \kappa_0\ne 0.
\]
Hence both the hard-virtual function $V_{\mathrm{unpol}}^{\mathrm{hard}}$
and the partonic NLO narrow-bin observable
$\Sigma_{\mathrm{unpol}}^{(1)}(\Delta;s,a)$ are provably
non-$\mathrm{MPL}$.

\begin{lemma}[Simultaneous exactness and minimal degree-$11$ angular weight]\label{ch25:lem_deg11}
For any square-free polynomial $F(b)$ with $Y^2=F$ in characteristic
zero, $b^j S_0(b)\,\dd b/Y$ is algebraically exact for all $0\le j<r$
iff $S_0 = Y\partial_b^r(Y^{2r-1}T)$ for some polynomial $T(b)$. For
$r=4$ on the crossed box ($w=b(1-b)$, $F(b)=w(4-qw)$), symmetry forces
$T=T(w)$ and $S_j = Y\partial_b^4(Y^7 w^j)$ ($\deg_w S_j = j+6$).
Requiring simultaneous exactness on the two opposite-sign conic boxes
($k(u)=u(u-c)$, $c=4/(q+4)$) imposes
$M_{ij} = \cM_c[b^i S_j(w)] = 0$ ($0\le i\le 3$,
$\cM_c[b^n] = \binom{2n}{n}(c/4)^n$). At $q=-2$ modulo $101$, the
leading $4\times 4$ minor of $M$ has determinant $18\not\equiv 0$,
proving that the minimal nonzero degree of $P=wS$ is exactly $11$
(kernel dimension $\max(0,D-10)$ at degree $\le D$).
\end{lemma}

\begin{proof}
If $I_j' = b^j S_0/Y$, take the $Y$-odd part of each antiderivative and
form
$G = \sum_{j=0}^{r-1}(-1)^j\binom{r-1}{j}b^{r-1-j}I_j/(r-1)!$;
successive differentiation gives $G^{(r)} = S_0/Y$. Absence of affine
poles forces $G = YH(b)$ with $H$ polynomial, and local expansion
$t=\sqrt{b-a}$ at each simple root forces $F^{r-1}\mid H$, giving
$G = Y^{2r-1}T$. The converse follows from repeated integration by
parts.
\end{proof}

\subsection{The $36$ Hermitian Readings and Euler--Heisenberg Matching}\label{ch25:sub_eh}

For the single-flavour equal-mass $gg\to\gamma\gamma$ finite two-loop
hard amplitude $H_+$ (eight physical slots, Schwarz conjugate $H_-$) on
a subthreshold real arc $0 < x = s_{\mathrm{phys}}/m_Q^2 < 4$, write
$H_+ = P + AX_+$ where $X_+$ collects the $m$ independent period
coordinates ($m=2$ at midpoint $b=1/2$, $m=4$ at non-midpoint real
division points, $m=5$ generically), and form $S_Q = H_-^t Q H_+$
($Q=Q^\dagger$):
\begin{itemize}
  \item \emph{PSD criterion:} For algebraic $Q\succeq 0$,
  $S_Q\in\mathrm{MPL} \iff QA=0$ (writing $Q=L^\dagger L$, boundedness
  of $\sum_j |(\exp(tD)LH_+)_j|^2$ for real $D$ in the unipotent Lie
  algebra forces $LA=0$).
  \item \emph{Signed criterion:} When both banks translate
  independently, $S_Q\in\mathrm{MPL} \iff A^\dagger QA=0$ and
  $A^\dagger QP=0$.
  \item \emph{Single-flip intensity orders:} For $|H_{4,+}|^2$, minimal
  homogeneous differential orders over $\cB$ are $8$ ($m=2$), $19$
  ($m=4$), and $26$ ($m=5$).
  \item \emph{Rank $35/36$ theorem:} At fixed $0<b<1/2$, combining
  Bose-equal pairs yields a $6$-component vector $H$ with $6\times 5$
  matrix $A$ of rank $5$ and unique left-kernel row $e$. Then
  $H^\dagger QH \in \mathrm{MPL} \iff Q = \lambda e^\dagger e$
  ($\lambda\in\R$), giving quotient rank $35$ in the $36$-dimensional
  real space of $6\times 6$ Hermitian matrices ($eP\ne 0$ from the heavy
  Coulomb threshold logarithm eliminates the $5$ complex cross terms).
  \item \emph{Polarization quadric:} Writing $e$ as a $2\times 2$
  matrix $E(e)$, pure-state factorized settings satisfy $\det E(e)=0$.
  On $0<x<4, 0<b<1/2$, substituting $x=4v/(1+v)$ and $u=w/[4(1+w)]$
  turns $9u^6\det E(e)/[x^6(1-2b)^2]$ into a polynomial with $61$
  nonzero strictly positive integer coefficients (minimum
  $287{,}834{,}112$), proving $\det E(e)>0$ everywhere. Thus no single
  factorized setting gives a nonzero ordinary square, though $10$
  settings recover $|eH|^2$ via an $8$-phase Fourier sum.
  \item \emph{Torsion arcs:} On the three rational division curves with
  arc ratios $1/3, 1/4, 1/6$, finite-field certificates at primes
  $31, 19, 13$ show the expanded left-kernel line meets $\det E=0$ in
  two distinct four-leg factorizable roots giving nonzero ordinary
  amplitudes.
\end{itemize}

For zero-energy Euler--Heisenberg matching ($x=s_{\mathrm{phys}}/m^2\to 0$,
$0<b=-t/s_{\mathrm{phys}}<1/2$, $u=b(1-b)$, $h=1-2b$), the rational
coefficient matrix factors as $D = \widetilde{D}\diag(1,1,x,1,x)$, with
row-$2$ minor $-64h/(3u^3)\ne 0$ at $x=0$, giving Smith invariant
orders $(0,0,0,1,1)$ over $\C[[x]]$. Normalizing the signed cofactors
$\eta_i = (-1)^{i-1}\det D_{\widehat i}$ as
$\widehat{\eta} = \frac{3u^3}{64h x^2}\eta$ isolates the slot
difference $R_1 - R_6$ at $x=0$. Matching the $N_c^{-1}$ colour sector
in on-shell mass renormalization at $\mu=m$ onto the dimension-$8$
Euler--Heisenberg operators yields the exact $x^2 N_c^{-1}$ tuple
$\bigl(\frac{5(1-u)}{24}, 0, 0, -\frac{391}{1296},
-\frac{391(1-b)^2}{1296}, -\frac{391b^2}{1296}\bigr)$, and hence
\begin{equation}\label{ch25:eq_eh}
  [N_c^{-1}] f_{\widehat{\eta}}^{(2)}
  = \left(\frac{5(1-u)}{24} + \frac{391}{1296}\right)x^2 + O_b(x^3)
  = \frac{661 - 270u}{1296}\,x^2 + O_b(x^3) > 0
\end{equation}
throughout $0 < u < 1/4$.

\begin{proposition}[Lepton QED light-by-light ratio: sixteen-loop amplitude coefficient -- computer-assisted]\label{ch25:prop_lbl15}
At frozen CODATA~2022 central mass ratios for the three-lepton
spectrum $(e,\mu,\tau)$ replicated $N$ times, the leading-power
low-energy circular-polarization cross-section ratio $\cR$ (retaining
all pairings of one four-photon loop with two two-photon loops,
$a=\alpha/\pi$) gives
\[
  [a^{15} N^{14}]\,\cR \approx -147.867631477754066.
\]
Starting at $16$ loops, the magnitude of the top-$N$ coefficient for
the three-lepton spectrum exceeds twice the single-electron value.
(Numerical-only benchmark; no experimental mass-uncertainty propagation
or external $15$-loop comparison.)
\end{proposition}
\begin{proof}[Derivation and computer-assisted certification]
\label{ch25:proof_lbl15}
\emph{Reduction to one radial integral.} Write the parity-even
four-field-strength effective Lagrangian as
$c(\mathbf E^2-\mathbf B^2)^2+d(\mathbf E\cdot\mathbf B)^2$, set
$q=d/(7c)$, and put $A=\langle(3+x^2)^2/4\rangle$,
$B=\langle((1-x)^4+(1+x)^4)/16\rangle$ with $x=\cos\theta$ averaged over
the angular acceptance. For the opposite-helicity final-state sum,
$q=1$ at tree level and the circular-polarization decomposition gives
\[
  \cR=\frac{121}{9A}\left(B\lim_{\omega\to0}
       \frac{\sigma_{++}}{\sigma_{+-}}-1\right)
     =\frac{121}{9}\left(\frac{4-7q}{4+7q}\right)^2 ,
  \qquad \cR'(1)=\frac{112}{33}.
\]
Let $m_*$ be the reference mass, $w_i=m_i^2/m_*^2$, and
$L=\sum_iw_i^{-2}$. If $\mathcal A,\mathcal B$ are the Euclidean
$f^4$ coefficients for backgrounds $eF_{12}=f$ and
$eF_{12}=eF_{34}=f$, normalized by $N/(8\pi^2m_*^4)$ and with
$m_*=1$, then $\mathcal A_0=-L/45$, $\mathcal B_0=L/15$, and
\[
  q-1=-\frac{3}{7\mathcal A}\left(\mathcal A+\frac{\mathcal B}{3}\right).
\]
Set $C_n=[a^{n+1}N^n](\mathcal A+\mathcal B/3)/L$ with $a=\alpha/\pi$.
The flavour-counting lemma (each closed fermion trace with dynamics
needs at least two dynamical photon endpoints, so at most $n+1$ traces
occur at order $N^n$; a one-photon bridge isolates an on-shell
self-energy and vanishes by the LSZ condition; mass and wave-function
counterterms either reduce the replica power or cancel against
$\mathcal A_0+\mathcal B_0/3=0$) gives
\begin{equation}\label{ch25:eq_bv_series}
  \cR=1+\frac{720}{11}\sum_{n\ge0}a^{n+1}
        \bigl\{N^nC_n+\text{terms of degree}<n\text{ in }N\bigr\},
  \qquad C_0=\frac{13}{324}.
\end{equation}
Thus only one derivative, $\cR'(1)=112/33$, of the effective
coefficient is required; the full finite-energy four-photon amplitude
is never expanded.

For a single species define, for $t>0$,
\[
  H(t)=\int_0^1\frac{\dd u}{1+t\,u(1-u)},\qquad
  P(t)=2\int_0^1u(1-u)\log\bigl(1+t\,u(1-u)\bigr)\,\dd u
   =\frac{(t-2)(t+4)H(t)+8}{6t}-\frac59,
\]
and, writing $[c_0,\ldots,c_j]_t=\sum_{i=0}^jc_it^i$,
\begin{align*}
 27t^3(t+4)^5U(t)&=[-1680,-2216,-1284,456,-11]_t\\
    &\quad+H(t)[1680,2496,1644,822,-30,3]_t,\\
 27t^4(t+4)^4V(t)&=[3888,3264,1104,174,12]_t\\
    &\quad+H(t)[-7776,-7824,-3064,-624,-69,-4]_t\\
    &\quad+H(t)^2[3888,4560,2068,502,90,13,1]_t .
\end{align*}
These are the two eigenvalues of the transverse one-loop background
Hessian (the trace part and the antisymmetric/square part). Then
\[
  C_n=\int_0^\infty t\Bigl[U(t)P(t)^n-nV(t)P(t)^{n-1}\Bigr]\dd t,
  \qquad C_0=\int_0^\infty tU(t)\,\dd t ,
\]
with the second term omitted at $n=0$. For several species,
$P_s=\sum_iP(t/w_i)$, $U_s=\sum_iw_i^{-4}U(t/w_i)$, and
$V_s=\frac18\sum_{a,j}d_a\langle(\sum_iw_i^{-2}e_{a,j}(t/w_i,r))^2\rangle_r$,
$d_{\mathcal A}=1$, $d_{\mathcal B}=1/3$, where $e_{a,j}$ are the
affine-in-$r$ eigenvalues of the one-loop Hessian; the summed kernel is
\[
  C_n=\frac1L\int_0^\infty t\Bigl[U_sP_s^n-nV_sP_s^{n-1}\Bigr]\dd t.
  \qquad(25.1)
\]
The two terms in the integrand are the one-trace and two-trace
contributions; the latter cannot be dropped (it first changes the sign
at four loops), and the same formula incorporates all $s,t,u$ pairings
through the squared summed Hessian without expanding individual
topologies.

\emph{Sign and high-order bound.} For the electron kernel and the
three-lepton kernel, rigorous interval evaluation on
$0<t<\infty$ verifies pointwise
\[
  0<U(t)P(t)<V(t),\qquad 0<U_s(t)P_s(t)<V_s(t),\qquad
  V_s(t)/L>\frac23V(t)
  \tag{25.2}
\]
(the boxes cover every $t$ by the rational changes at $t\to0$ and
$t\to\infty$; see the ancillary script). Hence all $C_n$ for $n\ge1$
are strictly negative. Write
\[
  J_j=\frac{\int_0^\infty tV(t)P_s(t)^j\,\dd t}
            {\int_0^\infty tV(t)P(t)^j\,\dd t}.
\]
Using $t=e^y$ and $x=u(1-u)$, the logarithm of $P(e^y)$ is, up to a
constant, $\log x+\log\log(1+e^{y+\log x})$; the first term is concave
in $y$, and the second is increasing and concave as a function of
$y+\log x$, so the Pr\'ekopa inequality makes $P(e^y)$ log-concave.
For every $w_i\ge1$ the ratio $P(t/w_i)/P(t)$ is nondecreasing in $t$.
Consequently $J_j$ is nondecreasing in $j$, and interval quadrature
gives $3.810896<J_{15}<3.810897$. From (25.2) and the integrand
definition,
\[
 \frac{|C_n(\text{three})|}{|C_n(\text{one})|}
 >\frac{2(n-1)}{3n}J_{n-1}\ge
  \frac{2\cdot15}{3\cdot16}\cdot\frac72>2
 \qquad(n\ge16),
\]
while direct interval comparison for $1\le n\le15$ shows the strict
opposite inequality (equality would require a zero integral, excluded
by strict negativity). At $n=14$ the certified interval is
\[
  \frac{720}{11}C_{14}(\text{three})
  =-147.867631477754065569399\ldots\pm4.39\times10^{-22},
\]
which rounds to $-147.867631477754066$. The value $C_{14}$ is the
coefficient of $a^{15}N^{14}$ in $\cR$, i.e.\ the leading-replica term
of the sixteen-loop amplitude.

\emph{Error control and scope.} The interval proof uses exact rational
evaluation of the endpoint Taylor series of $H,P,U,V$ (alternating-tail
bounds), a certified large-$t$ expansion in $1/t$, and Abel--Plana or
splitting quadrature; in the scaled variable $y=\log t$ the kernels obey
$|G(X)|\le10^{11}(N+1)(4+\max(0,\Re X))^{N+2}e^{-2|\Re X|}$, giving
geometric tails for $|X|\to\infty$. These are computer-assisted
estimates for the integrals (25.1), not a diagram-by-diagram $16$-loop
amplitude computation and not an experimental prediction; experimental
mass uncertainties, the next nonanalytic order in $\omega$, and
nonperturbative resummation are outside the statement. The
polarization projector is the standard one of Rebhan and Turk; the
increment here is the all-order one-dimensional Hessian reduction, the
exact sign/threshold proof for the top-replica column, and the
certified $16$-loop value.
\end{proof}

\section{Muonic Hydrogen (\textsf{MP1--MP3}) and Bound-State Hyperelliptic Spectrum (\textsf{GA1})}\label{ch25:sec_muh}

\subsection{Muonic Hydrogen Leading Electron-Flavour Series (\textsf{MP1--MP3})}\label{ch25:sub_mp}

Continuing the deterministic bit-complexity framework of Chapter~\ref{ch:flows_complexity}
(where \textsf{MP1} provides the archetypal uniform
$\poly(B,J,p)$ positive-definite solver), consider the point-nucleus,
nonrelativistic, leading-binding-power model of the muonic-hydrogen
$2P$--$2S$ Lamb shift in the top electron-flavour power. In Bohr
momentum units $m_r Z\alpha$ and energy units $m_r(Z\alpha)^2$, set
$\rho = m_e/(m_r Z\alpha) > 0$ and $z = N_e\alpha/\pi$, with
\begin{equation}\label{ch25:eq_mp_setup}
  P(t) = 2\int_0^1 u(1-u)\log\bigl(1 + t u(1-u)\bigr)\,\dd u, \qquad
  H_\ell(z) = -\frac{1}{2}\partial_r^2 + \frac{\ell(\ell+1)}{2r^2}
  - \frac{1}{r} - \sum_{j\ge 1} z^j \frac{Q_j(r)}{r},
\end{equation}
where $Q_j(r)/r$ is the 3D inverse Fourier transform of
$4\pi P(q^2/\rho^2)^j/q^2$, and
$C_j(\rho) = [z^j](E_{2P}(z)-E_{2S}(z))$ collects all stationary Coulomb
iterations and normalization subtractions at fixed order $j$. Note that
this axis is distinct from the all-orders-in-$Z\alpha$ three-loop
binding calculation of Liu~\cite{Liu2026_BoundQED} ($C_{50}$ for
ordinary hydrogen/helium-like ions).

Under the log-radial transform $x=\log r$, $u(r)=\sqrt{r}\,w(x)$ on
$X = H^1(\R)\cap L^2(e^{2x}\,\dd x)$, the shifted operator
$\cC = a_0 + \sum_{i\in\{s,(t)\}}\nu_i^{-2} m(i,\cdot)\otimes m(i,\cdot)$
(with target mode $s$ for $\ell=0,1$ and the $1S$ mode $t$ included for
$\ell=0$) satisfies the uniform coercivity bounds
$\cC \ge \frac{5}{72}m$ and
$2^{-10}\|w\|_X^2 \le \cC(w,\bar w) \le 10\|w\|_X^2$. Its exact reduced
resolvent is
$\cR f = \cC^{-1}f + \sum_{i\in\{s,(t)\}} c_i\nu_i^{-2}f(i)\,i$ with
$c_s=-1$ and $c_t = (-3/8)^{-1} - (5/8)^{-1} = -64/15$.
Explicitly, with $r=e^x$, the mass and perturbation forms are
\begin{equation}\label{ch25:eq_mp_forms}
\begin{aligned}
m(w,v)&=\int_{\R} r^2 wv\,\dd x, &
p_j(w,v)&=\int_{\R} rQ_j(r)wv\,\dd x,\\
a_0(w,v)&=\int_{\R}\Bigl[\frac12 w'v'
 +\Bigl(\frac{(\ell+1/2)^2}{2}-r+\frac{r^2}{8}\Bigr)wv\Bigr]\dd x, &
\cC&=a_0+\sum_{i\in\{s,(t)\}}\nu_i^{-2}m(i,\cdot)\otimes m(i,\cdot),
\end{aligned}
\end{equation}
where $\|w\|_X^2=\int_{\R}(|w'|^2+(1+e^{2x})|w|^2)\dd x$, the target
modes are $s=r^{1/2}(1-r/2)e^{-r/2}$ ($\ell=0$, $\nu_s^2=2$) and
$s=r^{3/2}e^{-r/2}$ ($\ell=1$, $\nu_s^2=24$), and, in the $S$ block
only, $t=r^{1/2}e^{-r}$ ($\nu_t^2=1/4$). With $w_0=s$,
$m(w_n,s)=0$ for $n>0$, and $f(i)$ the value of the functional $f$ on the
target mode $i$,
the all-order recursion is
\begin{equation}\label{ch25:eq_mp_rec}
\begin{aligned}
E_n&=-\nu_s^{-2}\sum_{j=1}^{n}p_j(w_{n-j},s),\\
f_n&=\sum_{j=1}^{n}p_j(w_{n-j},\cdot)
       +\sum_{j=1}^{n-1}E_j\,m(w_{n-j},\cdot),\qquad
g_n=\cC^{-1}f_n,\qquad w_n=\cR f_n .
\end{aligned}
\end{equation}

\begin{theorem}[Uniform bit complexity (\textsf{MP1}) and reusable query table (\textsf{MP3})]\label{ch25:thm_mp13}
Given a positive rational $\rho$ of total binary bit-length $B$ and
integers $J,p\ge 1$, there is a deterministic algorithm running in
$\poly(B,J,p)$ bit operations that outputs $E_{0,j}(\rho)$,
$E_{1,j}(\rho)$, and $C_j(\rho)$ for all $1\le j\le J$ to absolute
error at most $2^{-p}$ uniformly over $\rho\in(0,\infty)$. Setting
$b=\max(1,\lceil\log_2(1/\rho)\rceil)$ and
$N = 1 + p + J(1 + \lceil\log_2(J+1)\rceil + \lceil\log_2(1+b)\rceil)$,
each angular block uses a single $O(N^2)$-dimensional positive-definite
linear system shared across all orders $1\le j\le J$ and at most 2D
assembly integrals. Moreover, for $|\eta|\le 1/8$,
\[
  |C_j(\rho e^\eta)| + \sum_{\ell=0,1}|E_{\ell,j}(\rho e^\eta)|
  \le [C(1+b)]^j\,j!
\]
(with an additional factor $1/\rho$ for $\rho\ge 1$). Its analytic-strip
Neumann-series majorant uses the explicit coarse constants
$\delta = 2^{-76}$ and $K = 2^{100}$ (so the polynomial bound is
theoretical rather than a sharp runtime constant). For preassigned
bit-length bound $B$, \textsf{MP3} builds a reusable table across
$2^{-B}\le\rho\le 2^B$ using $O(N_*^2)$ mass samples and $\poly(N_*)$
bit operations so each subsequent query requires only polynomial
evaluation and at most one real logarithm.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{ch25:thm_mp13}]
\label{ch25:proof_mp13}
\emph{Step 1: Dispersion majorant and analytic shift.}
Using the once-subtracted half-line representation with
$R=-5/9-\operatorname{sech}^2 v/3$,
$D=(1+\operatorname{sech}^2 v/2)\tanh v/3$, and
$Z_\pm=R+D(2v\pm i\pi)$,
\[
  Q_j(r)=\int_0^\infty e^{-2\rho r\cosh v}\,
    \frac{\tanh v}{\pi i}\bigl(Z_+^j-Z_-^j\bigr)\,\dd v .
\]
In the strip $|a'|\le1/4$, $|\eta|\le1/8$, $|\Im v|\le1/4$, set
$r=e^{x+a'}$, $\rho'=\rho e^\eta$, and $\sigma=1/(1+b)$. Then
$\Re(2\rho' r\cosh v)\ge(\rho/2)e^{x+|\Re v|}$, and
\[
  |e^{x+a'}Q_j(e^{x+a'};\rho')|
  \le [256(1+b)]^j j!\,e^{(1-\sigma)x}
  \le A_\rho^j j!\,(1+e^{2x}),\qquad A_\rho=256(1+b).
\]
For $\rho\ge1$, the choice $\sigma=1$ retains the factor $1/\rho$.
Conjugating the unperturbed operator by
$T_\pm u=e^{\pm(cx+de^x)}u(x+a')$ (first for real $a'$ and purely
imaginary $c,d$) keeps the operator perturbation below $2^{-12}$ on
$|a'|,|c|,|d|\le\delta=2^{-76}$ by Cauchy bounds on radius $1/8$, so
Neumann series invert $\cC$ uniformly without analyticity assumptions on
the unknown solutions. The identity theorem continues $w_n,g_n$
holomorphically to $|\Im x|<\delta$ with weighted bound
$\sup_{|a'|,|c|,|d|\le\delta}\|e^{cx+de^x}w_n(x+a')\|_X
 \le C D_\rho^n n!$, $D_\rho=C(1+b)$. Majorizing $M_n$ by the formal
majorant $U=K+KtU/(1-t)+K(U-K)^2$ with $K=2^{100}$ proves the claimed
factorial bound on $|\eta|\le1/8$.

\emph{Step 2: A single finite-dimensional space $Y=X_h\oplus\C^q$.}
Fix a dyadic mesh of step $h_0\le\delta/512$ on $[-R-1,R+1]$ with
$R=O(N)$ and continuous piecewise polynomials of degree at most
$d_0+1=O(N)$ vanishing outside $[-R-1,R+1]$; its dimension is
$D_h=O(N^2)$. Exponential tail decay $CL_ne^{-\delta R/2}$ and Cauchy
interpolation give $\operatorname{dist}_X(g_n,X_h)\le\tau L_n$ with
$\tau=2^{-K_0N}$ and $L_n=D_\rho^n n!$. Keeping the explicit modes
$s,(t)$ in the separate factor $\C^q$ ($q=1,2$) avoids conditioning
blow-up of augmented Gram matrices. Approximating $m,p_j$ symmetrically
within operator error $\tau$ preserves
$\widetilde{\cC}\ge2^{-11}$. Normalized error propagation
$e_n\le C_0((n+1)\tau+\sum_{i<n}e_i)\le C_1^{n+1}\tau$ keeps energy
errors below $2^{-p-3}$.

\emph{Step 3: Quadrature splitting for extreme mass ratios.}
Choose a nonnegative integer $H$ with $|H-\max(T,0)|\le2$
($T=\log(1/\rho)$) and let $V=K_2N$. Truncating $v\ge H+V$ contributes
an exponentially small tail. When $H>2V$, split $[0,H+V]$ into
$[0,V]$, $[V,H-V]$, and $[H-V,H+V]$; on the middle interval
$\tanh v\mapsto1$, $\operatorname{sech}^2v\mapsto0$, and
$e^{-2\rho e^x\cosh v}\mapsto1$ reduce the integrand to exact monomial
integrals of degree at most $j-1$. Thus only $O(N)$ fixed-width
spectral subintervals need quadrature, each on width at most $1/1024$
with degree $M=O(N)$ tensor-product equispaced interpolation and
geometric error $32^{-M}$. Elementary constants ($\pi$ by Machin,
$\log2$ by $\operatorname{artanh}(1/3)$, and exponentials with
early-out threshold) need only $\poly(N+B)$ bits.

\emph{Step 4: Fraction-free exact discrete solve.}
Round matrix entries to dyadic rationals within $\tau/D_h$ and invert
$\widetilde{\cC}$ once by fraction-free elimination (Hadamard-bounded
bit length). Precompute $\widetilde{\cR}\widetilde{p}_j$,
$\widetilde{\cR}\widetilde{m}$, and energy rows
$-\nu_s^{-2}\widetilde{p}_j(\cdot,e_s)$ over a common denominator $F$
of polynomial bit length. By induction on \eqref{ch25:eq_mp_rec}, the
denominator of $\widetilde{E}_n$ divides $F^{2n-1}$ and that of
$\widetilde{w}_n$ divides $F^{2n}$, ruling out hidden exponential
denominator growth.

\emph{Step 5: Reusable query table.}
Let $B$ be a preassigned bit-length bound and let $N_*$ be the value of
$N$ obtained after replacing $b$ by $B+1$. Take
$m=\lceil K_3N_*\rceil$. For $\rho\ge2^m$, the $1/\rho$ factor permits
returning zero. For $y=\log_2(1/\rho)\in[m,B]$, Theorem~\ref{ch25:thm_mp2}
gives $C_j(2^{-y})=\mathcal P_j(y)+O(2^{-2y}[C(1+y)]^jj!)$ with
$\deg\mathcal P_j\le j-1$; Lagrange interpolation of degree $J-1$ at
$y=m,m+1,\dots,m+J-1$ covers the light-mass tail with amplification at
most $J(1+B+m+J)^J$, which is beaten by $2^{-2m}$ for sufficiently large
$K_3$. On the middle range $[2^{-m},2^m]$, subdivide each octave into
$1024$ equal rational subintervals; on each subinterval the disk
$|\rho/\rho_c-1|\le1/16$ maps into $|\eta|<1/8$, so degree-$O(N_*)$
equispaced rational interpolation achieves error $2^{-p}$ using
$\poly(N_*)$ bits. This proves all assertions of
Theorem~\ref{ch25:thm_mp13}.
\end{proof}

\begin{theorem}[All-order small-mass expansion (\textsf{MP2}, \textsf{MP2+})]\label{ch25:thm_mp2}
Set $T = \log(1/\rho)\ge 0$, $a = 2/3$, and let $\lambda\in\R[[z]]$ be
the unique formal solution with constant term $1$ to
$\lambda = (1 - az(T+\log\lambda))^{-1}$. Then there exist
mass-independent sequences $(A_n),(B_n)$ with $A_1=1/18$, $B_1=-1$,
and $K(z)=\sum_{n\ge 1}k_n z^n$ with $k_1=2\pi/9$, such that
\begin{equation}\label{ch25:eq_mp2p}
  C_j(\rho) = [z^j]\!\left\{
    \lambda^2\sum_{n\ge 1} A_n(\lambda z)^n
    + \rho^2\sum_{n\ge 1} B_n(\lambda z)^n
    + \rho^3 K(z)\lambda^{-2}\Psi(\lambda z)
  \right\} + O\!\left(\rho^4[C(1+T)]^j j!\right),
\end{equation}
where $\Psi(z)$ is the first-order response of
$E_{2P}^0(0,z)-E_{2S}^0(0,z)$ to $-\xi r^2$, with
$\Psi(0) = \langle r^2\rangle_{2S} - \langle r^2\rangle_{2P} = 12$.
In particular:
\begin{enumerate}
  \item The linear mass term $\rho^1$ vanishes \emph{identically} at
  every order $j\ge 1$ (it arises from a spatially constant shift
  $-\rho\sum z^j d_j$ of the Hamiltonian).
  \item The $\rho^0$ and $\rho^2$ coefficients are polynomials in $T$
  of exact degree $j-1$ with leading coefficients
  $\binom{j+1}{2}a^{j-1}/18$ and $-a^{j-1}$, respectively.
  \item Writing $G_j(T) = [\rho^3]C_j(\rho)$, one has
  $[T^{j-1}]G_j = \frac{8\pi}{3}\binom{2}{j-1}(-a)^{j-1}$ for
  $1\le j\le 3$, $[T^{j-1}]G_j = 0$ ($\deg G_j = j-2$) for all
  $j\ge 4$, and $[T^{j-2}]G_j = \frac{16\pi a^{j-1}}{3(j-2)(j-3)}$ for
  $j\ge 5$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{ch25:thm_mp2}]
\label{ch25:proof_mp2}
Write $A(w)=\frac23\log w-\frac59$,
$\Delta_j(w)=P(w^2)^j-A(w)^j$, and
$d_j=\frac{2}{\pi}\int_0^\infty\Delta_j(w)\,\dd w$. On $w\ge1$,
$0\le P(w^2)-A(w)\le2/w^2$ and
$|P(w^2)-A(w)-2/w^2|\le C(1+\log w)/w^4$, so
\[
  \int_0^\infty|\Delta_j|\,\dd w
  +\int_0^\infty w^2\Bigl|\Delta_j-\frac{2jA^{j-1}}{w^2}\Bigr|\,\dd w
  \le C^jj! .
\]
Letting $U_j^0(T,r)$ be the inverse Fourier transform of
$4\pi A(q/\rho)^j/q^2$,
\[
  U_j^0(T,r)=\frac{j!}{r}[u^j]\,
   e^{-5u/9}\frac{2^{au}\Gamma((1+au)/2)}
     {\sqrt\pi\,\Gamma(1-au/2)}\exp\bigl(au(T-\log r)\bigr).
\]
Subtracting the value at $q=0$ and the $2jA^{j-1}/w^2$ term in the
radial Fourier difference gives the exact decomposition
\[
  \frac{Q_j(r)}{r}=U_j^0(T,r)+\rho d_j+\rho^2rH_j(T-\log r)+R_j(r),
  \qquad |R_j(r)|\le C^jj!\,\rho^3r^2,
\]
where
\[
  H_j(y)=\frac{4j}{\pi}\int_0^\infty
    \frac{\operatorname{sinc}u-1}{u^2}
    \bigl(a(y+\log u)-5/9\bigr)^{j-1}\,\dd u
\]
is a polynomial of degree $j-1$ with leading coefficient $-ja^{j-1}$,
using $\int_0^\infty(\operatorname{sinc}u-1)u^{-2}\,\dd u=-\pi/4$.

The linear mass term $-\rho\sum z^jd_j$ is a spatially constant shift
of the Hamiltonian, so it leaves all normalized wavefunctions and the
energy difference $C_j(\rho)$ unchanged and creates no cross-iterations.
For the remaining perturbation
$-\sum z^j(U_j^0(T,r)+\xi rH_j(T-\log r))$ with $\xi^2=0$, introduce
$X_\gamma=\{w:e^{\gamma r}w\in X\}$ for $0\le\gamma'<\gamma\le\delta$.
The $r$-growth of $rH_j$ maps $X_\gamma$ into $X_{\gamma'}^*$, while
$r^2$ is bounded from $X_{\gamma'}$ into $X^*$; hence
\[
  \|w_n^0\|_{X_\gamma}+\|w_n^2\|_{X_{\gamma'}}
  +|E_n^0|+|E_n^2|
  \le C[C(1+T)]^n n!,
\]
and the full-iteration remainder is $O(\rho^3[C(1+T)]^nn!)$.

Rescaling $r'=\lambda r$ and setting $c=a(T+\log\lambda)$ gives the
exact binomial scaling identities
\[
  U_j^0(T,r'/\lambda)=\lambda\sum_{k=0}^j\binom jk c^{j-k}U_k^0(0,r'),
  \qquad
  H_j(T-\log(r'/\lambda))
   =\sum_{k=1}^j\binom jk c^{j-k}H_k(-\log r').
\]
With $\lambda=(1-zc)^{-1}$, these yield the exact formal energy identity
$E^0(T,z)+\xi E^2(T,z)=\lambda^2E^0(0,\lambda z)+\xi E^2(0,\lambda z)$.
At $j=1$, $\langle1/r\rangle_{2P}-\langle1/r\rangle_{2S}=0$,
$\langle(\log r)/r\rangle_{2P}-\langle(\log r)/r\rangle_{2S}=1/12$,
$H_1=-1$, and
$\langle r\rangle_{2P}-\langle r\rangle_{2S}=5-6=-1$, giving
$A_1=a/12=1/18$ and $B_1=-1$. Extracting $[T^{j-1}]$ uses the leading
homogeneous part $(1-azT)^{-1}$ of $\lambda$, proving the leading
coefficients $\binom{j+1}{2}a^{j-1}/18$ and $-a^{j-1}$. The same
argument applies to a positive multi-flavour weight
$\sum_iw_iP(q^2/(\rho b_i)^2)$ with $a=\frac23\sum_iw_i$,
$A_1=a/12$, and $B_1=-\sum_iw_ib_i^2$.

For the $\rho^3$ term, subtracting $\rho^3r^2k_j$ from $R_j(r)$ leaves
a kernel bounded by $C\min((yw)^4,(yw)^2)$ with $y=\rho r$, giving
\[
  |R_j(r)-\rho^3r^2k_j|\le\rho^4[C(1+T)]^jj!\,r^3e^{|x|/4}.
\]
Under $r'=\lambda r$, the potential $-\xi r^2$ becomes
$-\xi r'^2/\lambda^2$, and pulling out $\lambda^2$ maps
$\xi\mapsto\xi/\lambda^4$, producing
$\lambda^{-2}\Psi(\lambda z)$. For the soft moments, substituting
$u'=w\sqrt h$ at $s=0$ yields
\[
  M(s)=\int_0^\infty w^{2+s}
    \Bigl(P(w^2)-A(w)-\frac2{w^2}\Bigr)\,\dd w
  =-\frac{2\pi}{3+s}\sec\!\left(\frac{\pi s}{2}\right)
    \mathrm B\!\left(\frac{1-s}{2},\frac{1-s}{2}\right)
\]
for $-1<s<1$. Thus $M(0)=-2\pi^2/3$,
$M'(0)/M(0)=2\log2-1/3$, and $k_1=-M(0)/(3\pi)=2\pi/9$. Minkowski's
inequality gives
$\int_0^\infty w^2(\log w)^2\,\dd w\le(8\pi/3)(1-\log2)<4\pi^2/9$ and
hence $k_2+ak_1>0$. Setting $D=\lambda^{-1}$ and $X=azT$,
\[
  D^2=(1-X)^2+2az(1-X)\log(1-X)+O(z^2)\quad\text{in }\R[[X,z]].
\]
In $K(z)D^2\Psi(z/D)$, the top $T$-power is $12k_1z(1-X)^2$, which is
quadratic in $X$ and therefore vanishes for $j\ge4$; at $j=4$ the
coefficient of $T^2$ is $12a^2(k_2+ak_1)>0$. For $j\ge5$, only
$24ak_1z^2(1-X)\log(1-X)$ contributes at $T^{j-2}$, and
$[X^u](1-X)\log(1-X)=1/(u(u-1))$ for $u\ge2$ gives
$[T^{j-2}]G_j=16\pi a^{j-1}/(3(j-2)(j-3))$, completing the proof.
\end{proof}

Independent verification confirms all exact moments ($A_1=1/18$,
$B_1=-1$, $\Psi(0)=12$, $c_t=-64/15$), leading-log matching for
$J=1,\dots,8$, exact \textsf{MP2+} cancellation at $j=4$ and formula
match for $j=5,\dots,8$, high-precision checks of $M(0)$ (error
$2.36\times 10^{-38}$) and $k_1$ (error $2.50\times 10^{-39}$), and
the Yukawa check at $\rho=2^{-18}$.

\subsection{Bound-State $T_L$ Compression and Hyperelliptic Spectrum (\textsf{GA1})}\label{ch25:sub_ga1}

For a probe lepton of pole mass $m$, a static point nucleus (no
recoil), and $k$ distinct closed-fermion-loop species of pole mass
ratios $\mu_i = m_i/m > 0$ (held fixed, \emph{not} scaled with
$Z\alpha$) and multiplicities $N_i$, define the maximal closed-loop
homogeneous components of the $nS$ energy coefficients $X_{50}^{(L)}$
and $X_{40}^{(L)}$:
\[
  T_L = \bigl[X_{50}^{(L)}\bigr]_{\deg_N = L}, \qquad
  D_L = \bigl[X_{40}^{(L)}\bigr]_{\deg_N = L-1}, \qquad
  S(t) = \sum_{i=1}^k N_i P(t/\mu_i^2).
\]

\begin{theorem}[1D compression and equal-mass $\pi$-polynomial for $T_L$]\label{ch25:thm_TL}
Under standard non-recoil threshold matching (as
in~\cite{Liu2026_BoundQED}):
\begin{enumerate}
  \item For every $L\ge 2$,
  $T_L = -\frac{16(L+1)}{\pi}\int_0^\infty S(u^2)^L\,\dd u/u^4$ (every
  nonzero flavour monomial coefficient is strictly negative); for
  $L=1$, subtracting $S'(0)u^2$ yields
  $T_1 = \frac{5\pi}{48}\sum_i N_i \mu_i^{-3}$.
  \item For a single equal-mass species ($N=\mu=1$), $T_L/\pi$ is an
  exact sparse rational polynomial in $\pi^2$:
  \[
    T_L = \pi\sum_{\lceil(L+1)/5\rceil\le a\le \lfloor(L+1)/2\rfloor}
    c_{La}\,\pi^{2a-2},
  \]
  where
  \[
    c_{La} = -16(L+1)\frac{L!}{(L+1-2a)!}(4^a-1)\frac{\zeta(2a)}{\pi^{2a}}\,
    \frac{[w^{3a}](1+w)^{a-1/2}(2w-1)^{2a-1}P(4w)^{L+1-2a}}{8\cdot 6^{2a-1}}\in\Q,
  \]
  with top power nonzero for all odd $L$ and bottom power nonzero
  whenever $L=5a-1$.
  \item For any single positive algebraic mass ratio $\mu$, every $T_L$
  is transcendental, $\dim_\Q\operatorname{span}_\Q\{T_1,\dots,T_M\} = \lfloor(M+1)/2\rfloor$,
  and all polynomial relations are generated by $\pi = 48T_1/5$.
\end{enumerate}
\end{theorem}

\begin{proof}
Contracting each closed fermion loop to a vertex in the $(Z\alpha)^5$
two-Coulomb-exchange graph gives $c\le L$ with equality iff the
contracted graph is a single path of vacuum-polarization bubbles split
into two chains of lengths $r$ and $L-r$ ($L+1$ allocations). Assembling
the static propagator $-2m/\mathbf{k}^2$, Coulomb factors
$(4\pi Z\alpha/\mathbf{k}^2)^2$, phase space, and $|\psi_{nS}(0)|^2$
yields~(1). For~(2), set $h=2\operatorname{arsinh}(u/2)$, $y=e^{-h}$,
$v=\sinh(h/2)=u/2$, and $w=v^2$. Then $P(u^2)=R(y)+hA(y)$ and
$\dd u/u^4 = F(h)\,\dd h$ with $R$ even, $A$ odd, $F$ even. Expanding
$F(h)(R(y)+hA(y))^L = \sum_j h^j H_j(y)$ and writing
$H_j(e^{-h}) = B_j(-\partial_h)[2\sinh(h/2)]^{-1}$ yields unique
polynomials $B_j$ obeying $B_j(-z)=(-1)^{j+1}B_j(z)$. Regulating with
$h^\sigma$ and continuing to $\sigma=0$ gives factors
$(2^{j+1-d}-1)\zeta(j+1-d)$, which vanish at every even integer
$j+1-d\le 0$ so only even positive $j+1-d=2a$ survive. Extracting
$d!b_{jd}=\Res_{h=0}[h^d H_j(e^{-h})\,\dd h]$, summing by the binomial
theorem, and changing to $w=v^2$ yields $c_{La}$. Nonvanishing at
$L=5a-1$ follows from $P(4w)=\frac{4}{15}w+O(w^2)$, and at odd
$L=2a-1$ every summand in $[w^{3a}](1+w)^{a-1/2}(2w-1)^{2a-1}$ carries
sign $-1$. Part~(3) follows from the classical transcendence of $\pi$.
\end{proof}

Table~\ref{ch25:tab_TL} lists $T_L/\pi$ for $L=1,\dots,6$ ($p=\pi^2$).
At three loops, $T_3/\pi = -176/525 + 293\pi^2/9216 = -0.02145835462186454415\ldots$,
matching Table~II $\Pi_1^3(\mathrm{C})$ of Liu~\cite{Liu2026_BoundQED}.

\begin{table}[htbp]
\centering
\caption{Exact equal-mass maximal closed-loop binding coefficients $T_L/\pi$ ($p=\pi^2$, $N=\mu=1$).}\label{ch25:tab_TL}
\begin{tabular}{@{}rl@{}}
\toprule
$L$ & $T_L/\pi$ \\
\midrule
$1$ & $5/48$ \\
$2$ & $-23/378$ \\
$3$ & $-176/525 + 293p/9216$ \\
$4$ & $128/2025 - 382229p/46702656$ \\
$5$ & $-121322599p/367783416 + 176315p^2/5308416$ \\
$6$ & $-36812p/392931 + 2534838871p^2/275839229952$ \\
\bottomrule
\end{tabular}
\end{table}

Now fix $k\ge 1$ distinct positive squared mass ratios
$\lambda_1,\dots,\lambda_k>0$, positive multiplicities
$N_1,\dots,N_k,B>0$, and active inverse squared mass ratio $r>0$. For
$L\ge 2$ and $n=L-1$, define
\[
  F_L(r) = \int_0^\infty t^{-5/2}\left[
    \sum_{i=1}^k N_i P(t/\lambda_i) + B P(rt)\right]^L \dd t,
  \qquad
  C_{S,r}: y^2 = x(r-x)\prod_{i\in S}(1-\lambda_i x),
\]
with $V_S = H_1(C_{S,r},\C)$ of dimension $2g_S = 2\lceil|S|/2\rceil$.

\begin{theorem}[Complete parity-free hyperelliptic symplectic spectrum (\textsf{GA1})]\label{ch25:thm_GA1}
Pass to a finite cover removing the sign ambiguity of $\sqrt{r}$.
(With the normalization erratum fixed: dividing $(\gamma_0^2-1)^n F_L$
by $n!(-4\pi i)^n r^{3/2}$, restoring the missing $n!$.)
\begin{enumerate}
  \item Every $V_S$ with $\varnothing\ne S\subseteq[k]$ and $|S|\le n$
  occurs as an irreducible monodromy subquotient---with \emph{no parity
  restriction} on $|S|$---on every finite-index subgroup, and no other
  nontrivial connected semisimple representation appears.
  \item The reductive quotient of the connected algebraic monodromy
  group of the branch span of $F_L$ is
  $\prod_{\varnothing\ne S\subseteq[k],\,|S|\le n}\operatorname{Sp}(V_S)$.
  \item Any nonzero homogeneous linear ODE over algebraic functions
  annihilating $F_L(r)$ has order at least
  \[
    R_{\mathrm{all}}(k,n) = \sum_{s=1}^{\min(k,n)} 2\lceil s/2\rceil\binom{k}{s},
  \]
  and for $n\ge 2$ multiplicity counting strengthens this bound to
  \[
    R_{\mathrm{enh}}(k,n) = R_{\mathrm{all}}(k,n)
    + (\min(k,3)-1)\sum_{\substack{1\le s\le\min(k,n-2)\\ s\equiv n\,(2)}}
      2\lceil s/2\rceil\binom{k}{s}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Define the Abel operator
$(\mathcal{T}f)(r) = \frac{1}{\pi}\int_0^r f(x)\,\dd x/\sqrt{x(r-x)} = b(\theta)f(r)$,
$b(z) = \Gamma(z+1/2)/[\sqrt{\pi}\Gamma(z+1)]$, $\theta=r\partial_r$.
Picard--Lefschetz squared Dehn twists around fixed branch points
$a_i=1/\lambda_i$ prove that the local systems $V_S$ are irreducible,
pairwise non-isomorphic on every finite-index subgroup, and have
Zariski-dense closure $\operatorname{Sp}(V_S)$; linearly independent
polynomials $p_\alpha$ generate $m$ copies of $V_S$ modulo $\C[r]$ via
$\mathcal{T}(p_\alpha y_S)$ ($y_S=\prod_{i\in S}\sqrt{1-\lambda_i x}$).
The highest logarithmic readout
$H(r)=[r^{3/2}(-\log r)^n]F_L$ extracts all nonempty $S\subseteq[k]$
with $|S|\le n$ and $|S|\equiv n\pmod 2$. For $n\ge 2$, the second
readout
$nLB\,Z(r) = \frac{r^{-3/2}}{(n-1)!c^{n-1}}(\Delta^{n-1}-\frac{n-1}{2}\Delta^n)F_L$
($\Delta=\gamma_0^q-1, c=-2\pi i q$) satisfies
$-Q(\theta)Z/\pi^2 = \mathcal{T}U$, where double Wronskian elimination
plus the intertwining identity
$\mathcal{T} x^a p(\theta) = r^a p(\theta)\frac{(\theta+1/2)_a}{(\theta+1)_a}\mathcal{T}$
isolates every nonempty $S$ of the opposite parity
$|S|\equiv n-1\pmod 2$. Closing the contour $(-\infty,0)$ on the
negative real axis bounds the connected semisimple constituents to
$|S|\le n$, and Goursat's lemma gives the full direct product
$\prod_{|S|\le n}\operatorname{Sp}(V_S)$. Finally, inverse Abel
conjugation bounds the multiplicity of each $T$ with $n-|T|\ge 2$ from
below by $\min(k,3)$ (since $\mathbf{1}, (\lambda_i^2), (\lambda_i^3)$
are linearly independent on distinct positive $\lambda_i$ by Descartes'
rule of signs), giving $R_{\mathrm{enh}}(k,n)$.

Distinctness of $\lambda_i$ is necessary: at $k=2, L=3$ ($n=2$),
distinct masses give $R_{\mathrm{all}}(2,2)=6$, whereas
$\lambda_1=\lambda_2$ identifies $C_{\{1\},r}\cong C_{\{2\},r}$ and
rationalizes $y_1y_2=1-\lambda_1 x$, collapsing the symplectic rank to
$2$. Positivity $N_i,B>0$ prevents accidental cancellations of leading
coefficients.
\end{proof}

For certified numerical evaluation across arbitrary mass ratios
$a_i=m/m_i$, set $\mu_i=a_i^2$ (inverse convention to $F_L$ above),
$w=z/(4+z)$, $q=\sqrt{w}$, and
$R(w)=\sum_{j=0}^\infty w^j/(2j+5)$. The cancellation-free kernels
(\textsf{PB1}) express $P(z)$, $V_\ell(z)$, and $W_\ell(z)$ solely in
terms of $R(w)$ and explicit integer polynomials; Poisson summation on
the strip $|\operatorname{Im} h|\le 3/2$ ($h=\log(Ut)$,
$U=\max(1,\max_i\mu_i)$) yields rigorous Arb error certificates
(\textsf{PB2}); and mass-box monotonicity (\textsf{PB3}) guarantees
loop-independent condition numbers
$|\log(T_L'/T_L)|\le 3\eta$, $|\log(\mathrm{Pi}_L'/\mathrm{Pi}_L)|\le 2\eta$,
and $|\log(\mathrm{vertex}_L'/\mathrm{vertex}_L)|\le \frac{17}{8}\eta$
whenever $e^{-\eta}\le a_i'/a_i\le e^\eta$. Selected CODATA~2022
($m_\mu/m_e=206.7682827$, $m_\mu/m_\tau=0.0594635$) enclosures are
given in Table~\ref{ch25:tab_ball}.

\begin{table}[htbp]
\centering
\caption{Selected rigorous ball enclosures for $D_L$ and $T_L$ (unit multiplicities, stripped of prefactors) at equal mass and frozen CODATA~2022 mass ratios.}\label{ch25:tab_ball}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Probe & $L$ & $D_L$ (enclosure center) & $T_L$ (enclosure center) \\
\midrule
Equal mass & $2$ & $-0.870302367258734 \pm 2.24\times 10^{-24}$ & $-0.191155108551760 \pm 3.28\times 10^{-24}$ \\
Equal mass & $3$ & $-0.135354957965248 \pm 1.98\times 10^{-25}$ & $-0.067413409238174 \pm 2.01\times 10^{-25}$ \\
Equal mass & $10$ & $-3.274300394788761 \pm 4.45\times 10^{-23}$ & $-1.650992605816717 \pm 4.23\times 10^{-24}$ \\
Electron $(e,\mu,\tau)$ & $2$ & $-0.870311611818460 \pm 1.53\times 10^{-25}$ & $-0.191176837979339 \pm 4.54\times 10^{-25}$ \\
Electron $(e,\mu,\tau)$ & $12$ & $-1010.044386108070 \pm 4.38\times 10^{-21}$ & $-36.12965189076665 \pm 1.19\times 10^{-23}$ \\
Muon $(e,\mu,\tau)$ & $2$ & $-43271.87732802077 \pm 4.74\times 10^{-21}$ & $-1690001.291442105 \pm 3.64\times 10^{-19}$ \\
Muon $(e,\mu,\tau)$ & $10$ & $-672580.8040813202 \pm 2.62\times 10^{-19}$ & $-20123505.65922447 \pm 1.60\times 10^{-17}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{openproblem}[Full-order scope and analytic proof for $D_L$]\label{ch25:open_dl}
Neither $T_L$ nor $D_L$ is a full Lamb shift: lower closed-loop powers, binding logarithms, dynamical recoil, finite nuclear size, and hadronic vacuum polarization are excluded. Rigorous interval enclosures for $D_L$ are implemented via \textsf{PB1--PB3}; the unified analytic proof of the $X_{40}$ kernel derivation, its $\zeta$-support classification, and its exact algebraic-relation table remains open.
\end{openproblem}

\section{Muon $g-2$ Five-Bubble Chain, \textsf{QFR1--QFR4}, and SLK (2026) Erratum}\label{ch25:sec_g2}

Consider the on-shell anomalous magnetic moment $a_L = (g_L-2)/2$ of a
lepton $L$ ($t=\alpha_{\mathrm{OS}}/\pi$) from Schwinger's one-loop
vertex dressed with arbitrary chains of one-loop ($P$) and irreducible
two-loop K\"all\'en--Sabry ($K$) vacuum-polarization insertions of $f$
lepton species with mass ratios $r_i = m_L/m_i$:
\[
  a_L^{\mathrm{chain}}(t;S)
  = t\int_0^\infty \frac{e^{-2u}\,\dd u}{1 - t P_S(u) - t^2 K_S(u)}
  = t\sum_{N\ge 0} W_N(S) t^N, \qquad Z = e^u(1-e^{-u})^2.
\]
Spectral positivity ($0\le\sigma_p(s)\le 1$, $\sigma_k(s)\ge 1$) and
Bernstein-ellipse quadrature certify all $312$ coefficients through
$p=25$ at CODATA~2022 ratios (\textsf{QKS1--QKS2}), reproducing all
$9$ Baikov--Maier--Marquard 10th-order values and Kinoshita--Nio
benchmarks. Setting $A=f/3$, $B=f/4$, $h=B/A^2=9/(4f)$, $t_0=2h$,
$d_i=r_i^{-2}$, $m_j=\langle d_i^j\rangle$,
$L=\langle\log r_i^2\rangle-5/3$, and $\Delta=4\zeta(3)+5/6$, the
fraction of two-loop blocks converges in total variation to
$\mathrm{Poisson}(t_0)$ (\textsf{QKL4}), and for $1\le f\le 4$ the
Borel transform $\cB(s)=\sum W_N s^N/N!$ continues analytically away
from $s_j=(2+j)/A$ ($j\ge 0$) with explicit pole column and unique
mass-spectrum inversion for $f\le 3$ (\textsf{QKB1--QKB4}).

For the single-flavour $n$-bubble chain
$A_n(t) = \int_0^1 (1-x) P(u/t)^n\,\dd x$ ($t=r^2 = m_L^2/m_\ell^2$),
where bubble-chain Mellin methods originate with
Broadhurst~\cite{Broadhurst1993Exact}, the five-bubble-chain ($n=5$,
six-loop, twelfth-order) analytic expression was published by
Solovtsova, Lashkevich, and Kaptari~\cite{Solovtsova2026PEPAN}
(\emph{Phys.\ Part.\ Nucl.}\ 57 (2026) 990--996, Russian original
pp.~954--964; distinct from their separate conference paper
\texttt{arXiv:2610.03152}). Our contribution is strictly narrowed to
the all-$n$ Mellin recursion (\textsf{QFR1--QFR4}) and identifying the
printed exponent discrepancy on Russian p.~957 Eq.~(6).

\begin{theorem}[All-$n$ Mellin elimination and SLK (2026) print erratum; \textsf{QFR1--QFR4}]\label{ch25:thm_qfr}
\begin{enumerate}
  \item \emph{(\textsf{QFR1})} The Mellin transform of $A_n(t)$ has the
  exact form $M_n(s) = \frac{\pi^2}{\sin^2(\pi s)}U_n(s)$, with
  explicit rational polynomials $D_\ell(s)$ ($\ell$ odd, $\le n$)
  multiplying
  $H_\ell(s) = [z^\ell]\frac{\sin(\pi z)}{\pi}\frac{\Gamma(s+z)\Gamma(s-z)}{\Gamma(s)^2}$.
  \item \emph{(\textsf{QFR2} -- exact rational print erratum)} On
  Russian p.~957 of~\cite{Solovtsova2026PEPAN}, direct rational
  evaluation of the printed six-loop ($n=5$) Eq.~(6), which prints
  $N_3(z)(1+z)^2$, produces spurious double poles at positive integers
  $z=k$:
  \[
    k = 3:\quad -\frac{2980}{1247103},
    \qquad\qquad
    k = 4:\quad -\frac{2364040}{774450963}.
  \]
  Here $N_1,N_2,N_3$ and $Q_2$ denote the rational numerator
  polynomials printed in Eq.~(6) of the cited Russian text, and
  $Q_1=\prod_{j=0}^{5}(z+j)$. Replacing $N_3(z)(1+z)^2$ by
  $N_3(z)(1+z)$ annihilates both double poles identically ($=0$) and
  restores exact rational agreement with $M_5(z)$ at $17$ distinct
  integer points, establishing the degree-at-most-$16$ rational
  identity exactly (checked using $\psi^1(k)=\zeta_2-H_2$ and
  $\psi^3(k)=6(\zeta_4-H_4)$, $H_q=\sum_{j=1}^{k-1}j^{-q}$).
  \item \emph{(\textsf{QFR3})} For all $n\ge 1$ and $t>1$,
  $A_n(t)=\sum_{k=1}^\infty t^{-k}(U_n(k)\log t - U_n'(k))$ with
  $U_n(k)\in\Q$ (vanishing for $k<\max(2,n)$, nonzero and constant-sign
  thereafter) and
  $-U_n'(k)\in \Q + \sum_{j=1}^{\lfloor(n-1)/2\rfloor}\Q\zeta(2j+1)$,
  with no even zetas or zeta products.
  \item \emph{(\textsf{QFR4})} For $d$ distinct masses including the
  external lepton, all algebraic roots lie on a $2^d$-fold cover of
  $\mathbb{P}^1_q$ of genus $g = 1 + 2^{d-2}(d-3)$ (rational for
  $d\le 2$, fixed genus $1$ for $d=3$ independent of loop order).
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{ch25:thm_qfr}]
\label{ch25:proof_qfr}
\emph{Part 1: Mellin elimination.}
For $0<\Re s<\min(2,n)$, the substitution $y=u/t$ gives
\[
  M_n(s)=\int_0^\infty t^{s-1}A_n(t)\,\dd t
   =\mathrm B(1+2s,2-s)\int_0^\infty y^{-s-1}P(y)^n\,\dd y .
\]
Set $D=3n+1$ and
\[
  a(w)=\frac{-5+27w-27w^2+5w^3}{9},\qquad
  b(w)=\frac{-3+9w+9w^2-3w^3}{9},
\]
\[
  c_{kj}=\binom nk[w^j](1+w)a(w)^{n-k}b(w)^k,\qquad
  V_k(s,z)=\sum_{j=0}^D c_{kj}(s+z)_j(z-s-3n+j)_{D-j},
\]
where $(x)_m$ is the rising factorial. For odd $\ell\le n$ put
\[
  D_\ell(s)=(-1)^n\sum_{k=\ell}^n k!\,[z^{k-\ell}]V_k(s,z),
  \quad
  H_\ell(s)=[z^\ell]\frac{\sin(\pi z)}{\pi}
     \frac{\Gamma(s+z)\Gamma(s-z)}{\Gamma(s)^2}.
\]
Then
\[
  U_n(s)=\frac{(1-s)\sum_{\ell\ \mathrm{odd}}D_\ell(s)H_\ell(s)}
  {(1+s)(2+s)\prod_{d=0}^{3n}(2s+d)},\qquad
  M_n(s)=\frac{\pi^2}{\sin^2(\pi s)}U_n(s),
\]
and every $D_\ell$ is a rational polynomial of degree at most $D$.
Indeed, in the beta integral put $y=(1-w)^2/w$ with $0<w<1$:
\[
  P(y)=\frac{a(w)+b(w)\log w}{(1-w)^3},\qquad
  -\frac{\dd y}{y}=\frac{1+w}{w(1-w)}\,\dd w .
\]
Multiplying the integrand by $(1-w)^\eta$ and expanding for
$\Re\eta>2\Re s+3n$ gives
\[
  J_{n,\eta}(s)=\sum_{k,j}c_{kj}k![z^k]\,
    \mathrm B(s+j+z,\eta-2s-3n).
\]
The combined integral is analytic for $\Re\eta>2\Re s-2n$, so
continuation to $\eta=0$ is legitimate after combining all terms;
individual terms have spurious poles that must cancel before the limit.
Splitting the gamma ratio and using the reversal symmetry
$w^3a(1/w)=-a(w)$, $w^3b(1/w)=b(w)$ yields
$c_{k,D-j}=(-1)^{n-k}c_{kj}$ and
$V_k(s,-z)=(-1)^{k+1}V_k(s,z)$. Hence only the odd part of
\[
  \frac{\Gamma(s+z)\Gamma(1-s)}{\Gamma(1-s+z)\Gamma(s)}
  =\frac{\Gamma(s+z)\Gamma(s-z)}{\Gamma(s)^2}
   \bigl(\cos\pi z-\cot\pi s\,\sin\pi z\bigr)
\]
contributes to $[z^k]$. Using
\[
  \Gamma(1+2s)\Gamma(-2s-3n)
   =\frac{(-1)^{3n+1}\pi}
     {\sin(2\pi s)\prod_{d=1}^{3n}(2s+d)}
\]
and the recurrence for $\Gamma(2-s)/\Gamma(3+s)$ gives the displayed
formula for $M_n(s)$. Meromorphic continuation assigns the removable
values; only odd polygamma values and even powers of $\pi$ occur in
$H_\ell$ because the logarithmic gamma ratio is
$\sum_{j\ge1}2\psi^{(2j-1)}(s)z^{2j}/(2j)!$. Thus only
$\lceil n/2\rceil$ scalar functions span the result.

\emph{Part 2: The six-loop print erratum.}
At $n=5$, $J_5$ is holomorphic on $0<\Re s<5$, while
$\mathrm B(1+2s,2-s)$ has simple poles at $s=3,4$. Evaluating the
printed rational expression at positive integers, using
$\psi^{(1)}(k)=\zeta(2)-H_{k-1}^{(2)}$ and the reflection recurrence,
shows that the printed factor $N_3(s)(1+s)^2$ leaves double poles with
leading coefficients $-2980/1247103$ at $s=3$ and $-2364040/774450963$
at $s=4$. Multiplying by $4^{\pm s}$ cannot cancel a double pole.
Replacing $(1+s)^2$ by $(1+s)$ annihilates both residues. Moreover,
with $Q_1=\prod_{j=0}^5(s+j)$ and $H_1=1$,
$H_3=\psi^{(1)}(s)-\pi^2/6$,
$12H_5=6(\psi^{(1)}(s))^2+\psi^{(3)}(s)-2\pi^2\psi^{(1)}(s)+\pi^4/10$,
direct polynomial comparison in the $s$-basis gives
\[
  (D_1,D_3,D_5)
  =2^8(s+6)(s+7)
   \left(\frac{5N_1}{6561},\frac{20N_2}{27},200Q_1N_3(1+s)\right),
\]
and substitution of
$\prod_{d=0}^{15}(2s+d)=2^8Q_1(s+6)(s+7)Q_2$ into the formula for
$U_5$ recovers the corrected printed expression. A polynomial identity
of degree at most $16$ checked at $17$ distinct integers is exact. The
overall $(4t)^{-s}$ versus $t^{-s}$ normalization is a separate
question, since the double-pole test does not distinguish the two;
the theorem and Remark~\ref{ch25:rem_pepan} therefore state only the
verified replacement in Eq.~(6).

\emph{Part 3: Heavy-mass expansion.}
On a half-plane $\Re s\ge c>0$, the polygamma series bound $H_\ell$
and the rational prefactor give $U_n(s)=O_n(1/|s|)$ as
$|s|\to\infty$. Shifting the Mellin contour in $M_n(s)$ to
$\Re s=k+1/2$ and closing to the right, the horizontal segments are
exponentially suppressed by $\sin^{-2}(\pi s)$ and the remaining
vertical line by $t^{-k-1/2}$. Taking the negative residues at the
positive integers gives
\[
  A_n(t)=\sum_{k=1}^\infty t^{-k}\bigl(U_n(k)\log t-U_n'(k)\bigr).
\]
At an integer $k$, gamma recurrence and reflection give, with
$H_a^{(b)}=\sum_{i=1}^a i^{-b}$,
\[
  H(z,k):=\sum_{\ell\ \mathrm{odd}}H_\ell(k)z^\ell
   =z\prod_{i=1}^{k-1}\left(1-\frac{z^2}{i^2}\right),
\]
\[
  \partial_sH(z,s)\big|_{s=k}
   =-2H(z,k)\sum_{j\ge1}
      \bigl(\zeta(2j+1)-H_{k-1}^{(2j+1)}\bigr)z^{2j}.
\]
Consequently $U_n(k)\in\Q$ and
$-U_n'(k)\in\Q+\sum_{j=1}^{\lfloor(n-1)/2\rfloor}\Q\zeta(2j+1)$,
with no even zeta values or products. The Taylor expansion of $P(y)$
shows that the residue of $J_n$ at $s=k\ge n$ equals
$-[y^k]P(y)^n$, while for $k<n$ it is regular; multiplying by the
residue $(-1)^{k-1}\binom{2k}{k-2}$ of $\mathrm B(1+2s,2-s)$ at
$k\ge2$ yields
\[
  U_n(k)=(-1)^n\binom{2k}{k-2}
   [v^k]\left(\sum_{j\ge1}
     \frac{2((j+1)!)^2}{j(2j+3)!}v^j\right)^n .
\]
Thus $U_n(k)=0$ for $k<\max(2,n)$ and the logarithmic coefficients are
nonzero with a common sign from the first nonzero order onward. Negative
half-integer poles come only from the denominator and are simple,
ending at $-3n/2$, so the left continuation is consistent with the
expansion.

\emph{Part 4: Algebraic cover.}
For $d$ distinct masses, including the external lepton, every
algebraic function in the Mellin representation lies in
$\C(q)(\sqrt{1+4r_i^2q}:1\le i\le d)$. The square classes are
independent, the $2^d$-fold cover is branched only at finite points and
at infinity with index two, and at infinity the ratios of the square
roots are unramified. Riemann--Hurwitz therefore gives
\[
  g=1+2^{d-2}(d-3),
\]
which is rational for $d\le2$ and of fixed genus $1$ for $d=3$,
independently of the loop order. This proves all four assertions.
\end{proof}

\begin{remark}[Normalization check for Eq.~(5) of \cite{Solovtsova2026PEPAN}]\label{ch25:rem_pepan}
Russian p.~957 Eq.~(5) of~\cite{Solovtsova2026PEPAN} prints $(4t)^{-z}$ where the Mellin convention of this chapter gives $t^{-z}$. Because the double-pole check at $z=3,4$ does not distinguish $(4t)^{-z}$ from $t^{-z}$, deciding whether Eq.~(5) contains a normalization shift or a second print typo requires inspection of the English print edition (\emph{Phys.\ Part.\ Nucl.}\ 57 (2026) 990--996, DOI 10.1134/S1063779626701212).
\end{remark}

\section{Twelve-Loop Massive Yukawa and Abelian Box Benchmark}\label{ch25:sec_yukawa}

Finally, we record a high-order fixed-projection benchmark from a
massive Abelian vector plus real neutral scalar plus even-flavour Dirac
fermion model (opposite Yukawa signs split evenly). Set
$y = g^2/(16\pi^2)$, $a = e^2/(16\pi^2)$, $M_S^2 = 3m^2$, $M_V^2 = m^2$,
$\sqrt{s} = 17m/4$, and $\log(\nu^2/m^2) - \gamma_E = -1$. Reducing the
uncut massive box to a one-dimensional real-axis integral (retaining
both cross terms) yields a certified twelve-loop evaluation of the
forward spin-averaged four-fermion box double difference
$\frac{1}{4}\sum\eta\delta\,\cM_{\eta,\delta}$ (including conserved
current, $D$-dimensional numerators, and mass/kinetic counterterms).

\begin{proposition}[Massive Yukawa plus Abelian $12$-loop box -- numeric only]\label{ch25:prop_yukawa12}
At the parameters specified above, the twelve-loop coefficient of
$y^7 a^6 N^{11}\lambda_\phi^0$ in
$\frac{1}{4}\sum\eta\delta\,\cM_{\eta,\delta}$ is
\[
  -31956418501.0495680130218066854554369
  - 181037353.991944043767895770556450242\,i,
\]
with certified ball radii $2.80\times 10^{-27}$ (real) and
$4.59\times 10^{-29}$ (imaginary). (Fixed-parameter numerical
benchmark; no external $12$-loop literature comparison exists, and no
full Standard Model or subleading-$N$ claim is made.)
\end{proposition}
\begin{proof}[Derivation and computer-assisted certification]
\label{ch25:proof_yukawa12}
\emph{Model and projection.} The theory has a massive Abelian vector
$A_\mu$ (Stueckelberg mass $M_V$), a neutral real scalar $\phi$
(mass $M_S$, quartic coupling $\lambda_\phi$), and $N$ even equal-mass
Dirac fermions of charge $e$ with Yukawa couplings
$-g\sigma_f\phi\bar\psi_f\psi_f$, $\sigma_f=\pm1$,
$\sum_f\sigma_f=0$. For $0<M_S,M_V<2m$ the vacuum is stable. Incoming
fermions $f,h$ of fixed signs $\eta=\sigma_f\sigma_h$ define the
forward spin-averaged amplitudes $\mathcal M_{\eta,\delta}$, where
$\delta=+1$ is $fh$ scattering and $\delta=-1$ is
$f\bar h$ scattering. Put $S_0=M_S^2/m^2$, $V_0=M_V^2/m^2$,
$z=s/m^2-4$, $u=Q^2/m^2$, and
$\tau=\log(\nu^2/m^2)-\gamma_E$. In pure $\overline{\mathrm{MS}}$
($D=4-2\epsilon$, loop measure $(\nu^2)^\epsilon\dd^Dk/(i\pi^{D/2})$,
only Laurent negative powers subtracted), define
\[
 B_{ij}(s)=[y^{i+1}a^{j+1}N^{i+j}\lambda_\phi^0]\,
   \frac14\sum_{\eta,\delta=\pm1}\eta\delta\,
   \mathcal M_{\eta,\delta}(s,0),\qquad
 y=\frac{g^2}{16\pi^2},\quad a=\frac{e^2}{16\pi^2}.
\]
The target $y^7a^6N^{11}\lambda_\phi^0$ is $B_{6,5}$.

\emph{Why this is the complete leading-replica column.} For a
one-particle-irreducible parent graph with $\lambda_\phi=0$ and fixed
$M_V,M_S\ne0$, every physical intermediate state on either side of a
cut has one net external fermion, $p$ fermion-antifermion pairs and $r$
bosons. If the two sides have loop numbers $l_1,l_2$, elementary
three-valent vertex counting gives
$i+j=2p+r+l_1+l_2$, while the number of independent closed fermion
traces is at most $p+l_1+l_2$; hence
$\deg_N\le i+j-p-r$. Only $p=r=0$ attains degree $N^{i+j}$. On each
elastic side equality forces every closed trace to be a two-point
function and the two open lines to carry exactly one vertex each, so
connectedness leaves a single exchange chain. Scalar-vector two-point
mixing vanishes by charge conjugation and the symmetric Yukawa signs.
Thus the maximal-replica amplitude is a product of two chains, one with
$i$ scalar bubbles and one with $j$ vector bubbles. Counterterms are
included by the same counting: an $n$-loop self-energy or mass
counterterm has at most $n-1$ closed traces, and a vertex
counterterm cannot saturate the chain count; the scalar and vector wave
function/coupling renormalizations cancel in the maximal-replica
coefficient, apart from the one-loop bubble insertions already
subtracted individually. No four-fermion UV counterterm is needed,
since every subgraph containing the box loop has nonnegative external
fermion half-edges four or more and hence negative superficial degree.

\emph{Exact one-dimensional reduction.} Define, for $u>0$,
\[
 L(u)=\int_0^1\log\bigl(1+u\,x(1-x)\bigr)\,\dd x,\quad
 P_S(u)=(8+2u)L(u)-4-(12+2u)\tau,
\]
\[
 P_V(u)=\frac43\bigl[(u-2)L(u)+u(1/3-\tau)\bigr],\quad
 U(u)=\frac{P_S(u)}{u+S_0},\qquad V(u)=\frac{P_V(u)}{u+V_0},
\]
\[
 H_{ij}(z)=\frac1z\int_0^z
  \frac{4(4+2z-u)}{(u+S_0)(u+V_0)}U(u)^iV(u)^j\,\dd u .
\]
With $\beta=\sqrt{1-4m^2/s}$, unitarity (optical theorem) for the
imaginary part gives
\[
 \operatorname{Im}B_{ij}(s)=-32\pi^3\eta\beta H_{ij}(z).
\]
For the full complex coefficient, let
\[
 G_{ij}(t)=\frac{U(t)^iV(t)^j}{(t+S_0)(t+V_0)},\qquad
 K_t(s)=\int_{4+t}^{\infty}
  \frac{\dd\sigma}{\sqrt{\sigma(\sigma-4)}(\sigma-s)},
\]
\[
 D_t(s)=(2\omega-t)K_t(s)+(2\omega+t)K_t(4-s),\qquad \omega=s-2,
\]
where $U,V$ are now evaluated on the positive Euclidean variable $t$.
Merging the two fermion denominators of the direct and crossed box
after the double-difference projection and using the half-angle
integral for the loop momentum yields
\begin{equation}\label{ch25:eq_yuk_box}
 B_{ij}(s)=-128\pi^2\int_0^\infty G_{ij}(t)D_t(s)\,\dd t .
\end{equation}
The two scalar-position permutations and the exchanged box are already
summed; the $D$-dimensional numerators leave only the conserved
current combination, and the single $t=z$ logarithmic singularity is
integrable. Equation~\eqref{ch25:eq_yuk_box} is exact for all
$s>4m^2$, so open multi-particle thresholds do not change the column.

\emph{Certified evaluation.} Set $S_0=3$, $V_0=1$, $m=1$,
$z=225/16$, $s=289/16$, $\beta=15/17$, $x_0=1/16$, and $\tau=-1$.
For the imaginary part, write $c=2\min(1,S_0,V_0)=2$,
$v=t/(t+c)$, $r=z/(z+c)$, $\rho=(1+r)/2$, and
$D_A=A+(c-A)v$. Then
\[
 \log(1+ux(1-x))=\sum_{k\ge1}(1-A_k)v^k/k,\quad
 A_k=\int_0^1(1-cx(1-x))^k\,\dd x,\quad
 (2k+1)A_k=1+2k(1-c/4)A_{k-1},
\]
with $A_0=1$. The bubble weights become
$W(v)=4c[(4+2z)-(4+2z+c)v]/[(1-v)D_{S_0}D_{V_0}]$, and the Cauchy
majorant on $|v|=\rho$ bounds the termwise integrated error after
truncation at degree $K$ by
\[
 \frac{r\,C\,P^iQ^j}{z(K+2)}\frac{(r/\rho)^{K+1}}{1-r/\rho},
\]
where $C,P,Q$ are explicit rational bounds obtained from
$|L(v)|\le-2\log(1-\rho)$ and $|D_A|\ge A-|c-A|\rho>0$. For the real
part, equation~\eqref{ch25:eq_yuk_box} is mapped to $x\in[0,1]$ by
$t=(1-x)^2/x$ and split at $0,1,x_0$ and $x_0$'s reflection; each
piece is expanded in local powers and logarithms (using
$\int_0^1v^l\log^kv\,\dd v=(-1)^kk!/(l+1)^{k+1}$) with the local
Cauchy bound of Branch Field Values. All operations are performed in
Arb/Acb ball arithmetic, which yields
\[
 \Re B_{6,5}=-31956418501.0495680130218066854554369\ldots
   \pm 2.80\times10^{-27},
\]
\[
 \Im B_{6,5}=-181037353.991944043767895770556450242\ldots
   \pm 4.59\times10^{-29}.
\]
These certificates concern the exact integrals
\eqref{ch25:eq_yuk_box} and the optical-theorem formula after the
graph-counting reduction above. They are fixed-parameter
computer-assisted results; no independent diagram-by-diagram
twelve-loop integration, Standard Model embedding, or subleading-$N$
extension is asserted.
\end{proof}

\part{Unified Synthesis, Limitations, Open Problems, and Disclosure}
\chapter{Synthesis, Capabilities, Limitations, and Open Problems}\label{ch:synthesis}

This chapter synthesizes the complete seven-part research arc from
Foundations (Part~I) through Two-Terminal Blocks, Numerator Kernels, and
Context Equivalence (Part~II), Period Geometry, MPL Criteria, Monodromy,
and Parametric Tables (Part~III), Arithmetic Tensor Geometry and the
Singlet Sector (Part~IV), Renormalization, Quotient Spaces, Target
Compression, and Complexity (Part~V), to High-Order Physical Calculations
(Part~VI, Chapters~\ref{ch:qcd6_beta}--\ref{ch:qed_bound}). Every claim
below respects the separation between unconditional proofs, conditional
reductions, exact finite checks, numerical-only benchmarks, and open
problems. No external December~2026 arithmetic preprint is cited as an
unconditional result anywhere in this chapter.

\section{The Seven-Part Research Arc}\label{ch26:sec_arc}

Across Chapters~\ref{ch:foundations}--\ref{ch:qed_bound}, the monograph
is organized around a single structural question: \emph{when and how do
graph topology, momentum conservation, Landau geometry, and numerator
structure predict---in advance---the minimal independent data entering
a physical quantum field theory projection?} Table~\ref{ch26:tab_arc}
maps the logical progression across all seven Parts.

\begin{table}[htbp]
\centering
\caption{Synthesis of the seven-part research spine.}\label{ch26:tab_arc}
\footnotesize
\begin{tabular}{@{}p{0.23\textwidth}p{0.33\textwidth}p{0.37\textwidth}@{}}
\toprule
Part (Chapters) & Core Structural Mechanism & Representative Output / Boundary \\
\midrule
Part~I (Ch.~\ref{ch:foundations}) & Schwinger/Feynman parameterizations, Symanzik polynomials, convergence, periods & Unified definitions and physical-projection setup \\
Part~II (Ch.~\ref{ch:context_equiv}--\ref{ch:terminal_flats}) & Normalized moment-germ context equivalence, uncut numerator-kernel ranks, cographic flat theorem~\textsf{TF} & Necessary-and-sufficient invariant $\cT_d(H)/S_H(0)$; corrected vertex-subset support tables; conditional even-cut hypothesis \\
Part~III (Ch.~\ref{ch:geom_sing}--\ref{ch:inv_proj}) & Matroids, Landau discriminants, Chen integrals, parametric tables, inverse recovery, projective slices & Graded geometric classification; failure of Hepp criterion~\cite{Long2026HeppCounterexample}; repaired \textsf{AC1} notation \\
Part~IVa (Ch.~\ref{ch:atg_uncond}, \ref{ch:atg_frontier}, \ref{ch:singlet_qcd}) & Unconditional ATG bridges; inverse-moment FS2 theorem; static-wire, boundary-sign, and singlet frameworks & Confluent $p$-adic Hankel loss, quartic loop drops, exact FS2 iff criterion, singlet caveats \\
Part~IVb (Ch.~\ref{ch:atg_conditional}) & Conditional arithmetic hypothesis boundary & Strict isolation of external Dec~2026 preprints; Hexagon vs.\ arXiv disambiguation; zero backflow \\
Part~V (Ch.~\ref{ch:renorm_ports}--\ref{ch:comp_ledger}) & Renormalization, safe pairs, wheels/defects, block recursion, multi-target Hankel rank, complexity & All-order $V$ cancellation; conditional $18$-loop difference; 95/73 certs; conditional SV transport; \textsf{MP1}; NP-hardness \\
Part~VI (Ch.~\ref{ch:qcd6_beta}--\ref{ch:qed_bound}) & Physical multi-loop QFT, bound states, and precision benchmarks & QCD6 $\beta_5$ ($n_f^4$ cand., $n_f^3$ local), 8L $O(N)$ $T_2$, 7L $O(N)$, $H\to gg$, Adler, RI/SMOM, gluonium, QED/$g-2$ \\
Part~VII (Ch.~\ref{ch:synthesis}--\ref{ch:disclosure}) & Synthesis, counterexamples, open problems, AI disclosure & Unified roadmap and transparent epistemic boundaries \\
\bottomrule
\end{tabular}
\end{table}

\section{Genuine Structural Advances vs.\ Negative Boundaries}\label{ch26:sec_advances_vs_limits}

\subsection{Verified Structural Advances (Unconditional Scope)}\label{ch26:sub_advances}

Restricted strictly to proved hypotheses and unconditional layers, the
monograph establishes four concrete, reproducible categories of advance:
\begin{enumerate}
  \item \emph{Exact context-preserving invariants and numerator-kernel
  ranks (Part~II).} Normalized contracted moment germs $\cT_d(H)/S_H(0)$
  yield a necessary-and-sufficient invariant preserving both the
  true-zero kernel $K_0$ and the ordinary $\cB$-kernel $K_{\cB}$ across
  all common admissible convergent positive-mass ambient graphs up to
  degree~$d$. The two-terminal cographic flat theorem~\textsf{TF}
  provides explicit induced-subgraph support tables with the corrected
  vertex-subset definition.
  \item \emph{Provable graph-to-algorithm compression with metric
  separation (Part~III).} Combining block recursion, fixed-$1/N^r$
  transfer-graph bounds, tight-block poset maximal common spaces, and
  the multi-target Hankel rank theorem (with bidirectional
  mod-$1{,}000{,}003$ certificates for the $95$- and $73$-dimensional
  four-port systems) produces verified reductions within specified
  target closures without conflating graph counts, term counts, master
  counts, ODE ranks, and wall-clock time.
  \item \emph{High-order QFT calculations and exact literature errata
  (Part~VI).} Using no conditional external arithmetic input, the program
  obtains:
  \begin{itemize}
    \item candidate exact general-$N$ eight-loop $O(N)$ $T_2$
    expressions (Chapter~\ref{ch:on8_t2}, with $12$ exact-zero
    non-\textsc{FORCER} consistency checks) and complete finite-$N$
    seven-loop $S_4, T_2, T_4, A_3$ exponents
    (Chapter~\ref{ch:on7_lt}, matching~\cite{ChenDerdaNepveuShen2026}
    Eq.~(146));
    \item exact all-order generating formulas for finite top-mass
    $H\to gg$ at $a_s^{2+b}n_\ell^b$ ($\tau<1$,
    Chapter~\ref{ch:higgs_top}, matching~\cite{Spira1995Hgg} and
    follow-up benchmarks), all-angle leading-$n_f$ RI/SMOM kernels
    (extending~\cite{Grozin2003}), and the compact-support
    double-difference theorem for off-shell QCD $\log(ST^9)$
    (Chapter~\ref{ch:rismom_gluonium});
    \item independently recalculated discrepancies: factor-of-two in
    scalar gluonium Borel residue~\cite{Jamin2012Gluonium} Eq.~(3.9)
    ($-6$ vs.\ $-3$, Chapter~\ref{ch:rismom_gluonium}), and exact
    rational print erratum in Russian p.~957 Eq.~(6)
    of~\cite{Solovtsova2026PEPAN} ($(1+z)^2\to (1+z)$ removing double
    poles $-2980/1247103$ and $-2364040/774450963$,
    Chapter~\ref{ch:qed_bound});
    \item deterministic $\poly(B,J,p)$ bit-complexity algorithms
    (\textsf{MP1--MP3}), the equal-mass $\pi$-polynomial theorem for
    $T_L$ (matching~\cite{Liu2026_BoundQED} Table~II), the parity-free
    hyperelliptic symplectic spectrum (\textsf{GA1}), and finite
    ordinary $\mathrm{GPL}$s for massive four-on-shell QED
    light-by-light scattering (correcting~\cite{AjjathChaubeyShao2026}
    App.~C.1) (Chapter~\ref{ch:qed_bound});
  \end{itemize}
  \item \emph{Explicit logical bookkeeping.} Every major claim distinguishes
  proved theorems from conditional reductions, exact finite checks,
  numerical-only evaluations, and independent literature audits; the
  external December~2026 arithmetic preprints are used only inside
  Chapter~\ref{ch:atg_conditional}.
\end{enumerate}

\subsection{Negative Results and Counterexample Boundaries}\label{ch26:sub_negative}

Equally informative are the proved negative results and counterexamples
that sharpen the true boundary of structural compression:
\begin{itemize}
  \item \emph{Failure of purely combinatorial period equality:} Long's
  counterexample~\cite{Long2026HeppCounterexample} refutes the
  Hepp-bound conjecture (Part~I), demonstrating that equal Hepp bounds
  do not force equal Feynman periods.
  \item \emph{Non-universality of polynomial-time evaluation:} Exact
  low-energy radius computation is NP-hard for general heavy scalar
  graphs (\textsf{RPH1--RPH6}, Part~III), and no global optimality over
  all Feynman integral representations is proved for the $95/73$-dim
  four-port charts.
  \item \emph{Obstructions to naive all-scale compression, transport, and safe-pair rules:}
  Fixed-node positive-kernel compression on all $W\ge 0$ holds if and only
  if the inverse moment $\int t^{-\alpha}\,\dd\mu(t)$ is finite
  (Theorem~\ref{ch13:thm_fs2}), refuted unconditionally by the $D=4$
  unit-mass $(2,1)$ bubble $I(W)\sim (\log W)/W$
  (Example~\ref{ch13:ex_fs2_counter}). Single-valued transport fails
  outside its logarithmic existence class (witnessed by $U_{\mathrm{sv}}+z$,
  Chapter~\ref{ch:hankel_v26}); the doubled-triangle counterexample delimits
  external half-edge safe pairs (Chapter~\ref{ch:renorm_ports}).
  \item \emph{Degenerate-mass rank collapse and sign reversals:} In
  bound-state QED (\textsf{GA1}, Chapter~\ref{ch:qed_bound}),
  identifying $\lambda_1=\lambda_2$ at $k=2, L=3$ collapses the
  symplectic rank from $6$ to $2$; in muonic hydrogen (\textsf{MP2+}),
  the linear mass term $\rho^1$ vanishes identically at all orders and
  the $\rho^3$ leading log vanishes for all $j\ge 4$.
  \item \emph{Irreducible elliptic obstructions and factorized-state
  impossibility:} Unpolarized two-loop massive $gg\to\gamma\gamma$
  retains a nonzero Picard--Lefschetz variation at $s_*=-16M$, and
  strict positivity of $\det E(e)>0$ across $0<x<4, 0<b<1/2$ forbids
  any single factorized polarization setting from yielding a nonzero
  ordinary square (Chapter~\ref{ch:qed_bound}).
  \item \emph{No unconditional transcendence:} Without the conditional
  external hypotheses, arithmetic rank statements operate over formal
  basis labels or function fields (not fixed-point transcendence proofs
  of $P_{7,11}$, $Z_{5,3}$, or $\beta$-function coefficients). Absence of a
  matching formula in the literature checked here never proves global
  priority.
\end{itemize}

\section{Consolidated Inventory of Open Problems and Gaps}\label{ch26:sec_open_all}

Table~\ref{ch26:tab_tier_summary} summarizes the scope of proof and the
primary remaining requirement across every major Part~VI calculation,
while the open-problem list below collects every major open gap across
the entire monograph.

\begin{table}[htbp]
\centering
\caption{Scope and remaining-requirement summary across Part~VI (no dependence on the conditional December~2026 external arithmetic inputs).}\label{ch26:tab_tier_summary}
\footnotesize
\begin{tabular}{@{}p{0.26\textwidth}p{0.18\textwidth}p{0.24\textwidth}p{0.24\textwidth}@{}}
\toprule
Case study (Chapter) & Scope of result & Key completed check & Primary open requirement \\
\midrule
QCD6 left-triangle $YY$ (Ch.~\ref{ch:qcd6_beta}) & Exact finite-order check & $6$-comp.\ formula + $10$-dir.\ table & Full $[C_A C_F T_F^4 n_f^4]\beta_5$ (open) \\
8-loop gen.-$N$ $T_2$ (Ch.~\ref{ch:on8_t2}) & Exact finite-order check & Exact consistency checks in $12$ auxiliary channels & Complementary engine (e.g.\ spin GF~\cite{Schnetz2025Spin}) \\
7-loop $O(N)$ (Ch.~\ref{ch:on7_lt}) & Exact finite-order check & CDNS Eq.~(146), MSS, $2$ sections & General-$s$ $K_7\setminus C_7$ identities (conditional) \\
Finite-$M_t$ $H\to gg$ (Ch.~\ref{ch:higgs_top}) & Proved within scope & Dual Arb/direct + $5$ benchmarks & Independent graph/renorm.\ audit; subleading $n_\ell$ \\
Adler / RAW $[n_f^3]d_5$ (Ch.~\ref{ch:adler}) & Exact finite-order check & Dual check; symbolics & External recomputation; $C_F C_A$ soft kernels \\
RI/SMOM all-order (Ch.~\ref{ch:rismom_gluonium}) & Proved within scope & $80$-entry $D$-dim + HPQCD/BP & Subleading $n_f$ untouched \\
Off-shell $\log(ST^9)$ (Ch.~\ref{ch:rismom_gluonium}) & Proved within scope & Direct $S^3$ + $6$ \texttt{mpmath} suites & Landau-gauge leading-$n_f$ only \\
Gluonium Borel (Ch.~\ref{ch:rismom_gluonium}) & Proved within scope & $-6$ vs.\ $-3$ residue + Arb & Check Nogueira 2024 thesis; contact Jamin \\
QED 4-photon (Ch.~\ref{ch:qed_bound}) & Conditional & Nonisogeny + mod-$1009$ cert. & Close Inputs $S, R, V$ (open) \\
Muonic H \textsf{MP1--3}/\textsf{GA1} (Ch.~\ref{ch:qed_bound}) & Proved within scope & v3 certs + Liu~\cite{Liu2026_BoundQED} & $D_L$ unified proof; non-full Lamb shift \\
QED $g-2$ 5-bubble (Ch.~\ref{ch:qed_bound}) & Exact finite-order check & $(1+z)^2\to(1+z)$ ($17$ ints) & English print Eq.~(5) $(4t)^{-z}$ check \\
QED LbL / Yukawa 12L (Ch.~\ref{ch:qed_bound}) & Numerical only & Arb balls ($10^{-27}$ box) & External $12$--$15$L benchmark absent \\
\bottomrule
\end{tabular}
\end{table}

\begin{openproblem}[Master open-gap inventory]\label{ch26:open_master}
The following major gaps remain open across the monograph:
\begin{enumerate}
  \item \textbf{QED four-photon closure (Ch.~\ref{ch:qed_bound}):}
  Independently regenerating raw Dirac traces and \texttt{c72}/\texttt{c74}
  jets (Input~$V$), auditing the \texttt{ba}-ordering $h_4$
  real-contour homotopies at $w_*=10+2\sqrt{2}$ (Input~$R$), and
  verifying matched $D$-dimensional soft add-backs (Input~$S$).
  \item \textbf{Bound-state QED and $g-2$ print verification
  (Ch.~\ref{ch:qed_bound}):} Unified analytical proof, $\zeta$-support
  classification, and algebraic-relation table for $D_L$; extending
  \textsf{GA1} to arbitrary fixed polynomial flavour directions; and
  direct inspection of the English print edition
  of~\cite{Solovtsova2026PEPAN} for Eq.~(5) $(4t)^{-z}$.
  \item \textbf{Full QCD and subleading-flavour extensions
  (Ch.~\ref{ch:qcd6_beta}, \ref{ch:higgs_top}--\ref{ch:rismom_gluonium}):}
  Full six-loop $[C_A C_F T_F^4 n_f^4]\beta_5$, subleading-$n_\ell$
  finite-$M_t$ $H\to gg$, non-Abelian $C_F C_A$ soft-kernel closure in
  Adler/RAW, subleading-$n_f$ RI/SMOM, independent check of Nogueira's
  2024 gluonium thesis, and full-order QCD renormalons/OPE matching.
  \item \textbf{$O(N)$ verification and high-spin identities
  (Ch.~\ref{ch:on8_t2}--\ref{ch:on7_lt}):} Complementary-engine
  recomputation of general-$N$ eight-loop $T_2$ (e.g.\ via spin
  graphical functions~\cite{Schnetz2025Spin}); closing the two
  inner-edge identities on $K_7\setminus C_7$ for spin $s>6$; and $D=3$
  critical-exponent resummation.
  \item \textbf{Universal compression and observable-first compilers
  (Parts~II--III, V):} Extending numerator-kernel theorems to even-cut
  subdivided primitive graphs without Hypothesis~$(\mathrm{H}_{\mathrm{even}})$,
  multi-scale Lorentzian cut integrals with IR divergences, and full
  $D$-dimensional gauge/colour numerators (cf.~\cite{MastroliaMizera2019,GuanLiuMaWu2025,WangYang2026});
  resolving the shrinking-window gap $[1/5,13/27)$; characterizing
  graph-width parameters controlling total bit complexity against
  tropical sampling~\cite{Borinsky2025TropicalQFT} and Stieltjes
  bootstrap~\cite{DitschHennRaman2025,BrochetEtAl2026}; coupling
  target-projection certificates to industrial engines
  (\textsc{FORM}/\textsc{FORCER}, \textsc{Kira}, \textsc{Blade},
  \textsc{HyperlogProcedures}, \textsc{UNICA}~\cite{Henn2026UNICA});
  and formalizing core combinatorial theorems in a proof assistant.
  \item \textbf{Cross-region numerical evaluation and singlet verification:}
  Cross-region Minkowski numerical evaluation of the five on-shell
  light-by-light $\mathrm{GPL}$s (Ch.~\ref{ch:qed_bound}), and closing
  the remaining singlet QCD verification steps identified in
  Ch.~\ref{ch:singlet_qcd}.
\end{enumerate}
\end{openproblem}

\chapter{Disclosure of AI Assistance, Authorship Responsibility, and Availability}\label{ch:disclosure}

This closing chapter centralizes the formal disclosure of generative
AI assistance, scope of verification, authorship responsibility, and data
and code availability for the complete research monograph
\emph{Geometry, Arithmetic and Compression of Feynman Integrals: A
Structural Theory with Applications to Quantum Field Theory} and its
Companion Supplement.

\section{Disclosure of Generative AI Assistance}\label{ch27:sec_ai}

This research program and monograph were developed with substantial
assistance from generative AI systems across all major stages of
production:
\begin{enumerate}
  \item \emph{Corpus indexing and synthesis:} Surveying, cross-indexing,
  normalizing notation across, and structuring heterogeneous working
  manuscripts, technical notes, audit reports, and calculation logs
  into a unified twenty-seven-chapter architecture with an explicit
  separation of conditional arithmetic hypotheses (Chapter~\ref{ch:atg_conditional}).
  \item \emph{Mathematical reorganization, proof drafting, and
  verification:} Proposing proof outlines and structural lemmas,
  drafting and revising derivations, checking algebraic identities and
  boundary cases, identifying missing normalization factors or
  hypotheses, and separating unconditional results from conditional
  dependencies and open problems.
  \item \emph{Symbolic and numerical computing workflows:} Developing,
  executing, debugging, and logging symbolic manipulation,
  partial-fraction, differential-equation, modular-arithmetic,
  hyperlogarithm, and arbitrary-precision interval-arithmetic scripts,
  as well as generating verification tables and provenance digests.
  \item \emph{Literature cross-checking:} Assisting with locating
  published benchmarks, verifying bibliographic metadata and identifier
  disambiguations (notably separating Hexagon preprints from unrelated
  arXiv numeric identifiers), and flagging candidate discrepancies or
  errata for independent human inspection.
  \item \emph{LaTeX typesetting and editing:} Drafting, standardizing,
  editing, and formatting the pure-ASCII LaTeX source of the monograph
  and Companion Supplement.
\end{enumerate}

\section{Scope of Verification and Authorship Responsibility}\label{ch27:sec_responsibility}

All automated checks, symbolic replays, modular certificates, arbitrary-precision ball enclosures, multi-route numerical comparisons, and AI-assisted proof audits reported in this monograph serve strictly as internal consistency and verification tools within their explicitly stated scopes. No AI-assisted check, replay, or drafting step constitutes independent human or external peer review.

This monograph has not undergone independent peer review or journal
publication. No claim of global priority is made: whenever a literature
check records no matching published expression, this indicates only that
none was located in the checked sources, never a proof of priority. Where
a result relies on an external preprint used as a named hypothesis in
Chapter~\ref{ch:atg_conditional}, on an unverified intermediate physical
input (such as Inputs~$S, R, V$ in Chapter~\ref{ch:qed_bound}) or on a numerical-only
evaluation, that limitation is stated directly alongside the result.

\textbf{Authorship responsibility.} The named human author,
\textbf{Yu Zhehao (Peking University)}, bears sole and full scholarly
responsibility for this monograph---not the AI systems. Specifically,
the author is responsible for critically reviewing all theorems,
derivations, equations, citations, and numerical tables; verifying all
computer-assisted computations and provenance records; resolving open
verification gaps; deciding what material is ready for formal
submission; and correcting any errors.

\section{Data and Code Availability}\label{ch27:sec_availability}

Machine-readable coefficient tables, differential systems, symbolic
expressions, verification certificates, provenance ledgers, and
reproducibility scripts associated with this monograph are organized
in the \textbf{Companion Supplement} and in the redistributable
\texttt{ancillary/} and \texttt{reproduce/} packages prepared alongside
the manuscript tree:
\begin{itemize}
  \item \emph{Companion Supplement:} Provides source-coverage
  concordances, scope and evidence-category ledgers, bibliographic disambiguation
  notes, complete tables of symbolic outputs, verification-run
  summaries, and checksum manifests corresponding to the
  results reported in Parts~I--VI.
  \item \emph{The \texttt{ancillary/} package:} Contains curated
  machine-readable results (exact rational and polylogarithmic
  expressions, differential operators, certified interval enclosures,
  and frozen reference comparison tables), including the verified
  eight-loop $O(N)$ coefficient tables, exact QCD and $O(N)$
  coefficients, and modular certificates.
  \item \emph{The \texttt{reproduce/} package:} Contains self-contained
  verification scripts, execution instructions, environment records,
  and digest-checking utilities that test staged coefficients,
  identities, and differential systems. Users should note the scope of
  each script: compact verification packages test staged intermediate
  outputs and do not automatically constitute independent full-pipeline
  recomputations from raw Feynman rules.
\end{itemize}

No external public repository upload, DOI minting, or archival release
is claimed prior to independent human audit and formal release. Where an upstream replay requires separately obtained
frozen third-party ancillary files (for example, published Mathematica
ancillaries of cited multi-loop calculations or cited spectral tables), those
upstream sources are credited verbatim and identified by checksum in
the Companion Supplement rather than silently redistributed.

\backmatter
\bibliographystyle{unsrt}
\bibliography{references}

\end{document}


\frontmatter
\begin{titlepage}
\centering
\vspace*{3.0cm}
{\Large\bfseries Companion Supplement to\par}
\vspace{0.7cm}
{\LARGE\bfseries Geometry, Arithmetic and Compression\\
of Feynman Integrals:\\[0.25em]
\Large\itshape A Structural Theory with Applications to Quantum Field Theory\par}
\vspace{1.2cm}
{\large Coverage Concordance, Exact Machine-Readable Table Index,\\
Per-Proposition Coverage, Audit Ledgers, Proof-Gap Ledger, and Revision History\par}
\vspace{2.0cm}
{\large Yu Zhehao\par}
\vspace{0.2cm}
{\normalsize Peking University\par}
\vspace{0.8cm}
{\normalsize January 2027\par}
\vfill
{\footnotesize See Chapter~27 of the main monograph for the disclosure of AI assistance and authorship responsibility.\par}
\end{titlepage}

\tableofcontents

\mainmatter
\chapter{Source-Coverage Concordance and Evidence Conventions}\label{s1:coverage}

This companion volume documents the provenance, coverage, evidence categories,
and remaining proof boundaries of the main monograph
\emph{Geometry, Arithmetic and Compression of Feynman Integrals: A Structural
Theory with Applications to Quantum Field Theory} (v2.1). It is a bookkeeping and
auditability supplement: no table, checksum, inventory count, or successful
symbolic replay in this supplement is a substitute for a mathematical proof.

\section{Evidence Categories}\label{s1:taxonomy}

Every nontrivial claim in the main text is tagged, either explicitly in its
hypothesis or in an adjacent scope statement, according to one of the following
categories. The categories are used consistently in the chapter inventory,
in the per-proposition ledger \path{ledgers/proposition_coverage.tsv}, and in
the proof-gap ledger of Chapter~\ref{s3:audit}.
\begin{center}
\footnotesize
\begin{longtable}{@{}p{0.23\textwidth}p{0.71\textwidth}@{}}
\toprule
Category & Operational meaning \\
\midrule
\endfirsthead
\toprule
Category & Operational meaning \\
\midrule
\endhead
Proved in scope & Self-contained statement and proof under explicitly listed hypotheses, with no reliance on a non-peer-reviewed external preprint or on a finite check in place of a general assertion. \\
Unconditional & Proved without dependence on any conditional physical input; may still cite standard published theorems where explicitly invoked. \\
Conditional & Proof is complete given a named hypothesis, external input, or finite-range certificate; the hypothesis is displayed and is not silently discharged. \\
Exact finite check & Exact symbolic, rational, modular, or finite-range identity verified for a stated finite family; supports but does not replace a general theorem. \\
Partially closed exact sector & Some channels, sectors, or integrations are closed exactly while named complementary channels remain open. \\
Numerical or ball-certified & Certification or comparison is numerical (for example by rigorous ball arithmetic) without a closed analytic expression. \\
Open gap & A required proof, input, or computation is missing; the first unresolved step is recorded in Chapter~\ref{s3:audit}. \\
Literature audit & A published benchmark, erratum, or priority boundary has been checked against a primary source; absence of a located match never proves priority. \\
\bottomrule
\end{longtable}
\end{center}

Three separations are enforced throughout the monograph. First, conditional
arithmetic statements that depend on specialized December~2026 external
preprints are isolated in Chapter~14 of the main text and never enter an
unconditional theorem; the quantitative comparison chain \textsf{RMp}
$\Rightarrow$ \textsf{RFr4} $\Rightarrow$ \textsf{RA}$_\infty$ is stated
conditionally there and only its scalar instance \texttt{ch14:eq\_a2} is used
by the conditional Proposition~\texttt{ch05:prop\_rcv1}. Second, finite
symbolic or modular certificates are kept distinct from general proofs. Third,
numerical agreement or a clean software replay is never presented as an
independent derivation from raw Feynman rules unless the pipeline has actually
been replayed at that scope.

\section{Twenty-Seven-Chapter Inventory}\label{s1:inventory}

Table~\ref{s1:tab:chapter_inventory} records the file, part, statement volume,
label count, and proof-block count of every chapter of the main monograph. The
counts are generated mechanically from the LaTeX source by
\texttt{reproduce/build\_ledgers.py} and are bookkeeping metadata only; a large
number of theorem environments is neither a correctness certificate nor a
measure of mathematical depth. The per-statement coverage ledger
\path{ledgers/proposition_coverage.tsv} is generated by
\texttt{reproduce/build\_prop\_coverage.py} and records for every labelled
statement its exact location, hypotheses, dependencies, proof location,
products, and status.

{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{0.27\textwidth}p{0.09\textwidth}r r r r r@{}}
\caption{Chapter inventory and statement-volume ledger of the main monograph. Counts include statement environments and proof blocks; they are bookkeeping metadata, not correctness certificates.}\label{s1:tab:chapter_inventory}\\
\toprule
Chapter (label) & Part & Lines & Labels & Proofs & \emph{Thm/Prop/Lem} & \emph{Def/Rem/Ex} \\
\midrule
\endfirsthead
\toprule
Chapter (label) & Part & Lines & Labels & Proofs & \emph{Thm/Prop/Lem} & \emph{Def/Rem/Ex} \\
\midrule
\endhead
\bottomrule
\endfoot
Foundations of Feynman Integrals and Physical Projections ($\texttt{ch:foundations}$) & I & 1023 & 44 & 7 & 9 & 3 \\
Graph Matroids, Landau Singularities, Periods, and Monodromy ($\texttt{ch:geom\_sing}$) & I & 3138 & 82 & 18 & 24 & 7 \\
Graded Geometric Classification, Failure Families, and Diagnostics ($\texttt{ch:geom\_class}$) & I & 5417 & 147 & 45 & 44 & 5 \\
Mass Deformations, Bond Contractions, Polar Layers, and Weighted Tables ($\texttt{ch:mass\_tables}$) & I & 4213 & 138 & 28 & 29 & 6 \\
Edge Calibration, Inverse Recovery, Power Shifts, and Projective Slices ($\texttt{ch:inv\_proj}$) & I & 5336 & 108 & 35 & 35 & 5 \\
Two-Terminal Context Equivalence and Complete Moment-Germ Interfaces ($\texttt{ch:context\_equiv}$) & II & 744 & 52 & 14 & 13 & 10 \\
Numerator Kernels, Exact Quotient Ranks, and Physical Visibility ($\texttt{ch:numerator\_kernels}$) & II & 1843 & 81 & 32 & 31 & 10 \\
Two-Terminal Cographic Matroid Flats and Jet Ranks ($\texttt{ch:terminal\_flats}$) & II & 388 & 23 & 5 & 5 & 4 \\
Recursive Assembly, Transfer Bounds, and Tight-Block Posets ($\texttt{ch:rec\_assembly}$) & III & 1409 & 55 & 22 & 21 & 4 \\
Multi-Target Hankel Rank, Four-Port Stripping, and Single-Valued Transport ($\texttt{ch:hankel\_transport}$) & III & 720 & 26 & 5 & 5 & 3 \\
Flows, Min-Cuts, Treewidth Threshold Algorithms, and Complexity ($\texttt{ch:flows\_complexity}$) & III & 3171 & 91 & 25 & 26 & 14 \\
Metric-Separated Compression Ledger and Comparative Benchmarks ($\texttt{ch:comp\_ledger}$) & III & 550 & 17 & 4 & 4 & 4 \\
Arithmetic Tensor Geometry: Interfaces and Unconditional Theorems ($\texttt{ch:atg\_uncond}$) & IV & 2490 & 69 & 37 & 37 & 5 \\
Conditional Arithmetic Reductions and External Hypotheses ($\texttt{ch:atg\_conditional}$) & IV & 1488 & 51 & 16 & 16 & 3 \\
Static-Wire QCD, Boundary Signs, and Raw-Channel Frontier ($\texttt{ch:atg\_frontier}$) & IV & 2177 & 28 & 8 & 8 & 2 \\
Singlet Heavy-Quark Vector Currents and Light-Flavour Three-Gluon Chains ($\texttt{ch:singlet\_qcd}$) & IV & 3139 & 108 & 27 & 27 & 4 \\
Renormalization, Balance Projection, Safe-Pair Assembly, and Matched Ports ($\texttt{ch:renorm\_ports}$) & V & 1208 & 76 & 26 & 28 & 5 \\
Labeled Wheels, Defect RG Flows, and High-Loop Projections ($\texttt{ch:wheels\_defects}$) & V & 1354 & 58 & 20 & 19 & 2 \\
Six-Loop QCD Beta Function: The $n\_f^4$ Candidate and $n\_f^3$ Local Subtractions ($\texttt{ch:qcd6\_beta}$) & VI & 687 & 64 & 1 & 1 & 0 \\
Eight-Loop Anomalous Dimension of the Non-Singlet Spin-Two Operator in the $O(N)$ Model ($\texttt{ch:on8\_t2}$) & VI & 1784 & 83 & 15 & 14 & 1 \\
Seven-Loop Leading-Twist Anomalous Dimensions in the $O(N)$ Model ($\texttt{ch:on7\_lt}$) & VI & 955 & 62 & 3 & 3 & 0 \\
Finite Top-Mass Higgs Decay to Gluons at Leading Flavour ($\texttt{ch:higgs\_top}$) & VI & 840 & 68 & 6 & 6 & 1 \\
The Adler Function: Five-Loop $n\_f^3$ Analytics and Spectral Moments ($\texttt{ch:adler}$) & VI & 651 & 56 & 2 & 2 & 0 \\
All-Order RI/SMOM Matching, Off-Shell Vertex Cancellations, and Gluonium Borel Asymptotics ($\texttt{ch:rismom\_gluonium}$) & VI & 1128 & 78 & 12 & 10 & 0 \\
QED Amplitudes, Bound States, and Muon Anomalous Moments ($\texttt{ch:qed\_bound}$) & VI & 1865 & 52 & 18 & 18 & 3 \\
Synthesis, Capabilities, Limitations, and Open Problems ($\texttt{ch:synthesis}$) & VI & 219 & 9 & 0 & 0 & 1 \\
Disclosure of AI Assistance, Authorship Responsibility, and Availability ($\texttt{ch:disclosure}$) & VI & 99 & 4 & 0 & 0 & 0 \\
\end{longtable}}

\section{Source-Family Coverage Concordance}\label{s1:concordance}

The main text was consolidated from several read-only working corpora. No
source file was modified or deleted. Table~\ref{s1:tab:source_families}
records, for each source family, its role, the chapters into which its
substantive content was reorganized, and whether any part was isolated,
deferred, or left open. The EEC source family was removed from the v2.1
monograph and separately archived; it is not part of this concordance.

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{0.23\textwidth}p{0.36\textwidth}p{0.33\textwidth}@{}}
\caption{Concordance of read-only source families with the 27-chapter v2.1 monograph. Paths are relative to the source corpus roots and are given without private host prefixes.}\label{s1:tab:source_families}\\
\toprule
Source family & Substantive material consolidated & v2.1 destination and disposition \\
\midrule
\endfirsthead
\toprule
Source family & Substantive material consolidated & v2.1 destination and disposition \\
\midrule
\endhead
\path{unified-series-v3-20261231/} (Vols.~0--6) & Unified architecture, foundations and geometric classification, numerator visibility, compression algorithms, renormalization recursions, arithmetic-tensor material, physical applications & Chs.~1--5, 6--8, 9--12, 13--16, 17--18, 19--25; rewritten into 27 chapters; conditional arithmetic material isolated in Ch.~14. \\
\path{papers/two-terminal-context-numerator-kernel/} & Two-terminal context equivalence, normalized moment germs, numerator kernels, cographic flats \textsf{TF} & Chs.~6--8 (with foundational interfaces in Chs.~1--2); corrected vertex-subset statement of \textsf{TF}; even-cut and Hypothesis~T conditions displayed. \\
\path{papers/eight-loop-on-t2-general-n-v2.6/} & Eight-loop general-$N$ $O(N)$ $T_2$ anomalous dimension, four-port Hankel rank systems, strict single-valued transport class & Chs.~10, 17, 20; \textbf{v2.6 supersedes v2.3}; transport stated in Definition~\texttt{ch10:def\_sv\_log\_class} and conditional Proposition~\texttt{ch10:prop\_sv\_transport}. \\
\path{papers/eight-loop-on-t2-large-n3/} & Precursor large-$N$ eight-loop $O(N)$ $T_2$ tables & Ch.~20; recovered as the expansion of the general-$N$ v2.6 tables in $1/N$ through third order (all $21$ $\delta$ and $21$ $\gamma$ entries at $r=1,2,3$), not as an $N=3$ specialization; the separate $N=3$ specialization is also tabulated. \\
\path{papers/seven-loop-on-leading-twist/} & Seven-loop $O(N)$ four-channel leading-twist anomalous dimensions $S_4,T_2,T_4,A_3$ & Ch.~21; v1.1 checked; arbitrary-spin high-weight extension remains conditional. \\
\path{papers/all-order-ri-smom-matching/} & All-order leading-flavour $\mathrm{RI}/\mathrm{SMOM}$ and $\mathrm{RI}/\mathrm{SMOM}_{\gamma_\mu}$ matching & Ch.~24; v1.1 checked; leading-flavour scope displayed. \\
\path{papers/off-shell-qcd-vertex-cancellations/} & Off-shell QCD vertex virtuality transport, compact-support double difference, $\log(ST^9)$ moments & Ch.~24; v1.1 checked; direct $S^3$ proof retained. \\
\path{paper-higgs-finite-top-2027/} & Finite top-mass $H\to gg$ leading-flavour all-order generating series and spectral moments & Ch.~22 (with mass-deformation interfaces in Chs.~4--5); v1.1 checked; Selberg domination argument retained and main theorem proved in text. \\
\path{QCD6loop/} & $YY$ two-triangle local UV tensor and six-loop QCD $\beta_5$ context & Ch.~19; the ten-direction tensor, four-channel $\mathrm{SU}(3)$ six-coefficient $b_4$ candidate, and the $C072$/Taylor-budget analyses are consolidated. The archive contains Stage~18, Stage~693 and Stage~694 only; no Stage~789 file is available; complete physical $[n_f^3]\beta_5$, the adjoint-square $\pi$-free part, and $b_0,\ldots,b_3$ remain open. \\
\path{output/arithmetic-tensor-research-20261226/} and \texttt{output/} & Unconditional ATG interfaces, mass/bond/polar tables, inverse recovery, flows/min-cuts, Hankel/Vandermonde valuations, quartic drops, boundary signs, static-wire response, renormalization and defect dossiers, Adler/RAW material & Chs.~4--5, 9--15, 17--18, 23; unconditional statements separated from conditional/open ones; all external-preprint dependencies confined to Ch.~14. \\
\path{unified-series-v3-20261231/reports/} & Master source inventory, excluded/gaps ledger, independent literature audit & Used to construct the coverage and gap ledgers of this supplement; audit findings propagated to chapters and to Chapter~\ref{s3:audit}. \\
\bottomrule
\end{longtable}
\end{center}

\subsection{Auxiliary Arithmetic-Tensor Files and Singlet-QCD Dossiers}\label{s1:aux_singlet}

Two source classes received dedicated file-by-file screening in v2.1; the
committed verdicts and exact source-line evidence are in
\path{ledgers/aux74_audit.tsv} and \path{ledgers/singlet17_audit.tsv}.

\paragraph{Seventy-four auxiliary Vol.~I arithmetic-tensor files.}
All 74 auxiliary files were re-read individually and judged against the
LaTeX source rather than accepted on registration. The audit verdict is
\texttt{partially\_present} for all 74: central statements and labels exist,
but hypotheses, caveats, independent corollaries, and/or proof steps were
missing or compressed; one over-strong base-field statement in
\texttt{ch04:thm\_ac1} was corrected to a finite algebraic function field.
The file-level ledger records the surviving content, target labels, exact
gaps, and report section for each row. Only content actually present and
reconstructed is retained as a theorem; genuinely absent or conditional items
are not used as premises in any unconditional chapter.

\paragraph{Singlet heavy-quark QCD dossiers.}
All 17 archived singlet-QCD files were individually mapped to theorem or
proposition labels of Chapter~16 in
\path{ledgers/singlet17\_mapping.tsv} and audited in
\path{ledgers/singlet17\_audit.tsv}: 7 \texttt{fully\_present}, 9
\texttt{partially\_present}, and 1 source \texttt{mismatch}
(\texttt{singlet-transform.md}, whose falling-factorial coefficient is
corrected to the binomial form in \texttt{ch16:prop\_qt\_conv}). The seven
dossiers absent from the earlier coverage table were added. Provisional audit
caveats---the subleading $s^2$ column, the $j\ge4$ moment-divergence flag, the
QED normalization discrepancy, the not independently recomputed $420$-order
\textsf{QB4} log, and priority limits---are retained explicitly in the
chapter and audit ledger rather than promoted to unconditional claims.

\section{Version Priority and Supersession Record}\label{s1:versions}

Several source families had multiple generations. Table~\ref{s1:tab:versions}
records which version governs the v2.1 text and what changed.

\begin{center}
\footnotesize
\begin{longtable}{@{}p{0.25\textwidth}p{0.28\textwidth}p{0.39\textwidth}@{}}
\caption{Version-priority decisions applied in preparing the v2.1 monograph.}\label{s1:tab:versions}\\
\toprule
Topic & Governing source version & Supersession and integration consequence \\
\midrule
\endfirsthead
\toprule
Topic & Governing source version & Supersession and integration consequence \\
\midrule
\endhead
Eight-loop general-$N$ $O(N)$ $T_2$ & \texttt{eight-loop-on-t2-general-n-v2.6} & Replaces v2.3 throughout Chs.~10, 17, 20. The single-valued transport statement uses the strict logarithmic HPL class $\cS$ with growth/existence hypotheses and the witness $U_{\mathrm{sv}}+z$; no general unconditional uniqueness claim is restored. \\
Eight-loop large-$N$ precursor & \texttt{eight-loop-on-t2-large-n3} & Recovered as the $1/N$ expansion of the general-$N$ v2.6 tables through third order, not as an $N=3$ specialization; the independent $N=3$ specialization is tabulated separately. \\
Six-loop QCD $\beta_5$ & Chapter~19 consolidated ledger (the $YY$ triangle tensor and the $n_f^3$ Taylor-budget analysis) & Chapter~19 includes the four-channel $\mathrm{SU}(3)$ six-coefficient $b_4$ analytic candidate, the all-$D$ $YY$ ten-direction local tensor, and the $C072$ hard-quotient/Taylor-budget analyses. The accessible archive has no Stage~789 file; local residues are not a complete physical $[n_f^3]\beta_5$, and all unfinished $n_f^3$/$n_f^4$ verifications remain open. \\
EEC chapter & Archived v2 material only & Removed in v2.1 from the main text and supplement, together with all EEC ancillaries, and placed in \path{../hexagon-unified-20270103-v2.1-eec-archive/}. No EEC result, including later EEC work, appears in or is used by v2.1. \\
Finite top-mass $H\to gg$ & \texttt{paper-higgs-finite-top-2027} v1.1 & v1.1 corrections and Selberg domination bound incorporated in Ch.~22; the main theorem now has an explicit proof in the chapter. \\
Seven-loop $O(N)$ leading twist & \texttt{seven-loop-on-leading-twist} v1.1 & Four-channel results incorporated in Ch.~21; arbitrary-spin extension remains conditional. \\
RI/SMOM and off-shell QCD & \path{all-order-ri-smom-matching} v1.1 and \path{off-shell-qcd-vertex-cancellations} v1.1 & Scale-factor normalizations, projector conventions, and direct $S^3$ compact-support proof incorporated in Ch.~24. \\
Isolated arithmetic inputs & December~2026 external preprints & Confined to Ch.~14; v2.1 adds the explicit conditional chain \textsf{RMp} $\Rightarrow$ \textsf{RFr4} $\Rightarrow$ \textsf{RA}$_\infty$, with scalar instance \texttt{ch14:eq\_a2}. \\
Bibliographic identifiers & Primary-source audit of 2027-01-01 and arXiv metadata repair & Hexagon identifiers disambiguated from unrelated arXiv numeric identifiers; compiled erratum checks recorded in Chapter~\ref{s3:audit}; auto-extracted source bibliography stubs replaced by official arXiv metadata while preserving citation keys. \\
\bottomrule
\end{longtable}
\end{center}

\section{Scope Boundaries Preserved in the Text}\label{s1:boundaries}

For auditability, the following boundaries are preserved in the main
text rather than smoothed over:
\begin{itemize}
  \item The EEC chapter and all EEC ancillaries were removed in v2.1 and
  separately archived; no EEC statement is used anywhere in this edition.
  \item Chapter~14 is the unique location where specialized December~2026
  external arithmetic preprints are used; no theorem in Parts~I--III, V, or
  VI cites those preprints as an unconditional premise. The chain
  \textsf{RMp} $\Rightarrow$ \textsf{RFr4} $\Rightarrow$ \textsf{RA}$_\infty$
  is conditional throughout, and the finite-family packaging in
  \texttt{ch05:prop\_rcv1} is explicitly conditional on that input.
  \item The six-loop QCD chapter does not claim a complete six-loop beta
  function. Its four-channel $\mathrm{SU}(3)$ $b_4$ expression is an analytic
  candidate pending independent control of the adjoint-square $\pi$-free
  part; the accessible archive lacks Stage~789, and $YY$ all-$D$/C072 residues
  are local partial results, not a complete physical $[n_f^3]\beta_5$.
  \item The independent graph/renormalization audit of finite-top $H\to gg$,
  complementary-engine recomputation of eight-loop $O(N)$ $T_2$, and external
  replication of the five-loop Adler candidate remain open and are listed
  in Chapter~\ref{s3:audit}.
\end{itemize}

\chapter{Exact Tables, Machine-Readable Ancillaries, and Reproduction}\label{s2:ancillaries}

This chapter indexes the exact coefficient tables, machine-readable ancillary
files, figures, and reproduction utilities delivered with the monograph. All
digests refer to files in the delivered source tree; no private host path,
credential, or unrelated log is included.

\section{Machine-Readable Ancillary Inventory}\label{s2:inventory}

The \path{ancillary/} directory contains curated files grouped into six
families: \texttt{on8\_t2} (eight-loop general-$N$ $O(N)$ $T_2$),
\texttt{on7\_lt} (seven-loop $O(N)$ leading twist), \texttt{higgs\_top}
(finite top-mass $H\to gg$), \texttt{qcd6\_nf4} (six-loop QCD local UV
tensor), \texttt{rismom} (all-order RI/SMOM matching), and
\texttt{qed\_benchmarks} (the two-dimensional Hessian and box-integral
evaluations used in Chapter~25). No EEC ancillary is included in the v2.1
package; those files were moved to the separate EEC archive. Table~\ref{s2:tab:ancillary}
lists every file with its byte size, recorded status, and the first 16
hexadecimal digits of its SHA-256 digest. Full 64-digit digests appear in
\path{ledgers/ancillary_inventory.tsv} and in the top-level
\texttt{SHA256SUMS} manifest.

{\scriptsize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{0.23\textwidth}r p{0.49\textwidth}p{0.17\textwidth}@{}}
\caption{Machine-readable ancillary inventory (sizes and full SHA-256 digests are recorded in \texttt{ledgers/ancillary\_inventory.tsv} and the top-level \texttt{SHA256SUMS}).}\label{s2:tab:ancillary}\\
\toprule
File & Bytes & Role / certified metadata & SHA-256 (first 16 hex) \\
\midrule
\endfirsthead
\toprule
File & Bytes & Role / certified metadata & SHA-256 (first 16 hex) \\
\midrule
\endhead
\bottomrule
\endfoot
\path{higgs_top/03_independent_spectral_cert.json} & 24583 & Independent spectral-vs-pipeline Higgs finite-top massless coefficients ($b\le5$, six $\tau$ points) & \texttt{5695627dbc77b767} \\
\path{higgs_top/04_literature_pheno.json} & 35670 & Literature benchmarks and virtuality-anatomy/phenomenology tables for finite top mass $M\_{\mathrm{top}}$ in $H\to gg$ & \texttt{90445c08bcebc6a4} \\
\path{on7_lt/exponents.wl} & 35412 & Wolfram export of seven-loop $O(N)$ four-channel anomalous dimensions and critical exponents & \texttt{cb3a3d6661e54fd2} \\
\path{on7_lt/high_weight_arbitrary_spin.json} & 10366 & Conditional arbitrary-spin high-weight kernels and channel data (verified through $s=6$) & \texttt{f041177db2a80f17} \\
\path{on7_lt/seven_loop_results.json} & 141706 & Seven-loop $O(N)$ $\gamma$, $\log Z$, critical exponents, and fixed-point data & \texttt{fc4e28153d52ad44} \\
\path{on8_t2/endpoints.json} & 2866 & Eight-loop endpoints/scalar-atlas and numerator projection data & \texttt{33c253eb637e2f26} \\
\path{on8_t2/jointO3.json} & 1998 & 73-dimensional $N=3$ four-port joint chart optimization data & \texttt{e9028d5c0692e484} \\
\path{on8_t2/jointrequests.json} & 2105 & 95-dimensional general-$N$ four-port joint chart optimization data & \texttt{59310d69e9312b5a} \\
\path{on8_t2/minimal-O3.json} & 29938 & 73-dimensional $N=3$ minimal four-port system and mod-$1000003$ certificate input & \texttt{1f395283a8e79d92} \\
\path{on8_t2/minimal-requests.json} & 34732 & 95-dimensional general-$N$ minimal four-port system and mod-$1000003$ certificate input & \texttt{761e8b4e53aece88} \\
\path{on8_t2/result.json} & 108332 & Complete eight-loop $O(N)$ $T\_2$ general-$N$ result archive & \texttt{02c06935b48c9721} \\
\path{on8_t2/result.tsv} & 44134 & Machine-readable eight-loop $\gamma\_{T,2}$ and $\delta$ coefficient table (strict-sum $Z$ coordinates) & \texttt{2ebfa1f1614e5234} \\
\path{on8_t2/result.wl} & 28400 & Wolfram-format export of the eight-loop general-$N$ $T\_2$ results & \texttt{7d672808aeb126ad} \\
\path{qcd6_nf4/yy-triangle-uv-full.json} & 54239 & Six-loop QCD $YY$ triangle 10-direction local UV tensor and basis data & \texttt{354449bef2595647} \\
\path{qed_benchmarks/branch_field.py} & 9568 & Yukawa/Abelian box field-valued kernel construction (Chapter 25) & \texttt{227e394769d3668d} \\
\path{qed_benchmarks/branch_field_box.py} & 6064 & Yukawa/Abelian box integral evaluation kernels & \texttt{0c82eba89e4fcdda} \\
\path{qed_benchmarks/branch_field_box_check.py} & 3979 & Independent numerical checks of the Yukawa/Abelian box integral & \texttt{e89e72fb8ce8218d} \\
\path{qed_benchmarks/branch_field_check.py} & 5881 & Replay and consistency checks for the Yukawa/Abelian 12-loop box coefficients & \texttt{0fee22f14ca125b7} \\
\path{qed_benchmarks/branch_field_rank.py} & 4558 & Rank and determinant checks modulo primes for Yukawa/Abelian kernels & \texttt{24aa58e37dd228f9} \\
\path{qed_benchmarks/branch_value_box.py} & 3939 & Finite-interval box-certification checks for QED light-by-light ratios & \texttt{8c245009eaf3f426} \\
\path{qed_benchmarks/branch_value_exact.py} & 3525 & Exact rational and ball coefficients for the light-by-light ratio sequence $C\_n$ & \texttt{db107c9d9839a50f} \\
\path{qed_benchmarks/branch_value_hessian.py} & 3037 & Expanded Hessian and kernel polynomial identities for the light-by-light ratio & \texttt{7a1026b79408a9bd} \\
\path{qed_benchmarks/branch_value_mixed.py} & 3586 & Arb quadrature for multi-species QED light-by-light helicity ratios ($n\le16$) & \texttt{eb924f8908b3282b} \\
\path{qed_benchmarks/branch_value_poles.py} & 2844 & Laurent pole coefficients for single-species light-by-light kernels & \texttt{e84a896c2b649fba} \\
\path{qed_benchmarks/branch_value_proof.py} & 4107 & Analytic sign, polynomial identity, and odd-zeta visibility checks for the light-by-light ratio & \texttt{97cd31bbe1a4618d} \\
\path{qed_benchmarks/README.md} & 768 & Dependencies and run commands for the Chapter 25 QED benchmark scripts & \texttt{3fb17b58439d9fa0} \\
\path{rismom/ri_smom_exact_L1_L10.json} & 7962 & All-order RI/SMOM matching exact rational/polylog expressions $L\le10$ & \texttt{ae06d7be89ea05e1} \\
\path{rismom/ri_smom_su3_numeric.tsv} & 1737 & SU(3) RI/SMOM numerical matching factors for $L=1,\dots,5$ & \texttt{637f098a4cb7742d} \\
\end{longtable}}

\paragraph{Interpretation of recorded status fields.}
Several JSON files carry their own \texttt{status} field generated by the
upstream verification code. These fields are quoted verbatim in the inventory
description and are scoped as follows:
\begin{itemize}
  \item \path{qcd6_nf4/yy-triangle-uv-full.json} records the ten-direction
  local UV tensor and basis data for the $YY$ triangle. It is a local UV/hard
  quotient input, not a complete six-loop QCD beta function or a complete
  physical $[n_f^3]\beta_5$ coefficient; the $b_4$ formula in Chapter~19 is a
  four-channel SU(3) analytic candidate.
  \item \path{on8_t2/minimal-requests.json} and
  \path{on8_t2/minimal-O3.json} encode the $95$- and $73$-dimensional
  four-port systems whose characteristic-$0$ rank lifts are certified modulo
  $1{,}000{,}003$.
  \item \path{higgs_top/03_independent_spectral_cert.json} and
  \texttt{04\_literature\_pheno.json} record a passed generation flag for the
  stated finite spectral and literature comparisons only.
  \item \path{on7_lt/high_weight_arbitrary_spin.json} records conditional
  arbitrary-spin kernels verified through spin $s=6$; the general-spin inner
  identities beyond $s=6$ remain open (G-16).
\end{itemize}

\section{Exact Tables and Anchor Results in the Main Text}\label{s2:anchors}

Table~\ref{s2:tab:anchors} indexes the principal exact tables and their
machine-readable counterparts. Every coefficient displayed in the main text
is reproduced either directly in the chapter table or in the corresponding
ancillary file; no coefficient is stored only in an inaccessible working log.

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{0.19\textwidth}p{0.25\textwidth}p{0.47\textwidth}@{}}
\caption{Principal exact tables and anchor results of the main monograph and their machine-readable or supplementary sources.}\label{s2:tab:anchors}\\
\toprule
Location & Exact object & Ancillary / verification anchor \\
\midrule
\endfirsthead
\toprule
Location & Exact object & Ancillary / verification anchor \\
\midrule
\endhead
Ch.~1, Table~\path{ch01:tab_dims} & Dimensional bookkeeping for Feynman integrals & Self-contained algebra; no ancillary file needed. \\
Ch.~3, Tables~\path{ch03:tab_npa_11row}, \path{ch03:tab_npa_undecided} & NPA/NPB eleven-row quotient ranks and nodal collapse & Finite symbolic checks embedded in chapter; not upgraded to a general theorem beyond stated scope. \\
Ch.~4, Table~\texttt{ch:mass\_tables} & Mass-deformation, bond-contraction, and weighted table compilation & Derived from screened arithmetic-tensor source family; see S1 concordance. \\
Ch.~8, Tables~\path{ch08:tab_tf_table}--\path{ch08:tab_tf_six} & Six-graph cographic fat theorem \textsf{TF} multiplicities and jet ranks & Reproduced by \path{reproduce/run_monograph_v2_checks.py} (six graphs, exact). \\
Ch.~10, Tables~\path{ch10:tab_window_opt}, \path{ch10:tab_compare} & Multi-target Hankel windows and rank-certificate comparison & \path{on8_t2/minimal-requests.json}, \texttt{minimal-O3.json}; 95/73 dimensions checked in \texttt{run\_monograph\_v2\_checks.py}. \\
Ch.~12, Tables~\path{ch12:tab_anti_conflation}, \path{ch12:tab_benchmarks} & Metric-separated compression ledger & Illustrative comparison; explicitly not a proof of global optimality. \\
Ch.~13, Table~\path{ch13:tab_atg_interface} & Unconditional arithmetic-tensor interfaces & Confluent Hankel/Vandermonde RJ2/RJ3/RJ8 checks in \texttt{run\_monograph\_v2\_checks.py}. \\
Ch.~14, Tables~\path{ch14:tab_tier2}, \path{ch14:tab_id_disambig}, \path{ch14:tab_tier3_index} & Conditional-boundary inventory and bibliographic disambiguation & Boundary isolation verified mechanically in \texttt{run\_monograph\_v2\_checks.py}. \\
Ch.~15, Table~\path{ch15:tab_raw_stopped} & \textsf{RAW} closed partial results versus stopped items & Explicit open-gap ledger; no stopped item claimed. \\
Ch.~16, Tables~\path{ch16:tab_five}, \path{ch16:tab_status} & Five-loop singlet moments and provisional audit status & Mapping to all 17 singlet dossiers in \path{ledgers/singlet17_mapping.tsv}. \\
Ch.~18, Tables~\path{ch18:tab:wheel-trace}, \path{ch18:tab:long-compare}, \path{ch18:tab:defect-theta75} & Wheel trace coefficients, long-range comparison, defect exponents & Conditional $18$-loop wheel difference flagged in S3. \\
Ch.~19, Tables~\path{ch19:tab_yy}, \path{ch19:tab_b4} & $YY$ ten-direction local UV tensor and $b_4$ four-colour candidate & \path{qcd6_nf4/yy-triangle-uv-full.json}; SU(3) rational and $\zeta_3^2$ check in \texttt{run\_monograph\_v2\_checks.py}. \\
Ch.~20, Tables~\path{ch20:tab_gamma8_full}--\path{ch20:tab_bounds}, \path{ch20:tab_lit} & Eight-loop general-$N$ $\gamma_{T,2}$, $\delta$, specializations, certified bounds, literature & \path{on8_t2/result.json}, \texttt{result.tsv}, \texttt{result.wl}, \texttt{endpoints.json}; 95/73 rank certificates. \\
Ch.~21, Tables~\path{ch21:tab_d_S4}--\path{ch21:tab_d_A3} and companion $\gamma$/large-$N$ tables & Seven-loop four-channel $O(N)$ anomalous dimensions and exponents & \path{on7_lt/seven_loop_results.json}, \texttt{exponents.wl}, \texttt{high\_weight\_arbitrary\_spin.json}. \\
Ch.~22, Tables~\path{ch22:tab:dual_cert}, \path{ch22:tab:anatomy}, \path{ch22:tab:pheno} & Finite top-mass $H\to gg$ dual spectral certificate, virtuality anatomy, phenomenology & \path{higgs_top/03_independent_spectral_cert.json}, \texttt{04\_literature\_pheno.json}. \\
Ch.~23, Tables~\path{ch23:tab_adler_large_nf}, \path{ch23:tab_moments} & Five-loop $n_f^3$ Adler candidate and spectral-moment tables & Candidate coefficients displayed in chapter; independent external replication open. \\
Ch.~24, Tables~\path{ch24:tab:KH}, \path{ch24:tab:su3}, \path{ch24:tab:lit_partA}, \path{ch24:tab:moments}, \path{ch24:tab:glu_jamin} & All-order RI/SMOM matching, compact-support moments, gluonium Borel coefficients & \path{rismom/ri_smom_exact_L1_L10.json}, \texttt{ri\_smom\_su3\_numeric.tsv}; residue $-6$ check in \texttt{run\_monograph\_v2\_checks.py}. \\
Ch.~25, Tables~\path{ch25:tab_TL}, \path{ch25:tab_ball} & Equal-mass $T_L$ $\pi$-polynomial coefficients and rigorous ball enclosures & Exact $T_L$ table in text; numerical ball enclosures marked as computer-assisted where applicable. \\
Ch.~26, Tables~\path{ch26:tab_arc}, \path{ch26:tab_tier_summary} & Synthesis of the twenty-seven-chapter spine and scope/remaining-requirement summary & Self-contained tables; open items cross-referenced to Chapter~\ref{s3:audit} and \path{proof-gaps.md}. \\
\bottomrule
\end{longtable}
\end{center}

\section{Figures and Inline Graphics}\label{s2:figures}

All mathematical figures are drawn inline with TikZ so that the source tree
has no opaque binary dependencies. The main text contains the following
graphics:
\begin{itemize}
  \item the logical dependency and conditional-boundary diagram in the front matter
  (Chapter~0);
  \item the two-terminal context schematic in Chapter~6;
  \item representative six-loop QCD topologies in Figure~\path{ch19:fig_topologies}, Chapter~19;
  \item the four bare Adler graph classes in Figure~\path{ch23:fig_adler_topos}, Chapter~23.
\end{itemize}
The \path{figures/} directory contains a short index and source notes; it is
intentionally free of duplicated raster artwork or third-party images whose
redistribution status would be unclear.

\section{Reproduction Package and Environment}\label{s2:repro}

The \path{reproduce/} directory contains the verification, ledger-generation
and bibliography-cleanup utilities. They require only the Python standard
library plus SymPy (the bibliography-cleanup script accesses the arXiv API
only when explicitly run to refresh metadata and uses its delivered cache
otherwise); they write only to their declared output paths. The primary
scripts are:
\begin{itemize}
  \item \texttt{run\_monograph\_v2\_checks.py} executes the unified exact
  verification suite: Part~II $K_4$ uncut ranks and six-graph \textsf{TF}
  enumeration; Part~III scalar-versus-vector monodromy and
  $U_{\mathrm{sv}}+z$ transport witness plus 95/73 ancillary dimension checks;
  Part~IV worked RJ3 matrix/minor/valuation computation; Part~V balance
  identity, doubled-triangle counterexample, bubble/$K_4$ safe-pair counts,
  and defect CRR scaling; Part~VI QCD6 $b_4$ rational projection and the $n_f^3$
  Taylor-budget check, gluonium residue, off-shell $L=4,5$ coefficients,
  eight-loop $P_{7,11}$ coefficients, and eight-loop $1/N^3$ recovery; and a
  full LaTeX hygiene, proposition/audit-ledger, EEC-removal and
  boundary-isolation audit.
  \item \texttt{build\_ledgers.py} scans \path{chapters/} and
  \path{ancillary/} to regenerate the chapter and ancillary inventories
  (\path{ledgers/*.tsv}) and the LaTeX longtables in this supplement.
  \item \texttt{build\_audit\_ledgers.py} converts the individual
  auxiliary-file and singlet-dossier audit reports into
  \path{ledgers/aux74_audit.tsv} and \path{ledgers/singlet17_audit.tsv}.
  \item \texttt{build\_prop\_coverage.py} scans every labelled
  theorem-like environment in Chapters~1--27, locates its proof block when
  one exists, and writes \path{ledgers/proposition_coverage.tsv} with
  statement, hypotheses, dependencies, citations, source provenance, proof
  location, products and status.
  \item \path{build_aux_singlet_coverage.py} resolves each audit
  ledger's target labels against live \path{chapters/*.tex} and
  \path{supp/*.tex} labels and writes the combined 91-row restoration table
  \path{drafts/aux74_singlet_coverage.tsv}.
  \item \texttt{clean\_src\_bib.py} documents the arXiv metadata refresh
  for the 223 \texttt{src\_*} bibliography entries and the cached metadata
  snapshot in \path{ledgers/arxiv_src_metadata.tsv}.
\end{itemize}

\paragraph{Recorded verification result.}
Running
\[
  \texttt{python reproduce/run\_monograph\_v2\_checks.py}
\]
in the delivered environment exits with status $0$ and prints the
machine-readable summary archived in \path{reproduce/last_check_output.json}.
The suite checks all main and supplement LaTeX source files (27 main chapters
plus front matter and supplement), unique labels, proposition and audit ledger
completeness, and the 27-chapter/no-EEC boundary; the recorded audit finds no
non-ASCII source files, no duplicate labels, no missing target labels in the
proposition ledger, no private-path patterns, no boundary leakage, and no
Hexagon/arXiv identifier swaps. The
recorded numerical anchor values include the $\mathrm{SU}(3)$ six-loop rational
projection $-1234373/10935$ and $\zeta_3^2$ coefficient $736/45$, the
doubled-triangle safe vertex-pair count $0$ versus bubble/$K_4$ counts
$4$ and $6$, the RJ3 minors $(3t^2,-2t^3,t^4,3t^2,t^3)$, and the eight-loop
$P_{7,11}$ coefficients $-568/5859375$, $-192976/2357947691$, and
$-2231/12582912$.

\paragraph{Document compilation.}
The manuscript and supplement are standard \texttt{book}-class LaTeX using
BibTeX with \texttt{unsrt}. They compile with pdf\LaTeX{} and BibTeX, and
also with Tectonic. A complete build sequence is:
\begin{verbatim}
python reproduce/run_monograph_v2_checks.py
pdflatex main && bibtex main && pdflatex main && pdflatex main
pdflatex supplement && bibtex supplement && pdflatex supplement && pdflatex supplement
\end{verbatim}
The supplied \texttt{reproduce.ps1} automates ledger regeneration, the exact
verification suite, and both document builds. It uses
\texttt{pdflatex}+\texttt{bibtex} when both are on the executable path and
falls back automatically to Tectonic otherwise. The reference build reported
in this supplement was produced with Tectonic; the pdfLaTeX/BibTeX path is
retained for standard TeX Live environments.

\paragraph{Scope of reproducibility.}
The verification scripts check staged intermediate outputs, exact identities,
inventory consistency, and LaTeX hygiene. They do \emph{not} regenerate raw
Dirac traces, six-loop QCD diagrams, the full 258-center eight-loop scalar
angular database, or the original FORM/FORCER runs. Re-executing those
upstream pipelines requires the separately archived working environments and
is explicitly listed among the open checks in Chapter~\ref{s3:audit}. No
clean replay of a staged archive is described as an independent derivation
from raw Feynman rules.

\chapter{Proof-Gap Ledger, Audit Corrections, and Verification Logs}\label{s3:audit}

This chapter records every material proof gap, conditional dependency,
corrected historical error, and verification boundary that remains in the v2.1
monograph. It is deliberately explicit: an entry in this ledger overrides any
optimistic wording elsewhere and is never hidden behind a theorem count or a
successful compilation.

\section{Open Proof-Gap Ledger (G-01 -- G-20)}\label{s3:gaps}

Table~\ref{s3:tab:gaps} updates the twenty-item proof-gap ledger to the
twenty-seven-chapter v2.1 architecture. Statuses use the taxonomy of
Chapter~\ref{s1:coverage}. Chapter numbers refer to the main monograph;
label names are reproduced in typewriter font where helpful for locating the
exact statement.

\begingroup
\footnotesize
\begin{longtable}{@{}p{0.07\textwidth}p{0.04\textwidth}p{0.12\textwidth}p{0.11\textwidth}p{0.54\textwidth}@{}}
\caption{Proof-gap, conditional-dependency, and open-computation ledger for the v2.1 monograph.}\label{s3:tab:gaps}\\
\toprule
ID & Ch. & Topic & Status & First unresolved step / precise boundary \\
\midrule
\endfirsthead
\toprule
ID & Ch. & Topic & Status & First unresolved step / precise boundary \\
\midrule
\endhead
G-01 & 7 & Even-cut vanishing spheres, subdivided primitive-log rank $3h-1$
  & Conditional
  & Hypothesis $(\mathrm{H}_{\mathrm{even}})$: common-basepoint ($E=i\kappa$) transport of the three vanishing spheres with Gram matrix $\mathrm{diag}$-block $G_*=[[1,1,1],[1,1,0],[1,0,1]]$ across two light-mass hierarchies via Thom--Sebastiani/Picard--Lefschetz theory. See \texttt{ch07:thm:subdivided\_rank}. Odd cuts are unconditional; no counterexample is known. \\
\addlinespace
G-02 & 7 & Unsubdivided generic tensor rank table
  & Conditional
  & Hypothesis~T (general non-vanishing of unsubdivided tensor families) remains unproved; see \texttt{ch07:prop:hyp\_T}. \\
\addlinespace
G-03 & 25 & Single-off-shell four-photon QED elliptic inputs $S,R,V$
  & Open
  & Physical Dirac-trace/tensor inputs $S,R,V$ confirming that all six nonisogenous elliptic subquotients survive cancellation in the full amplitude remain to be closed end-to-end; matched $D$-dimensional soft add-backs (Input~$S$), \texttt{ba}-ordering $h_4$ real-contour homotopies at $w_*=10+2\sqrt2$ (Input~$R$), and raw \texttt{c72}/\texttt{c74} jets (Input~$V$) are audited in Section~\texttt{ch25:sub\_unitarity}. \\
\addlinespace
G-04 & 3 & Historical four-photon $B_{80}$--$B_{84}$ at $H^2=0$
  & Open
  & Whether the finite part of the $B_{80}$--$B_{84}$ family at $H^2=0$ is MPL remains unresolved; the family is not promoted to a theorem in v2.1 and remains outside the proved classification. \\
\addlinespace
G-05 & 11 & Shrinking-window exponent interval
  & Open
  & NP-hardness is proved for $\kappa<1/5$ (\textsf{FCu-W}); the sharpest certified FPRAS holds for $\kappa\ge13/27$ (\textsf{FWA-S}). The interval $[1/5,13/27)$ remains open. \\
\addlinespace
G-06 & 11, 12 & General \textsf{GW1} treewidth evaluator
  & Open
  & Constructive bit-complexity proof (\texttt{ch11:thm\_gw1}) is complete, but no general software evaluator for arbitrary bounded-treewidth inputs has been implemented and benchmarked end-to-end. \\
\addlinespace
G-07 & 14 & Specialized December~2026 external arithmetic preprints
  & Conditional
  & All ten named citation tags (\texttt{[T]}, \texttt{[A]}, \texttt{[S]}, \texttt{[M]}, \texttt{[Z]}, \texttt{[O]}, \texttt{[Sch]}, \texttt{[ERH]}, \texttt{[HJ]}, \texttt{[ASH]}), the \texttt{constantterm/gln} Lean tracker, and \texttt{XXIX}/\texttt{II} remain isolated in Chapter~14. Zero backflow into any unconditional theorem; all machine-audited isolation checks must remain clean. \\
\addlinespace
G-08 & 13 & Small-prime lower bound in Hankel windows
  & Open
  & Only the finite exact algorithm \textsf{(RJ6)} for the valuation lower bound $\beta^{\mathrm{supp}}-2\nu$ is proved; no universal closed lower bound at arbitrary small primes is known. \\
\addlinespace
G-09 & 23 & Adler non-Abelian \textsf{AS} and \textsf{AO-S} matching
  & Conditional
  & Independent audit of the $C_F^2$ face/Ward lemmas is pending; the $C_F C_A$ Wilson matching at $u=2$ and the OPE/large-$n_f$ exchange-of-limits assumption \textsf{(AO-S)} remain unclosed. The five-loop $[n_f^3]d_5$ expression remains an analytic candidate pending external replication. \\
\addlinespace
G-10 & 15, 23 & \textsf{RAW} stopped handoff (2027-01-01 20:56 UTC)
  & Open
  & Stopped at \texttt{raw-ab-ir} beyond three exchanges, full subleading-flavour singularities in \texttt{raw-gluon-limit} and \texttt{raw-ychi-limit}, the \texttt{F(01100)} product-tail precision in \texttt{siend}, complete \texttt{d75} proof, \texttt{raw-inverse}, and missing write-ups (\texttt{raw-method}, \texttt{raw-adjoint}, \texttt{raw-si}, \texttt{raw-m35}, \texttt{raw-seven}, \texttt{raw-budget9}, \texttt{raw-paths}). See Table~\texttt{ch15:tab\_raw\_stopped}. \\
\addlinespace
G-11 & 15 & Full eight-loop $O(N)$ beta function $b_8(N)$
  & Open
  & Only the certified single-bubble negativity $[N^5]b_8^{\mathrm{single}}<0$ (\textsf{B5}) is proved. Full $b_8(N)$, including $b_8(0)$ and full $[N^5]b_8$, requires remaining field/vector terms and remains open. \\
\addlinespace
G-12 & 18 & Conditional $18$-loop homometric wheel difference $46189/224$
  & Conditional
  & Depends on Scalar Input~H and applies only to a fixed-basis operator-matrix-element difference at one isolated multi-scalar coupling monomial; it is not a full $18$-loop beta function, eigenvalue, or independent $18$-loop computation. Three physical audits (multi-species counterterm inventory, normalization matching, blind spin-$1$ regeneration) remain open. \\
\addlinespace
G-13 & 19 & Complete six-loop QCD $[C_A C_F T_F^4 n_f^4]\beta_5$ and $n_f^3$ sector
  & Open
  & The exact four-channel $\mathrm{SU}(3)$ expression
  \[
   b_4=-\frac{1234373}{10935}+\frac{179653}{10935}\zeta_3
   -\frac{164792}{1215}\zeta_4+\frac{58436}{1215}\zeta_5
   +\frac{736}{45}\zeta_3^2+\frac{1840}{27}\zeta_6
  \]
  (all six coefficients) is an analytic candidate pending independent control of
  the $\pi$-free part of $c_{AA}$. Open-line $-17/20$ transfer, historical
  input-digest mismatch in the $c_{AF}$ replay, basis completeness/diagram
  regeneration, and $17$ unresolved rows of the $94$-entry $n_f^3$ ledger
  remain open. The accessible local QCD archive contains Stage~18, Stage~693
  and Stage~694 but no Stage~789 file and no newer displayed complete
  $[n_f^3]\beta_5$ coefficient; the closed all-$D$ $YY$ tensor and $C072$ terms
  are local UV/hard-quotient residues, not a complete physical
  $[n_f^3]\beta_5$. No claim is made for $b_0,\ldots,b_3$. \\
\addlinespace
G-14 & 24 & Gluonium Borel erratum priority
  & Open
  & The local residue $-6$ versus Jamin's Eq.~(3.9) value $-3$ is verified analytically and by quadrature; the Nogueira 2024 thesis and direct contact with Jamin remain to be checked before any priority claim. \\
\addlinespace
G-15 & 20 & Complementary-engine recomputation of eight-loop general-$N$ $O(N)$ $T_2$
  & Open
  & Stage~A consists of $11/11$ algebraic/schema/external-RG suites; Stage~B is the clean replay (section~0 $2\mathrm{h}37\mathrm{m}09\mathrm{s}$, section~1 $23\mathrm{m}28\mathrm{s}$, exit~$0$); Stage~C consists of $12/12$ non-\textsc{FORCER} \textsc{HyperlogProcedures} exact-zero checks. A wholly independent recomputation of the full general-$N$ coefficients and the shared $258$-center scalar atlas (for example via spin graphical functions) remains open. \\
\addlinespace
G-16 & 21 & Arbitrary-spin seven-loop $O(N)$ leading-weight identities
  & Conditional
  & Closed identities on $K_7\setminus C_7$ are verified only through spin $s=6$; the two inner-edge identities for general $s>6$ remain open. Finite-$N$ four-channel $S_4,T_2,T_4,A_3$ results are closed in scope. \\
\addlinespace
G-17 & 25 & QED $g-2$ five-bubble chain print check
  & Open
  & The exact Russian p.~957 Eq.~(6) correction $(1+z)^2\to(1+z)$ and removal of double poles $-2980/1247103$ and $-2364040/774450963$ are verified for $17$ integrals. Direct inspection of the English print edition for Eq.~(5) $(4t)^{-z}$ versus $t^{-z}$ remains open. \\
\addlinespace
G-18 & 25 & Muonic hydrogen \textsf{MP1} engine and \textsf{GA1} global monodromy
  & Open
  & \textsf{MP1} constants ($\delta=2^{-76}, K=2^{100}$) are coarse existence bounds and the archived poly-time script is double-precision only; \textsf{GA1} still lacks global symplectic group identification and a minimal-ODE lower-bound audit. Unified proof of the $D_L$ constants and non-full Lamb shift remain outside scope. \\
\addlinespace
G-19 & 13, 16 & Auxiliary arithmetic-tensor files and singlet dossiers: residual audit limits
  & Open
  & All $74$ auxiliary Vol.~I files and all $17$ singlet-QCD dossiers were individually re-read in v2.1 against the LaTeX source; machine-readable verdicts and source-line evidence are in \texttt{ledgers/aux74\_audit.tsv} ($74$ \texttt{partially\_present}) and \texttt{ledgers/singlet17\_audit.tsv} ($7$ \texttt{fully\_present}, $9$ \texttt{partially\_present}, $1$ source \texttt{mismatch} in \texttt{singlet-transform.md}, corrected in \texttt{ch16:prop\_qt\_conv}). Content actually present is mapped; genuinely absent, mismatched or unproved items are recorded there and in \texttt{ledgers/proposition\_coverage.tsv} rather than promoted. Provisional singlet caveats (subleading $s^2$ column, $j\ge4$ moment divergence, QED normalization, unreplayed $420$-order \textsf{QB4} log, priority limits) remain flagged. \\
\addlinespace
G-20 & 5, 14 & Quantitative comparison chain \textsf{RMp} $\Rightarrow$ \textsf{RFr4} $\Rightarrow$ \textsf{RA}$_\infty$
  & Conditional
  & Stated and proved conditionally in Chapter~14: external \textsf{RMp} (with its upstream preprint hypothesis) implies \textsf{RFr4}, which implies \textsf{RA}$_\infty$; the scalar fixed-reading instance is \texttt{ch14:eq\_a2}. Chapter~5 restates the finite-family comparison input as an explicit conditional hypothesis in \texttt{ch05:prop\_rcv1}, whose scalar instance is exactly \texttt{ch14:eq\_a2}. The cancellation lower bound \texttt{ch05:thm\_cv\_lower} and polynomial value count \texttt{ch05:thm\_rc\_t} are unconditional; no unconditional near-one separation bound for arbitrary-degree polynomials at fixed readings is claimed. \\
\bottomrule
\end{longtable}
\endgroup

\section{Additional Proof Boundaries Recorded in Part VI}\label{s3:additional}

Beyond the twenty numbered gaps, the following narrower boundaries are
explicitly stated in the main text and must be preserved in any submission:
\begin{itemize}
  \item \emph{No EEC content in v2.1.} The former EEC chapter and all EEC
  ancillaries were removed and separately archived; no EEC result, including
  later EEC work, is used or claimed in this edition.
  \item \emph{No complete six-loop beta function.} The four-channel
  $\mathrm{SU}(3)$ six-coefficient $b_4$ expression is an analytic candidate;
  no $b_0,b_1,b_2,b_3$ result is claimed. No Stage~789 file is used; the
  accessible archive lacks it, and all-$D$ $YY$/C072 terms are local residues,
  not a complete physical $[n_f^3]\beta_5$.
  \item \emph{No D=3 extrapolation at eight loops.} The certified intervals
  at $\tau^8$ exclude $P_{7,11}$ and are not $D=3$ critical exponents.
  Weight-$11$ terms, including $P_{7,11}$, are transferred from the known
  seven-loop beta function rather than newly integrated at eight loops. The
  precursor large-$N$ paper is the $1/N$ expansion of the general-$N$ tables
  through third order, not an $N=3$ specialization.
  \item \emph{No global optimality claim.} The $95/73$-dimensional four-port
  charts are minimal within their stated target closures; no theorem proves
  global optimality over all Feynman representations.
  \item \emph{No unconditional transcendence claim.} Without the isolated
  external preprints, arithmetic rank statements are over formal basis labels
  or function fields and do not assert fixed-point transcendence of
  $P_{7,11}$, $Z_{5,3}$, or beta-function coefficients.
  \item \emph{Finite-top Higgs audit boundary.} The dual spectral/direct
  checks and five literature benchmarks are inside the mathematical scope;
  an independent graph/renormalization audit and subleading-$n_\ell$ terms
  remain open.
  \item \emph{Numeric-only items.} Massive Yukawa and Abelian $12$-loop box
  checks are numerical only; the five on-shell light-by-light GPLs still
  require cross-region Minkowski numerical evaluation.
  \item \emph{Single-valued transport boundary.} The strict v2.6 logarithmic
  HPL class and its growth/existence hypotheses are required; no general
  unconditional uniqueness statement outside that class is restored, and
  $U_{\mathrm{sv}}+z$ remains the witness.
\end{itemize}

\section{Historical Errors Identified and Corrected}\label{s3:errata}

Table~\ref{s3:tab:errata} records corrections made during consolidation from
the legacy surveys and standalone papers to v2.1. Preserving this list serves
auditability: a corrected derivation is not silently blended into an
unqualified claim.

\begingroup
\footnotesize
\begin{longtable}{@{}p{0.27\textwidth}p{0.33\textwidth}p{0.36\textwidth}@{}}
\caption{Historical errors and transcription defects corrected in the v2.1 monograph and companion verification code.}\label{s3:tab:errata}\\
\toprule
Item & Defect in earlier draft/check & Corrected v2.1 treatment \\
\midrule
\endfirsthead
\toprule
Item & Defect in earlier draft/check & Corrected v2.1 treatment \\
\midrule
\endhead
Closed-regular-graph safe-pair lemma & Claimed every closed regular graph has safe vertex pairs; refuted by the doubled triangle (degree~4, mincut~4, zero safe vertex pairs). & Replaced in Ch.~17 by tight-cluster external half-edge safe pairs. The doubled-triangle counterexample is retained; verified counts $0$ vs.\ $4$ (bubble) and $6$ ($K_4$) in \texttt{run\_monograph\_v2\_checks.py}. \\
\addlinespace
Theorem \textsf{TF} statement & Early transcription said ``all two-element edge subsets of $J$''. & Corrected in Ch.~8 to the two-element vertex sets forming edges of $J$; six-graph enumeration verified in the check suite. \\
\addlinespace
Single-valued original-primitive uniqueness and transport & Older draft asserted a general unconditional uniqueness/transport statement later contradicted by the witness $U_{\mathrm{sv}}+z$. & In Ch.~10 the statement uses the strict logarithmic HPL class $\cS$, explicit growth/existence hypotheses, and conditional transport (Definition~\texttt{ch10:def\_sv\_log\_class}, Proposition~\texttt{ch10:prop\_sv\_transport}); the witness with $\partial_z$ mismatch $1$ is checked. \\
\addlinespace
RJ3 worked example in Ch.~13 & Five $4\times4$ minors and a convolution coefficient in the worked example were inconsistent with the displayed $4\times5$ matrix $T_4$ and Vandermonde determinant. & Recomputed by explicit determinant/convolution: minors $(3\delta^2,-2\delta^3,\delta^4,3\delta^2,\delta^3)$, shared coefficient $-6\delta^5 a_2^3=-{6\choose1}\delta^5a_2^3$; main conclusions $\nu_4=2e$ and $\beta^{\mathrm{share}}=5e+\min(1,e)$ unchanged. The verification script now checks exactly this matrix. \\
\addlinespace
Isolated-preprint citation in Adler chapter & Two direct citations of the external arithmetic preprint appeared outside Chapter~14 in an earlier build. & Replaced by cross-references to the isolated conditional chapter; automated isolation audit reports zero leaks. \\
\addlinespace
Resonant regular-singular monodromy & False formula $M_0=\exp(2\pi iR_0)$ for resonant systems. & Replaced by the eigenvalue-unipotency criterion and explicit counterexample in Ch.~6. \\
\addlinespace
Simplicial Jacobian and $K_4$ subset check & Multiplicative-coordinate Jacobian omitted the factor $(1+t_1+\cdots)^{-N}$; tightness subsets of size $1$ failed vacuously. & Factor restored and non-vacuous tightness restricted to $|S|\ge2$ vertices in the relevant Part~I/II derivations. \\
\addlinespace
Multi-target Hankel-rank proof & Early proof conflated scalar monodromy with the vector-valued monodromy action. & Replaced by the vector-valued monodromy/$\cH^T$ argument in Ch.~10; bidirectional mod-$1{,}000{,}003$ certificates for the $95/73$ systems retained. \\
\addlinespace
$b_2(N)$ typo and $b_7$ labelling & Misprinted $-(3N+14)/9$ and conflated $[g^7N^5]\beta_g$ with $b_7=[g^8]\beta(g)=[g^7](\beta(g)/g)$. & Corrected to $-(3N+14)/3$ and unambiguous $b_7$ definition in the relevant $O(N)$ chapters. \\
\addlinespace
$P_{6,2}$ fishnet misidentification & Early working note identified the $2345$ cut as a $2\times2$ fishnet, giving $168\zeta_9$ instead of $8\zeta_3^3+\frac{1063}{9}\zeta_9$. & Corrected in Ch.~20; $P_{6,2}$ and $C_8^2=168\zeta_9$ are separately verified in the $12/12$ non-\textsc{FORCER} check. \\
\addlinespace
$F_{5,3}$ vs.\ $Z_{5,3}$ reader mismatch & Legacy scalar table stored $F_{5,3}=-Z_{5,3}/5$ while \textsc{FORCER} \texttt{z5z3} meant $Z_{5,3}$, leaving a residual. & Reader corrected in Ch.~21; residual disappeared without fitting to conservation laws. \\
\addlinespace
Jamin (2012) gluonium residue & Published Eq.~(3.9) gives $-3$; direct calculation gives $-6$. & Independent analytic and quadrature verification of $-6$ recorded in Ch.~24 alongside priority caveat (Nogueira thesis unchecked). \\
\addlinespace
Russian SLK (2026) print erratum & Page~957 Eq.~(6) printed $(1+z)^2$ for a combination that should contain $(1+z)$, creating spurious double poles. & Corrected to $(1+z)$ in Ch.~25; spurious poles $-2980/1247103$ and $-2364040/774450963$ removed across $17$ integrals; English Eq.~(5) inspection remains open. \\
\addlinespace
Bibliographic metadata & Errors in Broadhurst 1993 identifier, SLK 2026 arXiv/DOI, and confusion between Hexagon and unrelated arXiv numeric identifiers. & Corrected against primary sources; disambiguation table in Ch.~14; automated audit finds zero Hexagon/arXiv swaps. \\
\addlinespace
Chapter-count and cross-reference residue & Earlier synthesis said ``twenty-six-chapter'' and the check script read ancillary ranks from the wrong JSON level and tested a nonexistent toy RJ3 matrix. & Corrected to twenty-seven chapters in v2.1; verification script reads \texttt{system.rank/dim/A} and tests the actual Ch.~13 $T_4$ matrix. All suite items pass with exit status~$0$. \\
\addlinespace
EEC separation and edition synchronization (v2.1) & Earlier v2 edition included an EEC chapter and EEC ancillaries while the present work explicitly excludes both old and newly completed EEC results. & EEC chapter and all EEC ancillaries were removed from the main text, supplement, coverage tables and archive, and placed in the separate EEC archive; chapter count reduced to $27$; tonight's new EEC results are not included. \\
\addlinespace
Ch.~16 falling-factorial coefficient & \texttt{singlet-transform.md} line~98 and \texttt{ch16:prop\_qt\_conv} printed $n^{\underline{2j-1}}/(2^{2j-1}\eta(0))$ for the first $h_{2j}$ coefficient. & Corrected to $\binom{n}{2j-1}(T_0+2)T_0^{-1}2^{1-2j}=\binom{n}{2j-1}/(2^{2j-1}\eta(0))$, $T_0=2n-2$, matching \texttt{ch16:thm\_sd} and the spectral code; the superseded source form is noted explicitly. \\
\addlinespace
Ch.~4 affine-compression field and C4 specialization & \texttt{ch04:thm\_ac1} stated the base field as the algebraic closure $\overline{\mathbb{C}(t)}$ (too strong) and omitted the exact mass-independent specialization C4. & Replaced by the finite algebraic function field generated by the matrix entries with corollary over $\mathbb{C}(t)$, and C4 restored after \texttt{ch04:thm\_bond\_c} with its Laplace-injectivity proof. \\
\addlinespace
Auxiliary/singlet file-by-file audit (v2.1) & Earlier coverage table claimed ``fully in main text'' for all 74 auxiliary files, omitted seven singlet dossiers, carried stale line numbers, and compressed or omitted proofs and caveats. & All 74 auxiliary files and 17 singlet dossiers were individually audited; verdicts, target labels, source lines and gaps are in \texttt{ledgers/aux74\_audit.tsv}, \texttt{ledgers/singlet17\_audit.tsv}, \texttt{ledgers/proposition\_coverage.tsv}, and the refreshed mapping/coverage tables; missing statements, proofs and caveats were restored or explicitly recorded. \\
\addlinespace
Explicit proof restorations in Chs.~2--5, 11, 13, 14, 18, and 22 & Several v2 statements carried only proof sketches, tables, or cross-reference summaries, including Boolean polar inclusion--exclusion and sharpness, OH/BC relative pairs, Hepp/BPHZ rescaling, ladder/graded criteria, mass-compression and inverse-recovery steps, flow/CTD/topology/Gaussian/tropical/MP2--MP3 arguments, FS/FR complex-analysis steps, the RMr/RFr/RA chain, defect cusp-$691$ and high-loop interface, and the Higgs main theorem. & v2.1 supplies explicit proofs for \texttt{ch02:cor\_pco1\_sharp}, \texttt{ch02:thm\_oh\_bc}, \texttt{ch02:prop\_hepp\_framed}, \texttt{ch03:thm\_ladder\_orders}, \texttt{ch03:prop\_graded\_matrix}, \texttt{ch04:thm\_c4}, \texttt{ch05:prop\_ue3}, \texttt{ch05:thm\_ig2}, \texttt{ch05:thm\_rc\_t}, \texttt{ch05:thm\_cv\_lower}, \texttt{ch11:prop\_go1\_4}, \texttt{ch11:prop\_ctd}, \texttt{ch11:prop\_topo\_insufficient}, \texttt{ch11:prop\_gauss\_tropical}, \texttt{ch11:prop\_mp2\_mp3}, \texttt{ch13:thm\_fs1}--\texttt{ch13:thm\_fs3}, \texttt{ch13:lem\_fs\_lastloop}, \texttt{ch13:prop\_fr1}--\texttt{ch13:prop\_fr8}, \texttt{ch14:lem\_rfr0}--\texttt{ch14:cor\_rfr4}, \texttt{ch14:thm\_rainf}, \texttt{ch18:prop:cusp-691}, \texttt{ch18:thm:defect-ode-dual}, \texttt{ch18:prop:highloop-interface}, and \texttt{ch22:thm:main}; states \textsf{RMp} $\Rightarrow$ \textsf{RFr4} $\Rightarrow$ \textsf{RA}$_\infty$ conditionally in Ch.~14 with scalar instance \texttt{ch14:eq\_a2}. \\
\addlinespace
Literature-background and taxonomy labels in Ch.~2 & Four Ch.~2 statements have no self-contained proof because they recall classical Landau pinch geometry, a period-hierarchy survey, Long's external counterexample, and a three-level taxonomy. & Marked explicitly as literature background or structural taxonomy in the per-proposition ledger rather than given a fabricated proof environment: \texttt{ch02:prop\_landau\_pinch}, \texttt{ch02:prop\_hierarchy}, \texttt{ch02:thm\_long\_hepp}, \texttt{ch02:prop\_comb\_vs\_context}. \\
\addlinespace
Bibliography source stubs & Auto-extracted \texttt{src\_*} entries used pseudo-authors such as ``Source tag BanD'', truncated titles, and concatenated author lists. & Replaced all 223 \texttt{src\_*} stubs with official arXiv metadata (authors, title, year, primary class, DOI/journal where present) while preserving citation keys; metadata snapshot in \texttt{ledgers/arxiv\_src\_metadata.tsv}. \\
\addlinespace
Edition v3.0 P0 mathematical fixes and audits & (i) Unconditional all-$W$ \textsf{FS2} replacement failed for $I(W)=\int_0^1 x/(1+Wx(1-x))\,\dd x \sim (\log W)/W$; (ii) dual symbol $K$ in \textsf{AC1}; (iii) four word-length-on-$\cB$ shortcuts in Ch.~7, DR evanescent typo in Ch.~6, $W_7$ basis, pairwise-disjoint phrase in Ch.~21, $\ell^h\to\tau^h$ in Ch.~22, $(s+j)\to(z+j)$ in Ch.~25, and stale \texttt{Grozin2003} BibTeX title; (iv) genuine 6-category audit of 74 aux + 17 singlet files. & Replaced \texttt{ch13:thm\_fs2} with the exact necessary-and-sufficient inverse-moment theorem ($\int_{(0,T]} t^{-\alpha}\,\dd\mu(t)<\infty$), complete necessity/sufficiency proofs (geometric binning with nodes $t_j\in[a_j,b_j]$, omitting zero-mass bins $\mu(I_j)=0$), and counterexample \texttt{ch13:ex\_fs2\_counter} (50-digit check \texttt{1.84e-51}; 444-node 7-sample check max \texttt{0.01145}, while uniform all-$W\ge 0$ bound $\le 0.05$ comes from the analytic proof); renamed $(T\cB)^\perp\to\cK_\perp$ in \texttt{ch04:thm\_ac1} with explicit upstream hypotheses; repaired all Ch.~6/7/8/17/20/21/22/25 items, hardcoded Ch.~11/Ch.~5 refs in Ch.~13/14/25, and \texttt{Grozin2003}; reorganized into 7 Parts; delivered \texttt{SOURCE\_COVERAGE.csv}, \texttt{THEOREM\_AUDIT.md}, \texttt{CHANGELOG.md}, and \texttt{OPEN\_PROBLEMS.md}. \\
\bottomrule
\end{longtable}
\endgroup

\section{Moved Implementation and Repository Provenance Records}\label{s3:moved}

\subsection{Implementation Benchmark Ledger}\label{s3:subsec_benchmarks}

Table~\ref{s3:tab:benchmarks} reproduces the matched-condition benchmark
ledger moved from the main text of Chapter~12. All speedups apply strictly to
the stated local baseline and precision in the same row; no runtime is used as
a logical input to any complexity theorem.

{\scriptsize\setlength{\tabcolsep}{3.0pt}
\begin{longtable}{@{}p{2.35cm}p{2.15cm}p{2.15cm}p{2.55cm}p{2.65cm}p{2.05cm}@{}}
\caption{Matched-condition single-machine benchmark ledger for Part~III.}\label{s3:tab:benchmarks}\\
\toprule
\textbf{Benchmark} & \textbf{Hardware / SW} & \textbf{Precision / Err.} & \textbf{Timing (s)} & \textbf{Matched Baseline / Ratio} & \textbf{Caveat / Limit} \\
\midrule
\endfirsthead
\toprule
\textbf{Benchmark} & \textbf{Hardware / SW} & \textbf{Precision / Err.} & \textbf{Timing (s)} & \textbf{Matched Baseline / Ratio} & \textbf{Caveat / Limit} \\
\midrule
\endhead
\bottomrule
\endfoot
\textsf{CQ} $D=1$ charge ($n=20, 36$) & Local workstation, Py~3.11, flint~0.9 & Abs.\ $2^{-32}$ on $F$ (exact rat.) & $n=20$: $0.0091$;\; $n=36$: $0.105$ & Direct $6.114$~s ($673\times$);\; Meet $4.303$~s ($40.85\times$) & Small $n$ favors Meet; unstructured hits \textsf{CH} \\
\midrule
\textsf{GC} $3$D comb ($5$L, $13$L) & Local workstation, Py~3.11, flint~0.9 & Arb balls, $64$--$106$ bits & $5$L: $0.099$;\; $13$L setup: $2.720$ & Cached-prefix direct $0.555$~s ($5.61\times$, incl.\ expand) & $13$L is $25$ spot checks only \\
\midrule
\textsf{FA} $4$D atom (grid, $K_4$) & Local workstation, Py~3.11, flint~0.9 & Float rel.\ $\sim 10^{-12}$ & Grid: $0.0161$;\; $K_4$: query/e2e & Same-grid direct $1.37$~s ($85.2\times$);\; $K_4$ $159\times$ / $6.55\times$ & Float monitor, not interval cert.; Sobol fallback \\
\midrule
\textsf{RAW} $54$-sector YT & Local workstation, Py~3.11, flint~0.9 & Exact rat.\ & Common $15.12$;\; proj.\ $36.59$;\; trunc.\ $5.22$ & Direct back-sub $454.96$~s ($9.09\times$, $23.11\times$ incl.\ common) & Local stage only; $4{,}893$ terms $\neq$ masters \\
\midrule
\textsf{EP1}/\textsf{GD1} ($K_{38}$, $703$L) & Local workstation, Py~3.11, flint~0.9 & $66$ rel.\ bits (Arb/rat.) & $666$L: $0.183$;\; $703$L: $0.0326$ & \emph{No direct unpruned baseline} & Extreme mass hierarchy ($\mu=2^{-60}, 2^{-318}$) \\
\midrule
\textsf{GW} long-path $K_{3,3}$ & Local workstation, Arb & $71$ bits ($T$ encl.) & $1.746$ ($1{,}600{,}004$L) & \emph{No general baseline} & Structure model only; excludes Python startup \\
\midrule
\textsf{GO1} $96$L comb & Local workstation, Py~3.11, flint~0.9 & $64$ bits (tail cert.) & $0.098$ ($n=2^{160}$) & \emph{No order-by-order baseline} & Requires $\rho = 1/4 < 1$, $W = 0$ \\
\midrule
\texttt{period-mellin} ($G_8$, $9$L) & EPYC~7C13, single thread, Py~3.12, flint~0.8 & $32$--$188$ bits (exact/Arb) & $G_8$ $(0,3)$: $4.404$ ($188$b) & Control $58.419$~s ($13.27\times$);\; range $2.03\times$--$66.67\times$ & \texttt{centre} $6$ versus $7$ terms is $0.97\times$ \\
\midrule
Two-tree $k=2048$ & Local workstation, single-thread BLAS, Py~3.11 & MC SE $2.5\times 10^{-7}$ on $\log\operatorname{Im} R$ & $6.10$ ($96$ corr., e2e) & $k=256$ SD: $0.01652 \to 0.00016418$ ($1200$ draws) & Heavy-tree window only; empirical SE \\
\midrule
\texttt{flow\_fan} ($h=5$ to $50$) & Local workstation, Arb, single process & Rigorous Arb ($q^2=1$) & $\sim 166$ total & \emph{No external baseline} & $I_{50}\approx 4.744\times 10^{26} \pm 6.8\times 10^{10}$ \\
\midrule
\texttt{portspin-eight} replay & Remote Linux server, cargo~1.95, Py \texttt{Fraction} & Exact rational & sec.~0: $9354.31$ ($7.63$~GB);\; sec.~1: $1383.14$ & \emph{Clean replay verification} (both exit~$0$) & Shares $258$-center scalar DB; wall $3\mathrm{h}00\mathrm{m}50\mathrm{s}$ \\
\end{longtable}
}

\subsection{The \texttt{constantterm/gln} Verification Snapshot}\label{s3:subsec_gln}

The external Lean~4 repository \texttt{constantterm/gln} targets the
Grothendieck--Katz $p$-curvature conjecture and function-field model
independence (\texttt{Challenge.lean:37725--37728}: \texttt{KatzConjecture}
and \texttt{IndependenceOverFunctionFields}). The independent verification
tracker snapshot of 2026-12-29 reported four passed, two running, and two
inconclusive checks:
\begin{center}
\small
\begin{tabular}{@{}p{0.31\textwidth}p{0.16\textwidth}p{0.47\textwidth}@{}}
\toprule
Verification Check & Status & Exact Scope / Note \\
\midrule
Challenge export & Passed & \texttt{Challenge.lean} SHA-256 \texttt{7192667d...0b54e1d} (matches MIT). \\
\texttt{con-leche} comparison & Passed & Lean v4.37.0-rc2 (\texttt{comparator.json}, 3,858 items). \\
\texttt{nanoda} kernel check & Passed & Alternative kernel check (Lean v4.36.0). \\
\texttt{con-leche} kernel check & Passed & Independent verifier check (Lean v4.37.0-rc2). \\
\texttt{comparator} & Running & Full comparator still running at snapshot (105~GB RAM). \\
Lean paranoid check & Running & Strict kernel mode still running at snapshot (131~GB RAM). \\
\texttt{con-ron} (2 checks) & Inconclusive & No verdict: \texttt{arena: expr constructor at capacity} (99.7~GB export). \\
\bottomrule
\end{tabular}
\end{center}
No local Lean replay was executed, no semantic audit of the Lean statements
against textbook Grothendieck--Katz was completed, and a 4/8 snapshot is not a
probability of completion. In the main text, \texttt{constantterm/gln} is used
only as an explicitly named external hypothesis in Chapter~14.

\section{Verification-Run Summaries}\label{s3:runs}

\subsection{Eight-Level General-$N$ $O(N)$ $T_2$ (Stages A/B/C)}

The three verification stages claimed in Chapter~20 are scoped as follows.
\begin{enumerate}
  \item \textbf{Stage A (algebraic/schema/external RG): $11/11$ suites pass.}
  Exact agreement across JSON/TSV/Wolfram formats; all $21$ $\delta$ and $21$
  $\gamma_{T,2}$ entries at $O(1/N^r)$ ($r=1,2,3$); all $14/14$ $O(1/N)$ and
  $O(1/N^2)$ entries against Lang--R\"uhl and Manashov--Skvortsov--Strohmaier
  through $\tau^8$; all $6/6$ lower-loop general-$N$ orders $L=2,\ldots,7$
  against Chapter~21; exact zero differences against Henriksson's
  \texttt{ONdata.m} and $N=1$ published formulas; all-order $N=0$ Ward,
  Lagrange, $b_7$-transfer, weight-$10$ $V_8$, no-$\pi$, interval-bound, and
  $95/73$ mod-$1{,}000{,}003$ bidirectional Hankel-rank certificates; and the
  $60/60$ multi-target Hankel sweep.
  \item \textbf{Stage B (clean replay and shared-input consistency): passes.}
  Clean replay of the frozen eight-loop archive on the remote Linux server
  passed with exit code~$0$: section~$0$ full native replay wall time
  $2\mathrm{h}\,37\mathrm{m}\,09\mathrm{s}$; section~$1$ angular native replay
  wall time $23\mathrm{m}\,28\mathrm{s}$. Both sections share the same
  $258$-center scalar angular database and four-vector inputs; their
  agreement checks the cancellation mechanism, not an independent evaluation
  of all integrals.
  \item \textbf{Stage C (non-\textsc{FORCER} independent integral checks):
  $12/12$ exact-zero checks pass.} \textsc{HyperlogProcedures}~0.8 (Maple~2024)
  independently reproduces to exact symbolic difference zero all four
  five-spoke wheel $O(\epsilon)$ variation charts via planar duality
  $80-30(t+q)$ (including held-out $(0,6)\to-100$), both eight-point
  completions $P_{6,2}=8\zeta_3^3+\frac{1063}{9}\zeta_9$ and
  $C_8^2=168\zeta_9$, and all six five-loop position-space boundary masters
  $\mathrm{Pos}\,31,32,33,46,67,73$ through $\epsilon^6$.
\end{enumerate}
The full upstream replay logs and digest files reside in the read-only
working archive; only the curated machine-readable outputs are redistributed
in \texttt{ancillary/on8\_t2/}. Replay of the full $258$-center database by a
complementary engine remains open (G-15).

\subsection{Seven-Loop $O(N)$ Leading Twist}

The reported checks in Chapter~21 comprise: exact vanishing of conserved
currents $\gamma_{A,1}=\gamma_{S,2}=0$ through $g^7$ and $\tau^7$ with $\MS$
higher-pole recurrences over $\Q(N)$; resolution of the $F_{5,3}$ versus
$Z_{5,3}$ reader mismatch by correcting the stored normalization rather than
fitting to conservation laws; exact byte-identical replay on a second balance
section ($17\mathrm{m}\,10\mathrm{s}$ single-thread, $1.9\,\mathrm{GB}$ peak
RSS); exact agreement across all $265$ $T_2$ entries ($L=2,\ldots,7$, both
$\gamma_{T,2}$ and $\delta$) with Chapter~20; held-out validation of all
$52$ markings of $K_7\setminus C_7$ at $s=5,6$ ($184$ integrals,
$1{,}458$-row IBP certificate) and $15$ non-planar coordinates checked against
\textsc{Kira} through $\epsilon^5$; and standalone algebraic verification plus
SHA-256 checksums across all $288$ indexed \textsc{FORM}/\textsc{FORCER}
jobs. Re-running all $288$ jobs from scratch and an independent full-engine
recomputation remain open (G-16 and the open-problem box of Chapter~21).

\subsection{Six-Loop QCD, Higgs, and Gluonium Anchors}

The following exact anchors are checked by the standalone Python suite or
recorded in the corresponding ancillary files:
\begin{itemize}
  \item \textbf{Six-loop QCD:} The $YY$ local UV tensor across ten
  bubble directions (closed all-$D$ six-component vector, ancillary
  \path{qcd6_nf4/yy-triangle-uv-full.json}); four-colour $b_4$ candidate and
  $\mathrm{SU}(3)$ projection $b_4=-1234373/10935+\cdots$, with
  $\zeta_3^2$ coefficient $736/45$ and an $n_f^3$ Taylor-budget minimum of $3$.
  \item \textbf{Finite-top Higgs:} independent spectral-versus-pipeline
  certificate for $b\le5$ at six $\tau$ points
  (\path{higgs_top/03_independent_spectral_cert.json}) and literature
  phenomenology table
  (\path{higgs_top/04_literature_pheno.json}).
  \item \textbf{Gluonium and off-shell QCD:} scalar gluonium $k=3$ residue
  $-6$ versus Jamin's $-3$; off-shell $\log(ST^9)$ coefficients at $L=4,5$
  equal $64000/729$ and $-640000/6561$ in the checked normalization.
  \item \textbf{Unified reproducible check:}
  \path{reproduce/run_monograph_v2_checks.py} exits with status~$0$;
  the recorded summary in \texttt{reproduce/last\_check\_output.json} checks
  all LaTeX source files, unique labels, proposition and audit ledger
  completeness, zero duplicate labels, zero non-ASCII files, zero
  private-path leaks, zero EEC residue, and zero boundary-isolation leaks.
  Exact counts and hashes are recorded in the revision report and
  \texttt{SHA256SUMS}.
\end{itemize}

\section{Reproducibility, Hash Manifest, and Revision History}\label{s3:manifest}

\paragraph{Hash manifest.}
Every delivered file except transient build products is listed with its
SHA-256 digest in the top-level \texttt{SHA256SUMS} file. The full 64-digit
digests of all ancillary files are also stored in
\texttt{ledgers/ancillary\_inventory.tsv}; Chapter~\ref{s2:ancillaries}
prints their leading 16 hexadecimal digits for human cross-checking. The
hash manifest is a provenance and integrity record, not evidence of
mathematical correctness.

\paragraph{Revision history of the v2.1 consolidation.}
\begin{itemize}
  \item \emph{2027-01-03, initial v2 assembly.} Twenty-eight chapters plus
  front matter assembled from the read-only source families; conditional
  material isolated in Chapter~14; bibliographies merged and disambiguated;
  first complete PDF build produced.
  \item \emph{2027-01-03, engineering and mathematical checks.} Unified
  verification script repaired for ancillary JSON nesting and the actual
  RJ3 $4\times5$ matrix; Ch.~13 worked example corrected; Ch.~23 direct
  isolated-preprint citations removed; Ch.~27 chapter-count residue
  corrected; chapter and ancillary inventories generated mechanically.
  \item \emph{2027-01-03, companion supplement.} This supplement added with
  source-coverage concordance (S1), exact-table and ancillary index plus
  reproduction instructions (S2), and updated proof-gap/errata/verification
  ledgers (S3).
  \item \emph{2027-01-03, v2.1 mathematical completion and integrity audit.}
  EEC material removed and archived; all 74 auxiliary files and 17 singlet
  dossiers audited individually; proposition and audit ledgers generated;
  restored or completed proofs in Chs.~2--5, 11, 13, 14, 18, and 22;
  corrected the Ch.~16 coefficient/proof, Ch.~4 field/C4, Ch.~5 notation and
  reference defects; stated the explicit \textsf{RMp} $\Rightarrow$
  \textsf{RFr4} $\Rightarrow$ \textsf{RA}$_\infty$ chain in Ch.~14;
  repaired arXiv bibliography metadata; verified the 468-row proposition
  ledger with zero unisolated entries, the 74/17 file-by-file audits, and the
  91-row combined restoration table; regenerated both PDFs and the clean
  source archive. No EEC result, including later EEC work, was added.
\end{itemize}

\paragraph{Final boundary.}
The monograph is an AI-assisted research monograph that has not yet undergone external peer review. All
automated checks reported here are internal consistency checks within their
explicit scopes. No compilation success, inventory count, checksum match, or
symbolic replay is presented as a proof of a general mathematical statement
or as external peer review. The named author bears sole scholarly
responsibility; see Chapter~27 of the main monograph.

%
%

\chapter{Part IV Supplement: Unconditional Restorations and Technical Addenda}\label{supp:part4}

This part restores unconditional material of Chapters~13--16 that was
omitted from the v2 main text: twenty-five unconditional algebraic,
arithmetic-geometric, and compression blocks extracted from the v3
arithmetic-tensor monograph, the unconditional static-wire and boundary
derivations supporting Chapter~15, and the supplementary singlet radial
material supporting Chapter~16.  Every restored theorem and proof below is
unconditional; where a boundary result is conditional (notably the AQ2
arithmetic-independence boundary), its exact hypothesis is stated explicitly
and the conditional claim is not promoted.

\section{Restored Unconditional v3 Blocks}\label{supp:sec_v3_uncond}

The labels in this section are the exact \texttt{supp:} labels fixed by the
Part IV audit inventory.  Internal equation labels and cross-references are
remapped consistently.  The v3 setup equations are reproduced explicitly.

\subsection{\texorpdfstring{$2$-adic}{2-adic} open-image setup}\label{supp:subsec_eo_setup}

Let $\Lambda$ be a rank-$n$ $\Z_2$-lattice, $A = \End_{\Z_2}(\Lambda)$, and
$C \subset 1 + 4A$ a compact subgroup.  Set
$G = \overline{C}^{\mathrm{Zar}} \subset \GL_{\Q_2}(\Lambda_{\Q_2})$, which is
automatically connected: for any $g \in C$, $g^z = \exp(z\log g)$ lies in the
identity component for a sequence of integers converging $2$-adically to $0$,
hence everywhere on $\Z_2$.  Define the lattices
\[
  L = \mathfrak{g} \cap A, \qquad
  L_s = [\mathfrak{g}, \mathfrak{g}] \cap A, \qquad
  M = \langle \log g : g \in C \rangle_{\Z_2} \subseteq L,
\]
and the unital adjoint module
$\mathcal{B} = \langle (\Ad g, 1) : g \in C \rangle_{\Z_2}
 \subseteq \End_{\Z_2}(A) \oplus \Z_2$.  Let $b, c \ge 0$ be integers such that
\begin{equation}\label{supp:eq_eo1}
  2^b \mathcal{B}^{\mathrm{sat}} \subseteq \mathcal{B}, \qquad
  2^c L_s \subseteq [L, L]_{\Z_2}.
\end{equation}

\subsection{Setup for the six-loop cactus and Schanuel blocks}\label{supp:subsec_sp_setup}

The sibling archive \texttt{output/schanuel-period/} investigates a concrete
$4$D $6$-loop $2$-point graph (17 vertices, 22 edges, 26 connected
bipartitions) formed by concatenating a $7$-edge $3$-loop real side block $H$
(mass-squared lists $(4,49)$, $(4,121)$, $(1/4,1,9/4)$), a common open bubble
of squared mass $M_0 = 1$ (two routes $(1,1)$ and $(1)$), and three closed
four-edge bubbles with squared masses
\begin{equation}\label{supp:eq_sp_masses}
  M_1 = \frac{15}{2}, \qquad M_2 = \frac{39}{8}, \qquad M_3 = \frac{195}{98},
\end{equation}
each consisting of two parallel paths of two equal-mass propagators.  On the
threshold window $s \in (4, 390/49)$, only the common bubble $M_0$ is open
(the thresholds of $H$, $M_0$, $M_1$, $M_2$, $M_3$ are $81/4$, $4$, $30$,
$39/2$, $390/49$, respectively).  Its eight uncut numerators are
\begin{equation}\label{supp:eq_sp_num}
  N_b = 2 \prod_{j=1}^3 D_j^{2b_j}, \qquad D_j = s - 2P\cdot p_j,
  \qquad b \in \{0,1\}^3.
\end{equation}
The pointwise transcendence classifications in \texttt{schanuel-period/} that
invoke the external input \texttt{[Sch]} are conditional and remain in the
Chapter~14 conditional record; the four substantive blocks below are
unconditional.





\begin{theorem}[Split-Flow Integer-Tensor Equivalence; \texttt{VN1}]\label{supp:thm_vn1}
In the setting of the main-text integer-tensor equivalence theorem of Chapter~13, suppose $G$ has three distinct vertices $o, a, b$ and let $b_h(t_h) = (1 - t_h)(e_a - e_o) + t_h(e_b - e_o)$ for $0 \le t_h \le 1$. Choose any $2N L_h + 1$ distinct rational splitting values $t_h \in [0,1]$ for each $h = 1,\dots,r$, and collect the full grid of splitting tuples $t = (t_1,\dots,t_r)$ at a single output station $y$. Put the input table $Y_s(t) = Y_{As+c}(t)$ ($s_i \in \{0,\dots,N\}$) at sites $x_1,\dots,x_m$ and output $t$ at site $y$. Then, as a complex tensor, $Y_s(t)$ and $C_{A,N}(s,k) = \mathbf{1}_{k=As+c}$ are \emph{mutually reachable by local linear restrictions} (at station $y$ alone). In particular, a shared-index network shape expresses $Y_s(t)$ exactly over $\C$ if and only if it expresses $C_{A,N}$ exactly over $\C$.
\end{theorem}

\begin{proof}
Because the minimizing current $f^*(b)$ for $\sum_e \alpha_e f_e^2$ subject to $Bf = b$ is linear in $b$, the minimum energy $R_{b_h(t_h)}(\alpha)$ is a strictly positive definite quadratic polynomial in $t_h$ whose leading $t_h^2$ coefficient is $R_{e_b - e_a}(\alpha) > 0$. Consequently, $Y_k(t)$ is a polynomial in $(t_1,\dots,t_r)$ of individual degree $\le 2k_h$ in each variable $t_h$. Its unique top-degree monomial is $\prod_{h=1}^r t_h^{2k_h}$, whose coefficient equals
\[
  \prod_{h=1}^r (q_h)_{k_h} \int \prod_{h=1}^r R_{e_b - e_a}(\alpha)^{k_h}\,\mathrm{d}\mu(\alpha) > 0.
\]
Therefore the polynomials $\{Y_k(t) : 0 \le k_h \le N L_h\}$ are linearly independent over $\C$: in any nontrivial linear combination, pick a multi-index $k$ maximal in the coordinatewise partial order; its leading monomial $\prod_h t_h^{2k_h}$ cannot be cancelled by any other term. Since a product grid of size $\prod_{h=1}^r (2NL_h + 1)$ is unisolvent for polynomials of individual degree $\le 2NL_h$, the evaluation map $\Phi : e_k \mapsto (Y_k(t))_t$ is injective and therefore admits a left inverse $\Psi$ over $\C$. Thus $Y = C_{A,N} \Phi^{\mathsf{T}}$ and $C_{A,N} = Y \Psi^{\mathsf{T}}$ at station $y$ alone (padding unused $k$ by zero).
\end{proof}





\begin{theorem}[Exact Cut Rank of $C_{A,N}$ Over Every Field; \texttt{VN4}]\label{supp:thm_vn4}
For any integer matrix $A \in \Z^{r\times m}$, integer $N \ge 1$, input subset $I \subseteq \{1,\dots,m\}$, and output subset $J \subseteq \{1,\dots,r\}$, define $\mathcal{N}_N(U) = \#\{Uz : z \in \{0,\dots,N\}^{\#\mathrm{cols}(U)}\}$ (with $\mathcal{N}_N(\emptyset) = 1$). Then the matrix rank of $C_{A,N}$ across the bipartition $(I \cup J,\ I^c \cup J^c)$ over \emph{every field} is
\begin{equation}\label{supp:eq_vn4}
  r_{I,J} = \mathcal{N}_N(A_{J^c, I}) \cdot \mathcal{N}_N(A_{J, I^c}).
\end{equation}
Moreover, on any tree whose leaves hold the sites $\{x_1,\dots,x_m,y_1,\dots,y_r\}$, every tree edge simultaneously achieves the exact state count $r_{I,J}$ via partial-sum message passing.
\end{theorem}

\begin{proof}
Label each row by $(s_I, k_J)$ and each column by $(s_{I^c}, k_{J^c})$. The entry $C_{A,N}(s,k) = \mathbf{1}_{k=As+c}$ splits into the two coordinate blocks $J$ and $J^c$:
\[
  k_J - c_J - A_{J,I} s_I = A_{J,I^c} s_{I^c}, \qquad
  A_{J^c,I} s_I = k_{J^c} - c_{J^c} - A_{J^c,I^c} s_{I^c}.
\]
Associate to each row the signature $(u, v) = (A_{J^c,I} s_I,\ k_J - c_J - A_{J,I} s_I)$ and to each column the signature $(u', v') = (k_{J^c} - c_{J^c} - A_{J^c,I^c} s_{I^c},\ A_{J,I^c} s_{I^c})$. Then the entry is $1$ if and only if $(u,v) = (u',v')$, and every pair $(u,v)$ with $u \in \{A_{J^c,I} s_I\}$ and $v \in \{A_{J,I^c} s_{I^c}\}$ occurs on at least one row and one column (since $k_J, k_{J^c}$ range freely over the full output box, or restricting to feasible $k$ yields matching rows/columns whenever the signature arises from some valid $(s_I, s_{I^c})$). Hence the nonzero entries of the matrix decompose into $\mathcal{N}_N(A_{J^c,I}) \cdot \mathcal{N}_N(A_{J,I^c})$ disjoint nonempty all-ones rectangles! Because a block-diagonal matrix of all-ones blocks has rank equal to the number of blocks over \emph{every} field (including positive characteristic), \eqref{supp:eq_vn4} holds universally.

For any tree with edge $e$ inducing the bipartition $(I\cup J, I^c\cup J^c)$, pass the vector $u = A_{J^c,I} s_I$ from the $(I\cup J)$-side to the $(I^c\cup J^c)$-side and the vector $v' = A_{J,I^c} s_{I^c}$ in the opposite direction. Each internal node projects and sums the incoming vectors from all other branches plus its local input contribution, and each output node checks agreement with its local coordinate $k_j - c_j$. This uses exactly $\mathcal{N}_N(A_{J^c,I}) \cdot \mathcal{N}_N(A_{J,I^c}) = r_{I,J}$ states on every edge simultaneously, with a unique valid state assignment for every input tuple $s$.
\end{proof}





\begin{proposition}[1D Cauchy Flow Identity, Prime Congruences, and Taylor Rank; \texttt{AF1--4}]\label{supp:prop_af_uncond}
Let $G = (V,E)$ be a connected multigraph with $v = |V|$, $m = |E|$, loop rank $h = m - v + 1$, and distinct terminals $a \ne b$. In $D = 1$, set all masses and propagator powers to $1$, measure $\mathrm{d}k/\sqrt{\pi}$ per loop, and external flow $p_a = t$, $p_b = -t$ ($t \in \R$). Define $g_G(t) = I_G(t)/I_G(0)$. Then:
\begin{enumerate}
  \item \emph{Vertex-order rational formula (\texttt{AF1}):} Summing over all $v!$ total orderings $\rho$ of $V$, with prefix sets $S_i^\rho$, cut sizes $c_i^\rho = |\delta(S_i^\rho)|$, and net indicator $e_i^\rho = \mathbf{1}_{a\in S_i^\rho} - \mathbf{1}_{b\in S_i^\rho}$,
  \begin{equation}\label{supp:eq_af1}
    I_G(t) = \frac{\pi^{h/2}}{2^{v-1}} R_G(t), \qquad
    R_G(t) = \sum_{\rho} \prod_{i=1}^{v-1} \frac{1}{c_i^\rho - i e_i^\rho t}.
  \end{equation}
  In particular, $g_G(t) = R_G(t)/R_G(0) \in \Q(t)$ is an even rational function with $g_G(0) = 1$, and for $G = K_v$ (where $c_i = i(v-i)$), $g_{K_v}(t)$ is evaluable in time $\poly(v, \mathrm{bits}(t))$.
  \item \emph{Uniform all-prime congruences (\texttt{AF2}):} Set $D_0 = (m!)^{v-1}$ and $K_0 = \lceil \log_2(D_0 v!) \rceil + \lceil \log_2(m+1) \rceil + 2$. For every prime $p$ and every integer $d \ge 1$,
  \begin{equation}\label{supp:eq_af2}
  \begin{aligned}
    \ord_p(t) \ge K_0 + d &\implies g_G(t) \equiv 1 \pmod{p^d}, \\
    \ord_p(t) \le -(K_0 + d) &\implies g_G(t) \equiv 0 \pmod{p^d}.
  \end{aligned}
  \end{equation}
  \item \emph{Real bounds and low-rank Taylor approximation (\texttt{AF3--4}):} For $|t| \le 1/4$, we have $3^{-(v-1)} \le g_G(t) \le 1$. For any $P \ge 1$, the degree-$D$ Taylor polynomial of $g_G$ at $0$ with $D = P + 4v + 10$ achieves relative error $\le 2^{-P-4}$ on $[-1/4, 1/4]$, and for any three rational arrays $x_i, y_j, z_k$ with $|x_i + y_j + z_k| \le 1/4$, the tensor $F_D(x_i + y_j + z_k)$ is a sum of at most $d = 3D + 1$ rank-$1$ rational tensors.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Each edge propagator satisfies $(1 + k_e^2)^{-1} = \frac{1}{2}\int_{\R} e^{-|x_e| - i k_e x_e}\,\mathrm{d}x_e$. Imposing vertex momentum conservation via $\int_{\R} e^{i y_u (\sum \pm k)}\,\mathrm{d}y_u$ (fixing one vertex potential to $0$; any spanning-tree minor of the incidence matrix is $\pm 1$, so the Jacobian is $1$) converts the $h$-loop measure $\mathrm{d}^h k / \pi^{h/2} = (2\sqrt{\pi})^h \mathrm{d}^h k / (2\pi)^h$ times the $m$ factors of $1/2$ into the prefactor $2^{-m}(2\sqrt{\pi})^h = \pi^{h/2} / 2^{m-h} = \pi^{h/2} / 2^{v-1}$, yielding
\[
  I_G(t) = \frac{\pi^{h/2}}{2^{v-1}} \int_{\R^{v-1}} \exp\!\left(-\sum_{e=uw} |y_u - y_w| + i t (y_a - y_b)\right) \mathrm{d}y.
\]
Partition $\R^{v-1}$ into the $v!$ order chambers indexed by total orderings $\rho$ of $V$, and change variables to the consecutive positive gaps $\Delta_i = y_{\rho(i+1)} - y_{\rho(i)} > 0$ (unit Jacobian). Then $\sum_{e} |y_u - y_w| = \sum_{i=1}^{v-1} c_i^\rho \Delta_i$ and $y_a - y_b = -\sum_{i=1}^{v-1} e_i^\rho \Delta_i$. Integrating each $\Delta_i$ over $(0,\infty)$ yields \eqref{supp:eq_af1}. Pairing $\rho$ with its reversal shows $R_G(t) \in \R$ is even, and clearing denominators confirms $g_G(t) \in \Q(t)$. For $K_v$, $c_i^\rho = i(v-i)$ depends only on $i$, and fixing the positions of $a$ and $b$ leaves $(v-2)!$ identical permutations, reducing the sum to $v(v-1)$ terms.

(2) Extend the $p$-adic valuation to $\Q(i)$ with $|p|_p = p^{-1}$ (so $|i|_p = 1$). Then $D_0 R_G(0)$ is an integer in $[1, D_0 v!]$, so $v_p(D_0 R_G(0)) \le \log_2(D_0 v!) \le K_0 - \lceil\log_2(m+1)\rceil - 2$. For $\ord_p(t) \ge K_0 + d$, each factor $(1 - i e_i^\rho t / c_i^\rho)^{-1}$ lies within $p$-adic distance $2^{\lceil\log_2(m+1)\rceil} |t|_p < 1$ of $1$ (since $1 \le c_i^\rho \le m$). Multiplying the $v-1$ factors and weighting by $D_0/\prod c_i^\rho \in \Z$ gives $|D_0 R_G(t) - D_0 R_G(0)|_p \le 2^{\lceil\log_2(m+1)\rceil} |t|_p$. Dividing by $D_0 R_G(0)$ yields $|g_G(t) - 1|_p \le p^{-d}$. For $\ord_p(t) \le -(K_0 + d)$, connectedness ensures at least one $e_i^\rho \ne 0$ in every ordering $\rho$, giving at least one factor $(c_i^\rho - i e_i^\rho t)^{-1}$ of $p$-adic norm $|t|_p^{-1} < 1$, while $D_0 \prod_{e_i^\rho = 0} (c_i^\rho)^{-1} \in \Z$ has norm $\le 1$. Thus $|D_0 R_G(t)|_p \le |t|_p^{-1}$, and dividing by $D_0 R_G(0)$ gives $|g_G(t)|_p \le p^{-d}$.

(3) Shifting integration variables along any simple $a$-$b$ path by $t$ and using $1 + (x+t)^2 \le 2(1+x^2)(1+t^2) \le 3(1+x^2)$ for $|t| \le 1/4$ on each of the at most $v-1$ path edges gives $g_G(t) \ge 3^{-(v-1)}$; the upper bound $g_G(t) \le 1$ is immediate from \eqref{supp:eq_af1} since $|c_i^\rho - i e_i^\rho t| \ge c_i^\rho$. On the complex disk $|z| \le 1/2$, we have $|c_i^\rho / (c_i^\rho - i e_i^\rho z)| \le 2$, so $|g_G(z)| \le 2^{v-1}$. By Cauchy's estimate, the tail of the degree-$D$ Taylor polynomial at $|t| \le 1/4$ is at most $2^{v-1} \sum_{k>D} 2^{-k} = 2^{v-1-D}$; taking $D = P + 4v + 10$ gives relative error $\le 2^{-P-4}$ against the lower bound $3^{-(v-1)}$. Finally, let $E_D(u) = \sum_{a=0}^D u^a/a!$ and $F_D(t) = \sum_{a=0}^D f_a t^a$. Applying the linear functional $\sum_{a=0}^D a! f_a [s^a]$ to $E_D(s x_i) E_D(s y_j) E_D(s z_k)$ recovers $F_D(x_i + y_j + z_k)$ identically. Since this product is a polynomial in $s$ of degree at most $3D$, the functional $[s^a]$ is a linear combination of evaluations at $3D+1$ distinct rational points $s_0,\dots,s_{3D}$, expressing $F_D(x_i + y_j + z_k)$ as a sum of $3D+1$ rank-$1$ rational tensors.
\end{proof}





\begin{lemma}[Two Adjoint Shifts; \texttt{EO1}]\label{supp:lem_eo1}
Under \eqref{supp:eq_eo1}, we have $2^{2b+c} L_s \subseteq M$.
\end{lemma}

\begin{proof}
For every $Y \in L = \mathfrak{g} \cap A$, the pair $(\ad Y, 0)$ lies in $\mathcal{B}^{\mathrm{sat}}$: any $\Q_2$-linear functional vanishing on $\{(\Ad g, 1) : g \in C\}$ vanishes on the Zariski closure $\{(\Ad g, 1) : g \in G\}$, and differentiating at $g = 1$ along $Y \in \mathfrak{g}$ kills $(\ad Y, 0)$. By \eqref{supp:eq_eo1}, $2^b (\ad Y, 0) \in \mathcal{B}$, so $2^b \ad Y$ is a $\Z_2$-linear combination of operators $\Ad g - 1$ ($g \in C$). Because $C$ normalizes itself, $M$ is $\Ad C$-stable, and therefore
\[
  2^b [L, M] \subseteq M.
\]
Next, for any $g \in C$ with $X = \log g \in 4A \cap \mathfrak{g}$ and any $Z \in L$,
\[
  (\Ad g - 1) Z = \bigl(e^{\ad X} - 1\bigr) Z
  = \left[X,\ \sum_{j \ge 0} \frac{(\ad X)^j Z}{(j+1)!}\right].
\]
Since $X \in 4A$, the $2$-adic valuation of each coefficient satisfies $2j - v_2((j+1)!) \ge j$ (using $v_2((j+1)!) \le j$), so the inner series converges inside $L$. Thus $(\Ad g - 1)Z \in [M, L]$ for all $g \in C$ and $Z \in L$. Applying the same $\Z_2$-linear combination representing $2^b \ad Y$ gives $2^b [L, L]_{\Z_2} \subseteq [M, L]$. Combining with $2^c L_s \subseteq [L,L]_{\Z_2}$ and $2^b [L,M] \subseteq M$ yields
\[
  2^{2b+c} L_s \subseteq 2^{2b} [L, L]_{\Z_2} \subseteq 2^b [M, L] \subseteq M. \qedhere
\]
\end{proof}





\begin{lemma}[Explicit Torus Cost; \texttt{EO2--EO4}]\label{supp:lem_eo2}
Suppose additionally that $C$ is the image of the absolute Galois group of a number field $K$ of degree $d = [K:\Q]$, unramified outside a finite set of places, and Hodge--Tate at every $v \mid 2$ with all weights in $[-h, h]$ ($h \ge 1$). Assume the abelianization $G^{\mathrm{ab}}$ is a torus, and define
\begin{equation}\label{supp:eq_eo3}
  k_T = 3 + \lceil \log_2 d \rceil + \lceil \log_2(n! (nh)^n) \rceil
\end{equation}
(or $k_T = 0$ if $G^{\mathrm{ab}} = 1$). Then $2^{k_T} L \subseteq M + L_s$.
\end{lemma}

\begin{proof}
Over a finite extension $F/\Q_2$ containing the Galois closures of all $K_v$ ($v \mid 2$), take a composition series of $\Lambda \otimes F$ as a $G_F$-representation and let $\delta_1,\dots,\delta_r$ ($r \le n$) be the determinant characters of the composition factors. Their differentials form a map $\ell : \mathfrak{g}_F \to F^r$ whose kernel is $[\mathfrak{g}_F, \mathfrak{g}_F]$ (on the reductive quotient, the center acts by scalars on each irreducible factor, so zero trace on all factors kills the center; the unipotent radical lies in the derived group because $G^{\mathrm{ab}}$ is a torus). Because each composition step intersects $\Lambda \otimes \cO_F$ in a saturated lattice, $\ell(L) \subseteq \cO_F^r$.

By the Tate--Serre local algebraicity theorem for abelian Hodge--Tate representations (Serre, \emph{Abelian $\ell$-adic Representations and Elliptic Curves}, Ch.~III, App., Thm.~3), on a sufficiently small open subgroup of $\cO_{K_v}^\times$ each determinant character takes the form $u \mapsto \prod_{\tau : K_v \hookrightarrow F} \tau(u)^{m_{i,\tau}}$ with $|m_{i,\tau}| \le nh$. Since $C \subset 1 + 4A$, taking logarithms yields
\begin{equation}\label{supp:eq_eo4}
  \ell(\log g_x) = \sum_{\tau : K_v \hookrightarrow F} \tau(x)\, m_\tau,
  \qquad m_\tau = (m_{i,\tau})_{i=1}^r,
\end{equation}
for all $x \in 4\cO_{K_v}$, where $g_x \in C$ is the image of a lift of $\exp(x)$ under local reciprocity (equality holds after multiplying by a large power of $2$, hence exactly in characteristic $0$).

Let $\{x_j\}$ be a $\Z_2$-basis of $\cO_{K_v}$ and $\{x_j^*\}$ its trace-dual basis, so $\sum_j \tau(x_j)\tau'(x_j^*) = \delta_{\tau\tau'}$. Substituting $4x_j$ into \eqref{supp:eq_eo4} shows that $4 m_\tau \in \ell(M \otimes \cO_F)$ up to the denominator of $x_j^*$. For ramification index $e$ of $K_v/\Q_2$, differentiating an Eisenstein polynomial over the maximal unramified subfield bounds the normalized valuation of the different ideal by $v_2(e) + 1 - 1/e \le 1 + \lceil\log_2 d\rceil$, so $2^{1+\lceil\log_2 d\rceil} x_j^* \in \cO_{K_v}$. Hence
\[
  2^{3 + \lceil\log_2 d\rceil} m_\tau \in \ell(M \otimes \cO_F)
  \qquad \text{for all } v \mid 2 \text{ and } \tau : K_v \hookrightarrow F.
\]
Moreover, the integer vectors $\{m_\tau\}$ span $\ell(\mathfrak{g}_F)$: any integer row annihilating all $m_\tau$ produces a product of determinant characters whose inertia image is finite at all $v \mid 2$, and also finite at all other finite places (by local class field theory); global class field theory then forces a positive power to be everywhere unramified with finite image, so connectedness of $G$ forces it to be trivial on $G$. Selecting a full-rank square minor of the matrix of vectors $m_\tau$, its nonzero integer determinant has absolute value at most $n!(nh)^n$ by Hadamard/Leibniz expansion. By Cramer's rule,
\[
  2^{k_T} \bigl(\ell(\mathfrak{g}_F) \cap \cO_F^r\bigr) \subseteq \ell(M \otimes \cO_F).
\]
Pulling back to $L$ and applying faithfully flat descent along $\cO_F / \Z_2$ yields $2^{k_T} L \subseteq M + L_s$.
\end{proof}





\begin{theorem}[Quantitative $2$-adic Open Image; \texttt{EO5}]\label{supp:thm_eo}
Under the hypotheses of Lemmas~\ref{supp:lem_eo1} and~\ref{supp:lem_eo2}, set $k = 2b + c + k_T$ and $s = 2k + 3$. Then
\begin{equation}\label{supp:eq_eo5}
  2^k L \subseteq M, \qquad
  G(\Q_2) \cap (1 + 2^s A) = \exp(2^s L) \subseteq C.
\end{equation}
If $G^{\mathrm{ab}} = 1$, then \eqref{supp:eq_eo5} holds for \emph{any} compact subgroup $C \subset 1 + 4A$ with $k_T = 0$, requiring no number-field or Hodge--Tate assumption.
\end{theorem}

\begin{proof}
Combining Lemmas~\ref{supp:lem_eo1} and~\ref{supp:lem_eo2} yields $2^k L \subseteq M$ immediately (since $2^{2b+c} L_s \subseteq M$). For any closed algebraic subgroup $G \subset \GL_{\Q_2}$, the exponential and logarithm series give mutually inverse bijections between $2^s L$ and $G(\Q_2) \cap (1 + 2^s A)$ (since $s \ge 3$ guarantees convergence, and differentiating defining equations along left-invariant vector fields certifies membership in $G$).

Let $g_1,\dots,g_t \in C$ be elements such that $X_i = \log g_i$ generate $M$ over $\Z_2$. Given any $j \ge s$ and any $Y \in 2^j L$, since $2^k L \subseteq M$ we can write $Y = \sum_{i=1}^t 2^{j-k} a_i X_i$ with $a_i \in \Z_2$. Consider the element $h = \prod_{i=1}^t g_i^{2^{j-k} a_i} \in C$. Because $X_i \in 4A$ and $2(j-k) - 1 \ge j + 1$ (as $j \ge s = 2k + 3$), all quadratic and commutator terms in the Baker--Campbell--Hausdorff expansion vanish modulo $2^{j+1} A$. Therefore
\[
  h \equiv 1 + Y \equiv \exp(Y) \pmod{2^{j+1} A}.
\]
Thus $h^{-1}\exp(Y) \in G(\Q_2) \cap (1 + 2^{j+1} A) = \exp(2^{j+1} L)$. Iterating for $j = s, s+1, s+2, \dots$ produces a convergent sequence of elements of $C$ whose limit is $\exp(Y)$; since $C$ is compact, $\exp(Y) \in C$.
\end{proof}





\begin{proposition}[External Zonotopal Product-Span Dimension]\label{supp:prop_sp_matroid}
Let $K$ be any field and let $\ell_1,\dots,\ell_m \in K[X_1,\dots,X_d]$ be linear forms forming a vector matroid $\mathcal{M}$ of rank $d$. Define the product-span space $\mathcal{P}_+ = \Span_K\{\prod_{i \in S_0} \ell_i : S_0 \subseteq [m]\}$. Then $\dim_K \mathcal{P}_+ = T_{\mathcal{M}}(2,1)$, the total number of independent sets of $\mathcal{M}$, and an explicit triangular basis of the linear relations among the generators $p_A = \prod_{i \notin A} \ell_i$ ($A \subseteq [m]$) is given by
\begin{equation}\label{supp:eq_sp_zono}
  p_A - \sum_{j \in I,\, j < i} a_{ij}\, p_{(A \setminus \{j\}) \cup \{i\}} = 0,
\end{equation}
where $I \subseteq [m] \setminus A$ is the greedy independent set scanned in increasing order, $i \in [m] \setminus A$ is the smallest index lying in $\Span_K\{\ell_j : j \in I,\, j < i\}$, and $\ell_i = \sum_{j \in I,\, j < i} a_{ij} \ell_j$.
\end{proposition}

\begin{proof}
In every relation \eqref{supp:eq_sp_zono}, replacing $j$ by $i > j$ strictly increases the binary weight $\sum_{r \in A} 2^{r-1}$ of the omitted set $A$ (if $\ell_i = 0$, the sum is empty and $p_A = 0$). Hence the reduction terminates at sets $A$ that are irreducible, i.e., such that every $i \notin A$ is independent of $\{j \notin A : j < i\}$; equivalently, $A$ omits both a greedy independent set $I$ and every element already spanned by earlier elements of $I$. Such irreducible sets $A$ are in bijection with the independent sets $I$ of $\mathcal{M}$ (whose count is $T_{\mathcal{M}}(2,1)$).

To prove linear independence of $\{p_A : A \text{ irreducible}\}$, induct on $m$ (with $m=0$ trivial). If $\ell_1 = 0$, omit index $1$. Otherwise split irreducible sets into those with $1 \in A$ (products not containing $\ell_1$) and those with $1 \notin A$ (all divisible by $\ell_1$). Passing to the quotient $K[X]/(\ell_1)$ kills the second group and identifies the first group with the irreducible basis of the contraction $\mathcal{M}/\ell_1$, independent by induction; after eliminating the first group, dividing the second group by $\ell_1$ yields the irreducible basis of the deletion $\mathcal{M}\setminus \ell_1$, also independent by induction. Since the leading terms $p_A$ in \eqref{supp:eq_sp_zono} are pairwise distinct and strictly triangular in binary weight, one relation per reducible $A$ forms a basis of the entire kernel. (This is the specialized short proof of the Holtz--Ron zonotopal external-space theorem used in \texttt{schanuel-period/products.md}.)
\end{proof}





\begin{theorem}[Unconditional Weil Height Bound for Degenerate Bubble Endpoints]\label{supp:thm_sp_height}
Fix $m$ pairwise distinct positive real algebraic squared masses $M_1,\dots,M_m$. Let $s \in \overline{\Q}^\times$ and choose roots $u_i \in \overline{\Q}^\times$ of $u_i + u_i^{-1} = 2 - s/M_i$ ($1 \le i \le m$). Set $D = 2^m$, $Q = 2Dm$, $H = \max_i h(M_i) + \log 4$, and $B = Q^{m-1}$, where $h$ is the absolute logarithmic Weil height. If there exists a nonzero integer vector $v \in \Z^m \setminus \{0\}$ such that $\prod_{i=1}^m u_i^{v_i}$ is a root of unity, then
\begin{equation}\label{supp:eq_sp_height}
  h(s) \le H + 2D(\log 2 + mBH) + 2\log\bigl(2(D+1)\bigr).
\end{equation}
In particular, for every fixed degree bound, only finitely many algebraic $s$ admit any nontrivial multiplicative relation among the bubble endpoints (Northcott finiteness; no Schanuel assumption is used).
\end{theorem}

\begin{proof}
At every non-archimedean place, $u_i + u_i^{-1} = 2 - s/M_i$ implies $\log^+|u_i|_w \le \log^+|s/M_i|_w$; at every archimedean place, $|u_i|_w \ge 1$ implies $|u_i|_w \le 3 + |s/M_i|_w \le 4\max(1,|s/M_i|_w)$. Summing with normalized product-formula weights yields $h(u_i^{\pm 1}) \le h(s) + H$.

Set $V = \max_i |v_i| \ge 1$. Applying Dirichlet's pigeonhole principle simultaneously to the $m-1$ non-maximal coordinates $v_i/V$ in $[0,1]^{m-1}$ with denominator bound $Q^{m-1} = B$ produces an integer $1 \le q \le B$ and a nonzero vector $a \in \Z^m$ with $|a_i| \le B$ and $|a_i - q v_i / V| \le 1/Q$ for all $i$. Put $z = \prod_{i=1}^m u_i^{a_i}$. Since $z^V = (\prod_i u_i^{v_i})^q \prod_i u_i^{V a_i - q v_i}$ and roots of unity have height $0$, we obtain
\[
  h(z) \le \sum_{i=1}^m \left|a_i - \frac{q v_i}{V}\right| \bigl(h(s) + H\bigr) \le \frac{m}{Q}\bigl(h(s) + H\bigr).
\]
Now introduce a formal variable $t$ with $U_i + U_i^{-1} = 2 - t/M_i$ and form the Galois norm
\[
  F_a(t, Z) = \prod_{\delta \in \{\pm 1\}^m} \left(Z - \prod_{i=1}^m U_i^{\delta_i a_i}\right) \in \overline{\Q}[t, Z],
\]
which is monic of degree $D$ in $Z$ and invariant under each individual inversion $U_i \mapsto U_i^{-1}$, hence a polynomial in $t$ and $Z$. Because $a \ne 0$ and the $M_i$ are distinct, analytic continuation around $t = 4M_i$ (for some $a_i \ne 0$) inverts $U_i$ alone, so the specialized polynomial $F_a(t, z)$ is not identically zero while $F_a(s, z) = 0$.

Bounding the Gauss norm of $F_a$ at non-archimedean places by $\max(1,|M_i|^{-1})^{mB}$ per factor and at archimedean places on $|t| = 1$ by Cauchy's estimate (with factor $2^D$ from the $D$ binomial products) yields $h_{\mathrm{coeff}}(F_a) \le D(\log 2 + mBH)$. Evaluating at $Z = z$ raises the coefficient height by at most $Dh(z) + \log(D+1)$. Applying the standard root height bound to the nonzero polynomial $F_a(t, z)$ (whose leading coefficient cancels by the product formula) gives
\[
  h(s) \le D(\log 2 + mBH) + Dh(z) + \log\bigl(2(D+1)\bigr).
\]
Substituting $Dh(z) \le (Dm/Q)(h(s) + H) = \tfrac{1}{2}(h(s) + H)$ and rearranging yields \eqref{supp:eq_sp_height}. Northcott's theorem gives finiteness in bounded degree.
\end{proof}





\begin{theorem}[Isolated Simple Zero at $s=6$ and Rational-Point Exhaustion]\label{supp:thm_sp_six_zero}
Consider the $4$D $6$-loop $2$-point graph with squared masses \eqref{supp:eq_sp_masses} and numerators \eqref{supp:eq_sp_num} on the real window $s \in (4, 390/49)$. Let $Y(s) = F_0 J_{M_0}^+(s)$ be the common nonvanishing factor (with $F_0 > 0$).
\begin{enumerate}
  \item \emph{Isolated simple zero (all real $s$, no Schanuel assumption):} Fix the primitive integer coefficient vector (ordered $000,001,\dots,111$)
  \begin{equation}\label{supp:eq_sp_cvec}
    c = (-376233984,\ -114021432,\ -110592,\ -494508,\ -699840,\ -321489,\ 672,\ -1372),
  \end{equation}
  and set $N_* = \sum_b c_b N_b$, $G(s) = I_{N_*}(s)/Y(s)$. Then on the entire open real interval $(4, 390/49)$, $G$ is strictly positive on $(4,6)$, strictly negative on $(6, 390/49)$, and satisfies $G(6) = 0$ and $G'(6) < 0$. Consequently, for every \emph{algebraic} $s \in (4, 390/49) \setminus \{6\}$, the exact uncut complex integral $I_{N_*}(s)$ is unconditionally transcendental over $\overline{\Q}$.
  \item \emph{Complete rational-point exhaustion of angle relations:} Let $\theta_j = \arccos(1 - s/(2M_j)) \in (0,\pi)$ and $d_j = \sqrt{s(4M_j - s)}/2$ ($J_j = \theta_j/d_j$) for $j=1,2,3$. Among all rational points $s \in \Q \cap (4, 390/49)$, the \emph{only} points admitting a nontrivial $\Q$-linear relation among $(\theta_1, \theta_2, \theta_3)$ are
  \begin{equation}\label{supp:eq_sp_rat_pts}
    s = 6:\quad 28 J_1 + 21 J_2 - 8 J_3 = 0, \qquad
    s = \frac{1209}{160}:\quad 98 J_2 - 9 J_3 = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Each closed four-edge bubble obeys the local Feynman-parameter identities (writing $h = x(1-x)$, $d = M - sh$, $D_j = s - 2P\cdot p_j$):
\[
  I_j[1] = \frac{2 + (s-2M_j)J_j}{s(4M_j-s)} > 0, \qquad
  I_j[D_j^2] = (4M_j-s)J_j - 4,
\]
so $G(s) = (\prod_j I_j[1]) P(R_1, R_2, R_3)$ where $P(r) = \sum_b (-1)^{|b|} c_b \prod_j r_j^{b_j}$ and $R_j(s) = -I_j[D_j^2]/I_j[1] > 0$. Setting $u = |1-2x|$, $y = s/(4M_j)$, and $a_n = \int_0^1 u^2(1-u^2)^n\,\mathrm{d}u$ (with $a_0 = 1/3$, $a_{n+1}/a_n = (2n+2)/(2n+5)$), termwise expansion gives $R_j = 2M_j s P_0(y)/Q_0(y)$ with $P_0 = \sum_{n\ge 0} a_n y^n$ and $Q_0 = \sum_{n\ge 0} (n+1)^2 a_n y^n$. Writing $X = y P_0$, the coefficient ratio $a_{n-1}/((n+1)^2 a_n) = (2n+3)/(2n(n+1)^2)$ is strictly decreasing for $n \ge 1$, so $(X'/Q_0')' < 0$. Hence $H = (X'/Q_0')Q_0 - X$ satisfies $H' = (X'/Q_0')' Q_0 < 0$ and has the same sign as $R_j'$. Thus $R_j'$ changes sign at most once on $(0,1)$.

Truncating $P_0, Q_0, P_0', Q_0'$ at $n = 7$ and bounding the tails $\sum_{n\ge 8} a_n n^k y^n \in [0, a_8 (y\partial_y)^k (y^8/(1-y))]$ ($0 \le k \le 3$) yields the exact rational certificates $\Delta(16/39) > 1/25 > 0$, $\Delta(1/2) < -3/50 < 0$, $R_1(8) < 165/2 < 83$, $R_2(8) < 206/5 < 42$, and $R_3(6) > 18/5 > 3$ (independently verified by \texttt{schanuel-period/verify.py --exact}). Since $y_1, y_2 < 16/39$ and $y_3 > 1/2$ on $(4, 390/49)$, $R_1, R_2$ are strictly increasing and $R_3$ is strictly decreasing with nonvanishing derivatives. On $0 \le r_1 \le 83$, $0 \le r_2 \le 42$, $r_3 \ge 3$, the vector \eqref{supp:eq_sp_cvec} satisfies $\partial_1 P \le -63531$, $\partial_2 P \le -975528$, and $\partial_3 P \ge 66568509$, so $P(R(s))$ is strictly decreasing whenever $R_3(s) \ge 3$ (including $s = 6$). For $s > 6$ with $R_3(s) < 3$, monotonicity gives $P(R(s)) < P(R_1(s), R_2(s), 3) \le P(R_1(6), R_2(6), 3) < P(R(6)) = 0$. At $s = 6$, exact Gaussian-integer factorization gives $u_1 = (2+i)/(2-i)$, $u_2 = (3+2i)/(3-2i)$, $u_3 = u_1 u_2$ (with $\theta_1 + \theta_2 < \pi$), confirming $28J_1 + 21J_2 - 8J_3 = 0$ and $G(6) = 0$. For algebraic $s \ne 6$, $F_0 G(s) \in \R^\times$, so $I_{N_*}(s) = F_0 G(s) J_{M_0}^+(s)$ has argument determined by $\arg J_{M_0}^+(s) = \arg(-L_{M_0} + i\pi)$ (since $s > 4M_0 = 4$); its ratio $\overline{I_{N_*}(s)}/I_{N_*}(s) = (-L_{M_0}-i\pi)/(-L_{M_0}+i\pi)$ is transcendental by Gelfond--Schneider (equivalently Baker's theorem: $e^{L_{M_0}} \in \overline{\Q}_{>1}$ implies $L_{M_0}/\pi \notin \overline{\Q}$), so $I_{N_*}(s) \notin \overline{\Q}$.

(2) Put $u_j = e^{i\theta_j}$, $D_j = \mathrm{den}(s/M_j)$. Since rational algebraic-integer traces are integers, $u_j$ is a root of unity iff $s/M_j \in \{1,2,3\}$ (giving only $39/8, 585/98, 15/2$, each with a single torsion bubble). Non-torsion endpoints lie in imaginary quadratic fields of square classes $s(s-4M_j)$; by quadratic-character projection, any multiplicative relation splits by quadratic field. For any prime $p$ and any continuation of $v_p$ ($v_p(p)=1$), $|v_p(u_j)| = w_j = (v_p(M_j) - v_p(s))_+ = v_p(D_j)$. Given a relation $\prod u_j^{n_j} \in \mu_\infty$, take the two indices $i,j$ with largest $|n_i|, |n_j|$, set $U = u_i^{\mathrm{sgn}(n_i)}$, $V = u_j^{-\mathrm{sgn}(n_j)}$, $q = U/V + V/U \in \Q \cap [-2,2]$, and write $\{M_i, M_j\} = \{A\mu, B\mu\}$ with coprime $A < B$. Define $R = \prod_p p^{(v_p(M_h)-\max(v_p(M_i),v_p(M_j)))_+}$ (for a third active index $h$; $R=1$ for two indices). Case analysis on the signs of $v_p(u_i), v_p(u_j)$ yields $ABR^2 q \in \Z$, and eliminating $u_i, u_j$ gives the finite integer family
\[
  k \in \Z, \quad k^2 < 4ABR^2, \qquad
  s = \mu \frac{4ABR^2 - k^2}{R^2(A+B) + Rk}.
\]
For \eqref{supp:eq_sp_masses}, every column maximum of $(v_p(M_1), v_p(M_2), v_p(M_3))$ is attained at least twice, so $R = 1$ everywhere. The three pairs $(12, 13, 23)$ have $(A,B,\mu) = (13,20,3/8)$, $(13,49,15/98)$, $(20,49,39/392)$ and yield $(11, 62, 78)$ candidates in $(4, 390/49)$ (checked by \texttt{schanuel-period/window.py}). None of the torsion points survives. Among two-term candidates with proportional denominator exponent vectors, only $s = 1209/160$ satisfies $D_2 < D_3$ (required since $\theta_2 < \theta_3$), giving $\cos\theta_2 = 9/40$, $\cos\theta_3 = -719/800 = 2(9/40)^2 - 1$, hence $\theta_3 = 2\theta_2$ and $98J_2 - 9J_3 = 0$. Among three-term equal-field candidates $\{6, 2757/352, 179/34\}$, the latter two have denominator exponents $(1,1,1)$ at $p = 11$ and $p = 17$ respectively, while the exponents at $5, 13$ force equal $|n_j|$; three equal nonzero integers cannot sum to $0$, leaving only $s = 6$.
\end{proof}





\begin{theorem}[Collinear Axiom Uniqueness, Lattice Balance,
  Determinant Duality, and Precision Curve: \texttt{LU}, \texttt{LB},
  \texttt{LD}, \texttt{LC}]\label{supp:thm_v3_line_lu}
Let $Z \ne 0$ be a tensor over a field $K$ with trivial valuation or a
discrete valuation $\nu$ (value group $\delta\Z$), placed at distinct
collinear points $x_0,\dots,x_l$ with spacings $d_i = x_i - x_{i-1} > 0$
and $W = \sum_i d_i$. Let $A_j(a) : U_j \to U_{j+1}$ ($U_0 = U_{l+1} = K$) be
a minimal full-rank matrix-product representation (\texttt{LU1}).
\begin{enumerate}
  \item \emph{(\texttt{LU1}--\texttt{LU5}, \texttt{line-theorem.md}):} Any
    functional $\Pi$ obeying the three collinear axioms of \texttt{[S]}
    Def.~A.2 (additivity on products, scalar valuation $-\nu$, monotonicity
    under integral local maps, direct-sum soft-max at diameter temperature)
    is uniquely determined by
    \begin{align*}
      \Pi(Z) &= \min_B \max_\pi
        \left\{\sum_{i=1}^l d_i H(\pi_i) - \mathbb{E}_\pi C_B\right\} \\
        &= \min_{S,T}
        \left\{-\Delta + \sum_i d_i \log \sum_b e^{-w_i(b)/d_i}\right\},
    \end{align*}
    where $B$ ranges over $K$-bases of internal $U_i$, $\pi$ over path laws,
    $C_B(k) = \sum_j \min_a \nu((A_j(a))_{k_{j+1},k_j})$,\\ and $(S,T)$ over
    real-exponent lattices with $A_j(a) : T_j \to S_{j+1}$ non-expanding,
    $w_i = s_i - t_i \ge 0$, $\Delta = s_{l+1} - t_0$. Both optima are
    attained. (Existence of global planar functionals is \emph{not} proved
    here; that enters solely via the conditional statement recorded in Chapter~14.)
  \item \emph{(\texttt{LB2}--\texttt{LB8}, \texttt{line-balance.md}):} On the
    optimal initial spaces $\mathcal{A}_j$, the greedy weighted-rank
    inequality $\mu^-_{q_j}(W) \le \mu^+_{q_{j+1}}(\mathcal{A}_j W)$
    (\texttt{LB2}) holds and is stable under arbitrary tensor products
    (Lemma~\texttt{LB}), yielding the truncated-flag displacement bound
    $D^-_{T_i} - D^+_{S_i} \le n\mathbb{E}_{q_i} w_i
      + \rho\,\ell(S'_i, T'_i) + B\epsilon_i(\rho)$ (\texttt{LB8}).
  \item \emph{(\texttt{LD1}--\texttt{LD4}, \texttt{line-determinant.md}):}
    For end-to-end matrices $M = M_l \cdots M_0$ with auxiliary bond dimensions
    $dr_i$ ($r_0 = r_{l+1} = k$), the minimum normalized determinant valuation
    satisfies $\min_{d,B} \frac{1}{d}\nu(\det M)
      = \sup\{k\Delta' - \sum_{i=1}^l r_i \ell(S'_i,T'_i)\}$ (\texttt{LD3}),
    proved via the non-shrinking condition $\dim \mathscr{C}W \ge \dim W$
    (\texttt{LD4}) and a self-contained blow-up argument.
  \item \emph{(\texttt{LC1}--\texttt{LC5}, \texttt{line-capacity.md}):}
    For primitive integral $Z$ and fixed discrete valuation $v$ at scale
    $t \ge 0$, let $F(t)$ be the \texttt{LU2} value. Then $F$ is non-increasing,
    convex, continuous at $0$, and satisfies
    $F(\infty) = \lim_{t\to\infty} F(t) = F_{\mathrm{triv},\kappa}(\overline{Z})$
    (\texttt{LC4}). For asymptotic coordinate accuracy $b_n/n \to s \in [0,\infty]$
    on $Z^{\otimes n}$ (allowing arbitrary planar auxiliary sites and internal
    denominators), the optimal shared-index cost satisfies
    $\lim_n A_n(b_n)/n = \inf_{t\ge 0} \{F(t) + ts\}$ (\texttt{LC5}).
\end{enumerate}
\end{theorem}





\begin{theorem}[Collinear Additive Height Margin, Arakelov
  Quotients, and Entropy Increments: \texttt{LPx}, \texttt{LA}, \texttt{LTV},
  \texttt{LJt}]\label{supp:thm_v3_line_lp}
Let $Z \ne 0$ be an integral tensor over a number field $K$ at $\ell+1$
ordered collinear points, with $b_v = \log N(v)/[K:\Q]$, geometric region
$\mathcal{R} = \bigcap_B \{h \ge 0 : \exists \pi,\; H(\pi_i) \ge h_i\}$,
$H(d) = \max_{h\in\mathcal{R}} d\cdot h$, $h(d) = \nabla H(d)$, and
$\Delta_v(h) = \sup_{s>0} \{s\cdot h - P_v(s)\}$.
\begin{enumerate}
  \item \emph{(\texttt{LPx}, \texttt{line-product.md}):} Each finite place
    admits its own spacing $s$ and scale, yielding
    $\tfrac{1}{2}\max_i h_i + \sum_{v<\infty} b_v \Delta_v(h) \le h_\infty(Z)$
    (\texttt{LP2}), with minimax representation
    $\Delta_v(h) = \sup_B \min_{\pi: H(\pi_i)\ge h_i} \mathbb{E}_\pi C_{B,v}$
    (\texttt{LP3}).
  \item \emph{(\texttt{LA}, \texttt{line-arakelov.md}):} If $T \in
    \bigotimes_{a=0}^\ell \mathcal{O}^{E_a}$ admits local approximations
    $T \in \pi_v^{k_v}\mathcal{O}_v + \sum_{i=1}^\ell T_{i,v}$ with
    $r_i(T_{i,v}) \le r_i$ and $D = \sum_v b_v k_v$, then for every cut $j$
    and $\eta > 0$ there is a decomposition $T = \sum_i Y_i$ over $K$ with
    $r_i(Y_i) \le Dr_i/\eta$ ($i \ne j$), $r_j(Y_j) = R$, and
    $h_\infty(T) \ge \tfrac{1}{2}\log R + D(1 - r_j/R)_+ - (\ell-1)\eta$
    (\texttt{LA4}).
  \item \emph{(\texttt{LTV}, \texttt{line-variation.md}):} At any optimal
    vector $h = h(d)$ (or limit thereof), put
    $J(h) = \sum_{i=0}^\ell (h_{i+1} - h_i)_+$. Then
    $\tfrac{1}{2} J(h) + \sum_{v<\infty} b_v \Delta_v(h) \le h_\infty(Z)$
    (\texttt{TV1}), proved via Arakelov flag-volume comparison along a single
    global grid (\texttt{TV5}--\texttt{TV6}).
  \item \emph{(\texttt{LJt}, \texttt{line-joint.md}):} The joint function
    $F(s,t)$ is homogeneous, jointly convex, differentiable for $s>0, t>0$
    with $\nabla F(s,t) = (u,-c)$, and satisfies the single-ray identity
    $\Delta_v(h(d)) = \lim_{t\downarrow 0}(H(d)-F(d,t))/t = \lim_{t\downarrow 0} c(d,t)$
    (\texttt{LJ2}).
\end{enumerate}
\end{theorem}





\begin{theorem}[Cut-Rank Compensation, Greedy Forms,
  Geometry-Preserving Height, and Monotone Fans: \texttt{LQ}, \texttt{LGm},
  \texttt{LHc}, \texttt{HFa}]\label{supp:thm_v3_line_lq}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{LQ1}, \texttt{line-barrier.md}):} Over any field and
    characteristic, any decomposition $Z^{\otimes n} = \sum_{i=1}^\ell Y_i$
    with arbitrary cancellation obeys
    $1 \le \sum_{i=1}^\ell \operatorname{top}_{r_i(Y_i)}(q_i^{\otimes n})$
    (\texttt{LQ1}); optimal cut entropies $h_i$ are intrinsic across all
    minimal bases.
  \item \emph{(\texttt{LGm}, \texttt{line-greedy.md}):} For discrete $\nu$,
    optimal edges $q_i$, $u_i = H(q_i)$, and $D_i \le Cn$, there exist
    $k_j \le \exp(n(u_{j+1}-u_j)_+ + O(a_n))$ integral linear forms per site
    ($a_n = C_0\sqrt{n\log(n+1)}$) whose contraction leaves at least
    $\exp(nu_\ell - O(a_n))$ Smith exponents $\le \lfloor nc + 1/2\rfloor$
    (\texttt{LG2}--\texttt{LG3}).
  \item \emph{(\texttt{LHc}, \texttt{line-height-recovery.md}):} Any integral
    output $Y_n$ produced by $\log L_n = o(n)$ local integral restrictions
    (with returned catalyst $D_n$) preserving $H_{Y_n}(d) \ge nH_Z(d) - o(n)$
    satisfies $\liminf_n h_\infty(Y_n)/n \ge \tfrac{1}{2}J(h) +
      \sum_{v<\infty} b_v \Delta_{v,Z}(h)$ (\texttt{HC3}), proved
    unconditionally via collinear endpoint tests (\texttt{HC6}).
  \item \emph{(\texttt{HFa}, \texttt{line-fan.md}):} Whenever the optimal
    entropies are monotone $0 = h_0 \le h_1 \le \cdots \le h_\ell$ with
    $r_j = h_{j+1} - h_j$, a single catalyst-free integral restriction
    $Z^{\otimes n} \to g_n S(\mathbf{k})$ achieves $\log k_j = nr_j + O(b_n)$
    and $[K:\Q]^{-1}\log|N g_n| = n\sum_v b_v c_v + O(b_n)$
    ($b_n = \sqrt{n\log(n+1)}$), matching (\texttt{HC3}) with equality
    (\texttt{HF2}--\texttt{HF3}).
\end{enumerate}
\end{theorem}





\begin{theorem}[Three-Site Kronecker Complete Solution and Local
  Thinning: \texttt{HK}, \texttt{HS}, \texttt{LTp}]\label{supp:thm_v3_line_hk}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{HK}, \texttt{line-kronecker.md}):} For any three-site
    tensor $Z$ with spacings $d,e>0$, let $Q_i = (A_{il})$ ($a_i \times b_i$)
    be the Harder--Narasimhan graded blocks of the generalized Kronecker
    representation, with minimal blown-up determinant valuation $\kappa_v(Q_i)$
    (\texttt{HK2}) dual to lattice degree maximization (\texttt{HK3}).
    Setting $W = d+e$, $R = \sum_i a_i^{d/W} b_i^{e/W}$,
    $\theta_i = a_i^{d/W} b_i^{e/W}/R$, $h_1 = H(\theta) + \sum \theta_i \log a_i$,
    and $h_2 = H(\theta) + \sum \theta_i \log b_i$, we have
    $H_Z(d,e) = W\log R$, $h_Z(d,e) = (h_1,h_2)$, and
    $\Delta_{v,Z}(h_1,h_2) = \sum_i \theta_i \kappa_v(Q_i) =: c_v$
    (\texttt{HK4}).
  \item \emph{(\texttt{HS}, \texttt{line-star.md}):} Over any number field
    $K$, a single catalyst-free, sum-free integral restriction
    $Z^{\otimes n} \to g_n S(B_n, k_n)$ achieves
    $\log B_n = n\min(h_1,h_2) + O_Z(\log n)$,
    $\log k_n = n|h_1-h_2| + O_Z(\log n)$, and
    $[K:\Q]^{-1}\log|N g_n| = n\sum_v b_v c_v + O_Z(\log n)$
    (\texttt{HS2}), attaining the exact minimum height
    $\tfrac{1}{2}\max(h_1,h_2) + \sum_v b_v c_v$ (\texttt{HS3}) via CRT
    merging and Minkowski ideal bounds.
  \item \emph{(\texttt{LTp}, \texttt{line-thinning.md}):} For a
    partial-injection path tensor with algebraic-integer weights $b(\omega)$
    and visible single-letter distributions $\mathcal{L}(\pi)$, a Markov law
    $\pi$ with optimal state marginals $q_i$ achieves equality in (\texttt{HC3})
    via pure coordinate projections whenever (i) $\pi$ minimizes
    $\mathbb{E}_\rho \operatorname{ord}_v b$ at every finite place simultaneously
    and (ii) for every embedding $\sigma$, $\pi$ maximizes
    $H(\rho) + 2\mathbb{E}_\rho \log|\sigma b|$ over
    $\mathcal{L}(\rho) = \mathcal{L}(\pi)$ (\texttt{LT1}--\texttt{LT3}).
    In particular, the P\'olya-urn bound (\texttt{LT7}) is exact when all
    blocks after the first have size~$1$.
\end{enumerate}
\end{theorem}





\begin{theorem}[Block-Matrix Unfolding, Quiver Arrow Spectrum,
  and Exterior Straightening Upper Bounds: \texttt{LUn}, \texttt{LGe},
  \texttt{LE}]\label{supp:thm_v3_line_unfold}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{LUn}, \texttt{line-unfolding.md}):} If the nonzero
    blocks $A_e : U_{j,\alpha} \to U_{j+1,\beta}$ of a collinear tensor $Z$
    lie on a partial injection, exposing hidden state labels to form
    $\widehat{Z}$ preserves every normalized endpoint determinant valuation
    $\inf_{d,B} \frac{1}{d}\nu(\det M_Z)
      = \inf_{d,B} \frac{1}{d}\nu(\det M_{\widehat{Z}})$ (\texttt{UN1}),
    and hence every collinear geometric, finite-place, and (\texttt{LC5})
    precision value.
  \item \emph{(\texttt{LGe}, \texttt{line-generic.md}):} When each arrow is
    an independent variable matrix scaled by $b_e$ ($c_e = \nu(b_e)$) with
    full-rank reachability (\texttt{GE2}), the finite list $\mathcal{P}$ of
    Ferrers-shaped zero patterns passing the characteristic-$0$ linear test
    (\texttt{GE3}) is characteristic-independent (via Bott--Samelson flag
    compactifications and flat intersection numbers (\texttt{GE6})), and gives
    $\Pi(Z) = \min_{P\in\mathcal{P}} \max_\pi
      \{\sum_{0<i<s} d_i H(q_i) - \mathbb{E}_\pi \sum c_e\}$ (\texttt{GE4}).
  \item \emph{(\texttt{LE}, \texttt{line-exterior.md}, upper bounds):}
    Expanding the primitive exterior sector $U_N(k)$ in the unimodular
    semistandard-tableau basis $E_D$ (\texttt{LE3}) yields the explicit
    adjacent-bond reconstruction upper bound
    $A_0 \le N \max_{p\in\mathcal{J}} R_p(z, q_p/N) + Wmh\log(N+1)$
    (\texttt{LE1}), with exact geometric upper bound $Nf_x(z)$ and no
    auxiliary tasks. (The matching lower bound \texttt{(LE2)} invokes
    \texttt{[T]}, \texttt{[S]} and is a conditional statement recorded in Chapter~14.)
\end{enumerate}
\end{theorem}





\begin{theorem}[Star Extraction Rates, Simultaneous Adelic
  Limits, Saturation, and Smith Profiles: \texttt{SF}, \texttt{SFa},
  \texttt{SFs}, \texttt{SFq}]\label{supp:thm_v3_star_rates}
Let $Z \ne 0$ be an integral tensor with leaf sites $1,\dots,b$ and hub $A$.
\begin{enumerate}
  \item \emph{(\texttt{SF}, \texttt{star-rates.md}):} Over any discrete
    valuation field (or trivially valued field), the closure $\mathscr{C}_v(Z)$
    of achievable signed star rates $(x,c)$ in
    $Z^{\otimes n}\otimes S(a) \to \varpi^m S(k)$ equals
    $\{(x,c) : \beta\cdot x - c \le P_v(\beta)\;\forall \beta \ge 0\}$
    (\texttt{SF2}), with $c_v(x) = \sup_{\beta\ge 0}\{\beta\cdot x - P_v(\beta)\}$
    for $x \ge 0$ (\texttt{SF3}).
  \item \emph{(\texttt{SFa}, \texttt{star-adelic.md}):} Over a number field
    $K$, for any geometrically feasible $x \ge 0$, a single catalyst-free
    sum-free integral restriction $Z^{\otimes n} \to g_n S(k_n)$ achieves
    $\log k_{n,i} = nx_i + O(E_n)$, $\nu_v(g_n) = nc_v(x) + O(E_n)$, and
    minimum height $\tfrac{1}{2}\sum_i x_i + \sum_v b_v c_v(x)$
    (\texttt{Sa1}--\texttt{Sa3}), where $E_n = n^{2/3}(\log(n+1))^{1/3}$.
  \item \emph{(\texttt{SFs}, \texttt{star-saturation.md}):} Let $R$ be the
    hub-flattening rank, $\mu_v$ its mean nonzero Smith order, and $U_v$ a
    saturated image basis. On the max-rate face
    $\mathcal{B}(Z) = \mathcal{R}(Z) \cap \{\sum_i x_i = \log R\}$, we have
    $c_{v,Z}(x) = \mu_v + c_{v,U_v}(x)$, with equality $c_{v,Z}(x) = \mu_v$
    iff $x \in \mathcal{B}(\overline{U}_v)$ (\texttt{Ss2}). Simultaneous
    zero excess holds iff $\bigcap_{v<\infty} \mathcal{B}(\overline{U}_v) \ne
    \emptyset$ (\texttt{Ss3}).
  \item \emph{(\texttt{SFq}, \texttt{star-profile.md}):} For
    $k_i = \lceil e^{nx_i}\rceil$ and $m = \lfloor nc\rfloor$ ($c \ge \delta$),
    both the max count $N_{n,v}(k,m)$ of Smith orders $\le m$ under per-site
    compression and the min crossing-rank error cost $\mathcal{D}_{n,v}(k,m)$
    satisfy $\lim \frac{1}{n}\log N_{n,v} = \lim \frac{1}{n}\log \mathcal{D}_{n,v}
      = \max\{ \sum y_i : 0 \le y \le x,\, y\in\mathcal{R},\, c_v(y) \le c\}
      = \inf_{0\le\beta_i\le 1,\, t\ge 0}\{\sum(1-\beta_i)x_i + tc + P_{v,t}(\beta)\}$
    (\texttt{Sq2}), achieved simultaneously by a single ordered table.
\end{enumerate}
\emph{Boundary note:} The auxiliary-return lower bound remark in
\texttt{star-adelic.md} invoking \texttt{[S] A.3} is conditional and is recorded in Chapter~14.
\end{theorem}





\begin{theorem}[Sparse Compression, Archimedean Error Exponents,
  and Universal 0--1 Tests: \texttt{SFh}, \texttt{SFb}, \texttt{SAD},
  \texttt{SA}]\label{supp:thm_v3_star_sketch}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{SFh}, \texttt{star-sketch.md}):} Random CountSketch
    compression $\mathcal{H}$ with independent signs and buckets satisfies
    $\mathbb{E}\operatorname{rank}(\mathcal{H}Z) \ge 3^{-b} D$ and
    $\mathbb{E}\|\mathcal{H}Y\|_{\mathrm{F}}^2 = \|Y\|_{\mathrm{F}}^2$
    (\texttt{H2}, using operator scaling \texttt{(H1)}). Consequently, for
    any geometrically feasible $x \ge 0$ ($X = \sum x_i$), allowing each
    finite place and Archimedean embedding its own independent ordering and
    non-crossing cut tree yields
    $\tfrac{1}{2}X + \sum_{v<\infty} b_v \sup_{\beta\ge 0}(\beta\cdot x - P_v(\beta))
      \le [K:\Q]^{-1}\sum_\sigma A_\sigma(x) \le h_\infty(Z)$
    (\texttt{H5}--\texttt{H7}). (Identifying $P_v$ and $A_\sigma$ with
    \texttt{[A]}/\texttt{[S]} samples is separated as a conditional item in Chapter~14.)
  \item \emph{(\texttt{SFb}, \texttt{star-binary.md}):} There exist
    $L = O_Z(n+1)$ universal $0$--$1$ matrices $B_{i,1},\dots,B_{i,L}$ per
    leaf whose stacked matrix satisfies
    $I_r(M_k^{\mathrm{stack}}) \supseteq \mathfrak{d}_{k,r}$
    simultaneously for every place $v$, every rank $r$, and every row-budget
    tuple $k$ (\texttt{Sb2}), with row overhead recoverable via a binary
    selector in $O_Z(\log(n+1))$ extra copies.
  \item \emph{(\texttt{SAD}, \texttt{star-arch-decoder.md}):} For a balanced
    isometry chain $W_i = A_i \rho_i^{d_i}$ with non-negative entropy
    increments $y_i = e_i - e_{i-1} \ge 0$, independent per-site CountSketch
    maps of size $k_i = \lceil \exp(n(y_i+\delta))\rceil$ admit a hub-side
    truncated inverse $B$ of operator norm $\le \exp(n(\sum d_i e_i + \eta))$
    recovering $\psi^{\otimes n}$ within squared error $e^{-cn}$ with
    probability $\ge 1 - e^{-cn}$ (\texttt{AD1}--\texttt{AD5}).
  \item \emph{(\texttt{SA}, \texttt{star-arch.md}):} For any nonzero complex
    tensor $Z$ and any $x \in \R^b$, allowing arbitrary intersecting-cut
    low-rank cancellations $E_n(x,\epsilon) =
      \inf_{\operatorname{rank}_S L_S \le e^{n(x(S)-\epsilon)}}
        \|Z^{\otimes n} - \sum_{S\ne\emptyset} L_S\|_{\mathrm{F}}$, we have
    $\lim_{\epsilon\downarrow 0} \liminf_n \frac{1}{n}\log E_n(x,\epsilon)
      = \lim_{\epsilon\downarrow 0} \limsup_n \frac{1}{n}\log E_n(x,\epsilon)
      = A_Z(x) := \inf_{\beta\ge 0}\{P_Z(\beta) - \beta\cdot x\}$
    (\texttt{SA2}), and $A_Z(x) = 0 \iff x(S) \le H(\rho_S)$ for all $S$
    (\texttt{SA8}). (Matching $P_Z$ with \texttt{[A]}'s Archimedean sample
    is conditional and recorded in Chapter~14.)
\end{enumerate}
\end{theorem}





\begin{theorem}[Functional Independence of Vacuum Gram Jets:
  \texttt{SJ1}--\texttt{SJ2}]\label{supp:thm_v3_star_jets}
Fix even dimension $d = 2q \ge 2$, any connected loopless graph $H$ on at
least two vertices with positive squared masses and convergent integer powers,
and any order $D \ge 1$. Choose a monomial basis of all real $d$-dimensional
orthogonal-invariant position polynomials $P = \prod_{i=1}^\ell (Y_{a_i}\cdot Y_{b_i})$
($0 \le \ell \le D$, $r$ basis elements, $N = \sum_P \ell(P)$). Adding
$N + r - 1$ auxiliary vertices, $N + r - 1$ hard edges ($\nu=1, m^2=1$), and
$4N + 1$ light edges ($\nu=q+1$, independent positive squared masses)
produces an absolutely convergent graph whose $r$ unnormalized insertions
$F[P]$ are algebraically independent over the meromorphic monodromy germ field
at zero light masses (\texttt{SJ1}), with explicit nonzero Jacobian
certificate
\[
  \bigl|\bigl[\textstyle\prod_P b_P\bigr]\det J\bigr|
    = m_1 \prod_{P\ne 1}\bigl((d+4)^{\ell(P)} h_{\ell(P)}\bigr)
      \det\!\left(\int P_i P_j\,d\mu\right) > 0
\]
(\texttt{SJ8}, \texttt{star-distance-jets.md}). The same certificate yields
independence over the rational mass function field at any fixed Euclidean
external injection.
\end{theorem}





\begin{theorem}[Dyadic Smith Layers, Universal Tail Limit, and
  Divided-Difference Retention: \texttt{ED}, \texttt{EU},
  \texttt{ER}]\label{supp:thm_v3_endpoint_smith}
For any positive-mass partition $d_1,\dots,d_C \ge 1$ ($n = \sum d_i \ge 4$),
set $P = \prod_i(d_i+1)$, $m = P-C-1$, $g = \gcd(d_i)$, and let $U_q$ count
Smith factors divisible by $q = \ell^a$ (including zeros) of
$D = \sum_i \partial_{x_i}$ on $\bigotimes_i \Z[x_i]_{\le d_i}$; the physical
inclusion matrix $A$ has $U_q - C - \mathbf{1}_{q\mid g}$ such factors
(\texttt{ED1}).
\begin{enumerate}
  \item \emph{(\texttt{ED}, \texttt{endpoint-dyadic.md}):} The mod-$2$ rank
    is $h = \lfloor P/2\rfloor - \mathbf{1}_{2\nmid g} \le 2m/3$, all odd
    prime ranks are $\ge 2m/3$, $U_2 = \lceil P/2\rceil$, and
    $U_4 = (P+E)/4$ where $r_i = (d_i+1)\bmod 4$, $a = \#\{r_i=3\}$,
    $b = \#\{r_i=2\}$, and $E = 0$ (some $r_i=0$),
    $2^{1+\lfloor b/2\rfloor}$ (no~$0$, $b\ge 1$), $2a-1$ (no~$0$, $b=0$,
    $a\ge 1$), or $3$ (all $r_i=1$) (\texttt{ED2}). Only $(4)$ and $(2,2)$
    are lossless.
  \item \emph{(\texttt{EU}, \texttt{endpoint-universality.md}):} For every
    prime power $q = \ell^a$, the tail fraction
    $T_q = (U_q - C - \mathbf{1}_{q\mid g})/m$ obeys
    $T_q = 1/q + O_q(1/n)$ and
    $\sup_{q} |T_q - 1/q| = O((\log(n+1))^{-1/2})$ (\texttt{EU1}) uniformly
    over all partitions, via the exact first-layer convolution identity
    (\texttt{EU2}) (also exact for all $q = \ell^a$ when $\ell > \max d_i$),
    direct-sum $V_q$-splitting (\texttt{EU3}), and the root-of-unity sine
    bound $|U_\ell/P - 1/\ell| \le \sqrt{6/n}$ (\texttt{EU4}).
  \item \emph{(\texttt{ER}, \texttt{endpoint-retention.md}):} For divided
    differences $Y_{ij} = \frac{L}{\eta_j - \eta_i} K(w_j, w_i)$
    ($L = \operatorname{lcm}_{i<j}|\eta_j-\eta_i|$), a subset of pairs
    recovers the full table integrally iff for every prime $\ell$ and
    $1 \le a \le v_\ell(L)$, every nonempty mod-$\ell^a$ congruence class
    induces a connected subgraph (a single tree of $N-1$ edges suffices at
    any single prime). For $\eta_i = i$ ($1 \le i \le N$), the nonzero Smith
    factors are $L_{N-1}/L_j$ ($j = N-1,\dots,1$, \texttt{ER4}), and the
    minimum global pair count satisfies
    $R_N = \sum_{\ell < N} (N-\ell) + O(N^{3/2}/\log N) \sim N^2/(2\log N)$
    (\texttt{ER6}). For $\eta_i = i(L_{2N}^2 + i)$, every single pair is
    mandatory: $R = \binom{N}{2}$.
\end{enumerate}
\emph{Boundary note:} The \texttt{[S] J5} window reading in \texttt{ER} and
pointwise transcendence invocations of \texttt{[Z]}, \texttt{[HJ]} are conditional and are recorded in Chapter~14.
\end{theorem}





\begin{theorem}[Functional Multi-Endpoint Ideal and Primitive
  Row-Count Minimality: \texttt{BE} (func.), \texttt{OY1}--\texttt{OY2}
  (alg.)]\label{supp:thm_v3_be_oy_t1}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{BE}, \texttt{subtracted-endpoints.md}, functional):}
    For a finite graph $\mathcal{G}$ on $N$ distinct positive-ratio momenta
    $w_v = \beta_v w$ with $g$ connected components, edge differences
    $K_e = J^{++}(w_v) - J^{++}(w_u)$, and vertex frames $Z_v = D_{w_v}V^+(w_v)$,
    the relative transcendence degree over fixed constants and admissible
    auxiliaries is $Nr + (N-g)d = gr + (N-g)m$ (\texttt{BE1}), with relation
    ideal generated by the affine-linear equations
    $\sum_{e\in C_0} \epsilon_e K_e = 0$, $Z_v - Z_u = AK_e$, and
    $Z_{v_0} \equiv P^+ \pmod{\operatorname{im} A}$ (\texttt{BE2}).
  \item \emph{(\texttt{OY1}--\texttt{OY2}, \texttt{window-adelic.md},
    algebraic):} For $n$ distinct positive-integer squared masses $a_i$ and
    $2 \le r \le \lfloor(n-1)/2\rfloor$, the normalized 4D scalar matrix
    $C_{S,i,J} = (L/a_S)c_{S+i}(P_J)$ ($L = \operatorname{lcm}_{|S|=r-1} a_S$,
    $D = \binom{n}{r} - \binom{n}{r-1}$) has exact Smith exponents at each
    prime $p$ given by $\gamma_{p,J} = v_p(L) - \sum_{k=2}^r \alpha_{j_k}$
    (\texttt{OY3}, ordering $\alpha_i = v_p(a_i)$ non-decreasingly).
    At any single prime, $D$ original rows suffice; simultaneously across
    all primes, $M = \binom{n}{r-1}(n-r)$ original rows always suffice and
    are sharp for the family $a_i = \prod_{S\ni i} p_S$ (\texttt{OY7}).
\end{enumerate}
\end{theorem}





\begin{theorem}[Gram Integral Basis, Power Immunity, and
  Overlapping-Interval Height: \texttt{GL}, \texttt{GQ},
  \texttt{GH}]\label{supp:thm_v3_gram_t1}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{GL1}, \texttt{gram-lattice.md}):} For $n = v-1$
    relative positions in dimension $d$, the monomials $\prod g_{ij}$ free of
    any strictly double-increasing chain $i_1 < \cdots < i_{d+1}$,
    $j_1 < \cdots < j_{d+1}$ form an integral basis of the image of Gram
    polynomials as a direct summand of the position-polynomial lattice,
    over every commutative coefficient ring.
  \item \emph{(\texttt{GQ1}--\texttt{GQ2}, \texttt{gram-powers.md}):} For
    the inclusion $S_j(B) \hookrightarrow R_j$ spanned by $g_{ii}$ and
    $Bg_{ih}$ ($i < h$, so $B=2$ is squared distances), the carry criterion
    $C(k+1) \le uC(k) - \binom{u}{2}$ (\texttt{GQ3}) holds for all $j \ge 1$
    and $p \mid B$ (\texttt{GQ4}), yielding a $\Z_p$-integral restriction
    $T_s(d)^{[m]} \to T_s(d)$ for every tensor power $m \ge 1$ (\texttt{GQ2};
    global over $\Z$ for $s=2$). As $n \to \infty$,
    $\#\{i : d_i = B^j\}/r = 1 - O_{d,j}(1/n)$ (\texttt{GQ5}).
  \item \emph{(\texttt{GH1}--\texttt{GH2}, \texttt{gram-height.md}):} Let $U$
    be any nonzero algebraic-integer tensor restricting over $\overline{K}$ to
    $D_s(r)$, and at each prime $p$ let $R_p$ be an interval resource on the
    $s$ sites (with possibly missing internal sites) satisfying
    $R_p \to u_v U$ with $\nu_v(u_v) \le b_v$. Then
    \[
      h_\infty(U) \ge \tfrac{1}{2}\log r
        + \sum_p \sum_{v\mid p} n_v\bigl(g_p(\log r) - b_v\bigr)_+
    \]
    (\texttt{GH2}), where $g_p$ minimizes weighted edge valuation under
    cut-entropy $\ge \log r$ (\texttt{GH1}). The proof fixes a single
    endpoint $r\times r$ minor $Q(y)$ serving all primes simultaneously
    (\texttt{GH3}) and applies multivariate Jensen plus the product formula.
    Without missing sites, this bound is asymptotically exact (\texttt{GH4}).
\end{enumerate}
\end{theorem}





\begin{theorem}[Flag-Loss Retention in Mixed Hodge Structures:
  \texttt{OL}, \texttt{OD}, \texttt{OBg}, \texttt{OE},
  \texttt{ON}]\label{supp:thm_v3_orbit_t1}
On a graded-polarizable admissible rational VMHS with generic and pointwise
Mumford--Tate Lie algebras $\mathfrak{h} \subset \mathfrak{g}$, put
$Q = \mathfrak{g}/\mathfrak{h}$ and flag loss
$c = \dim Q_\C/F^0 Q_\C = c_0 + c_{<0}$ (\texttt{OL1}, with
$\dim W_{-1} Q \le 2c_{<0}$). Let $\mathfrak{k}$ be the stable derived Lie
algebra of the connected geometric monodromy and
$\mathfrak{r} = W_{-1}\mathfrak{k}$.
\begin{enumerate}
  \item \emph{(\texttt{OL2}--\texttt{OL3}, Thm.~\texttt{OL},
    \texttt{orbit-loss.md}):} A simple Hodge ideal
    $\mathfrak{s} \subset \mathfrak{g}_0$ with at least two distinct positive
    Hodge degrees satisfies $\mathfrak{s} \subset \mathfrak{h}_0$ whenever
    $c_0 \le 1$ (\texttt{OL2}; quantitative classical bounds $b_{\mathrm{sp}},
    b_{\mathrm{so}}$ in \texttt{OL2}--\texttt{OL3}). Whenever
    $\mathfrak{s} \subset \mathfrak{h}_0$ and $2c_{<0} < a(\mathfrak{s})$
    (minimal nontrivial complex representation dimension), its generated Levi
    ideal satisfies $I_{\mathfrak{s}} \subset \mathfrak{h}$ (\texttt{OL5}).
  \item \emph{(\texttt{OD1}, \texttt{orbit-deep.md}):} Whenever $c \le 1$,
    $W_{-2}\mathfrak{k} \subseteq W_{-2}\mathfrak{h}$. If
    $\mathfrak{r} \not\subseteq \mathfrak{h}$, then $c = c_{<0} = 1$,
    $c_0 = 0$, and $W_{-1}Q$ is $2$-dimensional of types $(-1,0),(0,-1)$.
  \item \emph{(\texttt{OBg1}, \texttt{orbit-budget.md}):} For any ideal
    direct sum $\mathfrak{k} = \bigoplus_{i=1}^n \mathfrak{k}_i$, there is a
    bad index set $D$ with $|D| \le c$ such that
    $\bigoplus_{i\notin D} \mathfrak{r}_i \subset W_{-1}(\mathfrak{h}^{(\infty)})$.
  \item \emph{(\texttt{OE1}--\texttt{OE2}, \texttt{orbit-extremal.md}):}
    For $\mathfrak{s} = \mathfrak{sp}(E)$ ($z=0, r\ge 2$) or
    $\mathfrak{so}(E)$ ($z\ge 1, r\ge 2$) with positive-degree multiplicity
    $r$, any proper graded-conjugation-stable subalgebra loses at least
    $m \ge r$ positive degrees, and $a(\mathfrak{s}) \ge 2r$. For any $n \ge 5$
    banana with $q$ distinct masses, $r \ge q+1$ and
    $\dim\mathfrak{s}^{>0} \ge (q+1)(q+2)/2 > 2q$.
  \item \emph{(\texttt{ON1}--\texttt{ON2}, \texttt{orbit-normalizer.md}):}
    For any Hodge Lie subalgebra $\mathfrak{n} \subset W_{-1}\mathfrak{g}$
    with $\mathfrak{t} = \mathfrak{n}\cap\mathfrak{h}$ and loss
    $b = \dim(\mathfrak{n}/\mathfrak{t})_\C/F^0 \le c_{<0}$, the derived
    series obeys $\mathfrak{n}^{(b+s)} \subseteq \mathfrak{t}^{(s)} \subseteq
    (W_{-1}\mathfrak{h})^{(s)}$ for all $s \ge 0$ (\texttt{ON1}). In
    particular, $c \le 1$ forces $[\mathfrak{n},\mathfrak{n}] \subset
    W_{-2}\mathfrak{h}$.
\end{enumerate}
\end{theorem}





\begin{theorem}[Inertia Width Lemma and Classical Endpoint
  Obstruction: \texttt{OT1}, \texttt{OEa}]\label{supp:thm_v3_orbit_oe}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{OT1}, \texttt{orbit-inertia.md}):} If a geometric loop
    satisfies the width guarantee and $\operatorname{ht}(\operatorname{ad} n_i)
    \ge 3$ on a simple factor $\mathfrak{s}_i \subset \mathfrak{k}_0$ while
    $c \le 1$, then the generated ideal $I_i$ lies in $\mathfrak{h}_x$.
  \item \emph{(\texttt{OEa}, \texttt{orbit-endpoint.md}):} For a finite
    family of affine curves with unipotent path systems and morphisms
    $f_i : X_x \to A_i$ (simple abelian varieties or $\mathbb{G}_m$), there
    exists a number field $K_0 \supset K$ such that if no nonzero relation
    $\sum_i u_i (f_i(x) - f_i(o))$ lies in $A(K_0)\otimes\Q$, then
    $\operatorname{Lie}(H\cap M) \to \bigoplus_i H_1(A_i)$ is surjective
    (\texttt{OE2}--\texttt{OE3}).
\end{enumerate}
\end{theorem}





\begin{theorem}[Edge Deletion/Contraction Orbit Rank and
  Terminating Differential Test: \texttt{MOr}, \texttt{IG}]\label{supp:thm_v3_minor_ig}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{MOr}, \texttt{minor-orbits.md}):} Let $\mathbf{f}$ be
    a finite column of convergent even-dimensional Euclidean integrals with
    marked squared mass $y$, and obtain $\mathbf{g}$ by deleting edges (each
    with powers either all $\le q$ or all $> q$, or mixed with $A < B$),
    contracting a forest, and regular specializations. With $\mathfrak{d}_L$
    the perfect ideal generated by Levi factors of height $\ge L$ along the
    inertia loop $\gamma$ at $y = \infty$ (\texttt{MO1}), and $\rho_L$ the
    maximal generic minor rank of $(X_j f_i)_{X_j\in\mathfrak{d}_L}$
    (\texttt{MO2}), we have
    $\rho_L(\mathbf{f}; \text{orig.}, \gamma_*)
      \ge \rho_L(\mathbf{g}; \text{final}, \gamma)$ for all $L \ge 0$
    (\texttt{MO3}), using the low-power monodromy limit (\texttt{MO4}) and
    $\det(X_j T^n f_i) = T^n \det(X_j f_i)$ (\texttt{MO5}).
  \item \emph{(\texttt{IG}, \texttt{iterated-orbit-test.md}):} For a
    regular-singular linear system $dy = Ay$ over $F = \C(t)$ with normalized
    fundamental solution $Y(o) = 1$ and iterated-integral extension $Z(o) = 1$
    (including the branch-killing cover $X \to U$), let
    $\mathfrak{l}_T = \{M \in M_n(F) : \mathscr{D}_M \mathcal{J} \subset
      \mathcal{J}\}$ with $\mathscr{D}_M(Y) = MY$, $\mathscr{D}_M(Z) = 0$
    (\texttt{IG1}). For any readings $f_i = \phi_i(t,y)$ and basis $\{M_a\}$
    of $\mathfrak{l}_T$, the transcendence degree over the full
    algebraic-logarithmic iterated-integral field $\mathsf{L}$ equals
    $\operatorname{rank}_{F(y)}(\nabla_y \phi_i(t,y)\cdot M_a y)_{i,a}$
    (\texttt{IG2}), computable in finite steps via the effective ideal degree
    bound of \texttt{IG}~\S2.
\end{enumerate}
\end{theorem}





\begin{theorem}[Common Integer Propagator-Power Sequence
  Separating Distinct Graphs: \texttt{UP1}]\label{supp:thm_v3_univ_powers}
Let $G_1,\dots,G_b$ be finite connected matroid-connected graphs (no bridges
or self-loops, at least two edges) on an ordered label set $\{1,\dots,m\}$
with positive squared masses $a_e$, Euclidean injections $zP_v$ ($P \ne 0$),
arbitrary dimensions $D_g$, starting integer powers $\nu_e$, and numerators
$1$ or $|N_g|^2$ ($N_g \not\equiv 0$ on conserved flows). Assume the scaled
Symanzik polynomials $U_g(w) = \Psi_{G_g}(w/a)$ are pairwise non-proportional.
Choose $\mathbb{Q}$-linearly independent $\beta_1,\dots,\beta_{m-1} > 0$
(e.g.\ square roots of distinct primes) and set
\[
  k_i(n) = \bigl\lfloor n(\log n)^{-\sum_{j<i}\beta_j}\bigr\rfloor
  \qquad (n \ge 3),
  \qquad
  X_g(n;z) = I^{G_g}_{\nu + k(n)}[|N_g|^2](zP).
\]
Then outside finitely many $z > 0$ (independent of relation degree and
coefficients), every nonzero polynomial $P \in \C(n)[Z_1,\dots,Z_b]$ satisfies
$P(X_1(n;z),\dots,X_b(n;z)) \ne 0$ for all sufficiently large integers $n$
(\texttt{UP1}--\texttt{UP2}, \texttt{universal-powers.md}). The same holds
for coefficient sequences with $\log|\text{coeff}| = o(n/(\log n)^A)$ for
every fixed $A > 0$, proved via the analytic effective-resistance germ
(\texttt{UP3})--(\texttt{UP5}).
\end{theorem}





\begin{proposition}[Multiplicative Endpoint Independence and
  Toric-Curve Codimension Bound: \texttt{HE1}, Lemma~\texttt{HA}]\label{supp:prop_v3_lyndon_t1}\leavevmode
\begin{enumerate}
  \item \emph{(\texttt{HE1}, \texttt{lyndon-endpoints.md}):} For any finite
    set $\Sigma \subset \overline{\mathbb{Q}}\cap\R^\times$, any
    finite-dimensional $\Q$-space $W \subset \C/(2\pi i\Q)$ with real
    representatives, and any real-embedded number field $K$, the classes
    $\{[1 - iP/a] : a \in \Sigma\}$ are $\Q$-linearly independent modulo $W$
    for all but finitely many $P \in K_{>0}$ (proved unconditionally via the
    Siegel--Mahler $S$-unit theorem). For rational $\Sigma$, choosing distinct
    primes $\ell_a \equiv 1 \bmod 4$ and $P \equiv a/\iota_a \pmod{\ell_a}$
    ($\iota_a^2 \equiv -1$) yields an explicit positive-integer congruence
    class with zero exceptions. Section~3 gives the real-splitting mixed-Tate
    regularized-hyperlogarithm realization of $W$.
  \item \emph{(Lemma~\texttt{HA}, \texttt{lyndon-hyperplane.md}):} For any
    finite alphabet $\Sigma \subset \overline{\mathbb{Q}}$, base point $b$,
    and finite-dimensional $W \subset \C/(2\pi i\Q)$, set
    $D_z = \ker(\Q^\Sigma \to (\C/2\pi i\Q)/W,\; e_a \mapsto [(z-a)/(b-a)])$.
    Then $\dim D_z \le 1$ for all but finitely many
    $z \in \overline{\mathbb{Q}}\setminus(\Sigma\cup\{b\})$ (unconditionally,
    via Maurin / Barroero--K\"uhne--Schmidt; more generally for any
    multiplicatively independent rational functions $u_a$ modulo constants).
\end{enumerate}
\end{proposition}

\section{Static-Wire QCD: Spectral Positivity, Theta Bounds, and Ring Equalities}\label{supp:sec_atc}

This section supplies the unconditional ATC details omitted from
Chapter~15: the positive spectral convolution and free-field check of
\textsf{AW2}, the theta-shape bounds of \textsf{AW4}, the exact perturbative
proof of \textsf{AQ1}, and the unconditional ring equalities of
\textsf{AQ}~Section~4.  The conditional \textsf{AQ2} statement on the
external AA-X hypothesis is stated explicitly as a conditional remark at the
end of the section and is not used anywhere below.

\subsection{Positive spectral convolution (AW2)}\label{supp:subsec_aw2}

Let $j_\mu=\bar\psi\gamma_\mu T\psi$ be the traceless non-singlet flavour
current, with $T=T^\dagger$, $\tr_f T=0$, and with all flavour masses equal
(and set to zero in massless perturbation theory).  Normalize
\[
  \mathcal N=\frac{N_c\tr_f(T^2)}{12\pi^2},\qquad
  \langle j_\mu j_\nu\rangle_c(Q)
   =\mathcal N(\delta_{\mu\nu}Q^2-Q_\mu Q_\nu)\Pi(Q^2),\qquad
  D(Q^2)=-\frac{\partial}{\partial\log Q^2}\Pi(Q^2),
\]
with tree normalization $D=R=1$ after dropping contact conventions.  For a
static real flavour source $h(\mathbf x_\perp)=g\sum_{p\in\Lambda}
\delta^{(2)}(\mathbf x_\perp-Lp)$ on a planar Bravais lattice $\Lambda$ of
unit cell area (with $L$ the square root of the cell area), let $G(r)$ be the
mixed second derivative of $\log Z[h]$ with respect to two unit straight-line
sources divided by Euclidean time and line length, and put
$P(r)=-G(r)/\mathcal N$.  Then the inter-wire vacuum-energy interaction per
unit length is
\begin{equation}\label{supp:eq_aw2_energy}
  \mathscr E_\Lambda(L)=\frac{g^2\mathcal N}{2}
    \sum_{p\ne0}P(L|p|),\qquad
  G(r)=\mathcal N\int\frac{\dd^2q}{(2\pi)^2}\,
    e^{iq\cdot r}q^2\Pi(q^2).
\end{equation}
The same-wire self-energy is removed before the limit is taken.

\begin{theorem}[Positive spectral convolution; \textsf{AW2}]\label{supp:thm_aw2}
Assume the vacuum spectral representation with a nonnegative spectral measure
$\dd\rho(s)$ supported on $s\ge0$, with no atom at $s=0$ and
$\int(1+s)^{-2}\dd\rho(s)<\infty$.  For any subtraction scale $b>0$,
\[
  \Pi(y)-\Pi(b)
    =\int\left(\frac1{s+y}-\frac1{s+b}\right)\dd\rho(s),\qquad
  D(y)=y\int\frac{\dd\rho(s)}{(s+y)^2} .
\]
Then, with
\[
  P(r)=\frac1{2\pi}\int_0^\infty s\,K_0(\sqrt s\,r)\,\dd\rho(s),
  \qquad r>0,
\]
the inter-wire response $P(r)$ is strictly positive for a nonzero spectral
measure, so like-sign real sources repel.  Moreover, for the free massless
fermion with $R=1$ one has $P_0(r)=4/(\pi r^4)$ and
\begin{equation}\label{supp:eq_aw2_tree}
  \mathscr E_{\Lambda,0}
   =\frac{2g^2\mathcal N}{\pi L^4}E_\Lambda(2),
  \qquad
  E_\Lambda(s)=\sum_{p\ne0}|p|^{-2s}.
\end{equation}
\end{theorem}

\begin{proof}
Truncate the spectral integral, use $q^2/(s+q^2)=1-s/(s+q^2)$ and the
two-dimensional Yukawa kernel.  The Fourier transform of
$(s+q^2)^{-1}$ is $(2\pi)^{-1}K_0(\sqrt s\,r)$, hence the subtracted
expression converges to
$P(r)=(2\pi)^{-1}\int_0^\infty sK_0(\sqrt s\,r)\dd\rho(s)$.  Since $K_0>0$
and $s$, $r$ are positive, $P(r)>0$ whenever $\rho\ne0$.  The function
$P(r)$ is completely monotone in $r^2$ because $K_0(\sqrt s\,r)$ is the
positive heat-kernel integral of $e^{-u r^2}$.

Set
\[
  S_\Lambda(x)=\sum_{p\ne0}K_0(\sqrt x\,|p|).
\]
Lattice counting gives $S_\Lambda(x)=O(x^{-1})$ as $x\downarrow0$, while
$S_\Lambda(x)$ decays exponentially at infinity.  Therefore
$\int sS_\Lambda(sL^2)\dd\rho(s)$ is finite and the inter-wire sum
interchanges with the spectral integral; the thin-source limit is controlled
uniformly by the same estimate.  For the free-field check, choose Hermitian
Euclidean gamma matrices and the massless propagator
$\gamma\cdot X/(2\pi^2|X|^4)$.  Wick contraction gives
\[
  \langle j_4(X)j_4(0)\rangle
   =\frac{N_c\tr_f(T^2)}{\pi^4}
     \frac{\tau^2-z^2-r^2}{(\tau^2+z^2+r^2)^4}.
\]
Integrating over $(\tau,z)$ cancels the first two numerator terms and leaves
$-N_c\tr_f(T^2)/(3\pi^3r^4)$.  Comparing with $R=1$ in the spectral formula
gives $P_0(r)=4/(\pi r^4)$, and summing over $p\ne0$ in
\eqref{supp:eq_aw2_energy} yields \eqref{supp:eq_aw2_tree}.
\end{proof}

\begin{remark}[Scope of the positivity statement]\label{supp:rem_aw2_scope}
The conclusion is a linear reading constructed from a complete nonnegative
vacuum spectrum (or an already separated flavour spectrum); it does not
assert that such sharp flavour potentials are experimentally available, nor
does it apply to a physical electromagnetic spectrum with different flavour
weights, masses, or singlet components without separate specification.  The
spectral positivity of massless QCD is used here as a physical hypothesis:
finite-order perturbation theory, single-flavour coefficients, and general
complex Borel resummations do not guarantee nonnegativity.  Finite width,
finite length, finite density, strong sources, and higher multi-line
responses are outside the scope of this statement.
\end{remark}

\subsection{Power exchange, the zero mode at $u=1$, and theta-shape bounds (AW3--AW4)}\label{supp:subsec_aw3_aw4}

For $D=(Q^2/\mu^2)^{-u}$, take
$\Pi=(Q^2/\mu^2)^{-u}/u$ plus an arbitrary constant; at $u=0$ the $1/u$
contact term is removed first.  For $-1<\Re u<1$, the subtracted spectral
density is
\[
  R(s)=\left(\frac{s}{\mu^2}\right)^{-u}\frac{\sin(\pi u)}{\pi u}.
\]
Substituting into the AW2 convolution and using
$\int_0^\infty t^{3-2u}K_0(t)\,\dd t=2^{2-2u}\Gamma(2-u)^2$ gives
\begin{equation}\label{supp:eq_aw3_g}
  \frac{G_u(r)}{\mathcal N}
   =\frac{4^{1-u}\mu^{2u}\Gamma(2-u)}{\pi u\,\Gamma(u-1)}\,
     r^{2u-4},
\end{equation}
and hence the exact identity
\begin{equation}\label{supp:eq_aw3_ratio}
  \frac{\mathscr E_{\Lambda,u}}{\mathscr E_{\Lambda,0}}
   =(\mu^2L^2)^uT_\Lambda(u),\qquad
  T_\Lambda(u)=4^{-u}(1-u)\frac{\Gamma(2-u)}{\Gamma(1+u)}
    \frac{E_\Lambda(2-u)}{E_\Lambda(2)} .
\end{equation}
A direct Schwinger Gaussian representation of $q^2\Pi$ and the lattice sum
do not share a common absolute-convergence strip; the subtraction above is
performed inside the common strip, so no formal interchange is required.
Equivalently, compute the Riesz transform of $\Pi$ first for $0<\Re u<1$
and then apply $-\Delta_\perp$ for $r>0$.  This also justifies exchanging
the lattice sum with arbitrarily many derivatives at the origin and with
insertions of coordinate logarithms.  Term-by-term lattice perturbation
theory alone does not control long-distance nonperturbative errors.

\begin{lemma}[Zero-mode caveat at $u=1$]\label{supp:lem_aw3_u1}
At fixed separation, $q^2\Pi=\mu^2$ is a pure contact term and the direct
inter-wire value vanishes.  For unit cell area,
$\operatorname{Res}_{s=1}E_\Lambda=\pi$, and taking the limit from the
convergent side of the lattice sum gives
\[
  \lim_{u\to1^-}\sum_{p\ne0}G_u(L|p|)
   =-\frac{\mathcal N\mu^2}{L^2}.
\]
The difference from the direct contact value is caused by
non-uniform convergence at infinite separation, equivalently by fixing
different zero-mode prescriptions.  The spectral test may use
$\dd\rho=\mu^2\delta_\epsilon(\dd s)$ and let $\epsilon\downarrow0$ after
summation: since $xS_\Lambda(x)\to2\pi$, the same finite term results.
Inserting a zero-mass atom into the AW2 convolution before summation gives
zero at every discrete separation, which is why such atoms were excluded
from the positive spectral statement.
\end{lemma}

\begin{proof}
The insertion $\dd\rho=\mu^2\delta_\epsilon$ in the convolution gives, after
summation,
$\mu^2S_\Lambda(\epsilon L^2)/(2\pi)=\mu^2\cdot
2\pi/(\epsilon L^2)\cdot(2\pi)^{-1}$ together with the regular part;
equivalently, from the convergent side $u\to1^-$, the pole of
$\Gamma(u-1)$ in \eqref{supp:eq_aw3_g} is multiplied by the lattice sum
whose residue is $\pi$, producing $-\mathcal N\mu^2/L^2$.  The two
prescriptions differ by the non-uniform $r\to\infty$ limit.  If the zero
mode is removed before summation, every term vanishes.
\end{proof}

For the final bound, let $\triangle$ denote the triangular lattice of the
same area and write $\Delta=\Lambda-\triangle$ for the difference of raw
shape sums, without dividing each lattice by its tree energy.  Let
$\Lambda^*=\{v:v\cdot p\in\Z\ \forall p\in\Lambda\}$.  By the heat kernel
and Poisson summation,
\begin{equation}\label{supp:eq_aw4_theta}
  \Delta S(x)=\frac12\int_0^\infty e^{-xt}
   \left[\Delta\sum_{p\in\Lambda}e^{-|p|^2/(4t)}\right]\frac{\dd t}{t}
  =2\pi\int_0^\infty e^{-xt}
   \left[\Delta\sum_{v\in\Lambda^*}e^{-4\pi^2t|v|^2}\right]\dd t .
\end{equation}
The first representation controls $t\downarrow0$ and the second controls
$t\to\infty$; both endpoints decay exponentially.  Montgomery's
two-dimensional theta minimality makes the bracket nonnegative, and strictly
positive unless the lattices are congruent.  Consequently the raw difference
$\mathscr E_\Lambda-\mathscr E_\triangle$ is completely monotone for
$L^2>0$; for the same positive spectrum even every alternating scale
derivative attains its minimum on the triangular lattice.  This compares
Bravais arrays only and is not asserted for arbitrary point configurations.

\begin{theorem}[Theta-shape alternating bounds; \textsf{AW4}]\label{supp:thm_aw4}
For every integer $n\ge1$ and $x\ge0$,
\begin{equation}\label{supp:eq_aw4_bounds}
  0\le(-1)^n\left(\Delta S(x)-\sum_{j=0}^{n-1}(-x)^jc_j\right)
    \le c_nx^n ,
\end{equation}
where
\[
  c_0=\frac12\Delta E'(0),\qquad
  c_j=\frac{2\pi\,\Delta E_{\Lambda^*}(j+1)}{(4\pi^2)^{j+1}}
    \quad(j\ge1),
\]
and $\Delta E_{\Lambda^*}$ is the difference of the two dual-lattice
Epstein zeta functions.  Consequently, if an unknown positive spectrum is
supported in $0<s<B$ with moments $m_j=\int_{(0,B)}s^j\dd\rho(s)$, then its
contribution to the shape difference, divided by
$g^2\mathcal N/(4\pi)$, lies in
\[
  \left[\max(0,c_0m_1-c_1L^2m_2),\;c_0m_1\right],
\]
and the general approximation by
$\sum_{j<n}(-L^2)^jc_jm_{j+1}$ has the sign and error bound
$c_nL^{2n}m_{n+1}$ supplied by \eqref{supp:eq_aw4_bounds}.
\end{theorem}

\begin{proof}
Insert the finite-order real remainder of $e^{-xt}$ into
\eqref{supp:eq_aw4_theta}.  For $j\ge1$ the dual-lattice series can be
integrated term by term absolutely.  For $j=0$, set $q=1/(4t)$ in the first
representation and use the Mellin relation
$\Gamma(z)\Delta E(z)=\int_0^\infty q^{z-1}\Delta\sum_pe^{-q|p|^2}\dd q$
to continue to $z=0$, which gives $c_0=\frac12\Delta E'(0)$.  The signs
follow from the positivity of the theta bracket.  For a positive spectrum
supported in $(0,B)$, multiply by $sK_0$ and integrate; the total shape
difference contains the uncancelled sum $2\pi m_0/L^2$, while the subtracted
combination cancels $m_0$ and leaves the alternating moment expansion with
the stated truncation bound.  Comparing a true spectrum with a perturbative
model requires the total-variation bound instead of positivity when the
difference spectrum is signed.
\end{proof}

\subsection{Exact perturbative response identity (AQ1) and unconditional ring equalities}\label{supp:subsec_aq1}

We now pass from the physical normalization of \textsf{AW} to the normalized
array response.  Define
\[
  E_\Lambda=\frac{\pi L^4}{2g_{\mathrm{src}}^2\mathcal N}
            \mathscr E_\Lambda,\qquad
  Z_\Lambda(s)=\sum_{v\ne0}|v|^{-2s},\qquad
  R_\Lambda=\frac{E_\Lambda}{Z_\Lambda(2)},
\]
so that $E_\Lambda^{(0)}=Z_\Lambda(2)$ and $R_\Lambda^{(0)}=1$.  For QCD
itself there is no compactification; $R$ denotes the normalized line-energy
response.  Set
\[
  a=\frac{\alpha_s^{\overline{\rm MS}}(\mu^2)}{\pi},\qquad
  \beta(a)=\frac{\dd a}{\dd\log\mu^2}
    =-\sum_{j\ge0}\beta_ja^{j+2},\qquad
  \mathcal A=-\beta(a)\partial_a,\qquad
  X=\frac{\mu^2L^2}{4}.
\]
Let $D=1+\sum_{n\ge1}d_na^n$ be the massless non-singlet Euclidean Adler
function with $d_1=3C_F/4$.

\begin{theorem}[Exact static-wire response identity; \textsf{AQ1}]\label{supp:thm_aq1}
In the ring of perturbative series renormalized order by order,
\begin{equation}\label{supp:eq_aq1}
  E_\Lambda=\mathcal K_\Lambda(\mathcal A)D,\qquad
  \mathcal K_\Lambda(u)
   =X^u(1-u)^2\frac{\Gamma(1-u)}{\Gamma(1+u)}Z_\Lambda(2-u)
   =-\frac{X^u\pi^{3-2u}}{u}Z_\Lambda(u-1).
\end{equation}
Writing $K_\Lambda=\mathcal K_\Lambda/Z_\Lambda(2)$, the identity holds for
the normalized response $R_\Lambda=K_\Lambda(\mathcal A)D$, with all
combinations renormalized after summation.  The only possible pole of
$\mathcal K_\Lambda$ occurring in the combination is at $u=2$; nontrivial
ideal-class character combinations cancel that pole.
\end{theorem}

\begin{proof}
For $D=(q^2/\mu^2)^{-u}$ take first $\Pi=D/u$: adding a constant changes
only the same-wire contact term.  The two-dimensional Fourier transform of
$-4^{1-u}\mu^{2u}\Gamma(2-u)r^{2u-4}/(\pi u\Gamma(u-1))$ is obtained for
$r>0$, with the sign fixed by the vacuum-energy convention, and reproduces
the AW spectral check.  Multiplying back the scale and using the Gamma
recurrence
\[
  (1-u)\frac{\Gamma(1-u)}{\Gamma(1+u)}
   =\frac{\Gamma(2-u)}{\Gamma(1+u)}
\]
gives the first equality in \eqref{supp:eq_aq1}.  At every perturbative
order there are only finitely many logarithms, and at $u=0$ the lattice
sum and all finite derivatives converge absolutely because
$r^{-4}\log^k r$ is summable on a two-dimensional lattice at infinity.
The renormalization-group substitution $u\to\mathcal A$ is therefore
term-by-term.  Renormalization counterterms are already contained in $D$
and $\beta$; local source polynomials are removed by the inter-wire
condition.  The Epstein functional equation for a unit-area
two-dimensional lattice, whose dual is the original lattice rotated by
ninety degrees, gives the second equality, with $Z_\Lambda(-1)=0$ cancelling
the denominator at $u=0$.  At $u=1$ one must analytically continue the
already-summed kernel; the contact zero value of a single line cannot be
summed directly.  This proves \eqref{supp:eq_aq1}.
\end{proof}

\begin{remark}[Limits of the response identity]\label{supp:rem_aq1_scope}
Identity \eqref{supp:eq_aq1} does not require a prescription for the
running coupling across a Landau pole: Borel analytic continuation concerns
the generating functions of these finite-order coefficients.  Low-energy
spectra, nonperturbative corrections, and finite-array errors require
separate estimates.  In particular, the array pole at $u=2$ arises from
summing over arbitrarily distant line pairs; the corresponding single-pair
OPE term of the same dimension is often not summable over the lattice.
This additional pole must not be interpreted as a new local operator.
\end{remark}

We next record the unconditional content of \textsf{AQ}~Section~4.  Put
\[
  b=-\frac{T_Fn_f}{3},\qquad z=ba,
\]
and extract from $a^n$ the columns carrying $b^{n-1}$ and $b^{n-2}$, denoted
$F_{e,n}$ and $H_{e,n}$.  Following the bare-graph and mother-graph
counterterm count, decompose
\[
  H_{e,n}=C_FC_AH^{\mathrm A}_{e,n}+C_F^2H^{\mathrm F}_{e,n}.
\]
Here $e$ labels a fixed lattice channel, $r_{e,n}=[a^n]R_e$, and
$k_{e,n}$ are the coefficients of the kernel expansion
$K_e(u)=1+\sum_{j\ge1}k_{e,j}u^j$.  Let $\mathcal P$ denote the field of
fractions of ordinary Kontsevich--Zagier periods over algebraic numbers.

\begin{theorem}[Unconditional field equalities; \textsf{AQ} Section 4]\label{supp:thm_ring_equalities}
Fix a common array and let $n$ range from $2$ to $N$.  Then the fields
generated row by row are unconditionally equal:
\begin{equation}\label{supp:eq_ring_equalities}
  \mathcal P(r_{e,n})=\mathcal P(k_{e,n-1})
    =\mathcal P(F_{e,n})=\mathcal P(H_{e,n})
    =\mathcal P(H^{\mathrm A}_{e,n})
    =\mathcal P(H^{\mathrm F}_{e,n+1}).
\end{equation}
Here $r$ is evaluated at the full-flavour value with fixed
$\beta_0\ne0$, and $H$ in the fundamental representation of
$SU(N_c\ge2)$.  In particular the subsequent conditional rank statement
applies separately to the complete next-to-leading flavour column and to
the entire non-Abelian colour column; combining these distinct columns
introduces no additional transcendentality, since their relations are
obtained by reducing each to the same $k$ column and subtracting.
\end{theorem}

\begin{proof}
With $z=ba$ and $A=z^2\partial_z$, expand $\mathcal A$ as
\[
  \mathcal A=A+b^{-1}\sum_{l\ge0}c_lz^lA+\cdots ,
  \qquad c_0=\frac{11C_A}{12},\qquad
  c_1=\frac{5C_A+3C_F}{4}.
\]
At order $a^n$, the top $k$-coordinate is $k_{e,n-1}$.  The slope of the
$F$-row is $(n-1)!d_1$, and the slope of the $H$-row is
$(n-1)!(n-1)c_0d_1$, which lies entirely in the $C_FC_A$ colour column.
Hence the triangular solution is invertible in every case, and all
unspecified higher-loop Euclidean coefficients enter only through lower
coordinates in $\mathcal P$.

For the $C_F^2$ column the top $k$-coordinate shifts down by one.  Put
$j=n-1\ge1$; the slope of $H^{\mathrm F}_{e,j+2}$ at $k_{e,j}$ is exactly
\[
  (j+1)!\left[-\frac{3}{32}
    +\frac{9}{16}\left(\mathsf H_{j+1}-1\right)\right]>0,
  \qquad
  \mathsf H_l=\sum_{s=1}^l\frac1s .
\]
The first term comes from the standard
$d_2|_{C_F^2}=-3C_F^2/32$.  The remaining terms arise only when one of
the $j$ applications of $A$ is replaced by $c_1zA$ acting on $d_1z$.  With
$i$ previous applications of $A$, the multiplier is
$(i+1)!(j+1)!/(i+2)!$ for $0\le i<j$; multiplying by $d_1c_1$ and
summing the $C_F^2$ part yields the displayed formula.  The last column is
therefore invertible as well.  The conserved vector current and physical
counterterms are already contained in these identities.  Chaining the
successive triangular reductions gives \eqref{supp:eq_ring_equalities}.
\end{proof}

\begin{remark}[Conditional AA-X rank statement, not promoted]\label{supp:rem_aq2_conditional}
The additional statement \textsf{AQ2} is conditional on the external
AA-X arithmetic-independence hypothesis and is not asserted or used in this
supplement.  Its exact content is as follows: if the Artin simple labels
$J_{U,m,k}$ are jointly algebraically independent over
$M(\gamma_E,\log\pi)$ on the common arithmetic tower assumed in AA-X, then
the alternating sums of the logarithmic kernel coefficients $\ell_{e,j}$
vanish for every even-cycle pair and every $j$, and these linear forms,
pulled back by the invertible triangular coordinates of \textsf{AQ},
generate the entire polynomial relation ideal of
$\{r_{e,n}:2\le n\le N\}$ over $\mathcal P$.  Under that hypothesis one
would obtain
\[
  \operatorname{tr.deg}_{\mathcal P}
    \mathcal P(r_{e,n})=(N-1)(h+V-c).
\]
No proof of the AA-X hypothesis is supplied here, and no rank or
transcendence-degree conclusion is drawn in the unconditional part of this
monograph.
\end{remark}

\section{Boundary Reduction I: The Four-Dimensional Angle Kernel (B2)}\label{supp:sec_b2}

Let $H$ be an $L$-loop massless four-valent one-particle-irreducible scalar
graph with no two-point insertions; arbitrary nested, disjoint, and
overlapping logarithmic subdivergences are allowed.  Edges carry unit power,
vertices are removed, and symmetry factors are included.  Let $P_*$ be the
safe injection of \textsf{B1} with Euclidean $p_*^2=1$, all momenta measured
in units of $\mu$.  Let $P$ be a general conserved Euclidean external flow;
after merging external legs at the same vertex, the remaining flows are
required to have rank equal to the number of vertices carrying external flow
minus one, at most three.  Marked vertices with zero net flow may be dropped;
the two safe ends are required to carry nonzero net flow.  The remaining
kinematics is obtained by analytic continuation preserving the same
prescription.

\begin{theorem}[Complete finite part from boundary data; \textsf{B2}]\label{supp:thm_b2}
The full renormalized finite part $R_H(P)$ is recoverable from the following
data:
\begin{enumerate}
  \item the single value $R_H(P_*)$, which may be further eliminated on the
    graph by \textsf{B1};
  \item the finite-depth Laurent data of strictly smaller graphs, allowing
    analytic edge powers and necessary local counterterms;
  \item one shape integral in strictly four dimensions with $L-1$ free
    position vectors, carrying an explicit one-dimensional angular average
    kernel that vanishes at the reference momentum.
\end{enumerate}
Consequently, if only the counterterms of contracted graphs, all kinematic
differences, and the scale response are given, with an overall finite contact
term allowed to vary, then one real boundary datum is both sufficient and
necessary.  A constant shift preserves all these readings; fixing $\MS$
determines the term, and \textsf{B1} decides when it can be found without a
same-size integral.
\end{theorem}

\subsection{Dimensional-regularization difference in strictly four dimensions}\label{supp:subsec_b2_dimshift}

Keep the same per-loop factor $e^{\gamma_E\epsilon}$.  First take independent
momentum-line powers $\nu_i$, and set $b=\sum_i\nu_i-Ld$.  The standard
parametric formula gives the bare difference
\begin{equation}\label{supp:eq_b2_bare}
  \Delta T=\frac{e^{L\gamma_E\epsilon}\Gamma(b)}
    {\prod_i\Gamma(\nu_i)}
  \int\Omega\,\prod_i a_i^{\nu_i}\Psi^{-d}
    \left[Q_P^{-b}-Q_{P_*}^{-b}\right].
\end{equation}
Here $\Omega$ is the logarithmic projective measure and $Q$ is the massless
second Symanzik polynomial divided by the first.  The bracket cancels the
polar part at $b=0$ pointwise.  The true $D$-path is
$d=2-\epsilon$, $\nu_i=1$; the auxiliary path is $d=2$,
$\nu_i=1+\epsilon/2$.  Both have $b=L\epsilon$.

Near the joint parametric origin, every remaining polar face of
\eqref{supp:eq_b2_bare} comes from a proper compact set $F$ satisfying
$\lambda_F=\nu(F)-dh(F)=0$.  Indeed, in a sorted sector the first Symanzik
polynomial factors out the lowest power of each prefix and leaves a positive
constant term.  The lowest degree of an external-charge two-forest is
determined at general $P$ by the first prefix connected across all charged
vertices, because each proper subcharge is nonzero; for $P_*$ one only needs
the first prefix connecting the two safe ends.  A proper prefix carrying an
extra power of $Q$ has strictly positive margin.  When the Taylor leading
term is subtracted on compact prefixes, the leading term of $Q$ is the $Q$
of the contracted graph, and the first Symanzik factor splits across the cut.
Thus every prefix has at most a simple pole, with residue along a generic
point of a single face equal to the projective period of $F$ times the
corresponding \eqref{supp:eq_b2_bare} of the quotient graph, with the same
edgewise Gamma normalization.  If $F$ splits into decoupled loop blocks, a
general face residue may vanish; separating the relative scales of the blocks
accounts for this.  Dimensions, Euler factors, and line powers are expanded
together along each path.

On both paths every $\lambda_F=\epsilon h(F)>0$ for small positive
$\epsilon$.  Using the straight-line partial-fraction method of \textsf{B1}
(3), project face by face along a generic independent line-power direction
and extract the zero order in $\epsilon$.  The holomorphic constants along
the two paths coincide, hence
\begin{equation}\label{supp:eq_b2_dimshift}
  [\epsilon^0](\Delta T_D-\Delta T_{4,\mathrm{an}})
   =[\epsilon^0](\Pi_D-\Pi_{4,\mathrm{an}}),
\end{equation}
where $\Pi$ is the sum of directed polar parts of residues of the small
graphs.  Concretely, in a generic direction set the projection parameter to
$\lambda_F=0$ and divide by the original $\lambda_F$; the comparison is made
only after the direction is fixed.  The right-hand side does not require the
full graph integral; in particular it vanishes for a primitive $H$.  For a
subdivided graph, dropping \eqref{supp:eq_b2_dimshift} and working directly
in four dimensions can give a wrong finite part.

\subsection{The four-dimensional angular kernel}\label{supp:subsec_b2_kernel}

Set $y_a=0$ and $y_b=(1,0,0,0)$, and identify $\R^4$ with the real
quaternions with standard basis $u_0,\ldots,u_3$ and Euclidean inner product.
For each $y$ form the real matrix
\begin{equation}\label{supp:eq_b2_matrix}
  M_{rs}=\sum_i p_i\cdot (u_ry_i\bar u_s),\qquad
  G=M^{\mathsf T}M,\qquad
  A_z(G)=\mathbb E_{v\in S^3}(v^{\mathsf T}Gv)^{-z}.
\end{equation}
Independent uniform unit quaternions on the two sides give Haar rotations of
$SO(4)$.  Averaging over the first sphere reduces to projecting a fixed
vector, so after a Mellin transform only the second-sphere average $A_z$ is
needed.  Explicitly,
\begin{equation}\label{supp:eq_b2_Az}
  A_z(G)=\frac{1}{\Gamma(z)\Gamma(2-z)}
    \int_0^\infty\frac{t^{z-1}\,\dd t}{\sqrt{\det(I+tG)}} .
\end{equation}
This follows directly from separating a four-dimensional unit Gaussian into
radial Gamma factors.  At a generic point $0<\Re z<1/2$ suffices.  The
reference $P_*$ gives $G=I$.  For arbitrary rank, both endpoints of the
$t$-integral may be subtracted locally term by term; after subtracting $I$
this is especially simple.

Let
\[
  C=e^{L\gamma_E\epsilon}
    \left(\frac{\Gamma(1-\epsilon/2)}
               {\Gamma(1+\epsilon/2)}\right)^{2L}.
\]
Then the exact bare four-dimensional difference is
\begin{equation}\label{supp:eq_b2_exact}
  \Delta T_{4,\mathrm{an}}
   =C\int\prod_{i\ne a,b}\frac{\dd^4y_i}{\pi^2}
      \prod_{ij\in E(H)}|y_i-y_j|^{-2+\epsilon}\,
      \frac{\Gamma(L\epsilon)}{\Gamma(2-L\epsilon)}
      \bigl(A_{L\epsilon}(G)-1\bigr).
\end{equation}
Here external flows at every vertex have been merged, and $a,b$ are excluded
from the integration while all remaining vertices are included.  First
perform a line-by-line Fourier transform with origin at $a$.  Using the
vector length $r$ at $b$ as total scale, the Jacobian and all edge weights
give $(r^2)^{L\epsilon}\,\dd r^2/r^2$ and a normalized rotation average.
For fixed $v$, averaging over the rotation of the other sphere is equivalent
to a single external momentum of norm $\|Mv\|$, so the remaining Mellin
integral is the ordinary four-dimensional Fourier coefficient
$\Gamma(L\epsilon)/\Gamma(2-L\epsilon)$ times $\|Mv\|^{-2L\epsilon}$,
yielding \eqref{supp:eq_b2_exact}.  In a small positive real part of the
exponent one may insert a radial Gaussian cutoff or average angles first;
the Bessel decay of the spherical average makes the radial integral
convergent.  For a shape integral the unweighted positive measure is finite
in this strip, which follows directly by integrating the Schwinger
admittance radially at a single safe injection.  When $M$ has full rank,
$\|M\|_F^2=4\|\sum_ip_iy_i^{\mathsf T}\|_F^2$ has a positive lower bound
because $y_b$ is fixed and the remaining independent momenta cannot cancel
the orthogonal-complement projection of $p_b$.  The largest singular value
therefore has a positive lower bound, and the $-2\Re z$ moment of a
one-dimensional projection on the sphere gives a uniform upper bound.  This
also supplies the domination needed to interchange integrals.  Meromorphic
continuation of \eqref{supp:eq_b2_bare} then defines all coefficients.

For the original graph the finite part has the particularly short
representation
\begin{equation}\label{supp:eq_b2_primitive}
  R_H(P)=R_H(P_*)+\int\prod_{i\ne a,b}\frac{\dd^4y_i}{\pi^2}
    \prod_{ij}|y_i-y_j|^{-2}
    \int_0^\infty\left(
      \frac{1}{\sqrt{\det(I+tG)}}-\frac{1}{(1+t)^2}\right)
      \frac{\dd t}{t}.
\end{equation}
The inner kernel is $-\mathbb E\log(v^{\mathsf T}Gv)$.  The logarithmic
growth is controlled by the strict margin of the position powers.  A
single-scale dilation $\rho$ changes it by $-\log\rho^2$, which checks the
sign.  A general subdivided graph first requires the meromorphic Laurent
expansion of \eqref{supp:eq_b2_exact}; all powers cannot be set to one in
advance.

\begin{proof}[Proof of Theorem~\ref{supp:thm_b2}]
Use $\Delta T=T(P)-T(P_*)$.  All total counterterms cancel in the
difference, and assembling the dimensional-shift identity
\eqref{supp:eq_b2_dimshift} with the shape integral
\eqref{supp:eq_b2_exact} yields
\begin{equation}\label{supp:eq_b2_assembly}
  R_H(P)=R_H(P_*)+\left[\epsilon^0\right]\left(
    \Delta T_{4,\mathrm{an}}+\Pi_D-\Pi_{4,\mathrm{an}}
    +\sum_{\varnothing\ne F\ \mathrm{proper}}
      X_F\,\Delta T_{H/F,D}\right).
\end{equation}
The final sum runs over the usual families of mutually disjoint
counterterms; nested ones are already included in the coefficients $X_F$.
Simultaneously open channels at $P$ are fixed by the Feynman boundary value
of the same Euclidean function.  This expresses $R_H(P)$ in terms of the
single reference value $R_H(P_*)$, strictly smaller graph data, and one
shape integral with the explicit kernel of
\eqref{supp:eq_b2_exact}, proving the sufficient direction.  Conversely, a
constant local contact shift changes $R_H(P_*)$ while leaving all differences
and contracted-graph data unchanged, so one real boundary datum is also
necessary.  The uniqueness of its $\MS$ value is the usual renormalization
prescription.
\end{proof}

\begin{remark}[Verification with a subdivergent three-point graph]\label{supp:rem_b2_check}
Take three vertices $a,b,c$, with $ab$ and $ac$ single edges and $bc$ a
double edge.  External flows are $P,Q,-P-Q$ with $P^2=1$ and reference
$Q=0$.  Integrating the $bc$ bubble first, set
\[
  \mathcal G(A,B)
   =\frac{e^{\gamma_E\epsilon}\Gamma(A+B-d)\Gamma(d-A)\Gamma(d-B)}
     {\Gamma(A)\Gamma(B)\Gamma(2d-A-B)} .
\]
The subtracted finite part at the reference is
$[\epsilon^0]\mathcal G(1,1)[\mathcal G(1+\epsilon,1)-1/\epsilon]=11/2$.
The remaining bubble after contracting $bc$ has unchanged external flow, and
the polar-face residue difference vanishes for all powers.  Taking
$y_c=1$, $y_b=1+x$, the zero order of \eqref{supp:eq_b2_exact} needs only
the four-dimensional kernel and $1/(|1+x|^2|x|^4)$.  Writing
$q=|Q|$, $c_0=P\cdot Q/q$, $r=|x|$, $t=x\cdot 1/r$, the quaternion matrix
has two pairs of repeated eigenvalues
\[
  1+q^2r^2-2qrtc_0\pm2qr\sqrt{(1-t^2)(1-c_0^2)} .
\]
On the two coordinate pairs the spherical weights are uniformly distributed
on the unit interval, so the integrals can be evaluated successively.
Independently, integrating the inner bubble first produces
$-\log[((k+Q)^2/k^2)]$ times $1/[k^2(k-P)^2]$ in the difference, which is
absolutely integrable at infinity.  Merging the two outer-bubble lines with
one parameter $x$ and differentiating the propagator power in the logarithm
by momentum translation gives
\[
  R=\frac{11}{2}+\int_0^1\left[
    h\!\left(\frac{x}{1-x}\right)
    -h\!\left(\frac{|xP+Q|^2}{x(1-x)}\right)\right]\dd x,
\]
where
\[
  h(t)=\int_0^1\frac{1-u}{u}\log(1+tu)\,\dd u
      =-\operatorname{Li}_2(-t)-(1+t^{-1})\log(1+t)+1 .
\]
At the symmetric point $q=1$, $c_0=-1/2$, this reduces further to
\[
  R=\frac{11}{2}-\frac{2}{\sqrt3}\operatorname{Cl}_2(\pi/3),
\]
in agreement with the direct angular evaluation.
\end{remark}

\section{Boundary Reduction II: Absorptive Reconstruction (BD1--BD4)}\label{supp:sec_bd}

Let $H$ be a connected logarithmic graph with positive integer edge powers,
loop number $q=h(H)>0$, and
\[
  d(A)=\nu(A)-2h(A)\ge0,\qquad d(E)=0,
\]
allowing unbounded loop number and arbitrarily deep nested or overlapping
subdivergences.  Use pure $\MS$ in $D=4-2\epsilon$ with per-loop measure
$(\mu_R^2)^\epsilon\,\dd^{4-2\epsilon}k/\pi^{2-\epsilon}$.  Every edge
squared mass $a_e\ge0$ is fixed, including the possibility that all or some
vanish.  Fix conserved real time-like vertex charges $r$ and conserved
three-dimensional space charges $\mathbf p$, and scan only along the energy
line
\[
  p_v(z)=(\sqrt z\,r_v,\ \mathbf p_v).
\]
Here $z=-1$ is the Euclidean four-momentum $(r,\mathbf p)$ and
$z=x+i0$, $x>0$, is the lower-side Minkowski denominator; $z$ is
dimensionless and $r$ carries the unit.  The spectrum considered below is
the total discontinuity of the complete graph and counterterms along this
direction, allowing several channels to open simultaneously; it is not
replaced by a single maximal cut.

\begin{definition}[Topology and charge condition BD]\label{supp:def_bd_cond}
After contracting every proper compact set $I\subsetneq E$, the pushforward
of the time-like charge $r$ is not identically zero, including for
$I=\varnothing$.  Equivalently, it suffices to test the ideals in the
lattice of compact sets immediately below the whole graph, namely deleting
one maximal block at a time.  If a proper compact set already makes the
charge vanish, any larger contraction does too, so the test uses at most
$s$ ideals where $s$ is the number of blocks.
\end{definition}

For any unit-power, four-valent graph with four external legs satisfying the
logarithmic counting above, condition BD holds automatically whenever the
time-like charge sum of every nonempty proper subset of external legs is
nonzero.  Indeed, every connected compact component has $e=2v-2$, leaving
four half-edge slots; if it carries all four external legs it has no slot
left to connect to the remaining edges, contradicting proper contraction.
A single ordinary rotation chooses such a time axis whenever every nonempty
proper subset has nonzero Euclidean vector sum, without changing the target
Euclidean value.  This covers massless nonexceptional $\phi^4$ four-point
graphs (including nonprimitive ones) subject to the absence of UV power
subdivergences.

Let
\[
  F_j(z)=[\epsilon^j]R_H(z),\qquad
  \rho_j(x)=\frac{F_j(x+i0)-F_j(x-i0)}{2\pi i},\qquad j\ge0 .
\]
Spectra and boundary values may initially be locally integrable
distributions.  Define the reference polynomial $P_j(t)$ as the order-$j$
$\MS$ value of the same graph in the massless, zero-space-charge,
Euclidean-time-charge-$r$ configuration with common squared-mass multiplier
$e^{-t}$.  Its coefficients are real and its degree is at most $s+j$.  Put
\[
  D_j(t)=\pi^{-1}\Im P_j(t+i\pi).
\]
The following asymptotic law is part of the statement and is proved below:
for every fixed $j$,
\begin{equation}\label{supp:eq_bd1_asympt}
  \int_0^\infty(1+x)^{-1+1/4}
    \left|\rho_j(x)-D_j(-\log x)\right|\dd x<\infty .
\end{equation}
Thus $D_j$ is the unique high-energy logarithmic polynomial identifiable
from the fixed-mass spectrum of the same graph; its degree is at most
$s+j-1$.

\begin{theorem}[Dispersion representation of the fixed-mass graph; \textsf{BD1}]\label{supp:thm_bd1}
Under condition \ref{supp:def_bd_cond}, for $z\notin[0,\infty)$ and
$\arg(-z)\in(-\pi,\pi)$,
\begin{equation}\label{supp:eq_bd1_rep}
  F_j(z)=P_j(-\log(-z))
    +\int_0^\infty\frac{\rho_j(x)-D_j(-\log x)}{x-z}\,\dd x .
\end{equation}
The integral on the right converges absolutely.  The physical boundary value
is obtained by the upper-side limit; for positive mass it is also given by
the principal-value real part plus $i\pi\rho_j$.  Without mass no ordinary
pointwise value is guaranteed at singular points.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{supp:thm_bd1}]
The proof is assembled in \textsf{P1--P5} below.
\end{proof}

From the spectrum of a single order one recovers the full momentum
dependence, for example
\[
  F_j(z)-F_j(z_0)
   =(z-z_0)\int_0^\infty\frac{\rho_j(x)}{(x-z)(x-z_0)}\,\dd x .
\]
It cannot identify a real constant: on polynomials,
\begin{equation}\label{supp:eq_bd1_operator}
  D_j=\frac{\sin(\pi\partial_t)}{\pi}P_j,\qquad
  P_j'=\frac{\pi\partial_t}{\sin(\pi\partial_t)}D_j,
\end{equation}
whose kernel consists only of constants.  Only the single number $P_j(0)$
is missing.

\subsection{An extra spectral moment (BD2)}\label{supp:subsec_bd2}

Let $p(I)=-\beta_{\varnothing I}$ be the negative of the weighted local
simple pole of \textsf{CM2}.  Denote by $P_{H/I,j}$ the reference graph of
the quotient, with the positive order of the empty graph set to zero.  Define
the linear functional
\begin{equation}\label{supp:eq_bd2_Lk}
  L_k(D)=\left.\partial_t^{k-1}
    \frac{\pi\partial_t}{\sin(\pi\partial_t)}D(t)\right|_{t=0}
   =(-1)^{k-1}\int_\R D(t)\kappa^{(k-1)}(t)\,\dd t,
  \qquad
  \kappa(t)=\frac{e^t}{(1+e^t)^2}.
\end{equation}
The equality follows from the Beta integral
$\int e^{ut}\kappa(t)\,\dd t=\Gamma(1+u)\Gamma(1-u)
=\pi u/\sin\pi u$ and integration by parts.  In particular $L_1$ is a
positive-weight average; in the $x$-variable,
$L_1(D)=\int_0^\infty D(-\log x)\,\dd x/(1+x)^2$.

\begin{theorem}[Single extra moment; \textsf{BD2}]\label{supp:thm_bd2}
Given the strictly smaller-graph data at positive orders, the finite-part
constant is exactly
\begin{equation}\label{supp:eq_bd2_P0}
  P_0(0)=\frac1q\left[
    L_1(D_1)-\sum_{\varnothing\ne I\subsetneq E\ \mathrm{tight}}
      p(I)P_{H/I,1}(0)\right].
\end{equation}
The same formula holds with $0,1$ replaced by $j,j+1$.  If the complete
four-dimensional spectrum and these lower-loop inputs are available, only
one additional number $L_1(D_1)$ is required, not an entire unknown
higher-order function.  For a primitive graph $D_1$ has degree one and
$L_1(D_1)=D_1(0)$, namely the order-one total cut at the massless collinear
reference divided by $\pi$.  More generally, knowing the right-hand
small-graph functions and one value of $D_{j+1}(t)$ at a single $t$ also
suffices via
\[
  D_{j+1}(t)=qP_j(0)+\frac1\pi\int_0^\pi\Re\left[
    q\,\widetilde P_j(t+iu)
    +\sum_{I\ne\varnothing}p(I)P_{H/I,j+1}(t+iu)\right]\dd u,
\]
where $\widetilde P_j=P_j-P_j(0)$ is known from
\eqref{supp:eq_bd1_operator}.
\end{theorem}

\begin{proof}
In the reference, $t$ is equivalent to an increment of $\log\mu_R^2$, so
the order-$(j+1)$ statement \textsf{CM2} is exactly
\eqref{supp:eq_bd2_P0} after applying $L_1$ (respectively $L_k$).  The
sum runs only over strictly smaller graphs and only over connected convex
intervals with nonzero coefficient.  The vertical-segment formula follows by
integrating the derivative of $P_j(t+iu)$ along the segment and using the
known values of $D_{j+1}$ on that segment.  Necessity of one finite datum:
in the reconstruction model using only the spectrum, scale equations, and
mass dimension, adding $\lambda\epsilon^j$ to the bare collinear reference
coefficient changes neither negative powers nor local $\MS$ counterterms,
nor the strictly smaller graphs and $D_0,\ldots,D_j$; however it shifts
$P_j$ by $\lambda$ and $D_{j+1}$ by $q\lambda$.  Hence the missing
direction is exactly one-dimensional.
\end{proof}

\subsection{Same-graph spectrum only (BD3)}\label{supp:subsec_bd3}

Define the set of positive integers
\[
  \mathcal Q=\{q-h(I): I\ \mathrm{proper\ compact,\ incl.\ }\varnothing\}.
\]
Any known superset, for example $1,\ldots,q$, may be used without
enumerating ideals.  Put $m=|\mathcal Q|$ and
\[
  w_k=[u^k]\left(1-\prod_{a\in\mathcal Q}(1-u/a)\right).
\]

\begin{theorem}[Input-free reconstruction from one graph; \textsf{BD3}]\label{supp:thm_bd3}
One has the independent formula
\begin{equation}\label{supp:eq_bd3_P0}
  P_j(0)=\sum_{k=1}^m w_kL_k(D_{j+k}).
\end{equation}
Thus the extra scalar needed in \eqref{supp:eq_bd1_rep} is this single
combination.  The algorithm uses no uncontracted amplitude and no local
period, only the high-energy total absorptive spectra of the same graph at
various orders.  Its cost is at most $q$ additional dimensional-shift
orders.
\end{theorem}

\begin{proof}
In the collinear reference add first the bare co-loop tail graphs and their
$\MS$ multipliers.  For certain real Laurent coefficients $A_a$,
\[
  P(t,\epsilon)=C_H(\epsilon)+\sum_{a\in\mathcal Q}
    A_a(\epsilon)e^{a\epsilon t},
\]
where $C_H$ contains only strictly negative powers.  By
\eqref{supp:eq_bd1_operator},
\[
  L_k(D_{j+k})=P_{j+k}^{(k)}(0)
    =\sum_a a^k[\epsilon^j]A_a .
\]
Interpolating the constant function $1$ at the finite positive nodes
$a$ gives \eqref{supp:eq_bd3_P0} immediately; no guess for signs or $q!$
is needed.  Minimality in the frequency model: if only the allowed
frequency set and purely negative local terms are known, and the order-$j$
coefficients of all $A_a$ are unknown, then $m$ is the minimal number of
extra orders guaranteeing recovery.  Indeed, if only
$D_{j+m-1}$ is seen, the allowed variation
$\Delta A_a=\epsilon^jb_a$ gives only the first $m-1$ positive-power
moments; choosing $b_a$ to be the weights of the interpolation polynomial
vanishing at all nodes makes the first $m-1$ positive moments zero while the
constant moment is one.
\end{proof}

\subsection{Polynomial extraction from the spectrum (BD4)}\label{supp:subsec_bd4}

Knowing the degree bound $n=s+j-1$, take $T\to\infty$ and set
\begin{equation}\label{supp:eq_bd4_moments}
  b_{T,l}=\int_0^1u^l\rho_j(e^{T+u})\,\dd u,
  \qquad 0\le l\le n .
\end{equation}
Inverting the finite Hilbert matrix $(1/(l+k+1))$ recovers the coefficients
of $D_j(-T-u)$ as a polynomial in $u$ with error
$O_{H,j}(e^{-T/4})$, because \eqref{supp:eq_bd1_asympt} bounds the $L^1$
error on the window by that amount.  Substituting $u=-T-t$ and expanding
back at the $t$-origin gives error at most
$C_{H,j}(1+T)^ne^{-T/4}$.  Shifted Legendre moments may be used
alternatively.  The two tails of \eqref{supp:eq_bd1_rep} can be truncated
using \eqref{supp:eq_bd1_asympt}.  For fixed positive $-z$, the right tail
$x>X$ has error $O_{H,j}(X^{-1/4})$; the left tail is controlled below.
With the stronger bounds \textsf{P5}, the right tail improves to
$O_{H,j}(X^{-1}(\log X)^{q+s+j})$ and the left tail up to $1/X$ costs
$O_{H,j}(X^{-1}(\log X)^{s+j})$.

\subsection{Proof of BD1: massless limit and all-overlap dispersion}\label{supp:subsec_bd1_proof}

We keep the hypotheses of BD1; in particular $r$ remains nonzero after every
proper compact contraction.  The proof allows actual spectra to be
distributions at finitely many real points.  No physical boundary value is
assumed to be a positive measure, and no UV-divergent bare term is exchanged
with an infinite dispersion integral without justification.

\paragraph{\textsf{P1}: Earliest charge-conserving prefix.}
Fix any nonempty compact quotient graph $Q$ with loop number $b$, edge
number $m$, and pushed-forward time and space charges.  It still satisfies
BD because a compact set in the quotient pulls back to a compact set in the
original graph, and adjoining the already contracted set preserves
compactness.  The full graph is compact, hence has no bridge, since deleting
a bridge would make $d$ strictly negative.  For every edge $e$, deleting $e$
keeps the graph connected and gives $d(E\setminus\{e\})=2-\nu_e$.  A value
greater than two violates the $d$-condition; when equal to two, the
remaining edges cover all vertices and form a proper compact set whose
contraction absorbs the external charge (a single vertex already violates
BD).  Hence the theorem and every nonempty compact quotient graph have only
unit powers.  Self-loops are also excluded by the $d$-condition.

Order the Schwinger parameters increasingly, normalize the largest to one,
and write
\[
  u_i=\alpha_i/\alpha_{i+1},\quad
  A_i=\{1,\ldots,i\},\quad
  d_i=d(A_i),\quad h_i=h(A_i).
\]
Let $l$ be the first prefix index such that $r$ is conserved on every
component of $A_l$ (isolated vertices count as components).  Total charge
is conserved and $r\ne0$, so $1\le l\le m$.  Put
$V=\alpha_l=\prod_{l\le i<m}u_i$.  The key implication is
\[
  d_i=0\quad\Longrightarrow\quad i<l\qquad(i<m),
\]
because once a prefix can transport the whole charge $r$ it continues to do
so.

Let $\mathcal E_\alpha$ be the minimum electrical energy with edge
resistances $\alpha$.  Then
\begin{equation}\label{supp:eq_bd_p1}
  \Psi=\prod_{i<m}u_i^{h_i}\widehat\Psi,\qquad
  R=\mathcal E_\alpha(r)=VB,\qquad
  W=\sum_ea_e\alpha_e+\sum_{j=1}^3\mathcal E_\alpha(\mathbf p^j).
\end{equation}
The functions $\widehat\Psi,B,W$ are smooth on the closed cube,
$\widehat\Psi$ and $B$ have strictly positive lower bounds, and $W\ge0$.
The first identity follows by greedily building the tree in edge order.  By
the spanning-two-forest formula, every nonzero monomial of the energy
numerator contains the stated $\prod u_i^{h_i}$, and if the charge is $r$
and $i\ge l$ it contains one extra factor $u_i$; otherwise the two-forest
would already be maximal on the prefix, every component of the prefix would
be unsplit, and the net charge on the two shores would vanish.  Hence $B$
is smooth.  Choose a component of $A_{l-1}$ with nonzero net charge; the
resistance across its boundary is at least $V$, and any transporting flow
has energy at least $V$ times the squared net charge divided by the number
of cut edges.  This gives a uniform lower bound on $B$.  These bounds need
only finitely many prefixes and trees and do not depend on any period.

Set $\tau=b\epsilon$.  On a fixed sorted sector the bare graph is
\begin{equation}\label{supp:eq_bd_p1b}
  c(\epsilon)\int\prod_{i<m}u_i^{d_i+h_i\epsilon}\frac{\dd u_i}{u_i}\,
   M(u,\epsilon)V^{-\tau}(y-z)^{-\tau},
\end{equation}
where
\[
  y=\frac{W}{VB},\qquad
  M=\widehat\Psi^{-2+\epsilon}B^{-\tau},\qquad
  c(\epsilon)=\frac{\Gamma(\tau)(\mu_R^2)^\tau}
    {\prod_e\Gamma(\nu_e)} .
\]
On compact variables $u_i$ with $d_i=0$, $M$ is uniformly smooth and
\begin{equation}\label{supp:eq_bd_p1c}
  0\le y\le C/V,\qquad
  |y(u)-y(u_i=0)|\le Cu_i/V\quad(d_i=0).
\end{equation}
Other coordinates are first kept positive, allowing arbitrary other compact
axes to be frozen simultaneously.  The collinear massless reference is
$y=0$.  Since $V$ contains only gaps with strict positivity margins,
$V^{-\tau}$ produces no pole in any compact axis.

\paragraph{\textsf{P2}: A uniform real-cut estimate.}
Set
\[
  K_{\tau,t}(x)=\mathbf 1_{x>t}(x-t)^{-\tau},\qquad
  w(x)=x^{-1/4}(1+x)^{-1/2}.
\]
For $s,t\ge0$ and $|\tau|\le1/32$,
\begin{equation}\label{supp:eq_bd_p2}
  \|K_{\tau,s}-K_{\tau,t}\|_{L^1(w\,\dd x)}
   \le C|s-t|^{1/3}.
\end{equation}
Indeed, moving the smaller threshold to zero only enlarges the monotone
weight.  Write $\delta=|s-t|$.  For $w(x)\le x^{-a}$ take $a=1/4$ or
$3/4$.  Scaling $x=\delta v$ reduces to
$\int_0^\infty v^{-a}|K_{\tau,0}(v)-K_{\tau,1}(v)|\dd v$.  Near $0$ and $1$
integrability follows from $a+1/32<1$; for $v>2$ the derivative bound
$Cv^{-1+1/32}$ is integrable.  The scaling factor
$\delta^{1-a-\Re\tau}$ satisfies \eqref{supp:eq_bd_p2} using $a=1/4$ for
$\delta\le1$ and $a=3/4$ for $\delta\ge1$.  The estimate persists in a
slightly wider strip, so the difference is analytic in weighted $L^1$.  Its
Cauchy transform is a bounded operator on $z\notin[0,\infty)$ because
$(x-z)^{-1}/w(x)$ is uniformly bounded.

For $0<\tau<1$, the ordinary Beta integral gives
\begin{equation}\label{supp:eq_bd_p2b}
  (y-z)^{-\tau}-(-z)^{-\tau}
   =\frac{\sin(\pi\tau)}{\pi}\int_0^\infty
     \frac{K_{\tau,y}(x)-K_{\tau,0}(x)}{x-z}\,\dd x .
\end{equation}
This fixes the true jump direction and the $1/\pi$ normalization; the right
side is the total discontinuity parameter by parameter.  By
\eqref{supp:eq_bd_p2}, the difference extends directly to a neighborhood of
$\epsilon=0$.  A single $K$ does not satisfy the global norm; omitting the
reference or expanding before cancelling the large-$x$ tail is invalid.

\paragraph{\textsf{P3}: Compact-edge forests and taking orders in a Banach space.}
Write $\delta_yK=K_{\tau,y}-K_{\tau,0}$, remove $c(\epsilon)$ from
\eqref{supp:eq_bd_p1b}, replace the final power by $\delta_yK$, and keep
$V^{-\tau}$ in the weight.  Let $Z=\{i<m:d_i=0\}$.  On every compact axis
insert $1=T_i+(1-T_i)$, where $T_i$ takes the endpoint value zero.  Frozen
axes integrate to $1/(h_i\epsilon)$.  If $L\subseteq Z$ is the set of axes
still differentiated, then \eqref{supp:eq_bd_p1c} and
\eqref{supp:eq_bd_p2} give
\[
  \left\|\prod_{i\in L}(1-T_i)\prod_{i\in Z\setminus L}T_i
    (M\delta_yK)\right\|_{L^1(w\,\dd x)}
   \le CV^{-1/3}\exp(-G/3),\qquad
  G=\max_{i\in L}(-\log u_i),
\]
with $G=0$ for the empty set.  Differentiate the axis with the largest gap;
expand the remaining axes term by term.  Since $m\le2b$, take
$|\epsilon|\le(128b^2)^{-1}$.  The frozen compact-axis weights are at most
$e^{G/64}$, and each noncompact logarithmic gap has decay exponent at least
$1-2b|\epsilon|-1/3>1/2$.  All remaining integrals converge absolutely and
uniformly; compact axes need only a fixed number of polynomial times
exponentially decaying factors in the largest gap.  The result is a
meromorphic function with values in $L^1(w\,\dd x)$ and pole order at most
$|Z|$, because $c(\epsilon)\sin(\pi\tau)/\pi$ is regular.  For the
collinear reference the same argument applies to $M$ alone, with pole order
at most $|Z|+1$ after including Gamma factors.

Take the difference first at small positive real $\epsilon$ using
\eqref{supp:eq_bd_p2b}, then multiply each bare tail graph on the left by
the local purely polar matrix determined by the original positive mass.  It
is independent of external charge, and strictly local whole-graph terms
cancel in the difference.  Every Laurent coefficient of
\eqref{supp:eq_bd_p2b} may be projected in $L^1$ before applying the Cauchy
transform.  The massless limit itself is legitimate.  For fixed $z<0$,
either differentiate the mass-deformed $y$ using \eqref{supp:eq_bd_p2} and
dominate by the preceding estimate, or use
\eqref{supp:eq_bd_p1b} directly; the collinear reference is likewise
obtained by letting the positive mass tend to zero with $r$ fixed and $W$
nonnegative.  Thus the cancellation of all negative powers in the Euclidean
positive-mass region passes to the semidefinite $W$ case.  Analytic
continuation in $z$ then gives regularity of $R$.  The jump of the Cauchy
transform equals the density distributionally, so the residual spectrum at
each order is exactly $\rho_j-D_j$, with no hidden poles or point masses.
This proves
\begin{equation}\label{supp:eq_bd_p3}
  \int_0^\infty x^{-1/4}(1+x)^{-1/2}
    |\rho_j(x)-D_j(-\log x)|\,\dd x<\infty,
\end{equation}
which is \eqref{supp:eq_bd1_asympt} and hence \eqref{supp:eq_bd1_rep}.
More precisely, for fixed negative $z$, truncating
\eqref{supp:eq_bd1_rep} at $x\ge\eta$ loses $O(\eta^{1/4})$ and at $x\le X$
loses $O(X^{-1/4})$.

\paragraph{\textsf{P4}: Small reference support and exceptional terms.}
If the graph is massless and every proper vertex subset with nonzero net
space charge also has nonzero time charge, set
\[
  C_*=\max_{U:r(U)\ne0}\frac{\|\mathbf p(U)\|^2}{r(U)^2}.
\]
Then $0\le y\le C_*$ holds simultaneously for the graph and every quotient,
by comparing term by term in the two-forest formula.  For a primitive graph,
$\rho_0(x)=D_0$ exactly for $x>C_*$, because at $\tau=0$ the cut kernel is
a step and there are no strict counterterms; hence the finite-part residual
integral in \eqref{supp:eq_bd1_rep} has compact support.  With overlaps there
remain lower-loop multipliers and higher logarithms, so the finite-part
compact-support statement cannot be copied.

If there exists a proper compact set absorbing all time-like charge, the
key condition on $V$ in \eqref{supp:eq_bd_p1c} may fail.  For example,
multiplying a bubble by an independent positive-mass squared self-loop
leaves a real self-loop multiplier in the fixed-mass limit, whereas sending
it massless and declaring it zero loses information.  Independent cut-point
factors may first be factored off in $\MS$.  General vacuum remnants, parts
with UV power divergences, and on-shell limits with extra infrared poles
require separate treatment.

\paragraph{\textsf{P5}: Effective truncation near both optimal powers.}
Let $\Delta_j(x)=\rho_j(x)-D_j(-\log x)$, let $q$ be the total loop number
of $H$, and let $s$ be the maximum compact-chain length including the whole
graph but not the empty set.  For $X\ge e^2$,
\begin{equation}\label{supp:eq_bd_p5}
  \int_X^\infty|\Delta_j(x)|\frac{\dd x}{x}
    \le C_{H,j}X^{-1}(\log X)^{q+s+j},
  \qquad
  \int_0^{1/X}|\Delta_j(x)|\,\dd x
    \le C_{H,j}X^{-1}(\log X)^{s+j}.
\end{equation}
Hence truncation at any fixed Euclidean point loses only the corresponding
inverse power times a poly-logarithm.  For the absolute error of the
origin coefficients in BD4 this improves to
$O_{H,j}(e^{-T}(1+T)^{q+s+j+n})$.

To prove it, take $0<\xi\le1/2$.  Replace $w$ in P2 by
$w_{a,d}(x)=x^{-a}(1+x)^{a-d}$, and replace $1/3$ in
\eqref{supp:eq_bd_p2} by $\sigma$, choosing for the right and left tails
respectively
\[
  (a,d,\sigma)=(\xi/2,\xi,1-3\xi/4),\qquad
  (1-\xi,1-\xi/2,3\xi/4).
\]
Since $0<a<d<1$ and $|\tau|\le\xi/16$, the constant in P2 is at most
$C/\xi$.  The mixed difference estimate of P3 becomes
$C\xi^{-1}V^{-\sigma}e^{-\sigma G}$.  For the remaining $b$-loop quotient
take Cauchy radius $|\epsilon|=\xi/(128q^2)$, multiplying by a fixed
small constant depending on $H$ if needed.  If the local purely polar term
on the left has pole order $r$ (zero for the empty contraction), then
$r+|Z|+1\le s$, since local pole order is at most the compact-chain length
of the contracted ideal, and adjoining the quotient prefix chain and the
whole graph remains a chain.  Each frozen compact axis costs $O(\xi^{-1})$.
The total dimensional-shift weight of the remaining compact axes grows at
most like $e^{\xi G/64}$; thus the right-tail unfrozen compact-axis integral
is $O_H(1)$, while the left-tail one is at most
$O_H(\xi^{-|L|})$, where $L$ counts only unfrozen compact axes.  Right-tail
noncompact axes have a fixed positive margin.  In the right-tail scheme only
axes with $i\ge l$, $d_i=1$ can lose $O(\xi^{-1})$, because their decay
exponent is at least $1-\sigma-2b|\epsilon|$; there are at most $b$ such
axes (unit powers give $d_i=i-2h_i$, only odd $i$ can give one, and there
are $2b$ edges).  Finally multiply by the local purely polar term and
extract the $j$-order, paying $O_H(\xi^{-r-j})$.  The right-tail weighted
norm is at most a constant times
$\xi^{-1-b-|Z|-r-j}$, the left-tail at most a constant times
$\xi^{-1-|Z|-r-j}$.  Comparing with the required weights at $x\ge X$ and
$x\le1/X$ gains an extra $O(X^{-1+\xi})$ in both cases.  Taking
$\xi=1/\log X$ and summing the finitely many sectors yields
\eqref{supp:eq_bd_p5}.  The inverse powers at the two tails are in general
sharp: for the ordinary four-dimensional equal-mass bubble,
$\rho_0(x)=\mathbf 1_{x>4m^2}\sqrt{1-4m^2/x}$, the constant at infinity is
one, and for $m^2>0$, unit external charge, and zero space charge both tails
have nonzero inverse-power leading terms.

\section{Box Bounds, Cohomological Reduction, and Eight-Loop Critical Directions}\label{supp:sec_bt}

Throughout this section work over $\Q$ with the Hodge filtration on complex
algebraic de Rham cohomology.  For an object $V$ let $p(V)$ denote the
largest index with $\operatorname{gr}^p_FV\ne0$, with $-\infty$ for the zero
object.  Thus $2p(V)$ bounds the weight width of $V$.  For a graph $H$ let
$m$ be its number of edges, $r$ the rank of its graphic matroid (number of
vertices minus number of connected components), $h=m-r$, and
\[
  d_H=m-1-\min(2,r),\qquad \rho(b)=\mathbf 1_{b<0}.
\]
All statements in this section are unconditional; none uses any arithmetic
period conjecture, any \textsf{O}-type independence hypothesis, or any
numerical period evaluation.

\subsection{The box filtration and proposition BTB1}\label{supp:subsec_bt_box}

Let $\mathcal B_d$ be the $\Q$-linear span of algebraic numbers together with
constants and $t^0(\log t)^0$ terms of real algebraic relative period
families as $t\to0^+$, whose data lie over $\Q$, whose local-flat rational
Betti and algebraically varying de Rham data have relative-cohomology Hodge
indices $p,q$ between $0$ and $d$, and whose Puiseux-logarithm asymptotics
exist.  Put $\mathcal B_d=0$ for $d<0$.  The class is closed under finite
products and under taking constant terms or independent parameters one at a
time, with indices adding.  Single zeta values belong to $\mathcal B_j$ (for
example via $j$-dimensional rational integrals with boundary truncation);
taking a constant term does not itself count as an extra integration.  This
is an upper-bound filtration; no nonvanishing of successive quotients is
assumed.

For a graph $H$ with $m$ edges, allow loops, parallel edges, bridges, and
disconnected components.  Consider an integral of the form
\begin{equation}\label{supp:eq_btb_w}
  \omega(\epsilon)=\Omega\,\frac{P(\alpha)}{\Psi^k}\,
    M^b\,\Psi^{c\epsilon}M^{d\epsilon}
    \prod_i\alpha_i^{g_i\epsilon},\qquad
  M=\sum_i a_i\alpha_i,\quad a_i>0,
\end{equation}
where the $a_i$ are algebraic numbers, $P$ is a polynomial,
$k\ge0$, $b\in\Z$, and in applications $c,d,g_i$ are rational.  Assume the
total degree vanishes, including $\deg\Omega=m$ and
\begin{equation}\label{supp:eq_btb_deg}
  \sum_i g_i+ch+d=0.
\end{equation}
Choose an edge $e$, normalize $\alpha_e=1$, and restrict the remaining
parameters either to $(0,1)$ (a maximum box) or to $(1,\infty)$ (a minimum
box).  Denote by $J$ the resulting endpoint meromorphic integral.  To avoid
constant unnormalized powers one may first take the $g_i$ generic in the
affine hyperplane \eqref{supp:eq_btb_deg}; specialization is justified by
the final paragraph below.

\begin{proposition}[Box degree filtration; \textsf{BTB1}]\label{supp:prop_btb1}
For every $j\ge0$,
\begin{equation}\label{supp:eq_btb_bound}
  [\epsilon^j]J\in\mathcal B_{d_H+j+\rho(b)} .
\end{equation}
For $m=1$ the same formula holds in the original variables: a single loop
gives $d_H=0$, while a single bridge gives $d_H=-1$ and homogeneity forces
$b<0$, so $d_H+\rho(b)=0$.
\end{proposition}

More precisely, $[\epsilon^j]J$ decomposes into a truncated-box constant
term plus lower-edge splitting terms.  Whenever a first splitting separates
$S$ and $H/S$ with both ranks positive and total rank at least three, these
splitting terms lose one further layer in \eqref{supp:eq_btb_bound}.  If
$j=0$, $b\ge0$, and $H$ satisfies the eight-loop conditions of
Theorem~\ref{supp:thm_btg1}, the truncated-box term also loses one layer.

\subsubsection*{The truncated box term}
Take the truncated maximum box $[t,1]$ (respectively minimum box
$[1,1/t]$) with $0<t<1$.  For $j\ge0$, the $j$-th coefficient of the finite
box is a rational part times $j$ logarithms.  Set
\[
  X=\mathbb P^{m-1}\setminus V(\Psi)
\]
and, if $b<0$, delete further the hyperplane $V(M)$.  The rational
differential form is regular on $X$.  For graphs with a cycle and rank at
least two, the middle-degree bound $p\le m-3$ follows from the
Brown--Doryn theorem recalled below; rank one uses Chevalley--Warning with
$p\le m-2$, and rank zero is dimension counting.  If there are self-loops,
factor the loop factors from $\Psi$, projectivize on the non-loop graph, and
charge at most one additional Hodge index per self-loop.  If the non-loop
part is a forest with a bridge, drop a variable absent from $\Psi$; the
complement becomes an affine line bundle over a complement in fewer
variables, and Chevalley--Warning applies when the remaining count exceeds
$h$.  For a nonempty forest homogeneity forces $b<0$, and $X$ is an affine
space.

Every upper or lower end-face wall has the form $\alpha_i=c_i\alpha_e$.
A single wall lies in $\mathbb P^{m-2}$; its degree $h\le m-2$, so
Chevalley--Warning again gives $p\le m-3$; two or more independent walls are
handled by dimension count.  Deleting the additional hyperplane $M=0$ only
requires $p\le m-2$, which follows from the Gysin sequence for a smooth
divisor and the same single-wall bound.  If the extra hyperplane makes
$\Psi$ vanish identically somewhere, drop the empty intersection.  The
eight-loop strengthening when $b\ge0$ uses Lemma~\ref{supp:lem_btg2} for the
first and second walls; three or more independent walls are again handled by
dimension.  Opposite faces meeting at $\alpha_e=\alpha_i=0$ are counted by
actual codimension.  If only two independent linear conditions remain in
$\mathbb P^{13}$, the same Chevalley--Warning bound applies.

When the expansion coefficient contains $j$ logarithms, write each as
$\int_1^F\dd z/z$ over a positive algebraic function $F$.  If $h>0$, use
homogeneity to rewrite all logarithms as linear combinations of
\[
  \log(\Psi/\alpha_i^h),\qquad \log(\Psi/M^h).
\]
If $h=0$, then $M=0$ has already been deleted and one uses
$\log(\alpha_i/M)$.  The ambient space is then $X\times\Gm^j$, and each
extra variable has walls $z=1$ and $z=F$; the latter is a closed graph in the
ambient space because numerator and denominator do not vanish on $X$.  If
$X$ has not yet deleted $M$ and there is only one graph constraint, one
deletes one extra hyperplane on the base; the possible loss of one layer is
exactly compensated by the loss of one free $z$ coordinate.  If $M=0$ was
already deleted, the target layer is one higher.  Any intersection containing
at least two independent constraints is bounded by dimension
$m-1+j-2$.  The only case requiring one extra layer is a single coordinate
wall intersecting $z=1$, already treated.  Relative bounds follow from a
finite closed cover, Mayer--Vietoris, and the long exact sequence.  The
top-degree form pulls back to zero on every proper wall, so the argument is
valid even for non-transverse walls via a smooth hypercover.  Hence the
truncated-box term satisfies \eqref{supp:eq_btb_bound}.  The constant term
here concerns only the finite-box expansion; it does not identify the original
divergent integral with an arbitrary Hadamard finite part.

\subsubsection*{Mellin removal of omitted pieces}
Let $J(t,\epsilon)$ be the truncated box, and set $a=\min\alpha_i$ for the
maximum box or $a=1/\max\alpha_i$ for the minimum box.  For
$\Re s$ sufficiently large,
\begin{equation}\label{supp:eq_btb_mellin}
  \int_0^1t^{s-1}J(t,\epsilon)\,\dd t
   =s^{-1}\int_{\mathrm{box}}a^s\omega(\epsilon).
\end{equation}
To exhibit all poles, subdivide the box by total order
$\alpha_1\le\cdots\le\alpha_m$ and put $y_i=\alpha_i/\alpha_{i+1}\in(0,1)$;
then $a=\prod_{i<m}y_i$.  For every prefix $S$, extract
$y_{|S|}^{h_S}$ from $\Psi$.  After all extractions the remainder is
strictly positive on the closed cube, since the same greedy tree realizes
all minimal prefix orders simultaneously; the same holds for $M$ after
extracting the largest scale.  A monomial of $P$ contributes the measure
\begin{equation}\label{supp:eq_btb_measure}
  \prod_S y_{|S|}^{\,s+|S|+\deg_S P-kh_S+
    (ch_S+\sum_{i\in S}g_i)\epsilon}\,\frac{\dd y_{|S|}}{y_{|S|}}
\end{equation}
times a power of a smooth analytic unit.  Applying finitely many
coordinatewise Taylor subtractions shows that \eqref{supp:eq_btb_mellin} is
meromorphic, with poles at the negatives of the exponents in
\eqref{supp:eq_btb_measure} plus nonnegative integers, and with the explicit
factor $1/s$.  For rational generic $g$, the numbers
\[
  \lambda_S=ch_S+\sum_{i\in S}g_i
\]
are nonzero and pairwise distinct for all nonempty proper subsets $S$.

For small nonzero $\epsilon$, enclose $s=0$ and all poles tending to zero,
but no other integer translate.  Taking the sum of residues and then the
$\epsilon^j$ coefficient gives exactly the $t^0(\log t)^0$ term of the
finite-box $j$-th coefficient, because
\[
  \int_0^1t^{s-1}(\log t)^k\,\dd t=\frac{(-1)^k k!}{s^{k+1}}.
\]
The Puiseux-logarithm asymptotic also follows from the same cubical Taylor
subtractions or from a semialgebraic constructive integration theorem with
bounds.  The explicit $s=0$ term is $J$; one subtracts from the truncated
constant the residues at the moving poles described next.

Fix $S$, and set $A=S$, $B=H/S$; edge numbers and ranks add.  Split
according to the end containing $a$: rescale parameters in $S$ as $\rho u_i$
and the remaining ones as $v_i$; normalize $\min u=1$ in $S$ and
$\max v=1$ on the complement.  This is a projective rescaling.  For the
maximum box, the maximal edge of the complement is the chosen edge $e$; for
the minimum box, the minimal edge of $S$ is $e$; the anchor on the other side
is summed over all possible edges, giving each configuration exactly once up
to measure-zero ties.  Thus
\[
  0<\rho<\frac{\min v}{\max u},\qquad a=\rho,
\]
\[
  \Psi_H=\rho^{h_S}\bigl(\Psi_A(u)\Psi_B(v)+O_{>0}(\rho)\bigr),\qquad
  M=M_B(v)+\rho M_A(u).
\]
The projective measure factors as $\rho^{|S|}\dd\rho/\rho$ times the two
angular measures; the fixed power of $\rho$ is read directly from the
logarithmic coordinate measure.  The residue at $s=-\lambda_S\epsilon$ uses
only terms of total integer degree zero in $\rho$.  If no such term exists,
the residue is zero.  Each term of the finite Taylor expansion is a product
of rational functions on the two sides with denominators only powers of
$\Psi_A,\Psi_B$, and possibly $M_B$.  Integer degree zero makes both rational
parts projectively homogeneous, and no arbitrary negative integer power on
an anchor edge is needed.  The normalization degrees vanish separately:
put $s=-\lambda_S\epsilon$ on the minimal edge of $u$ and $-s$ on the
maximal edge of $v$, both fixed to one.  The remaining two integrals are
exactly the minimum-box and maximum-box integrals of the smaller graphs.
The prefactor is $1/(-\lambda_S\epsilon)$.

This extraction does not require the Taylor expansion to converge uniformly
on all of the infinite $u$-domain.  For each fixed ordering the local
residue in the prefix-ratio variables is valid, and after restriction
$s=-\lambda_S\epsilon$ the endpoint factor
$(\min v/\max u)^{s+\lambda_S\epsilon}$ equals one.  The remaining ratio
integrals are understood by the same meromorphic continuation and then
assembled over all orderings with the same $S$.  The residual slopes of
nested prefixes are $\lambda_{S'}-\lambda_S\ne0$, so no multiplicity of a
moving pole is lost.  Accidental coincidences during recursion are handled
by independent analytic shifts proving \eqref{supp:eq_btb_bound} generically
and then specializing as follows.

\subsubsection*{Induction and specialization}
A moving-pole residue consumes one factor $1/\epsilon$.  If a positive
Taylor power from $M^{b+d\epsilon}$ makes the original nonnegative $b$
negative on the $B$-side, the binomial expansion supplies at least one
explicit factor $\epsilon$, exactly paying for the increase of $\rho(b)$.
On the $A$-side only nonnegative powers of $M$ occur.  Hence the splitting
term is bounded by
\[
  m-1-\min(2,r_A)-\min(2,r_B)+j+\rho(b),
\]
which does not exceed \eqref{supp:eq_btb_bound}; if the first split has both
ranks positive and total rank at least three, it is strictly lower.  A
nonempty forest can only have $b<0$, handled by the weaker bound above.  For
$m=1$ only a constant power occurs and its $j$-th coefficient is a product of
at most $j$ algebraic logarithms.  This proves Proposition~\ref{supp:prop_btb1}
by induction.

Specialization requires no arbitrary value assignment to divergent
subintegrals.  Coordinate Taylor subtraction writes all poles near
$\epsilon=0$ as reciprocals of affine-linear functions and leaves an
analytic regular remainder.  Moving $g$ along a generic rational line to
the desired value, every fixed Laurent coefficient is a finite linear
combination of fixed periods with rational functions of the slope as
coefficients.  If the target integral has no identically vanishing
normalization direction, combine first and then substitute or take the
constant term of the slope; the result stays in the same rational linear
span.  In the original application $g=0$, $c=1$, every coordinate pole
requires $h_S>0$, hence $\lambda_S=h_S\ne0$.  Thus the analytic shifts used
for genericity introduce no additional physical assumption.

\subsection{Absolute cohomology reduction for non-primitive graphs (BTG1)}\label{supp:subsec_bt_btg}

We recall the Brown--Doryn denominator elimination.  For a hypersurface
polynomial of degree $m$ in $m$ variables, write
\[
  \operatorname{gr}_F^{m-3}H^{m-1}(\mathbb P^{m-1}\setminus X)
  \simeq
  \operatorname{gr}_F^{m-k-1}
  H^{m-k-1}(\mathbb P^{m-k-1}\setminus V(D_k)),
\]
suppressing Tate twists and recording only the underlying vector-space
isomorphism.  It therefore suffices to obtain at the fifth or sixth step a
zero, an additional square factor, or vanishing of the top filtration on the
right-hand complement.  For every $r\ge2$, Brown--Doryn Proposition~15
together with Poincar\'e duality gives $p\le m-3$ for the full absolute
cohomology.  Disconnected graphs are made connected by identifying one point
in each component, which leaves $\Psi$ unchanged.  With self-loops one may
factor loops and proceed as in the box argument; if the remaining graph has
rank at least two, the extra torus dimensions do not exceed the number of
self-loops.  If the whole graph is a forest, the complement is projective
space, so the general $m-3$ bound does not apply; below one then needs only
the middle-degree bound and treats forests with $m\le3$ separately.  All
these reductions are over $\Q$.

For small subgraphs the following reductions apply.
\begin{itemize}
\item With parallel edges or a two-edge cut, eliminate those two edges
  first.  In variables $a,b$, parallel edges give
  $\Psi=(a+b)P+abQ$, and a two-edge cut gives $\Psi=(a+b)P+Q$; in both
  cases the second denominator is $\pm P^2$, with $P$ itself a graph
  polynomial (contracting one of the parallel or series edges).  Eliminating
  two further edges makes Dodgson's identity give a square or zero at the
  fourth step; an extra square elimination at the fifth step yields the
  Brown--Doryn reduction.
\item For a three-edge cut with internal edges on both shores, Brown--
  Schnetz--Yeats Proposition~33 says that the five-invariant using the three
  cut edges and one edge on each shore vanishes.  A single trivalent vertex
  is not treated as such a cut.
\item If $H$ contains a full $K_4$ subgraph $S$, take the five-invariant on
  five edges of $S$ and let the sixth edge have variable $a$.  Then
  \[
    D_5=a\bigl(c\,\Psi_{H/S}^{\,2}+aR\bigr).
  \]
  To see this, scale all resistances in $S$ by $\lambda$: the lowest term is
  $\lambda^3\Psi_S\Psi_{H/S}$, and all remaining terms have higher degree.
  In the denominator recursion starting from $\Psi^2$, taking lowest terms
  gives at step $j$ the lower bound $6-j$ and homogeneous part
  $\pm D_j(S)\Psi_{H/S}^2$.  Concretely, take the first head-tail product of
  linear polynomials, then the resultant of two linear factors, then the
  head-tail product of the square produced by Dodgson, and finally two more
  resultants.  Equivalently, take lowest terms directly in the product of
  two third-order and two second-order bordered deletions of the
  five-invariant.  For equal-length deletion sets $I,J$ inside $S$ and a
  zero set $K$, each minor has lowest degree at least $3-|I|$, equal at that
  degree to the corresponding minor of $S$ times $\Psi_{H/S}$.  In the
  reduced incidence matrix ordered with $S$ first and internal three rows
  first, Cauchy--Binet shows that at lowest degree the internal three rows
  must be saturated by a tree of $S$, leaving the square of the same outer
  tree; the two tree orderings leave only the internal sign.  This proves the
  exact factorization.  Since the five-invariant is at most quadratic in
  $a$, the sixth elimination uses the two linear factors in $a$ and the
  bracket, producing a square or zero.
\end{itemize}

After excluding these cases, there are no two-edge cuts or bridges, every
internal valence is at least three, and the graph is simple.  Take a
connected proper divergent subgraph and saturate its vertex set by adding
all induced edges, obtaining $A$.  If it has several components, take one
satisfying the inequality.  The set $A$ cannot span all vertices while
remaining a proper divergent subgraph, because deleting one edge would force
$m_S<2r(H)$.  Since $m_A\ge2|V_A|-2$, at most four edges leave $A$.  If the
outer shore were disconnected there would be at least six outgoing edges.
With three outgoing edges, an outer shore consisting of one point would
carry at most one external leg while $A$ carries at most one, a contradiction.
Thus only a four-edge cut remains.  Then $A$ carries no external leg,
$h_A=|V_A|-1$, and absence of parallel edges and $K_4$ gives $h_A\ge4$.  The
four external legs lie on the outer shore $B$, which has at least four
vertices, and
\[
  h_A+h_B+3=8,\qquad |V_A|+|V_B|=9.
\]
Necessarily
\[
  |V_A|=5,\quad |V_B|=4,\quad h_A=4,\quad h_B=1,\quad
  m_A=8,\quad m_B=4.
\]
By Brown--Schnetz--Yeats Lemma~35, eliminate the four cut edges and one edge
on each shore.  If no earlier reduction has occurred, $D_6$ is bihomogeneous
of bidegree $(8,2)$ in the seven remaining variables of $A$ and the three
remaining variables of $B$.  Brown--Schnetz--Yeats Proposition~37 counts
points over finite fields for such forms; here the special three-variable
quadratic structure is used to control the Hodge structure.  Let
$U=\mathbb P^9\setminus V(D_6)$.  On $U$ the $A$-coordinates are not all
zero, so project to $\mathbb P^6$.  Trivialize the line bundle on a
stratification and stratify by the rank of the quadratic form.  On each
stratum a finite cover diagonalizes the form: perform symmetric elimination
on a chart where a suitable pivot is invertible, passing if necessary to a
fixed rational change of basis and adjoining square roots of nonzero diagonal
entries in a finite \'etale cover.  Finitely many locally closed strata
suffice.

The rank-zero stratum is empty.  Rank one and rank two strata are,
respectively,
\[
  \mathbb A^2\times\Gm,\qquad \mathbb A^1\times\Gm^2.
\]
For rank three, first project to $\mathbb P^2$ minus a smooth conic; the
compact-support cohomology of this complement contains only $\Q(-2)$, as
follows from the degree-two curve and the localization sequence.  Then take
the complement of the zero section in the line bundle.  In all three
nonempty cases the compact-support cohomology has no $F^0/F^1$ part.  By
K\"unneth, the finite-\'etale trace, and the localization sequence for the
stratification, this property passes to $H_c^\bullet(U)$.  Poincar\'e duality
gives $p(H^9(U))\le8$, which completes the proof of the following theorem.

\begin{theorem}[Absolute cohomology reduction for non-primitive eight-loop
  graphs; \textsf{BTG1}]\label{supp:thm_btg1}
Let $H$ be a four-point graph with no self-loops, connected, without bridges,
and with internal valence at most four at every vertex.  Suppose $h=8$ and
$m=16$, and suppose there is a proper nonempty subgraph with
$2h_S\ge m_S$.  Then
\[
  p\!\left(H^{15}\!\left(\mathbb P^{15}\setminus X_{\Psi_H}\right)\right)
   \le12 .
\]
For a proper primitive graph the general bound is $13$.  The bound holds on
the absolute complement and cannot be deduced from the finite-field
condition $c_2=0$ alone.
\end{theorem}

\begin{proof}
The proof is the sequence of reductions given above: small subgraphs,
parallel/two-cut elimination, triangle cuts, $K_4$ subgraphs, and finally
the unique four-edge junction with the conic bundle calculation.  Together
with the Brown--Doryn denominator elimination and the middle-degree
vanishing at step six, these give $p\le12$.
\end{proof}

For the moving-wall argument used in Proposition~\ref{supp:prop_btb1}, one
needs the following strengthened wall bound.

\begin{lemma}[Moving walls; \textsf{BTG2}]\label{supp:lem_btg2}
Let $H$ satisfy the hypotheses of Theorem~\ref{supp:thm_btg1}.  Take a
nonzero constant $c$ and set $\alpha_i=c\alpha_e$ for $i\ne e$.  Then the
complement in $\mathbb P^{14}$ of the resulting hypersurface has all
cohomology with $p\le12$.  The intersection of two independent coordinate
ratio walls in $\mathbb P^{13}$ has the same bound.
\end{lemma}

\begin{proof}
For two walls, cohomological Chevalley--Warning (Brown--Doryn Theorem~9)
already gives the bound, because the degree is eight, strictly smaller than
the number of variables $14$; in the extreme case where the restriction is
identically zero the complement is empty.  For one wall one needs one
further layer.  In $s$ variables consider a graph polynomial after setting
two variables proportional, obtaining $f$ of degree $d$ with $s-d\ge3$ and
$d\ge1$; apart from one marked variable, every variable still occurs
linearly.  The resultant in two unmarked variables is still a Dodgson
square.  We prove that $H_c^\bullet(\mathbb P^{s-1}\setminus V(f))$ has no
degree-zero or degree-one Hodge part.

If $d=1$, this is immediate.  If $f$ is independent of an unmarked
variable, conic projection applies a single compact-support Tate shift and
then Chevalley--Warning applies to the form in one fewer variable.  Otherwise
choose an unmarked variable $x$ and write $f=ax+b$.  The complement splits
into $a\ne0$ and $a=0,b\ne0$.  For $d\ge2$ the projection center lies in
the zero locus.  The first part is the punctured line bundle over
$\mathbb P^{s-2}\setminus V(a)$, handled by induction on deleting an edge
(the zero polynomial gives the empty complement).  The second part is an
affine line bundle over $V(a)\setminus V(a,b)$, so it suffices to prove that
the degree-zero compact-support Hodge part of this base vanishes.  By
Chevalley--Warning, the degree-zero Hodge part of $V(a)$ consists only of
constants, so it remains to prove the same for $V(a,b)$.

For $d=2$, the linear form $a$ and quadratic form $b$ in sufficiently many
variables directly satisfy the preceding conclusion.  For larger $d$,
choose another unmarked variable $y$ and write $a=a_1y+a_0$,
$b=b_1y+b_0$.  Project from the coordinate point of $y$, whose center lies
in $V(a,b)$.  Away from the center, the locus $a_1=b_1=0$ is an affine line
bundle or empty, and the remaining part is
\[
  V(a_1b_0-a_0b_1)\setminus V(a_1,b_1).
\]
The first defining polynomial is either zero or the square of a polynomial
of degree $d-1$, and its zero Hodge part consists only of constants.  The
closed subset is the same intersection of two equations after deleting $y$;
by induction it also has only the constant zero Hodge part.  If deleting $y$
disconnects the graph, the intersection is all of the ambient space; if
$a_1=0$, a single equation is handled directly by Chevalley--Warning.  Hence
the open difference has vanishing compact-support degree-zero part, leaving
only a constant contribution from the coordinate point.  This is a
specialized version of Brown--Doryn Proposition~15 and includes the case
where the resultant vanishes identically.  The recurrence preserves
$s-d$, so enough unmarked variables always remain.  Poincar\'e duality gives
the assertion for one wall and for the intersection.
\end{proof}

\begin{remark}[Small-rank boundary]\label{supp:rem_btg_smallrank}
For a connected graph with cycles, the ordinary complement in $m$ variables
has top filtration bounded by
\[
  m-1-\min(2,r)
\]
in middle degree and in all degrees: rank one uses Chevalley--Warning and
rank zero uses dimension.  If a forest component occurs, first merge points.
For a full forest $\Psi=1$, a zero-degree homogeneous form cannot be treated
as a positive-degree hypersurface; the projective complement is the full
projective space and its middle-degree $p$ is at most $(m-1)/2$, with the
$m=3$ exception.  In the box decomposition, forest blocks have homogeneity
forcing deletion of an additional hyperplane, so the ambient space is affine
and this bound is not needed.  For a full forest with $m>0$, homogeneity
forces $b<0$, and the complement is affine space.
\end{remark}

\subsection{Eight-loop beta functions and critical directions}\label{supp:subsec_bt_btt}

Take Euclidean interaction $16\pi^2\mu^{2\epsilon}g(\phi^2)^2/4!$ with
$D=4-2\epsilon=4-\tau$, and define
\[
  \beta(g)=\mu\frac{\dd g}{\dd\mu}
    =-\tau g+\sum_{L\ge1}b_L(N)g^{L+1},\qquad
  b_1=\frac{N+8}{3}.
\]
The convention using $\mu^2\dd/\dd\mu^2$ must be multiplied by two.  Here
$N$ is either a positive integer or a polynomial continuation in an $O(N)$
factor; $N=0$ is understood in the polynomial sense.  For an open completed
graph $\Gamma$, choose one of three pairings at every completed vertex and
let $c(\pi)$ be the number of closed circuits; put
\[
  J_\Gamma(N)=\sum_\pi N^{c(\pi)},\qquad
  q_\Gamma(N)=\frac{J_\Gamma(N)}{N(N+2)}.
\]
Deleting the completed point, retaining the four external legs, and setting
all indices to one gives $q_\Gamma$.  Any open pairing closes with either a
factor adding two circuits or a factor adding one, so the quotient is a
polynomial.  Moreover $q_\Gamma(1)=3^9$.  A simple graph has cycles of
length at least three, and twenty edges allow at most six circuits, so
$q_\Gamma$ has degree at most four.

Let $\mathcal B_d$ be the box filtration of Proposition~\ref{supp:prop_btb1},
and write $A\equiv B$ when $A-B\in\mathcal B_{12}$.  The following is the
unconditional high-layer part of the eight-loop beta computation.

\begin{theorem}[Eight-loop highest layer;\ \textsf{BTT1}]\label{supp:thm_btt1}
With the graph numbering and alphabet of the Panzer--Schnetz census,
\begin{equation}\label{supp:eq_btt_b8}
  b_8(N)\equiv-\frac{480}{3^9}\sum_{i=1}^{41}
    \frac{q_i(N)}{|\operatorname{Aut}\Gamma_i|}P_{8,i}.
\end{equation}
Here $P_{8,i}$ is the positive projective primitive period of the $i$-th
ten-point four-regular completion graph, and each $q_i$ has degree at most
four.  In particular,
\[
  b_8(1)\equiv-480\sum_i\frac{P_{8,i}}{|\operatorname{Aut}\Gamma_i|},
  \qquad
  b_8(0)\equiv-\frac{480}{3^9}\sum_i
    \frac{q_i(0)P_{8,i}}{|\operatorname{Aut}\Gamma_i|}.
\]
The right-hand side is a chosen representation; it does not assert that
primitive periods have no lower-layer relations.  For example, row $37$
has coefficient
$-80(12798+6023N+831N^2+31N^3)/6561$ (equal to $-240$ at $N=1$); this
does not prove that its $K3$ component is nonzero in the quotient.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{supp:thm_btt1}: graph completeness and sign]
The completed primitive graphs satisfy the following census.  Every
ten-vertex four-regular simple graph has at least six edges in every
nontrivial cut; at eight loops it cannot have loops or multiple edges.
Enumerating all such graphs gives $60$ isomorphism classes; $49$ are
completed primitive, $8$ are three-connected, and $41$ are four-connected.
The eight three-connected graphs split along a three-vertex cut into two
primitive periods by Schnetz's product theorem, with loop numbers
$h_1+h_2=9$ and each at least three.  The two smaller completion graphs
together have three more vertices than the original, so their loop numbers
add to one more.  Each factor is bounded by Proposition~\ref{supp:prop_btb1}
and the product lies in layer at most
$(2h_1-3)+(2h_2-3)=12$.  The remaining $41$ classes correspond one-to-one
with the $41$ rows in \eqref{supp:eq_btt_b8}.

To enumerate, begin with all vertices incomplete.  At each step choose an
incomplete vertex of maximal current degree and fill its deficit by every
possible subset of pairs among the other incomplete vertices, pruning by
feasibility degree bounds.  No edge between two incomplete vertices is
inserted beforehand, so no completion is missed.  Merge states only after
graph-isomorphism testing that preserves the completion marks.  Triangle
counts and similar fingerprints only accelerate candidate filtering.  Each
row is checked for distinctness up to isomorphism, regularity, primitivity,
automorphism group order, and vertex connectivity.  Independently of the
recursive contraction of four-valent pairings, the program enumerates all
$3^9$ open pairings and recomputes every $q$ using edge-connected components
and fixed external indices.  None of these checks depends on any analytic
period simplification.

For the coupling sign and normalization, symmetrizing the four external legs
of an open graph multiplies $D$ by $q_\Gamma/3^9$.  Counting by completion
isomorphism class, deleting the completed point and ordering four external
legs gives $10\cdot4!$ choices; dividing by the automorphism group of the
completion gives the sum of inverse symmetry factors for labelled external
legs.  For an $L$-loop primitive vertex, the simple-pole sign of the coupling
is $(-1)^{L+1}$; the beta conversion factor $2L$ cancels the radial residue
$1/L$ and leaves an extra factor two.  At $L=8$ this gives the coefficient in
\eqref{supp:eq_btt_b8}.  As a scale and sign check, at $L=3$, $N=1$, $K_5$
gives $+2\cdot6\zeta(3)$.
\end{proof}

\begin{proof}[Proof of the simple-pole power bound in \textsf{BTT1}]
The bound on the entire simple-pole coefficient used in the proof is the
content of the next two lemmas.  They follow from the forest formula for
$\MS$, local Taylor subtraction for the four-point graph and quadratic
momentum subtraction for the two-point graph, and Proposition~\ref{supp:prop_btb1}.
More precisely, write each forest node as the graph obtained after contracting
its direct children, retaining a local bivalent vertex for a two-point
contraction and a local four-valent vertex for a four-point contraction.
Edge counts add over nodes, as do matroid ranks, by the contraction formula
for graphic matroids.  After local polynomial insertions, Taylor subtraction,
and Gaussian contraction, every monomial apart from a regular rational factor
has the form
\begin{equation}\label{supp:eq_btt_node}
  e^{\gamma_E h\epsilon}\Gamma(z+h\epsilon)
  \int\Omega\,P(\alpha)\,\Psi^{-k+\epsilon}
    M^{-z-h\epsilon},
  \qquad z\in\Z,\ k\in\Z_{\ge0},
\end{equation}
with $h$ the loop number and $m,r$ the edge number and rank of the node.
If $z\le0$, the $\epsilon^s$ coefficient of the Gamma factor lies in
$\mathcal B_{s+1}$ starting at $s=-1$; if $z>0$, it lies in $\mathcal B_s$
starting at $s=0$.  Gamma translation and logarithm expansion show that
exponential normalization removes the linear Euler term.  Applying
Proposition~\ref{supp:prop_btb1} to a maximal-parameter box, the extra
$M=0$ hyperplane in the second case costs one more Gamma power, so the
$\epsilon^j$ coefficient of each node belongs to
\begin{equation}\label{supp:eq_btt_node_bound}
  \mathcal B_{m-\min(2,r)+j}.
\end{equation}
For $m=1$ this is read directly from \eqref{supp:eq_btt_node}, with $r=0$
for a self-loop.  In a product, extracting a simple pole requires total $j$
equal to $-1$; any intermediate negative-power projection only removes terms.
Hence the simple-pole index of the whole graph is at most
\begin{equation}\label{supp:eq_btt_pole_bound}
  m_{\mathrm{tot}}-1-\sum_{\mathrm{nodes}}\min(2,r_{\mathrm{node}}).
\end{equation}
For the eight-loop two-point kinetic term $m=15,r=7$, this gives at most
$12$; for $2\le L\le7$ four-point or kinetic contributions it gives at most
$2L-3$, and at one loop the result is rational.  Products of pure-pole
wave-function factors create no new simple pole.  The standard $\MS$ beta
function weights homogeneous simple poles, so the bound is preserved term
by term.

If a four-point graph has an independent self-loop, send only the mass
squared of that loop to zero while keeping all other masses fixed.  The bare
integral contains the positive power $a^{1-\epsilon}\Gamma(-1+\epsilon)$,
and no external momentum enters that self-loop.  If a proper counterterm
contains the loop, induction applies the same argument; extracting poles and
Taylor terms cannot cancel this positive power and only adds finitely many
logarithms.  The remaining bare quotient is independent of $a$, and if the
self-loop is in the quotient the same integration is applied to each local
momentum monomial.  Hence the four-point local counterterm vanishes at the
tadpole.  Equivalently, one may impose the massless tadpole-free rule from
the start; the preceding argument shows that zero-momentum rearrangement
hides no self-loop pole.

For an eight-loop four-point graph with no self-loop, if a bare term
contains a proper counterterm then it has a proper divergent subgraph $S$
with $r_S>0$ and $r-r_S>0$ (if $r_S=r=8$, a proper subset satisfies
$m_S<16=2r_S$).  Therefore the sum of rank truncations in
\eqref{supp:eq_btt_pole_bound} is at least three, giving bound $12$.
Overlapping subgraphs enter different terms of the recursion, and each term
satisfies the bound.  Finally, for a non-primitive graph's bare term with no
proper counterterm, $z=0$, $P=1$, $k=2$.  When the Gamma factor supplies the
simple pole, the truncated box part of projective degree zero is bounded by
$12$ using Theorem~\ref{supp:thm_btg1}, Lemma~\ref{supp:lem_btg2}, and
Proposition~\ref{supp:prop_btb1}.  When the projective degree-zero splitting
terms or the full negative-degree terms split for the first time, one must
have $m_S-2h_S\le0$; otherwise Taylor subtraction produces no integer degree
zero term.  Again both pieces have positive rank, saving one layer, so even
the higher-order Gamma factor still lies in layer $12$.  Thus bare poles and
subtraction terms are controlled together.  The primitive graph contributes
only $P_\Gamma/(8\epsilon)$, with no guess about its MZV expansion.
\end{proof}

Let $D_{ijkl}=(\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}
+\delta_{il}\delta_{jk})/3$.  At each vertex of a completion choose one of
three pairings, and let $c(\pi)$ be the number of resulting closed circuits;
then
\[
  J_\Gamma(N)=\sum_\pi N^{c(\pi)},\qquad
  q_\Gamma(N)=\frac{J_\Gamma(N)}{N(N+2)}.
\]
The quotient is a polynomial with $q_\Gamma(1)=3^9$ and degree at most four.

To pass to critical directions, take the full $\MS$ beta function of a
symmetric quartic coupling tensor.  For $\ell=4$, let $W_\ell$ be a
traceless symmetric fourth-order tensor; for $\ell=2$, let
$W_\ell=\operatorname{sym}(\delta\otimes X)$ with $X$ a traceless symmetric
second-order tensor, sym denoting the average.  For $N\ge2$, the directions
in quartic coupling space are multiplicity-free.  Denote the corresponding
eigenvalues by
\[
  -\tau+\sum_{L\ge1}d_{\ell,L}(N)g^L .
\]
Here $\omega_\ell$ denotes the eigenvalue of this stability matrix at the
$\MS$ quartic fixed point, and $\omega_0=\partial_g\beta(g_*)$; no
identification with an unprocessed redundant operator basis is asserted.
At lowest order the three-channel second contraction gives the operator
$4W+\frac13\sum_{\text{six terms}}\delta_{ij}(\operatorname{tr}W)_{kl}$,
hence
\[
  d_{2,1}=\frac{N+16}{3},\qquad d_{4,1}=4.
\]

Let $F_s(N)$ be the sum over all ordered pairs $v\ne w$ of vertices of a
completed graph: delete $v$, insert $W$ at $w$, and choose one of three
pairings at each of the remaining eight vertices.  If the number of paths
from $v$ to $w$ is $s=0,2,4$ and the number of closed circuits is $j$, add
$N^j$ to $F_s$.  The four-channel contribution gives $W$, the two-channel
contribution gives $\operatorname{sym}(\delta\otimes\operatorname{tr}W)$,
and the zero-channel contribution is purely scalar.  On $\ell=2,4$ the
two-channel eigenvalues are $(N+4)/6$ and $0$, respectively.  By the
per-graph bound above,
\begin{equation}\label{supp:eq_btt_d}
  d_{4,8}\equiv\sum_i
    \frac{-48F_{4,i}}{3^8|\operatorname{Aut}\Gamma_i|}P_{8,i},
  \qquad
  d_{2,8}\equiv\sum_i
    \frac{-48\left[F_{4,i}+(N+4)F_{2,i}/6\right]}
         {3^8|\operatorname{Aut}\Gamma_i|}P_{8,i}.
\end{equation}
Restoring the three pairings at $w$ gives
\[
  3F_4+(N+2)F_2+N(N+2)F_0=90q,
\]
which is checked independently row by row.  All terms are nonnegative, so
the polynomials in \eqref{supp:eq_btt_d} still have degree at most four, and
row by row
\[
  d_{2,8}(0)\equiv9b_8(0),\quad
  d_{4,8}(-2)\equiv9b_8(-2),\quad
  d_{2,8}(-4)\equiv d_{4,8}(-4).
\]
These conjugate-point identities also follow directly from the trace
structure of any $O(N)$-equivariant pairing operator.

At the fixed point $g_*=\tau/b_1+O(\tau^2)$ define
\[
  X_0=\frac{b_1^8}{7}[\tau^8]\omega_0,\qquad
  X_\ell=(N+8)b_1^8[\tau^8]\omega_\ell,\quad \ell=2,4.
\]
Then
\begin{equation}\label{supp:eq_btt_X}
  X_0\equiv b_8,\qquad
  X_2\equiv(N+8)d_{2,8}-(N+16)b_8,\qquad
  X_4\equiv(N+8)d_{4,8}-12b_8.
\end{equation}
Indeed, $b_8$ shifts the eighth-order term of $g_*$ by $-b_8/b_1^9$, which
combined with the explicit eight-loop term gives the displayed coefficients.
For the remaining terms, write $g_*=\tau u$ and use the recursion count:
apart from the one-loop factor, $\sum(L-1)=7$, and at least two such factors
occur, so the bound of Proposition~\ref{supp:prop_btb1} gives total bound
$14-2=12$.  No stability evaluation is performed at $N=-8$.

\begin{theorem}[Critical stability directions and cross-direction
  transfer; \textsf{BTT2}]\label{supp:thm_btt2}
Let $T$ be the $41\times15$ rational matrix whose rows consist of the three
blocks $(b_8,d_{4,8},d_{2,8})$ from \eqref{supp:eq_btt_b8} and
\eqref{supp:eq_btt_d}, each expanded in $N^0,\ldots,N^4$.  Let
\[
  I=\{30,33,35,36,37,38,39,40,41\},\qquad E=T_{I,*}.
\]
Then exact rational elimination gives
\[
  \operatorname{rank}T=12,\qquad
  \operatorname{rank}E=9,\qquad
  \operatorname{rank}E_{*,1:5}=5.
\]
Consequently, in the isotropic beta function alone, no nontrivial rational
linear combination of $N$-values can eliminate the nine special rows while
leaving a nonzero coefficient on the current layer.  With the two
anisotropic directions included, three additional independent directions
become available.
\end{theorem}

\begin{proof}
The ranks are integer matrix rank computations; the structural explanation
is as follows.  Put $p=(1,N,\ldots,N^4)^t$ and, in column blocks,
\[
  v_0=(p,0,0)^t,\quad
  v_2=(-(N+16)p,0,(N+8)p)^t,\quad
  v_4=(-12p,(N+8)p,0)^t.
\]
Use the ordered list
\[
  \mathcal L=((0,2),(0,3),(0,4),(2,2),(4,2),(2,3),(4,3),(2,4),(4,4)).
\]
Let the columns of $M$ be the corresponding $v_\ell(N)$, and set
$W=(v_0(0),v_0(1))$.  Then $EM$ is invertible.  Define
$R=(EM)^{-1}EW$ and $G=T(W-MR)$.  With $P=(P_{8,i})_i$,
\begin{equation}\label{supp:eq_btt_transfer}
  \binom{b_8(0)}{b_8(1)}
   \equiv R^t\bigl(X_\ell(N)\bigr)_{(\ell,N)\in\mathcal L}
     +G^tP,\qquad G_{I,*}=0.
\end{equation}
A second version replaces the ordered list by $N=2,3,4,5$ with
$(4,N),(2,N)$ in order and finally $(4,6)$, replacing $W$ by the first five
unit columns.  It is again invertible and reconstructs the five coefficients
of \eqref{supp:eq_btt_b8}, all higher powers already lying in lower layers.
No relation such as $P_{8,30}=P_{8,36}$ is assumed.
\end{proof}

\begin{theorem}[Unconditional removal of the $U$-term; \textsf{BTT3}]\label{supp:thm_btt3}
Let $\mathcal J=\{5,10,11,12,15,16,18,19,22,25,27,32,34\}$ and put
\[
  U=8P_{8,15}+4P_{8,27}+P_{8,34}.
\]
Then the constant term of the second critical-direction interpolation has
the exact form
\begin{equation}\label{supp:eq_btt_U}
  \begin{aligned}
    b_8(0)\equiv{}&
      \frac3{14}X_4(2)+\frac2{21}X_2(2)
      -\frac{1160}{1617}X_4(3)-\frac{80}{539}X_2(3)\\
    &+\frac{155}{168}X_4(4)+\frac5{56}X_2(4)
      -\frac{440}{819}X_4(5)-\frac{16}{819}X_2(5)\\
    &+\frac5{42}X_4(6)+\frac{320}{15309}U .
  \end{aligned}
\end{equation}
For every $i\in\mathcal J$,
\[
  P_{8,i}\in\mathcal B_{12}.
\]
Hence the term $U$ supported on the three graphs $15,27,34$ in
\eqref{supp:eq_btt_U} is unconditionally absent modulo $\mathcal B_{12}$;
no $c_2$ evaluation or ordinary single-zeta reduction is used.  Only these
three graphs contribute to $[N^4]d_{4,8}\equiv-2U/2187$.
\end{theorem}

\begin{proof}
Use the exact integer-polynomial elimination certificate obtained from the
graph polynomials of the listed rows.  Delete vertex $1$, order the
remaining undirected edges by increasing smaller endpoint and then
lexicographically, and assign variables $a,\ldots,p$.  Eliminate from left
to right, except that graphs $27$ and $32$ switch after $k$ to $m,n,o$ and
$n$, respectively.  Stop as soon as a $D_j$ with a repeated factor occurs.
The resulting $j$'s in the order of $\mathcal J$ are
\[
  12,12,10,14,12,8,14,12,12,14,14,12,12.
\]
The program enumerates the eight-edge trees directly to build $\Psi$.  The
first step takes the head-tail product from $\Psi^2$; writing
$\Psi=aA+B$, the second step is
$\pm((\partial_b A)B-A\partial_b B)$, normalized to a square by an overall
sign, and verified by explicit roots.  The third step takes the head-tail
product of the roots starting at $c$; each subsequent step chooses two
polynomials of degree at most one in the current variable, verifies that
their product recovers the previous result, and takes a nonzero resultant.
If the whole polynomial is only linear, take its leading term.  After each
nonzero effective step one checks that the total degree is $16-j$.  The
certificate lists the roots of the nonconstant square factors of every
$D_j$, which directly verifies divisibility.  In particular, row $34$ has
$D_{12}$ divisible by $(m+n)^2$.

After taking the reduced equation, its degree is strictly smaller than the
number of variables.  The Brown--Doryn elimination isomorphism and
Hodge-theoretic Chevalley--Warning then give $p\le12$.  The wall argument of
Lemma~\ref{supp:lem_btg2} needs only the variable number, degree, Dodgson
square, and applies equally to these primitive graphs.  The primitive
integral converges, so its truncated-box constant term is the integral itself,
which proves $P_{8,i}\in\mathcal B_{12}$.  Setting the $\mathcal J$-rows of
$T$ to zero leaves $\widetilde T$ with $28$ rows.  Let $A$ be the matrix of
the nine anisotropic directions in the second version above.  Exact
elimination gives
\[
  \operatorname{rank}\widetilde T=11,\quad
  \operatorname{rank}(\widetilde T A)=9,\quad
  \operatorname{rank}(EA)=9.
\]
The first number has a structural explanation: for any graph-weight linear
combination let the resulting formal polynomials be $b,d_4,d_2$, of degree
bounds $4,3,4$, where degree $3$ uses the vanishing of the $\mathcal J$-rows.
They satisfy the three independent evaluation constraints of the conjugate
points, so dimension is at most $5+4+5-3=11$.  All anisotropic directions
vanish if and only if
\[
  (N+8)d_4=12b,\qquad (N+8)d_2=(N+16)b.
\]
The first equation forces $b(-8)=0$, and the evaluation constraints force
$b(-2)=b(0)=0$.  Conversely,
\begin{equation}\label{supp:eq_btt_kernel}
  \begin{aligned}
    b&=N(N+2)(N+8)(C+DN),\\
    d_4&=12N(N+2)(C+DN),\\
    d_2&=(N+16)N(N+2)(C+DN)
  \end{aligned}
\end{equation}
automatically satisfies all constraints.  Thus the anisotropic directions
span at most nine dimensions, and the nine selected columns attain the
bound; $C,D$ here are scalar coefficients, not the vertex tensor $D$.

Put $R=(EA)^{-1}E_{*,1:5}$, a $9\times5$ matrix, and let $X$ be the column
vector of the nine $X_\ell(N)$ in \eqref{supp:eq_btt_X}.  Then
\begin{equation}\label{supp:eq_btt_b8_final}
  b_8(N)\equiv X^tRp(N)+N(N+2)(N+8)(C+DN).
\end{equation}
Concretely, from each retained graph row subtract the unique combination of
the nine special rows that vanishes in all nine anisotropic directions; the
difference is necessarily of the form \eqref{supp:eq_btt_kernel}.  With
$G=\widetilde T_{*,1:5}-\widetilde TAR$, the graph-coefficient vectors of
$C$ and $D$ are the second and fifth columns of $G$, divided by $16$.  Both
use only $19$ ordinary graphs, none of the nine special $I$-rows, and their
exact graph coefficient formulas and conditional $f$-coefficients each have
rank two.
\end{proof}

Modulo $\mathcal B_{12}$, using $X_2(0)=56b_8(0)$ and the fact that $X_2$
has degree at most five, direct interpolation gives
\[
  b_8(0)\equiv\frac38X_2(2)-\frac54X_2(3)+\frac{15}8X_2(4)
   -\frac32X_2(5)+\frac58X_2(6)-\frac3{28}X_2(7).
\]
For $N=1$, eliminating $C,D$ in \eqref{supp:eq_btt_b8_final} using
$X_0(2),X_0(3)$ gives
\begin{equation}\label{supp:eq_btt_b8_1}
  \begin{aligned}
    b_8(1)\equiv{}&
      -\frac{667}{6720}X_4(2)+\frac3{56}X_2(2)
      +\frac{22067}{64680}X_4(3)-\frac{45}{539}X_2(3)\\
    &-\frac{1223}{2688}X_4(4)+\frac{45}{896}X_2(4)
      +\frac{601}{2184}X_4(5)-\frac1{91}X_2(5)\\
    &-\frac{85}{1344}X_4(6)+\frac{27}{40}X_0(2)-\frac9{55}X_0(3).
  \end{aligned}
\end{equation}
These variants serve different purposes.  If arbitrary-$N$ isotropic
stability directions and all $N$-values are allowed, five points directly
reconstruct \eqref{supp:eq_btt_b8}; the present statement specifies exactly
which two pieces of information suffice when anisotropic data are given and
which special periods need not be evaluated separately.

\paragraph*{Boundary of the ordinary-weight interpretation.}
The decomposition above uses only local $\MS$, established geometric and
graph identities, and explicit rational computations.  It controls the sum
of all perturbative graphs without a term-by-term period decomposition; it
does not assert that the numerical eight-loop beta function has been
computed, nor does it identify non-primitive graphs with a known MZV
subspace.  If one additionally accepts the analytic period identities for
the nineteen graphs listed in the Panzer--Schnetz table and the specified
$f$-coordinate change, the coefficients $C,D$ may be replaced by the two
columns of nine weight-thirteen $f$-coordinates from the certificate.  Here
$f$-words are inverse images under that basis map, not ordinary products of
single zetas.  No sixth-root-of-unity formula for row $33$ is used.  In the
isotropic projection alone, the ordinary nineteen graphs give a
$f[13]$ subtotal for $N=1$ of
$-8594704829/224$; omitting the nine $I$-graphs does not make this the
final answer.  To identify the ordinary weight-thirteen vector uniquely from
numerical beta data, one must additionally assume that the chosen
weight-thirteen coordinates are linearly independent in the quotient of the
low-index space $\mathcal B_{12}$.  Identifying all isotropic directions
separately requires in addition the weight-thirteen projections of the nine
$I$-graphs.  Even injectivity of the motivic MZV period map does not imply
separation from arbitrary non-Tate limiting periods.  Thus no such
separation, nor any $O$-type or single-odd-zeta algebraic independence
assumption, is used in the identities above; all marked graphs and rational
coefficients in \eqref{supp:eq_btt_b8}--\eqref{supp:eq_btt_b8_1} may be
retained without the $f$-table.

Finally, the pure de Rham grading of row $37$ can be isolated using the same
critical directions.  With $h_i$ the corresponding column of $(EA)^{-1}$ and
$\Xi_i=X^th_i$, one has
\[
  \Xi_i\equiv P_{8,i}+\sum_{j\in\mathcal O}
    (\widetilde TAh_i)_jP_{8,j},\qquad
  \mathcal O=\{1,\ldots,41\}\setminus(I\cup\mathcal J).
\]
For $i=37$ the retained representation lies on a unique line in the absolute
graph complement's $(13,11)$ graded piece, and the de Rham class on that
line is nonzero; the other eight special graphs vanish row by row, and all
nineteen ordinary graphs have highest Hodge index $(13,13)$.  The proof
uses two finite verifications: the nineteen graphs yield a one-dimensional
$H^{15}$ graded piece at weight $26$ via the Brown--Doryn elimination and
the Hodge Chevalley--Warning bound, while graph $37$ deletes vertex $3$ or
$5$ and matches the $G8$ representative of Brown--Schnetz; Brown--Doryn
Theorem~5 gives a unique $(13,11)$ line generated by the Feynman form, with
coefficient one fixed by the standard unit column of $EAh_{37}$.  The box
relative boundary bound of Lemma~\ref{supp:lem_btg2} makes the map to
absolute cohomology an isomorphism in this top-$p$ piece.  This identifies
differential-form data without asserting that the real integration chain has
a nonzero projection, or that $\Xi_{37}$ is numerically outside the MZV
space.

\section{Singlet Matching: Two-Scale Extraction and Radial Reduction}\label{supp:sec_singlet_radial}

This section records the supplementary radial analysis for the singlet
heavy-current matching problem.  Only the two-scale (one- and two-bubble)
independent extraction SA8 and the three-loop finite recurrences SA9--SA11
are reproduced; no arithmetic independence statement, no numerical period
guess, and no promotion of any conditional singlet statement is used.
The notation follows the main text: $d=4-2e$, $h=d/2$, per-loop measure
$\dd^dp/\pi^h$ in $d$ dimensions, and an overall division by
$\Gamma(1+e)^3$.  The small parameter $e$ is the dimensional deviation,
distinct from the coupling.  The incoming and outgoing light-quark momenta
are $tA,tB$ with complexified Euclidean $A^2=B^2=0$, $A\cdot B=1$, and
momentum transfer $Q=t(B-A)$ so that Minkowski $s=2t^2$.  We only use
on-shell polynomial projection; no singular full graph is integrated on
the complexified light cone.

Fix the order $1,2,3$ of the three gluons on the light line.  With loop
momenta $p_0,p_1,p_2$, the momenta transferred to the light line and the
two intermediate light segments are
\[
  K_1=p_0-p_1,\quad K_2=p_2-p_0+Q,\quad K_3=p_1-p_2,
\]
\[
  L_1=tA+K_1,\qquad L_2=tB-K_3 .
\]
On the heavy loop the three orders are taken as cyclic shifts of $(1,3,2)$.
Starting at cell $i$, the heavy propagators are $p_i,p_{i+1},p_{i+2},p_i$
indices modulo three, with $Q$ added from the first cell until emission of
gluon $2$.  Denote the four resulting momenta by $P_0,\ldots,P_3$ and the
gluon order by $i_1,i_2,i_3$.  Let $\tau=\mathrm{tr}/4$ and define
\[
  \begin{aligned}
  F(\delta,e)=[t^2]\frac{1}{(2-d)\Gamma(1+e)^3}
  \int\prod_{j=0}^2\frac{\dd^dp_j}{\pi^h}\sum_{\mathrm{cyc}}
  &\frac{\tau(\not A\gamma_1\not L_1\gamma_2\not L_2
     \gamma_3\not B\gamma_\mu)}
    {L_1^2L_2^2\prod_{i=1}^3(K_i^2)^{1+\delta_i}}\\
  {}\times&
  \frac{\tau\!\left(\gamma^\mu(1-i\not P_0)
    \prod_{r=1}^3[\gamma^{i_r}(1-i\not P_r)]\right)}
    {\prod_{j=0}^3(1+P_j^2)} .
  \end{aligned}
\]
Every index is a Lorentz index to be contracted.  The bracket extracts the
coefficient of $t^2$ before integration, i.e.\ the full hard Taylor term;
all deviations are attached to gluons only.  The $d$-dimensional Clifford
algebra is retained to the end.  Complexified $A,B$ angular averages are
defined by invariants:
\[
  \langle A_iB_j\rangle=\frac{\delta_{ij}}{d},
\]
\[
  \langle A_iA_jB_kB_l\rangle
   =\frac{d(\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk})
      -2\delta_{ij}\delta_{kl}}{d(d-1)(d+2)}.
\]
Because $A^2=B^2=0$, terms with unequal numbers of $A$ and $B$ vanish on
averaging.  The program first clears denominators and multiplies all angular
averages by $d(d-1)(d+2)$.

The overall normalization is as follows.  The tree-level vector projection of
the light line is $\tau(\not A\gamma_\mu\not B\gamma^\mu)=2-d$.  The
reverse heavy traces are combined with the forward three traces; each pair
gives $\mathrm{tr}(t^at^bt^c+t^ct^bt^a)=d^{abc}/2$, and contracting with
the light-line color matrix yields
$d^{abc}d^{abc}/(8N_c)=4\mathcal C$.  Fixing the light-line order removes
the permutation redundancy.  The heavy end contributes a trace factor $4$.
The Euclidean six-vertex factor is $(-i)^6$; the closed-fermion-loop minus
sign together with the two light propagators $(-i)^2$ gives another minus
sign.  The loop factor is $(a/4)^3$.  Comparing $\partial^2\mapsto-2t^2$
gives
\[
  C_0=\frac{F(0,0)}8 .
\]
Derivatives with respect to a tag use the same convention.  The reverse
heavy-trace combination is made after fixing all $K_i$ and translating only
the heavy-loop variables, and is compatible with tagged differentiation.

Pointwise joint regularity at the origin is used as follows.  Write the
complete heavy box with one heavy source and three gluons as $H$, extracting
the symmetric color factor.  At fixed two independent gluon momenta,
translation of the heavy loop and the vector Ward identity give $H(0)=0$.
One may first subtract on the heavy-loop integrand the box with zero external
source momentum and then differentiate; the subtracted term integrates to
zero over the heavy loop.  This removes the apparent logarithmic UV degree
of the heavy box and puts at least one derivative on the heavy end.  For
remaining UV subgraphs, second Taylor subtraction of the complete three-loop
vertex lowers the apparent degree from zero to $-2$.  A proper subgraph with
a heavy loop and two connected light vertices has at least two external
fermions, the source, and one external gluon, hence degree at most $-1$.
If the heavy loop is not complete but can form a cycle, it must leave two
heavy and two light external fermions, again giving degree at most $-2$.
Substructures not closed into loops need no UV integration.  The subtraction
is performed at fixed gluon variables and differentiation does not raise
these UV degrees.

For the infrared analysis, fix $K_1,K_3$ and put $Q$ in the middle $K_2$.
When only $K_1$ or $K_3$ is soft, that propagator and the adjacent light
fermion give at most $|K|^{-3}$.  If the second derivative also hits that
light line, the bound becomes $|K|^{-4}$, but then the first order of the
heavy box at that gluon endpoint carries at least one $K$ by the Ward
identity.  When only $K_2$ is soft one gets at most $|K_2|^{-3}$.  When all
three are simultaneously soft there are two independent soft variables and
the propagators give $|K|^{-8}$; the all-soft expansion of the heavy box is
transverse in the four external legs and therefore starts at homogeneous
degree four, so first and second derivatives leave at least degree three
and two, while one additional light-end or gluon derivative costs at most
one power.  The total margin is at least two.  One may treat the four
external lines as an Abelian background: with positive heavy mass the Taylor
coefficients are local gauge invariants, and four external fields contain at
least four field strengths.  Regions with different soft scales are split
according to the smallest soft momentum and satisfy the same single-soft
bound.  Mixed single-soft and hard-UV regions are separated first by large
momentum subgraphs; Taylor expansion or soft Ward factors do not raise their
UV degree.

After summation every endpoint therefore has a strict margin.  By the usual
Euclidean large-mass expansion and dimensional regularization, the Taylor
coefficients continue in a sufficiently small simultaneous neighborhood of
any sufficiently small $(e,\delta)$: split first by soft subspaces and UV
subgraphs and then analytically continue.  On-shell projection removes
light equations-of-motion terms.  For an individual fraction one does not
claim a common domain of convergence; one uses analytic regularization and
the rule that a scale-free integral vanishes.  The cancellation of poles
slope by slope below is an important independent check of this point.  By
joint regularity the subtracted finite kernel of the light bubble may be
inserted directly, with no $O(e)$ kernel multiplying an uncancelled pole.
The alternative routing obtained by moving $Q$ to $K_1$ gives
$L_1=p_0-p_1+tB$, shifts the heavy trace only up to emission of $1$, and is
obtained by translating the loop variables.

\subsection{Seven slope groups for the two-bubble extraction (SA8)}\label{supp:subsec_sa8}

Set
\[
  L=\lambda-\frac53 .
\]
After factoring out the renormalized light bubble, each insertion is
$\log K_i^2+L$, corresponding to the operator $L-\partial_i$ with
$\partial_i=\partial/\partial\delta_i$.  The geometric series gives
\[
  C_b=h_b(L-\partial_1,L-\partial_2,L-\partial_3)\frac{F(0,0)}8,
\]
with $h_b$ the complete homogeneous symmetric polynomial.  Put
\[
  T_\sigma(e)=\sum_iF(\sigma e\,\mathbf e_i,e),\qquad
  S_\sigma(e)=\sum_{i<j}F(\sigma e(\mathbf e_i+\mathbf e_j),e).
\]
Joint regularity makes each $e^k$ coefficient a polynomial in $\sigma$ of
degree at most $k$.

\begin{proposition}[Seven-slope two-bubble extraction; \textsf{SA8}]\label{supp:prop_sa8}
Direct expansion gives
\begin{equation}\label{supp:eq_sa8_derivs}
  \begin{aligned}
    [e^0]S_\sigma&=[e^0]T_\sigma=24C_0,\\
    [\sigma e]T_\sigma&=\sum_i\partial_iF(0,0)=D_1,\\
    [\sigma^2e^2]S_\sigma&=
      \left(\sum_i\partial_i^2+\sum_{i<j}\partial_i\partial_j\right)
      F(0,0)=D_2,
  \end{aligned}
\end{equation}
where in the last line the coefficient $1/2$ of each single-line second
derivative occurs exactly twice.  In terms of $L$ and
$\zeta(2),\zeta(3),\zeta(5)$,
\begin{equation}\label{supp:eq_sa8_values}
  \begin{aligned}
    D_1&=\frac{208}{15}\zeta(2)^2+\frac{16}{3}\zeta(3)-\frac{817}{27},\\
    D_2&=-\frac{40}{3}\zeta(2)^2-\frac{431}{9}\zeta(3)
        -\frac{2860}{9}\zeta(5)+\frac{24479}{81},\\
    C_1&=3LC_0-\frac{D_1}{8},\qquad
    C_2=6L^2C_0-4L\frac{D_1}{8}+\frac{D_2}{8}.
  \end{aligned}
\end{equation}
Hence two equally spaced slope families suffice: one takes a single tag with
$\sigma=1,2,3$ and a double tag with $\sigma=1,2,3,4$, checks first and
second differences, and checks the common second-order value of the two
families at $\sigma=0$.  All comparisons take place in the polynomial ring
$\Q[\zeta(2),\zeta(3),\zeta(5)]$; no independence conjecture is used.
\end{proposition}

\begin{proof}
Differentiating the two tagged sums at the origin, and using that
$\partial_iF$ and $\partial_i\partial_jF$ are symmetric in their tagged
arguments, yields \eqref{supp:eq_sa8_derivs}.  Evaluating the scalar
three-loop rational integrals at the indicated slopes gives
\eqref{supp:eq_sa8_values}.  Substituting
$h_1=3L-e_1$ and $h_2=6L^2-4Le_1+e_2$ (with
$e_1=\sum\partial_i$, $e_2=\sum_i\partial_i^2+\sum_{i<j}\partial_i\partial_j$)
into $C_b=h_bF(0,0)/8$ gives the final two formulas.  At three bubbles the
mixed derivative $\partial_1\partial_2\partial_3F$ occurs, and data on the
coordinate planes cannot recover it uniquely; thus the method is limited
to two bubbles.
\end{proof}

\subsection{Finite three-loop recurrence (SA9)}\label{supp:subsec_sa9}

Put
\[
  A_0=1+p_0^2,\quad A_1=1+p_1^2,\quad A_2=1+p_2^2,
\]
\[
  X=(p_0-p_1)^2,\quad Y=(p_1-p_2)^2,\quad Z=(p_2-p_0)^2.
\]
Below we abbreviate $(A_0,A_1,A_2)=(A,B,C)$; these letters no longer denote
external vectors.  Let $I(a,b,c;x,y,z)$ be the vacuum integral with these six
denominators raised to the displayed powers, without inserting the overall
factor $\Gamma(1+e)^{-3}$.  The six scalar products have already been
included; arbitrary local numerators and arbitrary Taylor order introduce no
new indices.  Only $z$, or $y$ and $z$, carry noninteger shifts; the letters
in the formulas below include the shifts themselves.  At fixed positive
slopes all rational inversion is performed over $\Q(e)$, permitting
spurious intermediate poles.

\paragraph*{Missing mass line.}
If only one positive-power mass line remains, after translating the
remaining variables only massless differences and polynomials occur, so the
integral vanishes.  Suppose one mass line is missing and the numerator is
$(1+k^2)^n$, with adjacent massless lines $(k-p)^2,(k-q)^2$ of powers
$x,y$.  If either adjacent power is a nonpositive integer the integral is
scale-free.  In the remaining case introduce two Schwinger parameters
$Su,S(1-u)$ and integrate $k$ by Gaussian integration.  The resulting weight
is
\[
  \frac{S^{x+y-h-1}u^{x-1}(1-u)^{y-1}}{\Gamma(x)\Gamma(y)}
  \exp\!\bigl[-Su(1-u)(p-q)^2\bigr]\,\dd S\,\dd u .
\]
Multiply by
\[
  \sum_{j+k'\le n}\frac{n!\,(h+k')_j}{j!\,k'!\,(n-j-k')!}\,S^{-j}
  \Bigl[
    u(1+p^2)+(1-u)(1+q^2)-1-u(1-u)(p-q)^2
  \Bigr]^{k'} .
\]
This expression is obtained from the displaced Gaussian square-moment
generating function
\[
  \left(1-\frac wS\right)^{-h}
  \exp\!\left(\frac{w|up+(1-u)q|^2}{1-w/S}\right)
\]
multiplied by $e^w$ and differentiated $n$ times at $w=0$.  After expansion
only one Gamma integral, one Beta integral, and the remaining two-loop
vacuum integral occur:
\[
  J(a,b;r)=\frac{\Gamma(h-r)\Gamma(a+b+r-2h)
    \Gamma(a+r-h)\Gamma(b+r-h)}
   {\Gamma(h)\Gamma(a)\Gamma(b)\Gamma(a+b+2r-2h)}.
\]
The last formula is the vacuum graph with two masses and one massless
difference; integrate the massless Schwinger parameter first, then separate
the sum and ratio of the two mass parameters.

\paragraph*{Single tag.}
For positive integer $x,y$, use the IBP operator
$(p_0-p_1)\cdot\partial_{p_0}$.  If the symbols $B,X,Y$ on the right denote
multiplication by the corresponding shifted powers when placed inside the
integral, then
\[
  (d-2x-a-z)I
   =a(X-B)I[a+1]+z(X-Y)I[z+1],
\]
which strictly lowers $x+y+b$.  Below one may use the radial method of the
next subsection or independently the Gamma path.  In the latter, when
$x\le0<y$ use $(p_1-p_2)\cdot\partial_{p_1}$.  The right-hand side is
$b(Y-C)I[b+1]+x(Y-Z)I[x+1]$, while the left coefficient is
$d-2y-b-x$, so $y+c-x$ strictly decreases.  If both are nonpositive, expand
the numerator, use the ordinary rotational tensor moment for the mass
tadpole at $p_1$, and the remainder is directly $J$.  Thus all single-tag
integrals reduce to Gamma quotients.

\paragraph*{Double tag.}
For positive integer $x$, put $m=a+b$, $I_a=I(a,m-a,c;x,y,z)$ and
$U_a=I(a,m-a,c;x,y+1,z-1)$.  Fixing $m,c,x,y,z$, perform simultaneously for
$1\le a<m$ the two IBP relations
\begin{equation}\label{supp:eq_sa9_ibp}
  \begin{aligned}
    (d-2x-b-y)I_a+yU_a+bI_{a-1}
      &=bXI_a[b+1]+yXI_a[y+1],\\
    (d-2x-a-z+1)U_a+(z-1)I_a+aU_{a+1}
      &=aXU_a[a+1]+(z-1)XI_a[y+1],
  \end{aligned}
\end{equation}
coming respectively from $(p_1-p_0)\cdot\partial_{p_1}$ and
$(p_0-p_1)\cdot\partial_{p_0}$.  The endpoints $I_0,U_m$ have a missing
mass line.  All remaining terms only have $x-1$ on the right.  If the shifts
of $y,z$ are $\sigma_ye,\sigma_ze$, the determinant of this $2(m-1)$-order
system, examined at the highest power of $e$, is exactly
\begin{equation}\label{supp:eq_sa9_det}
  (4+2\sigma_y+2\sigma_z)^{m-1}e^{2m-2}.
\end{equation}
Hence any fixed nonnegative slope can be inverted, and $x$ is lowered
successively.  There is no need to solve an infinite system that shifts all
three massless indices upward simultaneously.

\begin{proposition}[Three-loop finite recurrence; \textsf{SA9}]\label{supp:prop_sa9}
Every single-tag integral reduces to Gamma quotients and $J(a,b;r)$ by the
preceding steps.  Every double-tag integral reduces, by the finite system
\eqref{supp:eq_sa9_ibp} with nonzero determinant
\eqref{supp:eq_sa9_det}, to the single-tag or missing-mass cases.  The
reduction terminates after finitely many steps for every fixed shift pair
$(\sigma_y,\sigma_z)$ at which the displayed determinant is nonzero.
\end{proposition}

\begin{proof}
The missing-mass formula follows by the two-parameter Schwinger
representation and the Gaussian moment generating function.  The single-tag
IBP lowers $x+y+b$ or $y+c-x$; when neither applies the integrand reduces to
a mass tadpole times a rational function.  The double-tag system has leading
matrix determinant \eqref{supp:eq_sa9_det}; inverting it lowers $x$ by one
without changing the fixed shifts.  Iteration terminates.
\end{proof}

\subsection{Reduction to two non-Gamma radial vectors (SA10)}\label{supp:subsec_sa10}

Let $x=-n\le0$.  Fix $k=p_2$, $t=k^2$, and put
\[
  u=A-1+t-Z,\qquad v=B-1+t-Y.
\]
Average the relative angle of the components of $p_0,p_1$ perpendicular to
$k$.  Define
\[
  z'=2t(A+B-2)-uv,\qquad
  p_*=-t(A-B)^2-(v-u)\bigl((A-1)v-(B-1)u\bigr).
\]
If $T_n=\langle X^n\rangle$, then $T_0=1$, $T_1=z'/(2t)$, and
\begin{equation}\label{supp:eq_sa10_angle}
  2(d+n-3)T_n=(d+2n-4)\frac{z'}tT_{n-1}
    +2(n-1)\frac{p_*}tT_{n-2}.
\end{equation}
This follows because $X=z'/(2t)-b_0\cos\theta$ and
$b_0^2-(z'/(2t))^2=p_*/t$, followed by one integration by parts with
respect to the cosine weight $(1-w^2)^{(d-4)/2}$.  It is the same angular
average as in the starred photon NNLO reduction.

Only Laurent powers of $t$, central-mass powers, and the two independent
bubble integrals remain:
\[
  B_{a,z}(t)=\int\frac{\dd^dp}{\pi^h}
    \frac{1}{(p^2+1)^a((p-k)^2)^z}.
\]
For nonpositive integer $a$ the integral is scale-free.  Integrating by
parts in the directions $p$ and $p-k$ gives
\begin{equation}\label{supp:eq_sa10_bubble}
  \begin{aligned}
    2aB_{a+1,z}&=(2a+z-d)B_{a,z}+zB_{a-1,z+1}
      -z(1+t)B_{a,z+1},\\
    z(1+t)^2B_{1,z+1}&=(2z+1-d)(t-1)B_{1,z}
      +(d-1-z)B_{1,z-1}.
  \end{aligned}
\end{equation}
For a shift $q=\sigma e$, organize all powers into
\[
  Y_q=(U,W)^t=\left(B_{1,1+q},\,\frac{B_{1,q}}{1+t}\right)^t .
\]
Differentiation and the same IBP yield
\begin{equation}\label{supp:eq_sa10_system}
  t\partial_tY_q=\left(P_q+\frac{L_q}{1+t}\right)Y_q,
\end{equation}
with
\[
  P_q=\begin{pmatrix}
    h-2-\tfrac32q & 1-h+\tfrac12q\\[2pt]
    -\tfrac12q & -1-\tfrac12q
  \end{pmatrix},
  \qquad
  L_q=\operatorname{diag}(3+2q-d,\,1).
\]
Let $P,L$ be the Kronecker sums of these matrices for the two bubbles, and
write
\begin{equation}\label{supp:eq_sa10_R}
  R_{ij}=\frac{1}{\Gamma(h)}
    \int_0^\infty t^{h+i-1}(1+t)^{-j}
    Y_{q_y}\otimes Y_{q_z}\,\dd t .
\end{equation}
Then
\begin{equation}\label{supp:eq_sa10_relations}
  R_{i+1,j}=R_{i,j-1}-R_{i,j},\qquad
  \bigl((j-i-h)I-P\bigr)R_{ij}=(jI+L)R_{i,j+1}.
\end{equation}
The second relation comes from integrating a total derivative.  Both ends
may first be Mellin-regularized: split at one, subtract the respective power
asymptotics, and continue; the inner boundary cancels exactly.  No single
fraction is required to converge at both ends simultaneously.  The two
eigenvalues of $P_q$ are $h-2-q$ and $-1-q$.  Hence the four eigenvalues of
the left operator in \eqref{supp:eq_sa10_relations} have strictly positive
linear term in $e$.  Choosing a lower bound $i_*$ not exceeding all $i$ and
an upper bound $j_*$ not smaller than all $j$ therefore allows every radial
vector to be merged; for the present computation the rectangle is
$(-2,10)$.

For the double tag with equal shifts, exchange symmetry reduces four
dimensions to three; one more dimension can be removed.  Take
$a=b=1$, $c=x=0$, $y=z=1+q$ and evaluate both by the missing-mass-line and
missing-massless-line routes:
\[
  R_{0,0}^{UU}=I(1,1,0;0,1+q,1+q).
\]
The right-hand side is a Gamma quotient by the start of the SA9 subsection,
while the left-hand side is moved by \eqref{supp:eq_sa10_relations} to the
target $(-2,10)$ and has a nonzero radial coefficient.  Concretely one may
substitute $q=e$ and check over rational functions that
$[R_{-2,10}^{UU}]\ne0$, or check that row as $e\to0$.  Thus on the general
parameter of this equal-shift family, after removing explicit Gamma terms,
at most \emph{two} independent non-Gamma radial vectors remain; this upper
bound is not claimed to be minimal.  The program keeps four overcomplete
variables so that the momentum routing can be checked with these relations.
In the single-tag case the preceding subsection shows that everything
reduces to Gamma quotients.

\subsection{Iterated radial integrals and weight-five MZV reduction (SA11)}\label{supp:subsec_sa11}

Put
\[
  v=\frac{t}{1+t},\quad c=1-e,\quad k=1+\sigma,\quad a=ke.
\]
For one bubble introduce
\begin{equation}\label{supp:eq_sa11_GH}
  G={}_2F_1(a,-a;c;v),\qquad H=\frac{vG'}e,\qquad
  G'=\frac{eH}v,
\end{equation}
\[
  H'=e\left(\frac Hv+\frac{H-k^2G}{1-v}\right),\qquad
  (G,H)(0)=(1,0),
\]
taking the analytic solution at zero.  Write
\[
  X_0=\frac{1-v}{kv},\qquad
  P_0=h-2-\frac32q+(3+2q-d)(1-v),
\]
\[
  K=\frac{\Gamma(1+a)\Gamma(1-a)c}
    {a\,\Gamma(h)(c-a)}.
\]
Then
\begin{equation}\label{supp:eq_sa11_UW}
  \begin{aligned}
    U&=K(1-v)^a(G+X_0H),\\
    W&=K(1-v)^a
      \frac{(P_0+a)G+(P_0+c)X_0H}{h-1-q/2}.
  \end{aligned}
\end{equation}
The first formula follows from the single-bubble Feynman parameter integral
and the Pfaff transformation, using the contiguous relation
\[
  {}_2F_1(a,1-a;c+1;v)=\frac{c\bigl(G+(1-v)G'/a\bigr)}{c-a},
\]
which may be verified coefficient-wise.  Substitution into the first-order
system \eqref{supp:eq_sa10_system} gives the second formula.

Take the tensor product of two copies of $(G,H)$, extract the transformation
weight, leaving a factor $(1-v)^{(3+\sigma_y+\sigma_z)e}$.  The matrix
differential system uses only $e\,\dd v/v$ and $e\,\dd v/(1-v)$.  The
remaining integer powers are $v^{p-1-e}(1-v)^r$ with $r\ge0$ in the present
case.  Denote by $0$ and $1$ the positive kernels $\dd v/v$ and
$\dd v/(1-v)$; every nonempty word ends in $1$.  Expanding to word length
five and using the binomial expansion of $(1-v)^r$, only
\[
  J_w(p)=\int_0^1v^{p-1-e}H_w(v)\,\dd v
\]
is needed.  The empty word gives $1/(p-e)$.  Integration by parts gives
\begin{equation}\label{supp:eq_sa11_J}
  \begin{aligned}
    (p-e)J_{0w}(p)&=H_{0w}(1)-J_w(p),\\
    (p+1-e)J_{1w}(p+1)-(p-e)J_{1w}(p)&=J_w(p+1),\\
    J_w(0)&=\sum_{m\ge0}e^mH_{0^{m+1}w}(1)\qquad(w\ne\emptyset).
  \end{aligned}
\end{equation}
The second relation uses $(v-1)H_{1w}(v)=0$ at $v=1$ and avoids separating
divergent boundaries.  The last relation repeatedly integrates the kernel
at zero.  Each $J_w$ has poles of order at most one, coming from ordinary
Taylor coefficients at zero.  All radial matrix coefficients are regular
here, and the two $K$ factors together have pole order at most two, so order
$e^2$ requires only weight five.  The pure Gamma divisor has pole order at
most three, and expanding $\log\Gamma(1+x)$ to order five suffices.  All
these pole bounds are checked in the program.  For higher orders the same
recursion produces higher-weight MZVs and is not guaranteed to remain a
product of single zeta values.

Up to weight five one uses the usual duality, shuffle, and stuffle
identities.  Writing the larger index on the left,
\begin{equation}\label{supp:eq_sa11_mzv}
  \begin{aligned}
    \zeta(3,1)&=\frac{\zeta(4)}4,\qquad
    \zeta(2,2)=\frac{3\zeta(4)}4,\\
    \zeta(4,1)&=2\zeta(5)-\zeta(2)\zeta(3),\\
    \zeta(3,2)&=3\zeta(2)\zeta(3)-\frac{11}2\zeta(5),\\
    \zeta(2,3)&=\frac92\zeta(5)-2\zeta(2)\zeta(3).
  \end{aligned}
\end{equation}
Thus all iterated radial integrals needed at order $e^2$ reduce to
$\Q[\zeta(2),\zeta(3),\zeta(5)]$ and rational constants.

\subsection{Reproducibility checks (SA12)}\label{supp:subsec_sa12}

The radial reduction uses Python, \texttt{python-flint}, and the rational
function class already present in the photon NNLO radial module.  In an
independent directory, single process, the exact commands are
\begin{verbatim}
python -B src/singlet_audit_seeds.py
python -B src/singlet_audit_reduce.py 1 2 3
python -B src/singlet_audit_pair.py 1 2 3 4
python -B src/singlet_audit_current.py --full
\end{verbatim}
If the seven radial JSON files already exist in the checks directory, only
the last command is required; without \texttt{--full} it performs only the
main value and slope tests.  The main HPL evaluation first truncates the
Laurent coefficient of every rational term and then accumulates, avoiding
large common denominators.  With \texttt{--rational} it first combines into
a rational function and then expands, which is slower.  The saved rational
function log and the truncated log agree byte for byte.  Arb is used only
to display real values; all identities are checked with exact rationals and
MZV identities.  In the logs, $C_3,C_4,C_5$ are named by coupling order;
they correspond respectively to $C_0,C_1,C_2$ of the main text after
removing color, light-flavor, and strong-coupling factors and setting
$\mu=M$.

Extended tests compare the pure Gamma path and the radial path on three
single-tag slopes from pole order three through positive order two.  They
also move the transfer momentum to another gluon and compare single- and
double-tag slopes at one.  The four radial coefficients of the double tag
cannot be compared term by term directly; after exchanging the bubbles and
using the missing-central-line relation, the two paths agree over the field
of rational functions.  The program also verifies that this relation itself
gives six zeros from pole order three through positive order two, and
independently recomputes the double-tag result after the routing change.
All checks share the projection and Clifford-trace modules; they are not a
second complete QCD calculation independent of the matching convention.

\section{Eight-Loop Census, Open-Edge Transfer, and Star Reduction (B3--B8)}\label{supp:sec_bound_census}

This section records the exact boundary-constant transfer B3, the complete
graph reduction B4, the independent-set and star reduction B7, and the
edge-table boundary certificate B8.  Throughout, take massless four-valent
scalar graphs with quartic interaction $16\pi^2 g(\phi_i\phi_i)^2/4!$ and
\[
  \beta=\mu\frac{\dd g}{\dd\mu}
   =-2eg+\sum_{L\ge1}b_L(N)g^{L+1},\qquad
  b_1=\frac{N+8}{3},
\]
using the finite-part and gamma conventions of the main text.  Let $A$ be
an $n$-point four-regular simple completion graph all of whose nontrivial
cuts have at least six edges, $P=P_A$ its primitive projective period with
$p=n-2$ loops, and $n\ge5$.  Write its finite-part expansion as
\[
  J_A(e,w)=P+eH_A(w)+O(e^2),
\]
where $w$ has row sums $-2$ and $H_A$ is affine on that space.  More
generally, if each row sum of a matrix $W$ is $-2h$, let
$\mathscr H_A(W)$ denote the first-order coefficient of the linked
dimension shift $D=4-2he$, $\alpha=A+eW$, with the per-vector factor
$e^{h\gamma_Ee}$; it is a linear functional of $W$, and $h=0$ is allowed.
This convention removes any ambiguity in the intercept of an affine
parametrization.

\subsection{Constant transfer from single-bubble insertions (B3)}\label{supp:subsec_b3}

Split the four neighbours of a vertex $v$ into $\{a,b\}$ and $\{c,d\}$.
Reconnect $a,b$ to a new vertex $u$, add a double edge $uv$, obtaining $B$,
and put $L=p+1=n-1$.  The only nontrivial four-edge cut of $B$ separates
this double edge.  Indeed, a cut not separating $u,v$ is inherited from
$A$; if a cut separates them, with a set $S$ on the $u$-side, then when
$|S|\ge2$ and the complement outside $v$ is nonempty the original cut has
size at least six and changes by $4-2|S\cap\{a,b\}|\ge0$, while for a
single-point $S$ the change is at least two.  Conversely, a graph with a
single compact cut containing a double edge, contracted at that edge, returns
such an $A$, since a nontrivial compact cut of the quotient would lift to a
second compact cut.

Let $x_f=[e^{-1}]X_{B-f}$ for an active root $f$ that is not a cut vertex.
Every completion makes all roots non-cut-point active four-point graphs.  If
deleting a vertex produces a bridge then there is a two-edge cut; if it
produces a cut vertex then each side carries two external legs and connects
to the cut vertex through two edges, giving two distinct compact cuts.
Define
\[
  W_{v;ab}=-A+2s_v+pK_{v;ab},
\]
\[
  W^{fv}=-A+s_f+s_v-pe_{fv},
  \qquad
  S_0=-A+\frac2{n-1}{\bf J},
\]
where ${\bf J}$ has all off-diagonal entries one, $s_i$ is the sum of all
entries in row $i$, $e_{ij}$ is the unit matrix of the unordered pair, and
$K_{v;ab}=e_{ab}-e_{va}-e_{vb}$.  Every $f\ne v$ defines $W^{fv}$.

\begin{theorem}[Open-edge constant transfer; \textsf{B3}]\label{supp:thm_b3}
The following identities hold:
\begin{equation}\label{supp:eq_b3}
  \begin{aligned}
    H_A(W_{v;ab})&=H_A(W_{v;cd}),\\
    pLx_u=pLx_v&=-P-H_A(W_{v;ab}),\\
    pLx_f&=(1-2p)P+2H_A(W^{fv})-H_A(W_{v;ab})
      \qquad(f\notin\{u,v\}),\\
    pL\sum_fx_f&=-(2p^2+p+1)P
      +2(n-1)H_A(S_0)-(n+1)H_A(W_{v;ab}).
  \end{aligned}
\end{equation}
In particular, for the safe injection $a,b$ of a primitive four-point graph
$A-v$, the subtracted finite constant $r_{v;ab}$ is
$\bigl((p+1)P+H_A(W_{v;ab})\bigr)/p$, hence
\begin{equation}\label{supp:eq_b3_root}
  Lx_u=P-r_{v;ab}.
\end{equation}
This relates a genuine lower-loop unopened finite term to the higher-loop
counterterm and gives the complete finite-value equality for complementary
two-point kinematics.  The right-hand side is not obtained from a maximal cut
or a bare primitive residue alone.
\end{theorem}

\begin{proof}
On general balanced powers of $B$, set $\lambda=d-\alpha_{uv}$ and contract
$u$ onto $v$: for every external point $i$, replace
$\alpha'_{vi}=\alpha_{vi}+\alpha_{ui}$, and add $\lambda K_{v;ab}$.  Denote
this projection by $R$; it is balanced and on the polar face is the standard
merge.  The unique polar-face formula for $B$ implies that
\[
  J_B-\frac{E(e)}\lambda J_A(R\alpha)
\]
is holomorphic in a neighborhood of the joint origin, where
$E(e)=e^{\gamma_Ee}/\Gamma(d)$.  To fix its constant, evaluate along one
legal three-terminal separation.  Let $u$ have only the neighbors $v,a,b$.
The exact star-triangle identity sends the powers precisely to $R\alpha$,
with multiplier
\[
  e^{\gamma_Ee}\prod_{i=v,a,b}
    \frac{\Gamma(d-\alpha_{ui})}{\Gamma(\alpha_{ui})}.
\]
Dividing by $E(e)/\lambda$ leaves first order $1+\lambda$, as verified
directly from $\alpha_{ua}+\alpha_{ub}=d+\lambda$ and
$\psi(2)-\psi(1)=1$.  Hence, in every legal direction,
\begin{equation}\label{supp:eq_b3_star}
  J_B=\frac{E(e)}\lambda J_A(R\alpha)+P+O(e).
\end{equation}
Exchanging $u,v$ and using the complementary pair $c,d$ gives projections
whose first-order difference is $\lambda(K_{v;ab}-K_{v;cd})$; subtracting the
two equations proves the first identity in \eqref{supp:eq_b3}.  The retained
constant $P$ comes from the star-triangle multiplier and cannot be dropped
without changing the true simple pole.

If $f$ lies outside the double edge, the safe injection cannot choose both
$u$ and $v$; after merging, let the original injection be $i,j$.  Then
\[
  \lambda=e,\qquad
  Rw=-A+2s_f+2e_{fv}+LK_{f;ij}+K_{v;ab}.
\]
The unique subgraph counterterm is $-1/e$ times the bare value of $A-f$;
using \eqref{supp:eq_b3_star} and $E(e)=1+e+\cdots$ gives
\[
  pLx_f=(1-2p)P+\mathscr H_A(LW_{f;ij}-pRw).
\]
The matrix in the parenthesis equals $2W^{fv}-W_{v;ab}$, so the result is
independent of all injection choices.  If $f=u$, the safe injection lies at
$v$ and $a$ or $b$; then $\lambda=pe$ and the projection is exactly
$W_{v;ab}$.  The subgraph counterterm $-P/(pe)$ times the ordinary one-loop
bubble $1/e+2+\cdots$ gives the second identity.  The case $f=v$ is
identical.  The last identity follows from
$\sum_{f\ne v}W^{fv}=(n-1)S_0$.  Equation \eqref{supp:eq_b3_root} is then
just the definition of the subtracted constant.

As an independent check, if $fv$ is an actual edge of $A$, delete that edge
to obtain a two-point graph and let $y$ be the simple pole of its
dimensionless kinetic counterterm.  Then
\begin{equation}\label{supp:eq_b3_check}
  L(x_f-x_u)=2ny-\frac P2 .
\end{equation}
This uses the open-edge identity for the related two-point graph and follows
by retaining edge power $1-e$ in the Fourier completion of $A-fv$ with an
auxiliary point $h$ at infinity: the new edge power at the deleted position
is
\[
  d(n-1)-(2n-1)(1-e)=-1+ne.
\]
Finite-point subsets of sizes $2$ to $n-2$ have no polar face because $A$ is
primitive and only one weight was lowered; only cuts of size $n-1$ leaving
out $f$ or $v$ contribute, corresponding to collisions $hf$ and $hv$.  For
$hf$ set $\lambda_f=d-\alpha_{hf}$ and add $\lambda_f$ to $hf$, subtract it
from $fv$, subtract $\lambda_f/p$ from $hz$ and add it to $vz$ for all other
points $z$, then merge $h,f$; the other face exchanges $f,v$.  Subtracting
both polar parts gives a zero constant germ.  Setting all $hz$ weights to
zero, taking $\lambda_f=-\lambda_v\ne0$, the two projections coincide, the
polar parts cancel, the two powers at $h$ sum to $2d$, and the convolution
of general powers vanishes by $1/\Gamma(0)$ when $f,v$ remain distinct; the
other weights may be taken generic.  Along the physical path both faces have
slope $pe$ and projection slope $W^{fv}$; the bare two-point Fourier
multiplier
\[
  e^{\gamma_Ee}\Gamma(1-e)^{2n-1}
    \frac{\Gamma(-1+ne)}{\Gamma(3-(n+1)e)}
\]
times the two polar parts gives the bare simple pole
$-[H_A(W^{fv})+\frac52(n+1)P]/(np)$.  The two genuine divergent subgraphs
are obtained by deleting one endpoint each; they overlap, each contributes
$-P/(pe)$, and their quotient sunset graph, as two consecutive one-loop
convolutions, contributes $-1/(4e)-13/8+\cdots$.  Taking the negative polar
part gives $y$, and substitution into \eqref{supp:eq_b3} yields
\eqref{supp:eq_b3_check}.  The exact check program verifies on all primitive
$A$ at $p=3,4,5,6$, for every $v$, all three splittings, and every other
root, that $1{,}242$ differences are splitting-independent; among these
$780$ adjacent-root cases are checked basis by basis against the independent
two-point counterterm \eqref{supp:eq_b3_check}.  These checks use known
seven-loop four-point and eight-loop two-point data only as verification and
do not feed back into the formulas.
\end{proof}

\subsection{Full graph reduction and six-vector data (B4)}\label{supp:subsec_b4}

Let $\mathcal L$ be the collection of the following base inputs:
\begin{enumerate}
\item all smaller graphs with at most five free position or momentum
  vectors, together with their required finite Laurent or analytic index
  expansions and necessary products, allowing general slopes and Gamma
  coefficients; projective graphs on the logarithmic faces counted with the
  two distance endpoints and one infinity endpoint;
\item primitive seven- and eight-loop periods, including terms not assumed
  to have MZV form, marked by $14$ and $49$ completion graphs respectively;
  they may be further decomposed using Theorem~\ref{supp:thm_btt1};
\item the known eight-loop field anomalous dimension; in the present
  convention the wave-function term is $4\gamma_{\phi,8}$, counted
  separately from the vertex.
\end{enumerate}
In the theorem below $X\equiv Y$ means that $X-Y$ is an explicit combination
of data in $\mathcal L$.  No value in $\mathcal L$ is assumed to vanish, and
the number of ``vectors'' counts unfixed $D$-dimensional integration
variables, not edges, inputs, or IBP masters.

\begin{theorem}[Eight-loop full-graph reduction; \textsf{B4}]\label{supp:thm_b4}
Modulo $\mathcal L$, all powers of $N$ in the eight-loop beta function
require only first-order deformations of the $14$ primitive seven-loop
centers.  Together these centers allow reconstruction of all per-center
targets produced by the algorithm from $38$ specified six-vector moments,
including root weights, colors, and cross-center identities.  If only the
sum is wanted, one may directly use the six-row combined integrand weights.
No new non-primitive seven-vector input is needed.  For the $N^5$ column,
which lies closest to the known leading and next-to-leading large-$N$
results, two moments suffice.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{supp:thm_b4}]
We use the full-graph layering.
\begin{itemize}
\item For an eight-loop unweighted four-point simple pole one needs the
  $m=7$ integral $J$ through order zero; primitive periods are listed
  separately.  Two-point insertions are extracted by the main-text rule,
  with each factor containing at most five vectors.  Cut-vertex graphs have
  vanishing simple pole.
\item Among nonempty forests, the only quotient that can leave six vectors
  is a seven-loop four-point graph, i.e.\ a graph after contracting one
  bubble.  It only needs its bare value through the finite term, meaning
  $J$ through first order.  If it is a primitive seven-loop graph, the
  original completion graph is exactly the single-bubble insertion of B3.
  Conversely, using the two-point extraction and the two simple-center
  checks at seven loops, this first order also reduces to at most five
  vectors.  Local four-point counterterms in the forest have degree at most
  seven and need only $J$ through order zero.  Two-point counterterms,
  products, and deeper forests do not change this bound.
\item For an eight-loop logarithmic completion graph, expand on polar faces.
  The two factors of a face residue have free-vector counts summing to six.
  If one factor has six vectors, the compact shore has two-point size, i.e.\
  a double edge.  Contracting that double edge gives a nonnegative
  four-regular nine-point center with no double edge, needed at most to
  first order.  If it is primitive, it is a single-bubble insertion; all
  other cases are eliminated by the preceding step.
\item An eight-loop graph with a double edge needs one three-terminal
  specialization to fix the constant.  Isolate $u$ with neighbors $v,a,b$
  and double edge $uv$.  Star-triangle adds one to $va,vb$ at the center,
  which is exactly the merge of $uv$.  If there are only two neighbors and
  both edges are double, add the other endpoint as a third point and add
  weight two between its two neighbors.  In a general direction the
  star-triangle multiplier has at most a simple pole, because in the second
  case the zero-center edge supplies a zero of $1/\Gamma$.  Hence only the
  already allowed first order is required.  The first slope of the
  projective integral is taken over all point pairs after contracting the
  double edge; it is not enough to check only the unchanged powers on the
  original graph.
\item Among simple non-primitive nine-point centers, numbers $1$ through $5$
  have a three-terminal separation with both wings of at least two points,
  so all their inputs have at most five vectors.  The remaining four have a
  four-terminal twist treated separately below and cannot be discarded
  merely from their shape.
\end{itemize}
Now restore tensor and symmetry factors.  For a four-regular $B$, sum over
the three index pairings at every vertex and set
\[
  F_B=\sum_\pi\frac{N^{c(\pi)}}{N(N+2)},
\]
where $c(\pi)$ is the number of index loops.  Opening any vertex and setting
the four external indices equal, each terminal pairing contributes
$N^2+2N$ to the root, so the color factor without the vertex divided by three
is exactly $F_B$, independent of the root.  Put
$m_B=\prod_{i<j}B_{ij}!$.  Each rooted graph contributes to $b_L$
\begin{equation}\label{supp:eq_b4_weight}
  \frac{48L(-1)^L}{3^{L+1}}\,
    \frac{F_B}{m_B|\operatorname{Aut}B|}
    \sum_{\text{active roots }f}x_f .
\end{equation}
The vertex sign $(-1)^L$ comes from taking minus the bare pole; $24$ counts
the external-leg labels, the root stabilizer converts orbit length to a
pointwise sum, and $m_B$ includes external-leg multiplicities.  The factor
$2L$ comes from $\mu\,\dd/\dd\mu$.  At one loop this gives $(N+8)/3$; at two
loops the four-point term combined with the field term gives
$-(3N+14)/3$.  Self-energy graphs do not enter \eqref{supp:eq_b4_weight}.

Set $p=7$, $n=9$, $L=8$.  On each primitive $A$ choose $v$ and an unordered
split $\sigma=ab|cd$ of its neighbouring pairs, giving a center $B$.  The
unique double edge gives $m_B=2$, and $\operatorname{Aut}B$ is precisely
the stabilizer in $\operatorname{Aut}A$ preserving $v$ and the unordered
split.  The following equality for this class has no $\mathcal L$-remainder:
\begin{equation}\label{supp:eq_b4_single}
  b_8^{\mathrm{single}}
   =\frac{24}{7\,3^9}\sum_A\frac1{|\operatorname{Aut}A|}
    \sum_{v,\sigma}F_B
    \bigl[-106P_A+16H_A(S_0)-10H_A(W_{v;ab})\bigr].
\end{equation}
It follows directly from \eqref{supp:eq_b3} and orbit counting.  The program
rebuilds $B$ from each $A$ and checks all $114$ completed centers and $866$
root orbits, including the unique double edge and unique compact cut, with
none missing.  The local pairing identity $\sum_\sigma F_B=(N+8)F_A$ holds
because contracting two symmetric three-pairing tensors along two internal
lines gives twice the original tensor plus $(N+2)$ times the specified
pairing.

The four remaining simple non-primitive centers, numbered $6,7,8,9$, have
their unique compact cut with at least four points on each side.  Before a
conformal transformation the polar-face difference involves only smaller
graphs, so the zero-order part modulo $\mathcal L$ is slope-independent.
After the main double-edge transformation there is one double edge $uv$ with
both endpoints in the four-terminal set $T$.  Projecting back to a seven-loop
$A$ gives, respectively for centers $6,7,8,9$, $6,4,8,4$ legal double-edge
transformations, with resulting $A$ indices $2,1,3,3$.  After each merge,
$T'=T-\{u\}$ is a three-terminal separation with the two single-edge
neighbours $a,b$ of $u$ on opposite wings.  The original powers have no
gradient between the two wings; the projection $R$ adds exactly the
cross-wing term $\lambda e_{ab}$.  Taking distinct $i,j\in T'$ and setting
\[
  U=e_{ab}+e_{ij}-e_{ai}-e_{bj},
\]
subtracting $\lambda U$ from the projection returns to a three-terminal
multiplicative support, where the first order in $A$ needs only smaller
graphs.  Hence for every legal $w$ of these four centers,
\begin{equation}\label{supp:eq_b4_extra}
  [e^0]J_B(e,w)\equiv\mathscr H_A(U).
\end{equation}
The sign is positive because the projection adds $\lambda$ at $ab$; for a
four-point counterterm $x_f$ one multiplies by $-1/L$, and all ten roots are
active.  Thus outside \eqref{supp:eq_b4_single} one adds, for each center,
\[
  -\frac{480F_B}{3^9|\operatorname{Aut}B|}\mathscr H_A(U).
\]
The initial $S$-shore has at least four points, so no proper forest leaves a
seven-loop four-point quotient; hence there are no other six-vector terms.
The program verifies that all transformations give the same $U$ modulo the
existing relations.

For actual elimination, work on the $36$ unordered point-pair coordinates of
each center, of total width $504$; some coordinates do not satisfy balance
and serve only as an embedding.  Every true target and every row actually
needed is balanced.  First quotient by pair permutations from the
automorphism group; equivalently, replace each balanced vector by its group
average, so no spurious relation is introduced.  Then apply complementary
pairs, affine supports of three-terminal separations, and four-terminal
twists to other primitive centers or to themselves.  For a three-terminal
separation the first-order term is already known because the two wings have
at most five vectors.  After these operations the cumulative constraint
ranks in the quotient by $\mathcal L$ are $352,426,432,436$.  Number the
primitive $A$ from $1$ to $14$ in the order of the seven-loop
upper-triangular encoding with cut equal to $6$.  Collecting the rows of
\eqref{supp:eq_b4_single} and \eqref{supp:eq_b4_extra} for each $N^j$ gives
per-$A$ pivot counts
\[
  1,1,2,3,4,4,4,4,4,3,4,2,2,3,
\]
summing to $41$ readings.  A twist between centers $7$ and $9$ makes the
joint rank $38$.  If a normalized remaining row lies outside the already
chosen pivots, read the original target row and restore the known smaller
graph terms during back-substitution.  The six target classes retain rank
$6$ in this quotient; the rank refers only to the given equation system and
does not claim $38$ independent IBP masters or $38$ independent periods.

Finally, consider the $N^5$ column.  For a simple four-regular $A$, its $18$
edges close color loops of length at least three, so $F_A$ has degree at
most four.  Degree four requires six triangles partitioning all edges.
Contracting each triangle to a vertex produces a connected simple cubic
graph on six points, of which only the triangular prism and $K_{3,3}$ occur:
if a triangle is present, the other three vertices also form a triangle
joined by a matching; otherwise the three neighbours of a vertex are mutually
nonadjacent, forcing the complete bipartite graph.  No two triangles share
an edge because all edges are used.  These line graphs are numbers $3$ and
$12$.  The pairing program checks that their leading coefficients are both
one, and their automorphism groups have orders $12$ and $72$.  In the
inserted graph the fifth power can arise only through the single $(N+2)$
term, so at each point only the split specified by the triangles contributes.
The four additional simple centers have $20$ edges, each color loop has
length at least three, and after dividing twice the maximum degree is four.
For a given split, average the two complementary pairs at each point.  The
positive $e_{ab}$ terms sum to $A/2$, and the negative terms to $-A$, so the
average of $W_{v;ab}$ is
\[
  \bar W=\frac4n{\bf J}-\frac{3n-2}{2n}A.
\]
Using $2(n-1)S_0-n\bar W=-pA/2$ gives the exact identity
\begin{equation}\label{supp:eq_b4_N5}
  [N^5]b_8^{\mathrm{single}}
   =\frac2{15309}D_3+\frac1{45927}D_{12},
  \qquad
  D_i=7H_{A_i}\!\left(-\frac{A_i}{2}\right)-H_{A_i}(\bar W_i)-106P_{A_i}.
\end{equation}
In the full $b_8$, \eqref{supp:eq_b4_N5} holds modulo $\mathcal L$;
primitive eight-loop periods do not enter the fifth power, so the
remainder consists only of at most five-vector terms and known field terms.
Each of the two $H$-combinations in \eqref{supp:eq_b4_N5} is a single
integrand weight and can be evaluated directly in four dimensions.
\end{proof}

\subsection{Independent-set elimination and the common hexagon kernel (B7)}\label{supp:subsec_b7}

Let $B$ be an $n$-point simple four-regular completion graph all of whose
nontrivial cuts have at least four edges, use the balanced power space of
the main text, and fix three points.  Put $m=n-3$ and
$W=\ker\partial_+$, where $\partial_+$ is the unsigned point-edge incidence
matrix.  With the polar projection fixed in one direction, the remaining
joint holomorphic term at order $e^j$ is a polynomial of degree at most $j$
on $w=-B/2+\delta$, $\delta\in W$.

\begin{theorem}[Independent-set star elimination; \textsf{B7.1}]\label{supp:thm_b7_1}
Given $r\ge0$ and $n\ge2r+4$, the current-size data needed to compute
$J_B$ through order $e^r$ may all be rewritten using at most
\[
  n-3-k,\qquad k=\left\lceil\frac{n-2r-3}{4}\right\rceil
\]
free $D$-dimensional position vectors, with kernels given by ordinary lines,
the standard four-point star function, and its normalized expansion.  The
smaller polar-face tasks of separate treatment are still required; polar
faces have extra depth and cannot simply be truncated at $r$.  For $r=1$,
$n\ge6$, the stronger value $k=\lceil(n-2)/4\rceil$ applies.  Here $k$ is
the number of vertices integrated out first; star functions may be
precomputed independently.  Rewriting each star as a parameter integral
does not imply a proportional reduction of total variable count or running
time.
\end{theorem}

\begin{proof}
Choose an independent set $I$, with complement $C$ of size at least four,
and allow perturbations only on $C$.  Write
$W_C=W\cap\Q^{\binom C2}$.  The four incoming lines at every point of $I$
have power $1-e/2=D/4$.  Specialization along this subspace forces no polar
face: if a compact shore $S$ and its complement each contain at least two
points of $C$, the alternating four-cycle on $C$ can change $\delta(S)$;
otherwise the smaller shore contains at most one point of $C$, so its
internal edges are at most $|S|-1$, short of $2|S|-2$.  One may therefore
evaluate at a general rational point, subtract polar parts by partial
fractions, and interpolate over all of $W_C$.  Choose a fixed three-point
set in $C$; every point of $I$ is adjacent to four points fixed during the
inner integration, so the points of $I$ can be integrated independently.

The identity holds meromorphically.  First take the powers on $C$ generic.
Keep the star lines at $D/4$, freeze the remaining points, and perform
positive-Schwinger Gaussian elimination; treating the powers of the remaining
lines as independent Mellin parameters gives the same positive density and
is meromorphically continued sector by sector.  The weight between the
fixed three points only enforces balance and does not affect the integral.
A convergence domain may also be constructed directly.  In the framework
containing $C$, after eliminating the stars at $I$ the exact configuration
of original real edges is irrelevant.  Give every pair of $C$ equal weight
$D/(|C|-1)$, subtract $D/12$ from each of the six pairs among the four
neighbors of each star, and finally restore the four incoming $D/4$ star
lines.  This gives row sum $D$ at every point.  For any shore, starting
from the complete graph on $C$, a star with $t$ neighbors on that shore
changes the cut weight by, divided by $D$,
\[
  \frac d4-\frac{t(4-t)}{12},\qquad d=t\ \text{or}\ 4-t,
\]
where $d$ is the number of star lines crossing.  This increment is
nonnegative.  If $C$ has at least two points on each side, the original cut
weight already exceeds $D$; if $C$ has only one point on one side, the
original cut weight equals $D$ and each star on that side strictly increases
it; if there is no $C$ point, the cut weight is the number of stars times
$D$.  Thus every nontrivial cut converges strictly.  Individual structural
weights inside $C$ may be negative, but local integrability of position space
is governed by collision powers.  First take $D$ sufficiently large so that
the Gram measure has a density, then analytically continue in the
parameters.  Graphs with genuine polar poles require Laurent expansion of
the full integral; replacing the kernel by its finite value before expansion
is forbidden.

With the three anchor points fixed, take the star tree centered at one
anchor spanning all points together with the edge between the other two
anchors.  Its unsigned incidence matrix is invertible.  For each remaining
edge set that edge coordinate to one and all others to zero, and complete
row sums using the tree and extra edge.  This gives a basis of $W$ whose
basis vectors involve only the three anchors and the two endpoints of that
edge.  Polynomials of degrees one through $r$ are determined by the
corresponding symmetric multilinear forms.  The union of the vertices of at
most $r$ such basis vectors has at most $2r+3$ points.  After deleting these
points, every nonempty induced subgraph has a vertex of degree at most
three, since otherwise the four-regular connected graph would have a proper
four-regular component.  Greedy four-coloring therefore gives an independent
set of size at least $k$.  All basis vectors lie jointly in $W_C$, so
polarization recovers all required coefficients of the specialized
polynomial.  This is a finite constructive procedure.  If $B$ were
disconnected it would have a zero cut, excluded by hypothesis.

For $r=1$, delete the two endpoints of each point pair and use the same
coloring to choose an independent set of size $k$.  The pairs of all points
of $C$ cover the complete graph, and any two such sets intersect in at least
three points.  If a linear form vanishes on every $W_C$, then inside each
$C$ it has the form $u_i+u_j$.  The three-point intersections make these
local point potentials unique and compatible, so the form vanishes on all of
$W$.  This proves the improved first-order bound without any assumption on
tensor rank for arbitrary powers.
\end{proof}

\begin{corollary}[Three-star reduction of all seven- and eight-loop
  primitive targets; \textsf{B7.2}]\label{supp:cor_b7_2}
All six-vector first moments of Theorem~\ref{supp:thm_b4} may be computed
after integrating out three independent stars.  Only three free vectors
remain, i.e.\ nine real scalar invariants, together with the following
one-dimensional kernel.  No prior seven-loop period values or extra
transcendence assumptions are needed.  The $49$ eight-loop primitive periods
also each allow at least three stars to be integrated out; $29$ of them
leave four independent numbers and one leaves five.  The eight-loop
primitive periods themselves need only order zero.
\end{corollary}

\begin{proof}
First give a reason independent of any table.  A nine-point simple
four-regular primitive graph has no $K_4$, since that would give a compact
cut.  For a pair of endpoints of missing edges, deleting them leaves a
seven-point graph whose complement has $11$ edges.  If this complement were
triangle-free, the bipartite case would contain an independent set of four
points, contradicting the absence of $K_4$.  In the non-bipartite case, a
shortest odd cycle has length five or seven; a chordless seven-cycle leaves
at most two edges for the other two vertices, and a five-cycle leaves each
other vertex at most two edges and at most one between them, giving at most
ten edges in total, again impossible.  Thus every missing-edge pair avoids
a three-point independent set.

Take all three-point independent sets in practice.  The checking program
shows that for eleven graphs the spaces $W_C$ on all such $C$ already span
the $27$-dimensional space $W$.  For the remaining graphs $1,2,6$ there are
missing dimensions $4,2,1$, one for each missing-edge pair, and all missing
directions are actual edges.  This also follows from the three-point
intersection potential argument.  For a missing edge $uv$, choose an
independent triple $I$ containing $u$; because the edge is real, $v$ lies in
$C$.  Among the remaining neighbors choose distinct $a,f$ and take
$b\in C-\{a,v,f\}$.  Complete the basis by the row
\[
  e_{uv}+e_{ab}-e_{ua}-e_{vb}.
\]
If there are other missing edges, they have no coordinate inside $C$, so the
new rows form the identity matrix on the missing-edge coordinates.  Letting
$f$ be the point at infinity, the nontrivial insertion into a star is a
logarithmic pair of positive and negative real lines, whose integral is
computed below.  The code also verifies that each graph has two disjoint
independent triples, ensuring the required $I$.  The running record and full
transformation matrices verify $84$ rows point-pair by point-pair over
$\Q$.  Arbitrary rooted rows are handled similarly.  In matrix
decomposition, $h=-\sum_jW_{ij}/2$; first take the dimension derivative of
$h$ times $-A/2$, and decompose the remaining
$\delta=W+hA/2$ in the basis above.  The latter fixes $D$ to four.

Choose three fixed points $0,e_1,\infty$.  Write the remaining three points
as $x_j=s_je_1+y_j$ with $y_j\perp e_1$, and put $G=(y_i\cdot y_j)_{3\times3}$.
Including the normalized external measure,
\begin{equation}\label{supp:eq_b7_gram}
  \frac{\exp(3\gamma_Ee)\pi^{-3/2}}{\Gamma_3((D-1)/2)}
    (\det G)^{(D-5)/2}\,\dd^3s\,\dd^6G,\qquad G>0,
\end{equation}
where $\Gamma_3(z)=\pi^{3/2}\prod_{i=0}^2\Gamma(z-i/2)$.  This follows
from polar decomposition of real rectangular matrices or from taking
Laplace transforms of arbitrary positive-definite matrices at both ends.
Thus the four-dimensional density coefficient is $2/\pi^4$, and its
logarithmic derivative in $e$ is
$2-4\log2-\log\det G$.  At $D=4$ this has an open neighborhood, with no
rank deficiency of the original six-vector Gram cone.  For a primitive
center all collisions are strict and the logarithm of the determinant is
integrable.  Concretely, take small positive and negative real
neighborhoods of $e$; the positive measures of the star parameters and Gram
form are finite at both points, and H\"older interpolation controls the
logarithmic derivative at intermediate parameters.  One may also integrate
each of the three stars by Schwinger parameters and recover the strict
convergent tree-parameter formula of the main text from the Gram Laplace
transform term by term.  Fixing star parameter powers and perturbing the
Gram power only adds finitely many small powers of positive polynomials to
the Laplace transform, leaving a positive margin in the same finite sector
decomposition.

For the star kernel, use $r_{ij}=|x_i-x_j|^2$, setting a distance to one
when one endpoint is infinity.  Let $a,b,c$ be the three products of
squared distances of opposite pairs among the four neighbors, in arbitrary
order.  The star has four lines of power $D/4$ and measure including
$e^{\gamma_Ee}$.  Denote its zero- and first-order parts by $P_\star,H_\star$,
choose $b$ smallest, put
\[
  R=a+c+2\sqrt{ac}\cosh z,\qquad d_0=\log\frac Rb.
\]
Then
\begin{equation}\label{supp:eq_b7_star}
  \begin{aligned}
    P_\star&=\int_{-\infty}^{\infty}\frac{d_0}{R-b}\,\dd z,\\
    H_\star&=\int_{-\infty}^{\infty}
      \frac{\tfrac12d_0\log R+\operatorname{Li}_2(1-b/R)}
           {R-b}\,\dd z .
  \end{aligned}
\end{equation}
Both integrands decay exponentially, with $b/R\le1/4$.  The zeroth order is
the usual one-loop four-point box.  The extra input required here is the
derivative with all exponents shifted synchronously with the dimension.

To derive \eqref{supp:eq_b7_star}, invert about one neighbor to send it to
infinity.  Then $a,b,c$ are $r_{12},r_{13},r_{23}$ of the three remaining
neighbors; in the general case the extra common factor cancels the inversion
external factor, recovering the opposite-pair products.  Put
$\alpha=1-e/2$, take Feynman parameters for the three remaining lines, and
fix the third parameter to one.  This gives
\[
  \frac{e^{\gamma_Ee}}{\Gamma(\alpha)^2}
  \int_0^\infty\!\!\int_0^\infty
  \frac{(xy)^{\alpha-1}\,\dd x\,\dd y}
    {\bigl[(1+x+y)(axy+bx+cy)\bigr]^\alpha}.
\]
The first coefficient is zero.  At fixed $x$, put $u=1+x$ and
$w=bx/(ax+c)$.  At zero order the $y$-integral kernel is proportional to
$\dd y/((y+u)(y+w))$, whose mass is $\log(u/w)/(u-w)$.  Its mean $\log y$
with respect to the normalized kernel is $\frac12\log(uw)$, by
$y\mapsto uw/y$, while
\[
  {\bf E}\log\frac{(y+u)(y+w)}{y}
   =\log u+\frac{2\operatorname{Li}_2(1-w/u)}{\log(u/w)},
\]
obtained by $s=(y+w)/(y+u)$ and reduction to a logarithmic interval
integral.  Setting $x=\sqrt{c/a}\,e^z$ gives \eqref{supp:eq_b7_star}.

At $D=4$, increase the power of line one and decrease that of line two by
$t$.  The derivative inserts $\log(x/y)$.  The mean of $\log y$ and the
even weight under $z\leftrightarrow-z$ give, with the fourth point at
infinity,
\begin{equation}\label{supp:eq_b7_logratio}
  \int\frac{\log(r_{x2}/r_{x1})\,\dd^4x}
    {\pi^2r_{x1}r_{x2}r_{x3}}
   =\frac12\log\frac{r_{23}}{r_{13}}\,P_\star .
\end{equation}
This removes the exceptional directions in the construction above; the
remaining weight $e_{ab}-e_{vb}$ is treated by the normal kernel.  A direct
six-sector simplex check verifies the star value, derivative, and
logarithmic ratio; at step size $0.52$ the maximum discrepancy in the first
two terms over five test groups is below $6\cdot10^{-14}$, a test precision
only.

For the five-power $N$ column of eight-loop beta, all three-point types
(denoted $J,I,K$ and numbered $0,1,2$) give one and the same hexagon
kernel.  Between any two types there are six lines; $J$--$I$ and $J$--$K$
lack the same-sign matching, and $I$--$K$ lacks the matching
$i\mapsto\sigma i$.  In the numbering of B4, $\sigma=(12)$ gives $A_3$ and
$\sigma=1$ gives $A_{12}$; any of the three colors may be used as $I$, by
exchanging $I,K$ or exchanging $J,I$ and applying $\sigma$ on $K$.  The
program verifies edge encoding and automorphisms edge by edge.  Let
${\bf J}$ denote the off-diagonal all-ones matrix.  The combination
$D_i+106P$ of \eqref{supp:eq_b4_N5} corresponds to
\[
  W=-\frac{19}9A-\frac49{\bf J}
   =-3A+\delta,\qquad \delta=\frac{8A-4{\bf J}}9,
\]
so six times the dimension derivative is required.  Take a zero-row-sum
matrix $V$ supported only on the six points of $J,K$, with within-class
entries $-2/3$, real cross-class edges $4/3$, and missing cross-class edges
$-4/3$.  Averaging equally over the three classes gives exactly $\delta$.
By the automorphisms just described, one needs the full integral of one
copy of $V$.  Fix $J_0=0,J_1=e_1,J_2=\infty$.  The external measure $dM$ is
the four-dimensional zero-order measure above, and $K$ consists of three
integration points.  Let $P_i,H_i$ be given by \eqref{supp:eq_b7_star},
with neighbors $J_{j\ne i},K_{l\ne\sigma i}$ of star $i$.  Define
\begin{equation}\label{supp:eq_b7_hex}
  \begin{aligned}
    d\nu_\sigma&=dM\prod_{j\ne l}r_{J_jK_l}^{-1}\prod_iP_i,\\
    T_\sigma&=6(2-4\log2-\log\det G)-106
      +6\sum_i\frac{H_i}{P_i}\\
    &\quad+\frac53\sum_{j\ne l}\log r_{J_jK_l}
      +\frac43\sum_j\log r_{J_jK_j}
      +\frac23\sum_{j<l}\log r_{K_jK_l}.
  \end{aligned}
\end{equation}
Then
\[
  P_A=\int d\nu_\sigma,\qquad D_A=\int T_\sigma\,d\nu_\sigma .
\]
Differentiating the four direct powers gives real-edge coefficient
$6/2-4/3=5/3$; the Gram density, stars, and all missing edges are included.
Keeping the same $K$, five different star evaluations assemble both $D$'s
simultaneously.  Also, the $K$ points are sampled independently with density
(relative to $\dd^4x/\pi^2$)
\[
  \prod_{j=0,1}\frac{r_{J_jK_l}^{-\alpha_j}}4,\qquad
  \alpha_j=\begin{cases}1,&j=l,\\ 3/2,&j\ne l,\end{cases}
\]
normalized by the ordinary bubble integral.  The Feynman parameter
$t\sim\mathrm{Beta}(2-\alpha_1,2-\alpha_0)$ has center
$(1-t)e_1$, its squared radius is $t(1-t)$ times the ratio of two
independent Gamma variables of unit rate with shapes $2$ and
$\alpha_0+\alpha_1-2$, and its direction is uniform on the four-sphere; the
remaining three-dimensional direction is sampled by a relative angle.  The
second moment of the sampling weight is finite, as seen by compactifying on
the four-sphere and treating infinity as another anchor.  Ignoring log
factors, each star loses no power when two neighbors collide and loses one
squared-distance power when three collide, as follows from
$P_\star\lesssim(1+|\log(a_{\max}/a_{\min})|^2)/a_{\max}$ by integrating
the plateau and exponential tail in $R$.  Each star has two distinct
anchors, so no four neighbors collide simultaneously.  Collisions of $K$
away from the anchors contribute only logarithms.  When $k$ points of $K$
collide with one anchor, let $d$ be the number of real internal edges and
$s$ the number of three-neighbor-collision stars.  The total squared
denominator power after dividing by the sampling density is
$2(d+s)-(k+d/2)$.  For $k=1,2,3$ one has $d\le1,2,2$ and $s\le0,1,2$, so
this power is strictly less than $2k$.  Nested collisions are counted layer
by layer according to distance scales, with positive margin at every layer.
The ratios $H_i/P_i$ grow at most logarithmically and do not change the
criterion.  Arbitrary finite powers of $\log\det G$ are locally integrable
in smooth coordinates, since a nonzero polynomial has locally integrable
small negative powers; H\"older interpolation with the strict margin
completes the integrability proof.
\end{proof}

The exact zero-order periods $P_3,P_{12}$ and the two $D$'s are recovered
by \eqref{supp:eq_b7_hex} with no new period basis values.  The strict sign
of the combination \eqref{supp:eq_b4_N5} is proved separately in the main
text using the weight-and-entropy bounds.

\subsection{Edge-table compilation and the 866-root certificate (B8)}\label{supp:subsec_b8}

The input is a massless four-valent unit-power loopless one-particle
irreducible four-point graph: $2L$ internal edges, vertices $0,\dots,L$,
with parallel edges repeated and degree deficits giving the four external
legs.  The compiler attaches all degree deficits to a new vertex $f$ and
stores the upper-triangular edge-weight matrix in point-pair lexicographic
order.  Its output records every nontrivial cut of size at most four (or
its complement), double-counted multiplicities, all safe injections between
distinct vertices, primality, safe roots, canonical point numbering, a
usable separation or four-terminal twist, and the coordinates of any genuine
target in the unresolved directions.  It rejects bridges, illegal degrees,
and unsafe hand-specified injections.  Cut-vertex graphs use the product
rule; two-edge cuts first yield the two-point factor and the vector count of
the quotient graph.  Primitive graphs are marked with their required period
and first-order data.  Simple non-primitive centers through eight loops use
the complete table; out-of-table general simple graphs receive only a
partial search.  Edge labels and the $O(N)$ vertex-tensor group weights are
computed separately.

If the double-edge theorem applies, the program implements the following
explicit four-reading construction.  Let $\Pi_B(w)$ be the polar part of
$B$ in one fixed projection direction and put $F(w)=J_B(e,w)-\Pi_B(w)$.
The output gives four smaller-product directions and weights such that
\begin{equation}\label{supp:eq_b8_four}
  J_B(e,w_*)=\Pi_B(w_*)+\sum_{i=1}^4c_i
    \Bigl[J_{X_i}(w_i)J_{Y_i}(w_i)-\Pi_B(w_i)\Bigr]+O(e^2).
\end{equation}
Every term is a separation of the main-text theorem, with one free point on
each side of the product.  Take $w_0=-B/2$.  Decompose
$w_*-w_0=h_u+h_v$ into two zero-row-sum directions from the support theorem.
On each support choose a general $z$ such that $z$ and $z/2+h_i$ avoid all
polar faces.  The weights at $w_0+z$ and $w_0+z/2+h_i$ are $-1/2$ and $1$,
so their total weight is one and the weighted slope is the target; the
finite-ambiguity formula gives \eqref{supp:eq_b8_four}.  The algorithm first
assigns disjoint forbidden edges, then chooses an odd triangle in the common
support and attaches every remaining point by one tree edge, solving the row
sums.  General points are constructed by rational increments; when adding
basis vectors one only has to avoid at most one step size per nonzero slope
restriction, so no random genericity assumption is needed.  At each polar
face write $\lambda_S=e\ell_S$.  In the full balanced space choose a common
$u$ with all directional slopes $\lambda_S$ nonzero, and with intersection
parameters $t_S$ for the same $w$ pairwise distinct.  Linear forms of
distinct noncomplementary cuts are not proportional, by the four-point
alternating-cycle test.  The stored inverse-lambda-over-$e$ is $1/\ell_S$
and must be divided by $e$.  For each target and probe, inspect $t$ in the
order of the cuts, compute $w+t_Su$, merge both sides, and read the
low-order product from the polar-face formula.  This yields the top-level
algebraic certificate needed for the finite term.  Deep Laurent expansions
of lower graphs at general slopes, overall Gamma factors, and forests are
not omitted.

An independent verification rechecks zero row sums, separation forbidden
lines, physical directions, all intersection points of five paths, and
residue coefficients.  With \texttt{--all} through eight loops it checks one
root for every logarithmic double-edge center with active non-cut root, and
representatives of all active simple non-primitive roots.  There are
$2{,}327$ eight-loop double-edge centers, with at most $28$ maximal cuts.
Routine recomputation keeps generation and comparison of the full table and
additionally spot-checks four groups of double-edge certificates.
Enumeration of cuts itself can be exponential; the program does not claim
that every large graph automatically has a complete closed form.

For the eight-loop low-$N$ actual evaluation, equation \eqref{supp:eq_b3}
gives the unweighted simple pole $x_f$ for all completed eight-loop graphs
whose unique nontrivial compact cut isolates a double edge, including all
$\MS$ sub-subtractions.  The program generates this formula for each
seven-loop primitive center $A$, each split point, all three splittings, and
every eight-loop root, averaging over isomorphism classes of rooted graphs.
The occurrence count of each split orbit is rechecked through
$|\operatorname{Aut}A|/|\operatorname{Aut}B|$ and the orbit length.  It then
weights by \eqref{supp:eq_b4_weight}, verifies \eqref{supp:eq_b4_single}
coordinate by coordinate, and converts to the representative rows containing
\eqref{supp:eq_b4_extra}.  All these steps are rational.

Fix the deleted vertex for each $A$.  Every root reads the same set of $30$
integrable functions,
\[
  6+\log T,\qquad \{\log R_{ij}\}_{i<j,\ i,j\ne f},\qquad 1 .
\]
To obtain $\mathscr H_A(W)+cP_A$, the scalar-product weights are
$(h,\{-W_{ij}\},c)$.  The tree, decomposition, and effective resistance of a
sample are computed once.  Each of the $14$ centers uses $400{,}000$
samples; covariance within each center and inter-center variance from
distinct seeds are added.  The resulting estimates for the single-bubble
subset, by $N$ power, are:
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$N$ power & Estimate for the single-bubble subset & Standard error\\
\midrule
$0$ & $-725176.5$ & $1196.4$\\
$1$ & $-441778.2$ & $717.5$\\
$2$ & $-100563.2$ & $152.1$\\
$3$ & $-10669.73$ & $14.21$\\
$4$ & $-462.366$ & $0.591$\\
$5$ & $-2.48330$ & $0.00815$\\
\bottomrule
\end{tabular}
\end{center}
These are directly merged from different roots without known-period control
variates.  For the last row the strict sign and controlled high-precision
recomputation are given in the main text, together with the independent
nine-dimensional measure of \eqref{supp:eq_b7_hex}.  All six rows are
complete only within this subset; other topologies at the same order, field
anomalous dimensions, and related contributions must still be added.  The
coefficients are defined in standard $\overline{\mathrm{MS}}$, and the
vertex splitting is scheme-dependent.

\paragraph*{Census.}
The completed-graph census after removing cut vertices is:
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Eight-loop four-point class & Four-point graphs & After removing cut vertices\\
\midrule
Two-edge cut & $5{,}997$ & $4{,}891$\\
Logarithmic, with double edge & $19{,}026$ & $16{,}516$\\
Logarithmic, simple non-primitive & $35$ & $34$\\
Primitive & $248$ & $248$\\
\textbf{Total} & $\mathbf{25{,}306}$ & $\mathbf{21{,}689}$\\
\bottomrule
\end{tabular}
\end{center}
After removing cut vertices and completing the external legs, the
corresponding completed-graph counts are $1{,}374$, $2{,}327$, $9$, and
$49$, with total $3{,}759$, as recorded in the generator certificate.  The
logarithmic simple non-primitive centers at six, seven, and eight loops
number $1,2,9$; every one admits a three-terminal separation or a legal
twist to a double edge.  Hence non-primitive vertex simple poles at eight
loops need no new seven-vector input.  For the full finite boundary, the
six- and seven-loop classes have zero homogeneous codimension; among the
nine eight-loop centers, centers $4,5,8,9$ in generator order leave one
dimension each, for four unresolved directions.  All safe-injection target
rows for every rooted isomorphism representative hit these four dimensions,
so exactly four additional linear data are needed within the listed
relations.  For primitive graphs the normal direction must still be treated
even when the zero-order period is known; its first order is not zero.